\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[final,expansion=false]{microtype}
\usepackage{xcolor,enumitem,array}
\usepackage[bookmarksdepth=2,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\makeatletter
\renewcommand*\l@part{\@tocline{-1}{6pt plus 1pt}{0pt}{}{\bfseries}}
\makeatother
\hypersetup{pdftitle={Local constructions for the local Langlands correspondence for GL(n), I. Reduction to prime-power degrees},pdfauthor={Fukuhiro Ueda},pdfsubject={Reduction to prime-power degrees and tests of unequal degrees},bookmarksnumbered=true}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.25em}
\setlist[itemize]{leftmargin=1.65em,label=\textendash}
\makeatletter
\renewcommand*\l@section{\@tocline{1}{2.25pt plus .5pt}{0pt}{}{\bfseries}}
\renewcommand*\l@subsection{\@tocline{2}{0pt}{1.7em}{2.8em}{}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{maintarget}{Theorem}

\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Local input}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\G}{\mathcal G}
\newcommand{\A}{\mathcal A}
\newcommand{\Endo}{\mathcal E}
\providecommand{\mathscr}{\mathcal}
\newcommand{\C}{\mathbb C}
\newcommand{\LL}{\mathcal L}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Nr}{\operatorname{N}}
\newcommand{\calD}{\mathcal D}
\newcommand{\bN}{\mathcal N}
\newcommand{\proot}{p^{k+1}}
\newcommand{\tx}{X_{\mathrm{t}}}
\newcommand{\ux}{X_{\mathrm{nr}}}
\newcommand{\wild}{\mathrm{w}}
\newcommand{\reg}{\mathrm{reg}}
\title[Local constructions for $\mathrm{GL}_n$, I]{Local constructions for the local Langlands correspondence for $\mathrm{GL}_n$, I\\
Reduction to prime-power degrees}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{}
\begin{document}
\begin{abstract}
Let $F$ be a nonarchimedean local field of residue characteristic $p$.
Given the local Langlands correspondence for general linear groups in
degrees $1,p,\ldots,p^k$ over $F$ and its finite tamely ramified
extensions, we construct it over $F$ in every degree $n<p^{k+1}$ and
prove its uniqueness. Here compatibility of the
$\varepsilon$-factors is required for all pairs of the given
degrees. We also prove that, for a family of bijections in all
$p$-power degrees over all finite separable extensions of $F$,
compatibility of $\varepsilon$-factors for pairs of unequal
degrees implies compatibility for pairs of equal degrees.
The bijections are assumed to respect reciprocity, transport of
structure, twists and contragredients. In both cases we obtain
compatibility of central characters and $L$-factors as well.
Both proofs are purely local.
\end{abstract}
\pdfbookmark[0]{Reduction to prime-power degrees}{title}
\maketitle
\begingroup
\raggedbottom
\linespread{1.015}\selectfont
\pdfbookmark[0]{Contents}{toc}
\tableofcontents
\clearpage
\endgroup
\bookmarksetup{startatroot}

\section{Introduction}\label{sec:statement}

Let $F$ be a nonarchimedean local field of residue characteristic $p$.
Every irreducible constituent of the restriction of a Weil
representation to wild inertia has $p$-power dimension. We show
that the local Langlands correspondence for $\GL_n(F)$ can be
reduced, by purely local arguments, to the correspondences in
these degrees over finite tame extensions of $F$. We also show
how to dispense with all tests of equal degree when the
prime-power degrees are unbounded and the ground field is
allowed to vary over finite separable extensions.

\subsection{The reduction theorem}\label{intro:hypotheses}\label{intro:bound}
For a finite extension $K/F$ in a fixed separable closure, write
$W_K$, $I_K$ and $P_K$ for the Weil group, inertia and wild
inertia. If $K/F$ is tame, i.e., its ramification index is prime
to $p$, then $P_K=P_F$. We normalize $v_K$ by $v_K(\varpi_K)=1$.
Under local reciprocity a uniformizer corresponds modulo inertia
to geometric Frobenius $\phi_K$, with $|\phi_K|_K=q_K^{-1}$ for
$q_K$ the residue cardinality.

Let $\G_n(K)$ and $\A_n(K)$ denote the sets of isomorphism classes
of irreducible smooth complex representations of $W_K$ of dimension
$n$ and of irreducible supercuspidal complex representations of
$\GL_n(K)$, respectively. We identify characters of $K^\times$ with
characters of $W_K$ by reciprocity and write $\sigma\chi=\sigma\otimes\chi$,
$\pi\chi=\pi\otimes(\chi\circ\det)$. The central character of $\pi$
is denoted by $\omega_\pi$. We write $\tx(K)$ and $\ux(K)$ for
the groups of characters of $K^\times$ trivial on
$1+\mathfrak p_K$ and on $\mathcal O_K^\times$, respectively. Parabolic induction is normalized.

Fix an integer $k\geq0$. For every finite tame extension $K/F$,
including $K=F$, suppose given maps
\[
 C_{K,a}\colon\G_{p^a}(K)\longrightarrow\A_{p^a}(K)
                    \qquad(0\leq a\leq k).
\]
We usually omit $a$. We call $S_k=\{p^a:0\leq a\leq k\}$ the set of
\emph{supplied degrees}. For $n\in S_k$, we call $\sigma\in\G_n(K)$ a
\emph{supplied parameter} and $C_K(\sigma)$ a \emph{supplied representation}.
We use the following conditions.
\begin{description}[style=multiline,leftmargin=3.6em,labelwidth=3.25em]
\item[PP1] Each map is a bijection. The map in degree one is given by
local reciprocity.
\item[PP2] The maps commute with transport by field isomorphisms,
character twists and contragredients. Moreover
$\omega_{C_K(\sigma)}=\det\sigma$.
\item[PP3] For $\rho\in\G_{p^a}(K)$ and $\rho'\in\G_{p^b}(K)$ with
$0\leq a,b\leq k$, and every nontrivial additive character $\psi$ of $K$,
\begin{align*}
 L_K(s,C_K(\rho)\times C_K(\rho'))&=L_K(s,\rho\otimes\rho'),\\
 \varepsilon_K(s,C_K(\rho)\times C_K(\rho'),\psi)
    &=\varepsilon_K(s,\rho\otimes\rho',\psi).
\end{align*}
\end{description}

In PP3 we allow $a=b=k$. The right-hand sides are defined directly
on the Weil group, even when $p^{a+b}>p^k$. In the hypotheses of
both theorems below one may omit the central character condition
in PP2 and the $L$-factor identity in PP3.

\begin{lemma*}
Under \textup{PP1} the central character condition follows from
the comparison of epsilon factors in each higher degree against
the trivial character in degree one.
The Euler factor identity follows from injectivity and compatibility
with contragredients and unramified twists.
\end{lemma*}
\begin{proof}
In degree one use reciprocity. For higher degrees divide the
comparison against the trivial character for $\psi(c\,\cdot)$
by that for $\psi$. The common absolute value cancels, giving
$\omega_{C_K(\rho)}(c)=\det\rho(c)$ for all $c\in K^\times$.
For the second assertion let $\chi_z$ be unramified with
$\chi_z(\phi_K)=z$. On $\Hom_{I_K}(\rho^\vee,\rho')$ the
Frobenius eigenspace for $z$ is
$\Hom_{W_K}(\rho^\vee\chi_z,\rho')$. A positive power of
Frobenius acts by a scalar on each irreducible representation,
so these eigenspaces exhaust the space. By Schur's lemma and
Lemma~\ref{pair:poles} the two inverse Euler factors are
therefore the same product of $1-zq_K^{-s}$.
\end{proof}

\begin{maintarget}[Bounded reduction]\label{main}
Assume \textup{PP1--PP3}. Then the given maps extend over $F$ to a
unique family of bijections
\[
         \LL_{F,n}\colon\G_n(F)\longrightarrow\A_n(F)
                      \qquad(1\leq n<\proot)
\]
preserving determinants as central characters and satisfying
\begin{align}
 L_F(s,\LL_F(\sigma)\times\LL_F(\tau))
    &=L_F(s,\sigma\otimes\tau),\label{main:L}\\
 \varepsilon_F(s,\LL_F(\sigma)\times\LL_F(\tau),\psi)
    &=\varepsilon_F(s,\sigma\otimes\tau,\psi)\label{main:e}
\end{align}
for each $\sigma\in\G_n(F)$ and $\tau\in\G_r(F)$ with
$\max(n,r)<\proot$, and all nontrivial $\psi$.
The family respects twists, contragredients and transport by field
isomorphisms. It extends by the segment and quotient rules to
Frobenius-semisimple Weil--Deligne representations and irreducible
admissible representations in the same range, preserving pair factors.
\end{maintarget}

For instance, when $p=3$ and $k=1$, degrees $1$ and $3$ suffice
even for pairs of degrees $8$ and $8$. By transitivity of tameness
the theorem applies over every finite tame extension of $F$.
As $k$ varies, uniqueness gives agreement on the common range
(Proposition~\ref{fin:rigidity}).

For the second theorem let the maps $C_{K,a}$ be given for
every finite separable extension $K/F$ and every $a\ge0$.
Write $\mathrm{PP3}^{\ne}$ and $\mathrm{PP3}^{=}$ for the two
identities in \textup{PP3} for $a\ne b$ and $a=b$, respectively,
without any upper bound on $a,b$.

\begin{maintarget}[Tests of unequal degrees]\label{main:unequal}
Assume \textup{PP1}, \textup{PP2} and $\mathrm{PP3}^{\ne}$
over all these fields. Then $\mathrm{PP3}^{=}$ holds over
each of them. Consequently the given maps extend uniquely to
the correspondences of Theorem~\ref{main} in all degrees,
with the same compatibilities.
\end{maintarget}

There are two reasons for the change of range. To compare
two parameters of the largest degree under consideration we
use tests of still larger degree. We also pass to stabilizer
fields which may be wildly ramified. Neither change is needed
in Theorem~\ref{main}.

\subsection{Outline of the proof}\label{intro:fields}\label{statement:terms}
Let $\sigma\in\G_n(F)$ with $n<p^{k+1}$. Choose an irreducible
constituent $\alpha$ of $\sigma|_{P_F}$ and write $W_E$ for its
stabilizer in $W_F$. The conjugates of $\alpha$ form the
\emph{wild orbit} of $\sigma$. If $d=\dim\alpha$ is its
\emph{wild degree} and $m$ is the multiplicity of $\alpha$, then
\[
             n=[E:F]md,\qquad d\in S_k.
\]
The extension $E/F$ is tame. By Theorem~\ref{w:ind} there is an
unramified extension $T/E$ of degree $m$ such that
\[
     \sigma\simeq\Ind_{T/F}\eta,\qquad
     \eta|_{P_F}\simeq\alpha.
\]
A Weil representation is \emph{totally wild} if it remains
irreducible on wild inertia. Thus $\eta$ is totally wild of
supplied degree, even when $p$ divides $m$. More precisely, if
$\rho$ is an extension of $\alpha$ to $W_E$, then
$\eta=\rho|_{W_T}\otimes\chi$ for a tame character $\chi$ of
$T^\times$ with trivial stabilizer in $\operatorname{Gal}(T/E)$.

For a pair of induced representations, Mackey's formula and
the induction law for local constants reduce the calculation
to pairs of totally wild representations over finite tame
extensions of $F$ (Proposition~\ref{ar:mackey}). PP3 gives the
factors of each of these pairs. We have to realize their product,
with the induction constants, as a single Rankin--Selberg factor
over $F$. There are two difficulties.

The first is to identify the simple characters that should occur
over $F$. Denote the endo-class of a supercuspidal representation
$\pi$ by $\vartheta(\pi)$. For every finite tame extension $K/F$,
every finite tame Galois extension $L/K$ and every totally wild
$\rho$ over $K$ of supplied degree, we prove
\begin{equation}\tag{TL}\label{eq:tl}
 \vartheta\bigl(C_L(\rho|_{W_L})\bigr)
       =\text{the unique $L/K$-lift of }\vartheta(C_K(\rho)).
\end{equation}
Here the lift is that of Bushnell and Henniart for simple
characters. Conductors of pairs over a common tame extension
determine the distances between the endo-classes
(Theorem~\ref{swan:onefield}). To distinguish classes with the
same distance data we vary the local constants. The critical
case is an unramified extension of degree $p$. Inducing a
representation of degree $p^k$ would give degree $p^{k+1}$,
outside our range. Instead we detect the first discrepancy
between the defining polynomials by two tests of smaller wild
degree, inducing one at a time (Theorem~\ref{tame:tl}).

By \eqref{eq:tl}, $E$ is the tame parameter field of the
endo-class attached to the orbit of $\alpha$. A parameter field
$K$ realizing this class has degree $d$ over $E$. The simple
character in rank $n$ is realized on $m$ copies of $K$, and
the finite cuspidal representation is parametrized by a character
of the multiplicative group of the residue field of $KT$.
Algebraic induction now gives a bijection in the required range
(Theorem~\ref{descent:naive}).

The second difficulty is to normalize this bijection. We call
a parameter \emph{full} if $m=1$. Consider first the full
parameter $V=\Ind_{E/F}\rho$ associated with the extension
$\rho$ chosen above. The normalization in \eqref{dis:reference}
determines the action of a uniformizer of $K$ on the extended
type up to a $d$th root of unity. If $d>1$, Lemma~\ref{dis:detector}
gives a full parameter $Z$ on a different wild orbit such that
\[
  \dim Z\leq\frac{\dim V}{p},\qquad
  \frac{\Sw_F(V\otimes Z^\vee)}{f(E/F)}
          \in\mathbf Z\setminus p\mathbf Z,
\]
where $f(E/F)$ is the residue degree. Raising to this last
exponent is an automorphism of the group of $d$th roots of
unity. Since $Z$ has smaller rank, comparison with $Z$ determines
the missing scalar by induction, even when $p$ divides $f(E/F)$.

The same choice of extended type in multiplicity one determines
the normalization for every $m$. For distinct wild orbits we
compare the local constants by Theorem~\ref{dis:main}. On a
common orbit the Rankin--Selberg integral reduces to an integral
on the centralizer of the parameter field. Here the finite
cuspidal representations enter the comparison, which also gives
the $L$-factor (Theorem~\ref{cmp:theorem}). Agreement with the
given maps in all supplied degrees follows from
Theorem~\ref{agree:main}. Only after proving the pair identities
do we use the local converse theorem to deduce uniqueness.

We prove Theorem~\ref{main:unequal} in Part~VI. The difficulty
is that an equal-degree test enters already in identifying the
endo-classes in the proof just outlined. We first recover the
matrix of conductors by minimizing against parameters of higher
multiplicity on a wild orbit. Two unequal multiplicities also
determine the normalization on a common orbit. On distinct
orbits the quotient of the two epsilon factors then depends
only on the orbits and is a $p$-th root of unity
(Proposition~\ref{eqr:full}). We establish tame compatibility
for these classes in Theorem~\ref{eqr:orientation} before
beginning the induction on the common degree.

For a totally wild parameter we vary the defining polynomial at
the first change of degree. At zero the arithmetic representation
is a sum of smaller representations. Two tests over an unramified
extension of degree $p$ recover the polynomial and the principal
character even at zero (Proposition~\ref{eqr:upper}). For closer
pairs we use the action on a multiplicity space. When the
ramification group acts by scalars we use induction from
characters to prove constancy of the quotient on pairs with
distinct scalars. Interchanging the arguments then suffices for
odd $p$. At two a product of three local constants determines
the remaining sign.

\subsection{Local inputs}
On the Weil side the essential point is the induction law for
local constants of virtual representations of dimension zero.
We use the local construction of Langlands
\cite[Th.~A]{LanglandsEps}, with the proofs of his first two main
lemmas in \cite{UedaFirst,UedaSecond}. This gives the induction
formula of Lemma~\ref{ar:ind} without the global existence argument
of \cite[\S4]{Deligne}. We also use the tame variation formula of
Deligne and Henniart \cite{DH}.

For general linear groups we use the theory of types of Bushnell
and Kutzko \cite{BK} and the constructions of Bushnell and Henniart
in tame lifting \cite{TameI} and algebraic induction
\cite[\S\S1--5]{Effective}. The ramification and comparison
theorems of \cite[\S\S6--7]{Effective} presuppose a correspondence.
This is why we establish \eqref{eq:tl} directly from PP1--PP3.

Starting from the local functional equation of
Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS}, we derive the
intertwining identity in Appendix~\ref{lc:section} and prove the
conductor formula of Bushnell, Henniart and Kutzko \cite{BHK}
in Appendix~\ref{cond:sec}. For uniqueness we use the local
converse theorem in the form of \cite{LocalConverse}.
See \S\ref{proof:inputs} for the inputs to Theorem~\ref{main}.
Part~VI also uses local duality, point estimates over finite
fields and Deligne's local formula for orthogonal representations.

\clearpage
\part{Wild inertia and endo-classes}

\section{Wild inertia and the inducing field}\label{sec:weil}

Let $\widehat P_F$ denote the set of isomorphism classes of smooth
irreducible complex representations of $P_F$. Write
${}^g\alpha(x)=\alpha(g^{-1}xg)$. For $\sigma\in\G_n(F)$
the constituents of $\sigma|_{P_F}$ form one $W_F$-orbit
$\mathcal O_F(\sigma)$ and have equal multiplicities. We recall the
structure of the fiber over such an orbit
\cite[\S\S1.2--1.6]{Effective}. We include the proof to keep track
of the fields over which a correspondence will be needed. The
description gives the inducing representations in \S\ref{ar:pair}
and the torsion numbers used in \S\ref{sec:types}.

\subsection{The extension of a wild constituent}\label{w:extension}
Let $\alpha\in\widehat P_F$ and put $d=\dim\alpha$. We call the
fixed field of its stabilizer in $\Gamma_F=\operatorname{Gal}(\overline F/F)$
the \emph{stabilizer field} of $\alpha$ and denote it by $E$.
Conjugating $\alpha$ conjugates $E$.

\begin{lemma}\label{w:extend}
The degree $d$ is a power of $p$, the extension $E/F$ is finite
tame and $\Stab_{W_F}(\alpha)=W_E$.
There is a unique extension of $\alpha$ to $I_E$, up to equivalence,
whose determinant has $p$-power order. It extends to $W_E$.
All extensions of $\alpha$ to $W_E$ form a principal homogeneous
space for $\tx(E)$. If one prescribes the determinant of one of
these extensions, precisely $d$ extensions have that determinant.
\end{lemma}
\begin{proof}
Since $P_F$ is compact and pro-$p$, $\alpha$ factors through a
finite $p$-group, so $d$ is a power of $p$. Choose an open normal
subgroup $U$ of $\Gamma_F$ with $U\cap P_F\subset\ker\alpha$.
For $u\in U$ and $x\in P_F$, the commutator $[u,x]$ lies in this
intersection. Hence $U$ fixes $\alpha$. The stabilizer in $\Gamma_F$
is open and contains $P_F$, which proves the assertion about $E$
and, on intersecting with $W_F$, the one about $W_E$.

We now extend $\alpha$ across tame inertia. It suffices to do
this in the finite group $J=I_E/(I_E\cap U)$, in which we write
$Q$ for the image of $P_F$. The quotient $J/Q$ is cyclic of order $s$
prime to $p$. If $x$ lifts a generator, choose an operator $A$ with
$A\alpha(y)A^{-1}=\alpha(xyx^{-1})$ for $y\in Q$. The operator
$\alpha(x^s)^{-1}A^s$ commutes with $\alpha(Q)$ and hence is scalar.
After rescaling, $A^s=\alpha(x^s)$. These are exactly the relations
needed to extend $\alpha$ to $J$.

Two extensions to $I_E$, identified on $P_F$, differ by a character
of $I_E/P_F$ by Schur's lemma. The prime-to-$p$ part of the determinant
of the first extension is such a character. Raising to the $d$-th
power is an automorphism of the group of finite-order characters of
$I_E/P_F$, since their orders are prime to $p$. This proves the
existence and uniqueness of the normalized inertia extension $\beta$.
Every $W_E$-conjugate of $\beta$ satisfies the same condition.
An intertwiner for a lift of Frobenius therefore extends $\beta$ to
$W_E$, since $W_E/I_E$ is infinite cyclic.

The same scalar argument on $P_F$ gives the assertion about
$\tx(E)$. A character in this group whose $d$-th power is trivial
is unramified. Its value on a uniformizer can be any $d$-th root of
unity. The action is free, again by Schur's lemma on $P_F$.
\end{proof}

The last assertion explains why a determinant calculation on its own
can leave a choice of Frobenius eigenvalue. The extension used in the
next proof is auxiliary, so this choice will disappear.

\subsection{Multiplicity and unramified induction}
Let $T/E$ be unramified of degree $m$ and write $\Delta=\Gal(T/E)$.
The set
\[
 \G(T;\alpha)=\{\eta\in\G_d(T):\eta|_{P_F}\simeq\alpha\}
\]
carries an action of $\Delta$ through $W_E/W_T$. The superscript
$\Delta\text{-}\reg$ denotes the elements with trivial stabilizer.

\begin{theorem}\label{w:ind}
Induction gives a bijection
\[
 \Delta\backslash\G(T;\alpha)^{\Delta\text{-}\reg}
 \ \xrightarrow{\ \sim\ }\
 \{\sigma\in\G_{[E:F]md}(F):
                   \dim\Hom_{P_F}(\alpha,\sigma)=m\}.
\]
Every irreducible Weil representation has such a presentation. Its
orbit of wild constituents determines $E$ up to conjugacy, and
its dimension then determines $m$.
\end{theorem}
\begin{proof}
Let $V_\alpha$ be the $\alpha$-isotypic subspace of $\sigma$.
Its translates are precisely the isotypic subspaces in the
restriction to $P_F$. They are indexed by $W_F/W_E$. Any proper
nonzero $W_E$-submodule of $V_\alpha$ would give a proper nonzero
$W_F$-submodule on taking the sum of its translates. Hence $V_\alpha$
is irreducible over $W_E$ and $\sigma=\Ind_{W_E}^{W_F}V_\alpha$.

Fix an extension $\rho$ as in Lemma~\ref{w:extend}. On
$M=\Hom_{P_F}(\rho,V_\alpha)$ let
\[
                     w\cdot f=V_\alpha(w)f\rho(w)^{-1}.
\]
This action kills $P_F$. Evaluation identifies $\rho\otimes M$ with
$V_\alpha$ as a $W_E$-representation. It follows that $M$ is
irreducible and tame, of dimension $m$.

The inertia image on $M$ is finite cyclic. Its characters form one
Frobenius orbit. If an inertia character has orbit of size $h$, then
$\phi_E^h$ preserves its isotypic space and therefore has an
eigenline in it. The first $h$ translates of this line have distinct inertia characters and their
sum is $W_E$-stable. Consequently $h=m$ and all inertia spaces have
dimension one. The chosen line affords a tame character $\xi$ of
$W_T$ with $M=\Ind_{W_T}^{W_E}\xi$. The tensor identity for induction
and induction in stages give
\begin{equation}\label{w:formula}
       \sigma\simeq\Ind_{W_T}^{W_F}\eta,\qquad
       \eta=\rho|_{W_T}\otimes\xi,\qquad
       \dim\sigma=[T:F]d .
\end{equation}
The $\Delta$-conjugates of $\eta$ are distinct. Indeed
$\rho|_{W_T}$ is invariant under $\Delta$ and has no nontrivial tame
self-twist.

Conversely, by Lemma~\ref{w:extend} any $\eta\in\G(T;\alpha)$
has the form $\rho|_{W_T}\otimes\xi$ for a tame character
$\xi$ of $W_T$. A power of $\phi_E$ fixes $\xi$ if and only if it
fixes $\xi|_{I_E}$, since $\phi_E^m$ is fixed under conjugation by
$\phi_E$. Regularity thus gives the $m$ different inertia lines
above. Their transitive permutation proves the irreducibility of
$\Ind_{W_T}^{W_E}\xi$. Tensoring with $\rho$ preserves irreducibility
here, since a $P_F$-submodule of an isotypic representation is
specified by a subspace of its multiplicity space. Induction to $F$
is irreducible by the distinctness of the wild isotypic subspaces.
Recovering a line of $M$ recovers exactly the $\Delta$-orbit of
$\eta$. Changing $\rho$ to $\rho\chi$ replaces $\xi$ by
$\xi(\chi|_{W_T})^{-1}$, leaving $\eta$ unchanged.
\end{proof}

\subsection{Unramified self-twists}
For a Weil or supercuspidal representation $V$ over $F$, let
$t(V)$ be the order of its group of unramified self-twists.
The next formula detects total wildness without choosing any
inducing data.

\begin{proposition}\label{w:torsion}
In the notation of Theorem~\ref{w:ind},
\[
              t(\sigma)=m f(E/F),\qquad
              \frac{\dim\sigma}{t(\sigma)}=e(E/F)d .
\]
For $\dim\sigma\in S_k$, the representation $\sigma$ is totally
wild if and only if $t(\sigma)=1$.
\end{proposition}
\begin{proof}
An unramified character $\chi$ of $F^\times$ acts on the inducing
datum by $\eta\mapsto\eta(\chi|_{W_T})$. If this datum is
$\Delta$-conjugate to $\eta$, its tame multiplicity character on
$I_T$ is unchanged. Regularity on inertia in the preceding proof
forces the conjugating element to be the identity. The restriction
of $\chi$ to $W_T$ must therefore be trivial. Conversely all such
characters act trivially. Their values on $\phi_F$ are exactly the
$f(T/F)$-th roots of unity. The two formulas follow.
When $\dim\sigma$ is a power of $p$, the divisor $e(E/F)$ is prime
to $p$ and hence equals one. The displayed identities now give the
criterion.
\end{proof}

Two extremes illustrate the role of the multiplicity. If
$\alpha=\mathbf1$, then $E=F$ and $T/F$ is unramified of degree
$\dim\sigma$. If $m=1$, the inducing representation already lives
over the stabilizer field. In the latter case the degree $[E:F]$
can still be divisible by $p$.

\section{The arithmetic factors of a pair}\label{ar:pair}

Let $\psi_F$ be a nontrivial additive character of $F$. For a finite
separable extension $K/F$ put $\psi_K=\psi_F\circ\operatorname{Tr}_{K/F}$.
We use the self-dual measures for these characters. The factors on the
arithmetic side admit an expression involving only pairs of totally wild
representations over tame extensions. There are two different degree
calculations in this assertion. The degree of a field factor determines
the dimension of an induced representation, whereas the exponent of the
induction constant is the dimension \emph{before} induction.
The resulting product is the arithmetic side of the comparison in
\S\ref{sec:local}.

\subsection{Induction and the additive character}

For $X=\sigma\otimes\sigma'$ or $\pi\times\pi'$ we use the convention
\[
 \gamma_K(s,X,\psi)=\varepsilon_K(s,X,\psi)
               \frac{L_K(1-s,X^\vee)}{L_K(s,X)},
\]
where the dual is taken in both variables.

For $K/F$ finite separable, write $e=e(K/F)$, $f=f(K/F)$ and $q_K=q_F^f$.
For a Weil representation $V$ over $K$, write $\Ind_{K/F}V$ for
$\Ind_{W_K}^{W_F}V$. Set
\begin{equation}\label{ar:lambda}
 \lambda_{K/F}(\psi_F)=
 \frac{\varepsilon_F(1/2,\Ind_{K/F}\mathbf 1,\psi_F)}
      {\varepsilon_K(1/2,\mathbf 1,\psi_K)}.
\end{equation}
\begin{lemma*}[Local induction in dimension zero]
With Tate's normalization in rank one, the central local constants
are multiplicative in exact sequences and satisfy
\[
 \varepsilon_F(1/2,\Ind_{K/F}U,\psi_F)
   =\varepsilon_K(1/2,U,\psi_K)
\]
for virtual Weil representations $U$ of dimension zero and finite
image.
\end{lemma*}
\begin{proof}
We use the statement of Langlands
\cite[Th.~A(i)--(iii), p.~vii, and Ch.~2]{LanglandsEps},
with the local proofs of the first two main lemmas in
\cite[Th.~1.1]{UedaFirst} and \cite[Th.~1.1]{UedaSecond}.
We specify the dependence since the surviving text of
\cite{LanglandsEps} is incomplete. In particular Chapter~10
is missing and the discussion of the second main lemma is
fragmentary. Neither the global functional equation in
Theorem~B nor the existence argument of \cite[\S4]{Deligne}
will be used.

Write $\Delta_L(\eta)$ for the central rank-one constant over
$L$ for the trace character. For a cyclic extension $L/B$
of prime degree let $S(L/B)$ be the characters of $B^\times$
trivial on norms. The induction expression at a character of
$L^\times$ in the reduction of \cite[Ch.~18, (18.1)]{LanglandsEps}
is
\[
        A_{L/B}(\eta)=\Delta_L(\eta)
                      \prod_{\mu\in S(L/B)}\Delta_B(\mu).
\]
The two local relations needed there are as follows.
\begin{enumerate}
\item When $\eta=\chi\circ\Nr_{L/B}$, the first main lemma gives
\[
       A_{L/B}(\eta)=\prod_{\mu\in S(L/B)}\Delta_B(\chi\mu).
\]
This is the relation for a character extending to the base.
\item In the other case the two subgroups of order $\ell$ in
the reduction have nontrivial commutator pairing with values
given by the common character on the top Weil group. The
quotient is $C_\ell\times C_\ell$. For its field $M/B$, the
characters $\eta_L$ on distinct intermediate fields have the
same pullback to $M^\times$. This pullback is invariant because
the two subgroups generate the quotient. It cannot be a norm
pullback from $B$, since the corresponding Weil character would extend
to $W_B$ and kill all commutators, contrary to the pairing.
Thus the family is primitive in the sense of
\cite[\S1]{UedaSecond}. It can be completed over the other
intermediate fields by cyclic Hilbert 90 and extension of a
character from the open norm subgroup. The second main lemma
gives equality of the $A_{L/B}(\eta_L)$, including their signs.
\end{enumerate}
Both results hold in mixed and equal characteristic, including
$\ell=p=2$. The remaining two Gauss sum relations and the
induction argument are those of
\cite[Chs.~13--19, in particular Lemma~13.3 and Ch.~14]{LanglandsEps}.
Thus the existence and independence of the arithmetic constants
used here rest on local identities and representation theory
of finite quotients of Weil groups.
\end{proof}

With the class field convention of \S\ref{intro:hypotheses}, we use
the Fourier kernel $\psi(xy)$ and self-dual measure in Tate's
constant. The variable $s$ is introduced by tensoring with
$|\cdot|^{s-1/2}$.

\begin{lemma}\label{ar:ind}
Let $V$ have dimension $b$ and finite inertia image. Then
\begin{align}
 L_F(s,\Ind_{K/F}V)&=L_K(s,V),\label{ar:ind-L}\\
 \varepsilon_F(s,\Ind_{K/F}V,\psi_F)
 &=\lambda_{K/F}(\psi_F)^b\,
                   \varepsilon_K(s,V,\psi_K).\label{ar:ind-e}
\end{align}
In particular, replacing $1/2$ by $s$ in both terms of
\eqref{ar:lambda} leaves the quotient unchanged.
\end{lemma}

\begin{proof}
We may pass to the semisimplification of $V$.
Indeed restriction to inertia is semisimple, induction is exact and
induction of a semisimple representation is semisimple here. For the
last assertion, a power of Frobenius in the inducing group acts by
a scalar on each irreducible summand after taking a power centralizing
its finite inertia image. Each summand therefore has finite image
after an unramified twist, and that twist extends to the ground Weil
group by taking an $f$-th root.

The $I_F$-orbits on $W_F/W_K$ form a cycle of length $f$ under
a geometric Frobenius $\phi_F$. The invariant space of the induced
representation is correspondingly a sum of $f$ copies of $V^{I_K}$.
On returning to the identity orbit, the action is that of a geometric
Frobenius $\phi_K$ on $V^{I_K}$, since $\phi_K$ and $\phi_F^f$ differ
by inertia in $W_F$. For a cycle of spaces with return map $B$, the
determinant of one minus $X$ times the cyclic operator is
$\det(1-X^f B)$. Taking $X=q_F^{-s}$ proves \eqref{ar:ind-L}.

Write $n_F(\psi_F)$ for the integer such that $\psi_F$ is trivial on
$\mathfrak p_F^{-n_F(\psi_F)}$ and nontrivial on
$\mathfrak p_F^{-n_F(\psi_F)-1}$. The inverse different is the trace
dual of $\mathcal O_K$. Putting $\delta=v_K(\mathfrak D_{K/F})$, we get
\[
 n_K(\psi_K)=e n_F(\psi_F)+\delta .
\]
The Artin conductor of $\Ind_{K/F}\mathbf 1$ is $f\delta$ by the
lower ramification group calculation in the next lemma. In the convention
\[
 \varepsilon_F(s,U,\psi_F)
 =\varepsilon_F(1/2,U,\psi_F)\,
   q_F^{-(s-1/2)(a_F(U)+n_F(\psi_F)\dim U)},
\]
the exponents for the quotient in \eqref{ar:lambda} cancel, by
$f\delta+ef n_F(\psi_F)=f n_K(\psi_K)$.
For clarity we apply \cite[Th.~A(iii)]{LanglandsEps} to
$V$ and to $b\mathbf1$.
The factor in each case is the same $b$-th power, its base given
by \eqref{ar:lambda} by taking the trivial character. Dividing and
using (ii) gives
\[
 \frac{\varepsilon_F(1/2,\Ind_{K/F}V,\psi_F)}
      {\varepsilon_F(1/2,\Ind_{K/F}\mathbf1,\psi_F)^b}
 =\frac{\varepsilon_K(1/2,V,\psi_K)}
       {\varepsilon_K(1/2,\mathbf1,\psi_K)^b}.
\]
The same argument applies after twisting both inducing terms by
$|\cdot|_K^{s-1/2}$. The restriction of the normalized
absolute value of $W_F$ to $W_K$ is the normalized absolute value
of $W_K$. Rearranging the two quotients gives \eqref{ar:ind-e}.
\end{proof}

\begin{lemma*}[Induction of the conductor]
For a finite separable extension $L/F$ and a finite-image Weil
representation $V$ over $L$,
\[
 a_F(\Ind_{L/F} V)=f(L/F)
 \left(a_L(V)+\dim V\,v_L(\mathfrak D_{L/F})\right).
\]
\end{lemma*}
\begin{proof}
Take a finite Galois splitting field $M/F$ containing $L$
and put $G=\Gal(M/F)$, $H=\Gal(M/L)$. In the lower-numbering
conductor sum each $g\in G_0\setminus\{1\}$ has weight
$i(g)/|G_0|$, where $i(g)$ counts the lower groups of nonnegative
index containing $g$. Summing the induced character with these
weights reduces its trace term to $[G:H]$ times the corresponding
sum of traces over $H_0$ before division by $|G_0|$. The excess
in the dimension term uses
\[
 \sum_{g\in G_0\setminus\{1\}}i(g)-
 \sum_{g\in H_0\setminus\{1\}}i(g)
       =|H_0|\,v_L(\mathfrak D_{L/F})
\]
by the local different formula and transitivity of the different.
Since $[G:H]|H_0|/|G_0|=f(L/F)$ this proves the identity.
Adding the additive conductor term uses
$n_L=e(L/F)n_F+v_L(\mathfrak D_{L/F})$. Thus the exponent in
the variable part is compatible with induction. Brauer induction
on $G$ now reduces the exponent formula for finite image to the
rank-one Tate computation, whose character
conductor agrees with the Artin conductor by local reciprocity.
The induction constants cancel on taking the quotient of the
variable value by the central value. Unramified twists and
additivity then give the exponent for general $V$.
\end{proof}

\begin{lemma*}[Change of additive character]
For a Weil representation $V$ over $F$ and $c\in F^\times$,
\[
 \varepsilon_F(s,V,\psi_F(c\,\cdot))=
 \det V(c)\,|c|_F^{\dim V(s-1/2)}\varepsilon_F(s,V,\psi_F).
\]
\end{lemma*}
\begin{proof}
In the system of \cite[Th.~A]{LanglandsEps} we multiply the central
constants by
$\det V(c)$ and each induction constant by the corresponding
permutation determinant evaluated at $c$. The rank-one rule is
Tate's change of variable, and the induction rule follows from
the determinant formula for induction with transfer.
Uniqueness for $\psi(c\,\cdot)$ identifies the system. Twisting
by the absolute value gives the assertion at $s$.
\end{proof}

\begin{corollary*}[Induction in stages]
For a tower $F\subset K\subset L$ of tame extensions,
\[
 \lambda_{L/F}(\psi_F)
 =\lambda_{K/F}(\psi_F)^{[L:K]}\lambda_{L/K}(\psi_K).
\]
\end{corollary*}
\begin{proof}
Apply Lemma~\ref{ar:ind} to $\Ind_{L/K}\mathbf 1$, of dimension
$[L:K]$, and use transitivity of induction and of the trace.
\end{proof}

\begin{lemma}\label{ar:two}
Let $P/F$ be unramified of degree $p$.
\begin{enumerate}
\item Let $R_0,R_1$ be Weil representations over $F$ of the same
dimension, with equal Artin conductors and with
$R_0^{I_F}=R_1^{I_F}=0$. Then
\begin{equation}\label{ar:power}
 \frac{\gamma_P(s,R_1|_{W_P},\psi_P)}
      {\gamma_P(s,R_0|_{W_P},\psi_P)}
 =\left(\frac{\gamma_F(s,R_1,\psi_F)}
              {\gamma_F(s,R_0,\psi_F)}\right)^p .
\end{equation}
\item For representations $\tau_0,\tau_1$ of the same dimension over
$P$ and any representation $\sigma$ over $F$,
\begin{equation}\label{ar:single}
 \frac{\gamma_F(s,(\Ind_{P/F}\tau_1)\otimes\sigma,\psi_F)}
      {\gamma_F(s,(\Ind_{P/F}\tau_0)\otimes\sigma,\psi_F)}
 =\frac{\gamma_P(s,\tau_1\otimes\sigma|_{W_P},\psi_P)}
       {\gamma_P(s,\tau_0\otimes\sigma|_{W_P},\psi_P)}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In \eqref{ar:power} the Euler factors are trivial on both fields,
since their inertia groups are the same. Induction of
$R_i|_{W_P}$ gives the sum of $R_i\chi$ over the characters $\chi$
of $\Gal(P/F)$. For $\chi(\phi_F)=z$ each twist multiplies
$\varepsilon_F(s,R_i,\psi_F)$ by $z^{a_F(R_i)+n_F(\psi_F)\dim R_i}$.
Indeed $\chi$ is an unramified complex power of the absolute value,
so this follows by translation in $s$. The multipliers cancel in the
quotient for each $\chi$. Induction constants also cancel by the
dimension hypothesis. Multiplying the $p$ equal ratios proves
\eqref{ar:power}.

In \eqref{ar:single} the tensor identity gives the induction of
$\tau_i\otimes\sigma|_{W_P}$. Applying Lemma~\ref{ar:ind} to this
one representation and to its dual gives the formula, since the
two induction constants occur with the same exponent. No sum over
characters enters this computation.
\end{proof}

\subsection{The fields attached to a pair}

By Theorem~\ref{w:ind}, a pair over $F$ has presentations
\[
 \sigma=\Ind_{T/F}\eta,\qquad \sigma'=\Ind_{T'/F}\eta',
 \qquad d=\dim\eta,\qquad d'=\dim\eta',
\]
where $T/E$ and $T'/E'$ are unramified and $E,E'$ are the stabilizer
fields of the chosen wild constituents. For a set of representatives
$g$ of $W_T\backslash W_F/W_{T'}$, put
\[
 K_g=T\,g(T'),\qquad
 \eta_g(w)=\eta(w),\qquad
 \eta'_g(w)=\eta'(g^{-1}wg)\qquad (w\in W_{K_g}).
\]
\begin{lemma*}[The two embeddings]
The two inclusions attached to each double coset give an isomorphism
\begin{equation}\label{ar:etale}
 T\otimes_F T'\longrightarrow\prod_g K_g,\qquad
 x\otimes y\longmapsto (xg(y))_g .
\end{equation}
\end{lemma*}
\begin{proof}
Write $T'=F[z]$. The roots of the minimal polynomial of
$z$ form a $W_F$-set isomorphic to $W_F/W_{T'}$, since the Weil group
acts through the full Galois group of any finite normal closure.
Factoring the polynomial over $T$ amounts to taking the $W_T$-orbits
on these roots. In particular, even isomorphic field factors must be
counted separately.
\end{proof}

\begin{proposition}\label{ar:mackey}
The representations $\eta_g$ and $\eta'_g$ are totally wild of
dimensions $d$ and $d'$ over $K_g$. With $U_g=\eta_g\otimes\eta'_g$,
one has
\begin{align}
 \sigma\otimes\sigma'&\simeq
       \bigoplus_g\Ind_{K_g/F} U_g,\label{ar:sum}\\
 L_F(s,\sigma\otimes\sigma')&=\prod_g L_{K_g}(s,U_g),
       \label{ar:L}\\
 \varepsilon_F(s,\sigma\otimes\sigma',\psi_F)&=
 \prod_g\left(\lambda_{K_g/F}(\psi_F)^{dd'}\,
             \varepsilon_{K_g}(s,U_g,\psi_{K_g})\right).
       \label{ar:eps}
\end{align}
The formula for $\gamma$ is obtained from \eqref{ar:eps} by replacing
both occurrences of $\varepsilon$ by $\gamma$.
\end{proposition}

\begin{proof}
Every $K_g$ is tame over $F$, so $P_{K_g}=P_T=P_F=gP_{T'}g^{-1}$.
Thus restriction preserves the irreducibility of the two wild
restrictions. Realize the two induced spaces as sums of fibers over
$W_F/W_T$ and $W_F/W_{T'}$. In their tensor product, the orbit of
$(W_T,gW_{T'})$ has stabilizer
\[
 W_T\cap gW_{T'}g^{-1}=W_{K_g}
\]
and fiber $U_g$. Taking the sum over the orbits gives \eqref{ar:sum}.
The dimension check is $\sum_g[K_g:F]dd'=[T:F][T':F]dd'$ by
\eqref{ar:etale}. Multiplicativity for direct sums and
Lemma~\ref{ar:ind} prove the two factor identities. Applying
\eqref{ar:L} to the dual pair as well gives the assertion about $\gamma$.
Changing $g$ to $tgt'$ with $t\in W_T$ and $t'\in W_{T'}$ transports
$K_g$ by $t$, and the two representations by the corresponding
intertwiners. The trace character is preserved under this transport.
\end{proof}

For example, under the prime-power pair hypothesis the right-hand
side of \eqref{ar:eps} can be written as
\begin{equation}\label{ar:upper}
 \prod_g\left(\lambda_{K_g/F}(\psi_F)^{dd'}\,
 \varepsilon_{K_g}\bigl(s,C_{K_g}(\eta_g)\times
                    C_{K_g}(\eta'_g),\psi_{K_g}\bigr)\right).
\end{equation}
Here $C_K$ denotes the given correspondence in the indicated rank.
If $\dim\sigma,\dim\sigma'<p^{k+1}$, each of $d,d'$ is at most $p^k$.
There is no bound of this kind on $dd'$, and none is needed in
\eqref{ar:upper}. For a proposed correspondence in general rank,
the comparison still to be made is between \eqref{ar:upper} and a
\emph{single} Rankin--Selberg factor over $F$. The decomposition
\eqref{ar:sum} takes place entirely on the Weil side.

\subsection{Simultaneous restriction to an extension of degree prime to \texorpdfstring{$p$}{p}}

The fields $K_g$ in \eqref{ar:etale} can have residue degrees divisible
by $p$. A different choice of extension is useful when the degree of
the extension itself must be invertible modulo $p$.

\begin{lemma}\label{ar:split}
Given finitely many tame extensions $T_i/F$ inside a fixed separable
closure, there is a finite tame extension $B/F$ of degree prime to $p$
such that every field factor $M$ of $B\otimes_F T_i$ is unramified
over $B$ of $p$-power degree. If
$\sigma_i=\Ind_{T_i/F}\eta_i$ with $\eta_i$ totally wild of degree
$d_i$, the Mackey summand over $B$ for this factor has dimension
\begin{equation}\label{ar:rank}
 d_i[M:B]\leq d_i[T_i:F].
\end{equation}
Every irreducible constituent of that summand has $p$-power degree.
If $W_{T_i}$ is the stabilizer of $\eta_i|_{P_F}$ in $W_F$, the
summand itself is irreducible.
\end{lemma}

\begin{proof}
Let $\Omega/F$ be a common tame Galois closure and $S$ a Sylow
$p$-subgroup of $\Gal(\Omega/F)$. Put $B=\Omega^S$. The inertia
subgroup has order prime to $p$, hence intersects $S$ trivially.
Thus $\Omega/B$ is unramified, and $S$ is cyclic. Each
$M=B\,g(T_i)$ lies in $\Omega$, which proves the first assertion.
The summand in question is $\Ind_{M/B}\xi$, with
$\xi=({}^g\eta_i)|_{W_M}$. This proves \eqref{ar:rank}, since
$\sum_M[M:B]=[T_i:F]$.

Since $M/B$ is unramified, $W_M$ is normal in $W_B$. Let $W_J$ be the
stabilizer of the isomorphism class of $\xi$ in $W_B$. It contains
$W_M$ and fixes the class of $\xi|_{P_F}$. Since $W_J/W_M$
is cyclic, $\xi$ extends to $W_J$ by rescaling an intertwiner for a
generator. Induction to $W_J$ is the sum of these extensions, one
for each character of $W_J/W_M$. Each induces irreducibly to $W_B$
by Clifford theory for $W_M\triangleleft W_B$.
Their common dimension is $d_i[J:B]$, a power of $p$.
Under the last hypothesis $W_J\subset W_B\cap gW_{T_i}g^{-1}=W_M$,
so $J=M$ and there is just one constituent.
\end{proof}

\subsection{A non-Galois cubic calculation}

\begin{lemma*}[The two cubic factors]
Let $F=\mathbf F_2((u))$, $T=\mathbf F_2((w))$ with $w^3=u$,
and $L=\mathbf F_4((w))$. Let $\eta$ be the character of $W_T$
defined by $y^2-y=w^{-1}$. Then $\sigma=\Ind_{T/F}\eta$ is
irreducible and
\[
 \sigma\otimes\sigma\simeq
 \Ind_{T/F}\mathbf 1\oplus\Ind_{L/F}\chi ,
\]
where $\chi$ is the quadratic character of $W_L$ with parameter
$(1+\zeta^{-1})w^{-1}$ for a primitive cube root $\zeta$ in $\mathbf F_4$.
\end{lemma*}
\begin{proof}
The tame extension $T/F$ is non-Galois. Factoring $X^3-u$ over $T$
gives $T\otimes_F T\simeq T\times L$.
The two embeddings of the second copy of $T$ send $w$ to $w$ and
$\zeta w$, respectively. Over $L$ the conjugates of $\eta$ have
Artin--Schreier parameters $c w^{-1}$, with $c\in\mathbf F_4^\times$.
Every nonzero difference of two such parameters has valuation $-1$,
whereas an element $x^2-x$ of negative valuation has even valuation.
The corresponding quadratic extensions are totally ramified, since
a root has valuation $-1/2$. Hence the three characters remain distinct
on wild inertia. In particular $\sigma=\Ind_{T/F}\eta$ is irreducible.

For the diagonal embedding the product is $\eta^2=1$. For the other
embedding the two Artin--Schreier parameters add to
$(1+\zeta^{-1})w^{-1}$. Proposition~\ref{ar:mackey} gives the
decomposition and, since $\chi$ is wildly ramified,
\begin{align*}
 L_F(s,\sigma\otimes\sigma)&=(1-2^{-s})^{-1},\\
 \varepsilon_F(s,\sigma\otimes\sigma,\psi_F)
   &=\lambda_{T/F}(\psi_F)\lambda_{L/F}(\psi_F)\,
     \varepsilon_T(s,\mathbf 1,\psi_T)\,
     \varepsilon_L(s,\chi,\psi_L).
\end{align*}
The two induced summands have dimensions $3$ and $6$. Both induction
constants occur to the first power, and all the pair calculations over
the two fields are in rank one.
\end{proof}

\section{Endo-classes over a single field}\label{sec:types}

We construct the bijection $\calD_K$ on wild inertia over a
single field $K$. Its independence of the choice of extension of
a wild constituent will let us compare conductors over one common
field in \S\ref{sec:swan}. Compatibility as $K$ varies is the
content of Theorem~\ref{tame:tl}.

\subsection{The local results on types}\label{types:facts}
We use the classification by extended maximal simple types
\cite[(8.4.1)--(8.4.2) and \S6.2]{BK}, with endo-equivalence
as in \cite[\S1]{BSS} and \cite[\S2]{Effective}.
The following conventions include the null simple character,
of degree one. Let $\Endo(K)$ denote the set of endo-classes over $K$.
An endo-class is an equivalence class of potential simple characters
for the relation of endo-equivalence. In a supercuspidal representation
$\pi$, the simple characters occurring in a maximal simple type determine
one class $\vartheta(\pi)$. Write
\[
          \A_n(K;\Theta)=\{\pi\in\A_n(K):\vartheta(\pi)=\Theta\}.
\]
For a realization with parameter field $R/K$, set
\[
 \deg\Theta=[R:K],\qquad e_\Theta=e(R/K),\qquad f_\Theta=f(R/K).
\]
These integers are independent of the realization. The maximal tame
subextension $E/K$ of $R/K$ is determined up to $K$-isomorphism and
is called the tame parameter field. Put
\[
               d_\wild(\Theta)=\frac{\deg\Theta}{[E:K]}.
\]
The extension $R/E$ is totally ramified of $p$-power degree. We call
$\Theta$ totally wild when $E=K$. This condition is stronger than
$f_\Theta=1$. For instance a nontrivial totally ramified tame
parameter field also has residue degree one.

\begin{proposition*}[Types, twists and lifts]
\begin{enumerate}
\item The set $\A_n(K;\Theta)$ is nonempty precisely when
$\deg\Theta\mid n$. Tame twists preserve $\vartheta$. The
unramified self-twist formula is
\begin{equation}\label{type:torsion}
                  t(\pi)=\frac{n}{e_\Theta},
                    \qquad \pi\in\A_n(K;\Theta).
\end{equation}
\item For a totally wild class $\Psi$ of degree $d$ the set
$\A_d(K;\Psi)$ is a principal homogeneous space for ordinary twisting
by $\tx(K)$.
\item For $L/K$ finite tame there is a transitive surjection
$i_{L/K}\colon\Endo(L)\to\Endo(K)$. The elements over $\Theta$ are
its $L/K$-lifts. They are indexed by the field factors of
$L\otimes_K R$, with the two structure maps understood. The factor
is a parameter field for the corresponding lift. When $L/K$ is
Galois, the lifts form a single Galois orbit.
\end{enumerate}
\end{proposition*}
\begin{proof}
For (i) and a nonzero stratum the self-twist formula is
\cite[(6.2.5)]{BK}. The existence assertion and invariance
under tame twists follow from the classification relative to
a fixed simple character \cite[\S4.1]{Effective}. Indeed a tame
character is trivial on the determinant of the pro-$p$ group
of the simple character.
For the null character $R=K$ and the compact type is an inflated
finite cuspidal. The extra generator in the extended type is a scalar
uniformizer of determinant valuation $n$. An unramified character
of prime value $z$ preserves the extension exactly when $z^n=1$,
giving the same formula. Every positive multiplicity occurs by
the existence of finite cuspidals. At multiplicity one the choices
are exactly the characters trivial on principal units. The null
character transfers to the null character under every tame extension.

For (ii) apply \cite[\S4.2]{Effective} with tame parameter field $K$.
For (iii) apply the
simple-character lifting results of \cite[Th.~7.10, Cor.~9.13,
\S11.2]{TameI} and \cite[\S\S2.3--2.4]{Effective}.
\end{proof}
All three statements concern representations of general linear groups
and simple characters. In particular $i_{L/K}$ is defined independently
of any map on Weil representations.

\begin{lemma}\label{type:lift}
Let $L/K$ be a finite tame Galois extension.
A totally wild class over $K$ has exactly one lift to $L$, totally
wild of the same degree. Conversely a $\Gal(L/K)$-fixed totally wild
class over $L$ descends to a totally wild class over $K$ of the same
degree. More generally, if $L$ contains a normal closure of the tame
parameter field $E/K$ of $\Theta$, the lifts of $\Theta$ are indexed
equivariantly by $\Hom_K(E,L)$ and have degree $d_\wild(\Theta)$.
\end{lemma}
\begin{proof}
Write $R$ for a parameter field. If $E$ embeds in $L$ and $L/K$
is Galois, then
\[
 L\otimes_K R\simeq
   \prod_{\iota\in\Hom_K(E,L)} L\otimes_{E,\iota}R .
\]
Each term is a field of degree $[R:E]$ over $L$. In a compositum
the first $[R:E]$ powers, starting at zero, of a uniformizer of $R$
have distinct valuations modulo the value group of $L$, since
$e(L/\iota(E))$ is prime to $[R:E]$. Thus the multiplication map
on the tensor factor is injective, even for inseparable $R/E$. This proves the
general assertion and the first assertion.

For the converse, put $\Theta=i_{L/K}\Psi$ for the given lift $\Psi$.
Since $\Psi$ is fixed, the tensor product has only one field factor.
The image of $E$ in that factor generates over $L$ a tame extension
inside a totally wild parameter field, and so lies in $L$. Thus $E$
embeds in $L$ and the general assertion gives $[E:K]=1$.
\end{proof}

\subsection{The invariant wild representations}
For a finite tame extension $K/F$ put
\[
 \begin{aligned}
 \mathcal W_k(K)&=\{\alpha\in\widehat P_F:
              W_K\text{ fixes }\alpha,\ \dim\alpha\in S_k\},\\
 \mathcal T_k(K)&=\{\Psi\in\Endo(K):
            \Psi\text{ totally wild},\ \deg\Psi\in S_k\}.
 \end{aligned}
\]
An element of the first set extends to $W_K$ by Lemma~\ref{w:extend}
applied over $K$.

\begin{proposition}\label{type:onefield}
Under \textup{PP1--PP2} the formula
\begin{equation}\label{type:one}
              \calD_K(\alpha)=\vartheta(C_K(\rho)),
                  \qquad \rho|_{P_F}\simeq\alpha,
\end{equation}
defines a degree-preserving bijection
$\calD_K\colon\mathcal W_k(K)\to\mathcal T_k(K)$.
It commutes with field isomorphisms. Furthermore $C_K$ restricts to a
bijection between the extensions of $\alpha$ and
$\A_d(K;\calD_K(\alpha))$, where $d=\dim\alpha$.
\end{proposition}
\begin{proof}
A supercuspidal representation of rank $d\in S_k$ has $t(\pi)=1$
precisely when $e_{\vartheta(\pi)}=d$. Since $\deg\vartheta(\pi)$
divides $d$, the class then has degree $d$, residue degree one and
ramification index a power of $p$. Its tame parameter field is $K$.
The converse follows from \eqref{type:torsion}. By PP1 and PP2 the
orders $t(\rho)$ and $t(C_K(\rho))$ coincide. Proposition~\ref{w:torsion}
therefore identifies the two loci of total wildness.

Two choices in \eqref{type:one} differ by a tame twist. Thus the class
is independent of the extension. Since the two fibers are principal
homogeneous spaces for $\tx(K)$, the equivariant map between them is
a bijection. In particular two wild representations giving the same
class have extensions differing by a tame twist, so their restrictions
to $P_F$ coincide. Conversely choose any member of $\A_d(K;\Psi)$ for
$\Psi\in\mathcal T_k(K)$ of degree $d$. Its inverse image by PP1 is
totally wild by the criterion just proved. Its restriction gives the
desired inverse image of $\Psi$. Equivariance follows from PP2.
\end{proof}

For $L/K$ tame Galois the two maps
\begin{equation}\label{type:two}
 \mathcal W_k(K)\longrightarrow\mathcal T_k(K),\qquad
 \alpha\longmapsto\calD_K(\alpha),\qquad
 \alpha\longmapsto i_{L/K}\calD_L(\alpha)
\end{equation}
are bijections. For the second, take $\Gal(L/K)$-fixed points of
Proposition~\ref{type:onefield} over $L$ and apply Lemma~\ref{type:lift}.
Their equality is exactly \eqref{eq:tl}. Equivariance alone proves
the two bijectivity assertions but leaves a permutation of the set
$\mathcal T_k(K)$. Measuring this permutation is the first use we
make of the equal-degree tests in PP3.

\section{Conductors and descent from one field}\label{sec:swan}

We compute the normalized Swan conductor of a pair by descending
the two classes from one tame Galois extension. The key point is
to average over \emph{independent} lifts even on the diagonal.
The conductor matrix then recovers distances on the bounded sets
of classes used in \S\S\ref{sec:boundedtame} and \ref{sec:supply}.
We use the formula proved in Appendix~\ref{cond:sec}.

\subsection{The correction on an inertial orbit}
For $\pi\in\A_n(F)$, $\pi'\in\A_r(F)$ put
\[
 u(\pi,\pi')=\#\{\chi\in\ux(F):\pi\chi\simeq\pi'\},\qquad
 \operatorname{sw}(\pi^\vee\times\pi')
      =a(\pi^\vee\times\pi')-nr+u(\pi,\pi').
\]
Here $a$ is the Rankin--Selberg conductor exponent, independent of
the choice of additive character. The correction is zero off the
unramified twist orbit and equals $t(\pi)$ on that orbit. In
particular, it must be retained on the diagonal. Equivalently it is
the degree of the inverse Euler polynomial in $q_F^{-s}$, by the
supercuspidal factor formula of \cite[\S8]{JPSS}, proved in
the required generality in Lemma~\ref{pair:poles}.

The symbol $\mathbb A_F$ denotes the ultrametric on endo-classes
defined by agreement of simple characters after truncation.
The structure function $\Phi_\Theta$ in this formula is attached
to the class on the general linear group. No ramification comparison
with a Weil parameter enters its definition.

\begin{proposition*}[Normalized conductor]
For $\Theta=\vartheta(\pi)$ and $\Upsilon=\vartheta(\pi')$,
\begin{equation}\label{swan:law}
 s_F(\Theta,\Upsilon)
 :=\frac{\operatorname{sw}(\pi^\vee\times\pi')}{nr}
  =\Phi_\Theta(\mathbb A_F(\Theta,\Upsilon)).
\end{equation}
\end{proposition*}
\begin{proof}
This is the form of the conductor formula
\cite[Th.~6.5]{BHK}, \cite[(5.4.1)]{Ramification}
proved in Appendix~\ref{cond:sec}. The proof there includes
the Euler correction and avoids the Plancherel comparison
cited in \cite[\S5.1]{BHK}.
\end{proof}

At a positive real $t$ outside the finitely many critical values for
$\Theta$, let $D_\Theta(t)$ be the degree of the right approximation
at $t$. In a realizing simple stratum one uses the first approximation
at the next critical value strictly above $t$, retaining the original
element below the first break and using zero beyond the last. This
is the degree function of \cite[\S4.3]{Ramification}. The zero class
has degree function one.

\begin{lemma*}[Degrees in a truncation ball]
The function $\Phi_\Theta$ is continuous
and piecewise linear, with derivative $1/D_\Theta(t)$ off the
breaks, and equals $t$ eventually. At noncritical levels the
truncated class can be realized by a class $\Xi$ of degree
$D_\Theta(t)$ in the closed $t$-ball of $\Theta$. There is no
further drop for $\Xi$ up to $t$. The common truncated degree in
this ball divides the degree of every member.
\end{lemma*}
\begin{proof}
The assertions about the slopes and the common truncation are the
local approximation and intertwining properties of
\cite[\S\S4.2--4.4, 5.1]{Ramification}. For the divisibility, one
may realize a member on its parameter field, at multiplicity one.
The approximation field acts on this space, so its degree divides
the dimension. The approximation itself gives a class of the
smaller degree by extending the truncated simple character and
transferring to a space of multiplicity one.
\end{proof}

\begin{lemma}\label{swan:int}
For every pair of classes one has
\[
 s_F(\Theta,\Upsilon)=
 \int_0^\infty\left(1-
       \frac{\mathbf1_{\mathbb A_F(\Theta,\Upsilon)\le t}}{D_\Theta(t)}
             \right)\,\mathrm dt .
\]
\end{lemma}
\begin{proof}
Let $a=\mathbb A_F(\Theta,\Upsilon)$ and take $b>a$ beyond all
breaks, so that $\Phi_\Theta(b)=b$. The integral is
$b-\int_a^b\Phi_\Theta'(t)\,\mathrm dt=\Phi_\Theta(a)$.
\end{proof}

\subsection{Counting lifts at one level}

Let $L/F$ be finite tame Galois, of ramification index $c$.
For each class $\Theta$, let $\Theta_L$ denote a uniformly chosen
$L/F$-lift. In a pair, the choices of lifts are independent, even
if the two classes coincide. Below, expectations are simply
averages over finite sets.

\begin{proposition}\label{swan:average}
For all $\Theta,\Upsilon\in\Endo(F)$,
\[
          \mathbf E\,s_L(\Theta_L,\Upsilon_L)
                     =c\,s_F(\Theta,\Upsilon).
\]
\end{proposition}
\begin{proof}
It suffices to compare integrands for $t>0$ outside the critical
values for the two classes and the rescaled critical values for their
lifts. At such a $t$ let
$\Xi$ be an approximation to $\Theta$ as above with parameter field $R$ of degree
$D=D_\Theta(t)$. Let $h$ be the number of field factors $R_i$ of
$L\otimes_F R$. They form a transitive Galois set, each of degree
$D/h$ over $L$.

The lifts $\Xi_i$ have right degree $D/h$ at $ct$ and lie in
distinct closed balls of radius $ct$. Here the level in the lift
matters. For a nonzero approximation put
$a=\lfloor e(R/F)t\rfloor$ and $b_i=e(R_i/R)$. The level in $R_i$ is
\[
   \lfloor e(R_i/L)ct\rfloor=\lfloor b_i e(R/F)t\rfloor
                         \in[ab_i,(a+1)b_i-1].
\]
The simple-pair lifting theorem \cite[(3.5)]{TameI} preserves
simplicity and separates the factors at the upper endpoint.
Intertwining at the displayed level would persist on restriction
to that endpoint. The passage to the characters is
\cite[(9.13)(ii) and the following paragraph]{TameI}, applied to
the truncations. This also shows that no degree has been lost at
the indicated level. For the zero approximation there is a single
ball of degree one.

The minimum-distance formula \cite[\S5.5]{Ramification} says that
for any fixed lift of one class the minimum distance to a lift of
a second class equals $c$ times the original distance. Consequently
each lift of $\Theta$ lies in precisely one of the $h$ balls. Its
right degree there is $D/h$. If
$\mathbb A_F(\Theta,\Upsilon)\le t$, the ultrametric inequality
gives the same conclusion for $\Upsilon$. By transitivity, each of
the two choices induces the uniform distribution on the $h$ balls.
The probability of meeting is $1/h$. If
$\mathbb A_F(\Theta,\Upsilon)>t$, the minimum-distance formula
excludes a meeting. Hence
\[
 \mathbf E\!\left[
 \frac{\mathbf1_{\mathbb A_L(\Theta_L,\Upsilon_L)\le ct}}
      {D_{\Theta_L}(ct)}\right]
 =\frac{\mathbf1_{\mathbb A_F(\Theta,\Upsilon)\le t}}{D_\Theta(t)}.
\]
Indeed in the first case the factor $1/h$ cancels the $h$ in
$1/(D/h)$. Integrate using Lemma~\ref{swan:int} and the change of
variable $t\mapsto ct$.
\end{proof}

In a self-pair, choosing the same lift twice would instead give
$h/D$ at a level where the truncation has $h$ lifts. This is why
the diagonal terms in the ground conductor matrix require
off-diagonal terms as well as diagonal terms over $L$.

\subsection{An assignment made over the splitting field}
We work with a set of irreducible Weil representations $X$ over
$F$ whose wild constituents have dimension in $S_k$. Let $L/F$ be
finite tame Galois and suppose $W_L$ fixes all these constituents.
For a finite list it suffices to take the compositum of the normal
closures of their stabilizer fields. Put
\begin{equation}\label{swan:assign}
              \Theta_L[X]=i_{L/F}\calD_L(\alpha),
                    \qquad\alpha\in\mathcal O_F(X).
\end{equation}
Here the subscript on $\Theta_L[X]$ records the field used for
the assignment. The class itself is over $F$. Independence of
$\alpha$ follows from equivariance over $L$ and Galois transitivity.
We have yet to compare assignments made over different fields.

\begin{theorem}\label{swan:onefield}
Under \textup{PP1--PP3} over $L$, for any $X,Y$ as above,
\begin{equation}\label{swan:identity}
 s_F(\Theta_L[X],\Theta_L[Y])
        =\frac{\Sw_F(X^\vee\otimes Y)}{\dim X\dim Y}.
\end{equation}
\end{theorem}

The theorem involves the supplied maps over $L$ only. No
identification of $\Theta_L[X]$ with the class of a representation
over $F$ given by a supplied map is required.

\begin{proof}
For $\alpha\in\mathcal O_F(X)$ choose an extension $\rho_\alpha$
to $W_L$, and similarly $\rho_\beta$ for $\beta\in\mathcal O_F(Y)$.
The Galois orbit of $\calD_L(\alpha)$ comprises all lifts of
$\Theta_L[X]$, each with the same weight, by
Proposition~\ref{type:onefield}. The analogous statement holds
for $Y$. By PP2 and PP3,
\[
 s_L(\calD_L(\alpha),\calD_L(\beta))=
 \frac{\Sw_L(\rho_\alpha^\vee\otimes\rho_\beta)}
      {\dim\alpha\dim\beta}.
\]
Indeed equality of the $\varepsilon$-factors identifies the conductor
exponents and equality of the $L$-factors identifies the correction
$u$ with the dimension of inertia invariants. This uses the full pair
hypothesis when the two dimensions agree.

For any Weil representation $V$, one has
$\Sw_L(V|_{W_L})=c\Sw_F(V)$. We may first pass to $V^{\rm ss}$.
Both Swan sums are unchanged, since the restrictions of a composition
series split on finite inertia. Frobenius on $V$ need not be
semisimple. On each irreducible constituent remove an unramified
twist as in \S\ref{ar:pair} and take a finite Galois quotient
through which the resulting representation factors and whose field
contains $L$. In lower
numbering the positive ramification groups for the subgroup fixing
$L$ are the same as for $F$, since these groups are contained in
wild inertia. The order of the inertia group in the denominator of
the Swan sum is divided by $c$. Each unramified twist acts trivially
on the groups in the sum.

The normalized restriction $X|_{P_F}/\dim X$, viewed as a rational
linear combination of representations, is the uniform average of
$\alpha/\dim\alpha$ over $\mathcal O_F(X)$. Swan conductors depend
only on the representation of wild inertia and are additive there.
Taking the two independent averages thus gives
\[
 \mathbf E_{\alpha,\beta}
 \frac{\Sw_L(\rho_\alpha^\vee\otimes\rho_\beta)}
      {\dim\alpha\dim\beta}
 = c\,\frac{\Sw_F(X^\vee\otimes Y)}{\dim X\dim Y}.
\]
The left side is $c\,s_F(\Theta_L[X],\Theta_L[Y])$ by
Proposition~\ref{swan:average}. This proves the identity.
\end{proof}

\subsection{Reconstructing distance from the conductor matrix}
Suppose now that the representations under consideration are supplied
over $F$ as well. We call the label obtained by descent the
\emph{assigned class}, and the endo-class of the supplied image
the \emph{actual class}. In this order the two labels are
\[
              \Theta(X)=\Theta_L[X],\qquad
              \Lambda(X)=\vartheta(C_F(X)).
\]
By \eqref{swan:identity} and PP3 over $F$ the two matrices of $s_F$
are identical. The following observation extracts more than equality
of conductors from this assertion.

\begin{proposition}\label{swan:metric}
Suppose that the two labelings run through the same collection
$\mathcal B$ of classes, that the least rank at which each class
occurs in either labeling is its degree, and that for each
$\Theta\in\mathcal B$ a representative of every right approximation
of minimal degree may be taken in $\mathcal B$. Then
$\Theta(X)\mapsto\Lambda(X)$ is a well-defined permutation of
$\mathcal B$ preserving degrees and distances.
\end{proposition}
\begin{proof}
Strict increase of $\Phi_\Theta$ gives
\[
 \Theta=\Upsilon\quad\Longleftrightarrow\quad
 s_F(\Theta,\Upsilon)=s_F(\Theta,\Theta).
\]
Thus equality of the two matrices identifies exactly the fibers of
the two labelings. Minimum ranks give preservation of degree.
For $a=s_F(\Theta,\Theta)$ and $z\geq a$ put
\[
 m_\Theta(z)=
    \min\{\deg\Xi:\Xi\in\mathcal B,\ s_F(\Theta,\Xi)\leq z\}.
\]
At a noncritical $t$, the condition in the minimum with
$z=\Phi_\Theta(t)$ describes the closed $t$-ball. Its minimum degree
is $D_\Theta(t)$ by the divisibility and realization properties of
the approximation. Consequently
\[
 \mathbb A_F(\Theta,\Upsilon)=
       \int_a^{s_F(\Theta,\Upsilon)}m_\Theta(z)\,\mathrm dz .
\]
Indeed the substitution $z=\Phi_\Theta(t)$ cancels
$D_\Theta(t)$ with $1/D_\Theta(t)$ on each linear interval. All
quantities on the right are determined by the matrix and degrees.
\end{proof}

\begin{corollary}\label{swan:bounded}
Let $L/F$ be the unramified extension of degree $p^k$. On all
irreducible Weil representations $X$ of degree in $S_k$, the
labelings $\Theta_L[X]$ and $\vartheta(C_F(X))$ determine a
permutation of all endo-classes of degrees in $S_k$ preserving
$\deg\Theta$, $e_\Theta$, $f_\Theta$ and $\mathbb A_F$.
\end{corollary}
\begin{proof}
For $X$ in this range its stabilizer field $E$ is unramified of
degree dividing $p^k$ by Theorem~\ref{w:ind}. Conversely, the tame
parameter field of every class of degree in $S_k$ is unramified
of degree dividing $p^k$. Both kinds of fields lie in $L$.
The bijection $\calD_L$ preserves stabilizers under $\Gal(L/F)$,
so an orbit of size $f$ and constituent degree $d$ gives precisely
$f$ totally wild lifts of degree $d$. The descended class has
degree $fd$ and residue degree $f$, by Lemma~\ref{type:lift}.
The inverse construction chooses one lift, applies $\calD_L^{-1}$
and then takes the orbit. The minimum rank of that orbit is $fd$ by
Theorem~\ref{w:ind} with $m=1$. For $\Lambda$ the corresponding
assertions follow from PP1 and the type classification. Right
approximation degrees divide the original degree and so remain
in $S_k$. Proposition~\ref{swan:metric} applies.
Finally at the minimum rank $t(X)=f$ and
$t(C_F(X))=f_{\Lambda(X)}$ by \eqref{type:torsion}. These numbers
agree by PP2, giving the remaining assertions.
\end{proof}

\begin{corollary}\label{swan:small}
Let $P/F$ be unramified of degree $p$, let $h$ be a power of $p$,
and assume $ph\leq p^k$. On the list
\begin{equation}\label{swan:small-list}
  \dim X\in S_k,\qquad t(X)\in\{1,p\},\qquad
                    \dim X/t(X)\leq h
\end{equation}
use $P$ as the single splitting field. The labels
$\Theta_P[X]$ and $\vartheta(C_F(X))$ determine a permutation of
the classes of degree in $S_k$ with $f_\Theta\in\{1,p\}$ and
$e_\Theta\leq h$. It preserves $e_\Theta,f_\Theta$ and
$\mathbb A_F$. This assertion uses only the two fields $F,P$ and
ranks through $ph$.
\end{corollary}
\begin{proof}
The stabilizer field is unramified and its degree divides $t(X)$
by Proposition~\ref{w:torsion}. Thus it is $F$ or $P$. In the first
case the multiplicity is $1$ or $p$, and in the second it is $1$.
The $P$-assignment gives, respectively, one invariant class or an
orbit of $p$ distinct classes. In either case their common degree
is $\dim X/t(X)$. By Lemma~\ref{type:lift} the descent has that
ramification index, and residue degree equal to the orbit size.
Conversely, every indicated class is obtained at its minimum rank
by applying $\calD_P^{-1}$ to a lift and taking multiplicity one
over the stabilizer. On the automorphic list the conditions agree
by \eqref{type:torsion} and PP2. Again each class occurs at its
minimum rank.

For completeness, take the lattice chain of fractional ideals of
a parameter field $R$ of $\Theta$ on a single $R$-line. Its period
over $F$ is $e_\Theta$ and each successive quotient has dimension
$f_\Theta$ over $k_F$. The multiplicative group of a field $R_0$
of approximation normalizes this chain. Its uniformizer shifts
the chain by $e_\Theta/e(R_0/F)$, an integer, since units act
with shift zero. Each successive quotient is a vector space over
the residue field of $R_0$, so $f(R_0/F)$ divides $f_\Theta$.
Thus the required approximations lie in the same list.
Proposition~\ref{swan:metric} now applies. The assertion about the
two degrees follows by comparing $t$ at minimum rank.
\end{proof}

We shall also use the restriction to totally wild classes alone.
In any prime-power range this is exactly the list $t(X)=1$.
For this list $W_F$ itself fixes each wild constituent. Thus any
finite tame Galois extension can be used as the splitting field,
and the same proof gives an isometry on this list without requiring
an input in the next prime-power degree.

The equality of conductor matrices does not by itself say that this
permutation is the identity. It determines the possible first level of
a discrepancy. Detecting the discrepancy requires the variation of
local constants.

\clearpage
\part{Compatibility with tame lifting}

\section{Polynomial coordinates and aligned simple characters}\label{align:sec}

We construct polynomial coordinates in which a change of simple
character has an explicit trace formula on a common strict half
group. This is the alignment used to compute local constants in
\S\ref{vp:sec}. The construction also treats repeated field lines
with different lattice shifts and identifies the first polynomial
difference between two classes. We use that difference to separate
classes in \S\ref{sec:boundedtame}. Equality of the characters at
the full index alone would leave the values at the half index
undetermined.

\subsection{Filtrations and the split recursion}\label{align:filt}

\begin{definition*}
A \emph{field line}, or \emph{full line}, for $K=F[\beta]$ is the
$F$-space $K$ with its chain of fractional ideals and the operator
$x\mapsto\beta x$. A \emph{repeated line} is a direct sum of copies
of this space with the corresponding chains and operators.
\end{definition*}

In calculations with filtrations, $\nu$ extends the valuation of
the ground field without rescaling. Throughout this section
$\psi_F$ has conductor one, i.e., it is trivial on $\mathfrak p_F$
and nontrivial on $\mathcal O_F$. Thus $n_F(\psi_F)=-1$ in the
convention of Lemma~\ref{ar:ind}.

On spaces with split rational norms, $\nu(u)$ denotes the minimum
shift of a nonzero linear map. Set $\nu(0)=+\infty$ and
\[
 \mathfrak a_t=\{u:\nu(u)\ge t\},\qquad
 \mathfrak a_{t+}=\{u:\nu(u)>t\}.
\]
The source and target may differ. A strict cut on an intersection
is taken in the ambient norm, so repeating the lattice sequence
does not change it.

\begin{definition*}[Symbols]
For a filtered space $V$ the symbol of $u\in V_{\ge a}$ in degree $a$
is its class $\operatorname{in}_a(u)$ in
$\operatorname{gr}_a V=V_{\ge a}/V_{>a}$. The initial form of a
nonzero $u$ is $\operatorname{in}_{\nu(u)}(u)$. We write
$\operatorname{gr}V$ for the direct sum over all degrees.
\end{definition*}

On a field every nonzero homogeneous element is invertible in the
graded ring, by taking the initial form of the inverse. Matrix traces
are taken over the current ground field.

\begin{lemma*}[The trace character]
For $z\ge0$ and $\nu(D)\ge-z$, the formula
\[
 \psi_D(1+u)=\psi_F(\operatorname{tr}(Du))
\]
defines a character of $1+\mathfrak a_{z/2+}$.
\end{lemma*}
\begin{proof}
For $u,v\in\mathfrak a_{z/2+}$ we have
$\nu(Duv)\ge\nu(D)+\nu(u)+\nu(v)>0$. Thus every diagonal entry
of $Duv$ in a splitting basis lies in $\mathfrak p_F$ and the
cross term has trivial character.
\end{proof}

Let $E=F[\beta]$ act on a sum $V$ of shifted copies of $E$.
Write $B=\operatorname{End}_E(V)$, $\mathfrak b_t=B\cap\mathfrak a_t$.
The \emph{critical depth} $Q_\beta$ is the negative of the critical
exponent on the fractional ideal chain of $E$, divided by its period
over $F$. Put $Q_\beta=+\infty$ for a scalar.

\begin{lemma*}[Critical depth under repetition]
For nonscalar $\beta$ the critical depth on $V$ is $Q_\beta$.
For every real $t$,
\begin{equation}\label{align:crit}
 [\beta,u]\in\mathfrak a_t
       \quad\Longrightarrow\quad
 u\in B+\mathfrak a_{t+Q_\beta}
\end{equation}
\end{lemma*}
\begin{proof}
We use the critical exponent test
\cite[(1.4.3)--(1.4.6), (1.4.13)(ii)]{BK} and its period scaling
\cite[pp.~30--31, (1.4)]{BSS}. Let $a_i$ be the shifts.
For an entry from line $i$ to line
$j$ we first remove $a_j-a_i$ from the commutator bound, obtaining
$t'=t-a_j+a_i$. If the entry has unshifted degree
$s<t'+Q_\beta$, we multiply on the left by an element of $E$ of
valuation $-s$. Such an element exists because $s$ was computed
on the fractional ideal chain. The scaled entry has degree zero
and commutator of degree strictly greater than $-Q_\beta$.
By the critical test its initial map is multiplication by a
residue element. We subtract a lift, undo the scaling and repeat.
The unshifted degrees increase in the discrete value group of $E$.
Restoring the shifts proves \eqref{align:crit}. In particular the
critical exponent test holds on the sum at the claimed depth.
A diagonal entry realizing the critical exponent on one line shows
that the bound is sharp.
\end{proof}

For a simple coefficient $\beta$ and $s>0$ put
\[
 \mathfrak h_\beta(s)=\mathfrak H(\beta)\cap\mathfrak a_s,
 \qquad H_\beta^s=1+\mathfrak h_\beta(s).
\]
On a chain of period $r$ the strict cut $H_\beta^{s+}$ has
ordinary index $1+\lfloor rs\rfloor$. The \emph{strict half group}
at $z$ is $H_\beta^{z/2+}$. For scalar $\beta$ the lattice is
$\mathfrak a_s$ and the character factors through the determinant.

\begin{lemma*}[Split recursion]
Let $Q=Q_\beta<\infty$ and let $\gamma$ be the preceding simple
approximation, with $Q_\gamma>Q$ and $\nu(\beta-\gamma)\ge-Q$.
For compatible simple characters and every $s>0$,
\begin{equation}\label{align:rec}
 \begin{split}
 \mathfrak h_\beta(s)&=
   (\mathfrak b_0+\mathfrak h_\gamma(Q/2+))\cap\mathfrak a_s,\\
 \theta_\beta\big|_{H_\gamma^{Q/2+}}&=
             \theta_\gamma\,\psi_{\beta-\gamma}.
 \end{split}
\end{equation}
On positive centralizer units $\theta_\beta$ factors through $\det_E$.
\end{lemma*}
\begin{proof}
On a strict chain these are the defining sequence
\cite[(2.4.2)(i)--(vi)]{BK}, the lattice identities
\cite[(3.1.7)--(3.1.8), (3.1.14)--(3.1.15)]{BK} and the
character rules \cite[(3.2.1)--(3.2.3), (3.3.20)--(3.3.21)]{BK},
with the indices divided by the period. For a minimal stratum
one may take $\gamma=0$. In extending the character one chooses
the field character to agree on the intersection and requires
invariance under centralizer norm translations, that is, bijections
shifting every valuation by the same constant.

For a lattice sequence, clear the denominators of the shifts.
Adjoin shifted copies until there is a jump at each index, and
repeat the defining sequence of a single line on this enlarged
space. The preceding lemma preserves the critical depths, and
the approximation inequalities hold entrywise. Both the centralizer
terms and the cut lattices split by entries, so their sums and
intersections restrict to the required lattices on the original
summand. The restriction of the character is the transfer by
\cite[\S2, Th.~2.17]{SS4}. This proves both identities on $V$.
\end{proof}

\begin{lemma*}[Restriction to the summands]
For an $E$-stable decomposition into shifted summands, the
intersections of $H^j$ and $J^j$ with a diagonal block are the
corresponding groups on that block. The simple character restricts
to its transfer there and is trivial on the intersections with the
upper and lower unipotent radicals.
\end{lemma*}
\begin{proof}
After clearing denominators the summands have lattice sequences
with the same period, possibly with repetitions. The assertion is
\cite[\S2.3 and Th.~2.17(i),(ii)]{SS4} for those sequences.
\end{proof}

\subsection{Commutators below a critical depth}

The following calculations allow a change of basis which need not
commute with a defining coefficient. In this subsection we put
$Q=Q_\beta$.

\begin{lemma}\label{align:membership}
Suppose $0<z\le Q$, $s>z/2$ and
$u\in\mathfrak a_s$ with $[\beta,u]\in\mathfrak a_{s-z}$.
Then $u\in\mathfrak h_\beta(s)$.
\end{lemma}
\begin{proof}
For a scalar the defining lattice is the full norm lattice. Otherwise we subtract a term
in $\mathfrak b_s$ by \eqref{align:crit}. The remainder $v$ has
degree at least $s'=s+Q-z>Q/2$, and
$[\gamma,v]$ has degree at least $s-z=s'-Q$. The induction
hypothesis at the preceding approximation, with $z$ replaced by
$Q$, puts $v$ in the lattice required by \eqref{align:rec}.
\end{proof}

For invertible maps we write $(g,h)=ghg^{-1}h^{-1}$. Lie brackets
will denote additive commutators.

\begin{lemma}\label{align:comm}
Let $0<z\le Q$, $u\in\mathfrak a_b$, $v\in\mathfrak a_c$,
with $b,c>0$, and assume
\[
 \nu([\beta,u])\ge b-z,\qquad \nu([\beta,v])\ge c-z,
 \qquad b+c>z/2,\qquad b+2c>z .
\]
Then $(1+u,1+v)\in H_\beta^{b+c}$ and
\begin{equation}\label{align:commformula}
 \theta_\beta((1+u,1+v))=
 \psi_F\left(\operatorname{tr}\big(
             ((1+u)^{-1}\beta(1+u)-\beta)v\big)\right).
\end{equation}
\end{lemma}
\begin{proof}
The increment of the commutator is
$[u,v](1+u)^{-1}(1+v)^{-1}$. It has degree at least $b+c$ and
its commutator with $\beta$ has degree at least $b+c-z$ by the
product rule. Lemma~\ref{align:membership} proves membership.

For a scalar both sides are one. Otherwise, by
\eqref{align:crit}, we factor $g=1+u=g_0g_1$, $h=1+v=h_0h_1$ with
$g_0,h_0$ centralizer units of respective increments in
$\mathfrak b_b,\mathfrak b_c$ and
\[
 \nu(g_1-1)\ge b+Q-z,\qquad \nu(h_1-1)\ge c+Q-z .
\]
The identities for the commutator of a product reduce its character
to the product of the values on $(g_1,h)$, $(g_0,h_0)$ and
$(g_0,h_1)$. Conjugations by $g_0,h_0$ preserve the character.
The middle value is one by the determinant rule.

For either remaining pair $(a,1+w)$ the lower bounds $b',c'$ for
the increments are $(b+Q-z,c)$ or $(b,c+Q-z)$. Their sum is
greater than $Q/2$ and $b'+2c'>Q$. Commutation with $\gamma$ has
bounds $b'-Q,c'-Q$, since $\nu(\beta-\gamma)\ge -Q$ and the
removed factors centralize $\beta$. The induction hypothesis at
$\gamma$ therefore applies to both pairs with parameter $Q$. To compute the extra character
in \eqref{align:rec}, put $D=\beta-\gamma$. We have
\[
       (a,1+w)-1=(awa^{-1}-w)(1+w)^{-1}.
\]
Inside the trace against $D$ we may remove the final inverse, at
cost of a term of degree at least $b'+2c'-Q>0$. Cyclicity gives
$\operatorname{tr}((a^{-1}Da-D)w)$. Thus the two exponents add
to the formula with $\beta$ in place of $\gamma$. It vanishes
for $(g_0,h_1)$, while $g_1^{-1}\beta g_1=g^{-1}\beta g$.
\end{proof}

\begin{proposition}[Change of coordinates]\label{align:conj}
Let $0<z<Q$ and let $g$ be a norm isometry with
$\nu([\beta,g])\ge-z$. Then $g$ normalizes $H_\beta^{z/2+}$ and
\begin{equation}\label{align:transport}
 \frac{\theta_\beta(g(1+v)g^{-1})}{\theta_\beta(1+v)}
  =\psi_F\bigl(\operatorname{tr}((g^{-1}\beta g-\beta)v)\bigr)
       \qquad (1+v\in H_\beta^{z/2+}).
\end{equation}
For a norm translation of shift $a$ the same holds with commutator
bound $a-z$.
\end{proposition}
\begin{proof}
The scalar case follows from the determinant. In the other cases,
\eqref{align:crit} gives $g=b_0(1+u)$ with $b_0$ a centralizer
translation of the same shift and $\nu(u)\ge Q-z$. Indeed the
centralizer approximation to $g$ has the same invertible initial
map. Removing $b_0$ leaves $\nu([\beta,u])\ge-z$.

The group in the assertion is generated by $1+\mathfrak b_{z/2+}$
and $H_\gamma^{Q/2+}$ by \eqref{align:rec}. Indeed for a
centralizer increment of degree $s>Q/2$ the commutator with
$\gamma$ has degree at least $s-Q$. Hence
$\mathfrak h_\beta(Q/2+)=\mathfrak h_\gamma(Q/2+)$ by
Lemma~\ref{align:membership}. The common deeper lattice is an ideal
of the strict lattice at $z$, so factoring off the centralizer
unit gives the assertion. For the first group
we use Lemma~\ref{align:comm} with parameter $Q$, $b=Q-z$ and
$c>z/2$. The resulting commutator has depth greater than $Q/2$.
For the second we use induction at $\gamma$ with parameter $z$,
since $\nu([\gamma,u])\ge-z$. The group at the deeper cut is
preserved by intersection with the norm filtration. The additional
linear factor in \eqref{align:rec} replaces $\gamma$ by $\beta$
in the exponent, by cyclicity. The same group inclusions for the
inverse give normalization. The right side of \eqref{align:transport}
is a character on the stated group, since products of two increments
have degree greater than $z$. The formulas therefore agree on the
whole group.
\end{proof}

\begin{corollary}[Opposite shears]\label{align:shears}
On two summands take copies $\gamma_A,\gamma_C$ of one
approximation $\gamma$ with $Q_\gamma>y>0$. Suppose
$A-\gamma_A,C-\gamma_C$ have degree at least $-y$ and the two
characters on the strict half groups at $y$ are respectively the
transfers of $\theta_\gamma$ multiplied by the corresponding linear
perturbations. For opposite maps $R,S$ of degree at least $b>0$,
assume
\[
 \nu(\gamma_A R-R\gamma_C),\ \nu(\gamma_C S-S\gamma_A)
                  \ge b-y,\qquad 2b>y/2,\quad 3b>y .
\]
Then the diagonal factors below belong to the strict groups, and
\[
 \frac{\theta_A(1-RS)}{\theta_C(1-SR)}
  =\psi_F\bigl(-\operatorname{tr}((AR-RC)S)\bigr).
\]
\end{corollary}
\begin{proof}
We apply Lemma~\ref{align:comm} on the direct sum to the upper shear
with entry $R$ followed by the lower shear with entry $S$. The
exponent is $\operatorname{tr}((\gamma_A R-R\gamma_C)S)$, since
the upper off-diagonal matrix times its commutator with the
block-diagonal approximation is zero. The lower diagonal block of
the group commutator is $1-SR$, the upper Schur complement is
$(1-RS)^{-1}$, and the off-diagonal blocks are $-RSR,SRS$.
Each diagonal increment satisfies Lemma~\ref{align:membership}
at $2b$. The triangular factors satisfy the same lemma at $3b$
by the product and inverse rules. They have trivial character by
direct-sum transfer. We invert the resulting diagonal value and add
the two perturbation traces. The additional terms are
$-\operatorname{tr}((A-\gamma_A)RS)$ and
$\operatorname{tr}((C-\gamma_C)SR)$, giving the claimed sign.
\end{proof}

\subsection{The powers norm and the last coefficient}\label{align:powersec}

Let $E=F[\gamma]$, $h=[E:F]$, $Z=P_\gamma$ the monic minimal
polynomial, and $\ell_\gamma$ the coefficient of $T^{h-1}$ in
the representative of degree below $h$. This functional is available
even when $E/F$ is inseparable. Its change of scale enters the
determinant calculation in Proposition~\ref{cmp:resultant}.
We set $b_\gamma=-\nu(\ell_\gamma)$.
For $0<y<Q_\gamma$ we define
\begin{equation}\label{align:weight}
  w=b_\gamma-y,\qquad
  \nu_w\left(\sum_{i\ge0} f_i Z^i\right)
     =\min_i\bigl(\nu(f_i(\gamma))+iw\bigr),\qquad \deg f_i<h .
\end{equation}
Below, the letter $Z$ in an initial polynomial denotes its symbol
of weight $w$.

\begin{lemma}\label{align:carry}
The filtration \eqref{align:weight} is multiplicative. Its associated
graded algebra is $(\operatorname{gr}E)[Z]$ with $\deg Z=w$.
\end{lemma}
\begin{proof}
For $\deg f,\deg g<h$ we write $fg=qZ+r$ with $\deg r<h$.
For $h=1$ the quotient is zero. For $h>1$, we fix $f$ and put
$U_f(g(\gamma))=q(\gamma)$. Division of $Tg$ by $Z$ has quotient
$\ell_\gamma(g(\gamma))$. Comparing the two ways of reducing
$Tfg$ gives
\[
 [\gamma,U_f]=f(\gamma)\otimes\ell_\gamma
          -1\otimes\ell_\gamma(f(\gamma)\,\cdot).
\]
This map has degree at least $\nu(f(\gamma))-b_\gamma$.
By \eqref{align:crit}, $U_f$ differs from multiplication by an
element of $E$ by a map of degree at least
$\nu(f(\gamma))-b_\gamma+Q_\gamma$. Since $U_f(1)=0$, the
multiplication itself satisfies the same bound. Hence
\[
   \nu(q(\gamma))+w\ \ge\
   \nu(f(\gamma))+\nu(g(\gamma))+Q_\gamma-y .
\]
This is strictly greater than the degree of the product of the
two nonzero coefficients. Thus carrying into the next block never
changes the initial product. The assertion follows from uniqueness
of monic division and the absence of zero divisors in the graded
polynomial algebra.
\end{proof}

\begin{lemma*}[Projection modulo commutators]
For $\kappa\in E^\times$ of valuation $-b_\gamma$, the map
\begin{equation}\label{align:projection}
 s_\gamma\bigl(u\otimes\ell_\gamma(t\,\cdot)\bigr)=\kappa ut
\end{equation}
is an $E$-bimodule surjection onto $E$ with kernel
$[\gamma,\operatorname{End}_F(E)]$. Entrywise it maps each
rectangular lattice of a given degree onto the corresponding
$E$-linear lattice.
\end{lemma*}
\begin{proof}
The pairing $(s,t)\mapsto\ell_\gamma(st)$ is perfect over $F$,
since $E$ is a field and the functional is nonzero. Thus the formula
defines a bimodule map even if $E/F$ is inseparable.
Since $\nu(\ell_\gamma(t\,\cdot))=\nu(t)-b_\gamma$, it preserves
degree on rank-one tensors. In a splitting basis and its dual a
map of degree at least $a$ is a sum of such tensors of degree at
least $a$. Conversely $u\mapsto\kappa^{-1}u\otimes\ell_\gamma$
is an isometric section on a single entry. The shifts change
source and target bounds by the same amount. Finally the bimodule
property kills commutators with $\gamma$, and equality of the
kernel with their image follows by dimension since the centralizer
of $\gamma$ on $E$ is $E$.
\end{proof}

\begin{proposition}[A full line over an approximation]\label{align:full}
Let $A$ act by multiplication on the field $K=F[A]$, of degree
$n=Nh$ over $F$. Suppose $K$ also carries a split action of $E$,
with its field valuation a sum of shifted norms for this action.
Assume
\[
             Q_A\ge y,\qquad Q_\gamma>y,\qquad
                       \nu(A-\gamma)\ge-y .
\]
Then on polynomials $g$ of degree below $n$,
\begin{equation}\label{align:powers}
 \nu(g(A))=\nu_w(g),\qquad
 b_A=-\nu(\ell_A)=Nw+y .
\end{equation}
The minimal polynomial $P_A$ has weight $Nw$. Its initial polynomial
is the monic relation over $\operatorname{gr}E$ of the symbol
$c=\operatorname{in}_w Z(A)$. This relation has degree $N$ and
$c$ generates $\operatorname{gr}K$ over $\operatorname{gr}E$.
\end{proposition}

We call $c$ the \emph{return} of $P_\gamma$ on the line of $A$
at this cut. For $N=1$ it may be zero.
\begin{proof}
For $u\ne0$ in $K$ we define $L_u:E\to K$ by
$L_u(f(\gamma))=f(A)u$ for $\deg f<h$. Direct multiplication gives
\[
       A L_u-L_u\gamma=Z(A)u\otimes\ell_\gamma .
\]
Here $\gamma$ on the domain denotes multiplication on $E$.
Under \eqref{align:projection}, only $(A-\gamma)L_u$
contributes on the left. On the right corestriction preserves the exact degree
of this last-column map. Therefore, writing $a=\nu(L_u)$, we obtain
\[
              \nu(Z(A)u)\ge a+w,\qquad
              \nu(\gamma L_u-L_u\gamma)\ge a-y .
\]
By \eqref{align:crit}, $L_u$ is $E$-linear up to degree
$a+Q_\gamma-y>a$. Evaluating at $1$ gives $a=\nu(u)$ and identifies
the initial map with multiplication by $u$ for the given $E$-action.
For scalar $\gamma$ this is immediate. It follows that the action of
$\operatorname{gr}E$ is through a graded subfield of
$\operatorname{gr}K$, the symbol of $f(\gamma)$ acting as that of
$f(A)$. The symbol of $s_\gamma(A-\gamma)$ in degree $-y$ is
multiplication by $\operatorname{in}(\kappa)c$. This follows by
replacing $L_u$ by its $E$-linear initial map in the corestriction
identity for each homogeneous $\bar u$.

Suppose the graded field generated by $c$ is proper. There is a
homogeneous degree-zero endomorphism of $\operatorname{gr}K$ linear
over this field but not over $\operatorname{gr}K$, for instance a
projection onto one member of a homogeneous basis. We lift it to an
$E$-linear map $D$ of degree zero using shifted bases. As its initial
map commutes with $c$, the corestriction of $[A,D]$ has degree
strictly greater than $-y$. We subtract the section of this corestriction
in \eqref{align:projection}. The remainder is $[\gamma,X]$ and has
degree at least $-y$. Subtracting a centralizer element from $X$
we may take $\nu(X)\ge Q_\gamma-y>0$. For scalar $\gamma$ we take
$X=0$. Then
\[
          [A,D-X]\in\mathfrak a_{-y+}.
\]
Since $Q_A\ge y$, \eqref{align:crit} makes the initial map of $D$
linear over $\operatorname{gr}K$, a contradiction.

Now $1,c,\ldots,c^{N-1}$ form a homogeneous basis. Indeed the graded
degree is $N$, since the graded dimension of a finite extension of
local fields is the product of ramification index and residue degree.
This basis proves the norm formula. In degree $n$ the leading
term $Z^N$ of $P_A$ has weight $Nw$. A smaller weight of the other
terms would contradict their independence upon evaluation. Thus
the initial polynomial is the stated relation. The coefficient of
$T^{n-1}$ comes only from the last block and is its last coefficient
over $F$. Its degree as a functional is $-b_\gamma-(N-1)w$,
giving \eqref{align:powers}.

\emph{Comparison of coordinates.} Let
$u_i=Z(A)^i$ for $0\le i<N$. The two identifications from the
shifted sum of copies of $E$ to $K$ obtained on line $i$ by
\[
       f(\gamma)\longmapsto f(\gamma)u_i,\qquad
       f(\gamma)\longmapsto f(A)u_i
\]
are isometries with the same initial map. Here the first arrow uses
the given $E$-action. The change between these identifications has commutator with
$\gamma$ of degree at least $-y$ by the estimate on $L_{u_i}$.
Proposition~\ref{align:conj} therefore carries the perturbed character
$\theta_\gamma\psi_{A-\gamma}$ to the character with the conjugated
$A$ and the original block action of $\gamma$. In these coordinates
$A-\gamma$ is supported on the last columns of the blocks and still
has degree at least $-y$.
\end{proof}

\begin{corollary}\label{align:relation}
Let $L$ be the order of $w$ modulo the value group of $E$, and
suppose $N>1$. We write $v$ for a nonzero homogeneous element of
$\operatorname{gr}E$ of degree $Lw$. Then
\[
 L=e(K/F)/e(E/F),\qquad
 r=f(K/F)/f(E/F)=[k_E(c^L/v):k_E],\qquad N=Lr .
\]
The initial relation is $v^r m(Z^L/v)$, with $m$ the minimal
polynomial of $c^L/v$ over $k_E$.
\end{corollary}
\begin{proof}
The symbol $c$ is nonzero by Proposition~\ref{align:full}. Its
powers in the $L$ distinct value cosets must be independent.
A power of $c$ has degree in the value group of $E$ precisely
when its exponent is a multiple of $L$. Hence the degree-zero
part is generated over $k_E$ by $c^L/v$. This accounts for
all of the graded field by the same proposition. The displayed monic
relation has the required degree.
\end{proof}

\subsection{Constructing a field with prescribed symbol}

\begin{proposition}\label{align:companion}
Let $Q_\gamma>y>0$ and
\[
       P=Z^N+\sum_{i<N}g_i Z^i,\qquad
       \deg g_i<h,\qquad \nu_w(P)=Nw.
\]
Suppose its initial relation is irreducible in the graded sense,
that is, the graded quotient is a graded field. The case $N=1$
includes the relation $Z$. Then $F[T]/P$ is a field with norm
given by \eqref{align:weight} on the reduced representatives. For
multiplication $A$ by $T$ we have
\[
 \nu(A-\gamma)\ge-y,\qquad
 Q_A=
 \begin{cases}
 Q_\gamma & N=1,\\
 y & N>1 .
 \end{cases}
\]
In the first case the action on the original space $E$ is
$A=\gamma-g_0(\gamma)\otimes\ell_\gamma$ and
$\ell_A=\ell_\gamma$ in these coordinates.
\end{proposition}
\begin{proof}
We divide by the monic $P$, eliminating the highest power of $T$ in
the highest $Z$-block first. Equivalently, we subtract $fZ^{j-N}P$
to remove the block $fZ^j$, $j\ge N$. By
Lemma~\ref{align:carry} no smaller weight is introduced. Carries
from products of two reduced coefficients can return to block $j$
only with smaller ordinary degree and strictly larger weight. At
the initial weight the operation is exactly division by the initial
relation. Hence the associated graded of the quotient with its
reduced norm is the asserted graded field. Products of nonzero
initial forms cannot vanish. This proves multiplicativity of the
norm and the field assertion by finite dimensionality.

On each copy of $E$ the action differs from $\gamma$ only on the
last column, which sends the last coefficient into the next block
or into the reduction of $-\sum_{i<N}g_iZ^i$ at the final block.
Its degree is at least $w-b_\gamma=-y$. The corestricted symbol
is the companion of the initial relation multiplied by
$\operatorname{in}(\kappa)$, by \eqref{align:projection}.
For $N=1$ the initial actions of the two fields on the graded space
coincide. For every map of degree $s$ the difference between the
two commutators has degree at least $s-y>s-Q_\gamma$ when
$Q_\gamma$ is finite. The defining critical-exponent test thus
gives $Q_A=Q_\gamma$, including sharpness by a map attaining the
old critical bound. In dimension one both depths are infinite.

For $N>1$, let $D$ have degree $s$ and $[A,D]$ have degree greater
than $s-y$. Then $[\gamma,D]$ has degree at least $s-y$, so $D$
has $E$-linear initial map by \eqref{align:crit}. Replacing $D$ by
an $E$-linear lift of this map in $[A-\gamma,D]$ does not change
degree $s-y$ of that expression. Applying $s_\gamma$ to $[A,D]$
shows that the initial map commutes with the graded companion and hence is
linear over the whole graded field. Conversely the projection onto
the first block has commutator degree at least $-y$ and is not
field-linear on grades. This proves $Q_A=y$ by the definition
of the critical exponent.
\end{proof}

\begin{lemma*}[The last column]
For two monic polynomials as in Proposition~\ref{align:companion}
of the same degree $n=Nh$ with the same powers norm, their
companions satisfy
\begin{equation}\label{align:lastcol}
     A'-A=-(P'-P)\otimes\ell_A,\qquad
     \nu(A'-A)=\nu_w(P'-P)-(Nw+y).
\end{equation}
\end{lemma*}
\begin{proof}
In the common powers basis only the last column changes, by
the negative of the coefficient vector of $P'-P$. This proves
the first identity. The second follows from
$\nu(\ell_A)=-(Nw+y)$ in \eqref{align:powers} by computing the
degree of the rank-one map. In particular any symbol of degree
$b_\gamma-y$ can be prescribed by choosing a representative in
$E$ and writing it as a polynomial of degree below $h$. If that
degree is outside the value group, the only symbol is zero.
\end{proof}

\subsection{Continuation at the strict half index}\label{align:contsec}

\begin{definition*}[Alignment]
We call two full simple characters aligned at $z>0$ if their
coefficients $\beta,\beta'$ satisfy $\nu(\beta'-\beta)\ge-z$ in
the specified coordinates, their strict half groups at $z$ agree,
and on this group
\begin{equation}\label{align:strict}
          \theta_{\beta'}=\theta_\beta\psi_{\beta'-\beta}.
\end{equation}
At a change of degree the older character on the right is transferred
to the whole space first.
\end{definition*}

\begin{lemma}\label{align:equal}
Let $\beta,\beta'$ be simple coefficients on the same chain, with
$\nu(\beta'-\beta)\ge-z$ and $Q=Q_\beta>z>0$. Assume either
that $Q_{\beta'}=z$ with predecessor $\beta$, or that
$Q_{\beta'}=Q$ and the two fields have the same ramification index
and residue degree. Then the strict half groups agree. Given $\theta_\beta$,
one can choose a full character $\theta_{\beta'}$ satisfying
\eqref{align:strict}.
\end{lemma}
\begin{proof}
Suppose first that $Q_{\beta'}=z$ and $\beta$ is its predecessor.
For a centralizer element $x$ of $\beta'$ of degree $s>z/2$ we have
$\nu([\beta,x])\ge s-z$. Lemma~\ref{align:membership} and
\eqref{align:rec} give equality of the strict half groups. The
required restriction is the defining recursion. On one field line
the centralizer acts by the field itself. Its positive units meet
the prescribed group in a subgroup whose character extends to all
principal units. A field translation of degree $a$ has commutator
with $\beta$ of degree at least $a-z$. Proposition~\ref{align:conj}
therefore gives the invariance needed for the extension. On repeated
lines the corresponding determinant argument is given below.

When both are scalars the linear perturbation on the strict half group factors
through determinant, since $\det(1+u)$ equals
$1+\operatorname{tr}(u)$ modulo elements of degree $>z$ there.
We extend the resulting character on the field units. If the old level
is greater than $z$ this leaves the defining higher restriction
unchanged. Otherwise both characters on this group are the defining
linear characters.

It remains to treat the case where $Q_{\beta'}=Q$ is finite. We use the same
coarser approximation $\gamma$ at
$Q$, since $\nu(\beta'-\beta)>-Q$. On the common group
$H_\gamma^{Q/2+}$ the right side of \eqref{align:strict} already
has the recursion for $\beta'$. For a centralizer increment of
$\beta$ of degree $s>z/2$, its commutator with $\beta'$ has degree
at least $s-z$. Lemma~\ref{align:membership} puts it in the strict
group for $\beta'$. We interchange the two coefficients and apply
\eqref{align:rec} to obtain group equality.

We put $E=F[\beta]$, $E'=F[\beta']$. In both cases we must check
the determinant condition on the new centralizer. It is automatic
on a single $E'$-line.
To reduce to this case, we choose the projection $e$ onto one member
of a split $E'$-basis. Since $\nu([\beta,e])\ge-z$, there is by
\eqref{align:crit} an $E$-linear idempotent $e_0$ with
$\nu(e-e_0)\ge Q-z$ when $Q$ is finite. Indeed the centralizer approximation is
idempotent modulo this positive ideal, so idempotent lifting in
the complete order applies. The isometry
\[
             g=ee_0+(1-e)(1-e_0)
\]
carries $e_0$ to $e$ and satisfies $\nu([\beta,g])\ge-z$.
For scalar $\beta$ we take $e_0=e$ and $g=1$ directly.
The transported old action on the chosen $E'$-line lies within
degree $-z$ of $\beta'$, since $g\beta g^{-1}$ commutes with $e$
and differs from $\beta$ by a map of degree at least $-z$. This
line can consist of several old $E$-lines at a proper change.

We repeat this one action on the other shifted $E'$-lines. The
resulting action $\widetilde\beta$ is conjugate to $\beta$ by
an isometry. Indeed both $E$-norms have the same multiplicity of
each fractional shift modulo the value group of $E$, given by
the ground graded dimensions divided by $f(E/F)$. Matching two
adapted bases gives the required isometry. Since both actions differ from $\beta'$ by maps
of degree at least $-z$, this conjugator has commutator with
$\beta$ of degree at least $-z$. By \eqref{align:transport},
replacing the old character by its conjugate and the perturbation
by $\beta'-\widetilde\beta$ leaves the product character unchanged.

On the positive new centralizer at the strict cut, triangular
factorization now gives the determinant condition directly.
On the elementary off-diagonal factors both the old character and
the linear perturbation are trivial. On the diagonal we have the
same character of $E'$ on each line, by transfer and the matrix
trace. Multiplication of diagonal values gives its value on
$\det_{E'}$. To justify this factorization also on shifted lines,
the increments have degree $>z/2>0$, so each pivot inverse exists
by the geometric series and all elimination products retain the
strict bound.

More precisely let $U'$ be the positive new centralizer units
and $U'_{>z/2}$ their intersection with the prescribed strict
group. Its determinant image is
$\{a\in E'^\times:\nu(a-1)>z/2\}$. The inclusion follows from
the pivot calculation and equality from a single diagonal entry.
We extend the character of this image to $1+\mathfrak p_{E'}$ and
pull back by $\det_{E'}$ to $U'$. Such an extension exists since
the image is open and characters of a subgroup of a finite
abelian group extend. Thus the extension matches the prescription
on the whole intersection, including the shifted off-diagonal
entries.
At a proper change the entire prescribed group carries the
recursion with predecessor $\beta$. In the equal-degree case
the restriction to $H_\gamma^{Q/2+}$ is already
$\theta_\gamma\psi_{\beta'-\gamma}$. In either case the
prescription is invariant under new centralizer norm translations
by Proposition~\ref{align:conj} applied to $\beta$ at $z$.
These are the compatibility conditions in \eqref{align:rec}.
The resulting full simple character thus agrees on the centralizer
part and on the preceding strict group, proving \eqref{align:strict}.
\end{proof}

\begin{lemma*}[Successive changes]
In the one-block case of Proposition~\ref{align:companion}, let
$Z\mapsto Z+H\mapsto Z+H+J$ be two changes with
\[
 \deg H,\deg J<h,\quad \nu(H(\gamma))\ge b_\gamma-y,\quad
 \nu(J(\gamma))\ge b_\gamma-z,\quad 0<z<y<Q_\gamma .
\]
The characters can be chosen so that the two perturbations add
on $H_\gamma^{y/2+}$.
\end{lemma*}
\begin{proof}
Both identifications use powers of the same first vector.
Proposition~\ref{align:companion} preserves the powers norm, and
Lemma~\ref{align:equal} applies at each step by \eqref{align:lastcol}.
Restricting the second identity to the deeper group gives the
first cut, so the two trace characters multiply to the character
of the sum. The same restriction telescopes \eqref{align:strict}
at any succession of decreasing cuts.
\end{proof}

\subsection{Holding the first realization fixed}

For the following argument we use the metric $\mathbb A_F$ defined
by intertwining in \cite[(5.1.1)--(5.1.3)]{Ramification}.
We use the following local results with the division algebra
specialized to $F$. In Broussous--S\'echerre--Stevens \cite{BSS}
we use Theorem~1.12, Remark~1.15 and Proposition~1.17.
In S\'echerre--Stevens \cite{SS6} we use Proposition~2.13 and
Corollary~3.6, a consequence of the translation principle. We refer
to these papers as V and VI in this argument.

\begin{proposition}\label{align:start}
Suppose two endo-classes are at distance at most $y>0$.
Let $\gamma$ and its character be the prescribed approximation
on the first line, on the coarser side of the cut $y$, so
$Q_\gamma>y$. On the second field line one can begin
with that approximation and its transferred character and continue
to a realization of the second class, satisfying
\eqref{align:strict} at each step. If both levels are at most $y$,
the initial approximation can be taken to be zero.
\end{proposition}
\begin{proof}
Let $e_i,f_i$ be the periods and successive residue dimensions on
the two field lines. Unless both levels are at most $y$ the
ultrametric gives the same level $a>y$. We choose the two coarser
approximations with critical numbers strictly larger than $y$.
Their full classes have distance at most $y$ from the respective
original classes by their restriction to the groups at index
$1+\lfloor e_i y\rfloor$. Hence they have distance at most $y$
from each other.

We take a strict principal chain of period $r=\operatorname{lcm}(e_1,e_2)$
with successive residue dimension a common multiple of $f_1,f_2$.
It supports both realizations by repeating their lines at all shifts
modulo the respective value groups. We put $l=\lfloor ry\rfloor$.
The two transferred coarser characters intertwine at index $l+1$
by the metric formula. Their strata are simple at index $l$,
with common integral level $ra$. In the split algebra the field
used in defining the embedding type in V, \S1.3, is $F$, so the
embedding types agree. Theorem~1.12 of V conjugates the characters
and identifies their groups. The chain is sound by Remark~1.15.
Proposition~1.17 of V now gives equality of both the ramification
and the residue degrees of the two approximation fields.

It follows that $E=F[\gamma]$ can act on the original second chain.
Indeed $e(E/F)$ divides $e_2$ and $f(E/F)$ divides $f_2$.
We use $f_2/f(E/F)$ copies at each of the $e_2/e(E/F)$ shifts.
On this chain the same distance argument at
$j=\lfloor e_2 y\rfloor$ and Theorem~1.12 of V identify the
transferred approximation with the prescribed truncation on the
second chain. We choose the embedding accordingly. A translation
of the numbering of the chain does not affect map degrees.

We give the descent on that chain, writing integer superscripts in
this paragraph for ordinary indices. Suppose the current coefficient
$\beta$ is simple at positive index $j$ and its character agrees
with the target on $H^{j+1}$. We take as target coefficient the
original simple coefficient at index zero. Its restriction at $j$
and the current character at $j$ show that the two simple
character sets meet. Corollary~3.6 of VI requires simplicity
of the current stratum at $j$ and of the target at zero, even
when the target stratum is no longer simple at $j$. Applying it
to the characters one step lower gives the target on $H^j$ as
the current character times $\psi_c$ with
$c\in\mathfrak a_{-j/e_2}$ and the derived stratum equivalent to
a simple or null stratum. Proposition~2.13 of VI gives a coefficient
$\beta'$ simple at $j-1$ satisfying
\[
         \beta'=\beta+c\pmod{\mathfrak a_{(1-j)/e_2}}.
\]
The error pairs trivially with increments of degree $j/e_2$.
If the derived simple coefficient lies in the old field, part (i)
of the proposition preserves the critical number and both field
invariants. Lemma~\ref{align:equal} applies. Otherwise $Q_{\beta'}=j/e_2$
and the proper-step case of the same lemma applies with predecessor
$\beta$.
Thus at the strict half index we have \eqref{align:strict} with
the actual difference $\beta'-\beta$. Its restriction to $H^j$
is the required next truncation. This proves the induction.
When $j=0$ we already have the full character. In the zero starting
case we use the leading approximation of the given sequence at the
first nontrivial level, with the defining trace character there,
and continue in the same way.
\end{proof}

At the actual distance $y>0$ of two field lines, let $\gamma$ be
their common approximation from Proposition~\ref{align:start}, and
write the two coefficients as $\gamma+D_i$ after matching the
split $E$-actions. Only one line need have a jump at $y$.

\begin{lemma}\label{align:coprime}
At the distance $y$ the initial corestrictions of the two
perturbations have relatively prime minimal relations over
$\operatorname{gr}E$. Conversely, if at a common cut $y$ these
relations coincide, the distance is strictly smaller than $y$.
\end{lemma}
\begin{proof}
On a common principal chain of period $r$, $l=ry$ is integral by
the metric formula. On the ordinary group of index $l$ the two
characters are the common character times $\psi_{D_i}$ by
\eqref{align:strict}. On a repeated chain this equality transfers
to each diagonal block at ordinary index $\lceil e_i y\rceil$.
Both the characters and the block-diagonal perturbations are
trivial on the triangular radicals.
At a proper change the initial corestriction is multiplication by
a homogeneous field generator on a sum of shifted lines. This
follows by applying Proposition~\ref{align:full} on the field
line of the first new approximation at $y$, then repeating it.
Changes below $y$ have strictly higher degree and do not affect
the symbol. A same-degree change gives a scalar in the graded
field, and an absent change gives zero. Thus each minimal relation
is irreducible in the graded sense, allowing the linear relation
with zero root. The factor $\operatorname{in}(\kappa)$ from
\eqref{align:projection} is common to the two relations.

If the relations have a common factor, they define the same graded
extension with the same marked generator. The two graded modules
are isomorphic in degree zero over this extension. Indeed the
ground dimensions in every degree are the same. We choose a basis
over the new residue field in one degree in each coset modulo
the new value group and transport it by homogeneous units.
We lift the isomorphism as an $E$-linear chain unit by lifting a
graded $E$-basis. This conjugation preserves the common character.
After it, $s_\gamma(D_1-D_2)$ has degree strictly greater than $-y$.
By \eqref{align:projection} and \eqref{align:crit} we can write
\[
     D_1-D_2=[\gamma,X]+R,\qquad
     \nu(R)>-y,\qquad \nu(X)>0.
\]
Indeed, we subtract the last-column section, then remove the centralizer
part of $X$, leaving degree at least $Q_\gamma-y$.
For scalar $\gamma$ we take $X=0$. Conjugation by $1+X$ now gives
\[
     (1+X)^{-1}(\gamma+D_2)(1+X)
              \equiv\gamma+D_1\pmod{\mathfrak a_{-y+}} .
\]
By \eqref{align:transport} the two perturbed characters agree
after conjugacy on the group of ordinary index $l$. Hence their
distance is at most $(l-1)/r$. For a cut given in advance, if
$ry$ is not integral the distance bound $\le y$ is already strict.
\end{proof}

\begin{corollary}[The first polynomial difference]\label{align:first}
Let two distinct full classes $\Theta,\Theta'$ of degree $n$ and
ramification index $e$
have common approximation $\gamma$ at $y$, with $Q_\gamma>y$,
and suppose the first full line $A$ has $Q_A\ge y$.
Suppose that their initial relations at this cut agree and let
$x=\mathbb A_F(\Theta,\Theta')$. Then $0<x<y$, $ex$ is integral,
and the second class has a realization $A'$ aligned with $A$ at
$x$ in powers coordinates, with
\[
         \nu_w(P_{A'}-P_A)=(n/h)w+y-x.
\]
\end{corollary}
\begin{proof}
The strict inequality follows from Lemma~\ref{align:coprime}.
The two lines can be realized on a common chain of period $e$,
giving integrality. We apply Proposition~\ref{align:start} at $x$
with the first line unchanged. The full degree is already attained
by $A$, so each further step has degree ratio one and the critical
depth stays $Q_A$. Telescoping gives \eqref{align:strict} at $x$.
To identify powers coordinates on the two lines, we send
$f(A)1$ to $f(A')1$ for $\deg f<n$. The argument with $L_u$ in
Proposition~\ref{align:full}, with $A$ now the predecessor,
gives an isometry inducing the identity on grades and having
commutator with $A$ of degree at least $-x$. Thus
Proposition~\ref{align:conj} preserves \eqref{align:strict} in
these coordinates. If the degree of $A'-A$ were greater than
$-x$, the characters would already agree at ordinary index $ex$,
contradicting the distance formula. The assertion follows from
\eqref{align:lastcol}.
\end{proof}

\subsection{Restriction and extension of the coefficient field}\label{align:coeffsec}

An \emph{interior} of a simple character for a tame coefficient
field is its restriction to the intersection of its group with the
centralizer of that field, with the embedding specified. We use
interior lifting in the sense of \cite[\S\S2.3--2.4]{Effective}.
For an extension of scalars one first transfers to the repeated
ground realization and then takes this restriction. When an
unramified coefficient field already acts inside a parameter
field, one takes the restriction on that line. The choice of a
factor specifies the embedding. This construction makes no
assumption on compatibility of the supplied correspondences.

\begin{proposition}\label{align:lift}
Let $K/F$ be a totally ramified parameter field of $p$-power
degree, and let $M/F$ be finite tame.
\begin{enumerate}
\item The polynomial realization on $K$ extends to a line of the
same degree over $M$. In ground valuation units it preserves the
norm, critical depth and last coefficient degree on the original
coordinates.
\item Two such aligned realizations at $z>0$ with critical depths
greater than $z$ remain aligned after extension to $M$. The same assertion holds
for the strict comparison of a proper change with its repeated
predecessor at the critical depth of the new line, when the
predecessor is totally ramified of $p$-power degree.
\item For $M/F$ unramified the lifted character on principal field
units of $KM$ is $\theta_K\circ N_{KM/K}$, where $\theta_K$ denotes
the original character on principal field units. For any $M$ as
above its value on a ground principal field unit is the original
value to the power $[M:F]$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $e_M=e(M/F)$. We take an $F$-basis $(\lambda_s)$ of $M$ by
multiplying a lifted residue basis of the maximal unramified field
by the first $e_M$ powers of a uniformizer. The different powers
give distinct value cosets modulo the value group of $K$, and
within each power the residues remain independent since $K/F$
is totally ramified. Thus this is a split $K$-basis of $KM$,
proving in particular that $K\otimes_F M$ is a field. For an
$M$-linear map written $X=\sum_s\lambda_s X_s$ in ground
coordinates we have
\[
            \nu(X)=\min_s(\nu(\lambda_s)+\nu(X_s)).
\]
The lower bound follows on the split basis and its distinct
shifted copies. For equality test on a ground vector attaining
the minimum for one $X_s$. We apply this to the commutator and
its centralizer approximation in \eqref{align:crit}. The lower
bound for the critical depth is preserved, and a ground map
attaining the critical bound remains sharp by the same coefficient
decomposition of the extended centralizer. The assertion for the
last coefficient follows by evaluation on the split basis.
Normalization by a prime of $M$ multiplies all these degrees by
$e_M$.

For two coefficients $D,D'$ with $\nu(D'-D)\ge-z$ the extended
strict groups agree before comparison of their characters. Indeed
on the centralizer increments at depth $s>z/2$ for one coefficient,
the commutator with the other has degree at least $s-z$. We apply
Lemma~\ref{align:membership} with the common predecessor recursion
as in Lemma~\ref{align:equal}. Alternatively, for two full lines
one can use a common preceding approximation at their common
critical number, extended from the ground field. In the proper-step
case we use \eqref{align:rec} at $z$ and the same membership argument.
All preceding approximations used here are totally ramified of
$p$-power degree by the successive graded inclusions. In the case
of coincident scalar actions the group equality is immediate.

Suppose first that $M/F$ is unramified. On a residue basis all
copies have the same weight. In the repeated space each strict
lattice is the matrix of the corresponding one-line lattices.
Indeed the recursive sum in \eqref{align:rec} and intersection
with a norm bound operate entry by entry from the scalar step
onwards. For a repeated proper predecessor the same statement
uses its entire ground realization as one summand. The repeated
strict groups therefore agree. We factor a group element into
lower, diagonal and upper blocks. This is possible since each
strict lattice is positive and closed under products, so successive
pivots remain invertible with increments in it. On diagonal blocks
the transferred character identity is the original one by the
direct-sum rule. On both radicals the characters are trivial and
the perturbation has zero trace there. Restriction to $M$-linear
maps gives \eqref{align:strict} by
\[
  \operatorname{tr}_F((D'-D)u)
       =\operatorname{Tr}_{M/F}\operatorname{tr}_M((D'-D)u).
\]
In particular this argument works when $p$ divides the residue
degree.

For a Galois extension of order prime to $p$ let $\Delta=\Gal(M/F)$
and $H$ be the common extended strict group. On this group we put
\[
     \chi=\frac{\theta_{D'}^M}
                 {\theta_D^M\,(\psi_M)_{D'-D}},
     \qquad \psi_M=\psi_F\circ\operatorname{Tr}_{M/F}.
\]
This is a $\Delta$-invariant character. The Galois actions on
each repeated ground space are norm isometries in the ground
centralizer, and trace is invariant. On $H^\Delta$ a map is a
ground map on every shifted copy. Its membership condition is exactly
the ground strict condition. Indeed, we first intersect the repeated
group with the coefficient centralizer by interior lifting. For a
repeated diagonal element we apply the diagonal intersections of
\cite[Th.~2.17(i)]{SS4} on each shifted summand. The degree of a ground
diagonal block is unaffected by a simultaneous shift of domain and
range. Both transferred characters on this diagonal are the ground
values raised to $[M:F]$, and so is the trace perturbation. Thus
$\chi$ is trivial on $H^\Delta$.

To deduce triviality on $H$, we use the fact that $H^\Delta$ maps onto the fixed part of every
finite $\Delta$-stable quotient of the pro-$p$ group $H$. For a
finite $p$-group and invariant normal subgroup this follows by
conjugacy of complements in the semidirect product of the subgroup
with $\Delta$. Indeed a lift of a fixed coset conjugates $\Delta$
to another complement, so it can be adjusted inside the subgroup
to centralize $\Delta$. For the profinite group we take successively
smaller invariant open normal subgroups and use compactness.
Since $\Delta$ acts trivially on $H/\ker\chi$, this surjectivity
and the triviality of $\chi$ on $H^\Delta$ imply that $\chi=1$.

We now descend the character identity from a splitting field
without a restriction on the residue degree. For any finite tame
$T/F$ write $H_T=1+\mathfrak h_T$ for the common strict group
over $T$ at the cut $>z/2$ in ground units, and $\chi_T$ for the
quotient just defined, with $T$ in place of $M$. We always transfer
from $F$ on the full repeated space and then restrict to the
$T$-linear maps. The identity of the groups with the corresponding
intersections holds first at level one by
\cite[(2.3.1)--(2.3.2)]{Effective}, then at the strict cut by
intersection with the norm filtration. Indeed the coefficient field
commutes with the defining multiplication, the compositum is a
field by (i), and multiplication by its elements translates the
split norm. The diagonal restriction and the triviality on block
shears used below are the direct-sum rules of
\cite[Th.~2.17(i),(ii)]{SS4}. For scalar characters they follow
from the determinant.

Let $M_0/F$ be the maximal unramified subextension of $M/F$,
and put $e=e(M/F)$. There is a prime $\pi$ of $M$ with
$\pi^e\in M_0$. Indeed we can lift the residue of the unit
$\pi_M^e/\varpi_F$ to $M_0$ and remove the remaining principal
unit by extracting an $e$-th root. Choose $N/F$ finite unramified
containing $M_0$ and the $e$-th roots of unity, and put $L=NM$.
Then $L/M$ is unramified and $L/N$ is cyclic of degree $e$.

The group $\Delta=\Gal(L/N)$ preserves $\chi_L$ by the same
centralizer argument as above. On the basis
$1,\pi,\ldots,\pi^{e-1}$ over $N$, a $\Delta$-fixed $L$-linear
matrix acts by the same $N$-linear matrix on each summand.
These summands have different offsets, but shifting a whole
summand does not change the degree of an endomorphism of it.
The diagonal intersection rule therefore identifies $H_L^\Delta$
with $H_N$. The restriction of $\chi_L$ to this diagonal is
$\chi_N^e$, including the trace term. It is trivial by the
unramified case. Since $p\nmid e$, the fixed-coset argument gives
$\chi_L=1$.

To descend to $M$, take an integral basis of $L/M$ lifting a
residue basis. All copies of the $M$-space now have the same
offset. On their sum the two strict ground lattices, intersected
with the $M$-linear maps, both give
$M_{[L:M]}(\mathfrak h_M)$ by the entrywise recursion above.
On one plus this matrix lattice let $\widetilde\chi$ be the
quotient of the transferred ground characters with the ground
trace perturbation divided out. It is a character since products
of two increments have degree $>z$. Its restriction to $H_L$ is
$\chi_L$. Its restrictions to diagonal blocks are $\chi_M$,
and it is trivial on the two block radicals. This order of
restriction allows block elimination even though its individual
factors need only be $M$-linear.

The lattice $\mathfrak h_M$ is an $\mathcal O_M$-algebra of
strictly positive degree. Smoothness gives triviality of $\chi_M$
on $1+\mathfrak h_M^n$ for large $n$. Suppose it holds for $n+1$,
where $n\ge1$, and take $X\in\mathfrak h_M^n$. Choose $a\in
\mathcal O_L$ with $\operatorname{Tr}_{L/M}a=1$. Such an element
exists by surjectivity of the residue trace and rescaling by a
unit of $M$. If $(a_{ij})$ is the multiplication matrix of $a$,
then $1+aX$ has increments $a_{ij}X$, so belongs to $H_L$.
Its diagonal pivots $g_i$ in block elimination satisfy
\[
 g_i\equiv 1+a_{ii}X\pmod{\mathfrak h_M^{2n}},\qquad
 \prod_i g_i\equiv 1+X\pmod{\mathfrak h_M^{2n}} .
\]
Indeed each elimination correction contains at least two
increments, and $\sum_i a_{ii}=1$. Since $2n\ge n+1$, we obtain
\[
 1=\chi_L(1+aX)=\widetilde\chi(1+aX)
   =\prod_i\chi_M(g_i)=\chi_M(1+X).
\]
Descending induction proves (ii). The argument applies to the
repeated predecessor as well, since each summand in this last
decomposition contains its entire realization.

Finally, for $M/F$ unramified, multiplication by a principal unit
of $KM$ on the residue basis is a principal matrix over $K$.
The determinant restriction of the repeated character evaluates
it on $N_{KM/K}$, with the original one-line character by transfer.
For arbitrary tame $M$ a ground principal unit acts diagonally
on the $[M:F]$ shifted copies. This proves the last assertion.
\end{proof}

\begin{proposition}[A simultaneous unramified realization]\label{align:simul}
Let $E=F[\gamma]$ be totally ramified of $p$-power degree $h$,
$P/F$ unramified of degree $p$, and $0<z<y_0<Q_\gamma$.
We write $Z=P_\gamma$. Let $H,J\in P[T]$ have degrees below $h$
and satisfy
\[
 \nu(H(\gamma))=b_\gamma-y_0,\qquad
 \nu(J(\gamma))\ge b_\gamma-z.
\]
Assume that the initial term of $H(\gamma)$ relative to a ground
homogeneous generator has degree $p$ over $k_F$. Then the companions
of $Z+H$ and $Z+H+J$ on $EP$ are full lines over both fields.
Over $F$ they have critical depth $y_0$, residue degree $p$
and predecessor $\gamma$. The characters can be chosen aligned at
$z$ over $F$ and on the specified interiors over $P$. The ground
powers bases can be used for the ground comparison without changing
these character identities.
\end{proposition}
\begin{proof}
Over $P$ we use Proposition~\ref{align:companion} with a single block.
The two matrices in the common coordinates are
\[
 C=\gamma-H(\gamma)\otimes_P\ell_\gamma,\qquad
 C'=C-J(\gamma)\otimes_P\ell_\gamma .
\]
We write $B,B'$ for the same maps over $F$. The conjugates of
$P_C$ are distinct by the residue assumption, and the same holds
for $P_{C'}$ since $z<y_0$. Their respective products over
$\Gal(P/F)$ are irreducible over $F$, since their irreducible
factors over $P$ form transitive orbits. Hence $F[B]=P[C]$ and
$F[B']=P[C']$ in the endomorphism algebra.

On a residue basis of $P/F$ the initial corestriction of
$B-\gamma$ is a nonzero homogeneous ground multiple of
multiplication by the selected residue generator, by
\eqref{align:projection} on each entry. Its centralizer on grades
over $\operatorname{gr}E$ consists precisely of multiplications
by the graded field of degree $p$ over $\operatorname{gr}E$.
As in Proposition~\ref{align:companion}, a map of degree $s$
commuting with $B$ past $s-y_0$ is first $E$-linear on grades
and then commutes there with this generator. Conversely a
projection onto one ground $E$-line has commutator depth at least
$-y_0$ and fails the latter test. Thus $Q_B=y_0$ and the same
proof gives $Q_{B'}=y_0$.

We choose the character of $B$ by the proper-step recursion from the
repeated $\gamma$ at $y_0$, and that of $B'$ by
Lemma~\ref{align:equal} at $z$. We restrict to the coefficient
centralizer of $P$. Both multiplications already commute with $P$,
and trace transitivity gives precisely the two strict identities
over $P$. If $y_0<y<Q_\gamma$, restriction to the strict half
group at $y$ gives the common comparison with $\gamma$, with zero
symbol at $y$. For the ground calculation the powers identification
$B^i1\mapsto B'^i1$, $0\le i<ph$, has identity initial map and
commutator with $B$ of degree at least $-z$ by the one-block
argument in Proposition~\ref{align:full}. Equation
\eqref{align:transport} preserves the aligned character identity.
The field arguments are transported by polynomial evaluation.
This last change of ground basis need not fix the matrices of
the coefficient action.
\end{proof}

\section{Variation of the split local coefficient}\label{vp:sec}

We call two field lines \emph{disjoint} if their endo-classes
are distinct. We compute how a change in the first member of
such a pair affects its local coefficient. Proposition~\ref{vp:translation}
treats a change of extension of a fixed maximal simple type.
Theorem~\ref{vp:variation} treats a change of simple character
below the separation of the two classes. We combine the translations
into a unit before evaluating their product. This gives the variation
used in \S\ref{tame:sec} and avoids treating a residue unit as a
scalar on a Heisenberg representation. The final two results
identify the polynomials needed on interiors in \S\ref{sec:supply}.

We keep the notation and the additive character of
\S\ref{align:sec}. All supercuspidals in this section are realized
on full field lines. The two \emph{slots} of a pair are its ordered
arguments. We call the first line $X$ the row and the second line
$Y$ the column. Their dimensions are $m,n$ and their multiplications
are $B,A$, respectively. The column is dualized in the local factor.
A \emph{rectangle} is an off-diagonal block of maps in a direct sum.
A matrix \emph{slot} in a sum of copies means the entry for one
ordered pair of summands. The subscript $XY$ denotes the block $\operatorname{Hom}_F(Y,X)$
or the corresponding component of a lattice. A \emph{flag} attached
to an ordered basis is the chain of spans of its initial segments.
We put $q=|k_F|$.

\subsection{The groups at a cut}\label{vp:groups}

At a common approximation $\beta$, we write $E=F[\beta]$,
$h=[E:F]=ef$, where $e=e(E/F)$ and $f=f(E/F)$.
For $0<t<Q_\beta$ we put
\[
 \mathfrak h_t=\mathfrak H(\beta)\cap\mathfrak a_{t/2+},\qquad
 \mathfrak j_t=\mathfrak J(\beta)\cap\mathfrak a_{t/2},\qquad
 H_t=1+\mathfrak h_t,\quad J_t=1+\mathfrak j_t .
\]
We call $H_t$ the \emph{strict group} and $J_t$ the \emph{weak
group} at the cut $t$, with lattices $\mathfrak h_t$ and
$\mathfrak j_t$, respectively. Their increments have degrees $>t/2$
and $\ge t/2$, respectively. The full groups at integral indices
retain their usual superscripts. Alongside
\eqref{align:rec} we use the defining recursion for $\mathfrak J$
in \cite[(3.1.8), (3.1.13)(ii), (3.1.14)--(3.1.15)]{BK}. It replaces the strict
cut $\lfloor rQ_\beta/2\rfloor+1$ by $\lceil rQ_\beta/2\rceil$
on a chain of period $r$.

\begin{lemma*}[Full groups]
For a simple character $\theta$ of $H^1$ on $X$, the group $J^1$
preserves $\theta$, the commutator pairing on $J^1/H^1$ is
nondegenerate, and
\[
 I_{\GL(X)}(\theta)=J^1\operatorname{Aut}_{F[\beta]}(X)J^1.
\]
\end{lemma*}
\begin{proof}
These assertions follow from
\cite[(3.3.2) and the remark at $m=0$, (3.3.17), (3.4.1) at $m=1$]{BK}
for hereditary orders, and
\cite[Ths.~2.17, 2.23 and Prop.~2.31 at $m=0$]{SS4}
for shifted lattice sequences. In passing to $J^1$ in the
intertwining set, we use \cite[(3.1.15)(i)--(ii)]{BK} and the identity
$J^1=U^1(\mathfrak B)J^{\lceil rQ_\beta/2\rceil}$ for the
centralizer order $\mathfrak B$ at a nonscalar term. The extra
centralizer factors normalize the latter subgroup and can be
absorbed in the middle factor.
\end{proof}

For a multiplication $D$ within degree $-t$ of the repeated $\beta$
we put $\chi_{D,t}=\theta_\beta\psi_{D-\beta}$ on $H_t$.
We record three properties used both on individual spaces and on
their direct sums.
\begin{lemma}\label{vp:weak}
\begin{enumerate}
\item Both lattices are bimodules over
$\mathcal R_t=\{a\in\mathfrak a_0:[\beta,a]\in\mathfrak a_{-t}\}$.
A norm translation $T$ of shift $a$ with
$\nu([\beta,T])\ge a-t$ normalizes both groups and transports
$\chi_{D,t}$ by replacing $D$ by $T^{-1}DT$ under conjugation
$u\mapsto TuT^{-1}$.
\item The group $J_t$ preserves $\chi_{D,t}$. If
$g\in1+\mathfrak a_{0+}$ has $\nu([\beta,g])>-t$ and
$1+v\in J_t$, then $(g,1+v)\in H_t$ and
\begin{equation}\label{vp:weakcomm}
 \chi_{D,t}((g,1+v))
   =\psi_F\bigl(\operatorname{tr}((g^{-1}Dg-D)v)\bigr).
\end{equation}
\item On a conforming direct sum the two lattices split into matrix
entries. The product of any two weak increments has degree at
least $t$ and lies in the strict lattice.
\end{enumerate}
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{align:membership} with weak inequalities
gives the analogous assertion for $\mathfrak J$. We write
$Q=Q_\beta<\infty$ and let $\gamma$ precede $\beta$.
For $a\in\mathcal R_t$ we write $a=b+u$ with $b$ in the centralizer
order and $\nu(u)\ge Q-t$ by \eqref{align:crit}. Multiplying
a centralizer increment of degree at least $t/2$ by $u$ on either
side gives degree at least $Q-t/2>Q/2$, with commutator against
$\gamma$ of degree at least $-t/2$. We apply
Lemma~\ref{align:membership} at $Q$ for $\gamma$. On the preceding
lattices at $Q/2$ we use induction since $\nu([\gamma,a])\ge-Q$.
For a scalar the assertions about lattices are immediate.
The translation assertion follows by factoring out a centralizer
translation as in Proposition~\ref{align:conj}, then using
\eqref{align:transport}. The diagonal idempotents are in the order
$\mathcal R_t$.

For the product assertion we expand the two weak increments into
centralizer terms along the defining sequence. The cuts of these
terms are $t,Q_\beta,Q_\gamma,\ldots$ in increasing order. A term
at cut $u$ centralizes the coefficient $\delta$ used at that cut
and has degree at least $u/2$. This expansion follows recursively
by subtracting the preceding weak summand in the lattice
recursion. We take one pair of terms $x,z$, with $z$ at the larger
cut $u$, allowing equality. The coefficient centralized by $x$
differs from $\delta$ in degree at least $-u$, by summing the
intermediate changes. Hence
$\nu([\delta,x])\ge\nu(x)-u$. We put $a=\nu(x)+\nu(z)$.
Both products have degree at least $a>u/2$ and commutator with
$\delta$ of degree at least $a-u$. Lemma~\ref{align:membership}
puts them in the strict lattice for $\delta$ at degree $a$.
Following the strict recursions back to $\beta$ puts them in
$\mathfrak h_t$. Also $a\ge t$, as required.

Invariance under $J_t$ follows from invariance of $\theta_\beta$
and the strict bound on products of a weak and a strict increment.
For \eqref{vp:weakcomm}, we first take $D=\beta$. The scalar case
follows from determinant. Otherwise we write $g=b(1+u)$ with $b$ a
positive centralizer unit and $\nu(u)>Q-t$. On a centralizer
increment $v$ of degree at least $t/2$ we use
Lemma~\ref{align:comm} with parameter $Q$ on $(1+u,1+v)$.
The centralizer commutator has degree $>t/2$ and determinant one.
On the preceding weak group at $Q/2$ we use induction with $g$,
since $\nu([\gamma,g])>-Q$. The commutator there has degree
$>Q/2$. Its evaluation by the linear part of
\eqref{align:rec} replaces $\gamma$ by $\beta$, since removing
the final inverse of $1+v$ costs degree $>Q$ before pairing.
The two groups generate $J_t$ by the weak recursion.
Their commutator evaluations multiply by invariance under $J_t$,
and the trace formula is multiplicative because
$\nu(g^{-1}\beta g-\beta)>-t$. Finally the linear perturbation
by $D-\beta$ gives the same replacement of $\beta$ by $D$,
using $\nu(g-1)>0$.
\end{proof}

\subsection{The separation cut}\label{vp:separation}

The \emph{contact}, or separation, of two lines is the distance
$\mathbb A_F$ between their endo-classes. For distinct classes it
is the depth at which their graded relations first differ as the
cut decreases along their common sequence of approximations.
Lemma~\ref{align:coprime} and the next lemma justify this description.

For two ends of a defining sequence, the coarser term is the one
with larger critical depth. In particular we traverse the sequence
from a full field line toward the scalar approximation by
\emph{increasing} the cut. The following converse to
Lemma~\ref{align:coprime} will be useful when we choose a test by
prescribing its symbol.

\begin{lemma}\label{vp:distance}
Suppose two classes agree above the cut $y>0$ and admit the common
approximation and character there. If their graded relations at
that cut are relatively prime then their distance is $y$.
\end{lemma}
\begin{proof}
We use a common strict principal chain of period $r$ with $l=ry$
integral. At index $l$ the characters are $\theta_\beta\psi_{D_i}$
where the perturbations $D_i$ have degree at least $-y$.
Only the first new approximation at the cut is needed for each of
these restrictions. If the common level is $y$ one uses the leading
strata at index $l-1$ and the common zero approximation. If one
level is lower than $y$ and the other equals $y$, the assertion
is the level formula for the distance. Both levels cannot be
strictly lower with different symbols.

Suppose the distance were smaller. The characters would intertwine
at index $l$ and hence be conjugate there by a translation of the
chain, by Theorem~1.12 of V as used in
Proposition~\ref{align:start}. At this index one uses strata simple
at $l-1$. Changes below the cut leave these characters unaltered.
The conjugator intertwines $\theta_\beta$ at index $l+1$.
For nonscalar $\beta$, we write $Q=Q_\beta$. By
\cite[\S2.8 and Th.~2.23]{SS4}, it is a product $u_1 b u_2$ with $b$
centralizing $\beta$ and each $u_i$ in
\[
 1+\bigl(\mathfrak a_{Q-y}\cap
          \{v:[\beta,v]\in\mathfrak a_{-y}\}\bigr)
        +\bigl(\mathfrak J(\beta)\cap\mathfrak a_{Q/2}\bigr).
\]
In the notation of the cited theorem $q=rQ$, $m=l=ry$,
so the outside group is $\Omega_{q-m}$. In its first summand
the degree bound is $(q-m)/r$ and the commutator bound is
$-m/r$. The second summand has ordinary weak index
$\lceil q/2\rceil$.
The two outer factors have identity initial maps, so $b$ is a
norm translation. For scalar $\beta$ we take the outer factors to be
the identity.

We test on $1+D$ with $D$ in the centralizer of degree at least $y$.
The outer factors preserve the restriction in this test. To see
this, we factor each as $(1+v)j$ according to the two summands,
using Lemma~\ref{vp:weak}(i) and intersection with degree $Q/2$.
The factor $j$ preserves the character. For $1+v$ the contribution
in \eqref{align:transport} has zero linear trace since $D$
commutes with $\beta$, and all higher terms have positive degree.
In either case the conjugate of $D$ differs from $D$ in degree
$>y$. These conclusions remain true on adding an increment of
degree $>y$ in the character lattice, since the character on that
deeper group is preserved. It follows that the two leading
corestrictions are conjugate by the initial map of $b$. Indeed
\[
 \operatorname{tr}_F(RD)=
 \ell_\beta\bigl(\kappa^{-1}
           \operatorname{tr}_E(s_\beta(R)D)\bigr)
\]
by \eqref{align:projection}. Since $\nu(\ell_\beta(\kappa^{-1}\,\cdot))=0$,
the final functional on $E$ induces a nonzero residue functional. Pairing opposite entries
of degrees $-y,y$ therefore detects the whole leading corestriction.
Conjugacy contradicts coprimality.
\end{proof}

Throughout the changes of cut we use the space of polynomials of degree $<m$ for $X$, with first vector $1$
and multiplication $B$ modulo $P_B$. At an approximation $\beta$
of degree $h$ we write $m=rh$, $Z=P_\beta$, $w=b_\beta-t$, and give
block $Z^i F[T]_{<h}$ the norm of $E$ shifted by $iw$.
These coordinates begin at the norm of the full field.
We write $J_t(X),H_t(X)$ for the groups in these coordinates
and $\chi_{B,t}$ for the perturbed character.

\begin{lemma*}[Change of approximation]
The two block descriptions at an endpoint give the same polynomial
filtration, norm on $X$, groups $J_t(X),H_t(X)$ and strict character
$\chi_{B,t}$. Between changes, the initial relation is $Z^r$, and
$B$ differs from the repeated coefficient in degree at least $-t$.
\end{lemma*}
\begin{proof}
At a proper change the two descriptions of the norm agree. Indeed
Proposition~\ref{align:full} gives this on each coefficient line.
For sums of powers the initial form of the former block polynomial
is monic in the new block variable. Expansion in its powers with
reduced coefficients is unique, so the same assertion holds in
every degree. This also proves agreement for the polynomial
filtrations before taking a quotient.

In an open interval between changes the initial relation of $P_B$
is $Z^r$. To see this, each lower term of block degree $i<r$
gains $(r-i)\Delta t$ relative to the monic term when the cut
increases by $\Delta t$. At the next change the initial relation
is the corresponding power of the new irreducible relation.
Multiplication differs from repeated $\beta$ in degree at least
$-t$ by the last-column calculation of
Proposition~\ref{align:companion}. Division by $P_B$ respects the
weights, by the same block division proof even for a power of a
relation.

We check the two endpoint lattices and the character in these
same coordinates. Let $\alpha$ be the finer coefficient at a
proper change $t=Q_\alpha$ and $\beta$ the coarser one, so
$Q_\beta>t$. We first use the repeated $\alpha$-line, with one
copy of the $\beta$-block description on each such line. We write
$\beta_0$ for this repeated action. By the one-line coordinate
coordinate calculation in the proof of Proposition~\ref{align:full},
$\nu(\alpha-\beta_0)\ge-t$, with the character comparison
\eqref{align:strict}. The two recursions identify the groups
for $\alpha$ at the endpoint with those for $\beta_0$.
Indeed an $\alpha$-linear entry of degree $a$ has commutator
with $\beta_0$ of degree at least $a-t$. We use weak membership
for $a\ge t/2$ and strict membership for $a>t/2$. Thus the
extra centralizer summands in the finer recursions already
belong to the corresponding coarser lattices. On the strict
group the perturbations multiply to give
\[
             \theta_\alpha\psi_{B-\alpha}
                       =\theta_{\beta_0}\psi_{B-\beta_0}.
\]
Here $\nu(B-\alpha)\ge-t$ by the last-column bound in the
finer frame.

There remains a change of block frame. On the common polynomial
space let $\beta_1$ be the action in the direct $\beta$-block
description. The successive and direct frames are related by
a norm isometry $g$ carrying $\beta_0$ to $\beta_1$, by the monic
expansion above. Indeed a block numbered $j$ for $\alpha$ and
$i$ within it for $\beta$ has shift $(jN+i)w$ with
$N=[F[\alpha]:F]/h$, by \eqref{align:powers}. The initial map of
$g$ can be nontrivial. The last-column bound in the direct frame
gives $\nu(B-\beta_1)\ge-t$, and we have just proved the same
for $\beta_0$. Consequently
\[
           \nu([\beta_0,g])=\nu(\beta_0-\beta_1)\ge-t .
\]
Lemma~\ref{vp:weak}(i) now identifies both lattices under this
change, as sublattices of the same matrix algebra. Transport of
the unperturbed character by $g$ gives $\theta_{\beta_1}$ by
transfer. Applying \eqref{align:transport} to $g^{-1}$ expresses
it on the common strict group as
$\theta_{\beta_0}\psi_{\beta_1-\beta_0}$. Hence the prescription
with the fixed multiplication $B$ agrees in the two frames.
For a step of unchanged degree we use Lemma~\ref{align:equal}
for the strict group. The weak recursions use the same preceding
term at the same critical depth. An entry of degree $a\ge t/2$
centralizing one coefficient commutes with the other in degree
at least $a-t$, so weak membership in both directions gives the
other group equality.
\end{proof}

\begin{lemma*}[Translations at separation]
At the separation $y$ of $X,Y$, Proposition~\ref{align:start}
gives a common approximation while keeping the first multiplication
fixed. Let $h=[E:F]$, $r=m/h$, $s=n/h$,
$w=b_\beta-y$. With the notation
\begin{equation}\label{vp:trans}
        T=P_A(B),\qquad S=P_B(A),
\end{equation}
$T$ translates the norm on $X$ by $sw$ and $S$ that on $Y$
by $rw$. The translations persist with these shifts back to
the original field norms. Equality of initial actions of two
polynomial translations at separation also persists.
\end{lemma*}
\begin{proof}
Each initial polynomial is invertible in the quotient by the other,
by coprimality. This gives the asserted shifts at $y$.
At an endpoint we pass to the finer frame. In the graded
quotient the ideal of positive blocks is generated by the
initial form of the finer monic polynomial, whose power is the
relation at this endpoint. The quotient by this nilpotent ideal
is the graded field of the finer coefficient. In the open interval
the same description uses the block variable and its monomial
relation. A homogeneous translation is a unit in the graded
algebra, so its reduction in that field is nonzero. We write its
polynomial representative reduced modulo the full polynomial
in this finer frame. Its constant block has exactly the stated
shift. Decreasing the cut increases the weight of block $i>0$
by $i$ times the decrease, leaving the constant block unchanged.
The symbol therefore remains invertible down to the next endpoint.
Repetition proves persistence throughout.
In particular identity of initial actions for two translations,
or the identity initial action for a unit, persists backwards by
applying this calculation to the difference of their polynomials.
\end{proof}

\subsection{A Whittaker row along the sequence}

Let $\pi$ be the supercuspidal on $X$, compactly induced from
$\Lambda$ on $K^\times J^1$, $K=F[B]$. The restriction to $J^1$
is the Heisenberg representation attached to $\theta_B$.
We use the upper unitriangular group $U$ for the ordered powers of
$B$ with first vector $1$. Its character is
$\psi_B(u)=\psi_F(\operatorname{tr}(B(u-1)))$, the sum of the
first superdiagonal entries inside $\psi_F$.

\begin{lemma}\label{vp:row}
The Whittaker functional on $\pi$ is nonzero on the inducing space.
For $0<c<Q_B$ its restriction there is determined up to scalar
by the character of $U\cap J_c(X)$. The inducing space is
irreducible under $J_c(X)$.
\end{lemma}
\begin{proof}
The group $J^1$ is generated by $1+\mathfrak p_K$ and $J_c(X)$
by the recursion, and the field principal units act by scalars.
The same assertion holds for $H^1,H_c(X)$. An upper element
written as $a j$, with $a$ a principal field unit and
$j\in J_c(X)$, fixes the first vector. Thus $j1=a^{-1}$
and $\nu(a-1)=\nu((j-1)1)\ge c/2$, giving $a\in J_c(X)$.
For $j\in H_c(X)$ the inequality is strict. The same argument
at $Q_B/2$ puts an upper element
of $H^1$ in the preceding strict group. Induction along the
sequence gives $\theta_B=\psi_B$ on $U\cap H^1$. Indeed the
block powers basis differs from the powers basis by an upper
unitriangular matrix. In the block decomposition the preceding
character is the product of its diagonal values, and the
perturbation contributes exactly the remaining trace. The scalar
case starts the induction.

The image of $U\cap J^1$ in $J^1/H^1$ is isotropic, since
$\psi_B$ is a character extending the restriction on $U\cap H^1$.
By nondegeneracy of the Heisenberg pairing the required character
occurs. More explicitly, the restriction splits into characters
extending the prescribed one, and conjugation by $J^1$ realizes
all characters of this isotropic image. Moreover
$U\cap K^\times J^1=U\cap J^1$. The field factor has shift zero
by determinant and fixes the initial first vector, so is principal.
Each such functional on $\Lambda$ therefore induces a Whittaker
functional by integration over $(U\cap J^1)\backslash U$ against
$\psi_B^{-1}$. The integral is compact on each vector by compact
induction and the determinant constraint on $U$. Evaluation on
functions supported on the inducing group recovers the original
functional after choice of Haar measure. Whittaker uniqueness
gives the assertion.
\end{proof}

For successive stages we write $J_i,H_i,\chi_i$ for the groups and
strict characters just defined. The stages include the endpoints
and the distinct lattice cuts between them. Only finitely many
occur in a compact interval, since the weight functions in each
interval are affine and the entry lattices are discrete.

\begin{lemma*}[Successive projectors]
For two successive stages we have
\begin{equation}\label{vp:factor}
  J_i=(U\cap J_i)(J_i\cap J_{i-1}),\qquad
  H_i=(U\cap H_i)(H_i\cap H_{i-1}).
\end{equation}
The strict characters agree on $H_i\cap H_{i-1}$.
We write $\lambda$ for the Whittaker functional and let $u_0$ be an
inducing vector. Let $u_i$ be the successive projections by the
normalized character projectors for $H_i,\chi_i$. Then
\begin{equation}\label{vp:propagate}
 \lambda\pi(us)u_i=\psi_B(u)\lambda\pi(s)u_{i-1},
 \quad u\in U\cap J_i,\quad s\in J_i\cap J_{i-1}.
\end{equation}
In particular $\lambda(u_i)=\lambda(u_{i-1})$, also when we start
with an inducing vector translated by the corresponding element
of \eqref{vp:trans}.
\end{lemma*}
\begin{proof}
We use the same polynomial blocks on an interval, including its
two endpoints by the identification above. For a block in
position $(a,b)$ the contribution of the shifts to its degree is
$(a-b)w$. On and below the diagonal this is nonincreasing as
$t$ increases, hence an entry meeting the later
bound also meets the earlier one. The assertion applies at every
preceding layer in the recursion, with the same shift and fixed
internal weights, and at the varying centralizer cut. We use upper,
diagonal and lower elimination on these blocks. The pivot inverses
and the elimination products remain in the required lattices by
positivity and the block decompositions. The upper factor is in
$U$. At a change we use the endpoint identification already proved.
On the strict intersection the two characters agree. This follows
on diagonal blocks by transfer, on the two radicals by triviality
of the old character, and on the perturbation by the common
multiplication. The factorization takes place in the intersection,
which is itself a positive multiplicative lattice. On $U\cap H_i$
we have $\chi_i=\psi_B$ by the same block argument as in
Lemma~\ref{vp:row}.

Let $P_i$ be the projector defining $u_i$. Since $s\in J_i$
preserves $\chi_i$, it commutes with $P_i$ in the representation. Each element
of $H_i$ factors by \eqref{vp:factor}. The common strict character on the
second factor acts on $\pi(s)u_{i-1}$ because $s\in J_{i-1}$.
The two contributions cancel the averaging character. This also
proves that evaluation at the identity is unchanged. Each
translation in \eqref{vp:trans} normalizes all the projectors
on its own path, by Lemma~\ref{vp:weak} and commutation with
the full multiplication. Thus the same assertion about evaluation
holds on an initially translated vector.
\end{proof}

\subsection{The two rectangular volumes}

At a common cut $t$ over $\beta$ we take any two lists of $E$-weights
$\alpha_i,\delta_j$ of lengths $r,s$. We use dual Haar measures for
the rectangular trace pairing with $\psi_F$. We put
\[
 D_e(a,t)=\lceil e(a-t/2)\rceil-\lceil e(a+t/2)\rceil.
\]

\begin{lemma*}[Opposite volumes]
For $0<t<Q_\beta$ the product of the opposite volumes satisfies
\begin{equation}\label{vp:volume}
 \log_q\bigl(\operatorname{vol}\mathfrak j_{t,XY}
             \operatorname{vol}\mathfrak h_{t,YX}\bigr)
       =hrs b_\beta+f\sum_{i,j} D_e(\delta_j-\alpha_i,t).
\end{equation}
At separation $t=y$, with the polynomial weights, the conductor
excess $c_*=a(\pi_X\times\pi_Y^\vee)-mn$ gives
\begin{equation}\label{vp:product}
       \operatorname{vol}\mathfrak j_{y,XY}
       \operatorname{vol}\mathfrak h_{y,YX}=q^{-c_*}.
\end{equation}
\end{lemma*}
\begin{proof}
For a scalar this follows by counting a weak and an opposite
strict ideal with dual measures. In fact the product of the
volumes of the two unit balls on a pair of opposite scalar
entries is $q$. As $t$ varies below $Q_\beta$, only the two
centralizer bounds change, by \eqref{align:rec} and its weak
version. The centralizer grades over $E$ have residue dimension
$f$ per entry. Thus the variation is precisely that of the sum
on the right.

For the value at $Q=Q_\beta<\infty$ let $\gamma$ be the preceding
coefficient of degree $h'=e'f'$, and put $L=e/e'$, $R=f/f'$.
Each old weight is replaced by $LR$ weights at intervals
$b_\gamma-Q$ modulo $1/e'$. These give the complete $L$-grid
with multiplicity $R$ by Corollary~\ref{align:relation}. For a
fixed pair of old weights the sum of the refined ceiling
differences is $LR^2D_e(\delta_j-\alpha_i,Q)$, by
$\sum_{i=0}^{L-1}\lceil a+i/L\rceil=\lceil La\rceil+L-1$.
Here $D_e(a,Q)=-eQ$ since $eQ$ is integral. Consequently the
contribution of that pair in the preceding formula is
\[
        h'(LR)^2 b_\gamma-f'LR^2eQ
          = h b_\beta-feQ
\]
by \eqref{align:powers} at the change. This proves
\eqref{vp:volume} by induction and also covers residue changes.

At the separation $t=y$ we have $\alpha_i=iw$, $\delta_j=jw$
starting at zero. At least one of the two monic initial relations
has nonzero constant coefficient, by coprimality. Its block degree
is divisible by the order of $w$ modulo $e^{-1}\mathbf Z$.
Summing first over this complete grid gives
\[
 \log_q\bigl(\operatorname{vol}\mathfrak j_{y,XY}
             \operatorname{vol}\mathfrak h_{y,YX}\bigr)
             = hrs(b_\beta-y)=-mn\Phi_{\vartheta(\pi_X)}(y).
\]
Indeed $\Phi(t)=(t-b_\beta)/h$ on this interval by the slope
formula, starting at the scalar interval and using
\eqref{align:powers} for continuity. Since the classes are
different, their Euler factors are one and their conductor
excess is $mn\Phi(y)$ by \eqref{swan:law}. Substitution gives
\eqref{vp:product}.
\end{proof}

\subsection{The coefficient at the common flag}

We use the following normalization. Let
$P_+$ stabilize $X$ and let $P_-$ stabilize $Y$. We use normalized
induction with the same ordered Levi on both sides. At relative
parameter zero let $J_{-|+}$ be the raw operator from the first
induction to the second, integrating over lower rectangular
matrices. We use the opposite operator $J_{+|-}$ in the other
direction. We write $\lambda_+,\lambda_-$ for the two Jacquet
functionals with common Whittaker data on both factors. For the
standard upper flag the first uses the exchange of the blocks
and integration over the upper rectangle in the exchanged order.
The second uses the upper rectangle in the original order.
We use self-dual root measures, the upper character given by $\psi_F$
on the sum of the first superdiagonal entries, and the inverse
of that character in the integrals.

\begin{corollary}[Raw local coefficient]\label{vp:analytic}
For unitary supercuspidals of different endo-classes the continued
operators are regular on the unitary axis and adjoint there in the
open-cell norms, and at relative parameter zero
\begin{equation}\label{vp:lc}
 \lambda_+ J_{+|-} =
 \omega_{\pi_Y}(-1)^m
 \gamma(1,\pi_X\times\pi_Y^\vee,\psi_F)\lambda_- .
\end{equation}
The same holds for the interchanged ordering, with the corresponding
signs.
\end{corollary}

\begin{proof}
Theorem~\ref{lc:raw} of Appendix~\ref{lc:section} gives the
identity at relative parameter zero. Different endo-classes exclude a
common inertial line. In the notation of that theorem take
$\pi_1=\pi_X,\pi_2=\pi_Y$ with the same two Whittaker forms in
both open-cell integrals. The exchange matrix is the unsigned
block permutation. This gives precisely \eqref{vp:lc}, also in
equal ranks in positive characteristic.
\end{proof}

\begin{lemma*}[Norm and ratio of functionals]
Under the hypotheses of Corollary~\ref{vp:analytic},
\begin{equation}\label{vp:norm}
   \|J_{-|+}f\|^2=q^{-c_*}\|f\|^2 .
\end{equation}
Writing
$\Gamma_F(B,A)=\gamma(\tfrac12,\pi_X\times\pi_Y^\vee,\psi_F)$,
we have
\begin{equation}\label{vp:ratio}
 \frac{\lambda_+(f)}{\lambda_-(J_{-|+}f)}
       =\omega_{\pi_Y}(-1)^m q^{c_*/2}\Gamma_F(B,A)
\end{equation}
whenever the numerator is nonzero. Both functionals in this
identity may be translated to the same joint flag.
\end{lemma*}
\begin{proof}
The unitary inductions here are irreducible since the two
supercuspidals are on different inertial lines. Thus the composition
of the raw operators is scalar. By the two functional identities,
the modulus of this scalar is $q^{-c_*}$. Indeed
the two factors at $1$ have modulus $q^{-c_*/2}$, since
their conductor excess is $c_*$ and the additive character has
conductor one. Adjointness gives positivity and \eqref{vp:norm}.
Applying \eqref{vp:lc} to $J_{-|+}f$ and using
$\gamma(1,\pi_X\times\pi_Y^\vee,\psi_F)=q^{-c_*/2}\Gamma_F(B,A)$
gives \eqref{vp:ratio}. Right translation commutes with the
intertwiner.
\end{proof}

All the lattices below are at $y$. We use the terminal vectors
$u,u'$ reached by \eqref{vp:propagate} on the two sides.
We take the section $f$ supported on
$P_+(1+\mathfrak h_{YX})$, with value $u\otimes u'$ on the
lower rectangle.

\begin{lemma*}[Open-cell support]
The section $f$ transforms on the strict group by $\chi_{B\oplus A,y}$.
Its image under $J_{-|+}$ is supported on $P_-(1+\mathfrak j_{XY})$.
For $v\in\mathfrak j_{XY}$,
\begin{equation}\label{vp:support}
 (J_{-|+}f)\left(\begin{smallmatrix}1&v\\0&1\end{smallmatrix}\right)
       =\operatorname{vol}(\mathfrak h_{YX})\,u\otimes u'.
\end{equation}
\end{lemma*}
\begin{proof}
The transformation law follows from block factorization and the
direct-sum rule. The lower coordinate in the product of a lower shear $z$
and this upper shear is $(1+zv)^{-1}z$. It belongs to
$\mathfrak h_{YX}$ exactly for $z\in\mathfrak h_{YX}$, as follows
by the inverse fractional transformation. The two diagonal factors
are $(1+vz)^{-1}$ and $1+zv$. Their characters multiply to one
by $J_y$-invariance of the direct-sum character, applied to the
conjugate of the lower shear by the upper one. The modulus factors
are one. This proves \eqref{vp:support}. The squared norm already
accounted for, divided by that of $f$, is the product in
\eqref{vp:product}. Hence by \eqref{vp:norm} the section vanishes
off $P_-(1+\mathfrak j_{XY})$. This argument uses smoothness on
the open cell and the fact that the displayed compact part of
the cell is closed in the flag variety.
\end{proof}

For the joint flag we take successive powers of $B\oplus A$
on $(1,1)$. Let $a_A,a_B$ be the subleading coefficients of $P_A,P_B$.
We define the two comparison maps by
\[
 \begin{aligned}
 L:Y&\longrightarrow X,& A^i1&\longmapsto B^i1 &&(0\le i<n),\\
 L':X&\longrightarrow Y,& B^j1&\longmapsto A^j1 &&(0\le j<m).
 \end{aligned}
\]

\begin{lemma*}[Evaluation at the joint flag]
The maps $L,L'$ have nonnegative degree and their defects are
\begin{equation}\label{vp:graphs}
     BL-LA=T1\otimes\ell_A,\qquad
     AL'-L'B=S1\otimes\ell_B .
\end{equation}
Let $\lambda_X,\lambda_Y$ denote the Whittaker
functionals of Lemma~\ref{vp:row}. Up to the common factor
$\operatorname{vol}\mathfrak h_{YX}$, the two values at the joint
flag are
\begin{align}
 &\psi_F(ma_A)|\det T|^{n/2}
       \lambda_X(\pi_X(T^{-1})u)\lambda_Y(u'),\label{vp:forward}\\
 &\psi_F(na_B)|\det S|^{m/2}\!
       \int_{\mathfrak j_{XY}}
       \psi_F(-\operatorname{tr}((L'B-AL')v))\notag\\[-3pt]
 &\hspace{22mm}\cdot\lambda_X(\pi_X(1+vL')u)
       \lambda_Y\bigl(\pi_Y(S^{-1})
                  \pi_Y((1+L'v)^{-1})u'\bigr)\,dv .\label{vp:reverse}
\end{align}
\end{lemma*}
\begin{proof}
The vector $(1,1)$ is cyclic since the two minimal polynomials
are coprime. Filtered monic division gives the degree bounds.
The maps intertwine the multiplications on all but the last
basis vector, where the defects are $P_A(B)1$ and $P_B(A)1$,
respectively. This proves \eqref{vp:graphs}.
Each defect has degree $-y$ by the powers norm, with the last
coefficient degree at the moving cut given by $-sw-y$ on $Y$ and
$-rw-y$ on $X$. Thus the graph shears belong to
$\mathcal R_y^\times$ on the direct sum.
Monic elimination in the joint flag gives the ordered frames
\[
      g_+=\begin{pmatrix}L&T\\1&0\end{pmatrix},\qquad
      g_-=\begin{pmatrix}1&0\\L'&S\end{pmatrix}.
\]
The first has columns in the order $Y,X$, the second in the order
$X,Y$. Indeed after the first $n$ columns of the joint powers
one uses $P_A,Z_0P_A,\ldots,Z_0^{m-1}P_A$,
where $Z_0$ denotes the polynomial variable. In the other
order one starts the elimination with $P_B$. The two changes
from the joint frame are upper unitriangular with sums of first
superdiagonal entries $ma_A$ and $na_B$. If $g$ is the original
joint frame, the functional at $g$ acts by right translation by
$g^{-1}$. Thus the two factors for returning from $g_+,g_-$ to
$g$ are $\psi_F(ma_A)$ and $\psi_F(na_B)$.

To verify the first formula, we exchange the blocks and remove the
diagonal $T$ of $g_+$. If the old lower variable is $z_0$,
the new one is $z=z_0T^{-1}$. Hence $dz_0=|\det T|^n\,dz$
and normalized induction contributes $|\det T|^{-n/2}$.
The resulting lower shear is conjugated by the
graph of $L$, giving
\[
                  \begin{pmatrix}1+Lz&-LzL\\z&1-zL\end{pmatrix}.
\]
Its lower coordinate belongs to the support exactly for
$z\in\mathfrak h_{YX}$ by the bimodule property of
Lemma~\ref{vp:weak} and the inverse fractional transformation.
On that set its strict character is
$\psi_F(\operatorname{tr}((BL-LA)z))$ by
Proposition~\ref{align:conj}. By \eqref{vp:graphs} this cancels
the character in the integral. For $g_-$ we put $v=-v_0S^{-1}$,
where $v_0$ is the old upper variable. Then
$dv_0=|\det S|^m\,dv$ and the inducing factor is
$|\det S|^{-m/2}$. The conjugated shear has blocks
$1+vL',-v,L'vL',1-L'v$. Its two Levi factors are $1+vL',(1+L'v)^{-1}$.
Its upper coordinate belongs to the support exactly for
$v\in\mathfrak j_{XY}$. The other identity of \eqref{vp:graphs}
gives the stated additive character. This proves
\eqref{vp:forward}--\eqref{vp:reverse}. The compact evaluations
also justify the formulas by continuation from the convergence
domains of the two Jacquet integrals separately.
\end{proof}

\subsection{Changing an extended type}

\begin{proposition}\label{vp:translation}
Let $\xi$ be a character of
$K^\times$ trivial on $1+\mathfrak p_K$, inflated to
$K^\times J^1$ by triviality on $J^1$. If the first inducing
type is replaced by $\Lambda\xi$, the ratio of the new to the old
factor for disjoint full lines is
\begin{equation}\label{vp:eval}
                      \xi\bigl(P_A(B)\bigr)^{-1}.
\end{equation}
There is no condition on the restriction of $\xi$ to $F^\times$.
In particular for a tame determinant twist by $\lambda$ the
ratio is $\lambda(N_{K/F}(P_A(B)))^{-1}$.
\end{proposition}
\begin{proof}
We begin with unitary data. Lemma~\ref{vp:row} identifies the
Whittaker rows for the same inducing vectors. All compact
actions on the initial $J_c$ are unchanged. By
\eqref{vp:propagate} the unshifted row on the terminal weak
group is unchanged. In \eqref{vp:reverse}, $1+vL'$ belongs to
this group by the bimodule assertion. Thus the entire reversed
value is unchanged. We choose initial vectors for which the two
evaluations in \eqref{vp:forward} are nonzero. This is possible
because the translation $T^{-1}$ preserves the inducing space
and all its successive projections. On that space the change of
action of $T^{-1}$ is precisely $\xi(T)^{-1}$. The central sign in
\eqref{vp:ratio} uses the fixed second character only. The conductor
is unchanged by \eqref{swan:law}, proving \eqref{vp:eval}.

All nonunitary parts can be restored by unramified twists.
Indeed $\nu_F(\det T)=msw=-c_*$, so the unramified twist
multiplier from the conductor is exactly the inverse evaluation
on $\det T$. Every unramified character of $K^\times$ factors
through the norm after choosing the appropriate root of its
value on a prime, and the evaluation is independent of the
choice. For a tame determinant twist, restriction to $K^\times$
is composition with the norm and the twist is trivial on $J^1$.
\end{proof}

\begin{lemma*}[Change in the dualized slot]
For disjoint full lines $X,Y$, twist the extended type on $Y$
by a character $\xi$ of $F[A]^\times$ trivial on principal units,
inflated trivially on $J^1$. With the second slot dualized,
the ratio of the new to the old factor is
$\xi((-1)^mP_B(A))$.
\end{lemma*}
\begin{proof}
We apply Proposition~\ref{vp:translation} with $Y$ first and use
the functional equation. The inversion reverses the quotient
and the change of the central character contributes $\xi((-1)^m)$.
This sign is immaterial if $\xi$ is trivial on ground scalars.
\end{proof}

\subsection{Moving a simple character}\label{vp:moving}

Assume $B_0,B_1$ are aligned full rows at depth $z>0$ in powers
coordinates, both with critical depths strictly greater than
$z$. Let $\pi_i$ denote the two supercuspidals and put
$\Delta=B_1-B_0$. We write $K_i=F[B_i]$ and
$\theta_i$ for their simple characters. From here on take
finite-order central characters. We fix finitely many columns whose
contacts with the rows are strictly greater than $z$. By
ultrametricity each contact is the same for both rows.

We choose $c>z$ smaller than their critical depths and all these
contacts, with $c/2$ off the lattice grades.

\begin{lemma*}[The common model]
At $c$ the two weak groups agree and the strict characters differ by
\begin{equation}\label{vp:twist}
                      l(1+v)=\psi_F(\operatorname{tr}(\Delta v)).
\end{equation}
The inducing spaces admit an identification matching the Whittaker
rows and satisfying $\pi_1(j)=l(j)\pi_0(j)$ for $j\in J_c$.
\end{lemma*}
\begin{proof}
For the weak equality, we use the same preceding approximation
and the weak version of the centralizer membership argument in
Lemma~\ref{align:equal}. In detail, the one-block change from
$B_0$ to $B_1$ has the same graded field and critical depth by
Proposition~\ref{align:companion}. A centralizer increment of
degree $s\ge c/2$ commutes with the other coefficient to degree
at least $s-z$. It therefore lies in the other weak lattice.
For scalar coefficients the conclusion is immediate. Since
$c>z$, \eqref{vp:twist} is a character on the entire weak group.
The restrictions of the two inducing spaces to this group are
irreducible and become isomorphic after the twist. Indeed
$J_c/H_c=J^1/H^1$ by the principal-unit description of
Lemma~\ref{vp:row} and the choice of $c$. The two commutator
pairings agree since $l$ is a character. Uniqueness of the
Heisenberg representation now gives an identification with
$\pi_1(j)=l(j)\pi_0(j)$ on the common space. It can be scaled
to match the Whittaker rows. The difference of two companions
has only a last column, so $l$ is trivial on strictly upper
increments.
\end{proof}

\begin{lemma}\label{vp:scalar}
Suppose $T_i\in K_i^\times$ give translations of the same shift
with the same initial map on the common powers space. In the
preceding identification there is a scalar $\alpha(T_1,T_0)$
such that
\[
                 \pi_1(T_1)=\alpha(T_1,T_0)\pi_0(T_0).
\]
It is a character of the group of these pairs. On principal units
it has value $\theta_1(T_1)/\theta_0(T_0)$.
\end{lemma}
\begin{proof}
The ratio $g=T_1T_0^{-1}$ has identity initial map, and
$\nu([B_0,g])\ge-z>-c$ since $T_i$ commutes with $B_i$.
For $1+v\in J_c$ we put $v'=T_0vT_0^{-1}$. By
\eqref{vp:weakcomm} and \eqref{vp:twist}, the extra exponent
on conjugating with $T_1$ instead of $T_0$ is
\[
 \operatorname{tr}\bigl((g^{-1}B_0g-B_0)v'
                              +\Delta gv'g^{-1}\bigr)
            =\operatorname{tr}(\Delta v).
\]
Indeed $g^{-1}B_1g=T_0B_1T_0^{-1}$. This is precisely the
original twist. Schur's lemma on the irreducible common model
gives the scalar. Multiplication of the operators proves the
character assertion. For principal units the individual actions
are scalar by the field restriction of the simple character.
\end{proof}

In the convention of Corollary~\ref{vp:analytic} put
\[
 T_i=P_A(B_i),\qquad S_i=P_{B_i}(A),\qquad
 M_F=\psi_F\bigl(\operatorname{tr}(B_1-B_0)\bigr).
\]
We call $M_F$ the \emph{monic flag correction}. It records the
change in the subleading coefficient when the joint flag is
written in monic powers coordinates.

\begin{theorem}[Variation on a fixed column]\label{vp:variation}
For each of the chosen columns, $(T_1,T_0)$ satisfies Lemma~\ref{vp:scalar},
$S_1/S_0\in1+\mathfrak p_{F[A]}$, and
\begin{equation}\label{vp:variationeq}
 \frac{\Gamma_F(B_1,A)}{\Gamma_F(B_0,A)}
             =M_F^n\,\alpha(T_1,T_0)^{-1}\theta_A(S_1/S_0).
\end{equation}
\end{theorem}
\begin{proof}
We verify that the path for $B_0$ in the common powers space gives
the same weak groups and norms for the perturbed row throughout. At the first cut the polynomial difference has
weight strictly greater than the weight of the monic term, by
\eqref{align:lastcol} at $c$ and $c>z$. In an interval of $r$
blocks the difference has degree in $Z$ less than $r$.
A term of degree $i<r$ increases its excess over the monic
weight by $(r-i)\Delta t$ when the cut increases by $\Delta t$.
Equivalently its contribution to the degree of the last-column
operator gains $(r-1-i)\Delta t$ because the last coefficient
functional has degree $-rw-t$. At the changes the filtrations
agree. Thus $\Delta$ has degree at least $-z$ throughout, and
the two initial relations at every subsequent cut agree.
One can therefore use the same approximations, with the respective
linear perturbations, on the common groups. In particular $l$
remains a character on each weak group. Evaluation on the column
at separation gives the same initial map for $S_0,S_1$.
In the other direction evaluation of the same polynomial $P_A$
on the two companion quotients gives identical graded maps,
because their graded reductions are identical. The backwards
argument following \eqref{vp:trans} preserves these statements
at the original fields.

We use corresponding inducing vectors on the two rows. Formula
\eqref{vp:propagate} propagates the ratio $l$ on their unshifted
Whittaker rows through every projection. Indeed $l$ agrees on
the intersection of the two successive groups and is trivial on
the upper factor. In \eqref{vp:forward}, evaluation after $T_i^{-1}$
is unchanged by projection. Its ratio is
$\alpha(T_1,T_0)^{-1}$ by Lemma~\ref{vp:scalar}.
The graph $L'$ in \eqref{vp:reverse} is identical for the two
rows. It sends the $j$-th powers vector to $A^j1$ even when
$j\ge n$, in which case reduction is by the fixed polynomial
$P_A$. Hence the extra character $l(1+vL')$ cancels the change
in the graph exponent pointwise by
$\operatorname{tr}(\Delta vL')=\operatorname{tr}(L'\Delta v)$.

On the column let $g=S_1/S_0$. This principal unit acts on the
initial vector by $\theta_A(g)$. Its identity initial action at
the terminal cut implies the same at every earlier stage, so it
preserves all the projectors there. It acts by the same scalar
on every terminal weak translate of the chosen vector. Indeed
it commutes with $A$ and has commutator with the terminal
approximation of degree $>-y$, so \eqref{vp:weakcomm} gives
trivial character on its commutator with each weak translate.
The inverse translation in \eqref{vp:reverse} consequently
contributes $\theta_A(g)^{-1}$ to the reversed value.

The remaining volumes and absolute determinants agree in the
two computations, by the common filtrations and contacts.
The column sign in \eqref{vp:ratio} is fixed. The monic flag
contribution in the quotient of \eqref{vp:forward} by
\eqref{vp:reverse} changes by
$\psi_F(-n(a_{B_1}-a_{B_0}))=M_F^n$. This proves
\eqref{vp:variationeq}.
\end{proof}

For fixed columns $D$ and integer weights $m_D$, we call a product
of row variations \emph{balanced} if the weighted product of the
row translations is a unit on each row. Thus the valuation sums
$\sum_D m_D\nu(P_D(B_i))$ vanish for $i=0,1$.

We write $[u]_p$ for the phase modulo roots of unity of order prime
to $p$ and $\langle u\rangle$ for the principal part of a field unit.

\begin{corollary}[Balancing the row translations]\label{vp:balanced}
Let $D$ run through the chosen columns, with integer weights $m_D$.
Suppose
\[
                  U_i=\prod_D P_D(B_i)^{m_D}
                        \quad\text{belongs to }\mathcal O_{K_i}^\times .
\]
With $V_D=\Gamma_F(B_1,D)/\Gamma_F(B_0,D)$ one has
\begin{equation}\label{vp:balancedformula}
 \left[\prod_D V_D^{m_D}\right]_p
  =\left[M_F^{\sum_D m_D\deg P_D}
       \frac{\theta_0(\langle U_0\rangle)}
            {\theta_1(\langle U_1\rangle)}
       \prod_D\theta_D\left(\frac{P_{B_1}(D)}{P_{B_0}(D)}\right)^{m_D}
    \right]_p .
\end{equation}
This phase is independent of the extensions of the types for the
given classes. With the rows obtained by restriction of scalars the
monic correction agrees with the original one for the trace
additive character.
\end{corollary}
\begin{proof}
The initial comparison is common to all columns. Thus the product
of the characters in \eqref{vp:variationeq} evaluates one
$\alpha$ on $(U_1,U_0)$. The Teichm\"uller lifts of the two residues
have the same initial action. Their pair has order prime to $p$,
so its image disappears on passing to the phase class. The
principal-unit formula of Lemma~\ref{vp:scalar} gives the result.
The expression only uses the simple characters on principal
units. For any fixed full class, the full cuspidals are obtained
by the choices of extension on its field line, by the maximal type
classification. Consequently one may compute the balanced
expression on any aligned realizations in these classes by using
the same cuspidals to compare the realizations. The final assertion
is trace transitivity applied to the definition of $M_F$.

For the scalar variant, suppose $a\in F^\times$ is needed to make
$aU_0,aU_1$ units. We multiply the left-hand product inside the
brackets by $\omega_{\pi_0}(a)/\omega_{\pi_1}(a)$ and use $aU_i$
on the right. Indeed $\alpha(a,a)=\omega_{\pi_1}(a)/\omega_{\pi_0}(a)$.
This version removes the dependence on the field-prime values
by exactly the same argument.
\end{proof}

\subsection{Polars of the rectangular lattices}

We make explicit an alternative description needed for descent of
the support. We clear all denominators in the two terminal norms, so
that the meeting depth is $2a$, a ground uniformizer has degree
$D$, and the indices in this subsection are integers.
Let $D_i,D'_i$ be the two opposite lattices of maps of degree
at least $i$, with $D_i$ mapping from the first space to the second.
We put $\mathcal L Z=A_2 Z-ZA_1$ using the actual two terminal
multiplications, and take the polar $\circ$ for
$\psi_F(\operatorname{tr}((\mathcal L Z)W))$.

\begin{lemma}\label{vp:polar}
In these indices the weak and strict rectangles are
\[
 \mathfrak j_{21}=\sum_{i\ge a}
          \bigl(D_i\cap(D'_{i+1})^\circ\bigr),\qquad
 \mathfrak h_{12}=\sum_{i>a}
          \bigl(D'_i\cap D_i^\circ\bigr).
\]
These formulas hold also on a tame coefficient centralizer whenever
the multiplications and the flag data are realized there with the
trace character.
\end{lemma}
\begin{proof}
For ordinary trace the polar of $D_i$ is $D'_{1-i}$ by counting
opposite entries in a splitting basis. The two summands therefore
require respectively
\[
 \nu(\mathcal L Z)\ge-i,\qquad
 \nu(A_1W-WA_2)\ge1-i .
\]
In the weak case start at the cut $2a$ and go to the approximation
at $2i$, taking the coarser term at equality. We write it as $\delta$.
The two multiplications differ from the copies of $\delta$ in
degree at least $-2i$. Hence the commutator of $Z$ with that
approximation has degree at least $-i$. Weak membership at $2i$
puts $Z$ in the weak rectangle at $2a$ by the recursion. All
these tests use the fixed terminal norm on the repeated spaces.
For the strict case we use the approximation at $2i-1$ and
Lemma~\ref{align:membership}, since $i>(2i-1)/2$. This proves
one inclusion.

Conversely the weak lattice is a sum of centralizer entries of
degrees $i\ge u/2$ at successive cuts $u\ge2a$, ending with
the scalar lattice. For such an entry the commutator with the
actual multiplication has degree at least $i-u\ge-i$.
The strict lattice uses $i>u/2$, so $i-u\ge1-i$ instead.
This proves the other inclusion. The proof uses only the
recursion, the degree bounds and ordinary trace duality, so it
applies over the coefficient field with its trace character.
\end{proof}

\begin{lemma*}[Intertwining and the weak commutator]
On $l$ copies of a field line $K$, a sufficiently small positive
cut gives $J^1,H^1$ and the intertwining set $J^1\GL_l(K)J^1$.
For $0<t<Q_\beta$ and a multiplication $D$ with
$\nu(D-\beta)\ge-t$, the commutator pairing on the weak quotient is
\[
  \chi_{D,t}((1+u,1+v))
        =\psi_F(\operatorname{tr}(D[u,v])),
        \qquad u,v\in\mathfrak j_t .
\]
\end{lemma*}
\begin{proof}
At a sufficiently small positive initial cut on repeated full
lines the groups are $J^1,H^1$. The intertwining formula
\cite[\S2.8 and Th.~2.23 at $m=0$]{SS4} gives
$J^1\GL_l(K)J^1$ for $l$ copies of a field line $K$. Indeed
the outside factors at that index are in $J^1$ by the defining
lattices, and $J^1$ and the centralizer both intertwine.
For the simple character this follows by splitting the two
increments into centralizer and preceding parts as in
Lemma~\ref{vp:weak}. For two centralizer entries the character
is trivial on their commutator, and the corresponding trace is
zero. With one centralizer entry and one preceding entry use
\eqref{vp:weakcomm} at the previous cut for the positive
centralizer unit. Its commutator with the preceding coefficient
has degree strictly greater than the negative of that cut.
Adding the perturbation term replaces that coefficient by the
current one, which commutes with the centralizer unit.
For two preceding entries we apply induction and add the linear
perturbation. In the latter case both entries have at least
half the preceding depth. In the mixed case one has that bound
and the centralizer entry has positive degree. More precisely,
for the mixed case the inverse of the centralizer unit stays
inside the trace of \eqref{vp:weakcomm}. Only the final inverse
of the preceding unit is discarded, costing twice its degree
plus the positive centralizer degree. Finally at the current cut
products of three weak increments have degree greater than $t$,
which accounts for $D-\beta$. The expression descends to the
weak quotient because the strict character is invariant.
\end{proof}

\subsection{The displayed multiplications on interior lines}

Here we specify when component polynomials can be evaluated with
the original multiplications. Let $K=F[B]$ have maximal tame
subfield $D$. Let $N/F$ be finite tame normal containing all
conjugates of $D$. For an embedding $i:D\to N$ we put
$L_i=N\otimes_{D,i}K$ and let $B_i$ be the image of $B$.
The field $K/D$ is totally ramified of $p$-power degree. Thus
$L_i$ is a field, and its norm over $F$ is a split sum of shifted
$K$-lines, by the basis argument of Proposition~\ref{align:lift}.
We use ground valuation units throughout this subsection.

\begin{proposition}\label{vp:interior}
The simple-character lift on $L_i$ is realized on the actual
multiplication $B_i$. For $i\ne j$ the two displayed
multiplications $B_i,B_j$ have a common approximation over $N$
and coprime initial relations at their separation. In particular
Proposition~\ref{vp:translation} computes the first-slot twist
there using the component polynomial of the second displayed
multiplication at the first.
\end{proposition}

\begin{proof}
On the repeated $K$-space restrict to the centralizer of $N$.
The algebra $N[B_i]=L_i$ is a field acting by norm translations,
so \cite[(2.3.1)--(2.3.2), (2.3.5) and \S2.4]{Effective}
identifies the character, its groups and the chosen component.
The same argument
on $K$ itself over $D$ gives the first interior. The issue for
a pair is simultaneous choice of the preceding approximation
while keeping $B_i,B_j$ fixed.

At an approximation $\delta$ starting at cut $\rho$,
$Q_\delta>\rho$ and $\nu(B_i-\delta)\ge-\rho$ on the repeated
space. A coefficient multiplication of shift $a$ by an element
of $N^\times$ thus commutes with $\delta$ in degree at least
$a-\rho$. By \eqref{align:crit} its initial map is
$\operatorname{gr}F[\delta]$-linear. We describe how to make
the action commute exactly. The nested graded fields of the
defining sequence are taken inside $\operatorname{gr}K$ by
Proposition~\ref{align:full}. Their maximal tame graded subfields
are the ones generated by the residue field and the value group
of denominator prime to $p$. These inclusions determine actual
embeddings of the corresponding tame fields into $D$. Indeed, we
lift the residue field by its Teichm\"uller representatives, then
choose a prime of the tame subfield whose prime-to-$p$ power is
a residue lift times a ground prime. Its prescribed initial form
determines the lift by the simple-root criterion. In particular
two embeddings of such a field agree if and only if they agree
on its graded field.

We put $E=F[\delta]$ and let $D_E$ be its maximal tame subfield.
The graded actions of $E$ and $N$ on the component agree on
the specified copy of $\operatorname{gr}D_E$. Their graded
compositum is the graded field of $E\otimes_{D_E} N$, by the
split basis argument for the totally ramified $p$-power extension
$E/D_E$. We lift a homogeneous basis over this graded field to get
a model action of $N$ commuting with $E$ and having the original
initial action. To see that the identification can be made
$E$-linear, we take the products of the chosen basis with the
elements of an adapted $E$-basis of $E\otimes_{D_E}N$ and lift
this resulting graded $E$-basis on the given space. An $E$-linear isometry then
matches the two bases.

We write $a_0$ for the model action of $a\in N^\times$. In $N^\times$
we use the group generated by the residue lifts and a prime whose
$e(N/F)$-th power is a residue lift times $\varpi_F$. Modulo
$\langle\varpi_F\rangle$ this gives a finite group $C$ of order
$e(N/F)(|k_N|-1)$, prime to $p$ even if the residue degree
is divisible by $p$. The average
\[
                     g=|C|^{-1}\sum_{a\in C}a a_0^{-1}
\]
is independent of the representatives, is the identity on grades,
and intertwines the two actions. Its commutator with $\delta$
has degree at least $-\rho$. We conjugate $\delta$ by $g$, keeping
$B_i$ fixed. By \eqref{align:transport} this leaves the strict
character with the remaining linear perturbation unchanged.
The new approximation commutes with the actual $N$-action.
Its algebra with $N$ is the field just constructed, whose units
translate the norm. Interior restriction therefore applies to
this approximation also. In particular the strict identity
restricts with the trace character. The critical estimate over
$N$ follows by averaging a centralizer approximation by the same
finite group, preserving all degrees.

These adjustments can be made separately at successive cuts.
Indeed the perturbed character at either cut is the restriction
of the same full character. On the deeper strict group the two
identities divide to give the recursive identity between the
adjusted coefficients. Their difference at a cut of depth $u$
has degree at least $-u$. If the two successive graded fields
over $N$ are equal, a map of degree $t$ commuting with the finer
coefficient to degree $t-u$ has initial map linear over the
coarser field by its strict critical inequality, hence also over
the finer one. This gives the strict critical inequality on the
finer side. If the graded fields differ, we lift a projection linear
over the coarser field but not the finer one. It commutes with
the finer coefficient to degree at least $-u$, so the critical
depth on the finer side is exactly $u$. This accounts also for
a ground change that becomes a same-degree step over $N$.

For distinct $i,j$ we take the first coarser term at which the
embeddings agree on the maximal tame subfield. Its two adjusted
actions identify isometrically as sums of shifted lines over the
same compositum. Their preceding characters match by transfer
and interior restriction on this common component. We write $y$ for
the cut and $\delta_1$ for the term immediately finer on the
ground sequence. The two embeddings differ on its tame part.
A nonzero $N$-linear cross map $Z$ of degree $t$ satisfying
\[
                \nu(B_jZ-ZB_i)>t-y
\]
would have initial map linear over the graded field of $\delta_1$.
Indeed before adjustment the difference between each actual
multiplication and the corresponding copy of $\delta_1$ has
degree strictly greater than $-y$. We apply \eqref{align:crit} on
the repeated ground lines at $Q_{\delta_1}=y$. The adjustments
were the identity on grades. Such linearity is impossible,
since some tame homogeneous element acts by two different
coefficient scalars. On the other hand, a shared irreducible
factor of the two terminal relations would yield precisely such
a cross map. On a common factor take a nonzero homogeneous
intertwiner of the two graded generators, passing to a simple
quotient in the source and a simple submodule in the target if
a power occurs. We lift it to a map $Z$ in the centralizer of the
common coefficient $\delta$. We put $t=\nu(Z)$ and
$D=B_jZ-ZB_i$. Then $\nu(D)\ge t-y$ and $s_\delta(D)$ has
degree $>t-y$ by the intertwining of the initial generators.
The section of \eqref{align:projection} gives a map $R$ of
degree $>t-y$ such that $D-R=[\delta,X]$. By
\eqref{align:crit} we subtract a centralizer map from $X$ to have
$\nu(X)\ge t+Q_\delta-y>t$. For a scalar coefficient we take
$X=0$. Now
\[
 B_j(Z-X)-(Z-X)B_i=R-(B_j-\delta)X+X(B_i-\delta)
\]
has degree $>t-y$, while $Z-X$ retains its nonzero symbol.
This contradicts the cross-map bound. Thus the relations are
coprime, and Lemma~\ref{vp:distance} gives the separation.
\end{proof}

\begin{corollary}[Two ground lines]\label{vp:twointeriors}
Let two ground field lines have a common approximation $\delta$
and coprime symbols at their separation $y$. We write $D_i$ for
the respective maximal tame subfields. Let $N/F$ be finite tame
and choose embeddings of both $D_i$ in $N$. On these components
the actual interior multiplications separate at depth at least
$y$ in ground valuation units. There is equality if the embeddings
agree on the tame part of $F[\delta]$. In particular one may use
the specified component polynomials in the translation formula.
\end{corollary}
\begin{proof}
The adjustments in the proposition use only the indicated
embeddings. Each earlier tame subfield maps into $N$ through the
chosen $D_i$ on that side. Normality of $N/F$ was used to have
all embeddings available at once. All the averages are over
residue lifts and tame ramification representatives.

Suppose first that the embeddings agree on the common tame
part. Both lines have the same adjusted approximation over $N$,
in the sense of transfer to their respective shifted sums.
We verify coprimality without identifying the two corestriction
maps over different base fields. A common factor over $N$ would
give, by the correction in the proof above, a nonzero $N$-linear
map $Z$ of degree $t$ with $\nu(B_2Z-ZB_1)>t-y$ for the two
actual multiplications. We regard it as an $F$-linear map between
the shifted repetitions of the original ground lines, using
the original common coefficient $\delta$ on each side. We write
$B_i=\delta+R_i$ with $\nu(R_i)\ge-y$. Then
$\nu([\delta,Z])\ge t-y$, so the initial map of $Z$ is linear
over $\operatorname{gr}F[\delta]$ by \eqref{align:crit}.
We lift this initial map to a centralizer entry $Z_0$ of degree $t$.
We apply $s_\delta$ over $F$ to
\[
               B_2Z-ZB_1=[\delta,Z]+R_2Z-ZR_1 .
\]
The commutator disappears and replacing $Z$ by $Z_0$ in the
last two terms changes the result only in degree $>t-y$.
Thus $\operatorname{in} Z_0$ intertwines the two ground initial
corestrictions, repeated with the given shifts. Their coprime
relations exclude a nonzero intertwiner by the polynomial
identity expressing one as a sum of multiples of the two
relations. Lemma~\ref{vp:distance} gives equality of contacts.

If the embeddings disagree there, we move out along the common
preceding sequence to the first coarser term where they agree.
The immediately finer term separates them by its tame homogeneous
action, just as in the preceding proof. The corresponding depth
is strictly larger than $y$. In both cases the calculation
leaves the component multiplications fixed.
\end{proof}

\section{Orientation of the residue field}\label{sec:labels}

An isometry of the set in Proposition~\ref{swan:metric} preserves
the degree of a residue extension. For a comparison of two polynomial
values one needs a single identification of the residue fields that
works for \emph{all} second arguments. We obtain it from the pair
factors within one fiber. The argument precedes both tame compatibility
and the comparison of arbitrary multiplicities.

\subsection{An elementary valuation of finite Gauss sums}

Let $k$ be a finite field of order $p^N$ and put $M=p^N-1$.
We choose a prime above $p$ in the algebraic numbers, identify $k$
with the corresponding subfield of the algebraic residue field,
and write $[x]$ for the Teichm\"uller lift of $x\in k^\times$.
We use the valuation $v_p(p)=1$. For an index $i\in\mathbf Z/M\mathbf Z$
we write $s_p(i)$ for the sum of the $N$ base-$p$ digits of its
representative in $[0,M-1]$. Thus $s_p(0)=0$.

\begin{lemma}\label{labels:gauss}
For a nontrivial additive character $\Psi$ of $k$, we put
\[
               G(i)=\sum_{x\in k^\times}[x]^{-i}\Psi(x).
\]
Then $G(0)=-1$, and for $i\ne0$,
\[
                 v_p(G(i))=\frac{s_p(i)}{p-1}.
\]
\end{lemma}
\begin{proof}
The first assertion follows from additive orthogonality. Replacing
$\Psi$ by a nonzero scalar translate changes $G(i)$ by a root of
unity. We may thus use an additive character obtained from the
absolute trace. In particular $G(pi)=G(i)$.

We take positive integers $a,b$ with $a+b<M$. The change of variable
given by the sum of the two additive arguments gives
\[
 G(a)G(b)=J(a,b)G(a+b),\qquad
 J(a,b)=\sum_{x\in k\setminus\{0,1\}}[x]^{-a}[1-x]^{-b}.
\]
The contribution with sum zero vanishes since $a+b\ne0\bmod M$.
Reducing $J$ at the chosen prime gives
\[
 \sum_{x\in k}x^{M-a}(1-x)^{M-b}
                   =-(-1)^a\binom{M-b}{a}\quad\text{in } k.
\]
Indeed the only exponent divisible by $M$ in the expansion is $M$.
If the addition of $a,b$ has no carries, the digits of $a$ are
bounded by the corresponding digits of $M-b$. The binomial
coefficient is nonzero modulo $p$, as follows by factoring
$(1+X)^{M-b}$ into the powers of $1+X^{p^j}$ determined by
those digits. Hence the valuations add at each carry-free addition.
Building $i$ one digit at a time gives
$v_p(G(i))=s_p(i)v_p(G(1))$.

For $M>1$, multiplicative orthogonality gives
$G(1)G(M-1)=[-1]^{-1}p^N$. Since
$1+s_p(M-1)=N(p-1)$ this determines $v_p(G(1))$. For $M=1$
there is only the trivial character.
\end{proof}

\begin{lemma}\label{labels:graph}
Suppose a permutation $\sigma$ of $\mathbf Z/M\mathbf Z$ satisfies
\begin{equation}\label{labels:digits}
       s_p(\sigma(i)-\sigma(j))=s_p(i-j)
                    \qquad\text{for all }i,j .
\end{equation}
Then $\sigma(i)=b+p^u i$ for some $b,u$. If $N=af$, $q=p^a$,
and $\sigma$ commutes with translations by the subgroup of order
$q-1$, the multiplier can be taken to be $q^t$.
\end{lemma}
\begin{proof}
The case $M=1$ is immediate. The directed edges of digit sum one
start at $x$ and end at $x+v$ for
$v\in S=\{1,p,\ldots,p^{N-1}\}$. Nonzero ordered differences
of elements of $S$ are distinct modulo $M$. Their integer
representatives lie in an interval of length
$2(p^{N-1}-1)<M$, and the valuation and sign of an integer
difference determine the smaller exponent and the order of the
two terms. The difference itself then determines the larger exponent.

Consequently $x+v$ and $x+w$, for $v\ne w$ in $S$, have exactly
one common outgoing neighbor, $x+v+w$. We write
$\sigma(x+v)=\sigma(x)+\pi_x(v)$, where $\pi_x$ is a permutation
of $S$. Applying $\sigma$ to this common neighbor gives
$\pi_{x+v}(w)=\pi_x(w)$ for $w\ne v$. Bijectivity gives the
equality for $w=v$ too. Thus the increment at $1$ is constant
since $1$ generates the group. When $S$ has just one element the
same conclusion holds directly. This proves the affine formula.

Translation equivariance gives $p^u\equiv1\bmod(q-1)$.
For $q>2$ the order of $p$ modulo $p^a-1$ is $a$, since
$0<p^j-1<p^a-1$ for $0<j<a$. For $q=2$ we have $a=1$.
\end{proof}

\subsection{The integral for one parameter field line}
Let $R=F[\beta]$ be a parameter field of degree $n$ and realize a
simple character on the chain of fractional ideals of $R$, on a
single $R$-line. We write $\mathbf J=R^\times J^1$ for its extended
type group and $\Lambda$ for a unitary extended maximal simple type.
Its twists by characters of $R^\times$ trivial on $1+\mathfrak p_R$
use the extension of such characters to $\mathbf J$ trivial on $J^1$.
We recall the local Whittaker data needed in this calculation.
We use the basis $1,\beta,\ldots,\beta^{n-1}$, the linear form $\ell$
of last coefficient and the upper unitriangular group $U$ for that
basis. Lemma~\ref{vp:row} gives the nonzero Whittaker functional
on $\Lambda$ for $U\cap\mathbf J$ in precisely this flag.
The calculation below uses this property and the fact that
$J^1-1$ strictly raises the lattice chain. We compute the gamma
factor directly in the specified flag.

\begin{lemma}\label{labels:line}
Let $\pi_0$ and $\pi_\xi$ be obtained by compact induction of
$\Lambda$ and $\Lambda\xi$. With the flag just specified, put
$\Psi_R=\psi_F\circ\ell$. Then
\begin{equation}\label{labels:tate}
 \gamma_F(s,\pi_\xi\times\pi_0^\vee,\psi_F)
       =\omega_{\pi_0^\vee}(-1)^{1-n}\gamma_R(s,\xi,\Psi_R).
\end{equation}
In particular, for $\xi$ of finite order with nontrivial residue
restriction, the valuation of the central constant is the valuation
of the normalized residue Gauss sum, with the character in the
Tate functional equation.
\end{lemma}
\begin{proof}
We use a Whittaker functional $\lambda$ of norm one on $\Lambda$.
It is the same for $\Lambda\xi$. Indeed an element of
$U\cap\mathbf J$ fixes the first vector. Writing it as $zy$ with
$z\in R^\times$, $y\in J^1$, its value on $1$ implies
$z\in1+\mathfrak p_R$. Let $v_i$ be an orthonormal basis. In
the two compact inductions take Whittaker functions supported
on $U\mathbf J$, with values on $\mathbf J$ given by
$\xi(g)\lambda\Lambda(g)v_i$ and
$\overline{\lambda\Lambda(g)v_i}$. These are obtained by applying
the Whittaker functional to the functions supported on the inducing
subgroup, using the quotient integral over
$(U\cap\mathbf J)\backslash U$. Its normalization is chosen so
the compact open subgroup has measure one. The sum of the products
on $ug$ is
\[
            \xi(g)\sum_i|\lambda\Lambda(g)v_i|^2=\xi(g).
\]
It vanishes off $U\mathbf J$. We may sum the functional equations
because their scalar is the same for every $i$.

We identify the column space with $R$ in the powers basis and row
space with $R$ by $x\mapsto\ell(x\,\cdot)$. The matrix of
$\ell(xy)$ has antidiagonal entries one and zeros before that
antidiagonal. Its determinant is a unit, so the self-dual measures
for the two Fourier transforms agree. We use the row test corresponding
to $\mathbf1_{1+\mathfrak p_R}$. This function and its Fourier
transform are invariant under multiplication by $1+\mathfrak p_R$.

We write $g=yz$ with $y\in J^1$ and $z\in R^\times$. The last row
of $g$ represents $z$ up to principal units. Indeed the error in
$\ell\circ y-\ell$ has strictly higher degree in the dual chain,
and multiplication by $x$ shifts the degree of $\ell$ by $\nu(x)$.
The first column of $g^{-1}$ represents $z^{-1}$ up to the same
units. Also $|\det_F g|_F=|z|_R$. In the transformed integral
we make the substitution $T(g)=w_n{}^tg^{-1}$, where $w_n$ is the
reversing matrix. Although $T(1)=w_n$, we have
\[
            T(ug)=(w_n{}^t u^{-1}w_n)T(g)\qquad (u\in U).
\]
The automorphism $u\mapsto w_n{}^tu^{-1}w_n$ of $U$ preserves
Haar measure because it is involutive. Inverse transpose is also
an involutive automorphism of the ambient group and left
translation by $w_n$ preserves its Haar measure. The quotient
integration formula therefore shows that $T$ induces a
measure-preserving involution of $U\backslash\GL_n(F)$.
The two Whittaker factors return to the original ones, while
the transformed row test is evaluated at the first column of
$g^{-1}$, since the last row of $w_n$ is the first coordinate
row.

The quotient on the support is $(U\cap\mathbf J)\backslash
\mathbf J$. Pushing its measure to $R^\times/(1+\mathfrak p_R)$
gives a constant multiple of multiplicative Haar measure. This
multiple is the same in both integrals. We have obtained the
direct Tate integral of $\xi$ at $s$ and the dual one of $\xi^{-1}$
at $1-s$, by inversion in $R^\times$ in the latter. The direct
integral is nonzero. Comparing the Tate equation with
\cite[p.~391, (2.7)(iii)(1)]{JPSS} gives \eqref{labels:tate}.
For a ramified tame character the two $L$-factors are one and the
central Tate sum is a residue Gauss sum divided by $|k_R|^{1/2}$,
up to a root of unity. This follows also by decomposing
$\mathcal O_R^\times$ into its residue cosets in the Tate integral.

The linear form used here avoids a separability condition on $R/F$.
Its pairing is nonsingular by the determinant computation, even
when the field trace would vanish.
\end{proof}

\subsection{A common orientation for all tests}\label{labels:orientation}
We use one of the lists of \S\ref{sec:swan}. Let $X$ be at the
minimum rank $n=df$ for its assigned class, so that $d$ is the
ramification index and $f$ the residue degree. Its stabilizer
field $D$ is unramified of degree $f$. We work first with a class
for which its assignment is made by descending the supplied
totally wild class over $D$. The case of a fixed point descended
from a larger splitting field will be addressed separately.
We write $q=|k_F|=p^a$, $k=k_D$, $N=af$ and $M=p^N-1$.
Choose a constituent $\alpha$ of $X|_{P_F}$ and a finite-image
extension $\eta$ over $D$. Fix a uniformizer $\varpi_F$. For
$i\in\mathbf Z/M\mathbf Z$ let $\lambda_i$ be trivial on $\varpi_F$
and have residue character $x\mapsto[x]^{-i}$. We put
\[
                  X_i=\Ind_{D/F}(\eta\lambda_i).
\]
Let $R'$ be a field line for the inducing type of $C_F(X_0)$.
Identify its maximal unramified subfield with $D$. On this line
we index the twists of that type by
$\lambda_j\circ\Nr_{R'/D}$ as in Lemma~\ref{labels:line}.

\begin{lemma*}[Residue indices]
Modulo unramified twists, the $X_i$ and the indicated types each
parametrize their respective fibers without repetition. Thus $C_F$
induces a permutation $i\mapsto\sigma(i)$ of $\mathbf Z/M\mathbf Z$.
\end{lemma*}
\begin{proof}
A finite-image $\eta$ exists after an unramified twist, since a
power of Frobenius centralizes inertia on the representation and
hence acts by a scalar.
By Theorem~\ref{w:ind} the $X_i$ are precisely the parameters of this
class in degree $n$, up to unramified twists. In fact the stabilizer
of the chosen $\alpha$ is already $W_D$, so there is no residual
Frobenius quotient on the indices.

By Proposition~\ref{swan:metric} the actual class
$\vartheta(C_F(X_i))$ is independent of $i$. The base
representation has central character of finite order by PP2.
The type classification in multiplicity one identifies its fiber
modulo unramified twist with the characters of $k_{R'}^\times$.
Our parametrization exhausts these characters without repetition
because on the residue field the norm raises elements to the
$d$-th power, relatively prime to $M$. Unramified twists of the
ground group give arbitrary unramified changes on the field
line since taking an $f$-th power on $\C^\times$ is surjective.
After the two origins are chosen, PP1 and PP2 give a permutation
$i\mapsto\sigma(i)$ between these sets.
\end{proof}

\begin{proposition}\label{labels:orient}
With the one-line Whittaker realization of Lemma~\ref{labels:line},
there are $b$ and $t$ such that
\[
                         \sigma(i)=b+q^t i\pmod M.
\]
Thus one may orient $k_{R'}$ once so that all increments of indices
are the same on the two sides.
\end{proposition}
\begin{proof}
For $M=1$ the assertion is immediate. For $M>1$ we compare ordered pairs
$X_i\otimes X_j^\vee$ with $i\ne j$. By Mackey decomposition the
terms over $D$ are indexed by the embeddings of $D$ over $F$.
For a nonidentity embedding the two wild constituents are
inequivalent. Thus the tensor product on this term has no
$P_F$-invariants. For the identity term, Schur's lemma isolates
the scalar line in $\eta\otimes\eta^\vee$. Its complement likewise
has no wild invariants. The characters twisting these complements are tame.
By the arithmetic tame twisting formula
\cite[Th.~4.6]{DH}, as stated in \cite[\S2.1]{BHtwist},
their changes in central epsilon factors are roots of unity.
Induction constants are independent of $i,j$. The scalar line
contributes the Tate constant of $\lambda_{i-j}$.

On the actual class, Lemma~\ref{labels:line} gives a Tate
constant with residue index $d(\sigma(i)-\sigma(j))$.
Only ratios of unramified adjustments occur. These are of finite
order since the prescribed central characters are finite by
PP2, the chosen base character is finite on the center, and
the residue twists above are finite. The restriction of an
unramified adjustment to the center raises its ground value to
the $n$-th power. Both residue fields have order
$p^N$. The Tate equation uses the same choice of inversion for the
two multiplicative characters. The sign of both indices can therefore
be reversed simultaneously by interchanging the two tests.

Both $L$-factors for the nontrivial residue twist are trivial.

By equal-rank PP3, taking the quotient for two ordered pairs and using
Lemma~\ref{labels:gauss} shows that
\[
    s_p\bigl(d(\sigma(i)-\sigma(j))\bigr)-s_p(i-j)
\]
is constant for $i\ne j$. This reasoning only takes valuations
of quotients of Gauss sums and roots of unity. Summing over all
ordered distinct pairs shows that the constant is zero. Multiplying
by $d$ cyclically permutes base-$p$ digits modulo $p^N-1$, so
\eqref{labels:digits} holds. Translation by a tame character of
$F^\times$ acts by its residue norm pullback from $k_F$ on both
indices, by PP2 and norm transitivity. Such translations form
the subgroup of order $q-1$. Lemma~\ref{labels:graph} proves the
assertion.
\end{proof}

\subsection{The residue of a polynomial value}\label{labels:poly}
For a full parameter field $R$ as above and $z\in R^\times$ we put
\[
             B_R(z)=\overline{z^d\varpi_F^{-d\nu_F(z)}}\in k_R^\times,
                  \qquad \nu_F(\varpi_F)=1 .
\]
Here and below $\nu_F$ denotes also its extension to the fields
in question. The integer $d\nu_F(z)$ is the valuation of
$\Nr_{R/D}(z)$ over $D$. We have
\begin{equation}\label{labels:norm}
 B_R(z)=\overline{\Nr_{R/D}(z)\varpi_F^{-d\nu_F(z)}} .
\end{equation}
Indeed, after taking $d$-th powers this is the formula for the norm
of a unit in a totally ramified extension. Raising to the $d$-th
power is injective on the residue group.

The following form of the translation formula recovers the
residues from the local constants.

\begin{corollary}[Translation of the first type]\label{labels:translation}
Let $\beta,\gamma$ be full lines of distinct endo-classes with
a common simple approximation and representatives whose first
different graded relations are coprime. For the pair with the second slot dualized, changing the
extension of the first type by a character $\xi$ of $R^\times$
trivial on principal units changes the local constant by
$\xi(P_\gamma(\beta))^{-1}$. The same prescription holds on the
interior field lines over a tame splitting field, with the
corresponding component polynomials and with the first multiplication
held fixed. The assertion uses the monic convention for the Whittaker
flag and the same ordering in both calculations.
\end{corollary}
\begin{proof}
On the chosen lines this is Proposition~\ref{vp:translation}.
Interior restriction means that the same calculation is made over
the coefficient field on a component. Proposition~\ref{align:simul} and
the adjustment of the coefficient action in \S\ref{sec:supply}
give the unramified realizations used here. The verification for two distinct components
of a common tame orbit is Proposition~\ref{vp:interior}.
It uses only the split calculation of \S\ref{vp:sec}.
\end{proof}

The fixed first multiplication is essential here. Varying the
representative for each second entry without tracking its normalized
residue would prevent use of the common orientation.

\begin{proposition}\label{labels:extract}
Let the two stabilizer fields $D,D_2$ of the full entries be
unramified, with $D_2\subseteq D$. Suppose the interior classes
over $D$ on the assigned lines are those of the supplied totally
wild parameters. We write $\beta,\gamma$ for the assigned
multiplications and $\beta',\gamma'$ for the actual ones, chosen
as in Corollary~\ref{labels:translation}. Then, with the orientation
of Proposition~\ref{labels:orient},
\begin{equation}\label{labels:target}
             B_R(P_\gamma(\beta))=B_{R'}(P_{\gamma'}(\beta')) .
\end{equation}
\end{proposition}
\begin{proof}
We vary the first inducing parameter by $\lambda$ of $k_D^\times$
extended to be trivial on $\varpi_F$. On the arithmetic side
we induce that row from $D$ with the second factor restricted to $D$.
There is one factor for each embedding of $D_2$ into $D$.
We write $p_{\gamma,\iota}$ for the corresponding polynomials over $D$.
By PP2, PP3 over $D$, and the translation formula, the total change is
\[
 \prod_{\iota}\lambda\bigl(\Nr_{R/D}p_{\gamma,\iota}(\beta)\bigr)^{-1}
         =\lambda\bigl(\Nr_{R/D}P_\gamma(\beta)\bigr)^{-1}.
\]
The equality is the product of the component polynomials, retaining
their two structure maps. The induction constants have canceled.

By Proposition~\ref{labels:orient}, the actual change of type is by a
character with the same residue restriction as
$\lambda\circ\Nr_{R'/D}$. Their quotient is unramified and trivial
on $F^\times$. For the latter assertion we use PP2 and the determinant
formula for induction. The change in the determinant on $F^\times$
is $\lambda^d|_{F^\times}$, also the restriction of the displayed
norm pullback. The unramified quotient therefore has order dividing
$e(R'/F)=d$. We apply Corollary~\ref{labels:translation} on the actual
lines over $F$. Comparing prime-to-$p$ parts by PP3 over $F$ gives
the same evaluation for every $\lambda$. Equation~\eqref{labels:norm}
and separation by characters of $k_D^\times$ prove the assertion.
\end{proof}

We need a variant for the two assignments of
\eqref{type:two}. Both full entries are now totally wild, but the
assigned classes are obtained by descent from a possibly larger
tame Galois field $L$. In this case a norm power equal to $[L:F]$
need not act injectively on residue units.

\begin{lemma}\label{labels:include}
Let $V$ be a Weil representation with no wild inertia invariants.
We define $c_F(V,\psi_F)\in F^\times/(1+\mathfrak p_F)$ by the tame
variation law
\[
 \varepsilon_F(s,V\chi,\psi_F)/\varepsilon_F(s,V,\psi_F)
                         =\chi(c_F(V,\psi_F))^{-1}.
\]
Then $c_L(V|_{W_L},\psi_L)$ is the image of $c_F(V,\psi_F)$
under inclusion for every finite tame extension $L/F$.
\end{lemma}
\begin{proof}
The theorem in \cite[\S2.1]{BHtwist} gives the displayed inverse
convention, and \cite[Cor.~2.2]{BHtwist} gives precisely the
inclusion under tame restriction. To verify the determinant in
this convention, we apply
\cite[Th.~4.6 and \S\S4.7--4.8]{DH} to a virtual tame
representation $U$ of rank zero. The upper break bound for $U$
is zero, strictly less than half the smallest break of $V$
since $V$ has no wild invariants. The rank-zero change is
$\det U(c_F(V,\psi_F))^{-1}$. We apply this with
$U=\Ind_{L/F}(\chi-\mathbf1)$ for a tame character $\chi$ over $L$.
The tensor identity and dimension-zero induction identify the result
with the variation over $L$. In the determinant of the virtual
induction the permutation determinants cancel, leaving
$\chi|_{F^\times}$ by reciprocity and transfer. Since $\chi$ is
arbitrary, the claimed inclusion follows.
\end{proof}

\begin{lemma*}[Descent of the residue comparison]
For two distinct totally wild classes in \eqref{type:two},
the identity \eqref{labels:target} holds also when their assigned
classes are obtained by descent from $L$.
\end{lemma*}
\begin{proof}
We apply Lemma~\ref{labels:include} to the tensor product of the two totally wild
parameters with the second dualized. The wild restrictions are
distinct. The two twisting elements are computed by PP2--PP3 and
Corollary~\ref{labels:translation}, downstairs on the actual lines and
upstairs on the extensions of the assigned lines. The norm of a
ground element in an extended field line is its original norm
viewed in $L$, since it is the determinant of a scalar extension.
A totally wild field line stays a field and the original full
polynomials remain irreducible. Thus the two ground norms agree
modulo $1+\mathfrak p_L$, hence modulo $1+\mathfrak p_F$.
This proves \eqref{labels:target} in this case as well. The same
argument compares the entire twisting elements and avoids taking
roots in either residue group.
\end{proof}

\section{The last proper change of degree}\label{sec:leading}

We show that the oriented residue comparisons of
\S\ref{sec:labels} determine the last proper change of degree once
the earlier classes are fixed. Within each remaining ball the
comparison acts by a translation on the next graded line. These
are the inputs for the separation and rigidity arguments in
\S\S\ref{tame:sec}--\ref{sec:rigid}.

For the assignments of \S\ref{sec:swan}, $A^\#$ denotes the
actual class belonging to the assigned class $A$. We use the same
notation for the respective representatives. Every class in this
section has degree a power of $p$.

\subsection{Successive residue generators}

We first describe the local structure of the balls of classes
without imposing any condition on the assignment $A\mapsto A^\#$.
We retain the notation $P_\gamma,\ell_\gamma,b_\gamma$ of
\S\ref{align:powersec} and the convention $\nu_F(\varpi_F)=1$.
In particular
\[
 b_\gamma=-\inf_{z\ne0}
          \{\nu_F(\ell_\gamma(z))-\nu(z)\}.
\]
Here $\nu$ extends $\nu_F$ to $F[\gamma]$, and $\nu_F(0)=+\infty$.

Let $E_0=F,E_1,\ldots,E_s$ be the fields of the successive
proper changes, from coarser to finer, with multiplications
$\alpha_0,\ldots,\alpha_s$ and depths $y_1>\cdots>y_s>0$.
We include intermediate changes of unchanged degree in the
corresponding representatives. For $1\le i\le s$ put
\[
  w_i=b_{\alpha_{i-1}}-y_i,\qquad
  c_i=\operatorname{in}_{w_i}P_{\alpha_{i-1}}(\alpha_i),\qquad
  L_i=\frac{e(E_i/F)}{e(E_{i-1}/F)} .
\]

\begin{proposition}[Comparison of simple approximations]\label{leading:local}
For full representatives along this sequence the following hold.
\begin{enumerate}
\item The graded fields are nested. The element $c_i\ne0$
generates $\operatorname{gr}E_i$ over $\operatorname{gr}E_{i-1}$,
and $w_i$ has order $L_i$ modulo the previous value group.
Evaluation on any finer representative retains $c_i$.
\item Two classes of the same degree with the same coarser
truncation admit realizations over the same earlier sequence, with
a prescribed realization on the first side. At the last proper
change $y$ the leading relations on these realizations are the
minimal homogeneous relations of their symbols. Equal relations
give distance strictly less than $y$, after conjugating the
realizations at that level.
\item Below that change, distance $x>0$ on a fixed full ball is
a multiple of $1/d$, where $d=e(E_s/F)$. At distance at most $x$
one can align the multiplications, keeping the center fixed.
The initial value of the defining polynomial of the center on the
second line in degree $b_{\alpha_s}-x$ is the coordinate on the
quotient by distance strictly less than $x$. Every value on this
graded line occurs. Evaluation of polynomials of degree below the
full degree preserves their initial forms in these identifications.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i), we take a defining sequence on a field line and combine
the steps of unchanged degree using Lemma~\ref{align:equal}.
Proposition~\ref{align:full} and Corollary~\ref{align:relation}
give the assertions on graded extensions. At any successive finer
cut the change in the defining multiplication has strictly higher
degree than the previous perturbation, so the powers norm retains
the earlier initial value. Part (ii) follows from
Proposition~\ref{align:start} and Lemma~\ref{align:coprime}.
In (ii) it suffices to conjugate the characters at the single
indicated level. One need not identify the two parameter fields as
filtered extensions of $F$. In particular a common earlier field in
this argument is a common field acting on the underlying vector
space at the coarser cut.

For (iii), we use Corollary~\ref{align:first} and the last-column
identity \eqref{align:lastcol}. On a common field of full degree the
new relation has degree one. Its coordinate is the last-column
coordinate of the corestricted difference, a scalar in the common
graded field. Equal coordinates give distance
strictly smaller than $x$ by Lemma~\ref{align:coprime}.
Conversely two distinct coordinates give distinct linear
relations at the cut $x$, hence coprime ones. By
Lemma~\ref{vp:distance} they have distance exactly $x$.
More explicitly, in that proof the test on field units of
index $dx$ pairs the difference of the corestrictions with
the opposite grade by \eqref{align:projection}. The centralizer
is the field itself and its conjugation fixes that grade.
The two outer factors preserve the test by the factorization
and the linear trace cancellation there. Thus no conjugacy of
the common truncation can identify unequal coordinates.
The coordinate is intrinsic for the chosen identification.
Finally the single-block construction in
Proposition~\ref{align:companion} realizes every value and
\eqref{align:powers} gives the evaluation assertion.
\end{proof}

For a nonzero homogeneous $v_i\in\operatorname{gr}E_{i-1}$ of degree
$L_i w_i$, let $a_i=c_i^{L_i}/v_i$. We call $a_i$ the residue
generator. Its normalization depends on $v_i$, always chosen
identically in the two calculations.

\begin{lemma*}[Relation of a residue generator]
The degree-zero part of $\operatorname{gr} E_i$ is $k_{E_{i-1}}(a_i)$.
If $m_i$ is the minimal polynomial of $a_i$ over $k_{E_{i-1}}$ and
$r_i=\deg m_i$, the leading monic relation in
$Z=\operatorname{in}P_{\alpha_{i-1}}$ is
\begin{equation}\label{leading:poly}
                       v_i^{r_i}m_i(Z^{L_i}/v_i).
\end{equation}
It has degree $L_i r_i=[E_i:F]/[E_{i-1}:F]$.
\end{lemma*}
\begin{proof}
Two powers of $c_i$ can be brought to the same degree by multiplying
by homogeneous coefficients over $E_{i-1}$ exactly when their
exponents agree modulo $L_i$. Thus degree-zero ratios are generated
by $a_i$ over $k_{E_{i-1}}$, and the ramification ratio is $L_i$.
Consequently the graded degree is $L_i r_i$. The monic polynomial
\eqref{leading:poly} annihilates $c_i$ and has this degree.
\end{proof}

\begin{proposition}\label{leading:fix}
Suppose that $A$ has degree $n>1$, that its proper predecessors are
fixed by $\#$, and that the distance and degree comparisons of
\S\ref{sec:swan} hold. Suppose also that \eqref{labels:target} holds
with each predecessor as second argument, for representatives chosen
as in Proposition~\ref{leading:local}. Then
\[
                       \mathbb A_F(A,A^\#)<y_s.
\]
Under the common identification of the graded fields through the
last proper step, the orientation of
\S\ref{labels:orientation} agrees with the resulting identification
of residue fields.
\end{proposition}
\begin{proof}
We write $y=y_s$ and $d=e(E_s/F)$. The last depth is the distance
to the nearest class of smaller degree in the list. Indeed at a
smaller noncritical radius every degree in the ball is divisible
by the full degree. At $y$ the predecessor itself is present.
The predecessor is fixed, so the same argument and the isometry
put $A^\#$ over the same coarser datum at $y$.

We realize the two top lines with these fixed earlier data. Two
identifications of their residue fields can differ by a single
power of $q$-Frobenius. This power, say $\phi$, is independent
of the earlier column used for the comparison. We prove first
that it fixes $k_{E_{s-1}}$. For $i<s$, evaluation of the
polynomial of $\alpha_{i-1}$ on either top line has the same
initial form $c_i$. By \eqref{labels:target}, $\phi$ fixes
\begin{equation}\label{leading:generator}
  \frac{c_i^d}{\operatorname{in}(\varpi_F)^{dw_i}}
   =\frac{v_i^{d/L_i}}{\operatorname{in}(\varpi_F)^{dw_i}}\,
                          a_i^{d/L_i}.
\end{equation}
The first factor on the right belongs to $k_{E_{i-1}}$.
Starting with $k_F$, the induction follows because $d/L_i$ is a
power of $p$ and $a_i$ generates the residue extension. This also
covers a step with no residue extension.

At $i=s$ denote the two symbols by $c,c'$. Equation
\eqref{leading:generator} on the two lines now identifies their
residue generators up to the automorphism $\phi$ over
$k_{E_{s-1}}$. Their minimal polynomials over that field coincide.
By \eqref{leading:poly} their leading graded relations agree.
Proposition~\ref{leading:local}(ii) proves the strict inequality. After
the two symbols have been identified, the same calculation for
$i=s$ shows that the remaining Frobenius fixes the last residue
generator as well. It is therefore the identity.
\end{proof}

For the case of \eqref{type:two} on totally wild classes, the
orientation is already fixed over $k_F$. For a free orbit over
an unramified extension of degree $p$, one uses
Proposition~\ref{labels:extract} on that extension. In both
applications the assigned interiors needed for
\eqref{labels:target} are defined over the single splitting field,
so this argument precedes \eqref{eq:tl}.

\subsection{Motion within a fixed ball}
We write $\beta$ for a full multiplication in the resulting common
ball. Let $0<x=j/d<y$, and consider a closed $x$-ball consisting
of full classes of the given degree. We orient it using its coarser
data as above. For $U$ represented by $\beta_U$ in this ball we put
\[
 c(U)=\operatorname{in}_{b_\beta-x}P_\beta(\beta_U).
\]
We identify each graded line with the one at the center.

\begin{lemma*}[Difference of two coordinates]
For every $U,V$ in the ball,
\begin{equation}\label{leading:diff}
        \operatorname{in}_{b_\beta-x}P_{\beta_V}(\beta_U)
                                   =c(U)-c(V).
\end{equation}
\end{lemma*}
\begin{proof}
The polynomial $P_{\beta_V}-P_\beta$ has degree less than $n$. Its value on
$\beta_V$ is $-P_\beta(\beta_V)$, and its initial value on
$\beta_U$ is unchanged by Proposition~\ref{leading:local}(iii).
\end{proof}

\begin{corollary}\label{leading:translation}
Suppose the closed ball is stable under $\#$ and the oriented residue
comparison holds throughout it. Then one element $\Delta$ of its
coordinate line satisfies
\[
                         c(U^\#)=c(U)+\Delta
\]
for every $U$ in the ball.
\end{corollary}
\begin{proof}
For distinct coordinates the valuation of the difference in
\eqref{leading:diff} is fixed. In the common graded field the
normalized $d$-th powers of the two differences coincide by
\eqref{labels:target}. Frobenius powers are injective on the graded
field, so the differences coincide. Equal coordinates remain equal
by the isometry. Fixing one $V$ gives the assertion.
\end{proof}

In particular, in a family with a largest moving index $j$ every
closed ball at that index is stable. Its open subballs all move by
the same translation, possibly zero. This conclusion says nothing
yet about the equality of translations on two distinct closed balls.
The balanced variations below will compare those translations.

\section{Balanced products and mixed variations}\label{tame:sec}

Let $F$ be any one of the ground fields under consideration and
$P/F$ its unramified extension of degree $p$. The difficulty
in proving (TL) concerns a totally wild parameter $\rho$ of dimension
$d=p^k$ when no pair comparison in rank $pd$ is available. Inducing
$\rho|_{W_P}$ would cost precisely that rank. We shall instead induce a
representation of the degree of the last proper approximation to the
disputed class. Two features of the argument are important. A tame
extension separates the coefficients of a polynomial difference, and
the induction formula is applied to just one member of a pair.
We prove the realization and variation formulas for this argument
in Proposition~\ref{tame:realization}, Corollary~\ref{tame:variations}
and Proposition~\ref{mixed:prop}. The balanced formula also supplies
the character invariant in \S\ref{sec:rigid}.

\subsection{The two assignments of classes}\label{tame:assign}

For an irreducible representation $\alpha$ of wild inertia fixed by
$W_F$, let $A$ be the descent to $F$ of $\mathcal D_P(\alpha)$, and put
$A'=\mathcal D_F(\alpha)$. These are the assigned and actual classes of \S5.4 for
an extension of $\alpha$. For a free orbit of $p$ totally wild
classes of degree $h$ over $P$, take the inverse under $\mathcal D_P$
of one member and extend it to a representation $\tau$ of $W_P$.
Its assigned class is the descent of the orbit. For $ph\le d$
its actual class is the endo-class attached by $C_F$ to
$\Ind_{W_P}^{W_F}\tau$.

\begin{lemma*}[The two descents]
The invariant case gives a unique totally wild descent. In the free
case the descent has ramification index $h$ and residue degree $p$,
and $\Ind_{W_P}^{W_F}\tau$ is irreducible of degree $ph$.
In each list the assigned class determines the actual class.
\end{lemma*}
\begin{proof}
The map $\mathcal D_P$ is equivariant and bijective. For uniqueness,
count the factors of the parameter field after tensoring
with $P$. The parameter field of a totally wild lift has residue degree one over $P$.
If it is invariant, there is one factor and the class downstairs is
totally wild. If its orbit has size $p$, the class downstairs has residue
degree $p$ and the same ramification index as a single factor.
In the free case the conjugate wild restrictions of $\tau$ are
distinct, proving irreducibility and the degree assertion.
No compatibility of $C_F$ with induction is needed.
Corollary~\ref{swan:small} shows that the actual class depends only
on the assigned class. On the totally wild list through $d$ we use
the observation following that corollary. The longer list
\eqref{swan:small-list} will only be used with $h\leq d/p$.
\end{proof}

We retain the conventions of \S\ref{align:sec}. A proper predecessor
is a realization of strictly smaller degree at a preceding stage of
simple approximation. We use the same letter $D$ for the realization and its defining
multiplication. We write $P_D$ for its monic minimal polynomial,
$K_D=F[D]$, $\theta_D$ for the character on $1+\mathfrak p_{K_D}$,
and $\ell_D$ for the last coefficient in the powers basis starting
at $1$. All field valuations here extend $\nu_F(\varpi_F)=1$. We put
\[
 b_D=-\nu(\ell_D),\qquad
 \nu(\ell_D)=\inf_{u\ne0}\bigl(\nu_F(\ell_D(u))-\nu(u)\bigr).
\]
On a scalar line $b_D=0$. The additive character $\psi_F$ is trivial
on $\mathfrak p_F$ and nontrivial on $\mathcal O_F$. We use trace pullback
in every extension. For a tame extension this convention again gives a
character of conductor one.

For a predecessor $E=F[\gamma]$ of degree $h$ and a change
at depth $y$, we use the polynomial filtration
\[
 Z=P_\gamma,\qquad w=b_\gamma-y,\qquad
 \nu_w\left(\sum g_i Z^i\right)=
       \min_i\{\nu(g_i(\gamma))+iw\},\qquad \deg g_i<h .
\]
For a full realization $A$ of the assigned class put $N=\deg P_A/h$.

\begin{proposition}[Last proper approximation]\label{tame:leading}
Suppose the assigned class agrees with the actual class at every
proper predecessor. In the following two cases the classes have
the same degree, ramification index, residue degree and graded
relation at the last proper change. If distinct, they admit aligned
full realizations $A,A'$ of critical depth at least $y$, over a
common totally ramified predecessor $E$ with $Q_\gamma>y>0$.
\begin{enumerate}
\item For a totally wild class of degree $d$, $N=L=d/h>1$.
The value of $w$ has order $L$ modulo $h^{-1}\mathbf Z$. The initial
polynomial of $P_A$ is $Z^L-c$ with $c$ homogeneous nonzero of
degree $Lw$ over $E$.
\item For a free orbit of degree $p$ over a predecessor of degree $h$
with no further ramification, $N=p$, $w\in h^{-1}\mathbf Z$.
The initial polynomial is $v^p m_\xi(Z/v)$, where $v$ is homogeneous
of degree $w$ over $E$ and $m_\xi$ is the minimal polynomial of an
element of degree $p$ over $k_F$.
\end{enumerate}
In either case, if the classes differ, their first difference has depth $0<x<y$ with
$e(K_A/F)x$ integral and
\begin{equation}\label{tame:first}
       \nu_w(P_{A'}-P_A)=Nw+y-x .
\end{equation}
The powers norm for polynomials of degree below $Nh$ is $\nu_w$ on
evaluation at $A$, and $b_A=Nw+y$. The same statements apply at $A'$.
\end{proposition}
\begin{proof}
The comparison in case (i) uses the totally wild list through $d$.
In case (ii) it uses the list with unramified self-twist order $1$ or
$p$ and rank divided by that order at most $h$.
On the totally wild list we use \eqref{type:two} and the final
observation in \S\ref{sec:swan}. For the free orbit we use
Corollary~\ref{swan:small}. The residue comparison in the first
case is the one following Lemma~\ref{labels:include}. In the
second case it follows from Proposition~\ref{labels:extract} over
the single splitting field $P$. Proposition~\ref{leading:fix}
therefore identifies the two homogeneous relations, whose forms
are given by Corollary~\ref{align:relation}. The assertions at $x$
are Corollary~\ref{align:first}, and the valuation of the last
coefficient follows from the powers norm \eqref{align:powers}.
\end{proof}

We use $\theta_D$ also for the simple character before restriction to
principal field units. All initial relations are in the graded
polynomial algebra of Lemma~\ref{align:carry}. They concern graded
fields and require no embedding of $E$ in $K_A$.

Let $E=F[\gamma]$ be a totally ramified parameter field of degree
$h=p^j$, $j\ge0$, with a fixed simple character $\theta_\gamma$.
Put $Z=P_\gamma$ and fix $0<y<Q_\gamma$. For $K=F$ or $P$ we
extend $\gamma,\ell_\gamma$ to $EK$ by scalars. All depths are in
ground valuation units.

\begin{proposition}[Single-block changes and transfer]\label{tame:realization}
\begin{enumerate}
\item For $0<z<y$ let $H,J\in K[T]$ have degrees below $h$ and satisfy
\[
 \nu(H(\gamma))\ge b_\gamma-y,\qquad
 \nu(J(\gamma))\ge b_\gamma-z .
\]
The companions of $Z+H$ and $Z+H+J$ are full multiplications
\[
 C=\gamma-H(\gamma)\otimes_K\ell_\gamma,\qquad
 C'=C-J(\gamma)\otimes_K\ell_\gamma .
\]
The powers norm and last coefficient functional are unchanged,
and $Q_C=Q_{C'}=Q_\gamma$. The symbol of $H(\gamma)$ ranges over
$\operatorname{gr}_{b_\gamma-y}(EK)$, including zero. The symbol
of $Z(C)$ there is its negative. With the given character or its
lift on $\gamma$, characters can be chosen aligned for
$(\gamma,C)$ at $y$ and $(C,C')$ at $z$.
\item In (i) let $K=P$ and $0<z<y_0\le y$. Suppose
$\nu(H(\gamma))=b_\gamma-y_0$ and the residue of its initial form
relative to a homogeneous generator from $E$ has degree $p$ over
$k_F$. Let $B,B'$ be $C,C'$ viewed over $F$. They are full, with
\[
 F[B]=P[C],\qquad F[B']=P[C'],\qquad Q_B=Q_{B'}=y_0 .
\]
Both have degree $ph$, residue degree $p$ and last proper
predecessor $\gamma$. They admit characters aligned at $z$ whose
chosen interiors give the characters in (i). The ground alignment
holds also in ground powers coordinates.
\item Let $D,D'$ be totally wild full lines of the same $p$-power
degree, aligned at $0<z<\min(Q_D,Q_{D'})$. For every finite tame
extension $M/F$ their lifts retain the polynomials and alignment.
In the normalization of $M$ every depth is multiplied by $e(M/F)$.
If $M/F$ is unramified, the strict identity holds on the
coefficient centralizer and the lift $\theta_{D,M}$ of
$\theta_D$ satisfies
\[
 \theta_{D,M}(u)=\theta_D(N_{K_D M/K_D}u)
                       \qquad(u\in1+\mathfrak p_{K_D M}).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{(i)} Proposition~\ref{align:lift}(i) gives the same powers
coordinates over $K$. Proposition~\ref{align:companion} with $N=1$
applies first to $H$, then to $H+J$. Each symbol has a lift in
$EK$ and hence a representative $H$ of degree below $h$ in powers
of $\gamma$. The relation $Z(C)=-H(C)$ gives the stated sign.
The two changes have rank at most one and degrees at least $-y$
and $-z$, respectively.
Lemma~\ref{align:equal} at these successive cuts gives the two
alignments.

\emph{(ii)} The two valuations meet the hypotheses of
Proposition~\ref{align:simul} at $y_0,z$. The $p$ distinct residue
conjugates give the full ground lines, and the simultaneous
realization there gives the specified restrictions and the
transport to ground powers coordinates. If $y_0<y$, the comparison
with $\gamma$ at $y$ follows by restriction, with zero symbol.

\emph{(iii)} The assertions on coordinates and alignment follow
from Proposition~\ref{align:lift}(i),(ii). Changing the normalization
multiplies all degrees by the ramification index. For an unramified
extension, triangular factorization on a residue basis gives the
strict character identity on the repeated space. It is the product
of the given identities on the diagonal blocks and is trivial on
the two radicals. Restriction to $M$-linear maps uses
\[
 \operatorname{tr}_F((D'-D)u)=
 \operatorname{Tr}_{M/F}\operatorname{tr}_M((D'-D)u).
\]
Restriction just to repeated ground matrices would multiply the
exponent by $[M:F]$. On field units the determinant of multiplication
over $K_D$ is the norm, giving the formula of
Proposition~\ref{align:lift}(iii).
\end{proof}

\subsection{The balanced row variation}\label{tame:rowsec}

For full realizations $U,D$ carrying supercuspidals $\pi_U,\pi_D$
of finite-order central character, we denote the pair factor and
its variation under a row change $C\mapsto C'$ by
\[
 \Gamma_F(U,D)=\gamma(\tfrac12,\pi_U\times\pi_D^\vee,\psi_F),
 \qquad V_D=\Gamma_F(C',D)/\Gamma_F(C,D).
\]
As in \S\ref{vp:moving}, $[u]_p$ denotes the phase modulo roots
of unity of order prime to $p$ and $\langle u\rangle$ the principal
part $u/[\bar u]$ of a field unit, where $[\bar u]$ is the
Teichm\"uller lift. The phase map is injective on $p$-power roots of
unity. We put $M_F(C',C)=
\psi_F(\operatorname{tr}_F(C'-C))$.
\begin{corollary}[Split variations]\label{tame:variations}
Let $C_0=C,C_1=C'$ be full rows of the same degree $m\ge1$,
aligned in powers coordinates at $0<z<\min(Q_C,Q_{C'})$.
Let $\mathcal I$ be a finite family of full columns $D$ of degrees
$n_D=\deg P_D\ge1$. All rows and columns carry supercuspidals
with finite-order central character. Suppose that for each
$D\in\mathcal I$ the contacts $\mathbb A_F(C_i,D)$ are greater
than $z$ for $i=0,1$.
\begin{enumerate}
\item For each $D\in\mathcal I$ the contacts coincide and
\[
 a(\pi_C\times\pi_D^\vee)=a(\pi_{C'}\times\pi_D^\vee),\qquad
 P_{C'}(D)/P_C(D)\in1+\mathfrak p_{K_D}.
\]
\item For any $m_D\in\mathbf Z$ such that
$U_i=\prod_{D\in\mathcal I}P_D(C_i)^{m_D}\in\mathcal O_{K_{C_i}}^\times$
for $i=0,1$, the two units have the same residue in the common
graded coordinates. With $M_F=M_F(C',C)$,
\begin{equation}\label{tame:balanced}
 \left[\prod_D V_D^{m_D}\right]_p =
 \left[M_F^{\sum_D m_D\deg P_D}
 \frac{\theta_C(\langle U_0\rangle)}
      {\theta_{C'}(\langle U_1\rangle)}
 \prod_D\theta_D\left(\frac{P_{C'}(D)}{P_C(D)}\right)^{m_D}
 \right]_p .
\end{equation}
\item The phase in \eqref{tame:balanced} depends only on the indicated
endo-classes and weights. It can be computed on any such aligned
full realizations. If the rows arise by restriction of scalars
from full rows $\widetilde C,\widetilde C'$ over $P$ as in
Proposition~\ref{tame:realization}(ii), then
\[
 M_F(C',C)=M_P(\widetilde C',\widetilde C)
 \quad\text{for }\psi_P=\psi_F\circ\operatorname{Tr}_{P/F}.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
\emph{(i)} The row distance is at most $z$, so ultrametricity gives
the equal contacts. The split conductor formula \eqref{swan:law}
gives equal conductors. Theorem~\ref{vp:variation} gives the
principal-unit assertion for each column.

\emph{(ii)} The same theorem gives identical initial maps for the
translations $P_D(C_0),P_D(C_1)$ on the common powers space.
Taking the indicated powers and products gives identical residues
for the two units. Corollary~\ref{vp:balanced} now evaluates the
product of the individual variations as \eqref{tame:balanced}.

\emph{(iii)} Corollary~\ref{vp:balanced} also gives independence of
the extensions and of the aligned realizations. The equality of the
monic corrections follows from
$\operatorname{tr}_F(C'-C)=\operatorname{Tr}_{P/F}
\operatorname{tr}_P(\widetilde C'-\widetilde C)$.
\end{proof}

\subsection{Mixed variation beyond complementary depths}
We derive the required mixed variation from the balanced product and
a local commutator identity. This calculation involves actual
polynomials, including terms after the initial form. We write $A,A'$
for the columns and $C,C'$ for the rows. Assume they are aligned
at depths $x,z>0$, respectively, with critical depths at least $y$.
Suppose the initial relations of $A,C$ at the common approximation
$\gamma$ are relatively prime. Either can be a single zero symbol.
Let
\[
 D_A=P_{A'}-P_A,\qquad D_C=P_{C'}-P_C,\qquad
 \epsilon=x+z-y\geq0,\qquad 2\epsilon<\min(x,z).
\]
In particular $x,z<y$. We set $n=\deg P_A$, $m=\deg P_C$ and use
powers coordinates on the two fields. In these coordinates
\[
 A'-A=-D_A\otimes\ell_A,\qquad C'-C=-D_C\otimes\ell_C.
\]
Here $D_A$ on the right is its coefficient vector, and similarly for
$D_C$. A map of degree at least $a$ raises the valuation filtration
by at least $a$.

Put $Z=P_\gamma$, $E=F[\gamma]$, $h=[E:F]$, $w=b_\gamma-y$,
$a_0=nw/h$ and $b_0=mw/h$. We use the filtration $\nu_w$ of
Proposition~\ref{tame:leading}.

\begin{lemma}[Strict characters and opposite shears]\label{tame:shears}
\begin{enumerate}
\item The graded polynomial algebra is $(\operatorname{gr}E)[Z]$.
For $A,C$ respectively, the weights of the defining polynomials
are $a_0,b_0$ and those of the last coefficient functionals are
$-a_0-y,-b_0-y$. Evaluation preserves the filtration below the
respective polynomial degrees $n,m$. We have
\[
 \nu_w(D_A)\ge a_0+y-x,\qquad \nu_w(D_C)\ge b_0+y-z.
\]
Both multiplications differ from the repeated approximation in
degree at least $-y$.
\item If $\nu(u)=s>x/2$ and $\nu([A,u])\ge s-x$, then $1+u$
belongs to the common strict group at $x$ and
\[
 \frac{\theta_{A'}(1+u)}{\theta_A(1+u)}
       =\psi_F(\operatorname{tr}((A'-A)u)).
\]
The analogous assertion holds for $C,C'$ at $z$.
\item On the two summands, with arbitrary relative filtration shift,
let $R_0,S_0$ be opposite maps of degree at least $b$, with
$2b>y/2$ and $3b>y$, whose commutators with the repeated
approximation have degree at least $b-y$. Then the diagonal factors
of the shear commutator are in the character groups, and
\begin{equation}\label{mixed:comm}
 \frac{\theta_A(1-R_0S_0)}{\theta_C(1-S_0R_0)}
      =\psi_F\bigl(-\operatorname{tr}((AR_0-R_0 C)S_0)\bigr).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
The assertion on the filtration follows from
Lemma~\ref{align:carry} and Proposition~\ref{align:full}.
For (ii) we use Lemma~\ref{align:membership} and the strict
identity \eqref{align:strict}. For (iii) we apply
Corollary~\ref{align:shears} on the two shifted summands with the
transfers of the same character of the common approximation.

In \eqref{mixed:comm} the upper shear has off-diagonal block $R_0$
and the lower one has block $S_0$. For the commutator in that order
the lower diagonal block is $1-S_0R_0$ and the upper Schur complement
is $(1-R_0S_0)^{-1}$. Thus the quotient in \eqref{mixed:comm} uses
the inverse of the value on the diagonal factors. This convention
accounts for the minus sign.
\end{proof}

\begin{proposition}\label{mixed:prop}
With the notation and assumptions of this subsection,
\begin{equation}\label{tame:mixed}
 \left[\frac{\Gamma_F(C',A')\Gamma_F(C,A)}
            {\Gamma_F(C',A)\Gamma_F(C,A')}\right]_p=
 \left[\psi_F\left(\ell_C\left(\frac{D_A(C)}{P_A(C)}D_C(C)\right)
          \right)\right]_p .
\end{equation}
The additive expression can equally be written
$-\ell_A(D_A(A)D_C(A)/P_C(A))$.
\end{proposition}
\begin{proof}
Let $U,V$ be the polynomial spaces of degrees below $n,m$, respectively.
The space of polynomials of degree below $n+m$ is the direct sum
$P_C U\oplus P_A V$. It is an orthogonal sum for the weighted
filtration. Indeed cancellation in the associated graded algebra
would force the leading relation of $A$ to divide the initial form
of the element of $U$, whose degree in $Z$ is strictly less than
$n/h$. This uses the coprimality of the two leading relations.
We shift the filtrations of $U,V$ by $b_0,a_0$, respectively. We define
$u,S,R,v$ by
\begin{align*}
 P_{C'}f&=P_C(1+u)f+P_A S f   &&(f\in U),\\
 P_{A'}g&=P_C R g+P_A(1+v)g &&(g\in V).
\end{align*}
The maps $u,S$ have degrees at least $y-z$, and $R,v$ have degrees
at least $y-x$. Reducing modulo the two original polynomials gives
\[
 u=(D_C/P_C)(A),\qquad v=(D_A/P_A)(C).
\]
Moreover
\begin{equation}\label{mixed:rankone}
       AR-RC=D_A\otimes\ell_C,\qquad
       CS-SA=D_C\otimes\ell_A .
\end{equation}
For example, $R$ sends $g$ to the remainder of $D_Ag/P_C$ at $A$.
Multiplication by the variable on $V$ subtracts $P_C\ell_C(g)$,
which gives the first identity. The second follows by interchanging
the two spaces.

We put $R_0=R(1+v)^{-1}$, $S_0=S(1+u)^{-1}$ and
$u'=(D_C/P_C)(A')$, $v'=(D_A/P_A)(C')$. The inverse change of
decomposition has diagonal blocks $(1+u')^{-1}$ and $(1+v')^{-1}$,
as seen by reduction modulo $P_{A'}$ and $P_{C'}$. Block elimination
therefore yields
\begin{equation}\label{mixed:elim}
 (1+u')(1+u)^{-1}=1-R_0S_0,\qquad
 (1+v')(1+v)^{-1}=1-S_0R_0 .
\end{equation}

We apply \eqref{tame:balanced} to the columns $A',A$ with weights
$1,-1$. The monic factors cancel and the evaluated ratios are
principal units. The phase on the left of \eqref{tame:mixed} is
therefore the class of
\[
       \frac{\theta_{A'}(1+u')}{\theta_A(1+u)}
              \frac{\theta_C(1+v)}{\theta_{C'}(1+v')}.
\]
We compute this product by changing the two characters on the primed
arguments and then applying \eqref{mixed:elim}.

For the latter calculation we shift $U$ relative to $V$ to make both
cross maps have degree at least $b=(y-\epsilon)/2$. This is possible
since the two original bounds sum to $y-\epsilon$. In
\eqref{mixed:rankone} the bounds for the right sides are exactly the
bounds for $R,S$ less $y$, by the degrees of the coefficient
functionals. They remain valid for $R_0,S_0$ because $v,u$ commute
with $C,A$, respectively. The same bounds hold for the common
approximation by Lemma~\ref{tame:shears}(i). Since $3\epsilon<y$,
we have $2b>y/2$ and $3b>y$. Equation~\eqref{mixed:comm} applies.
In its trace we may replace $R_0,S_0$ by $R,S$. Indeed the discarded
terms have degree at least
$2b-y+\min(y-x,y-z)=\min(x,z)-2\epsilon>0$.
The trace of an endomorphism of strictly positive degree belongs to
$\mathfrak p_F$, as is seen in a basis adapted to the filtration.

Similarly, $u'$ has degree at least $y-z=x-\epsilon>x/2$ by
\eqref{mixed:elim}. It commutes with $A'$, so its commutator
with $A$ has degree at least $(y-z)-x$. Lemma~\ref{tame:shears}(ii)
applies. For $v'$ the corresponding bound is $z-\epsilon>z/2$.
In the two perturbation traces replacing $u',v'$ by $u,v$ costs
degree at least $2b-\max(x,z)=\min(x,z)-2\epsilon>0$.

We put $t_0=\ell_A(uD_A)$. Comparing the top coefficients in the
two decompositions yields $\ell_C S=-\ell_A u$ and
$\ell_A R=-\ell_C v$. Hence
\[
 \operatorname{tr}((AR-RC)S)=-t_0,\qquad
 \operatorname{tr}((CS-SA)R)=t_0=-\ell_C(vD_C).
\]
The contribution from \eqref{mixed:comm} is $t_0$, that from
$\operatorname{tr}((A'-A)u)$ is $-t_0$, and the inverse character
change contributes $-\operatorname{tr}((C'-C)v)=-t_0$. The sum
is $-t_0=\ell_C(vD_C)$, proving the assertion. In particular no
division by two occurs.
\end{proof}

\section{Rigidity below a ramified change}\label{sec:rigid}

We prove that an isometry preserving the oriented leading values
and the balanced variations fixes each class below a change that
increases the ramification index. We first show that the initial
displacement is constant and then rule out a nonzero constant,
including the middle index. The argument uses a single residue
generator, so it applies also when the residue field has order two.
We use the result in \S\S\ref{sec:boundedtame} and \ref{sec:supply}.

\subsection{Polynomial precision and the balancing units}\label{rigid:digits}
We write $E=F[\gamma]$ for the last proper approximation, $e_0=e(E/F)$,
$k_0=k_E$, $Z=P_\gamma$, and $w=b_\gamma-y$, where $y$ is the
last proper depth. Let $A$ vary through full representatives with
a fixed leading relation
\[
   v^r m_a(Z^L/v),\qquad
       [k_0(a):k_0]=r,\quad k=k_0(a),\quad
       v\in(\operatorname{gr}E)_{Lw}^\times .
\]
Here $m_a$ is the minimal polynomial over $k_0$, and $L>1$ is the
order of $w$ modulo $e_0^{-1}\mathbf Z$. We work in prime-power
degree, so $L$ is a power of $p$. We set
\[
 d=e_0L,\qquad N=Lr,\qquad t=dy,\qquad T=dw,\qquad M=|k|-1 .
\]
Here $n=N[E:F]$ and $d$ are the degree and ramification index of
$F[A]/F$. We index each grade by $d$ times its valuation.

\begin{definition*}[Polynomial digits]
Give $Z$ weight $T$ in index units. For $1\le i<t$, the \emph{digit}
$i$ of $P_A$ is its coordinate at index $NT+i$ with all earlier
coordinates fixed. For $A,C$ agreeing through digit $i-1$, the
difference at $i$ is the class of $P_C-P_A$ at index $NT+i$.
We always align the characters as in Proposition~\ref{leading:local}.
\end{definition*}

\begin{lemma*}[Digit and contact]
One has $p\nmid tT$. Evaluation at the common symbol $c$ of $Z(A)$
identifies the grade of reduced polynomials at $NT+i$ with the
homogeneous line of that index. A first difference at digit $i$
gives contact of index $t-i$.
\end{lemma*}
\begin{proof}
The order of $w$ gives $\gcd(T,L)=1$, while
$t+T=d b_\gamma$ is a multiple of $L$. Since $p\mid L$, both
$t$ and $T$ are prime to $p$. The leading term of $P_A$ has index
$NT$. The powers norm identifies the reduced representatives with
the field, preserving their filtrations. By
Proposition~\ref{leading:local}(iii), the first difference is
therefore the coordinate on the quotient at contact index $t-i$,
since $d b_A=NT+t$. The alignment is essential here. A polynomial
chosen independently of the character at a weak level need not
specify this coordinate.
\end{proof}

\begin{lemma*}[Precision of products]
Suppose two monic polynomials first differ at digit $i$. Identify
the two fields on polynomial representatives of degree below the
full degree. The error in a product has index at least the sum of
the two indices plus $i$. The same relative precision holds for
inverse units and Teichm\"uller lifts.
\end{lemma*}
\begin{proof}
In division by the first polynomial, retaining the quotient and replacing the
divisor changes the remainder by the difference of the divisors
times the quotient. Filtered division bounds the index of the
quotient below by that of the dividend minus $NT$. Reduction again
does not decrease the resulting index. This proves the rule, also
for inverse units by multiplication and for residue lifts by
the simplicity of the roots of $X^M-1$.
\end{proof}

Write $U_R^i=1+\mathfrak p_R^i$ for $i\ge1$ in a field $R$.
When $A,C$ first differ at digit $s>0$, put
\begin{equation}\label{rigid:WC}
          W_C(A)=P_C(A)^T Z(A)^{-(NT+s)} .
\end{equation}

\begin{lemma*}[Variation of the balancing column]
The expression $W_C(A)$ is a unit. With $A$ and the first $s$
digits of $C$ fixed, $\langle W_C(A)\rangle$ runs through
$U_{F[A]}^1/U_{F[A]}^{b+1}$ whenever $1\le b<t-s$.
\end{lemma*}
\begin{proof}
Since $d\nu(P_C(A))=NT+s$ and $d\nu(Z(A))=T$, the two valuations
cancel. After the first $i-1$ relative grades have
been prescribed, changing digit $s+i$ of $P_C$ changes the next
relative grade of $P_C(A)$ by an arbitrary element of $k$. Multiplication
by $T$ on that grade is invertible. The same conclusion holds with
$A$ replaced by any fixed row with its first $s$ digits unchanged.
\end{proof}

A second unit involves only strictly earlier columns. If $e_0=1$,
we put $P_S=\varpi_F$ and $u=1$. Otherwise we take the first proper
predecessor encountered moving out from $E$ at which its ramification
index decreases. We write $P_S$ for the corresponding polynomial and
$u=e_0\nu(P_S(\gamma))$. For these choices set
\begin{equation}\label{rigid:H}
        H(A)=Z(A)^{Lu}P_S(A)^{-T},\qquad U(A)=H(A)^M .
\end{equation}
Here a constant polynomial represents the indicated ground scalar in the central
character of a row.

\begin{lemma}\label{rigid:unit}
We have $p\nmid u$, $d\nu(P_S(A))=Lu$ and $U(A)\in1+\mathfrak p_{F[A]}$.
With the earlier digits fixed, varying digit $i$ of $P_A$ varies
grade $i$ of $U(A)$ bijectively, leaving the lower grades fixed.
In particular $U(A)$ can be made trivial through any prescribed
index less than $t$.
\end{lemma}
\begin{proof}
For $e_0=1$ the first two assertions follow from the choice of
$\varpi_F$. Otherwise the order of the symbol at the chosen change,
modulo the coarser value group, is the ramification ratio. This gives
$p\nmid u$. Intervening residue changes preserve the initial value,
so $d\nu(P_S(A))=Lu$. Thus $H(A)$ is a unit and $U(A)$ is principal.

We write $U-1=F_1/G_1$ by clearing negative exponents and put
$F_1=Q_1P_A+J_1$, $\deg J_1<\deg P_A$. The leading form of $G_1$
is nonzero at the symbol $c$ of $Z(A)$. The numerator vanishes
there, since the residue of $H(A)$ belongs to $k^\times$.
Thus $J_1$ has strictly higher valuation than $G_1$ at $A$.
When $P_A$ changes by $D$ of excess index $i$, retain the
\emph{old} quotient and remainder in the identity
\[
                  F_1=Q_1(P_A+D)+J_1-Q_1D .
\]
The representative $J_1$ still has degree below the divisor.
In dividing this term by $G_1$ on the new line the precision
rule bounds the error by $i$ beyond its already positive
relative index. Indeed the two reductions of $G_1$ agree to
relative index $i$, since its initial form is nonzero at $c$.
The term $Q_1D/G_1$ has index at least $i$ by filtered division
and its grade $i$ may therefore be computed in the common graded
algebra. Thus the entire change there comes from $-Q_1D/G_1$.

In the initial polynomial algebra we put $Y=Z^L/v$. The initial
form of $P_S$ belongs to the coefficient field. The derivative
of the leading normalized numerator at $Y=a$ is $uM/a$,
since its nonconstant monomial has exponent $uM$ and value one
at $a$. Dividing by the relation $v^r m_a(Y)$ gives the change
\begin{equation}\label{rigid:derivative}
           -\frac{uM}{v^r a m_a'(a)}\operatorname{in}(D)(c).
\end{equation}
This derivative is taken in $Y$, so no derivative of the
inseparable power $Z^L$ is involved. The multiplier is nonzero.
The assertion follows by successive choice of digits.
\end{proof}

\subsection{Field characters and the weak coefficient}\label{rigid:field}
For two rows $A_0,A_1$, varying below their contacts with the fixed
columns $C$, let $m_C,b\in\mathbf Z$ and suppose
\[
                  U_i=\varpi_F^b\prod_C P_C(A_i)^{m_C}
\]
are units. In the notation of \eqref{tame:balanced} write
\begin{equation}\label{rigid:J}
 \mathcal J(A_1,A_0)=
 M_F(A_1,A_0)^{\sum_C m_C\deg P_C}
 \frac{\theta_{A_0}(\langle U_0\rangle)}
      {\theta_{A_1}(\langle U_1\rangle)}
 \prod_C\theta_C\left(\frac{P_{A_1}(C)}{P_{A_0}(C)}\right)^{m_C}.
\end{equation}

\begin{lemma*}[Central correction]
The product of the local constant ratios with weights $m_C$,
multiplied by $\omega_{\pi_{A_0}}(\varpi_F^b)/
\omega_{\pi_{A_1}}(\varpi_F^b)$, has phase
$[\mathcal J(A_1,A_0)]_p$.
\end{lemma*}
\begin{proof}
For $b=0$ this is \eqref{tame:balanced}. In general insert the
ground scalar $\varpi_F^b$ before removing residue units. It acts
on each row by the central character, giving precisely the indicated
correction by the scalar variant of Corollary~\ref{vp:balanced}.
Each factor on the right of \eqref{rigid:J} has $p$-power order,
including the monic term when its exponent is nonzero.
\end{proof}

For a full line $A$ put $R=F[A]$. For an integer $l\ge1$ a
character of index at most $l$ is a character of $U_R^1/U_R^{l+1}$.
Its top character is its restriction to $U_R^l/U_R^{l+1}$, possibly
trivial. We identify this quotient with the additive grade by
$1+v\mapsto v\bmod\mathfrak p_R^{l+1}$.

Let $l$ be an integer with $1\le l$ and $2l<t$. For the boundary
calculation in \eqref{vp:reverse}, let $A,D$ be full lines on the
fixed relation with contact $2l/d$, aligned in powers coordinates
at that depth. Their row and column have a common full approximation
$\beta$ above the cut, for which one may take $A$. We put
$P=F[\beta]$ and $V_l=\mathfrak p_P^l/\mathfrak p_P^{l+1}$.
At this cut the strict and weak groups are $H_{2l/d},J_{2l/d}$
of \S\ref{vp:groups}. For $X=A,D$ and $z\in\mathfrak p_P^l$,
let $s_X(1+z)$ denote the scalar by which $1+z$ acts in the
representation of $J_{2l/d}$ on the $X$-side of the integral.
We set
\[
 R_X(z)=s_X(1+z)\psi_F(-\operatorname{tr}((X-\beta)z)),
 \qquad q_0(\bar z)=R_A(z)/R_D(z).
\]
We denote by $\mathcal G(A,D)$ the \emph{weak coefficient} in
\eqref{vp:reverse}, namely the scalar left after integration over
the preceding group, with probability measure on the remaining
quotient. We remove the two field translations, the Haar volume
of the rectangle and the factor from matrix coefficient
orthogonality. The next lemma justifies the scalar action and the
descent to $V_l$.

Let $\mathcal B$ be the family of classes on full lines of
degree $N[E:F]$ and ramification index $d$ with the fixed predecessor,
character and leading relation of \S\ref{rigid:digits}.

\begin{lemma}[Field characters at a fixed multiplication]\label{rigid:weak}
Let $\vartheta_A\in\mathcal B$ be represented by $A$ and
let $l$ be an integer with $1\le l<t/2$, where $t=dy$.
\begin{enumerate}
\item Every character $\kappa$ of $U_R^1/U_R^{l+1}$ gives a change
of simple character at fixed $A$, trivial on the strict group at
$t/d$. The set of resulting classes is
\[
  \{\Theta\in\mathcal B:\mathbb A_F(\Theta,\vartheta_A)\le l/d\}.
\]
For the aligned representative $A'$ at $l/d$ in common powers
coordinates, put $\Delta=A'-A$. Then
\[
 \kappa(1+v)=\psi_F(\operatorname{tr}(\Delta v))
                         \qquad(v\in\mathfrak p_R^l).
\]
The pairing of the last-column grade at index $-l$ with
$\mathfrak p_R^l/\mathfrak p_R^{l+1}$ is perfect and respects
the oriented identifications.
\item Let $D$ be a second full line on this relation, of contact
index $2l$ with $A$, aligned with it at $2l/d$. The ratio $R_A(z)/R_D(z)$ descends to a function
$q_0$ on $V_l$, and the weak coefficient is
\[
 \mathcal G(A,D)=\frac{1}{|V_l|}\sum_{v\in V_l}q_0(v),
 \qquad q_0(0)=1,\qquad |q_0(v)|=1\quad(v\in V_l).
\]
Its summand has the nondegenerate polar form
\[
 \frac{q_0(v+w)q_0(0)}{q_0(v)q_0(w)}
       =\psi_F(-\operatorname{tr}((A-D)zz'))
 \qquad(v=\bar z,\ w=\bar z'\in V_l).
\]
This polar form depends only on the leading separating difference.
\item For changes at fixed $A,D$ by characters of index at most $l$,
let $\lambda_A,\lambda_D$ be their top characters on the common
grade $V_l$. The new weak coefficient is
\[
    |V_l|^{-1}\sum_{v\in V_l}q_0(v)\lambda_A(v)\lambda_D(v)^{-1}.
\]
The translations outside this average are $P_D(A)^{-1}$ on the
row and $P_A(D)^{-1}$ on the column. Thus their balanced arguments
are the same units as in the strict calculation.
\item Let $C$ run over finitely many fixed full columns of contact
indices $a_C=d\mathbb A_F(A,C)>2l$. Let $b,m_C\in\mathbf Z$ be
such that $U=\varpi_F^b\prod_C P_C(A)^{m_C}$ is a unit.
For a row change by $\kappa$ as in (i) at fixed multiplication,
the balanced phase with the central correction of \eqref{rigid:J}
is the class of
\[
                        \kappa(\langle U\rangle)^{-1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} At the last change of degree the field step in the
simple-character recursion allows us to retain the character on
the strict half group and multiply its extension on the field
units by $\kappa$. The overlap lies in $U_R^{l+1}$ since $2l<t$,
so $\kappa$ is trivial there. The extension at
fixed multiplication is compatible with the old character and
invariant under field translations, so this gives a simple
character. It agrees with the old one above $l$, so the distance
is at most $l/d$. The multiplication and preceding character
are fixed, so the class lies in $\mathcal B$.

Conversely, let a class in $\mathcal B$ have distance at most
$l/d$ from the original one.
For a different class we use Corollary~\ref{align:first} to align
its multiplication $A'$ with $A$ below the common last proper
change. The difference
$\Delta=A'-A$ has index at least $-l$. Both critical
indices are $t$. On the common strict group at index $t$ the two
characters are equal by \eqref{align:strict}, since $t/2>l$.
We check equality also of the \emph{groups} at index one.
For a field increment $v\in\mathfrak p_{F[A]}$ of index $b>0$,
$[A',v]$ has index at least $b-l$. We subtract an $A'$-linear
term $v'$ by \eqref{align:crit}. The remainder has index at
least $b+t-l>t/2$, and its commutator still has index at
least $b-l=(b+t-l)-t$. By Lemma~\ref{align:membership}
at $t$ it lies in the common strict lattice. Consequently
$1+v$ is the product of $1+v'$ and an element of the common
strict group, by multiplication with the inverse field unit.
The reverse inclusion follows by interchanging $A,A'$. The
field-unit description of $H^1$ now gives equality of these
groups. Their character quotient is trivial on the common
strict group and on $U_R^{l+1}$, the latter by the aligned
trace formula. Thus the new character is defined at the old multiplication. By \eqref{align:strict} the value of
the quotient on a top field unit $1+z$ is
$\psi_F(\operatorname{tr}(\Delta z))$. For $\Delta=u\otimes\ell_A$
the trace is $\ell_A(zu)$. The functional $\ell_A$ has degree
$-b_A$ and nonzero reduction at index $d b_A$ by
\eqref{align:powers}. Thus \eqref{align:projection} identifies
the pairing on the two grades with multiplication followed by a
nonzero additive character of the residue field. This proves
perfection, and the last-column identity gives compatibility with
the orientations. Concretely, for a column $\Delta=u\otimes\ell_A$
the first grade is the class of $u$ at index $d b_A-l$.

\emph{(ii)} We work at the cut of index $a=2l$ with the common
approximation $\beta$ and field $P$ above. We may take $\beta=A$.
Let $Q>a$ be its critical index. For this calculation we abbreviate
$J_{a/d}$ to $J_a$ and likewise for the other groups. The recursion
expresses $J_a$ as the product of the preceding group restricted
to indices $\ge Q/2$ and $U_P^l$. The strict group uses the
corresponding strict inequalities. In the scalar case the old
action is read by the determinant. On the part from the preceding
group we remove from each action, for $X=A,D$, the character
\[
            1+v\longmapsto \psi_F(\operatorname{tr}((X-\beta)v)).
\]
This is multiplicative since $Q>a$. The resulting Heisenberg
action $\rho$ is common to the two lines. Indeed this restriction
has the old strict character, and the old weak quotient modulo
the field part has its nondegenerate commutator form. The remaining
field units act by scalars. Indeed, we apply
\eqref{vp:weakcomm} to a field unit and an old element.
The field unit centralizes $\beta$ and the perturbation pairs
trivially with the commutator since $l+Q/2>a$.
The uniqueness of the Heisenberg representation and
Lemma~\ref{vp:row} now give the same upper row up to scale. More
explicitly, an upper unipotent fixes the first vector, so its
field part is one modulo index $Q/2$ and can be absorbed in the
old group. On that group the removed character accounts exactly
for the change of upper character.

For $z\in\mathfrak p_P^{l+1}$ both $R_A(z)$ and $R_D(z)$ equal
the old character at $1+z$. In \eqref{vp:reverse} the two graph
maps are now the identity. We write $1+x=(1+v)(1+z)$ with $v$ in the old
lattice and $z\in\mathfrak p_P^l$. The pushforward of the two
probability measures is Haar probability, by invariance, and
the term $vz$ has index $>a$. The removed characters cancel the
graph character. Orthogonality gives
\[
    \int \rho(1+v)\otimes\rho(1+v)^{-1}\,dv
                        =(\dim\rho)^{-1}\mathrm{flip}.
\]
This follows entry by entry by integrating a matrix coefficient
against its complex conjugate. Thus the flip exchanges the translated
second Whittaker functional with the common one. The remaining
scalar average is that of $R_A(z)/R_D(z)$. Both scalar actions are
unitary. Hence the quotient has absolute value one and equals one
at zero.
The forward and reverse translations are still $P_D(A)^{-1}$
and $P_A(D)^{-1}$ by \eqref{vp:forward}--\eqref{vp:reverse}.

To calculate the polar form, we multiply $1+z$ and $1+z'$.
Their product differs from $1+z+z'$ by the unit with leading
increment $zz'$ modulo index $>a$. The strict characters there have
quotient $\psi_F(\operatorname{tr}((A-D)zz'))$. Consequently
\[
     \frac{q_0(\bar z+\bar z')}{q_0(\bar z)q_0(\bar z')}
          =\psi_F(-\operatorname{tr}((A-D)zz')) .
\]
If $z'\in\mathfrak p_P^{l+1}$, the right-hand side is one and
$R_A(z')=R_D(z')$. Thus the quotient indeed factors through $V_l$. The leading projection of $A-D$
is nonzero by the contact condition. Nondegeneracy follows from
the multiplication pairing above. In particular the average is $\mathcal G(A,D)$.

\emph{(iii)} For a change at fixed multiplication the removed linear
character is unchanged.
To evaluate the extra field character on $1+z$, where
$z\in\mathfrak p_P^l$, we use
$\operatorname{index}[A,z]\ge l-a=-l$. We subtract a field lift
in $F[A]$ by \eqref{align:crit}. The error has index at least
$t-l>t/2$ and is in the strict lattice by
Lemma~\ref{align:membership} at $t$, since $-l=(t-l)-t$.
Thus $1+z$ has the same extra character value as its lift on
the field grade $l$. The same proof applies on the other line.
This gives the quotient of top characters in the sum. Since the
multiplications are fixed, the two translations computed in (ii)
remain unchanged. Their products give precisely the units in
\eqref{rigid:J}. The calculation uses no division by two in the
residue field.

\emph{(iv)} We fix one of the columns and write $a=a_C>2l$.
A change of field character need not be represented by a change
of the aligned polynomial. We again integrate over the preceding
group as in (ii).
Let $J_{\rm old}$ be the preceding weak group at index $t$.
The extended type group on the full line is
$R^\times J^1=R^\times J_{\rm old}$. We extend the changing field
character $\kappa$ to $R^\times$ with finite order. We take it
trivial on $J_{\rm old}$. These choices define a character on
the product since the intersection consists of field units
with increments of index at least $t/2>l$ and the field
normalizes $J_{\rm old}$ by Lemma~\ref{vp:weak}(i).
We twist the old inducing representation by this character. Its
restriction to $H^1$ gives precisely the desired new character
by (i). The upper functional on the inducing
space is unchanged since an upper element of the type group is
in $J_{\rm old}$ by the first-vector test of Lemma~\ref{vp:row}.
When $2l<a<t$, the weak field part in the integral starts at $\lceil a/2\rceil>l$.
Thus the extra character is one on both factors in the integration,
including their intersection. Equivalently one can start the
common model on the full line at a cut strictly between $2l$ and
$\min(a,t)$ and use \eqref{vp:propagate}. This also covers
$a\ge t$, since all subsequent projections and row evaluations
use the same groups, characters and multiplication on the two
sides. There is no change in the reverse column arguments or
the monic term. Only the field translations remain. After
balancing, their contribution is
$\kappa(\langle U\rangle)^{-1}$ by the scalar calculation in
\eqref{vp:balancedformula}, with the central factor as in
\eqref{rigid:J}.
\end{proof}

\begin{lemma*}[Twists of the weak sum]
At contact index $2l$ let $q_0$ be as in Lemma~\ref{rigid:weak}(ii),
with polar form $B$. For characters $\kappa,\lambda$ of $V_l$ write
$G(\lambda)=\sum_{v\in V_l}q_0(v)\lambda(v)$ and define $v_\lambda$
by $B(v,v_\lambda)=\lambda(v)$. Then $|G(\lambda)|^2=|V_l|$ and
\begin{equation}\label{rigid:finite}
       \frac{G(\kappa\lambda)G(1)}{G(\kappa)G(\lambda)}
                         =\kappa(v_\lambda)^{-1}.
\end{equation}
\end{lemma*}
\begin{proof}
Nondegeneracy gives existence and uniqueness of $v_\lambda$.
In the expansion of $|G(\lambda)|^2$,
orthogonality in the second variable leaves only the zero
difference and gives $|G(\lambda)|^2=|V_l|$.
Translation by $v_\lambda$ gives
$G(\kappa\lambda)=\kappa(v_\lambda)^{-1}G(\kappa)/q_0(v_\lambda)$.
Dividing this identity by its specialization at $\kappa=1$ gives
\eqref{rigid:finite}. The polar convention is the same on both sides
of every comparison.
\end{proof}

\subsection{Constancy of the first displacement}
We assume for the moment that $\#$ preserves \eqref{rigid:J} for
the products \eqref{rigid:WC} and \eqref{rigid:H}, with all columns
moved simultaneously with the rows. We verify this assumption
separately in the two applications. The earlier columns are fixed.
We use \eqref{labels:target} for all distinct representatives on
the same leading relation and for their predecessors. We also use
Lemma~\ref{rigid:weak}.

\begin{lemma}\label{rigid:constant}
Suppose some class moves within this relation. Let $j$ be the largest
index of motion, and put $h=t-j$. Its displacement $\Delta_A$ at
digit $h$, allowed to be zero, is independent of $A$ within the
relation.
\end{lemma}
\begin{proof}
We orient the residue field as in Proposition~\ref{leading:fix}. By
Corollary~\ref{leading:translation}, $\Delta_A$ depends at most on
digits $1,\ldots,h-1$. For $s=h-1,\ldots,1$ assume it depends at
most on digits through $s$. We take $A,C$ agreeing before $s$ and
different at $s$. Their contact has index $t-s$. We prove
$\Delta_A=\Delta_C$. Throughout the argument the first $s$ digits
of $C$ are fixed and its later digits can vary.

\smallskip
\noindent\emph{First case, $s>t-2j$.}
Let $l=h-s$, so $2l<t-s$. We vary the class of $A$ by any character
$\kappa$ of index at most $l$ with multiplication unchanged. Since
the distances are preserved, the image change can also be made by
a character $\kappa'$ at fixed multiplication on $A^\#$. Their
restrictions to grade $l$ agree by the perfect pairing and
\eqref{labels:target} for the two rows, with both trivial for
a change of smaller index. Here the fields are identified on the
quotient through $l$, since $l<h$.

We use \eqref{rigid:WC}. The two arguments before and after application
of $\#$ agree below grade $l$. The relative difference in grade
$l$ is
\[
                 T\,\frac{\Delta_C-\Delta_A}
                          {\operatorname{in}(P_C-P_A)} ,
\]
with evaluation on the common symbol understood. Indeed, we subtract
the row polynomial before evaluating the column polynomial. The
leading difference has excess $s$, while each change has excess at
least $h$. Division gives $h-s=l$, and all changes of multiplication
and of the denominator have relative index at least $h$. This
relative difference is independent of the higher digits of $C$
by the induction assumption. Invariance of \eqref{rigid:J} says that
$\kappa'/\kappa$ is constant on the arguments
$\langle W_C(A)\rangle$ through grade $l$. They exhaust the quotient
by the variation after \eqref{rigid:WC}. A constant character is
trivial. Varying $\kappa$ on the top grade proves the assertion
because $p\nmid T$.

\smallskip
\noindent\emph{Second case, $s<t-2j$.}
Now $2j<t$. We write the changes from $A,C$ to their images as
characters $\chi_A,\chi_C$ at the original multiplications, of
index at most $j$. The top characters $\lambda_A,\lambda_C$ are
determined by the displacements via the common last-column pairing.
We vary the polynomial of $A$ at digit $s+j$ to a polynomial for $A_1$.
The two rows agree through digit $j$. Hence their unit groups are
identified through $j$. Moreover $\eta=\chi_{A_1}/\chi_A$ has
index strictly less than $j$, since their displacements agree.

We compare the change from $A$ to $A_1$ against $C$ in
\eqref{rigid:WC}, before and after applying $\#$. We change the column
character first, then the characters of the two rows separately.
The first step contributes
$\chi_C((P_{A_1}(C)/P_A(C))^T)$, and the row steps contribute
$\chi_A(\langle W_C(A)\rangle)/
  \chi_{A_1}(\langle W_C(A_1)\rangle)$.
The latter are strict character changes since $t-s>2j$.
No subleading coefficient changes in these three steps.
The relative changes of $P_C(A)$ and $P_A(C)$ on varying $A$
agree on grade $j$. The two signs from reversing the difference
and its increment cancel. We write $\delta$ for this common relative
grade. The change of the denominator begins later. Invariance now
gives
\[
       \eta(\langle W_C(A_1)\rangle)
                       =(\lambda_C/\lambda_A)(T\delta).
\]
The right side is fixed as the higher digits of $C$ vary.
The left side exhausts the values of $\eta$, since $s+j<t$.
Therefore $\eta$ is trivial and arbitrary variation at digit $s+j$
implies $\lambda_A=\lambda_C$.

\smallskip
\noindent\emph{Boundary case, $s=t-2j$.}
Here $s>0$ and $2j<t$. We vary $A$ instead by a character $\kappa$
of index $j$ at fixed multiplication. It changes only digit
$h=s+j$ or later digits. Thus $\chi_{A_\kappa}/\chi_A$ has
index strictly less than $j$. We remove it using the strict
calculation at contact $2j$. In the remaining four terms the
ordinary translations cancel. The row translation is unchanged
by the two character changes at fixed multiplication, and the
fixed column translations cancel in the row ratio. On the weak
grade the change of character of the integrand is
$\lambda_A/\lambda_C$. In the image variation divided by
the original variation the quotient in \eqref{rigid:finite}
occurs inversely, because the reverse integral is in the
denominator of \eqref{vp:ratio}. Its contribution is therefore
$\kappa(v_{\lambda_A/\lambda_C})^T$. It depends only
on the first $s$ digits of $C$. The character of index $<j$
removed in the first step thus has constant value on
$\langle W_C(A)\rangle$ through grade $j-1$. Again it must be
trivial. Varying $\kappa$ and using the nondegenerate polar form
gives $\lambda_A=\lambda_C$, since $p\nmid T$.

In each case the two displacements at different $s$-th digits
are equal. They were already equal at equal $s$-th digits by
the induction assumption. This removes the dependence on digit
$s$ and completes the induction. When $h=1$ no induction is needed.
\end{proof}

\begin{proposition}\label{rigid:away}
Under the hypotheses of Lemma~\ref{rigid:constant}, a greatest
moving index must satisfy $2j=t$.
\end{proposition}
\begin{proof}
Suppose first that $2j>t$. Then $2h<t$. We choose $A$ such that
$U(A)$ is trivial through digit $h$ by Lemma~\ref{rigid:unit}.
We vary its character through index $h$ at fixed multiplication.
All contacts with the columns defining $U$ are strictly above $2h$.
The variation is one. On the image row the top character changes
by the same amount and $U(A^\#)$ is trivial below grade $h$.
Invariance for all top characters forces $U(A^\#)$ to be trivial
also at $h$. By \eqref{rigid:derivative} the common displacement
is zero, a contradiction.

Suppose next $2j<t$. The images are given by changes $\chi_A$ at
fixed multiplication through index $j$. We vary the row between two
members of the fixed relation against the earlier columns defining
$U$. We compute the quotient between this variation and its image by
applying the two strict character changes separately. The columns
are fixed. Hence $\chi_A(U(A))$ is independent of $A$.
The top character is also independent of $A$ by
Lemma~\ref{rigid:constant}. We make $U(A)$ trivial below grade $j$
and vary that grade freely. Its common top character must be
trivial, contradicting maximality of $j$.
\end{proof}

\subsection{The middle index}
Suppose $2j=t$. Since $p\nmid t$, the residue characteristic is
odd. Replacing $U$ by its inverse if needed, we take $m=LuM>0$ in
its $Z$-factor, with the same sign change understood in $uM$ below.
We choose $A$ such that $U(A)=1+V$ with $V$ of index at least $j$.
We use the perturbations
\begin{equation}\label{rigid:middle}
 D_1=P_{A_1}-P_A=Z^{(L-1)/2}
        \sum_{i=0}^{r-1}g_i Z^{Li},
 \qquad \deg g_i<[E:F],\quad \operatorname{index}(D_1)\ge NT+j .
\end{equation}

\begin{lemma*}[Middle perturbations]
In \eqref{rigid:middle} the initial value $\xi$ at $c$ runs through
the entire grade. Moreover, $Z\mid D_1$, $\deg D_1<n-[E:F]$
and $D'=A_1-A=-D_1\otimes\ell_A$.
\end{lemma*}
\begin{proof}
We have $T\equiv-2j\bmod L$, so $(L-1)T/2\equiv j\bmod L$.
After choosing a common homogeneous scale the values span
$1,a,\ldots,a^{r-1}$ over $k_0$. Since $L\ge3$, the smallest
permitted power of $Z$ is positive and the largest is
$N-(L+1)/2\le N-2$. The degree bound follows. Comparing the last
columns gives $D'$ with no change of subleading coefficient.
\end{proof}

For each nonconstant column $C=\gamma,S$ we set
\[
 1+B_C=P_C(A_1)P_C(A)^{-1}.
\]
We also write $\gamma$ for the repeated realization of the predecessor.

\begin{lemma}[Character on the weak grade]\label{rigid:middleinput}
On $1+W$ with $W$ of index at least $j$ and $[A,W]$ of index
at least $-j$, the expression
\[
       \mathcal F(1+W)=\theta_{\gamma,\mathrm{rep}}(1+W)
                      \psi_F(\operatorname{tr}((A-\gamma)W))
\]
is defined and invariant under conjugation by field shifts of $A$.
For an initial grade in the graded field, $\theta_A/\mathcal F$
depends only on this grade. The reverse factors for $C=\gamma,S$
are $\mathcal F(1+B_C)$, with the $S$-term strict, and $B_\gamma$
has index at least $j$ with the stated commutator bound.
The initial matrices of the $Z(A)$-conjugates of $B_\gamma$
are linear over the graded predecessor field.
\end{lemma}
\begin{proof}
Before the character calculation we factor $B_C$. Put
\[
  Q_C f=f(C)/P_A(C),\qquad G_C v=D_1v .
\]
We use polynomial representatives of degrees below $n$ and
$\deg P_C$ for $f$ and $v$.
Then $B_C=G_CQ_C$. Indeed $f-P_AQ_C f$ is
divisible by $P_C$. We evaluate its quotient first modulo $P_A$ and
then modulo $P_{A_1}$. Multiplication by $D_1$ on the last
representative requires no further reduction. On the $P_C$-blocks
$Q_C$ selects the first block and multiplies it by the inverse of
$P_A(C)$. In particular the first diagonal block of $1+B_C$ is
multiplication by $P_{A_1}(C)/P_A(C)$.

We give the character calculation, specifying the transport needed
when an index is exactly a half index. We extend Lemma~\ref{align:comm}
to $b+2c=z$ with the other inequalities unchanged. The trace in
\eqref{align:commformula} then acquires the additional summand
\begin{equation}\label{rigid:extra}
               \operatorname{tr}(uv[\beta,v]).
\end{equation}
Indeed, in the proof of that lemma one retains the term linear in
$w$ in the expansion of $(1+w)^{-1}$. The new term for the
coefficient difference $D$ is
$-\operatorname{tr}(D[u,w]w)=\operatorname{tr}(uw[D,w])$.
Higher terms have positive depth after pairing. To verify compatibility
with the factorization used there, we write
$1+u=(1+u_0)(1+u_1)$ and $1+v=(1+v_0)(1+v_1)$ with $u_0,v_0$
centralizing $\beta$. We put $Q=Q_\beta$.
The correction is, modulo positive trace depth,
\[
 \operatorname{tr}(u_1v[\beta,v])+
             \operatorname{tr}(u_0v_1[\beta,v_1]).
\]
The term with $u_0v_0[\beta,v_1]$ vanishes by cyclicity and
all terms with an additional positive factor are strict.
For the two pairs the relevant bounds are
$(b+Q-z)+2c\geq Q$ and $b+2(c+Q-z)\geq Q$.
The correction is linear in the defining element, so the
recursion adds the terms for the preceding approximation and the
coefficient difference. It vanishes at the scalar end. This proves
\eqref{rigid:extra}.

For $W$ as in the assertion,
$[\gamma,W]$ has index at least $-j$. If $\gamma$ is nonscalar,
we put $Q=dQ_\gamma>t$ in the present units. Subtraction of a
$\gamma$-linear map leaves an error of index at least $Q-j>Q/2$
by \eqref{align:crit}. This is in the strict group by
Lemma~\ref{align:membership} applied at $Q$. Thus the value
$\theta_{\gamma,\mathrm{rep}}(1+W)$ is defined. For a field
translation $g$ of $A$, we remove a $\gamma$-linear translation
of the same shift as in Proposition~\ref{align:conj}. The
remaining increment has index at least $Q-t$ and its commutator
with $\gamma$ has index at least $-t$. We use the preceding boundary
formula with $b=Q-t$, $c=j$ and parameter $Q$. The extra trace
term has index at least $(Q-t)+j-j>0$. The linear conjugation
term cancels against the change of
$\operatorname{tr}((A-\gamma)W)$, since $g$ commutes with $A$.
For scalar $\gamma$ the same conclusion follows directly from
the determinant. This proves the required invariance of
$\mathcal F$. Suppose now that the initial map is multiplication
in the graded field. We lift it to $a\in F[A]$ of index at least $j$
and write $(1+a)^{-1}(1+W)=1+W'$. Although $W'$ has index $>j$,
the commutator $[\gamma,W']$ is a priori only of index $\ge-j$.
For nonscalar $\gamma$ we subtract a $\gamma$-linear term from $W'$
by \eqref{align:crit}. The error has index at least $Q-j>Q/2$
and its commutator still has index at least $-j=(Q-j)-Q$.
Lemma~\ref{align:membership} at $Q$ puts this error in the
strict lattice. The subtracted term is itself of index $>j$.
For scalar $\gamma$ membership is immediate. Thus $1+W'$ is in
the repeated strict group at $t=2j$, which equals the strict
group of $A$ there by \eqref{align:strict}. The same identity
gives $\theta_A(1+W')=\mathcal F(1+W')$. The product $aW'$ has
index $>2j$, so it contributes no perturbation trace. Dividing
the two values on $1+W$ now leaves the ratio on $1+a$, proving
dependence only on the grade.

It remains to trace the reverse factors. We put $a_C$ equal to the
index of contact with $C$, so $a_\gamma=t$ and $a_S>t$ for the
nonconstant earlier column. We claim $B_C$ has index at least
$a_C-j$ all the way from the cut $t$ to $a_C$. Indeed let $b(s)$
denote the negative degree of the last coefficient functional in
index units at an intervening cut $s$. At $a_C$ the index of
$P_A(C)$ is $b(a_C)-a_C$ by the first nonvanishing relation.
A representative of degree below $n$ can be evaluated on $C$
without loss at that cut. Going back to $s$ the greatest possible
loss is $b(s)-b(a_C)$, since on an interval with $q$ blocks the
largest difference of weights is $q-1$ times the change of cut,
by \eqref{align:powers}. The same estimate from $t$ gives a
lower bound $b(s)-j$ for $D_1$. Thus
\[
 \operatorname{index}(G_CQ_C)\ \ge\
 b(s)-j-(b(s)-b(a_C))-(b(a_C)-a_C)=a_C-j .
\]
Here multiplication by a representative of degree below $\deg P_C$
preserves the filtered product estimate. In the commutator identity
for $B_C$ below, $P_C(A)$ is a translation at the intervening
cuts. Hence $[A,B_C]$ has index at least $-j$.
At $a_C$ one also has $\operatorname{index}[C,B_C]\ge-j$.
As before, removing the centralizer part leaves index at least
$dQ_C^{\rm crit}-j>dQ_C^{\rm crit}/2$, with the evident scalar
interpretation, where $Q_C^{\rm crit}$ is the critical depth of $C$.
This proves membership in the old character group. The first
diagonal block computed above and triangular factorization give
the reverse value
\[
       \theta_{C,\mathrm{rep}}(1+B_C)
                        \psi_F(\operatorname{tr}((A-C)B_C)),
\]
since the displayed trace is zero as verified below. For $C=\gamma$
this is exactly $\mathcal F$. For $C=S$ one has $a_C-j>a_C/2$,
so the strict character recursion propagates the expression down
through the cuts, adding the successive differences in the trace.
At $t$ it is again $\mathcal F$. Finally the estimate
$[\gamma,B_\gamma]$ of index at least $-j$ and $Q>2j$ give a
$\gamma$-linear lift of its initial map by \eqref{align:crit}.
The same holds after conjugating by $Z(A)$, whose initial map
is $\operatorname{gr}E$-linear.

In the repeated $C$ coordinates,
$Q_C A-CQ_C=-1\otimes\ell_A$ and $Q_C$ commutes with the repeated
action of $C$. Thus $\operatorname{tr}((A-C)B_C)=0$ by
$\ell_A(D_1)=0$. Commuting the defining formula for $B_C$ with $A$
gives
\[
 [A,B_C]=-D'(1+B_C)+(1+B_C)P_C(A)D'P_C(A)^{-1}.
\]
For central initial grades $W_1,W_2$ at $j$, the trace of
$(A-\gamma)W_1W_2$ is zero modulo the kernel of $\psi_F$ by the
graded corestriction pairing. Indeed the multiplication trace
factors through the purely inseparable graded step of degree $L$.
A nonzero shift modulo $L$ has zero diagonal and a scalar diagonal
occurs $L$ times. It follows that on these grades the ratio
$\theta_A/\mathcal F$ is additive. In particular its contribution
to a variation in \eqref{rigid:middle} is linear in $\xi$.
\end{proof}

\begin{theorem}\label{rigid:theorem}
In the setting of this section, an isometry preserving the earlier
classes, the oriented leading values and the variations
\eqref{rigid:J} for the products \eqref{rigid:WC} and \eqref{rigid:H}
fixes every member of the chosen relation.
\end{theorem}
\begin{proof}
By Proposition~\ref{rigid:away} only the case $2j=t$ remains.
We write $Z_0=Z(A)$, $B=B_\gamma$ and set
\[
  B_i=Z_0^i B Z_0^{-i},\qquad
        J=\sum_{i=0}^{m-1}B_i .
\]
The contribution of $Z$ to $U(A_1)U(A)^{-1}$ is the ordered
product of $1+B_i$ for $0\le i<m$. All other factors involve
strict terms for $S$ or their inverses. Their $\mathcal F$-values
cancel the corresponding reverse factors in \eqref{rigid:J} by
Lemma~\ref{rigid:middleinput}. To compute the initial matrix
of $J$, we identify the two lines on their polynomial representatives.
The multiplication operator of the old $V$ changes in index
at least $2j$ by the precision rule, since $V$ itself has index
at least $j$ and the divisor changes with excess $j$. Hence the
index-$j$ part of $U(A_1)U(A)^{-1}-1$ is multiplication by the
change of the vector $U-1$ on this grade. All the $S$ factors
are strict, so the same initial matrix is that of $J$. It is
a multiplication in the graded field and equals
$-uM\xi/(v^r a m_a'(a))$ by \eqref{rigid:derivative}.
In multiplying the $\mathcal F$-values the quadratic trace term is
\[
         S_2=\sum_{i<l}\operatorname{tr}((A-\gamma)B_iB_l).
\]
Terms of degree three in the $B_i$ have strictly positive trace
depth since $3j>t$.

In the factorization $B=G_\gamma Q_\gamma$ in the proof of
Lemma~\ref{rigid:middleinput}, the relation $Z\mid D_1$ gives
$Q_\gamma D_1=0$ and $Q_\gamma G_\gamma=0$. Hence $B^2=BD'=0$.
We apply the vanishing of the central trace just proved to $J^2$.
Modulo the kernel of the additive character this gives
\begin{align*}
  2S_2
    &=\sum_{i<l}\operatorname{tr}([A-\gamma,B_i]B_l)\\
    &=\sum_{i<l}\operatorname{tr}
         \bigl((Z_0^{i+1}D' Z_0^{-i-1}-Z_0^iD'Z_0^{-i})B_l\bigr)
     =-\operatorname{tr}(D'J).
\end{align*}
For the second equality, the term
$\operatorname{tr}([\gamma,B_i]B_l)$ vanishes after replacing
$B_l$ by a $\gamma$-linear lift of its initial map. The error
has positive index since $[\gamma,B_i]$ has index at least
$-j$ and the error in $B_l$ has index $>j$. In the term with
$A$, we conjugate the formula for $[A,B]$ by $Z_0^i$, which
commutes with $A$. Terms involving an extra $B_i$ have index
at least $-j+j+j>0$ after multiplication by $B_l$. The sum
over $0\le i<l$ therefore telescopes to
\[
 \operatorname{tr}\bigl((Z_0^lD'Z_0^{-l}-D')B_l\bigr)
                   =\operatorname{tr}(D'B)-\operatorname{tr}(D'B_l).
\]
The first trace is zero by $BD'=0$, giving the last equality
after summing over $l$.

The new row character on $U(A_1)$ contributes
$\operatorname{tr}(D'(V+J))$ in its exponent, with a minus sign
when placed in the denominator of \eqref{rigid:J}. The inverse
row product contributes $-S_2$. The monic correction is unchanged.
Thus, up to an additive character of $\xi$, the variation is the
additive phase of the quadratic form
\begin{equation}\label{rigid:quadratic}
       -\tfrac12\operatorname{tr}(D'J)
        =-\tfrac12\ell_A\left(\frac{uM\xi^2}{v^r a m_a'(a)}\right)
                   \quad\text{on the indicated grades}.
\end{equation}
The polar form is perfect. Indeed $uM$ is a unit modulo $p$,
multiplication by any nonzero $\xi$ carries the varying grade onto
the full grade detected by $\ell_A$, and $m_a'(a)\ne0$.

A different continuation in the same open subball is obtained by
a character of index $<j$. Its contribution to the unit test is
one because $U(A_1)$ is trivial below grade $j$. Therefore the
function just calculated is defined on the whole coordinate line.
Lemma~\ref{rigid:constant} says that the permutation translates
this line by one fixed element. Invariance of the ratios for every
two points says that the translation multiplies the function by a
constant independent of the point. The polar form in
\eqref{rigid:quadratic} forces the translating element to vanish,
contradicting the choice of a moving index.
\end{proof}

\section{Tame compatibility in bounded degree}\label{sec:boundedtame}

We prove tame compatibility in the supplied degree range. First
the rigidity theorem handles prime-degree steps away from $p$.
For an unramified step of degree $p$ we fix the classes of residue
degree $p$ needed for the test rows, then use the mixed variation
to detect a single polynomial coefficient. The resulting lifting
theorem permits descent from the stabilizer field in
\S\ref{sec:descent}.

\subsection{The prime-to-\texorpdfstring{$p$}{p} step}
We begin with a cyclic extension $P/F$ of prime degree $b\ne p$.
Over this field no free orbit of a totally wild class can contribute
a full class of prime-power degree downstairs. The fixed-point
comparison in \eqref{type:two} suffices.

\begin{proposition}\label{tame:coprime}
Let $P/F$ be a cyclic extension of prime degree $b\ne p$, and assume
\textup{PP1--PP3} through degree $d\in S_k$ over the tame fields
involved. Then
\[
                 i_{P/F}\calD_P(\alpha)=\calD_F(\alpha)
         \quad(\alpha\in\mathcal W_k(F),\ \dim\alpha\le d).
\]
\end{proposition}
\begin{proof}
We use the split translation and balanced variation formulas of
Corollaries~\ref{labels:translation} and \ref{tame:variations} and
the results of \S\ref{sec:rigid}, and induct on the degree of
$\alpha$. For characters the simple-character
lift on principal units is norm pullback and the assertion follows
from reciprocity. The assignment descended from $P$ and the actual
assignment over $F$ have the same conductor matrix and preserve
distances on the totally wild list by \S\ref{sec:swan}. Every proper
predecessor of a totally wild class in this list is totally wild of
strictly smaller degree. It is fixed by induction. By
Lemma~\ref{labels:include} and the argument following it we have
\eqref{labels:target} between the lines on the two lists.
Proposition~\ref{leading:fix} fixes the last graded relation and
Corollary~\ref{leading:translation} controls the differences within
that relation. At a proper change here $r=1$ and $L>1$.

We show that the variation \eqref{rigid:J} is invariant. We choose
rows $A_0,A_1$ on the assigned side at distance at most $z$ and
columns $C$ as in \S\ref{sec:rigid}, each at contact greater than
$z$. We use the parameters of these classes obtained by inverting
the assignment from $P$, and take them to have finite image.
We write $X_i,Y_C$ for these parameters,
$V_{i,C}=X_i\otimes Y_C^\vee$. Each $V_{i,C}$ has no wild
invariants. We compare the ratio for $i=1$ and $i=0$ under
restriction to $W_P$.

The twisting elements $c_F(V_{i,C},\psi_F)$ coincide modulo
principal units for the two rows. Indeed their images over $P$
are calculated by Lemma~\ref{labels:include}. Over $P$, PP2--PP3
and Corollary~\ref{labels:translation} calculate these elements on the
scalar extensions of the \emph{assigned} lines. The two evaluations
of $P_C$ have the same shift and initial multiplication, since
the row change is strictly below the contact. Their norms agree
modulo principal units. More explicitly, after identifying the
powers spaces, the ratio of the two multiplication operators has
identity initial action. Its determinant belongs to the principal
units by triangular reduction on the ideal chain. The assertion
over $F$ follows by intersection with $F^\times$.

We induce the restriction of each $V_{i,C}$ to $W_F$. This gives
the sum of the $b$ twists by the characters of $\Gal(P/F)$.
The induction constants in the row quotient cancel by
Lemma~\ref{ar:ind}. The additional tame twisting factors cancel by
the preceding paragraph. Thus the arithmetic quotient over $P$
is the $b$-th power of the arithmetic quotient over $F$. A balancing
scalar has the same property since its norm to $F$ is its $b$-th
power. This is one place where an argument using only unramified
twists would not suffice.

By Proposition~\ref{align:lift} the aligned ground representatives
remain aligned over $P$, even if the ramified extension inserts
new half levels in the filtration. By the definition of the
assignment their extended classes are the actual supplied classes
over $P$. All polynomial evaluations are ground elements. In the
unit product keep the same ground scalar, including its unit part
relative to a uniformizer of $P$. Taking principal parts commutes
with inclusion, and the values of the extended characters on
ground principal units are the $b$-th powers of their original
values. The monic correction also becomes its $b$-th power by
trace pullback. The variation over $P$ is therefore
$\mathcal J_{\rm assigned}^{\,b}$. PP3 downstairs and upstairs,
with the comparison just made on the arithmetic side, now give
\[
                    \mathcal J_{\rm actual}^{\,b}
                         =\mathcal J_{\rm assigned}^{\,b}.
\]
Since $p\nmid b$, raising to the $b$-th power is injective on the
$p$-power roots of unity. Theorem~\ref{rigid:theorem} fixes each
class within its relation. This closes the induction.

The proof used only totally wild parameters of the indicated degrees.
For a tower of such cyclic steps one applies the proposition successively
over the intermediate fields. The degree of the representation stays
unchanged, because the wild inertia group does.
\end{proof}

\subsection{Fixing the classes with residue degree \texorpdfstring{$p$}{p}}

\begin{lemma}\label{tame:residue}
Let $P/F$ be unramified of degree $p$, and assume \textup{PP1--PP3}
in ranks through $ph$. Suppose that all totally wild classes through
degree $h$ are fixed for $P/F$. Then a class arising from a free
orbit of $p$ totally wild classes of degree $h$, with last proper
change over a totally ramified predecessor of degree $h$, is fixed.
\end{lemma}

\begin{proof}
The proof uses comparisons only in ranks through $ph$.
If the class moves, it satisfies case (ii) of
Proposition~\ref{tame:leading}. We write $k=k_F$, $k'=k_P=k(\xi)$, and
$z=y-x$. At $y$ we choose a row $C$ with symbol $bv$, $b\in k$,
and vary it to $C'$ at $z$. As balancing column $S$ we take the
predecessor if $b\ne0$, and a nonzero ground symbol if $b=0$.
All these lines have degree $h$, are totally wild and are fixed.
Both contacts are at $y$. The valuations of $P_A(C)$ and $P_S(C)$
are $pw$ and $w$, and likewise on $C'$. We claim that
\begin{equation}\label{tame:interpcompare}
                 [V_A V_S^{-p}]_p=[V_{A'} V_S^{-p}]_p .
\end{equation}

We choose the inducing parameter of the assigned class over $P$ and
ground parameters for the rows and the balancing column. One can
take finite images by unramified twisting. We form the analogous
arithmetic quotient. By PP3 over $F$ this gives the right side.
For the first column the tensor product with the induced parameter
is induced from one pair over $P$. For the balancing column,
inducing the restriction gives all $p$ unramified twists of the
ground pair. The two rows have the same conductor against $S$
by the common contact and the split conductor formula. They have distinct wild orbits from $S$, so the inertia invariants
of the corresponding tensor products vanish. Thus \eqref{ar:power}
gives the $p$-th power of the ground ratio for the balancing column,
whereas \eqref{ar:single} gives one ratio for the first column.
Induction constants cancel in both variations.

Over $P$, PP3 now gives a variation with two columns of degree
$h$ and weights $1,-1$. Its first column is one interior of $A$.
We apply \eqref{tame:balanced}. The norm of the first interior
polynomial evaluated at a ground row is $P_A$ evaluated there,
since the product over the $p$ embeddings is $P_A$. The norm of
the balancing evaluation is its $p$-th power. The characters on
the two extended rows are norm pullbacks. On the first column
the selected interior uses the very same parameter field as $A$,
and on the balancing column norm again raises the ground argument
to the $p$-th power. The monic exponents are zero on both sides.
This gives the left side of \eqref{tame:interpcompare}.

By \eqref{tame:mixed} at $x+z=y$, cancellation of the common
balancing term implies
\[
      \psi_F\left(\ell_A\left(D_A(A)
                      \frac{D_C(A)}{P_C(A)}\right)\right)=1.
\]
Here $hx$ is integral. We fix once and for all a nonzero
homogeneous $u_0$ of degree $x$ in the predecessor field,
independent of $b$. For each $b$ the initial terms of $D_C$
at $A$ range over $vu_0 c$, $c\in k$, by
Proposition~\ref{tame:realization}, with zero allowed by taking
no change. The denominator has symbol $v(\xi-b)$, so the
quotients are $u_0 c/(\xi-b)$ for the same $u_0$ throughout.
The leading term of $D_A(A)$ is nonzero of degree
$pw+y-x$ by \eqref{tame:first}. Consequently multiplication by
$u_0 D_A(A)$ followed by $\psi_F\circ\ell_A$ gives a nontrivial
additive character on $k'$, since $b_A=pw+y$ is precisely the
grade detected by the last coefficient. We write this character as
$u\mapsto\bar\psi_F(\operatorname{Tr}_{k'/k}(\lambda u))$ with
$\lambda\in k'^\times$. Varying $c$ yields
\[
 \sum_{\sigma\in\Gal(k'/k)}
                \frac{\lambda^\sigma}{\xi^\sigma-b}=0
                \qquad (b\in k).
\]
Clearing denominators gives a polynomial of degree at most $p-1$
vanishing at all $|k|\ge p$ elements of $k$. Evaluation of this
zero polynomial at $\xi$ contradicts $\lambda\ne0$, since the
conjugates of $\xi$ are distinct.
\end{proof}

\subsection{Separating a single coefficient}

\begin{theorem}[Bounded tame lifting]\label{tame:tl}
Assume \textup{PP1--PP3}. For each totally wild $\rho$ of degree at
most $p^k$ and every finite tame Galois extension $M/F$, the
endo-class $\vartheta(C_M(\rho|_{W_M}))$ is the unique $M/F$-lift of
$\vartheta(C_F(\rho))$.
\end{theorem}

\begin{proof}
The hypotheses PP1--PP3 are inherited by every finite tame extension
of $F$, so the theorem applies with any such extension in place of
$F$. This gives \eqref{eq:tl} in general.
We induct on $d=\dim\rho$ simultaneously over all tame ground
fields. The essential step is unramified of degree $p$. If two
classes differ, we isolate the first differing block of their
polynomials and enlarge its valuation gap by a tame extension.
We then construct two test rows of smaller wild degree. Inducing
one row at a time gives a phase identity within the rank bound,
while the mixed variation detects the block and contradicts that
identity. A tower argument completes the proof.

\medskip
\noindent\emph{Step 1. The first differing block.}
For $d=1$ both operations on principal units are norm pullback by
reciprocity and the determinant rule. Assume $d>1$. We first consider
$P/F$ unramified of degree $p$. Every proper predecessor of a totally
wild degree-$d$ class has degree at most $d/p$ and is totally wild.
Thus the induction hypothesis allows the use of case (i) of
Proposition~\ref{tame:leading}.

Suppose that $A$ and $A'$ differ. With the notation there, we put
\[
        t=dy,\qquad T=dw,\qquad j=dx,\qquad L=d/h.
\]
Since $w$ has order $L$ modulo $h^{-1}\mathbf Z$ and
$h b_\gamma\in\mathbf Z$, we have
\[
 0<j<t,\qquad p\nmid tT,\qquad T\equiv-t\pmod L .
\]
We write
\[
            D_A=P_{A'}-P_A=\sum_{i=0}^{L-1}g_i Z^i,
            \qquad \deg g_i<h .
\]
In units of $d\nu$, the coefficient indices are multiples of $L$.
The weights $iT$ are distinct modulo $L$. Thus exactly one block,
say $i=l$, attains the index $LT+t-j$ in \eqref{tame:first}, and
\begin{equation}\label{tame:block}
                         lT\equiv t-j\pmod L .
\end{equation}
Every other block has index at least one greater.

\medskip
\noindent\emph{Step 2. Enlarging the valuation gap.}
Let $q=|k_F|$. We choose $m$ prime to $p$ with $e=q^m-1>4d^2$ and set
\[
    F'=F_m(\varpi_F^{1/e}),\qquad P'=PF',
\]
where $F_m/F$ is unramified of degree $m$. Since $F_m$ contains
the $e$-th roots of unity, $F'/F$ is Galois, of order $em$ prime
to $p$. So is $P'/P$, while $P'/F'$ is unramified of degree $p$.
The prime-to-$p$ extensions are towers of prime-degree cyclic
extensions, by their unramified and inertia parts. By
Proposition~\ref{tame:coprime} over $F$ the actual class over $F'$ is the
lift of $A'$. By the same input over $P$ and transitivity, the class
assigned by descent from $P'$ is the lift of $A$. Neither step uses
the desired comparison over $P'/F'$.

We keep the original polynomials, writing the same letters for the
lifted realizations. We normalize valuations by $\nu_{F'}(\varpi_{F'})=1$.
In the new units $d\nu$ we write
\[
                  Y=et,\qquad W=eT,\qquad X=ej .
\]
All totally wild parameter fields stay fields, of their original
degrees. The gap between the distinguished block and every other
block is now at least $e$.

\medskip
\noindent\emph{Step 3. Choosing the weights.}
We choose an integer $0<\delta<2L$ with
\[
              a=(W+\delta)/L\in\mathbf Z,\qquad p\nmid a .
\]
The first positive solution of the divisibility condition is less
than $L$, since $p\nmid W$. Adding $L$ increases the quotient by one.
We set
\begin{equation}\label{tame:indices}
        R=X-l\delta,\qquad U=Y-R=e(t-j)+l\delta .
\end{equation}
By \eqref{tame:block} and $W\equiv-Y\pmod L$,
$L$ divides both $W+R$ and $U$. In detail,
$l\delta\equiv-lW\equiv X-Y\pmod L$, so $R\equiv Y\pmod L$.
As $l<L$ and $e>4L^2$ we have
\[
           R>\delta,\qquad 0<U<Y-\delta,\qquad
                       2l\delta<\min(X,U).
\]
The last inequality permits a mixed variation with sum of change
depths slightly greater than $Y/d$.

\medskip
\noindent\emph{Step 4. Constructing rows of smaller wild degree.}
Over $P'$ we take two polynomials
\[
                  P_C=Z+H_1,\qquad P_{C'}=Z+H_1+H_2,
                  \qquad \deg H_i<h .
\]
We choose $H_1(\gamma)$ of index $W+\delta$ with leading coefficient
of degree $p$ over $k_{F'}$ relative to a homogeneous generator
from $EF'$. Let $H_2(\gamma)$ vary over all leading values at index
$W+R$, allowing higher valuation for zero. Both indices are multiples
of $L$, precisely the value group of $EP'$ in these units.
In particular each choice can be made with a polynomial of
degree below $h$ by expansion in powers of $\gamma$.

The companion matrices on the one $EP'$-line are
\[
 C=\gamma-H_1(\gamma)\otimes\ell_\gamma,\qquad
 C'=C-H_2(\gamma)\otimes\ell_\gamma.
\]
The last functional has index $-(Y+W)$ because $Y+W=de b_\gamma$
in terms of the original $b_\gamma$. The changes have depths
$(Y-\delta)/d$ and at most $U/d$, respectively. Both rows have
symbol zero at $Y/d$. We denote these matrices viewed over $F'$ by
$B,B'$. Their polynomials are
\[
 P_B=\prod_{\sigma\in\Gal(P'/F')} P_C^\sigma,\qquad
 P_{B'}=\prod_{\sigma\in\Gal(P'/F')} P_{C'}^\sigma .
\]
The factors are irreducible over $P'$ and distinct by the choice of
leading coefficient of $H_1$. Each product is irreducible because its
factors are transitively permuted. In particular
$F'[B]=P'[C]$ and $F'[B']=P'[C']$ inside the corresponding
endomorphism rings. Proposition~\ref{tame:realization} supplies the
aligned characters downstairs and on the indicated interiors.

Over $F'$ the last proper change of each of $B,B'$ has ramification
ratio one and residue ratio $p$. Lemma~\ref{tame:residue} applies
to both, since all totally wild classes through $h\le d/p$ are
fixed over $F'$ by induction. We have used ranks at most
\[
                           ph=pd/L\le d .
\]
In particular, if $L=p$ the full rows can have the same rank as the
disputed column. This is one place where the equal-rank hypothesis
in PP3 enters.

\medskip
\noindent\emph{Step 5. Comparing one induced row at a time.}
We use columns $A,\gamma$ of weights $a,-W$. The valuation of $Z(C)$
has index $W+\delta$. In $P_A(C)$ the constant block has index
$LW$ and every block of positive index in the $Z$-expansion has
strictly greater weight. This follows from the initial relation
$Z^L-c$ and the one-line powers norm. It holds also on $C'$ and
for $A'$. Hence
\begin{equation}\label{tame:unit}
                   P_A(C)^a Z(C)^{-W}\ \text{is a unit},
                   \qquad aLW-W(W+\delta)=0 .
\end{equation}
The two contacts have depths $Y/d$ and $(Y-\delta)/d$, both
strictly greater than $U/d$. Let $V_D$ denote the row variation
over $P'$ on $C,C'$ and $V_D^0$ the variation over $F'$ on $B,B'$.
In $V_{A'}$ we use the simple-character lift of the actual column
over $F'$. We claim
\begin{equation}\label{tame:singlepair}
 [V_A^a V_\gamma^{-W}]_p
     =[(V_{A'}^0)^a(V_\gamma^0)^{-W}]_p
     =[V_{A'}^a V_\gamma^{-W}]_p .
\end{equation}

For the first equality, we take inducing parameters $\tau,\tau'$ over
$P'$ for the two fixed ground classes $B,B'$. Their representatives
can be chosen independently in their Galois orbits so that their
assigned interiors are $C,C'$. The ground columns are invariant on
restriction. For each ground parameter $\sigma$ the projection formula
is
\[
  (\Ind_{W_{P'}}^{W_{F'}}\tau)\otimes\sigma^\vee
   \simeq\Ind_{W_{P'}}^{W_{F'}}
                (\tau\otimes\sigma^\vee|_{W_{P'}}).
\]
Thus \eqref{ar:single} applies in the row variation. The arithmetic
expression gives the middle term by PP3 over $F'$ and the first
term by PP3 over $P'$, since the assigned class comes from that
field. There is one pair over $P'$ for each ground column.

For the second equality we use \eqref{tame:balanced}. The row unit
of \eqref{tame:unit}, now formed with $A'$, belongs to the same
field $F'[B]=P'[C]$ and has the same principal-unit character
on both sides. The same is true for the second row. For either
ground column $D=A',\gamma$ one has
\[
 N_{F'[D]P'/F'[D]}
       \left(\frac{P_{C'}(D)}{P_C(D)}\right)
                      =\frac{P_{B'}(D)}{P_B(D)} .
\]
The norm pullback rule therefore identifies the column terms.
The subleading coefficient of $P_B$ is the trace of that of $P_C$,
and similarly for $B'$. The monic corrections agree by trace
transitivity. Their exponent $ad-Wh=h\delta$ need not vanish.
They cancel between the two expressions. This computation uses
the character lift of $A'$ alone, without identifying it with the
class supplied over $P'$.

Canceling the common balancing term in \eqref{tame:singlepair}
gives
\begin{equation}\label{tame:punit}
 \left[\frac{\Gamma_{P'}(C',A')\Gamma_{P'}(C,A)}
             {\Gamma_{P'}(C',A)\Gamma_{P'}(C,A')}\right]_p^{a}=1 .
\end{equation}
The exponent is prime to $p$. Restricting an induced row before
applying the pair comparison would have introduced all $p$ of its
conjugates and lost this conclusion.

\medskip
\noindent\emph{Step 6. Detecting the first difference.}
In \eqref{tame:mixed} we take depths $Y/d,X/d,U/d$ in place of
$y,x,z$. By \eqref{tame:indices} the excess is $l\delta/d$,
and twice that excess is strictly smaller than either change depth.
The zero symbol on the row is coprime to the relation on the column.
The additive character in \eqref{tame:mixed} has $p$-power order.
It follows from \eqref{tame:punit} that
\begin{equation}\label{tame:vanishing}
 \psi_{P'}\left(\ell_C\left(
             \frac{D_A(C)}{P_A(C)}H_2(C)\right)\right)=1
                     \qquad\text{for every allowed }H_2 .
\end{equation}
The variation formula applies to any nonzero leading
term of $H_2$ on the prescribed grade. The zero term requires
no application of a formula for an exact change of depth.
It gives the identity directly by taking $H_2=0$.

Evaluation at $C$ preserves the valuations of all coefficients
$g_i$ of degree less than $h$. Compared with the weights at $Y/d$,
the $i$-th block gains $i\delta$ in index. The block $l$ remains
uniquely minimal since the original gap after extension is at least
$e>l\delta$. Consequently
\[
 \begin{aligned}
 d\nu(D_A(C))&=LW+e(t-j)+l\delta=LW+U,\\
 d\nu(D_A(C)/P_A(C))&=U,\\
 U+(W+R)&=Y+W .
 \end{aligned}
\]
The elements $H_2(C)$ range over the entire graded line of index
$W+R$. Multiplication by the nonzero initial form of
$D_A(C)/P_A(C)$ carries it onto the line of index $Y+W$.
On that line $\ell_C$ has nonzero reduction by the preserved powers
norm and the definition of $b_\gamma$. Its image is all of $k_{P'}$
by linearity. The residue trace $k_{P'}\to k_{F'}$ is surjective
even in degree $p$, so the resulting additive character is nontrivial.
This contradicts \eqref{tame:vanishing} and proves the degree-$p$
unramified step.

\medskip
\noindent\emph{Step 7. Passage to a tame tower.}
We pass up the maximal unramified subextension of $M/F$
in prime-degree steps, and then up the cyclic tame inertia extension
in prime-degree steps. Each step is covered either by the unramified
case just proved or by Proposition~\ref{tame:coprime}. Wild inertia
is unchanged throughout, so
the parameter stays totally wild of dimension $d$. Uniqueness and
transitivity of the lifts give the assertion for $M/F$.
\end{proof}

\clearpage
\part{Construction and normalization of the correspondence}

\section{The tame parameter field and the classification}\label{sec:descent}

In this section we assume PP1--PP3, so that \eqref{eq:tl} holds in
the range $S_k$ by Theorem~\ref{tame:tl}. Only tame Galois extensions
are needed in that identity. We first remove the dependence on the
splitting field in \eqref{swan:assign}. We then identify the
minimal field of definition and construct the inverse to algebraic
induction. This classification provides the parameters used in
\S\ref{sec:supply} and isolates the two scalar choices in a
correction.

\subsection{The minimal field of definition}
For $\alpha\in\widehat P_F$ of degree $d\in S_k$ and stabilizer
field $E$, we define
\[
          \Theta_F[\alpha]=i_{E/F}\calD_E(\alpha).
\]

\begin{lemma*}[Independence of the splitting field]
The class $\Theta_F[\alpha]$ depends only on the $W_F$-orbit of
$\alpha$. For every tame Galois extension $L/F$ containing $E$,
\begin{equation}\label{descent:normal}
         i_{L/E}\calD_L(\alpha)=\calD_E(\alpha),\qquad
         i_{L/F}\calD_L(\alpha)=\Theta_F[\alpha].
\end{equation}
\end{lemma*}
\begin{proof}
Conjugation transports the stabilizer and its assigned class,
and the maps $i$ commute with transport. Applying \eqref{eq:tl}
over $E$ to an extension of $\alpha$ gives the first identity.
Transitivity gives the second.
\end{proof}
\begin{theorem}\label{descent:min}
The tame parameter field of $\Theta_F[\alpha]$ is $F$-isomorphic to
$E$. The map $[\alpha]\mapsto\Theta_F[\alpha]$ is a bijection
\[
 W_F\backslash\{\alpha\in\widehat P_F:\dim\alpha\in S_k\}
   \ \xrightarrow{\ \sim\ }\
 \{\Theta\in\Endo(F):d_\wild(\Theta)\in S_k\}.
\]
It satisfies $\deg\Theta_F[\alpha]=[E:F]d$.
\end{theorem}
\begin{proof}
We write $\Theta=\Theta_F[\alpha]$, and let $E_0/F$ be its tame
parameter field. The existence of the totally wild $E/F$-lift
$\calD_E(\alpha)$ gives an embedding of $E_0$ in $E$. Indeed in
the corresponding factor of $E\otimes_F R$, for $R$ a parameter
field of $\Theta$, the compositum with the image of $E_0$ is tame
over $E$ and hence is $E$ itself.

We take $L$ to be the normal closure of $E/F$. This field already
contains every conjugate of $E_0$. We put $G=\Gal(L/F)$. By
\eqref{descent:normal}, $\calD_L(\alpha)$ is a lift of $\Theta$.
Since $W_L$ fixes $\alpha$, the following stabilizers in $G$ are
defined, and Proposition~\ref{type:onefield} gives
\[
     \Stab_G(\calD_L(\alpha))=\Stab_G(\alpha)=\Gal(L/E).
\]
By Lemma~\ref{type:lift} the first stabilizer is $\Gal(L/\iota E_0)$
for the embedding $\iota$ indexing this lift. Taking fixed fields
gives $\iota E_0=E$. The lifts all have degree $d$ and there are
$[E:F]$ of them. Adding the degrees in $L\otimes_F R$ proves the
degree assertion.

If two wild constituents give the same class, we take a common tame
normal extension containing both stabilizer fields. Their images
under $\calD_L$ are conjugate, as they lift the same class.
Equivariance and injectivity of $\calD_L$ show that the two wild
constituents are conjugate.

For surjectivity we take a class $\Theta$ on the right, a tame
parameter field $E$ and a totally wild lift $\Psi$ over $E$.
We choose $\alpha=\calD_E^{-1}(\Psi)$. Its stabilizer field $E_1$ is
contained in $E$. In a tame normal closure $L/F$ we use \eqref{eq:tl}
over both $E_1$ and $E$. The two descents of $\calD_L(\alpha)$
are respectively $\Theta_F[\alpha]$ and $\Theta$, hence coincide.
The first part of the proof now implies $[E_1:F]=[E:F]$, so $E_1=E$.
\end{proof}

\begin{corollary}\label{descent:base}
For every finite tame extension $K/F$,
$i_{K/F}\Theta_K[\alpha]=\Theta_F[\alpha]$. The lifts of
$\Theta_F[\alpha]$ to $K$ correspond bijectively to the $W_K$-orbits
inside $W_F\alpha$. In particular, writing $\Theta_F[X]$ for the
class of a wild constituent of $X$,
\[
  s_F(\Theta_F[X],\Theta_F[Y])=
                 \frac{\Sw_F(X^\vee\otimes Y)}{\dim X\dim Y}
\]
whenever the two wild degrees are in $S_k$.
\end{corollary}
\begin{proof}
We choose $L/F$ tame Galois containing $K$ and the stabilizer field
of $\alpha$. The stabilizer over $K$ is the compositum of those
two fields. We use \eqref{descent:normal} over $K$ and $F$, and
transitivity. A lift has the same wild degree, as follows by
passing to a further normal field splitting the tame parameter
field. Applying Theorem~\ref{descent:min} over $K$ and $F$ now
identifies the fiber with the indicated orbit set. The final
assertion follows from Theorem~\ref{swan:onefield} using a common $L$.
\end{proof}

\subsection{Algebraic induction and its inverse}
We use the construction with simple types of Bushnell and Henniart
\cite[\S5.9, (5.9.1), \S5.3 Cor.~1 and \S5.8]{Effective}.
Their regular orbit bijection, twisting rule and naturality
precede their comparison with Weil representations.

\begin{proposition*}[Algebraic induction]
Let $\Theta$ have tame parameter field $E$,
fix a totally wild lift $\Psi$
over $E$ and let $d=\deg\Psi$. Let $T/E$ be unramified of degree
$m$, let $\Psi_T$ be the unique lift of $\Psi$ and put
$\Delta=\Gal(T/E)$. There is a canonical bijection
\begin{equation}\label{descent:algebraic}
 \operatorname{ind}^{\mathrm{alg}}_{T/F}\colon
 \Delta\backslash\A_d(T;\Psi_T)^{\Delta\text{-}\reg}
          \xrightarrow{\ \sim\ }\A_{m\deg\Theta}(F;\Theta).
\end{equation}
It is natural under transport of the fields and of the chosen lift.
Its compatibility with the internal action of $\tx(E)$ is
\begin{equation}\label{descent:internal}
 \operatorname{ind}^{\mathrm{alg}}_{T/F}
       \bigl(\pi(\chi\circ\Nr_{T/E})\bigr)
  =\chi\odot_\Psi\operatorname{ind}^{\mathrm{alg}}_{T/F}\pi .
\end{equation}
\end{proposition*}
One may use this formula to read the internal action in the
coordinates of \eqref{descent:algebraic}. The formula is well defined
on orbits because the twisting character is $\Delta$-invariant.

\begin{theorem}\label{descent:naive}
Under \textup{PP1--PP2} and \eqref{eq:tl}, there is a canonical
bijection $\bN_F$ from irreducible Weil representations of wild degree
in $S_k$ to supercuspidal representations whose endo-class has wild
degree in $S_k$. It preserves ranks, sends the $W_F$-orbit of
$\alpha$ to the class $\Theta_F[\alpha]$, and agrees with $C_F$
on totally wild representations. In particular it gives a bijection
in every degree $n<p^{k+1}$.
\end{theorem}
\begin{proof}
We choose a constituent $\alpha$ of $\sigma|_{P_F}$ and write
$\sigma=\Ind_{W_T}^{W_F}\eta$ as in Theorem~\ref{w:ind}.
We put $\Theta=\Theta_F[\alpha]$, $\Psi=\calD_E(\alpha)$. Then
$\Psi_T=\calD_T(\alpha)$. To justify this identity, we extend
$\alpha$ to $W_E$ by Lemma~\ref{w:extend} and apply \eqref{eq:tl}
to the restriction of this extension to $W_T$. The regular
representation $\eta$ itself need not extend to $W_E$.

By Proposition~\ref{type:onefield}, $C_T$ identifies $\G(T;\alpha)$
with $\A_d(T;\Psi_T)$. It is $\Delta$-equivariant and bijective by
PP1--PP2, so it identifies the regular subsets and their orbits.
We put
\begin{equation}\label{descent:N}
              \bN_F(\sigma)=\operatorname{ind}^{\mathrm{alg}}_{T/F}
                                      C_T(\eta).
\end{equation}
The two orbit bijections imply that this is a bijection for each
fixed orbit of $\alpha$ and each fixed $m$. Its rank is
$m\deg\Theta=[T:F]d$. Conjugating $\alpha$ transports every term
in the construction. Hence the result is independent of the
representative.

For the inverse we take $\pi\in\A_n(F;\Theta)$.
We choose $E$ and $\Psi$ as in \eqref{descent:algebraic}, put
$\alpha=\calD_E^{-1}(\Psi)$ and $m=n/\deg\Theta$.
Theorem~\ref{descent:min} and its proof show that $E$ is the
stabilizer field of $\alpha$. We apply the inverse of
\eqref{descent:algebraic}, then $C_T^{-1}$ to a representative,
and induce to $W_F$. Theorem~\ref{w:ind} proves irreducibility and
independence of the representative. The orbit bijection on classes
shows that this inverse exhausts the specified locus. For a totally
wild representation $E=T=F$ and the algebraic induction is the
identity. Finally, both wild degrees divide the rank, so a rank
strictly below $p^{k+1}$ forces them to be at most $p^k$.
\end{proof}

Theorem~\ref{descent:naive} includes certain ranks far above the
bound in Theorem~\ref{main}. This concerns classification only.
Even in a supplied rank, if $m>1$ or $E\ne F$,
\eqref{descent:N} does not yet identify $\bN_F(\sigma)$ with
$C_F(\sigma)$.

\subsection{The two scalar choices in a correction}\label{descent:correction}
We fix $[\alpha]$ and $m$. A correction by an internal tame character
$\mu$ of $E$ takes the form
\begin{equation}\label{descent:correct}
 \LL^\mu_F(\sigma)=\mu\odot_\Psi\bN_F(\sigma)
   =\operatorname{ind}^{\mathrm{alg}}_{T/F}
      \bigl(C_T(\eta)(\mu\circ\Nr_{T/E})\bigr).
\end{equation}
Such a correction is automatically bijective on this fiber if $\mu$
is independent of the regular inducing label. The subgroup
$\ux(E)[m]$ of unramified characters of order dividing $m$ acts
trivially by \eqref{descent:internal}. The following elementary
observation explains how two pieces of local data can specify the
correction without choosing an $m$-th root canonically.

\begin{lemma}\label{descent:scalar}
Let $R/E$ be a totally ramified parameter field of degree $d$,
a power of $p$, with uniformizer $\varpi_R$.
Suppose a character $\zeta$ of $k_T^\times$
has the form $\zeta=\zeta_0\circ\Nr_{k_T/k_E}$. Given $z\in\C^\times$,
there is a unique class of characters $\mu\in\tx(E)/\ux(E)[m]$
such that
\[
       (\bar\mu\circ\Nr_{k_T/k_E})^d=\zeta,\qquad
               \mu(\Nr_{R/E}\varpi_R)^m=z ,
\]
where the bar means restriction to residue units.
If the second condition is prescribed by a tame character $R_m$
of $R^\times$, it holds for every $y\in R^\times$ in the form
$\mu(\Nr_{R/E}y)^m=R_m(y)$ provided
$z=R_m(\varpi_R)$ and $\overline{R_m}=\zeta_0^m$.
\end{lemma}
\begin{proof}
The finite-field norm is onto and raising to the $d$-th power is
invertible on the character group of $k_E^\times$. Thus
$\bar\mu^d=\zeta_0$ specifies exactly the unit part of $\mu$.
The element $\Nr_{R/E}\varpi_R$ has valuation one in $E$. Prescribing
an $m$-th root of $z$ as its value extends the unit character, and
the different choices differ by precisely $\ux(E)[m]$. On units the
norm from $R$ induces the $d$-th power on the common residue field.
This proves the last assertion.
\end{proof}

The hypothesis on the finite label in the lemma has content. For
example, in odd residue characteristic the quadratic character of
$k_T^\times$ is the pullback of that of $k_E^\times$, since evaluating
the latter on a norm raises an element to the power $(q_T-1)/2$.
The lemma does not determine which character occurs or compute the
scalar $z$. Those are the two required calculations with the type.

\section{Identification of the supplied endo-classes}\label{sec:supply}

We prove that the endo-class of every supplied representation
equals its assigned class. This identifies the fibers on which
we subsequently compare the values of the correspondence.
Equation~\eqref{descent:normal} allows us to choose the field of
assignment freely. In particular, the parameter restrictions to
the stabilizer fields have the assigned totally wild classes.
We must still identify the class of a supplied induction over $F$.
We do this by comparing balanced variations over the unramified
fields of the rows and then applying rigidity.

\subsection{Moving one row over its unramified field}
By Corollary~\ref{swan:bounded} there is a permutation $\#$ of
the classes of degree in $S_k$ that carries $\Theta_F[X]$ to
$\vartheta(C_F(X))$. By definition it fixes all totally wild classes.
When we realize a full entry of degree $df$ with class of residue
degree $f$, write $D/F$ for the unramified field of degree $f$ and
$K$ for its parameter field. By Theorem~\ref{descent:min} its
parameter has the form $\Ind_{D/F}\rho$ with $\dim\rho=d$.
An interior over $D$ of the assigned line is the class of $C_D(\rho)$
for the appropriate embedding. The remaining interiors correspond
to its conjugates. In particular the hypotheses on interiors in
Proposition~\ref{labels:extract} hold when the second unramified
field is contained in the first.

\begin{lemma*}[An unramified coefficient action]
Suppose an unramified coefficient field acts on a conforming sum
and commutes with its final multiplication. An earlier approximation
at cut $\rho_0$ may be conjugated to commute with that field,
preserving the strict translation identity
and the component polynomials of the final multiplication.
\end{lemma*}
\begin{proof}
The approximation need not initially commute with the action.
On the graded space the residue action is linear over the graded
field of the approximation. We choose, on each component, a basis over
the graded compositum, and lift this basis to the centralizer of the
approximation. It gives an action of the residue units in that
centralizer with the same initial action. For the two actions
$\iota_0,\iota_1$ of the residue torus $G$ the operator
\[
             g=|G|^{-1}\sum_{\zeta\in G}
                    \iota_1(\zeta)\iota_0(\zeta)^{-1}
\]
intertwines the two actions and has identity initial map. The order
of $G$ is prime to $p$, even when the residue degree is divisible
by $p$. If the cut is $\rho_0$, each commutator of the actual
coefficient action with the approximation has degree at least
$-\rho_0$, since the action commutes with the final multiplication.
The same bound follows for the commutator of $g$. We conjugate the
approximation to commute with the actual coefficient action.
In degree $-\rho_0$ the difference of coefficients is the
initial part of a commutator, since $g$ has identity initial
map. Its corestriction vanishes. Proposition~\ref{align:conj}
therefore allows this change with the strict character identity
preserved, including the remaining linear perturbation. As in
Proposition~\ref{vp:interior} this gives the component polynomials
of the original multiplications.
\end{proof}

The two rows require a single coefficient action in their
shared coordinates.

\begin{lemma}[Alignment on the two interiors]\label{supply:joint}
Let $A_0,A_1$ be full rows aligned on a common powers space
at depth $z>0$, strictly below both critical depths, in the
sense of \S\ref{vp:sec}. Suppose their parameter fields
$K_i=F[A_i]$ have common residue degree $f$ and totally ramified
degree $d$ over their maximal unramified subfields. Let $D/F$
be unramified of degree $f$. Suppose that the embeddings of
$D$ in the $K_i$ agree on the common graded space. Then the corresponding
interior characters over $D$ are aligned at $z$ in powers
coordinates for the actual component polynomials of the $A_i$.
If $d$ is a power of $p$ this remains so after any further
unramified extension.
\end{lemma}
\begin{proof}
The common graded action is provided by the full-degree
one-block comparison in Proposition~\ref{align:full}. Namely
$\nu(A_1-A_0)\ge-z$ and $Q_{A_i}>z$ identify the two graded
fields of multiplication operators. Their degree-zero fields
identify the residue fields. We choose embeddings
$\iota_i:D\to K_i$ with this residue identification and apply
the preceding average with $G$ the Teichm\"uller units of $D$.
The two actions on $G$ agree on grades, so $\nu(g-1)>0$ and
$g\iota_0(a)=\iota_1(a)g$ for every $a\in D$, since the lifts
generate $D$ over $F$. For each $\zeta\in G$ one has
\[
 [A_0,\iota_1(\zeta)]=[A_0-A_1,\iota_1(\zeta)],
              \qquad [A_0,\iota_0(\zeta)]=0 .
\]
Consequently $\nu([A_0,g])\ge-z$. We put
$A'_1=g^{-1}A_1g$ and keep $A_0$ fixed. Both now commute with
$\iota_0(D)$ and $\nu(A'_1-A_0)\ge-z$.

We write $\theta_i$ for the ground characters. On the strict group
at $z$ the aligned identity and \eqref{align:transport} give
\[
 \begin{aligned}
 \frac{\theta_1(g(1+v)g^{-1})}{\theta_0(1+v)}
    &=\psi_F\!\left(\operatorname{tr}_F\left(
         (g^{-1}A_0g-A_0)v+(A_1-A_0)gvg^{-1}\right)\right)\\
    &=\psi_F\!\left(\operatorname{tr}_F((A'_1-A_0)v)\right).
 \end{aligned}
\]
In particular it is the full perturbation that survives the
change of coordinates. We intersect the common group with the
centralizer of $\iota_0(D)$. The restriction theorem
\cite[(2.3.1)--(2.3.2), \S2.4]{Effective} gives exactly the
interior characters and groups. Indeed $D$ acts through the
chosen embeddings in the parameter fields, and the ideal
chains and the degrees of the strict cut have not changed under
this unramified restriction. For $D$-linear $v$ the trace on the
last line is $\operatorname{Tr}_{D/F}$ of the $D$-matrix trace.
This is the strict comparison over $D$ with $\psi_D$.

Both critical depths over $D$ are still strictly larger than
$z$. In the critical test on $D$-linear maps one can average a
ground centralizer approximation under $\iota_0(G)$, retaining
the degree bound and obtaining an approximation in the
$D$-linear centralizer. The same calculation works for either
coefficient since both commute with $\iota_0(D)$. In particular
the one-line change to powers coordinates after
Proposition~\ref{align:full} applies over $D$ with $A_0$ as
predecessor. Explicitly, for a common vector $e$ of valuation
zero it identifies $f(A_0)e$ and $f(A'_1)e$ for $\deg f<d$
and $f\in D[T]$. The change has identity initial map and
commutator with $A_0$ of degree at least $-z$. Another application
of \eqref{align:transport} keeps the strict comparison in these
coordinates. Conjugation has not changed either component
polynomial for its specified embedding. The final assertion now
follows from Proposition~\ref{align:lift}(ii) over $D$.
\end{proof}

\begin{lemma}\label{supply:balance}
We consider full rows and columns of supplied ranks in $S_k$. Let the
two changing rows have unramified field $D$ and let each column $C$
have unramified field $D_C\subseteq D$. On both the assigned and
the actual side take the alignments of \S\ref{vp:sec} at a depth
$z>0$ strictly below both row critical depths and all row-column
contacts. Suppose that the corresponding contacts and shifts agree
on the two sides, and take weights and a ground scalar giving
units in \eqref{rigid:J}. Then the expression \eqref{rigid:J} has
the same value on the assigned and on the actual lines.
\end{lemma}
\begin{proof}
We take finite-image parameters by unramified twisting. For the
assigned rows we use Lemma~\ref{supply:joint}, choosing the two
inducing representatives over $D$ so that their classes are the
specified matched interiors. This is possible by
Corollary~\ref{descent:base}, since changing the inducing
representative by a conjugate does not change the ground
parameter. For each column we take all embeddings of $D_C$ into $D$.
These give the actual interior multiplications on the extensions
of the column lines from $D_C$ to $D$. Every resulting contact
with the chosen first row is at least the ground contact. In
fact Corollary~\ref{vp:twointeriors}
retains coprimality at the ground cut when the embeddings agree
on the common tame part. Otherwise there is separation at an
earlier cut of larger depth. In either case the depth exceeds
$z$. Theorem~\ref{vp:variation} now uses the common aligned
rows for this whole list, keeping their original component
polynomials. This also gives the same contacts on the second row.

For a column the arithmetic tensor product is induced from $D$
of the pure row tensored with the dual of the restricted column.
There is one term for each embedding of $D_C$ into $D$.
The induction constants cancel in the row quotient. We apply PP3
in $D$ to the resulting pairs, including equal ranks. Their ranks
are the ramification indices of the original field lines and
belong to $S_k$. In a residue basis for an unramified extension
the extended field line is a sum of copies of the original one,
and the field character on principal units is the original character
composed with the norm. This follows by restricting the determinant
on the repeated line to the field action. The same field description
holds on each interior, using its own embedding.

The product of the interior column polynomials over all the
embeddings of $D_C$ is $P_C$. Hence the total unit argument on
either row is precisely $U_i$ of \eqref{rigid:J}, including the
central scalar if present. In the opposite direction the polynomial
quotient on a fixed column is taken back by the norm to its
original field. The embeddings of $D_C$ followed by the automorphisms
over $D_C$ run once through all embeddings of $D$. Thus the
quotient is $P_{A_1}(C)/P_{A_0}(C)$. The subleading coefficient
of the full row polynomial is the trace of the subleading coefficient
of the interior polynomial. Against a column of degree $n_C$ the
latter occurs $[D_C:F]$ times with multiplicity $n_C/[D_C:F]$.
The monic term therefore agrees by trace transitivity. The change
of determinant on the ground scalar is the restriction to $F^\times$
of the change of the inducing determinant, since the two permutation
determinants cancel. This proves that the arithmetic variation is
the assigned expression in \eqref{rigid:J}, modulo roots of order
prime to $p$. By PP3 and PP2 over $F$ it is also the actual
expression. Both expressions are of $p$-power order.
\end{proof}

\subsection{A last change of residue degree alone}
Assume that a class of least moved degree has a last proper change
from $E=F[\gamma]$ at which only the residue degree increases. Let
$k_0=k_E$, $Q=|k_0|$, $d=e(E/F)$, $f_0=f(E/F)$ and
$k=k_0(a)$ of degree $r>1$ over $k_0$. We put $Z=P_\gamma$,
$w=b_\gamma-y$ and $c=\operatorname{in}Z(A)=va$, with
$v\in(\operatorname{gr}E)_w^\times$. The leading relation of the
full column $A$ is $v^r m_a(Z/v)$. Its degree is $n=r[E:F]$.
By Proposition~\ref{leading:fix} its image $A'$ has the same
leading relation. We write
\[
            x=\mathbb A_F(A,A')=j/d,\quad 0<x<y,\qquad z=y-x .
\]

Let $k_*$ be the subfield of $k$ of degree $r/p$ over $k_0$.
For each $b\in k_*$, including $0$, let $s=[k_0(b):k_0]$
and choose a row $B$ with leading relation $v^s m_b(Z/v)$,
where $m_b$ is the minimal polynomial over $k_0$. The zero
symbol gives the predecessor itself. We use a change $B_1$ in this
row at depth at most $z$. For a balancing column $S$ we use
$\gamma$ when $b\ne0$ and a ground nonzero symbol over the
predecessor when $b=0$.

\begin{lemma}\label{supply:smaller}
For these rows $B,B_1$, the balanced variation with columns $A,S$
and weights $1,-r$ has the same $p$-part as with columns $A',S$.
\end{lemma}
\begin{proof}
The constructions are those of
Proposition~\ref{align:companion} and Lemma~\ref{align:equal}.
Both contacts are at $y$. The two row degrees $s[E:F]$ and the
degree $[E:F]$ of $S$ are at most $n/p$. Hence the three classes
are fixed by minimality. The ratio
\[
                 V(B)=P_A(B)P_S(B)^{-r}
\]
is a unit, since the two valuations are $rw,w$. The same holds
on the second row and for the column $A'$.
The first column now has larger unramified field than the row,
so Lemma~\ref{supply:balance} does not apply directly. Let
$D_0\subset D_s\subset D$ be the unramified fields of degrees
$f_0,f_0s,f_0r$ over $F$. We write $\rho,\tau_i,\kappa$ for the
totally wild parameters inducing the first column, the two rows
and the smaller column, respectively. We use
Lemma~\ref{supply:joint} first over $D_s$, taking inducing
representatives for the matched row embeddings. Indeed the
row change has depth at most $z<y$ and each row has critical
depth at least $y$. We then extend the two aligned interiors to
$D$ by Proposition~\ref{align:lift}(ii). The relevant row
polynomials over $D$ are the scalar extensions of the original
component polynomials over $D_s$. We choose representatives
$\Sigma$ in $\Gal(D/F)$ of $\Gal(D_s/F)$. We work over $D$ with
the common rows $\tau_i|_{W_D}$ and the columns
\[
        {}^\sigma\rho,\qquad {}^\sigma(\kappa|_{W_D})
                           \qquad(\sigma\in\Sigma)
\]
with weights $1,-1$.

For the first column Mackey gives exactly these $f_0s$ ratios.
For the smaller column one starts with $f_0$ ratios over $D_s$.
On restriction to $D$ each is raised to the power $r/s$.
Indeed the contacts on the two rows agree and both wild
restrictions are disjoint from the column. Their conductors
agree by the conductor formula and Corollary~\ref{descent:base}.
We apply \eqref{ar:power} successively in degree $p$. Each embedding
of $D_0$ occurs $s$ times among the chosen representatives.
The total exponent on the smaller column is therefore
$s(r/s)=r$. All induction constants cancel in these quotients.
In particular we have expressed the ground quotient as a product
over $D$, without taking an $r/s$-th root.

We verify the contacts entering the conductor formula.
For matching embeddings of $D_0$ the two column symbols on the
interior are different from the row symbol by construction.
For a nonmatching embedding, we use the first earlier cut at which
the embeddings differ. A residue generator at that cut separates
them by \eqref{leading:generator}. Both columns then have the same
earlier symbol and meet the row at the same depth, strictly above
$y$. Each column has interior degree $d$, so the two valuations
on the row are equal. This works with the fixed polynomial
multiplications by the coefficient adjustment preceding
Lemma~\ref{supply:balance}. On either row the product of the
two evaluations, with weights $1,-1$, is a unit for each
$\sigma$.

We use equal-rank PP3 in $D$, in the supplied degree $d$, and
apply \eqref{tame:balanced} to each of these interior pairs of
columns. We take the norm of the product of row
arguments to the original row field. The conjugates of $\Sigma$
under $\Gal(D/D_s)$ run through the whole Galois group. Thus the
first column contributes $P_A(B)$, and every component of the
smaller one occurs $r$ times. On the first column the product
of the reverse arguments gives $P_{B_1}(A)/P_B(A)$, since the
inverse embeddings run once through the embeddings of $D_s$.
On $S$ the additional norm to its field introduces
$\Gal(D/D_0)$, of order $r$. Each of these $r$ automorphisms
permutes the row embeddings on restriction to $D_s$. This gives
the $r$-th power of the reverse argument on $S$.
Principal parts commute with these norms. The monic factors
cancel because the two interior dimensions agree. Thus the
arithmetic variation gives the assigned product over $F$.
Over $F$ itself PP3 gives the actual product. The three smaller
classes are fixed, which proves the assertion.
\end{proof}

\begin{proposition}\label{supply:residue}
A class of smallest moved degree cannot have a last change of
residue degree alone.
\end{proposition}
\begin{proof}
By Corollary~\ref{align:first}, $D_A=P_{A'}-P_A$ has a nonzero
leading value of degree $rw+y-x$ at $A$.
We apply Proposition~\ref{mixed:prop} at the complementary depths
$x,z$. The balancing column in Lemma~\ref{supply:smaller}
cancels.
Since the remaining additive character has $p$-power order, we get
\[
       \psi_F\left(\ell_A\left(D_A(A)
                    \frac{(P_{B_1}-P_B)(A)}{P_B(A)}\right)\right)=1 .
\]
We choose a homogeneous element $h$ of $\operatorname{gr}E$ of degree
$x$. The attainable initial terms in the numerator and denominator
of the quotient are
\[
         v^s h\,g(Z/v),\quad g\in k_0[X],\quad\deg g<s,
                     \qquad v^s m_b(Z/v),
\]
respectively. Indeed the powers norm and the one-line continuation
give all changes at grade $sw+x$. Since $s<r$, a nonzero numerator
of this form has no further cancellation at $A$. The quotient
arguments therefore range over $h g(a)/m_b(a)$. Multiplication by
the nonzero initial value of $D_A(A)h$ carries $k$ onto the grade
$rw+y$ detected by the last coefficient. The character on that
grade is nontrivial. We use absolute residue trace to write the
resulting character on $k$ as
$\exp(2\pi i\operatorname{Tr}_{k/\mathbf F_p}(\lambda\,\cdot)/p)$
with $\lambda\ne0$.

For each $u\in k_0(b)$ the expression
\[
 \sum_{\sigma\in\Gal(k_0(b)/k_0)}\frac{u^\sigma}{a-b^\sigma}
\]
is one of the available values of $g(a)/m_b(a)$, since the numerator
over the common denominator descends to $k_0$ and has degree
below $s$. In the absolute trace, we extend each $\sigma$ to $k$
and conjugate the corresponding summand by its inverse.
First taking trace down to $k_0(b)$ includes all lifts of that
inverse. Hence varying $u$ and using the perfect trace pairing
gives
\[
                  \sum_{\tau\in\Gal(k/k_0)}
                          \frac{\lambda^\tau}{a^\tau-b}=0
                                     \qquad (b\in k_*).
\]
The numerator over the common denominator is a polynomial of
degree at most $r-1$. Yet $|k_*|=Q^{r/p}\ge r$, since for
$r=p^v$ one has $p^{v-1}\ge v$. The numerator is therefore
identically zero. Evaluation at $a$ gives
$\lambda\prod_{\tau\ne1}(a^\tau-a)=0$, an impossibility.
Here the test $b=0$ is necessary when $Q^{r/p}=r$.
\end{proof}

\subsection{The class of every supplied parameter}
\begin{theorem}\label{supply:all}
Assume \textup{PP1--PP3}. Every supplied parameter $X$ over $F$
satisfies
\[
                     \vartheta(C_F(X))=\Theta_F[X].
\]
The same assertion holds over every finite tame extension of $F$.
\end{theorem}
\begin{proof}
If the permutation $\#$ moves some class, we choose a smallest
moved degree. Rank one is fixed by reciprocity. The strict
predecessors of a class of the chosen degree have smaller degrees
in $S_k$. By Proposition~\ref{labels:extract} the oriented
polynomial comparison holds against each of them, since their
residue degrees divide that of the last field. Proposition
\ref{leading:fix} fixes the last relation. Proposition
\ref{supply:residue} excludes a change of residue degree alone.

In the remaining case $L>1$, all members of the same oriented
relation have the same unramified field $D$, and each of the
earlier columns in \eqref{rigid:H} has unramified field contained
in $D$. The residue comparison on any two distinct members follows
from Proposition~\ref{labels:extract} with $D_2=D$. In the
common orientation the same power of $p$ occurs on both
homogeneous evaluations in \eqref{labels:norm}. This power is
injective on the nonzero coefficients of the common grade
since the residue field is perfect. Thus the leading differences
agree, as in Corollary~\ref{leading:translation}. The contacts
agree by the isometry. The shifts in \eqref{rigid:WC} and
\eqref{rigid:H} are determined by these contacts and the common
earlier relations. Each row change in the rigidity argument
lies strictly below the last proper depth and below its
contacts with the columns. Corollary~\ref{align:first} supplies
the aligned representatives on both sides. For a variation at
fixed multiplication one may compute the same balanced phase
on aligned representatives by Corollary~\ref{vp:balanced},
then evaluate it by Lemma~\ref{rigid:weak}. In the constant
polynomial case of \eqref{rigid:H} we use the central correction
in \eqref{rigid:J}, as included in Lemma~\ref{supply:balance}.
All nonconstant columns have supplied rank. Hence that lemma
supplies the invariance required in Theorem~\ref{rigid:theorem}.
The theorem rules out any motion within the relation,
contradicting minimality.
The conductor comparison identifies entire fibers, so the result
also holds for parameters of larger multiplicity in the supplied
range. All steps apply over each of the required fields.
\end{proof}

This argument concerns endo-classes. In particular it leaves open
the value on a simultaneous field uniformizer and the finite
cuspidal label in higher multiplicity. Those are addressed by the
comparison of the normalized representations.

\section{A local test for the remaining scalar}\label{sec:local}

The arithmetic calculation of \S\ref{ar:pair} specifies a number for
each supercuspidal pair. We prove that the Euler factors and
conductors already agree and reduce the comparison to one scalar
per ordered pair. Proposition~\ref{pair:finish} explains how the
scalar identity and agreement in the supplied ranks yield duality
and the required pair identities. Throughout this section
$\sigma,\tau$ have ranks below $p^{k+1}$. Suppose we choose a correction \eqref{descent:correct}
for each orbit and multiplicity, compatibly with conjugation, and
denote the resulting family by $\mathcal B$. For the moment we make
no assumption on contragredients.

\subsection{Inertial orbits and the Euler factor}
\begin{lemma}[Supercuspidal poles]\label{pair:poles}
For supercuspidals $\pi,\pi'$ let $\chi_z$ denote the unramified
character with value $z$ on a uniformizer. Thus its Weil
value on $\phi_F$ is $z$. Then
\[
 L_F(s,\pi\times\pi')^{-1}
    =\prod_{\pi'\simeq\pi^\vee\chi_z}(1-zq_F^{-s}).
\]
The product runs over distinct values of $z$ and is empty for
unequal ranks.
\end{lemma}
\begin{proof}
We supply the equal-rank argument omitted in \cite[(8.1)]{JPSS},
using the fractional ideal of \cite[Th.~(2.7)]{JPSS}.
In unequal ranks we put the larger representation first and use
the integral with zero auxiliary rows. Its Whittaker function has
compact support modulo the unipotents and center. Restriction to
the mirabolic bounds the central scalar in both directions by the
last row. This gives compact support modulo the smaller unipotents
on the embedded smaller group, hence Laurent polynomials. The ideal
is the unit ideal by the normalization of the generator.

In equal rank $l$ the direct integral uses Whittaker functions
$W,W'$ of opposite characters and a test function $\Phi$ on rows.
Let $C$ be the portion of the joint support modulo the upper
unipotents with $0\le v_F(\det g)<l$. It is compact by the same
support theorem modulo center. All pieces are its translates by
powers of $\varpi_F$. On $C$ the last rows form a compact set
avoiding zero. Thus the pieces sufficiently far in the negative
direction vanish. For $j\ge j_0$ the contribution of $\varpi_F^j C$ is
\[
  \big((\omega_\pi\omega_{\pi'})(\varpi_F)q_F^{-ls}\big)^j
    \Phi(0)\int_C W(g)W'(g)|\det g|_F^s\,d\dot g .
\]
The geometric series shows that poles are simple. At a pole $s_0$
of the generator some integral has nonzero residue. After removing
$\Phi(0)$ its residue is a nonzero bilinear form. Simultaneous right
translation by $h$ multiplies this form by $|\det h|_F^{-s_0}$,
since changing the test by an invertible linear substitution fixes
its value at zero. Thus $\pi'\simeq\pi^\vee|\det|_F^{-s_0}$.

Conversely, at such a point we absorb $|\det|_F^{s_0}$ in the second
factor. Opposite real unramified twists make the two factors unitary
without changing their product in the integral. We choose $W\ne0$,
$W'=\overline W$ in these models and $\Phi$ equal to one near zero.
The coefficient of the geometric tail at the shifted origin is strictly positive, hence
the pole occurs. This gives exactly the asserted polynomial with
constant term one.
\end{proof}

\begin{proposition}\label{pair:euler}
The family $\mathcal B$ respects unramified twists. For every pair,
\begin{align}
 L_F(s,\mathcal B(\sigma)^\vee\times\mathcal B(\tau))
     &= L_F(s,\sigma^\vee\otimes\tau),\label{pair:L}\\
 a(\mathcal B(\sigma)^\vee\times\mathcal B(\tau))
     &=a_F(\sigma^\vee\otimes\tau).\label{pair:a}
\end{align}
\end{proposition}
\begin{proof}
We need the compatibility of internal twisting by
$\chi\circ\Nr_{E/F}$ with ordinary twisting by $\chi\in\ux(F)$.
It follows directly from the determinant in the construction of
the internal action \cite[\S3.1]{Effective}. On the centralizer
of $E$ the $F$-determinant is the norm of the $E$-determinant. On
the compact subgroup the unramified twist is trivial. The two
actions therefore agree on the extended type.

An unramified twist $\chi$ preserves the wild orbit and multiplicity.
In \eqref{w:formula} it acts on $\eta$ by $\chi\circ\Nr_{T/F}$.
By PP2, norm transitivity and \eqref{descent:internal}, this action
gives ordinary twisting of $\mathcal B(\sigma)$ by $\chi$, since
the correcting character is fixed on this fiber.

Let $Z$ be the set of $z\in\C^\times$ such that
$\tau\simeq\sigma\chi_z$, where $\chi_z(\phi_F)=z$ and $\chi_z$ is
unramified. Frobenius on
$\Hom_{I_F}(\sigma,\tau)$ acts by $f\mapsto\tau(\phi_F)f
\sigma(\phi_F)^{-1}$. Its $z$-eigenspace is
$\Hom_{W_F}(\sigma\chi_z,\tau)$. The action is semisimple, since a
common positive power of Frobenius acts by scalars on $\sigma$ and
$\tau$ by Schur's lemma. Therefore
\[
                 L_F(s,\sigma^\vee\otimes\tau)^{-1}
                      =\prod_{z\in Z}(1-zq_F^{-s}).
\]
By injectivity and unramified equivariance, precisely the same $Z$
is obtained for the two images under $\mathcal B$. The
supercuspidal formula of Lemma~\ref{pair:poles} proves \eqref{pair:L}.
The number $|Z|$ is both the dimension of the inertia invariants
and the correction $u$ in \S\ref{sec:swan}. The endo-classes of
the images are unchanged by the internal action. Now
Corollary~\ref{descent:base} identifies the normalized Swan numbers,
and adding the common quantity $\dim\sigma\dim\tau-|Z|$ proves
\eqref{pair:a}.
Here we use the conductor calculation of \S\ref{sec:swan} and
Appendix~\ref{cond:sec}.
\end{proof}

In the convention with one entry dualized put
\begin{equation}\label{pair:scalar}
 c_F(\sigma,\tau;\psi)=
 \frac{\varepsilon_F(s,\mathcal B(\sigma)^\vee\times\mathcal B(\tau),\psi)}
      {\varepsilon_F(s,\sigma^\vee\otimes\tau,\psi)}.
\end{equation}
By \eqref{pair:a} this quotient is independent of $s$. It is also
the quotient of the $\gamma$-factors, by \eqref{pair:L} applied in
both orders. The conductors alone do not specify this scalar.

\subsection{A constant direct integral in equal ranks}
For the disjoint comparison two different wild orbits may have
representatives with the same leading polynomial at an early
truncation. The following test makes no separation assumption at any
level. We use the equal-rank integral of
\cite[Th.~(2.7)(iii)]{JPSS} with opposite Whittaker characters.

Write $G_j=\GL_j(F)$ and let $N_j$ be the upper unitriangular subgroup.
We embed $G_j$ as the upper left block in $G_l$. Put
$\psi_{N_l}(u)=\psi(\sum_{i<l}u_{i,i+1})$, and denote by $e_j$
the last row of the identity of degree $j$.

\begin{lemma}\label{pair:test}
Given Whittaker models of two generic representations of $G_l$ for
$\psi_{N_l}$ and $\psi_{N_l}^{-1}$, there are vectors $W_+,W_-$ and
a characteristic function $\Phi$ of a compact open subset of
$F^l\setminus\{0\}$ such that
\[
 \int_{N_l\backslash G_l} W_+(g)W_-(g)\Phi(e_lg)
                          |\det g|^s\,\mathrm dg
\]
is a strictly positive constant. The integrand vanishes unless
$\det g\in\mathcal O_F^\times$ and its support is compact modulo $N_l$.
\end{lemma}
\begin{proof}
Right translation and scaling give vectors $W_\pm^{(0)}$ with
value one at the identity. At step $i<l$
let $n_i(y)$ have diagonal entries one and the column $y\in F^i$
above the diagonal in column $i+1$, with all remaining entries zero
off the diagonal. For a lattice $D_i\subset F^i$ in column space put
\[
 W_\pm^{(i)}(g)=\frac{1}{\operatorname{vol}(D_i)}
       \int_{D_i} W_\pm^{(i-1)}(g n_i(y))\psi(\mp e_i y)\,\mathrm dy .
\]
These are finite linear combinations of translates by smoothness.
For $g\in G_i$ we have $gn_i(y)g^{-1}=n_i(gy)$ and hence
\[
       W_\pm^{(i)}(g)=W_\pm^{(i-1)}(g)\,
                         \mathbf1_{e_i+D_i^\perp}(e_i g),
\]
where $D_i^\perp$ is the annihilator in row space for $\psi$.

We choose $D_i$ large enough that, for $v\in e_i+D_i^\perp$, the
matrix $k(v)$ obtained by replacing the last row of $1_i$ by $v$
lies in $\GL_i(\mathcal O_F)$ and fixes both preceding functions
on the right. If $e_i g=v$ then
\[
          g k(v)^{-1}
            =\begin{pmatrix}1_{i-1}&x\\0&1\end{pmatrix}
              \begin{pmatrix}h&0\\0&1\end{pmatrix},
                      \qquad h\in G_{i-1}.
\]
On multiplying the two functions the two unipotent characters
cancel. The resulting value is the preceding product at $h$.
Moreover $|\det g|=|\det h|$. At $i=1$ the smaller group is
trivial. Induction shows that on $G_i$ the product after the cut
takes values zero and one, equals one at the identity, and has
compact support modulo $N_i$ on the unit determinant shell.
Indeed representatives for its support are contained in a compact
set of representatives from $G_{i-1}$ multiplied by the compact
set of $k(v)$.

At $i=l$ the analogous small row neighborhood serves as the
support of $\Phi$. It avoids zero and requires no further averaging. The preceding
factorization applies unchanged with $W_\pm=W_\pm^{(l-1)}$ and
proves the assertions about the product. The product equals one on
an open neighborhood of the identity, of positive measure in the
quotient. This proves the assertion, including $l=1$.
\end{proof}

\begin{corollary}\label{pair:shell}
Let an equal-rank supercuspidal pair have both Euler factors equal
to one. If the direct integral is a nonzero constant, as for the test
of Lemma~\ref{pair:test}, the transformed integral has just one
nonzero Laurent coefficient in $q_F^{-s}$. Its index and value,
the direct constant and the central sign determine the full
$\gamma$-factor.
\end{corollary}
\begin{proof}
The functional equation reads
\[
 Z(1-s,\widetilde W_+,\widetilde W_-,\widehat\Phi)
  =\omega_{\pi_-}(-1)^{l-1}\gamma_F(s,\pi_+\times\pi_-,\psi)
                       Z(s,W_+,W_-,\Phi)
\]
in the convention of \cite[Th.~(2.7)(iii), (1)]{JPSS}. With both
Euler factors trivial, $\gamma_F$ is a nonzero monomial. The
direct constant rescales its coefficient without changing the
exponent. Lemma~\ref{pair:test} supplies such a test for every
equal-rank pair.
\end{proof}

\subsection{Reduction to the scalar comparison}
\begin{lemma*}[The scalar identity]
For the presentations of $\sigma,\tau$ with wild
degrees $d,d'$, we use the fields $K_g$ and the two restrictions
$\eta_g,\eta'_g$ of \S\ref{ar:pair}. At $s=1/2$ the equality
$c_F(\sigma,\tau;\psi_F)=1$ is equivalent to
\begin{align}
 &\varepsilon_F(\tfrac12,\mathcal B(\sigma)^\vee
                      \times\mathcal B(\tau),\psi_F)\notag\\[-2pt]
 &\qquad=\prod_g\lambda_{K_g/F}(\psi_F)^{dd'}\,
        \varepsilon_{K_g}\bigl(\tfrac12,C_{K_g}(\eta_g)^\vee
                  \times C_{K_g}(\eta'_g),\psi_{K_g}\bigr).
                                                        \label{pair:goal}
\end{align}
\end{lemma*}
\begin{proof}
In the denominator of \eqref{pair:scalar}, apply \eqref{ar:eps}
to the ordered pair $\sigma^\vee,\tau$. By PP2 the restriction
in the first slot corresponds to the contragredient of
$C_{K_g}(\eta_g)$. PP3 then identifies each factor of the product
with the corresponding factor of \eqref{pair:goal}.
\end{proof}

There are two
distinct local calculations on the left. If the wild orbits differ,
there is no wild-invariant homomorphism between the two parameters.
The Euler factors are one. In this case we compare the scalar from the split local
coefficient with the product in \eqref{pair:goal}, including
its sign. On a common orbit, the two
multiplicities need not be equal. Here the integral on the
centralizer of the common simple character also enters, with its
actual measures and finite labels.

We compute the integral for one class in \S\ref{com:sec}
and determine the dependence on multiplicity in \S\ref{sec:rectifier}.
The disjoint comparison in \S\ref{dis:sec} fixes the remaining
scalar in multiplicity one. We return to a common class in \S\ref{cmp:sec}
to match the finite labels with arithmetic factors. Finally
\S\ref{sec:agreement} compares the resulting bijection with
the supplied one. We first explain why these calculations suffice.

A \emph{tester} is a representation used as the common second
argument of the two pair factors being compared.

\begin{lemma}[Generic tests]\label{pair:generic}
Equality of the pair $\gamma$-factors of two irreducible generic
representations against all supercuspidals through a given rank
implies equality against all irreducible generic representations
through that rank.
\end{lemma}
\begin{proof}
A generic tester is a subquotient $U/U'$ of a normalized
induction of supercuspidals, with any unramified twists included
in the inducing factors. Its Whittaker functional is obtained by
restriction from the induction and passage to the quotient.
Indeed the induction has one-dimensional twisted coinvariants,
by the open cell, and the coinvariant functor is exact by compact
averaging. Thus $U$ maps onto this line and $U'$ maps to zero.
The Whittaker functions of the tester occur among those of the
induction, and the functional equation on any nonzero test integral
identifies their scalars. By \cite[Th.~(3.1)(i)]{JPSS} the scalar
in $\gamma$-normalization is the product for the supercuspidal
inducing factors. Every factor has degree at most that of the tester.
\end{proof}

\begin{proposition}\label{pair:finish}
Suppose a conjugation-compatible choice in \eqref{descent:correct}
agrees with $C_F$ in the supplied ranks, carries determinants to
central characters, and satisfies \eqref{pair:goal} for every
ordered pair in the range and every nontrivial additive character.
Then it gives the family in Theorem~\ref{main}.
\end{proposition}
\begin{proof}
Equations \eqref{pair:L}--\eqref{pair:scalar} and \eqref{pair:goal}
give the full $\gamma$-identity with the first slot dualized.
To check duality, we fix $\sigma$ and compare
$\mathcal B(\sigma^\vee)$ with $\mathcal B(\sigma)^\vee$.
For any $\xi=\mathcal B(\tau)$ of degree at most half that of
$\sigma$, we use the dualized identity for $(\sigma,\tau)$ and
$(\sigma^\vee,\tau^\vee)$. In the second identity we use the local
functional equation at $1-s$ with inverse additive character.
Induction in rank gives $\mathcal B(\tau^\vee)=\xi^\vee$, so
these two computations give the same $\gamma$-factor against $\xi$
for the two representations under comparison. Here the duality law is
$\gamma(s,X,\psi)\gamma(1-s,X^\vee,\psi^{-1})=1$.
Their central characters agree by hypothesis. Lemma~\ref{pair:generic}
gives all generic tests through half rank. The local converse theorem
of Jacquet and Liu \cite{LocalConverse} identifies the
two representations, starting with reciprocity in degree one.
Replacing $\sigma$ by $\sigma^\vee$ in the dualized
identities proves \eqref{main:L} and \eqref{main:e}. The remaining
assertions follow in \S\ref{fin:section}.
\end{proof}
\section{The integral for a common endo-class}\label{com:sec}

Suppose that \(\pi\) and \(\tau^\vee\) have the same endo-class.
Here \(\pi,\tau\) are the two actual entries of the Rankin--Selberg
integral. We compare their factors with those of two depth-zero
supercuspidals over a parameter field. This comparison takes place
entirely on the representation side. The last coefficient in a
powers basis gives the additive character on the parameter field,
including when that field is inseparable over \(F\). The simultaneous
field action enters the correction in \S\ref{sec:rectifier}, and
Theorem~\ref{com:result} supplies the integral comparison in
\S\ref{cmp:sec}.

\subsection{The comparison and its local inputs}

Let \(\psi_F\) be trivial on \(\mathfrak p_F\) and nontrivial on
\(\mathcal O_F\). We use it for every linear trace character in
the defining sequence. We fix a realization by a
simple character \(\theta\) on a full line
\(K=F[\beta]\), of degree \(r>1\), with the chain of fractional ideals of
\(K\). Write \(A=\operatorname{End}_F K\), let \(A^i\) denote the maps
raising that chain by at least \(i\), and use \(\operatorname{tr}\) for
the matrix trace over \(F\). Let \(k_K\) have order \(Q\). Put
\[
 \mathfrak h=H^1-1,\qquad \mathfrak j=J^1-1,\qquad
 \mathfrak l=\mathcal O_K+\mathfrak j,\qquad
 S=\mathfrak j/\mathfrak h,\qquad D=|S|^{1/2}.
\]
We write \(c=\dim_{k_K}S\) for the dimension under the
left action, also the dimension under the right action. Let \(\epsilon\)
be the quadratic residue character at odd \(p\) and the trivial character
at \(p=2\). We inflate it to the units of \(K\) and extend it by one on a
chosen uniformizer \(\varpi_K\).

We specify the facts about simple characters and types used below.
The filtration indices matter here because a shift of one step
in either group changes the measure.

\begin{inputthm}[Simple characters on repeated ideal chains]\label{com:input}
\leavevmode
\begin{enumerate}
\item \emph{Filtrations.} For each nonscalar defining term \(\gamma\) put
\(R=-k_0(\gamma)>0\) in chain units and
\(M=\operatorname{End}_{F[\gamma]}K\). The critical inclusion
\cite[(1.4.3), (1.4.5)]{BK} is
\[
 \{X\in A^0:[\gamma,X]\in A^{1-R}\}
       \subset (M\cap A^0)+A^1.
\]
The next approximation differs by a map in \(A^{-R}\)
\cite[(2.4.1)--(2.4.2)]{BK}.
The group lattice at level \(h\ge1\) is the sum of
\(M\cap A^h\) and the next lattice at level
\(\max(h,\lceil(R+\epsilon')/2\rceil)\), with
\(\epsilon'=0\) for \(J\), \(1\) for \(H\).
At a minimal term the next lattice is the whole chain lattice, and
for a scalar the lattice is \(A^h\). The groups at level \(h\) are
obtained by intersection with \(1+A^h\)
\cite[(3.1.7)--(3.1.10), (3.1.13)--(3.1.15)]{BK}.
\item \emph{Characters and transfer.} Above \(R/2\) the strict
character is the next character times the linear trace character
of the difference. At a minimal term it is the linear character
of the parameter above \(R/2\), and on the
centralizer it factors through the determinant over the defining
field \cite[(3.2.1)--(3.2.5)]{BK}. Centralizer translations of
the chain preserve the character \cite[(3.3.2)]{BK}.
For repeated copies the lattices are matrices of the same lattices,
the diagonal restrictions are the transferred characters and the
strict off-diagonal shears have trivial character
\cite[(3.6.13)--(3.6.16)]{BK}, \cite[Th.~2.17(i),(ii)]{SS4}.
\item \emph{Extensions and maximal types.} In multiplicity \(m\) put
\[
 J_m^1=1+M_m(\mathfrak j),\quad
 J_m^0=\GL_m(\mathcal O_K)J_m^1,\quad
 \boldsymbol J_m=K^\times J_m^0 .
\]
The simple character on \(H_m^1=1+M_m(\mathfrak h)\) defines a
nondegenerate commutator pairing on \(J_m^1/H_m^1\) and a unique
Heisenberg representation \(\eta_m\) of \(J_m^1\) above it
\cite[(3.4.1), (5.1.1)]{BK}. There is
a unique extension \(\kappa_m\) of \(\eta_m\) to the compact group
\(J_m^0\) which is intertwined by \(\GL_m(K)\) and whose determinant
has \(p\)-power order \cite[(5.2.1)--(5.2.2), (7.2.11)]{BK},
\cite[\S3.2, Lemma]{Effective}. The extended maximal types are obtained by
including the finite cuspidal factor of \(\GL_m(k_K)\) and
extending to the simultaneous field prime
\cite[(5.5.10)--(5.5.11), (6.2.1)--(6.2.5)]{BK}.
Compact induction gives the supercuspidals, with conjugacy and
uniqueness on this fixed realization by
\cite[(8.4.1)--(8.4.2)]{BK} and \cite[\S4.1]{Effective}.
\end{enumerate}
\end{inputthm}

\begin{proof}[Justification of \textup{(ii)} and \textup{(iii)}]
For \textup{(ii)}, the lattice sums and intersections in
\textup{(i)} are entrywise on the repeated ideal chain.
Conjugating a shear in \(H_m^1\) by a sufficiently large positive
power of \(\varpi_K\) on its target copy places it in the kernel
by continuity. The centralizer intertwining relation
\cite[(3.3.2)]{BK} equates the two values on the intersection.
This argument works also in residue characteristic two.

For \textup{(iii)}, the extension assertion deferred in
\cite[(5.2.1)--(5.2.2)]{BK} follows by restriction and intertwining
in \cite[(7.2.11), using (5.2.10) and (7.2.4)(iii)]{BK}.
In particular, the compact extensions with full centralizer
intertwining form a torsor for
characters of \(k_K^\times\) through the finite determinant
\cite[\S3.2, Lemma]{Effective}. The prime-to-\(p\) part of the
determinant of any such extension is trivial on the pro-\(p\)
group \(J_m^1\). On the finite quotient it kills all elementary
shears by their \(p\)-power order and thus factors through the
determinant. Twisting the extension raises the twisting character
to the dimension \([J_m^1:H_m^1]^{1/2}\) in its determinant.
This power is invertible modulo \(Q-1\), so there is a unique
compact extension with the normalization in the input. Full
intertwining in the torsor assertion is essential even for
\(\GL_2(\mathbf F_2)\), whose nontrivial linear character does
not factor through the determinant.

The cuspidal intertwining bound in \cite[(5.5.10)--(5.5.11)]{BK}
includes the null convention. On this fixed realization the compact
type determines the inertial class and the extended type determines
the representation.
\end{proof}

\begin{lemma*}[The order on repeated copies]
The quotient $S$ is a $k_K$-bimodule and
$M_m(\mathfrak l)^\times=J_m^0$.
\end{lemma*}
\begin{proof}
Multiplication by \(\mathcal O_K\) on either side preserves the group
lattices, by the action of integral field shears on the repeated
groups. On three copies the commutator of consecutive \(\mathfrak j\)
shears is the shear of the product and belongs to \(H_3^1\).
Thus \(\mathfrak j^2\subset\mathfrak h\). In particular
\(\mathfrak p_K\mathfrak j+\mathfrak j\mathfrak p_K
 \subseteq\mathfrak h\) since \(\mathfrak p_K\subseteq\mathfrak h\).
This gives both actions on \(S\), and
\(M_m(\mathfrak l)^\times=J_m^0\) by reduction modulo
\(M_m(\mathfrak j)\) and the convergent geometric series in the
positive ideal.
\end{proof}
In the basis
\(e_i=\beta^i\), \(0\le i<r\), let \(\ell\) be the last coefficient.
We choose \(a\in K^\times\) such that
\[
 \Psi=\psi_F\circ\ell,\qquad \psi_K(x)=\Psi(ax),\qquad t=|a|_K
\]
give \(\psi_K\) conductor one in the same convention.
We use self-dual entry measures for \(\psi_F,\psi_K\), respectively.

Let the multiplicities of \(\pi,\tau\) be \(u\ge v\), and put
\(w=u-v\). We use the transferred character for \(\pi\), its inverse for
\(\tau\), and mutually dual choices of the Heisenberg extensions.
We denote the actual finite cuspidals by \(R_+,R_-\).

\begin{lemma*}[Field operators]
There is a unitary action $T_1$ of $K^\times$ implementing field
conjugation on $\kappa_1$ and agreeing with it on
$\mathcal O_K^\times$. It is unique up to an unramified unitary twist.
\end{lemma*}
\begin{proof}
Set $T_1(x)=\kappa_1(x)$ on $\mathcal O_K^\times$ and choose
\(T_1(\varpi_K)\) to be a nonzero intertwiner satisfying
\[
 T_1(\varpi_K)\kappa_1(j)=
  \kappa_1(\varpi_K j\varpi_K^{-1})T_1(\varpi_K)
                   \qquad(j\in J_1^0).
\]
Indeed the field prime normalizes \(J_1^0\), so full intertwining
gives this relation on the entire group. Irreducibility makes
the operator invertible and unique up to scalar. We give it unitary
normalization. It commutes with \(T_1(x)\) on units, so extending
by powers defines an action of \(K^\times\) implementing field
conjugation on \(J_1^0\). Its remaining freedom is an unramified
unitary character.
\end{proof}

We construct compatible simultaneous actions
\(T_m\) in Lemma~\ref{com:levi} below. On the extended types the
simultaneous field elements then act by
\[
              r_+(y)T_u(y),\qquad r_-(y)T_v^\vee(y)
                  \qquad (y\in K^\times),
\]
tensored with the identity on the finite spaces. The characters
\(r_+,r_-\) include the central residue characters of \(R_+,R_-\)
and are trivial on \(1+\mathfrak p_K\).
With \(\epsilon_w=\epsilon^{cw}\), we define \(\pi_0,\tau_0\) over \(K\)
by compact induction. Their inflated finite cuspidals and central
extensions are given by the table below.
\[
\begin{array}{c|cc}
 &\text{finite representation}&\text{central character}\\ \hline
 \pi_0 &R_+& r_+\\
 \tau_0 &R_-\otimes(\epsilon_w\circ\det)&r_-\epsilon_w^v .
\end{array}
\]

\begin{theorem}[Comparison on one class]\label{com:result}
With these conventions,
\begin{align}
 \gamma_F(s,\pi\times\tau,\psi_F)
   &=\omega_\tau(-1)^{(r-1)u}\,
         \gamma_K(s,\pi_0\times\tau_0,\Psi),\label{com:gamma}\\
 L_F(s,\pi\times\tau)&=L_K(s,\pi_0\times\tau_0).\label{com:L}
\end{align}
The formula for the \(\varepsilon\)-factor has the same sign as
\eqref{com:gamma}. In degree \(r=1\) we remove the common character
by opposite determinant twists, leaving a depth-zero pair over \(F\).
\end{theorem}

The characters of \(K^\times\) used for the two central extensions
depend on the choice of \(T_1(\varpi_K)\). Changing this choice by
a scalar changes the two depth-zero representations by opposite
unramified twists, which cancel in the pair.

\subsection{Two self-dual volumes}\label{com:volsec}

\begin{lemma}\label{com:volume}
In column and matrix coordinates for the powers basis, respectively,
\[
 \operatorname{vol}_F(\mathcal O_K)=Q^{1/2}t^{-1/2},\qquad
 V:=\operatorname{vol}_F(\mathfrak l)=D Q^{1/2}t^{-1/2}.
\]
\end{lemma}
\begin{proof}
The matrix \((\ell(e_i e_j))_{ij}\) is antitriangular with antidiagonal
entries one. Thus column measure is self-dual for \(\Psi(xy)\).
Multiplying it by \(t^{1/2}\) gives self-dual measure for \(\psi_K(xy)\),
in which the annihilator of \(\mathcal O_K\) is \(\mathfrak p_K\).
This proves the column assertion.

On \(A/K\) we consider the alternating form
\[
             B(X,Y)=\operatorname{tr}([\beta,X]Y).
\]
The radical on \(A\) is the multiplication field. Matrix measure divided
by column measure is self-dual for \(\psi_F B\). To check this, we split
off the field by \(X\mapsto X(1)\). Taking the matrices with first column zero
as a complement gives a change of variables of determinant one in
absolute value. The determinant of \(B\) on this complement is a
polynomial over \(\mathbf Z\) in the companion coefficients. For
every specialization over every field the companion is cyclic, and
evaluation at the first vector maps its centralizer isomorphically
onto the column space. Thus the determinant never vanishes, even
after specialization to an algebraic closure. Over \(\overline{\mathbf Q}\)
the polynomial must be constant, and reduction at each prime shows
that the constant is a unit in \(\mathbf Z\).

Here is a description of the two group lattices that also applies
to the defining terms used below. For \(\epsilon'=0,1\) put
\[
 L_i^{\epsilon'}(\gamma)=
 \{X\in A^i:[\gamma,X]\in A^{\epsilon'-i}\}.
\]
The level-\(h\) lattice of \(J\), respectively \(H\), is
\(\sum_{i\ge h} L_i^{\epsilon'}(\gamma)\) for \(\epsilon'=0\),
respectively \(1\). Indeed the critical inclusion implies
\begin{equation}\label{com:critical}
       [\gamma,X]\in A^b\quad\Longrightarrow\quad X\in M+A^{b+R}.
\end{equation}
At each degree \(d<b+R\) we compose with an invertible centralizer
translation of degree \(-d\), apply the inclusion at degree zero
and subtract a commuting leading term. Such translations exist
because the successive residue dimensions of the ideal chain are
equal, also over the residue field of \(F[\gamma]\). In an adapted
basis we lift a periodic list of isomorphisms of consecutive grade
spaces. The same construction works for any shift.

If \(2i<R+\epsilon'\), \eqref{com:critical} removes a commuting
element in \(A^i\) leaving an element of
\(L_{R+\epsilon'-i}^{\epsilon'}(\gamma)\). For
\(2i\ge R+\epsilon'\) the defining condition is unchanged by
passage to the next approximation. At a minimal term these latter
lattices are \(A^i\), and at a scalar all lattices are \(A^i\).
This proves the sum description by the recursion in
Input~\ref{com:input}.

For \(\beta\) we put \(M_i=(A^i+K)/K\). Write
\(\circ\) for the polar in \(A/K\). In a chain basis the trace
polar of \(A^i\) is \(A^{1-i}\), so that \(M_i^\circ\) is the image
of \(\{Y:[\beta,Y]\in A^{1-i}\}\). Consequently
\[
 \overline{\mathfrak h}=\sum_{i\ge1}(M_i\cap M_i^\circ),
 \qquad
 \overline{\mathfrak j}=\sum_{i\ge1}(M_i\cap M_{i+1}^\circ).
\]
The second sum lies in \(\bigcap_{i\ge1}(M_i+M_i^\circ)\) by
nesting. This intersection lies in \(M_1\), since
\(M_1^\circ\subseteq M_1\) by \eqref{com:critical} with \(b=0\).
Given an element of the intersection in \(M_j\), the condition at
\(i=j+1\) allows subtraction of an element of
\(M_j\cap M_{j+1}^\circ\) leaving an element in \(M_{j+1}\) still
in the intersection. For large \(j\), \(M_j\subseteq M_{j+1}^\circ\).
We have proved \(\overline{\mathfrak h}^{\,\circ}
=\overline{\mathfrak j}\). Both original lattices meet \(K\) in
\(\mathfrak p_K\), so the quotient index is \(D^2\). Duality gives
\(\operatorname{vol}(\overline{\mathfrak j})=D\). The fiber of
\(\mathfrak l\) is \(\mathcal O_K\), proving the second assertion.
\end{proof}

\subsection{The Whittaker character in the powers basis}

Let \(N_b\) denote the upper unitriangular group on \(b\) ordered
coordinates. Write \(\psi_{F,b}(n)=\psi_F(\sum_i n_{i,i+1})\).
We need the actual powers flag, since the entry linking consecutive
copies will determine the additive character of \(K\).

\begin{lemma}\label{com:conj}
For a defining term \(\gamma\), let \(1+\Lambda_h\) be a strict
group on which its character \(\theta_\gamma\) is defined.
Suppose \(U=1+Q_0\), with \(Q_0\in A^1\) preserving \(\Lambda_h\)
by left and right multiplication. Then
\begin{equation}\label{com:conjeq}
 \frac{\theta_\gamma(UxU^{-1})}{\theta_\gamma(x)}
   =\psi_F\bigl(\operatorname{tr}(\gamma(UxU^{-1}-x))\bigr)
    \qquad(x\in1+\Lambda_h).
\end{equation}
\end{lemma}
\begin{proof}
The multiplier property holds at every deeper level by intersection,
also for \(U^{\pm1}\). The strict sum in the proof of
Lemma~\ref{com:volume} is isotropic for the commutator trace. Indeed
for summands of degrees \(i\le j\), the commutator of the first
factor with \(\gamma\) has degree at least \(1-i\), and the second
factor has degree at least \(j\). Thus for \(Y,Z\in\Lambda_h\)
\[
 \operatorname{tr}([\gamma,U]YZ)
 =\operatorname{tr}([\gamma,UY]Z-[\gamma,Y]ZU)\in\mathfrak p_F .
\]
Replacing \(Z\) by \(ZU^{-1}\) shows that the right side of
\eqref{com:conjeq} is multiplicative in \(x\).

We work temporarily on two identical copies, with the operator
\(\operatorname{diag}(U,1)\), denoted again by \(U\). The same
multiplier estimate holds. We argue by induction on the defining sequence
and descending induction on the level \(i\ge h\). For a scalar
the result follows by the determinant, and on a deep linear group
it is immediate. Above \(R/2\) we pass to the next term at level \(i\).
The groups there agree, and the linear change of character contributes
exactly the difference of the two trace arguments.

For \(2i\le R\) it suffices modulo the next group to use \(x=1+X\)
with \(X\) an invertible centralizer translation of degree \(i\).
Indeed on grades one has a periodic list of square matrices over the
residue field of the defining term. After doubling they all have size
at least two. Every matrix of such size is a sum of two invertibles.
We reduce it to \(\operatorname{diag}(I_b,0)\) by row and column
operations. For \(b\ge2\) we use a companion \(C\) of an irreducible
polynomial of degree \(b\) and \(I_b-C\) on the first block. For
\(b=1\) we use the two-coordinate swap \(C\) and
\(\operatorname{diag}(1,0)-C\). On any remaining zero block we use
\(I,-I\). The two lists lift as in \eqref{com:critical}.
This is the reason for doubling when the residue field has two elements.

Set \(x'=UxU^{-1}\), \(C_0=1+UX\). Then
\[
 C_0x^{-1}=1+Q_0Xx^{-1},\qquad
 C_0x'^{-1}=U(1+XQ_0x^{-1})U^{-1}.
\]
The two inner elements lie at level \(i+1\) and are conjugate by
\(X\), which preserves the character. The induction at level
\(i+1\) gives the ratio on the left of \eqref{com:conjeq} with
trace argument \(-U^{-1}[\gamma,U]XQ_0x^{-1}\). The product estimate
above with \(Y=XQ_0\), \(Z=(x^{-1}-1)U^{-1}\) removes \(x^{-1}\)
under the trace character. Now
\(x'-x=Q_0X-UXQ_0U^{-1}\) and \([\gamma,X]=0\) give
\eqref{com:conjeq}. Restriction to the first copy proves the lemma.
\end{proof}

\begin{lemma}\label{com:row}
On \(H^1\cap N_r\) in the powers basis one has
\[
       \theta(1+X)=\psi_F(\operatorname{tr}(\beta X))
                            =\psi_{F,r}(1+X).
\]
The corresponding character of \(J^1\cap N_r\) occurs in \(\eta_1\).
\end{lemma}
\begin{proof}
The last equality is the companion matrix identity. We prove the first
by descent on the level \(i\) of the intersection, starting with the
linear rule. At a level below that rule we choose the defining term
\(\gamma\) with preceding and current critical indices \(s,R\)
satisfying \(s<2i\le R\), starting with \(s=0\).
Thus \(\beta-\gamma\in A^{-s}\). Put \(E=F[\gamma]\),
\(b=[E:F]\) and \(M=\operatorname{End}_E K\). Here \(E\) acts on the
chain space and need not be a subfield of the multiplication field.
We first construct an adapted \(E\)-basis \(z_j=P_j(\beta)1\) with
\(P_j\) monic of degree \(jb\) and an operator satisfying
\begin{equation}\label{com:transport}
 U-1\in A^{R-s},\qquad [\gamma,U]\in A^{-s},\qquad
 U(\gamma^l z_j)=\beta^l z_j\quad(0\le l<b).
\end{equation}
At a scalar endpoint we take \(U=1\) with one-dimensional flag blocks.

For any adapted basis, write \(n_j\) for the degree of \(z_j\). To
represent on \(M\) the trace functional of \(Z\in A^d\), we use a matrix
\(B\) with entries \(x\mapsto v_{ij}\ell_\gamma(x)\), where
\(\ell_\gamma\) is the last coefficient in the powers basis of \(E\).
The pairing \(\ell_\gamma(xy)\) is perfect, so these entries exist.
In fact \(B\in A^d\). If \(t_\gamma\) is the last ideal grade on
which \(\psi_F\ell_\gamma\) is nontrivial, a nonzero entry has degree
\[
 n_i-n_j+\frac{e(K/F)}{e(E/F)}(v_E(v_{ij})-t_\gamma).
\]
To see this, scale a nonzero value of \(\ell_\gamma\) to an
\(F\)-unit. Its argument then has valuation at most \(t_\gamma\),
and equality occurs on the last nontrivial grade. An opposite
multiplication entry of exactly the negative degree detects the
entry under the trace character, by choosing its product with
\(v_{ij}\) on that grade. A degree below \(d\) would contradict
\(Z\in A^d\) and equality of the trace functionals.

Since \(M\) is the kernel of \([\gamma,\cdot]\), its annihilator for
matrix trace is the image of that map. Solve \([\gamma,Q_1]=B-Z\)
with \(Q_1\in A^{d+R}\) by \eqref{com:critical}, and subtract the
\(E\)-linear map agreeing with \(Q_1\) on the \(z_j\). Adaptedness
retains the bound. Starting with \(U=1\), write \(\beta U-U\gamma\)
as a sum of last-coefficient maps and an error \(Z\) of degree
\(d\ge-s\). Adding \(Q_1\) to \(U\) replaces the error by
\((\beta-\gamma)Q_1\), of degree at least \(d+R-s\).
Iteration converges, fixes every \(z_j\) and gives
\eqref{com:transport}, since the last-coefficient maps kill the
first \(b-1\) powers on each copy.

We start with \(z_0=1\). Given the first \(j\) adapted vectors of the
required form, we complete them provisionally to an adapted basis and apply
\eqref{com:transport}. The first \(jb\) powers of \(\beta\) have
graded span exactly the span of the first \(j\) vectors over
\(\operatorname{gr}E\). Indeed their transported basis is consecutive
and monic, and \(U\) induces the identity on grades. In the coset of
\(\beta^{jb}\) modulo the first \(jb\) powers we choose an element of
maximal depth. It exists by closedness and discreteness, since the
coset misses zero. Its initial vector is outside the graded span,
giving \(z_j\). This proves the assertion about the full flag.

Put \(h=\lfloor s/2\rfloor+1\). The strict groups for \(\beta\)
and \(\gamma\) agree there and the characters differ by the linear
term of \(\beta-\gamma\). The sum description of the lattice shows
that \(U-1\) preserves it on either side, since for \(j\ge h\)
one has \(j-s\ge1-j\). For a strictly upper elementary \(E\)-block
\(X\in M\cap A^i\), both \(\theta_\gamma(1+X)=1\) and
\(\operatorname{tr}(\gamma X)=0\). Lemma~\ref{com:conj} now yields
the required equality on \(1+UXU^{-1}\).

These elements generate the intersection on grade \(i\).
Indeed the initial map is \(\operatorname{gr}E\)-linear by the
strict recursion. Being strictly upper in the powers flag, it sends
the initial vector of \(z_j\) into the graded span of earlier copies.
We lift its entries one by one using \eqref{com:transport}. The
residual element lies in the next intersection, and the companion
trace gives a character on the upper unipotents. This finishes the
descent.

On \(J^1\setminus H^1\) the Heisenberg trace vanishes, since
conjugation by a suitable displacement multiplies the operator by a
nontrivial scalar. The trace of the projector onto the prescribed row
on \(J^1\cap N_r\) is thus
\(D/[J^1\cap N_r:H^1\cap N_r]>0\).
\end{proof}

\subsection{Repeated copies and the sign of an exchange}

We use the commutator character of \(\theta\) on \(S\), denoted
by \(\langle x,y\rangle\). The alternating trace form used to compute
volumes will play no role in the following operator calculation.
All identifications are unitary, initially for unitary data.
Write \(V_m\) for the space of \(\eta_m\).

For a division \(m=b+d\), let \(U_{b,d}\) be the shears with upper
rectangle in \(M_{b,d}(\mathfrak j)\), and let \(V_{b,d}\) be their
fixed space in \(V_m\).

\begin{lemma*}[Fixed vectors for an upper rectangle]
As a representation of $J_b^1\times J_d^1$, the space $V_{b,d}$
is isomorphic to $V_b\otimes V_d$. These identifications can be
chosen compatibly with further consecutive divisions.
\end{lemma*}
\begin{proof}
The diagonal copies and the pairs of
opposite off-diagonal entries are mutually orthogonal summands in
the commutator space. Indeed diagonal conjugation of an off-diagonal
shear changes it by a strict shear, and commutators of distinct
nonopposite shears are trivial or strict shears. For one opposite
pair the pairing of the upper \(x\) and lower \(y\) is
\(\langle x,y\rangle\). To see this, we conjugate the commuting
displacements \(\operatorname{diag}(x,0)\) and the lower \(y\)
by the upper field shear with entry one. On the quotient the first
acquires upper entry \(-x\), and the second acquires diagonal
\((y,-y)\) and upper entry \(-y\). Invariance of the commutator
gives the assertion.

It follows that \(V_{b,d}\simeq V_b\otimes V_d\) under the two
diagonal groups \(J_b^1,J_d^1\). Indeed lower translates give
the distinct character spaces of \(U_{b,d}\), indexed by
\(M_{d,b}(S)\). The fixed space has dimension
\(D^{m^2-2bd}=D^{b^2+d^2}\) and the required central character.
This also constructs the model with one copy of \(V_1\) per diagonal
position and one \(\C[S]\) per pair of positions. We use the zero
coordinate in each such space for the upper fixed line. These choices
are compatible with further consecutive divisions because lower
translations on distinct rectangles commute in the representation.
\end{proof}
\begin{lemma}\label{com:levi}
For \(z\in\GL_b(\mathcal O_K)\), \(z'\in\GL_d(\mathcal O_K)\),
the action of \(\kappa_m(\operatorname{diag}(z,z'))\) on
\(V_{b,d}\) is
\begin{equation}\label{com:levieq}
 \epsilon(\det\bar z)^{cd}\epsilon(\det\bar z')^{cb}\,
           \kappa_b(z)\otimes\kappa_d(z').
\end{equation}
The upper integral field shears for this division fix \(V_{b,d}\)
pointwise. The simultaneous operators \(T_m(y)\), \(y\in K^\times\),
act there by \(T_b(y)\otimes T_d(y)\), commute with the compact
field group and agree with \(\kappa_m\) on simultaneous units.
\end{lemma}
\begin{proof}
Let \(A_0\) be a nonzero intertwiner with
\(A_0\kappa_m(j)=\kappa_m(gjg^{-1})A_0\) on the intersection,
where \(g=\operatorname{diag}(\varpi_K I_b,I_d)\).
For an upper \(\mathfrak j\)-shear the conjugate is a strict shear,
so \(A_0\) factors through the upper fixed projector. Its restriction
to \(V_{b,d}\) is injective by irreducibility for the two diagonal
groups, since \(g\) normalizes them. For an upper integral field
shear the conjugate is again strict. The shear preserves
\(V_{b,d}\), and injectivity gives the claimed trivial action.

The restriction in \eqref{com:levieq} differs from the tensor action
by a character, by the same irreducibility. This character is trivial
on the first congruence group. It is trivial on elementary shears as
well. For an upper shear inside either block, we cut between its two
positions and apply the preceding argument on the simultaneous upper
fixed space for all positions, both in the large group and inside
the block. Conjugacy gives the other shears. Thus it suffices to
evaluate on diagonal lifts of residue units of order prime to \(p\).

On the lower translates the lift permutes the indices by
\(X\mapsto z'Xz^{-1}\). At odd \(p\) the sign of an invertible
linear map on a finite \(\mathbf F_p\)-space is the quadratic
character of its determinant. This follows on elementary matrices
and on a one-coordinate dilation by a generator of
\(\mathbf F_p^\times\). Applying the norm to \(\mathbf F_p\) gives the
two characters of \eqref{com:levieq}, using the two dimensions of
\(S\). At \(p=2\) the permutation has odd order and sign one. The
determinants of the compact extensions on these lifts are one.
Comparing determinants on all lower translates therefore forces the
scalar to equal the permutation sign. Indeed the scalar is of order
prime to \(p\), and the dimensions and numbers of translates are
powers of \(p\).

We define \(T_m(y)\) by \(T_1(y)\) on each diagonal factor and by
the actual permutation \(x\mapsto yxy^{-1}\) on each lower coordinate.
This implements conjugation on \(J_m^1\), by the diagonal actions,
translations and their commutator characters. It is multiplicative
in \(y\). On a simultaneous residue lift the two exponents of
\eqref{com:levieq} give the even sum \(2cbd\), so iteration gives
the compact action. Principal units agree by transfer of the strict
character. The commutator of \(T_m(y)\) with a compact field operator
is scalar since the two conjugations commute on \(J_m^1\).
Its determinant is one, so the scalar has \(p\)-power order. For a
diagonal residue lift the order also divides the order of the lift.
For an elementary shear we use its fixed space above, which \(T_m(y)\)
preserves. For a principal field matrix we use the intertwining
identity on \(J_m^1\). These elements generate the compact field
group. This proves all assertions.
\end{proof}

This construction extends \(\kappa_m\) to \(\boldsymbol J_m\).
Any extended maximal type above it has the field action specified
before Theorem~\ref{com:result}, by Schur's lemma on the finite
factor. Replacing \(T_1\) by an unramified multiple \(\chi T_1\)
multiplies \(T_m\) by \(\chi^m\).

\begin{lemma}\label{com:exchange}
Put \(\delta=1\) for odd \(p\) and \(\delta=\theta(-1)\) for
\(p=2\). The matrix interchanging consecutive blocks of sizes \(b,d\),
preserving order within each, has compression from \(V_{b,d}\) to
\(V_{d,b}\) equal to the interchange of the two tensor factors times
\[
                         (\delta/D)^{bd}.
\]
\end{lemma}
\begin{proof}
We first consider two single positions. Write \(n(X),l(X)\) for upper and
lower shears. For \(x\in S\) choose a lift \(X\in\mathfrak j\) and
put \(A_x=\eta_1(1+X)\). The action of \(n(1)\) on the lower
translate indexed by \(x\) is \(A_x\otimes A_x^{-1}\). In fact
\[
 n(1)l(X)n(-1)=
 l\bigl(X(1+X)^{-1}\bigr)
 \operatorname{diag}(1+X,(1+X)^{-1})
 n\bigl(-(1+X)^{-1}X\bigr).
\]
The first factor has the original lower coordinate, and the final
factor fixes the upper fixed space. We use Lemma~\ref{com:levi} for
\(n(1)\) on that space. The inverse shear acts by the inverse tensor.

Let \(P\) interchange the two positions. Up to a scalar its operator is
the tensor flip on the diagonal spaces and the Fourier transform
\[
         e_x\longmapsto D^{-1}\sum_{y\in S}
                              \langle x,y\rangle e_y
\]
on the lower coordinates. Indeed this transform interchanges lower
translations and upper multiplications, squares to one by alternation
and implements the required conjugation. Uniqueness follows from
irreducibility. In \(l(-1)=P n(-1)P^{-1}\) the scalar cancels.
Its compression to the zero coordinate is
\[
             D^{-2}\sum_{x\in S} A_x^{-1}\otimes A_x
                    =D^{-1}\operatorname{flip}
\]
by Schur orthogonality, since the integrand is constant on the
strict cosets. Finally
\(P=\operatorname{diag}(1,-1)n(1)l(-1)n(1)\).
The diagonal contribution on the fixed space is
\(\kappa_1(-1)\epsilon(-1)^c=\delta\).
At odd \(p\), \(\kappa_1(-1)\) is scalar and equals one by its
determinant. If \(c\) is odd, the alternating pairing on \(S\)
forces \([k_K:\mathbf F_p]\) even, giving \(\epsilon(-1)=1\).
At \(p=2\), \(-1\in1+\mathfrak p_K\) and the scalar is \(\theta(-1)\).

For adjacent positions in a larger group the external signs of
\eqref{com:levieq} are one on the interchange, by the same identity
\(\epsilon(-1)^c=1\). The remaining rectangular coordinates are
simply reindexed by conjugation of lower translates. We move the second
block to the left by adjacent interchanges, crossing each pair of
positions from different blocks once. Each crossed coordinate
undergoes its own Fourier transform once and is projected to zero at
the end. The uncrossed coordinates retain their order within each
block. The product of the \(bd\) compressions gives the result.
\end{proof}

\subsection{The test vectors}

We use the ordered \(F\)-basis of \(K^m\) given by
\[
                f_j a^j e_i\qquad(0\le j<m,\ 0\le i<r)
\]
with \(j\) the outer index and \(f_j\) the coordinate vectors over
\(K\). We choose a unit vector \(b_1\) in the row of
Lemma~\ref{com:row}. We define \(b_m\) in the simultaneous upper fixed
space by the diagonal tensor of the \(T_1(a^j)b_1\). In particular,
in the division \(m=b+d\) it is
\begin{equation}\label{com:vector}
                    b_b\otimes T_d(a^b)b_d .
\end{equation}

On the finite group we use the character of the upper unipotents
defined by the reduction of \(\psi_K\), with opposite characters
for the two factors. For a finite cuspidal \(R\) write \(J_R\) for
the matrix coefficient of a unit vector of this character, normalized
by \(J_R(1)=1\). We record the support property used for both
direct integrals.

\begin{lemma}\label{com:finite}
Over \(k_K\) the restriction of a cuspidal of \(\GL_m\) to the
mirabolic subgroup fixing the last row is induced from the generic
character of the upper unipotents. On that subgroup \(J_R\) is the
generic character extended by zero.
\end{lemma}
\begin{proof}
We decompose the representation on the last-column radical of the
mirabolic. Its trivial weight is absent by cuspidality, and the
nontrivial weights form one orbit. The standard weight on the last
entry has stabilizer the next mirabolic in \(\GL_{m-1}\).
The argument repeats on its weight space. A trivial weight at an intermediate
stage would give invariants under the radical separating the
remaining initial coordinates from the final ones. Indeed the
previously prescribed weights are trivial on all the cross entries
of this radical. Each step therefore uses a full nonzero orbit
and ends in a nonzero generic space.

For multiplicity one, the algebra of functions equivariant on the
two sides by the generic character is commutative. To verify this we
use the anti-involution of transpose followed by conjugation by the
reversing matrix. On any supporting upper-unipotent double coset
we choose a monomial representative by Bruhat decomposition. Whenever
two consecutive input positions have increasing output positions,
the two outputs must be consecutive and the two monomial entries
equal, by compatibility on the elementary root group. Thus the
increasing runs are intervals, in reverse order, and the representative
has scalar identity blocks on the block antidiagonal. The
anti-involution fixes this representative and preserves the generic
character, so fixes every function in the algebra. This proves
commutativity and hence multiplicity one. The successive orbit
decompositions now identify the restriction with the claimed
induction. In its function model the generic vector is supported
on the inducing subgroup, giving the coefficient assertion.
\end{proof}

We tensor \(b_m\) with the finite unit vector. For the second type
we use the dual Heisenberg vector and the opposite finite row.

\begin{lemma*}[Whittaker functions of the test vectors]
The matrix coefficients of these vectors on the extended groups,
continued by the corresponding generic character on the left and
by zero off $N_{rm}\boldsymbol J_m$, are Whittaker functions
$W_+,W_-$ for the two compact inductions.
\end{lemma*}
\begin{proof}
The resulting vectors transform on \(N_{rm}\cap\boldsymbol J_m\)
by the required characters. In fact the determinant forces shift
zero, and the residue matrix is upper unitriangular by applying the
diagonal blocks to their first vectors. We remove the residue matrix
by upper integral field shears, which fix the Heisenberg vector.
An upper field entry \(z\) between consecutive positions contributes
\(\psi_F(\ell(az))=\psi_K(z)\). After removing the residue, the
upper rectangles in \(\mathfrak j\) fix the vector and their boundary
character is trivial, since \(a^{-j}X(a^{j+1})\in a\mathfrak p_K\)
for \(X\in\mathfrak j\). The diagonal assertions are precisely
Lemma~\ref{com:row} after conjugation.

We take the coefficient
of compact induction supported on \(\boldsymbol J_m\), and integrate
its left translates against the inverse generic character, giving the
intersection volume one. The equivariance just proved gives the
asserted function.
\end{proof}

We first work with unitary extensions, so that
the two opposite Heisenberg coefficients can be paired by complex
conjugation.

\subsection{Equal multiplicities and the Fourier transform}

We use the positive Fourier convention of
\cite[Th.~(2.7)(iii), formulas (1) and (2)]{JPSS}.
Write \(Z_F,Z_F^*\) for the direct and transformed integrals with
zero auxiliary rows on the direct side. Thus
\begin{equation}\label{com:fe}
 Z_F^*=\omega_\tau(-1)^{ru-1}\gamma_F(s,\pi\times\tau,\psi_F) Z_F.
\end{equation}
We use the corresponding notation over \(K\) with \(\psi_K\) and the
two depth-zero representations. Their Whittaker functions are
constructed from the same finite vectors. We will show that the
direct integrals are nonzero. The common quotient measure in the
two integrals of each functional equation can be chosen arbitrarily.

Write \(w_n\) for the reversing matrix in degree \(n\).

\begin{lemma*}[Comparison for equal multiplicities]
For $u=v$ one can choose compatible row tests over $F$ and $K$
for which the direct integrals do not vanish and
\begin{equation}\label{com:equal}
  \frac{Z_F^*/Z_F}{Z_K^*/Z_K}
      =(r_+r_-)(a)^{-u}t^{-u^2(s-1/2)}.
\end{equation}
\end{lemma*}
\begin{proof}
In the direct integral the variable is \(x\) modulo
\(N_{ru}\). On the dual side we substitute \(x=w_{ru}g^{-t}\), where
\(g^{-t}\) is inverse transpose. This preserves quotient measure
since the induced automorphism with reversal on the unipotents is
involutive, followed by right translation. Both integrals now contain
\(W_+(x)W_-(x)\). The other factors, for the first standard column
\(e_{\rm first}\) and last standard row \(e_{\rm last}^t\), are
\[
 \Phi_F(e_{\rm last}^t x)|\det_F x|_F^s,
 \qquad
 \widehat\Phi_F(x^{-1}e_{\rm first})|\det_F x|_F^{s-1},
\]
respectively.

We identify column vectors with \(K^u\) by the ordered basis above
and rows by the pairing
\[
                 \rho y=\ell(a^{1-u}\rho_K y_K).
\]
The specified column and row correspond to \(f_0,f_{u-1}^t\).
We take \(\Phi_F\) to be the pullback of
\(\Phi_K=1_{f_{u-1}^t+(\mathfrak p_K)^u}\). Then
\begin{equation}\label{com:fourier}
 \widehat\Phi_F(y)=t^{-u^2/2}\widehat\Phi_K(a^{-u}y_K).
\end{equation}
Indeed the \(j\)-th row block has Jacobian \(t^{1-u+j}\) in
powers coordinates, by the Gram matrix in Lemma~\ref{com:volume}.
Converting to \(\psi_K\)-self-dual measure contributes \(t^{-1/2}\)
per block. The product gives the displayed factor and the character
of the pairing gives the argument \(a^{-u}y_K\).

We represent the support modulo the upper unipotents by
\(x=yz\), where \(y\in J_u^1\) and
\(z\in K^\times\GL_u(\mathcal O_K)\). The last row of \(y\)
and first column of \(y^{-1}\) agree with the prescribed primitive
vectors modulo \(\mathfrak p_K\). For the row assertion the ideal
dual to \(\mathfrak p_K^b\) in the displayed pairing is
\(\mathfrak p_K^{u v_K(a)+1-b}\). Hence the transpose of an operator
raising the chain by one raises the dual chain by one, irrespective
of whether the powers are a chain basis. A primitive row or column
can be moved to any congruent one by a first congruence matrix.
Since \(z\) normalizes this congruence group and both tests are
invariant by it, \(y\) drops out of the tests.

The quotient measure is a fixed multiple of product measure on
these representatives. Indeed the extended group is open, its
upper intersection is compact, the field group normalizes \(J_u^1\)
and the two factors have compact intersection. We divide Haar measure
on the extended group by the upper intersection in both integrals.
After removal of the central and finite factors the two coefficients
at \(yz\) are complex conjugates. By Schur orthogonality their
average in \(y\) with probability measure equals \(1/\dim\eta_u\),
independently of \(z\). What remains is exactly the product of the
depth-zero coefficients at \(z\), since \(w=0\) and
\(|\det_F x|_F=|\det_K z|_K\).

The direct row test imposes the unit shell and the finite mirabolic
condition. By Lemma~\ref{com:finite} the two finite coefficients
have product one on the upper unipotents and zero elsewhere there,
so the direct integral is nonzero. In the dual integral set
\(z'=a^u z\) to remove the multiplier in the Fourier argument.
The relative multiplier of the dual and direct comparisons is
\[
 \frac{Z_F^*/Z_F}{Z_K^*/Z_K}
  =(r_+r_-)(a)^{-u}t^{-u^2/2}t^{-u^2(s-1)},
\]
which gives \eqref{com:equal}.
The change of variable is on the entire field group, including
all the central translates in the dual integral. The computation
holds first in the domain of convergence of that integral and then
as an identity of rational functions.
\end{proof}
\subsection{Unequal multiplicities and the constrained rectangle}

\begin{lemma*}[Comparison for unequal multiplicities]
If $w=u-v>0$, the direct integrals do not vanish and
\[
 \frac{Z_F^*/Z_F}{Z_K^*/Z_K}
   =\delta^{vw}r_+(a)^{-v}r_-(a)^{-u}\,t^{-uv(s-1/2)} .
\]
\end{lemma*}
\begin{proof}
The tester is \(\tau\), the representation
of rank \(rv\). In the direct integral the two arguments are
\(\operatorname{diag}(B,I_w)\) and \(B\) in field coordinates, with
weight \(|\det_F B|_F^{s-rw/2}\). Here \(B\) is an invertible
\(F\)-linear map on \(K^v\), with no assumption of \(K\)-linearity.
For the dual integral we put \(B_{\rm std}=w_{rv}g^{-t}\) in the
ordered tester basis. The two arguments in the ordered bases are
\[
 \begin{pmatrix}0&I_{rw}\\ B_{\rm std}&D_{\rm std}\end{pmatrix},
 \qquad B_{\rm std},\qquad
 D_{\rm std}=[\,0\ \ -B_{\rm std}X^t w_{rw-1}\,],
 \quad X\in M_{rw-1,rv}(F).
\]
This follows by taking the inverse transpose of the lower block
matrix with first column of blocks \((g,X,0)^t\) and remaining
diagonal blocks \(I_{rw-1},1\), and applying the reversals
\(w_{ru}\) on the left and \(\operatorname{diag}(I_{rv},w_{rw})\)
on the right. The weight after substitution is
\(|\det_F B|_F^{s-1+rw/2}\).
Returning to field coordinates shifts the output of the bottom
rows by \(w\) blocks and the input of the right columns by \(v\).
The first argument is therefore
\begin{equation}\label{com:Y}
 Y=\begin{pmatrix}0&a^{-v}I_w\\ a^w B&D'\end{pmatrix},
                    \qquad D'(a^v f_0)=0 .
\end{equation}

\paragraph{Representatives of the support.}
On its support the larger argument has the form \(nj\), with \(n\)
upper unitriangular and \(j\in\boldsymbol J_u\) a chain translation.
In the direct integral \(j\) is upper block triangular. Its
restriction to the first \(v\) positions is injective and hence
bijective between the corresponding grades of equal dimension.
The induced map on the trailing positions has the same shift.
Its determinant is one, forcing shift zero. Thus \(B\) is represented
by an element of \(J_v^0\), and every such representative gives the
required support.

In \eqref{com:Y} the distinguished column \(a^vf_0\) in the right
group maps to the first vector, fixed by all left upper operations.
It follows that \(j\) has shift \(-v v_K(a)\), whence
\[
              |\det_F B|_F=|\det_F Y|_F=t^{-uv}.
\]
The upper quotient for the tester removes the lower diagonal block
of \(n\), acting on the pair of variables by
\((B,D')\mapsto(n'B,a^w n'a^{-w}D')\) for an upper unitriangular
\(n'\) in tester coordinates. The lower rectangles of \(a^vj\)
then show that
\[
 a^u B\in M_v(\mathfrak l),\qquad
 H:=a^vD'\in M_{v,w}(\mathfrak l),\qquad H(a^vf_0)=0.
\]
The first matrix has determinant of absolute value one, hence
preserves the integral lattice bijectively and has invertible
residue matrix. Conversely these conditions put \(Y\) itself in
\(\boldsymbol J_u\) by reduction of \(a^vY\).
The dual representatives may thus be written
\begin{equation}\label{com:decomp}
\begin{aligned}
 B&=a^{-u}z(1+Y_0),\qquad H=x+zY_1,\\
 Y&=a^{-v}
   \begin{pmatrix}0&I_w\\ z&x\end{pmatrix}
   \begin{pmatrix}1+Y_0&Y_1\\0&I_w\end{pmatrix}.
\end{aligned}
\end{equation}
Here \(z\in\GL_v(\mathcal O_K)\), \(1+Y_0\in J_v^1\),
\(x\in M_{v,w}(\mathcal O_K)\) has first field column zero and
\(Y_1\in M_{v,w}(\mathfrak j)\) kills \(a^vf_0\).
Indeed evaluating a field approximation of \(H\) at \(a^vf_0\)
puts its first column in \(\mathfrak p_K\), which can be absorbed
into \(\mathfrak j\). The remaining columns have no constraint.
On the direct side the corresponding expression is \(B=z(1+Y_0)\).

The residual upper intersection in both descriptions is
\(N_{rv}\cap J_v^0\). Indeed simultaneous multiplication by \(a\)
normalizes \(J_v^0\), so \(a^{-u}J_v^0=J_v^0 a^{-u}\) and a
left upper translation between two elements of this coset must
belong to \(J_v^0\). Conversely every element of that intersection
preserves the coset. Its action on the free columns has determinant
one. The dual substitution preserves the tester quotient measure
as in the equal case, and right translation by \(a^{-u}\) preserves
that measure. Thus the tester volume divided by the
upper intersection is common to the two integrals. We use probability
measures on \(z,1+Y_0\) after extracting this volume. For each \(z\),
the additive map \((x,Y_1)\mapsto x+zY_1\) is a surjection of
compact groups onto the constrained lattice. It carries product
probability measure to probability measure. The absolute volume of
that lattice in the \(X\)-variables is computed below.

\paragraph{The coefficients.}
On the input side of \eqref{com:decomp} we use \eqref{com:vector} with
the division \((v,w)\) and on the output side with \((w,v)\).
The upper \(Y_1\)-shear and the field shear with entry \(z^{-1}x\)
act trivially on the Heisenberg fixed space. The field shear remains
in the finite representation. The exchange contributes
\((\delta/D)^{vw}\) by Lemma~\ref{com:exchange}. The Levi
restriction contributes \(\epsilon_w(\det\bar z)\) in both integrals.
The simultaneous factor \(T_w(a^{-v})\) cancels \(T_w(a^v)\).
On the other subsystem we move \(T_v(a^w)\) from the output vector
across the inner product, giving the operator
\[
                T_v(a^{-u})\kappa_v(z)\eta_v(1+Y_0).
\]
The tester coefficient is the complex conjugate of its coefficient
on \(b_v\). In the direct integral the simultaneous shift is absent.
Thus both averages in \(Y_0\) equal \(1/\dim\eta_v\).

After we incorporate the quadratic character into the tester, the remaining
finite coefficients are the depth-zero coefficients at
\[
 \left(\operatorname{diag}(\bar z,I_w),\bar z\right),\qquad
 \left(\begin{pmatrix}0&I_w\\ \bar z&\bar x\end{pmatrix},
                     \bar z\right),
\]
respectively. The dual integral also has the central multiplier
\(r_+(a)^{-v}r_-(a)^{-u}\). In the direct integral,
Lemma~\ref{com:finite} applied to the larger representation forces
\(\bar z\) to be upper unitriangular, where the two characters
cancel. This proves nonvanishing. The same representatives over
\(K\) for the depth-zero calculation have \(z\) integral invertible
and \(x\) integral with first column zero. Hence the normalized
finite averages in the two comparisons coincide.

\paragraph{Volume after deleting the first column.}
Before the constraint, the map from the \(ij\)-entry of \(H\)
to the corresponding block of \(D_{\rm std}\), for \(0\le i<v\),
\(0\le j<w\), is
\[
              H_{ij}\longmapsto a^{-u-i}H_{ij}a^{v+j}.
\]
Left and right field multiplications here mean composition on
\(\operatorname{End}_F K\). Its measure multiplier is
\(t^{r(-w-i+j)}\), giving \(t^{-ruvw/2}\) on the whole rectangle.
The image of the first \(F\)-column is
\(\prod_{0\le i<v}a^{-w-i}\mathcal O_K\), since
\(\mathfrak l(a^v)=a^v\mathcal O_K\).
By Lemma~\ref{com:volume} the volume of this image is
\[
             (Q^{1/2}t^{-1/2})^v
             \prod_{i=0}^{v-1}t^{-w-i}
                     =Q^{v/2}t^{-vw-v^2/2}.
\]
All fibers are translates of the kernel. In the remaining free
entries of \(D_{\rm std}\) the volume is consequently
\[
                 V^{vw}Q^{-v/2}t^{-ruvw/2+vw+v^2/2}.
\]
Conversion to \(dX\) costs one inverse determinant of \(B\) per
free column, giving \(t^{uv(rw-1)}\). We also multiply by the absolute
exchange factor \(D^{-vw}\) and by the spectral weight. The result is
\begin{align*}
 &D^{-vw} V^{vw}Q^{-v/2}
   t^{-ruvw/2+vw+v^2/2+uv(rw-1)+uv(1-s-rw/2)}\\
 &\hspace{5em}=Q^{v(w-1)/2}t^{-uv(s-1/2)}.
\end{align*}
The first factor on the right is exactly the volume of
\(v(w-1)\) integral entries over \(K\) for the self-dual measure of
\(\psi_K\). For \(w=1\) this volume is one, even though the original
dual integral had \(rv(r-1)\) free entries over \(F\).
Thus the comparison uses the actual additive measures throughout.
Multiplying the remaining power of $t$ by the exchange sign
and the two simultaneous characters computed above proves the formula.
\end{proof}
\subsection{The central sign and the Euler factor}

\begin{proof}[Proof of Theorem~\ref{com:result}]
The two preceding comparisons give, for every $u\ge v$,
\[
 \frac{Z_F^*/Z_F}{Z_K^*/Z_K}
   =\delta^{vw} r_+(a)^{-v}r_-(a)^{-u}\,t^{-uv(s-1/2)} .
\]
By additive covariance the multiplier after \(\delta^{vw}\) changes
\(\gamma_K(s,\pi_0\times\tau_0,\psi_K)\) to
\(\gamma_K(s,\pi_0\times\tau_0,\Psi)\).
Indeed \(\Psi(x)=\psi_K(a^{-1}x)\), and the additional character
\(\epsilon_w(a)^{-uv}\) is trivial since \(uvw\) is even.

By \eqref{com:fe} the remaining sign in the comparison is
\[
           \delta^{vw}\omega_\tau(-1)^{ru-1}
                           \omega_{\tau_0}(-1)^{1-u}.
\]
At odd \(p\) the central values agree, since
\(\kappa_1(-1)=1\) and \(\epsilon(-1)^c=1\).
At two the values are \(\delta^v\) and one. The exponent of
\(\delta\) is then \(v(ru-1)+vw\), congruent to \(v(r-1)u\)
modulo two. This proves \eqref{com:gamma} for unitary data.
Unramified twists give the general case, since on field-linear
matrices \(|\det_F z|_F=|\det_K z|_K\).

If \(u\ne v\), the two Euler factors are one. If \(u=v\), the
compact types are dual exactly when the two finite cuspidals are
dual, by maximal type conjugacy on the fixed simple character.
Otherwise neither side has a pole. In the dual finite case put
\[
        f=f(K/F),\qquad C=r_+(\varpi_K)r_-(\varpi_K).
\]
An unramified twist with value \(z\) at a prime of \(F\) acts on
the simultaneous prime by \(z^{fu}\). The extended types become
dual precisely for \(Cz^{fu}=1\), since the two Heisenberg actions
are dual there. Lemma~\ref{pair:poles} gives
\[
      L_F(s,\pi\times\tau)
         =(1-Cq_F^{-fus})^{-1}
         =(1-CQ^{-us})^{-1}
         =L_K(s,\pi_0\times\tau_0).
\]
This proves \eqref{com:L}, also for the dual pair. Taking the
quotient by the matched Euler terms gives the asserted identity of
\(\varepsilon\)-factors. For a scalar parameter the character on
principal units factors through the determinant. We extend it to a
character of \(F^\times\) and remove it by opposite twists. These
leave the pair factors unchanged and give the asserted depth-zero
reduction.
\end{proof}
\section{The correction to algebraic induction}\label{sec:rectifier}

We compute the correction in \eqref{descent:correct} from an
extended type in multiplicity one and the Heisenberg extensions
in algebraic induction. This reduces the choice of the correction
in all multiplicities to the scalar determined in \S\ref{dis:sec}.
The calculation on the two parts of the normalizer shows that
a single character of the tame parameter field works for every
regular label of a fixed multiplicity.
We keep track of the scalar on a uniformizer even when the finite
cuspidal representations being compared are inequivalent.

\subsection{The inducing data and the determinant}

We fix $\alpha$, its stabilizer field $E$, and the oriented lift
$\Psi=\calD_E(\alpha)$ of $\Theta_F[\alpha]$. We use a parameter
field $K$ for the latter class, with its tame part identified with
$E$ via $\Psi$. Write
\[
 d=\dim\alpha=[K:E],\qquad e=e(E/F),\qquad f=f(E/F).
\]
Here $K/E$ is totally ramified. We use its norm as the determinant
of multiplication, also when $K/E$ is inseparable. Let $T/E$ be
unramified of degree $m$, $P=KT$ and $L/F$ the maximal unramified
subextension of $T/F$.

\begin{lemma*}[The two norm maps]
The extension $P/K$ is unramified of degree $m$, $P/T$ is totally
ramified of degree $d$, and $T/L$ is totally ramified tame of
degree $e$. Moreover
\begin{equation}\label{rect:base}
              \Nr_{P/T}(y)=\Nr_{K/E}(y)\quad(y\in K^\times).
\end{equation}
\end{lemma*}
\begin{proof}
An irreducible polynomial defining the residue extension of $T/E$
remains irreducible over the residue field of $K$. Lifting it shows
that $T$ and $K$ are linearly disjoint over $E$ and that $P/K$ is
unramified of degree $m$. The other degrees and ramification indices
follow by multiplicativity. The norm identity follows by scalar
extension of the multiplication matrix from $E$ to $T$.
\end{proof}

By Lemma~\ref{w:extend}, $\alpha$ extends to $\rho$ on $W_E$.
For $\chi\in\tx(T)$ regular under $\Delta=\Gal(T/E)$ put
\begin{align*}
 \eta_\chi&=\rho|_{W_T}\otimes\chi,&
 \tau_\chi&=\Ind_{T/E}\chi,\\
 V_\chi&=\Ind_{T/F}\eta_\chi
        =\Ind_{E/F}(\rho\otimes\tau_\chi),&
 V_1^0&=\Ind_{E/F}\rho .
\end{align*}
The superscript in $V_1^0$ distinguishes the parameter of
multiplicity one from the generally reducible induction obtained
by putting $\chi=1$ at multiplicity $m$. Set
$N_m(\chi)=\bN_F(V_\chi)$. We write $\bar\lambda$ for the
restriction of a multiplicative character to the residue lifts.

\begin{lemma*}[Determinants of induced representations]
For a finite separable extension $A/B$ put
$\delta_{A/B}=\det\Ind_{A/B}\mathbf1$. If $Y$ is an
$s$-dimensional Weil representation over $A$, then
\begin{equation}\label{rect:inddet}
       \det\Ind_{A/B}Y
       =\delta_{A/B}^{s}\, (\det Y)|_{B^\times}.
\end{equation}
In particular, with $v_E$ the integer valuation on $E$,
\begin{equation}\label{rect:sign}
     (\det\tau_\chi)(z)=(-1)^{(m-1)v_E(z)}\chi(z)
                \qquad (z\in E^\times),
\end{equation}
and
\begin{equation}\label{rect:tower}
 \delta_{T/F}=\delta_{E/F}^{m}\,
                        \delta_{T/E}|_{F^\times}.
\end{equation}
\end{lemma*}
\begin{proof}
In coset coordinates the determinant of a block permutation is the
$s$-th power of its sign. The product of the determinants on the
individual arrows is $\det Y$ evaluated at the group transfer.
Local reciprocity identifies transfer with inclusion of multiplicative
groups. This argument also applies to nonnormal extensions.
For \eqref{rect:sign} the Frobenius permutation of the $m$ cosets
is a single cycle. Induction in stages applied to the trivial
character gives \eqref{rect:tower}.
\end{proof}

\subsection{Coordinates on the extended type}

We use the maximal simple type on $m$ copies of the field line of $K$.
Write $\mathfrak j=J_1^1-1$, $\mathfrak h=H_1^1-1$ and
\[
             S=\mathfrak j/\mathfrak h,\qquad
             c=\dim_{k_K} S
\]
for the dimension under left multiplication. At the null character
we have $S=0$. Let $\epsilon_A$ denote the quadratic character of
$k_A^\times$ for odd $p$, and the trivial character at $p=2$.
In particular
$\epsilon_T=\epsilon_E\circ\Nr_{k_T/k_E}$, by the formula for
the norm of a finite field. Throughout, the compact extension
$\kappa_m$ has determinant of $p$-power order and full centralizer
intertwining. We use the compatible field operators $T_m(y)$ of
Lemma~\ref{com:levi}. For the null character these operators are trivial.

\begin{lemma*}[Coordinates and internal twists]
Fix the extension operators $T_m$. The extended type is determined
by a regular $\Delta$-orbit of Green parameters $\lambda$ on
$k_P^\times=k_T^\times$ and a tame character $r$ of $K^\times$
such that $\bar r=\lambda|_{k_K^\times}$. Its action on
simultaneous multipliers is
\begin{equation}\label{rect:operator}
              yI_m\longmapsto r(y)T_m(y)\otimes 1,
                         \qquad y\in K^\times .
\end{equation}
For $x\in F^\times$ the field operator satisfies
\begin{equation}\label{rect:implementer}
                          T_m(x)=T_1(x)^m .
\end{equation}
For a tame character $\mu$ of $E^\times$ the internal action on these
two coordinates is
\begin{equation}\label{rect:act}
  \lambda\longmapsto
     \lambda(\bar\mu\circ\Nr_{k_T/k_E})^d,\qquad
  r(y)\longmapsto r(y)\mu(\Nr_{K/E}y)^m .
\end{equation}
\end{lemma*}
\begin{proof}
The group $\boldsymbol J_m=K^\times J_m^0$ is generated by the
compact subgroup and one simultaneous field uniformizer. In the
compact subgroup and one simultaneous field uniformizer.
The finite cuspidal factor of $\GL_m(k_K)$ is classified by the
orbit of $\lambda$ \cite[\S\S3.5--3.6]{Effective}.
The other factor extends by $T_m$. By irreducibility,
the action of a simultaneous multiplier differs from this
extension by a scalar, as in \eqref{rect:operator}.
The compatibility on units is $\bar r=\lambda|_{k_K^\times}$
since the finite central character is the restriction of the
Green parameter. Conversely this condition suffices, since
$T_m$ extends the action on simultaneous units and commutes with
the compact field group. These assertions use the type classification
The quotient character $r$ is trivial on principal units.
Its value at $\varpi_K$ therefore completes the specification
of the extended type. For a ground scalar $x$, conjugation
on every off-diagonal coordinate is trivial, so only the $m$
diagonal actions remain, proving \eqref{rect:implementer}.

In fact the character on the field centralizer is obtained from the
$E$-linear determinant \cite[(3.1.1)]{Effective}. On multiplication
by $z\in\mathcal O_P^\times$ it has value
$\mu(\Nr_{T/E}\Nr_{P/T}z)$. The residue of the inner norm is
$\bar z^d$ by total ramification. On the simultaneous multiplier $y$
the determinant is the product of $m$ copies of $\Nr_{K/E}y$.
This proves both formulas and explains the different positions of
the exponents $d$ and $m$.
\end{proof}

\subsection{The algebraic type, including its uniformizer}

We use \cite[\S\S5.4--5.9]{Effective} with the following
identifications. The fields $(P_0,E_0,P,E,K)$ there are
$(K,E,P,T,L)$ here, respectively. In particular the unramified step uses
$\Gal(L/F)$ while regularity of the inducing character concerns
$\Delta=\Gal(T/E)$. We use the construction on types and its
internal twisting law only.

The local induction of \cite[(5.9.1)]{Effective} first uses $T/L$,
then $L/F$. Let $\widetilde\kappa_L$ be the image of the
extension of $\kappa_m$ by $T_m$ under the local map
$\ell_{L/F}$ on Heisenberg extensions \cite[(5.6.3)]{Effective}.

\begin{lemma*}[Normalization on the field line]
The type of $\operatorname{ind}^{\mathrm{alg}}_{T/L} C_T(\rho|_{W_T})$
on the chosen field line is of the following form for a unique
tame character $\xi_m$ of $T^\times$.
\begin{equation}\label{rect:xi}
                        \xi_m\odot\widetilde\kappa_L .
\end{equation}
The extension $\widetilde\kappa_L$ is trivial on residue lifts of
$T$. Replacing $\rho|_{W_T}$ by $\eta_\chi$ replaces $\xi_m$
by $\chi\xi_m$.
\end{lemma*}
\begin{proof}
For the first step put
\[
       Y_m=\operatorname{ind}^{\mathrm{alg}}_{T/L}
                                     C_T(\rho|_{W_T}).
\]
This expression is defined for every $m$, since regularity is required
only in the second step. In the first step PP2 and
\cite[(5.3.8)]{Effective} replace $Y_m$ by $\chi\odot Y_m$ when
the source is $C_T(\eta_\chi)$. The internal action here is relative
to the lift over $T$.
The assertion about $\xi_m$ follows from the structure of the
line over $L$, which has multiplicity one and field $P$.
The quotient of two extensions of the same Heisenberg representation
is a character of $P^\times/U_P^1$. The norm to $T^\times/U_T^1$
is an isomorphism on these quotients since it preserves normalized
valuations and induces the $d$-th power on the common residue group.
This also explains the use of the entire character $\xi_m$ in
\eqref{rect:xi}, including its value on a uniformizer.

We justify the compatibility of compact extensions in this construction.
We begin with the two normalized extensions of
\cite[\S5.6, Lemmas 2 and 3]{Effective}, with a common ground
uniformizer. Their determinants are trivial on the residue lifts
of $P$. Downstairs the determinant of the compact extension has
$p$-power order. Indeed its prime-to-$p$ part factors through
$\GL_m(k_K)$, kills the elementary unipotents, and is trivial on
the residue torus whose determinant is the surjective finite-field
norm. The compact extension is consequently the one used in
\eqref{rect:operator}. More explicitly, any two such compact
extensions differ by a character of $\GL_m(k_K)$ by irreducibility
on $J_m^1$. Their common determinant convention forces this
character to have $p$-power order. It is trivial on the residue
diagonal group. It is trivial also on each elementary shear by
the upper fixed-space assertion in Lemma~\ref{com:levi} for
both extensions, using full intertwining. This last argument
covers $\GL_2(\mathbf F_2)$.

The normalized extension downstairs can now differ from the one
defined by $T_m$ only by a character of the simultaneous valuation
group. Such a character is the restriction of an unramified
determinant twist over $F$, since the valuation of the determinant
of $\varpi_K I_m$ is $mf$. Thus it preserves full intertwining.
The equivariance of $\ell_{L/F}$ changes its image by an unramified
character as well. In particular the upper extension is trivial on
the residue lifts of $T$, which already lie in $L$. They are central
there, have order prime to $p$, and their determinant on a space of
$p$-power dimension is one.
\end{proof}

\begin{proposition}\label{rect:naive}
The coordinates and the central character of $N_m(\chi)$ are
\begin{align}
 \lambda_m^N(\chi)
   &=(\overline{\det\rho}\circ\Nr_{k_T/k_E})\bar\chi^{\,d},
                                                    \label{rect:Nlabel}\\
 r_m^N(\chi;y)&=\xi_m(\Nr_{K/E}y)\chi(\Nr_{K/E}y),
                                                    \label{rect:Nprime}\\
 \omega_{N_m(\chi)}&=(\det\eta_\chi)|_{F^\times}.
                                                    \label{rect:Ncenter}
\end{align}
The label in \eqref{rect:Nlabel} is understood up to $\Delta$.
\end{proposition}
\begin{proof}
First, the totally ramified step restricts the source central
character to $L^\times$. This follows directly from the local trace
relation \cite[(5.3.3)]{Effective}. To see that it determines the
scalar for every $z\in L^\times$, we take an element of the upper
normalizer of determinant valuation one with nonzero trace.
One can take a uniformizer of $P$ times a suitable element of
the upper $J^1$. Indeed the restriction to that subgroup is irreducible,
so its matrices span the endomorphism algebra and pairing with the
invertible uniformizer matrix by trace is nonzero on some matrix.
The determinant over $T$ of multiplication by a prime of
$P$ has valuation one, since $P/T$ is totally ramified, and the
upper $J^1$ contributes valuation zero. Multiplication by $z$
changes this valuation by $d\,v_T(z)=de\,v_L(z)$, preserving
coprimality with $e$. Dividing the two trace identities cancels
the common sign and gives the assertion.

For $\chi=1$ in the first step, the central character on the
residue lifts of $T$ is therefore
$\overline{\det\rho}\circ\Nr_{k_T/k_E}$ by PP2. By
\eqref{rect:xi} and triviality of $\widetilde\kappa_L$ there,
this character equals $\bar\xi_m^{\,d}$. For regular $\chi$ the
parameter of the upper type becomes $\xi_m\chi$.
The rule of \cite[(5.7.1)]{Effective} places the finite type
attached to $(\xi_m\chi)\circ\Nr_{P/T}$ alongside the chosen
lower Heisenberg extension. Its residue parameter is
$(\bar\xi_m\bar\chi)^d$, and its simultaneous field character
is its restriction to $K^\times$ by
\cite[(3.5.1), \S3.6]{Effective}. This proves
\eqref{rect:Nlabel} and \eqref{rect:Nprime} by \eqref{rect:base}.

Finally the two Heisenberg extensions for the unramified step
have the same scalar on $F^\times$. In the normalized pair they
both kill the chosen ground uniformizer and the ground residue
lifts. On $U_F^1$ the values agree by restriction of the simple
character. Equivalently, we fix a single $\Gal(L/F)$-regular residue
lift $\zeta\in L^\times$ in \cite[(5.6.1)]{Effective}, and take
the pro-$p$ argument first equal to $1$, then equal to a principal
ground unit. The first trace upstairs is the dimension, so division
is legitimate. The factors involving $\zeta$ cancel, giving the
same equality of central scalars.
An arbitrary compatible pair has the same property, since
a twist by $\phi\in\tx(E)$ below corresponds above to
$\phi\circ\Nr_{T/E}$, and both act on $x\in F^\times$ by
$\phi(x)^{md}$. The remaining character in the finite extension
acts on $x$ by $(\xi_m\chi)(x)^d$ on both sides. Combining the
two steps proves \eqref{rect:Ncenter}.
\end{proof}

\subsection{One copy and its repetitions}

Here we separate the choice of the representation on one copy
from the calculation of the correction for general $m$.
For $V_1^0$ a \emph{one-copy type} is an extended maximal simple
type $X_1$ on $K^\times J_1^1$ containing the assigned simple
character on a single copy of the field line $K$. We also write
$X_1$ for its compact induction. Let $r_1$ be its coordinate in
\eqref{rect:operator}. The two requirements
on the center and the residue character are
\begin{equation}\label{rect:one}
 \omega_{X_1}=\det V_1^0,\qquad
       \bar r_1=\overline{\det\rho}\,\epsilon_E^{\,e-1+c}.
\end{equation}

\begin{lemma*}[Existence of a one-copy type]
The two requirements in \eqref{rect:one} are compatible.
The possible values of $r_1(\varpi_K)$ differ by $ed$-th
roots of unity.
\end{lemma*}
\begin{proof}
The second identity is the residue part of the one-copy
normalization. In a determinant calculation it can be read from
the determinant of the type on the residue lifts of $E$, since
$\det\kappa_1$ is one there and raising to the dimension of the
Heisenberg representation is invertible on the residue characters.
We first show that $fc$ is even. The alternating commutator pairing on $S$
over $\mathbf F_p$ is balanced over $k_F$. To see balancing, on
two copies identify the pairing between opposite off-diagonal slots
with the diagonal pairing. We conjugate the orthogonal elements
$E_{11}x,E_{21}y$ by $1+E_{12}$. They become
$E_{11}x-E_{12}x$ and
$E_{21}y+E_{11}y-E_{22}y-E_{12}y$ on the quotient. Orthogonality
of the images gives the identification. Conjugation by
$\operatorname{diag}(t,1)$ for a residue lift from $F$ now gives
$\langle tx,y\rangle=\langle x,ty\rangle$.
The nondegenerate trace pairing of $k_F/\mathbf F_p$ consequently
writes the form as the trace of a nondegenerate $k_F$-bilinear
form, by representing $t\mapsto\langle tx,y\rangle$. This form is
alternating by skew symmetry for odd $p$. At two write $t=s^2$
to obtain $\langle tx,x\rangle=\langle sx,sx\rangle=0$.
Thus $\dim_{k_F}S=fc$ is even.

On units $\delta_{E/F}$ is $\epsilon_F^{f(e-1)}$. Indeed a tame inertia
generator permutes the embeddings in $f$ cycles of length $e$,
and any quadratic tame unit character is the residue quadratic
character. In residue characteristic two, $e$ is odd.
Thus the restriction of the second character in \eqref{rect:one}
to the ground residue lifts is the one required by the first, by
\eqref{rect:inddet}. On principal ground units the given simple
character already has the required central value by the interior
restriction to $\Psi$ and PP2. The same conclusion follows from
\eqref{rect:Ncenter} for the algebraic type in multiplicity one.
The remaining choice is the scalar on $\varpi_K$. Since
$v_K(\varpi_F)=ed$ in integer valuations, the center prescribes
its $ed$-th power after the unit contribution is removed. Such a
scalar exists over $\C$. The choice of this scalar is part of $X_1$.
\end{proof}
For arbitrary $m$ let $z_y=\Nr_{K/E}y$. The Green parameter
and simultaneous action defining $X_m(\chi)$ are
\begin{align}
 \lambda_m^X(\chi)&=(\bar r_1\circ\Nr_{k_T/k_E})\,
            \bar\chi^{\,d}\epsilon_T^{(m-1)c},
                                                   \label{rect:Xlabel}\\
 r_m^X(\chi;y)&=r_1(y)^m(\det\tau_\chi)(z_y).
                                                   \label{rect:Xprime}
\end{align}
\begin{lemma}\label{rect:repeated}
The coordinates \eqref{rect:Xlabel}--\eqref{rect:Xprime} give a
well-defined extended type on each regular orbit. Its compact
induction has central character $\det V_\chi$.
\end{lemma}
\begin{proof}
These formulas specify a type without any use of the correspondence
in degree $mdef$. The reason for retaining the quadratic factor in
\eqref{rect:Xlabel} can be seen on the compact Heisenberg space.
We iterate \eqref{com:levieq} down to the $m$ diagonal copies.
A residue multiplier $t$ in one diagonal position acquires
$\epsilon_E(t)^{(m-1)c}$, once for each other copy. The compensating
determinant character of the finite group is its own inverse and
acts on the Green parameter by $\epsilon_T^{(m-1)c}$. It is
invisible on simultaneous residue scalars since $m(m-1)$ is even.
In \eqref{rect:Xprime} the determinant is that of the whole tame
representation $\tau_\chi$. Its value includes the sign in
\eqref{rect:sign}.
The character $\bar\chi$ is regular since $\Delta$ fixes a
uniformizer of $E$. Raising to $d$ preserves regularity, and all
other factors of the Green parameter are $\Delta$-invariant.
On $k_E^\times$ the label restricts to
$\bar r_1^{\,m}\bar\chi^{\,d}$, since the last quadratic factor
restricts trivially. This agrees with \eqref{rect:Xprime} on
units by the residue norm. The latter formula is invariant under
transport of $\chi$ by $\Delta$, since $z_y\in E^\times$.
Thus the two coordinates are compatible and depend only on the orbit.

On a ground scalar $x$ we have $z_x=x^d$. Using
\eqref{rect:implementer} and \eqref{rect:one} gives
\begin{align*}
 \omega_{X_m(\chi)}(x)
   &=(\det V_1^0)(x)^m(\det\tau_\chi)(x)^d\\
   &=\delta_{E/F}(x)^{md}(\det\rho)(x)^m
                              (\det\tau_\chi)(x)^d
    =(\det V_\chi)(x).
\end{align*}
The last equality applies \eqref{rect:inddet} to
$\rho\otimes\tau_\chi$ over $E$.
\end{proof}

\subsection{The character on the tame parameter field}

\begin{theorem}\label{rect:formula}
Let $X_1$ be the one-copy type chosen in \eqref{rect:one} and
let $z_0=\Nr_{K/E}\varpi_K$. There is a unique class
$\mu_{F,\alpha,m}\in\tx(E)/\ux(E)[m]$ specified by
\begin{align}
 \bar\mu_{F,\alpha,m}
       &=\epsilon_E^{e-1+mc},\label{rect:res}\\
 \mu_{F,\alpha,m}(z_0)^m
       &=(-1)^{m-1}\frac{r_1(\varpi_K)^m}{\xi_m(z_0)}.
                                                       \label{rect:prime}
\end{align}
For every regular $\chi$ the compact induction of
\eqref{rect:Xlabel}--\eqref{rect:Xprime} is
\begin{equation}\label{rect:formulaX}
         X_m(\chi)=\mu_{F,\alpha,m}\odot_\Psi N_m(\chi).
\end{equation}
On $F^\times$ the character satisfies
\begin{equation}\label{rect:ground}
             \mu_{F,\alpha,m}(x)^{md}=\delta_{T/F}(x)^d .
\end{equation}
\end{theorem}

\begin{proof}
We denote the character by $\mu$. With the displayed
representatives of the Green orbits, \eqref{rect:Nlabel},
\eqref{rect:one} and \eqref{rect:Xlabel} give
\[
       \lambda_m^X(\chi)/\lambda_m^N(\chi)
          =\epsilon_T^{e-1+c+(m-1)c}=\epsilon_T^{e-1+mc}.
\]
This is $(\bar\mu\circ\Nr_{k_T/k_E})^d$ for the unit character
in \eqref{rect:res}, since $d$ is odd when $p$ is odd.
For the field actions the two finite representations need not
act on the same space. We take the ratio of the scalars in
\eqref{rect:operator} after removing the common $T_m(y)$. By
\eqref{rect:sign}, \eqref{rect:Nprime} and \eqref{rect:Xprime}
this gives the tame character
\begin{equation}\label{rect:ratio}
 R_m(y)=\frac{r_m^X(\chi;y)}{r_m^N(\chi;y)}
       =(-1)^{(m-1)v_K(y)}\frac{r_1(y)^m}{\xi_m(z_y)} .
\end{equation}
Here $v_E(z_y)=v_K(y)$ in integer valuations. In particular the
entire dependence on $\chi$ cancels at a field uniformizer as well
as on units. On units $\overline R_m$ is the restriction of the
quotient of the Green parameters, namely
$\epsilon_E^{m(e-1+mc)}$.

Lemma~\ref{descent:scalar} now gives the asserted character class,
with $\mu(z_y)^m=R_m(y)$ for all $y\in K^\times$.
Since $z_0$ has integer valuation one in $E$, the required $m$-th
root can be taken in $\C^\times$. By \eqref{rect:act} the compact types
and the simultaneous uniformizer actions coincide. This proves
\eqref{rect:formulaX}. Taking their central characters and using
\eqref{rect:Ncenter}, Lemma~\ref{rect:repeated} and
\eqref{rect:inddet} gives \eqref{rect:ground}.
\end{proof}

\Needspace{12\baselineskip}
\begin{lemma*}[Independence of the correction]
The correction in \eqref{rect:formulaX} is independent of the
uniformizer and the normalization of the field operators. It is
unchanged when $\rho$ is replaced by $\rho\lambda$ for
$\lambda\in\tx(E)$ and $X_1$ by $\lambda\odot_\Psi X_1$.
It gives a bijection on each fiber.
\end{lemma*}
\begin{proof}
Replacing
$T_1(y)$ by $\nu(y)T_1(y)$ for unramified $\nu$ replaces $T_m(y)$
by $\nu(y)^mT_m(y)$. Thus $r_1(y)$ is divided by $\nu(y)$ and
$\xi_m(z_y)$ is divided by $\nu(y)^m$ by \eqref{rect:Nprime}.
Their ratio in \eqref{rect:prime} is unchanged. The equality on all
$y$ in \eqref{rect:ratio} also proves independence of the choice
of $\varpi_K$.

Changing the origin from $\rho$ to $\rho\lambda$, for
$\lambda\in\tx(E)$, replaces the coordinate of the same inducing
parameter by $\chi/(\lambda\circ\Nr_{T/E})$. We transport the one-copy
type by the internal twist $\lambda\odot_\Psi X_1$.
Its scalar is $r_1(y)\lambda(z_y)$. By \eqref{rect:xi} the new
$\xi_m$ is $\xi_m\cdot(\lambda\circ\Nr_{T/E})$. The new factor on $z_y$
is $\lambda(z_y)^m$. Thus the correction is unchanged. This also
gives the transformation law to be checked when normalizing the
one-copy types independently for different extensions of $\alpha$.

On each fiber the inverse of \eqref{rect:formulaX} removes the
internal twist and uses the inverse in Theorem~\ref{descent:naive}.
In particular bijectivity requires no comparison of pair factors.
All the constructions commute with transport of the oriented data
when the one-copy choices do. The use of the field $T$ required
only that $T/E$ be unramified. No Galois hypothesis on $E/F$
has entered the calculation.
\end{proof}
\Needspace{38\baselineskip}
\subsection{How the remaining one-copy scalar enters}

Suppose $d>1$. For a full test parameter $Z$ on a distinct orbit,
put
\[
                A=\Sw_F(V_1^0\otimes Z^\vee).
\]
We call $Z$ a \emph{detector} for $V_1^0$ if $A/f$ is an
integer prime to $p$. Write $\mu_j$ for the group of $j$-th
roots of unity.

\begin{lemma*}[Normalization by a detector]
Fix the center and residue character in \eqref{rect:one} and
a compatible class of the uniformizer scalar modulo
$\mu_{p^\infty}$. The remaining choices form a torsor under $\mu_d$.
Suppose $Z$ is a detector with prescribed image $X_Z$ and that
the arithmetic and supercuspidal conductors agree. For
$n_F(\psi_F)=-1$ there is a unique choice giving equality of the
two $\varepsilon$-factors on this test if their ratio at $s=1/2$
for one such choice belongs to $\mu_d$, and none otherwise.
\end{lemma*}
\begin{proof}
After fixing the residue character and
center in \eqref{rect:one}, the one-copy uniformizer scalar is
specified up to $\mu_{ed}$, the group of $ed$-th roots of unity.
Here $e$ is prime to $p$. A prescription of its class in
$\C^\times/\mu_{p^\infty}$, compatible with the center, fixes the
prime-to-$p$ ambiguity. For example, the determinant of the
one-copy extended type modulo $p$-power roots specifies this class
after removing $\det T_1(\varpi_K)$ and extracting the power
given by the Heisenberg dimension. Raising to that power is
invertible in the quotient. The remaining choices form a torsor
under $\mu_d$. If two such choices differ by $u$ at $\varpi_K$,
the right-hand side of \eqref{rect:prime} changes by $u^m$.

For an initial choice $X_1^\circ$, write
\[
 Q_0=\frac{\varepsilon_F(1/2,X_1^\circ\times X_Z^\vee,\psi_F)}
              {\varepsilon_F(1/2,V_1^0\otimes Z^\vee,\psi_F)} .
\]
Changing the
prime value by $u\in\mu_d$ is twisting by the unramified character
of $F$ with value $z$ at a uniformizer, where $z^f=u$. The center
is unchanged since $z^{def}=1$. The tensor has no inertia
invariants. The factor changes by $z^A=u^{A/f}$, independently
of the choice of $z$. Thus the required $u$ is determined by
$u^{A/f}=Q_0^{-1}$. Equivalently, the correcting scalar is the
inverse of the unique $d$-th root of unity whose $(A/f)$-th
power is $Q_0$, when $Q_0\in\mu_d$.
This argument uses the residue degree $f$
even when $p$ divides $f$.
Since $d$ is a power of $p$, raising to $A/f$ permutes $\mu_d$.
This proves both assertions.
\end{proof}

Lemma~\ref{dis:detector} constructs the detector, and
Proposition~\ref{dis:simultaneous} obtains the required inclusion
of the factor ratio in $\mu_d$ from the two parts of the disjoint
comparison.

\begin{lemma*}[The null character]
If $K=E=F$ and the simple character is null, then
\[
          \bar\mu_{F,\alpha,m}=1,\qquad
          \mu_{F,\alpha,m}(\varpi_F)^m=(-1)^{m-1}.
\]
\end{lemma*}
\begin{proof}
There is no one-copy ambiguity. Algebraic induction is the ordinary
finite cuspidal construction, $c=0$ and $T_m=1$.
Substitution of $r_1=\rho$ and $\xi_m=\rho\circ\Nr_{T/F}$ in
\eqref{rect:res}--\eqref{rect:prime} gives the stated formulas.
This is the permutation sign of unramified induction. In particular
it remains present in even multiplicity in residue characteristic
two, although the quadratic character in \eqref{rect:res} is trivial.
\end{proof}
\clearpage
\part{Comparison of local factors}

\section{The comparison on distinct wild orbits}\label{dis:sec}

We prove the local factor identity for pairs on distinct wild
orbits. The calculation on full parameters determines the scalars
in \eqref{rect:one}. A comparison with parabolic products then
gives the identity at all multiplicities.

Two irreducible parameters $V,W$ are called disjoint here if no
constituent of $V|_{P_F}$ occurs in $W|_{P_F}$. Then
$(V\otimes W^\vee)^{P_F}=0$. For the representations of the assigned
classes there is no common unramified twist orbit either. Thus both
Euler factors in the functional equation are one. By
Corollary~\ref{descent:base} and \eqref{swan:law} the Artin and
Rankin--Selberg conductors already agree. It remains to compare the
central values, including the sign.

With the \emph{second} variable dualized write
\[
 \begin{split}
 \Gamma_F(X,Y)&=\varepsilon_F(1/2,X\times Y^\vee,\psi_F),\\
 \Gamma_F^{\rm W}(V,W)&=\varepsilon_F(1/2,V\otimes W^\vee,\psi_F).
 \end{split}
\]
For products of supercuspidals we use multiplicativity.
We normalize $n_F(\psi_F)=-1$ and use trace pullbacks. This normalization
persists under tame extension. Put $A(V,W)=\Sw_F(V\otimes W^\vee)$.
It is the exponent $a_F(V\otimes W^\vee)-\dim V\dim W$ on a
disjoint pair.

\begin{theorem}\label{dis:main}
Assume \textup{PP1--PP3}. There is a simultaneous choice of the
one-copy scalars in \eqref{rect:one} for which the family
$\mathcal B$ of \eqref{rect:formulaX} satisfies
\begin{equation}\label{dis:goal}
 \Gamma_F(\mathcal B(V),\mathcal B(W))=\Gamma_F^{\rm W}(V,W)
\end{equation}
on every disjoint pair of ranks below $p^{k+1}$.
The same assertion holds for every nontrivial additive character
and at every $s$.
\end{theorem}

The proof is completed at the end of this section. It uses the class
correspondence of Theorem~\ref{descent:min} and
Corollary~\ref{descent:base}, the identification
$\vartheta(C_H(V))=\Theta_H[V]$ of Theorem~\ref{supply:all} for
supplied parameters $V$ of wild multiplicity one over tame extensions
$H/F$, and the results of \S\S\ref{vp:sec} and \ref{com:sec}. It also
uses Proposition~\ref{dis:row} below, whose proof in odd residue
characteristic occupies \S\S\ref{odd:sec} and \ref{gr:sec}.

We begin with full parameters of finite image. Any irreducible parameter
becomes of finite image after an unramified twist, since a power of
Frobenius centralizes the inertia image, hence acts by a scalar.
The twists will be removed using the equal conductor exponents.
For finite-image parameters the correctly centered supercuspidals
are unitary, since they are compactly induced from groups compact
modulo the center with unitary central character. We may therefore
work with phases at the center. Throughout the comparison the
two ground ranks satisfy $1\le n_i<p^{k+1}$ separately. In every
application of PP3 the two ranks are $p^a,p^b$ with
$0\le a,b\le k$, possibly $a=b=k$.

\subsection{The part of the scalar of order prime to \texorpdfstring{$p$}{p}}

Let $V_i=\Ind_{E_i/F}\rho_i$ be full, $i=1,2$, where $E_i$ is the
stabilizer field and $d_i=\dim\rho_i$. Write
\[
 K_i=F[\beta_i],\quad n_i=[K_i:F],\quad
 e_i=e(E_i/F),\quad f_i=f(E_i/F)=f(K_i/F).
\]
As in \S\ref{sec:rectifier}, $K_i$ realizes the assigned class and
$E_i$ is its oriented tame part. Put
$\mathscr U=\{z\in\C:|z|=1\}$ and
$\mathscr C=\mathscr U/\mu_{p^\infty}$, where $\mu_{p^\infty}$
is the group of roots of unity of $p$-power order. Write $[z]$ for
the image of a phase in $\mathscr C$. Raising to a power of $p$
is an automorphism of $\mathscr C$. For an extended type
$\Lambda_i$ on one copy put
\[
         a_i(y)=[\det\Lambda_i(y)]^{1/\dim\Lambda_i},
                                           \qquad y\in K_i^\times .
\]

\begin{lemma*}[The phase of a field multiplier]
The character $a_i$ is trivial on principal units and restricts
on residue lifts to the class of the one-copy Green parameter.
For $y\in K_i^\times$ one has
\begin{equation}\label{dis:norm}
 a_i(y)=a_i|_{E_i^\times}(\Nr_{K_i/E_i}y)^{1/d_i}.
\end{equation}
\end{lemma*}
\begin{proof}
The assertions on units follow from the pro-$p$ property of
principal units and the determinant normalization on residue lifts.
In a valuation basis the initial determinant of multiplication
by $y$ is the determinant of multiplication by its initial form.
The graded extension is generated by the symbol of a uniformizer
whose $d_i$-th power belongs to the base graded field. It is purely
inseparable, so this determinant is the $d_i$-th power of the symbol.
Thus $\Nr_{K_i/E_i}(y)/y^{d_i}\in U_{K_i}^1$. The argument does not
require $K_i/E_i$ to be separable.
\end{proof}

\begin{lemma}[Oriented tame character]\label{dis:orientation}
Let $p$ be odd. The graded calculation on a single oriented field
line in \S\ref{gr:sec} gives a character $\theta_i^*$ of
$E_i^\times$, of order dividing four, with the following properties.
\begin{enumerate}
\item Its restriction to $F^\times$ is $\delta_{E_i/F}$, and its
residue character is $\epsilon_{E_i}^{e_i-1+c_i}$, where $c_i$ is the
one-copy dimension in \S\ref{sec:rectifier}.
\item It is fixed independently of the other member of a pair. It is
invariant under changes of the realization respecting the
orientation, and compatible with transport.
\item On a totally wild line, where $E_i=F$, it is trivial.
\end{enumerate}
For $p=2$ we put $\theta_i^*=1$ in $\mathscr C$.
\end{lemma}
\begin{proof}
For odd $p$ we use $\theta_i^*=\Theta_{E_i}$ of \eqref{gr:char} and
\eqref{gr:prime}. The construction and Lemma~\ref{gr:restrict}
use only the single-line filtration, its commutator, and the
trace identity of Lemma~\ref{gr:trace}. For $p=2$ the convention
is the trivial character in the indicated quotient.
\end{proof}

The finite identity satisfied by $\theta_i^*$, which also constrains
its value at a uniformizer, is \eqref{dis:graded} in
Proposition~\ref{dis:row} below.

\begin{lemma*}[The centered type]
There is a centered type $X_i^0$ with
\begin{equation}\label{dis:reference}
 a_i(y)=[\theta_i^*(\Nr_{K_i/E_i}y)]\,
         [(\det\rho_i)(\Nr_{K_i/E_i}y)]^{1/d_i}.
\end{equation}
The ambiguity is an unramified character of $K_i^\times$
of order dividing $d_i$.
\end{lemma*}
\begin{proof}
Start with any type in \eqref{rect:one}.
On $E_i^\times$ the desired ratio to its determinant character is
trivial on $F^\times U_{E_i}^1$ by \eqref{rect:inddet}. At two the
permutation determinant disappears in $\mathscr C$. The quotient
$E_i^\times/F^\times U_{E_i}^1$ has order
$e_i(q_F^{f_i}-1)/(q_F-1)$, prime to $p$. Thus the ratio lifts
uniquely to a character of order prime to $p$. We take its $d_i$-th
root in this character group, compose with $\Nr_{K_i/E_i}$ and
modify the extended type by this character. Equation
\eqref{dis:norm} gives \eqref{dis:reference} on the whole field.
It prescribes exactly the residue character in \eqref{rect:one}.
Any two choices now differ by an unramified character of $K_i$
with value in $\mu_{d_i}$ on a uniformizer. Indeed the center kills the
$e_i d_i$-th power and the ratio has $p$-power order.
\end{proof}

We fix such a type, taking the supplied one for $E_i=F$.

For the complementary comparison we fix compatible full
multiplications $\beta_i$ at the
first separation of the two lines. In what follows one can adjust
the second presentation while holding the first fixed. Set
\[
 \begin{gathered}
 P_i(X)=\Nr_{K_i/F}(X-\beta_i),\qquad
 t_1=P_2(\beta_1),\quad t_2=P_1(\beta_2),\\
 y_1=t_1^{-1},\qquad y_2=((-1)^{n_1}t_2)^{-1}.
 \end{gathered}
\]
Over a field factor $M$ of $E_1\otimes_F E_2$, put
$L_{i,M}=K_i\otimes_{E_i}M$, using the indicated embedding of $E_i$.
This is a field, since $K_i/E_i$ is totally ramified of $p$-power
degree and the index $e(M/E_i)$ is prime to $p$. One can check the
degree on the distinct values of the first $d_i$ powers of a
uniformizer of $K_i$. Define
\begin{equation}\label{dis:resultant}
 Y_M=\Nr_{(L_{1,M}\otimes_M L_{2,M})/M}
              (\beta_1\otimes 1-1\otimes\beta_2)^{-1}.
\end{equation}
The norm means the determinant in a finite free algebra. It is
nonzero by separation.

\begin{lemma*}[The two ordered norms]
With the chosen order of subtraction,
\begin{equation}\label{dis:ordered}
        \Nr_{K_i/E_i} y_i=\prod_M\Nr_{M/E_i}Y_M
                                    \qquad(i=1,2).
\end{equation}
\end{lemma*}
\begin{proof}
We compute the determinant of the same difference on
$K_1\otimes_F K_2$ over $E_i$ in two ways. First take its
determinant over $K_i$, obtaining $t_1$ or $(-1)^{n_1}t_2$,
then take the norm to $E_i$. Alternatively decompose by $M$
first. This proof includes repeated roots of the defining polynomials.
\end{proof}

For odd $p$, write $\bar\psi_M$ for the residual additive character
of the trace pullback, and set
\[
 \mathcal G_M(x)=
 \begin{cases}
  1,&v_M(x)\text{ odd},\\
  \displaystyle\epsilon_M(\operatorname{ac}_M x)\,
   q_M^{-1/2}\sum_{z\in k_M}\bar\psi_M(z^2/2),&v_M(x)\text{ even}.
 \end{cases}
\]
Here $\operatorname{ac}_M x$ is the residue of the unit part for
any uniformizer. In the second case its square class is independent
of this choice.

For odd $p$ the two lines contribute a phase that depends on
the flags in powers coordinates. The \emph{powers flag} consists of
the successive spans of an ordered powers basis. Its upper group
acts trivially on the successive quotients. The corresponding
character applies $\psi_F$ to the sum of the first superdiagonal
entries. Let $I_i$ be the individual upper Lagrangian in the symplectic
quotient $J_i^1/H_i^1$ of the full line, and let $w_i$ be the phase of
the matrix coefficient of a determinant-one Weil implementer for
conjugation by $y_i$ at the unit vector fixed by the centered
displacements of $I_i$. At each change of flag, reduce the joint
upper Lagrangian by the two individual upper spaces. This leaves a
Lagrangian $L$ in an opposite pair of rectangular spaces $X\oplus Z$.
Write the pairing given by the commutator additively over
$\mathbf F_p$, with the character $\mathbf e(t)=\exp(2\pi i t/p)$.
The transition contributes the phase of
$\sum_{(x,z)\in L}\mathbf e(\langle x,z\rangle/2)$.
We consider the class in $\mathscr C$ of $w_1/w_2$ times the product of
these phases for the forward transitions, divided by their product
for the reverse transitions. The terminal translations are already
included in the $w_i$. By Theorem~\ref{odd:det} below, this class has
a representative $\Omega_F$ which is a fourth root of unity. The
representative is unique, since $\mu_4\cap\mu_{p^\infty}=\{1\}$. We
call $\Omega_F$ the \emph{homogeneous phase} of the pair.

\begin{proposition}[The two finite rows at positive separation]
\label{dis:row}
Let $X_1,X_2$ be the unitary supercuspidals of the two distinct
full classes with aligned powers flags. The second variable is
dualized, and the residue degrees are arbitrary.
\begin{enumerate}
\item Let $p$ be odd. For the split sections the evaluated row is
\begin{equation}\label{dis:oddrow}
        [\Gamma_F(X_1,X_2)]=[\Omega_F]\,a_1(y_1)/a_2(y_2).
\end{equation}
The graded Gauss calculation gives
\begin{equation}\label{dis:graded}
 \Omega_F\,
 \frac{\theta_1^*(\Nr_{K_1/E_1}y_1)}
      {\theta_2^*(\Nr_{K_2/E_2}y_2)}
   =\prod_M\bigl(\lambda_{M/F}(\psi_F)
                          \mathcal G_M(Y_M)\bigr)^{d_1d_2}.
\end{equation}
The same calculation applies to the pure lines over each $M$, with
the two interior multiplications and the component resultant in
\eqref{dis:resultant}. In that case the finite row phase is
$\mathcal G_M(Y_M)^{d_1d_2}$.
\item Let $p=2$. The determinant calculation for the same split
coefficient gives, in $\mathscr C$,
\[
       [\Gamma_F(X_1,X_2)]=a_1(y_1)/a_2(y_2).
\]
The same identity holds on the two interior lines over $M$, with the
corresponding ordered resultants.
\end{enumerate}
The determinant characters here are those of the types being tested.
For the component calculations the transferred strict characters on
$L_{i,M}$ are the interior lifts specified by the two embeddings.
\end{proposition}
\begin{proof}
Corollary~\ref{slots:dyadic} proves (ii) directly on the initial
coefficient spaces. Part (i) follows from Proposition~\ref{odd:row} and
Theorem~\ref{odd:det}, followed by Proposition~\ref{gr:comparison}
to the determinant there. Proposition~\ref{odd:pure} gives the
specialization on an interior pure pair. These are calculations
on the displayed types and ordered resultants, made before any
normalization of a correspondence on the two classes.
\end{proof}

Proposition~\ref{dis:row} consists of finite coefficient and graded
identities. No Weil pair occurs on either side. The appearance of the
oriented character in \eqref{dis:graded} matters even when both
centers have been prescribed. For instance,
at an even ramification index the ground uniformizer only tests
an even power of a value on the tame field. Equation
\eqref{dis:graded} must hold before taking that power.

\begin{proposition}\label{dis:complement}
For two disjoint full parameters,
$Q_{12}=\Gamma_F(X_1^0,X_2^0)/\Gamma_F^{\rm W}(V_1,V_2)$
belongs to $\mu_{p^\infty}$. This holds also after changing the
chosen uniformizer scalars by $p$-power roots while preserving
the centers.
\end{proposition}
\begin{proof}
We apply Proposition~\ref{ar:mackey} with $T_i=E_i$.
The two components on $M$ are totally wild with distinct wild
restrictions. Indeed $P_M=P_F$ for these tame fields,
and the restrictions belong to the two different ground
orbits. Their ranks $d_1,d_2$ are separately supplied powers
of $p$. They can be equal. By the class identification and
Corollary~\ref{descent:base}, their supplied images have the
assigned interior classes. Their centers are
$(\det\rho_i)\circ\Nr_{M/E_i}$ by PP2. Consequently
\eqref{dis:norm} on these pure lines determines the two entire
determinant characters in $\mathscr C$. On the ordered arguments
their quotient is
\[
 \frac{[(\det\rho_1)(\Nr_{M/E_1}Y_M)]^{1/d_1}}
      {[(\det\rho_2)(\Nr_{M/E_2}Y_M)]^{1/d_2}} .
\]
By PP3 over $M$, including its equal-rank assertion, and the
interior calculations in Proposition~\ref{dis:row}, the arithmetic pair on $M$
has this value in $\mathscr C$ times
$[\mathcal G_M(Y_M)^{d_1d_2}]$ for odd $p$, and just this value
for $p=2$. Multiplying, the determinant terms match those of
\eqref{dis:reference} by \eqref{dis:ordered}. For odd $p$ the
remaining factors, including the induction constants, agree by
\eqref{dis:graded}. At two the induction constants have trivial
image in $\mathscr C$, since the permutation representation is
self-dual and duality makes the square of its central constant a
sign. This proves the proposition.
\end{proof}

\subsection{A common extension and actual occurrence}

\begin{lemma*}[A common tame extension]
For any finite list of full parameters there exists a common tame
extension $B=F_v[w]$, $w^b=\varpi_F$, where $F_v/F$ is unramified of degree
$v$, and $l=vb$ is prime to $p$, such that
every factor $M$ of every $E_i\otimes_F B$ is unramified over $B$
of $p$-power degree. The restriction of $V_i$ to $W_B$ is a sum
of full irreducibles $V_{i,M}$ of degrees $d_i[M:B]\le n_i$.
\end{lemma*}
\begin{proof}
We take $b$ to be a common multiple of
the $e_i$ prime to $p$. Over the maximal unramified subfield of $E_i$
one can choose a uniformizer with $e_i$-th power a residue lift
times $\varpi_F$, by extracting the principal-unit root. Thus
a sufficiently large unramified extension $F_u$ makes $F_u[w]$
contain all conjugates of the $E_i$. We take $v$ to be the prime-to-$p$
part of $u$. Then $F_u[w]/B$ is unramified of $p$-power degree,
as required. We will use $B$ itself, which need not be Galois.

By the last assertion of Lemma~\ref{ar:split}, or directly by
the stabilizer calculation in its proof,
\[
      V_i|_{W_B}=\bigoplus_{M\mid E_i\otimes_F B} V_{i,M},
           \qquad \dim V_{i,M}=d_i[M:B]\le n_i .
\]
Each summand is irreducible and full, since the stabilizer of its
chosen wild constituent is
$W_B\cap gW_{E_i}g^{-1}=W_M$. In particular its rank is a
supplied power of $p$ whenever $n_i<p^{k+1}$.
\end{proof}

Write $X_{i,B}$ for
the normalized parabolic product of the $C_B(V_{i,M})$. These
constituents are unitary and have different wild orbits for
different factors of the same $E_i\otimes_F B$. By the class
hypothesis their endo-classes are distinct. We only need the
product and its Whittaker functional.

\begin{lemma}\label{dis:occurrence}
Let $\theta_i^{(l)}$ be the transfer of the simple character of
$K_i$ to $K_i\otimes_F B$, viewed over $F$ with a residue basis
of $F_v$ at each weight $j/b$, $0\le j<b$. The restriction of
$\theta_i^{(l)}$ to the $B$-linear subgroup of its domain occurs
in $X_{i,B}$.
\end{lemma}
\begin{proof}
We suppress the subscript $i$. On $K\otimes_F B$ the repeated
valuation is the minimum in the indicated weighted basis. There
is an isometry
\begin{equation}\label{dis:isometry}
           K\otimes_F B\simeq
             \prod_{M\mid E\otimes_F B}L_M,\qquad
              L_M=K\otimes_E M ,
\end{equation}
where the right side uses the minimum of the field valuations
extending $\nu_F$. To prove it first replace $K$ by $E$. Split
the maximal unramified subfield by its integral residue idempotents.
On each factor divide the chosen $E$-uniformizer by $w^{b/e}$,
where $e=e(E/F)$. The quotient is a unit satisfying $Z^e-u$
with $u$ a residue lift. Its distinct residual factors are
coprime, so reduction in the powers basis gives the product of
the residue bases, with integral change of basis in both directions.
The divided powers have shift zero. Undoing the division gives
precisely the claimed weights, since the residue basis times the
powers of the $E$-uniformizer is a valuation basis of $E/F$.
Finally the first $d$ powers of a $K$-uniformizer have distinct
values modulo the value group of $M$, as $p\nmid e(M/E)$.
This proves \eqref{dis:isometry}. The assertion concerns the
filtered spaces. An integral tensor product of the two original
rings of integers need not already be a product of valuation rings.

We take the initial cut smaller than twice the least positive
shift in the repeated chain and in the finitely many field
chains in \eqref{dis:isometry}, and below every positive
critical depth. At the first lattice test both positive
cut conditions then select precisely the positive shifts.
All later critical tests are unchanged. Thus the strict group
here is the full $H^1$ of the repeated stratum and the weak
group is its $J^1$. In particular one can apply the interior
restriction theorem at level one.

The factor projections preserve the chain and are $K$-linear.
By direct-sum transfer the strict character is the product on the
diagonal and trivial on the two triangular parts. On a factor
$L_M$ the chain, after deleting repetitions, is the ideal chain
by \eqref{dis:isometry}. It is $K$-pure, the element $\beta$
commutes with $B$, $B[\beta]=L_M$, and $L_M^\times$ normalizes
the order. We apply \cite[(2.3.1)--(2.3.2)]{Effective} on this
factor, with coefficient field $B$ and multiplication by
the image of $\beta$. It identifies $H^1$ and $J^1$ over $B$
with the intersections with the $B$-linear group, and gives
the interior simple character for $\psi_F\circ\operatorname{Tr}_{B/F}$. In the
null case this is just restriction of the trivial character.
By \cite[(2.3.4)--(2.3.5)]{Effective} the resulting classes
run once through the lifts of the ground class. The indexing
is by the specified tensor projections in \eqref{dis:isometry},
so this assertion uses no transitivity of a Galois group of $B/F$.

These are precisely the classes of the $C_B(V_M)$ by
Corollary~\ref{descent:base} and the supplied full class
identification. Each has the full degree of its summand.
Conjugacy for a common realization on its field-ideal chain
therefore supplies the specified character in that summand.
This use of the classes distinguishes factors even if their
underlying fields are abstractly isomorphic.

Let $P_0$ be the parabolic for the ordered factors and $H$ the
strict group intersected with the $B$-linear group. Triangular
factorization respects this intersection, by uniqueness of block
elimination. If $v_0$ is a tensor of the diagonal character vectors
and $\theta$ the restricted character, prescribe a section on
$P_0 H$ by
\[
       s(ph)=\delta_{P_0}(p)^{1/2}\pi_{\rm diag}(p)
                         \theta(h)v_0 ,
\]
zero off this set, where $\pi_{\rm diag}$ is the inducing
representation inflated to $P_0$. The two prescriptions agree on
$P_0\cap H$ by the diagonal and triangular assertions, and the
modulus is one there. This nonzero section proves occurrence.

Consequently the prescribed upper products are available without
a restriction operation on the general linear group in degree $n_i$.
By PP3, including the case of equal ranks, comparison holds for
the upper pair. The trace character has conductor
one over $B$, and the shifted conductor there is $b A(V_1,V_2)$
by tame scaling of positive ramification breaks. The upper center
on any ground scalar is the $l$-th power of the ground center, by
PP2 and restriction of determinants.
\end{proof}

\subsection{The two rectangles and the initial character space}

The next three lemmas identify the support and the initial
character space over $F$ and over the extension $B$ of
Lemma~\ref{dis:occurrence}. We fix a disjoint full pair
$V_1,V_2$ with the unitary types above. Write $A=A(V_1,V_2)$.
In a common subdivision of the filtrations the separation depth
is $2h$, with $h\in\mathbf Z_{>0}$. We use this scale for shifts,
offsets and critical depths in the three lemmas unless we specify
a valuation. Let $A_r$ be the terminal multiplication on the powers
space $\mathcal X_r$ of $K_r$, $r=1,2$. On
$\operatorname{Hom}_F(\mathcal X_1,\mathcal X_2)$ put
\[
         \mathcal L Z=A_2Z-ZA_1.
\]
For $i\in\mathbf Z$ let $D_i$ be the lattice of maps of shift
at least $i$ in this rectangle and $D'_i$ its counterpart in
$\operatorname{Hom}_F(\mathcal X_2,\mathcal X_1)$. We use trace-dual measures.
The ordinary trace polar of $D_i$ is $D'_{1-i}$.
Superscript $\circ$ denotes polarity
for the pairing
\[
      (Z,W)\longmapsto\psi_F(\operatorname{tr}((\mathcal L Z)W)).
\]

\begin{lemma}[Split support at the meeting]\label{dis:support}
At separation $2h$ the following assertions hold.
\begin{enumerate}
\item With the first realization fixed, one can align the second
at the strict half groups with coprime terminal relations over
the graded predecessor. The translations $t_1=P_2(\beta_1)$ and
$t_2=P_1(\beta_2)$ commute with the strict character projectors and
satisfy
\[
 v_F(\det\mathcal L)=v_F(\operatorname{Res}(P_1,P_2))
  =v_F(\Nr_{K_r/F}t_r)=-A\qquad(r=1,2).
\]
\item The weak and opposite strict rectangles are
\[
  \mathfrak j_{21}=\sum_{i\ge h}(D_i\cap (D'_{i+1})^\circ),
 \qquad
  \mathfrak h_{12}=\sum_{i>h}(D'_i\cap D_i^\circ).
\]
The formulas persist on interchanging directions and on passing
to $B$-linear maps. For the section of \eqref{vp:support} with
nonzero strict eigenvectors, the weak rectangle contributes
$\operatorname{vol}(\mathfrak j_{21})\operatorname{vol}(\mathfrak h_{12})$
to the squared norm ratio. At relative parameter zero the raw
operators over $F$ and $B$ are regular with total squared norm
ratios $q_F^{-A}$ and $q_B^{-bA}$, respectively.
\item Twisting the first extended type by any character $\xi$ of
$K_1^\times/U_{K_1}^1$, trivial on $J_1^1$, gives
\[
              \Gamma_F^{\rm new}/\Gamma_F^{\rm old}=\xi(t_1^{-1}).
\]
\item On $c\in\{1,l\}$ copies of $K_r$ ($r=1,2$), take the strict
and weak groups $H\subset J$ at a positive cut below all positive
critical depths and twice the least positive shift. For the strict
character $\theta$ and $G=\operatorname{Aut}_F(K_r^c)$,
\[
 I_G(\theta)=\{g\in G:\theta^g=\theta\text{ on }H\cap gHg^{-1}\}
       =J\GL_c(K_r)J.
\]
For the block upper unipotent $U$ of the powers flag (block size $c$)
and its first-superdiagonal trace character $\psi_U$,
\[
 \theta|_{U\cap H}=\psi_U|_{U\cap H},\qquad
 (U\cap J)/(U\cap H)\simeq
 (\mathfrak u\cap\mathfrak j)/(\mathfrak u\cap\mathfrak h),
\]
where $\mathfrak u=U-1$, $\mathfrak j=J-1$, $\mathfrak h=H-1$.
The alternating pairing on $J/H$ is nondegenerate and satisfies
\[
 \langle xH,yH\rangle_\theta
  =\theta(xyx^{-1}y^{-1})
  =\psi_F\bigl(\operatorname{tr}_F(D[u,v])\bigr)
\]
for $x=1+u,y=1+v\in J$ and $D=\beta_r I_c$.
The character identity, quotient and pairing restrict to the
$B$-linear groups when $c=l$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), Proposition~\ref{align:start} gives the alignment and
Lemma~\ref{align:coprime} gives the coprime relations at the
first separation. Conversely, Lemma~\ref{vp:distance} identifies
a cut with coprime relations as the separation. The translations are
\eqref{vp:trans}. Their action on the projectors follows from
Lemma~\ref{vp:weak}. The determinant of $\mathcal L$ is the
resultant up to sign by triangularization. The norms of the two
translations give the same resultant up to sign, with valuation
as in \eqref{vp:product}. Replacing the terminal companions by
the actual multiplications preserves the leading form of the
resultant because the graded relations are coprime. The critical
estimate and corestriction apply entrywise to shifted copies of
the predecessor. In a rectangular entry the difference of the
offsets shifts both
degree bounds by the same amount in \eqref{align:crit} and
\eqref{align:projection}.

For (ii), first note that for source and target basis vectors of
weights $a,a'$ and a ground uniformizer of shift $D$, the matrix
entry of $D_i$ has ideal exponent $\lceil(i+a-a')/D\rceil$.
Its dual exponent is one minus this integer, giving $D'_{1-i}$.
Lemma~\ref{vp:polar} gives the lattice sums, including
the assertion on the coefficient centralizer. Take the section supported modulo the parabolic
on the strict rectangle, constant there with value the tensor of
the two strict eigenvectors. The graph calculation \eqref{vp:support}
gives the stated contribution to the squared norm of the image
divided by that of the source. Corollary~\ref{vp:analytic} and \eqref{vp:norm} give
regularity and the total ground norm. For the products over $B$,
the adjacent exchanges of Step~5 in the proof of
Proposition~\ref{dis:slots} give the same assertions with excess
$bA$. That step uses only the individual local coefficient
identities, adjointness and multiplicativity.

No condition on $\xi|_{F^\times}$ is needed in (iii). This is
Proposition~\ref{vp:translation}. Only the forward translation
changes, since the reverse evaluation uses the unchanged weak
action in the first variable and the sign uses the second center.

In (iv) we write $\theta^g(u)=\theta(g^{-1}ug)$ and apply
$\psi_F$ to the sum of the traces of the first superdiagonal
blocks to define $\psi_U$. The small-cut identification in the proof of
Lemma~\ref{dis:occurrence} gives $H=H^1$, $J=J^1$. Intertwining,
normalization and nondegeneracy follow respectively from
\cite[(3.3.2) and its remark at $m=0$, (3.3.17), (3.4.1) at
$m=1$]{BK}, with
\cite[Th.~2.23, Props.~2.24 and 2.31]{SS4} for shifted sequences.
The calculation following Lemma~\ref{vp:polar} gives the lattice
quotient and trace pairing. To compare the two characters on
$U\cap H$, block elimination in the copy indices preserves strict
upper triangularity in the powers index. Both characters are
trivial on a single off-diagonal copy shear. On a diagonal copy
they agree by Lemma~\ref{com:row}. On $B$-linear maps the copy
trace is the field trace. The pairing restricts nondegenerately
because the averaging projection onto the coefficient centralizer
is self-adjoint, as detailed in the next proof.
\end{proof}

\begin{lemma}\label{dis:polar}
The reverse rectangle exhausts the support of the split calculation
both over $F$ and over $B$. Its two volume products are $q_F^{-A}$
and $q_B^{-b A}$, respectively, with $A=A(V_1,V_2)$.
\end{lemma}
\begin{proof}
For a nonzero map $Z$ one has
\[
                   \deg(\mathcal L Z)\le\deg Z-2h .
\]
Indeed otherwise its initial map is linear over the graded
predecessor field by the critical estimate, since the predecessor
has critical depth greater than $2h$. We lift that initial map in the
centralizer of the predecessor. Corestricting in degree
$\deg Z-2h$ removes the commutator with the predecessor and the
error in the lift contributes zero against the perturbation.
The initial map would thus intertwine the two coprime graded
companions, which is impossible. For a scalar predecessor take
the grade directly. The same argument applies to the opposite
rectangle and to each slot of the repeated space.

In particular $\mathcal L$ is invertible. On opposite sides the
analogous operators are adjoint up to sign. Taking polars of
the first sum in Lemma~\ref{dis:support}(ii) gives
\[
        \mathfrak j_{21}^{\circ}
           =\bigcap_{i\ge h}(D_i^\circ+D'_{i+1})
           =\mathfrak h_{12}.
\]
To verify the second equality, the degree inequality on the
opposite side puts $D_h^\circ$ in $D'_{h+1}$. Starting with a
member of the intersection, suppose the current remainder is
in $D'_i$ for $i>h$. Its membership in $D_i^\circ+D'_{i+1}$
allows subtraction of a member of $D'_i\cap D_i^\circ$ leaving
a remainder in $D'_{i+1}$. Each subtracted term belongs to the
entire intersection by the ordering of the lattices. The
procedure terminates when $D'_i\subset D_i^\circ$. This proves
both inclusions. The volume product is $|\det\mathcal L|_F^{-1}$.
Up to sign the determinant is the resultant, as one sees by
triangularizing over an algebraic closure. This gives $q_F^{-A}$.

For the coefficient field $B$ the group generated by conjugation
by the residue lifts of $F_v$ and by $w$ has order prime to $p$
since $w^b$ is a ground scalar. Its fixed maps are precisely the
$B$-linear maps. The averaging projection is integral and
self-adjoint for the trace pairings on opposite rectangles.
On the fixed part the trace is matrix trace over $B$ followed
by $\operatorname{Tr}_{B/F}$. To check the offsets directly,
expand a $B$-linear map as $\sum_{i<b}w^i Z_i$ with the
$Z_i$ matrices over $F_v$. On the copy $w^j$ the $i$-th term
lands on $w^{i+j\bmod b}$ with factor
$\varpi_F^{\lfloor(i+j)/b\rfloor}$. The map and its commutator
both acquire the shift $i/b$ in ground units. Against the opposite
expansion with $w^{-i}$ the relative trace pairs equal indices
with multiplier $b$, a unit, and unequal indices with zero.
Thus the polar identity restricts to the coefficient centralizer.
There the resultant has integer valuation $-bA$. To identify
these volume products with the total norms, the independent
conductor calculation gives excess $A$ on the ground pair.
For the product over $B$, PP3 and multiplicativity give excess
$bA$ by tame scaling. The norm identity \eqref{vp:norm}
applies also to this product by the reduced block exchange
described in the proof of Proposition~\ref{dis:slots} below.
That exchange uses only the raw local coefficient identity
and adjointness. Hence no positive squared norm can remain
outside the prescribed rectangles.
\end{proof}

\begin{lemma}\label{dis:line}
The initial strict character space in each of $X_i^0$ and $X_{i,B}$
is a single Heisenberg representation of the corresponding $J$.
In it the prescribed character of the upper intersection has
a one-dimensional eigenspace.
\end{lemma}
\begin{proof}
Occurrence was proved in Lemma~\ref{dis:occurrence}. The commutator
pairing on $J/H$ is nondegenerate also on the coefficient fixed
part by self-adjoint averaging. An upper unipotent $g$ over $B$
intertwining the strict character intertwines the repeated one
over $F$. Indeed on the intersection the ratio of characters is
invariant by the coefficient action. A nontrivial invariant
character of a pro-$p$ group under a finite action of order prime
to $p$ cannot be trivial on the fixed subgroup. To see this, pass
to its finite cyclic image. Fixed points lift through the kernel
by coprime action. For finite $p$-groups reduce successively by
characteristic central elementary abelian subgroups and average
the additive cocycle at each step. The pro-$p$ assertion follows
by compactness.

By intertwining, $g=j_1u j_2$ on the repeated space, with $j_i$
in the weak group and $u$ invertible and $K_i$-linear. The first
vectors in the coefficient copies are a split $K_i$-basis with
the indicated offsets. They are fixed by $g$, since $g$ fixes
the first powers vector and is $B$-linear. If $u$ had negative
least shift, its initial map would kill every one of these graded
generators, as $j_1,j_2$ act trivially on the graded space.
It cannot have positive least shift either. In shift zero the
same calculation makes its initial map the identity. Hence
$u-1$ is a positive centralizer map, whence $g$ belongs to the
weak group and is fixed by the coefficient action. The argument
over $F$ uses one copy.

In every Heisenberg copy the upper eigencharacter occurs by
isotropy and the perfect pairing. Its space injects into the
Whittaker coinvariants. In fact the upper matrix coefficient of
a nonzero eigenvector against itself is supported on the compact
weak intersection by the intertwining just proved. Its twisted
integral over any sufficiently large compact open subgroup
therefore equals a positive multiple of the squared norm. A sum
of twisted translation differences would have zero such integral
for every sufficiently large subgroup. Whittaker multiplicity one
now gives both assertions.
\end{proof}

\subsection{The finite sums for the weighted comparison}

We write $z\doteq z'$ for equality of phases modulo the subgroup
$\mu_{p'}$ of roots of unity of order prime to $p$. Thus this
quotient retains the $p$-part, in contrast to $\mathscr C$.
Put $\operatorname{ph} z=z/|z|$ for $z\ne0$. For each initial space
in Lemma~\ref{dis:line}, we call the one-dimensional eigenspace
for $\psi_U$ on $U\cap J$ the \emph{marked line} and a chosen
unit vector $e_0$ on it the \emph{marked vector}. For a field
translation $u$ normalizing the initial
data write
\[
          F_{u,F}(j)=\langle X_i^0(ju)e_0,e_0\rangle
                  \qquad (j\in J),
\]
linear in the first variable. We write $F_{u,B}$ for the analogous
coefficient of the product, with $u$ acting by scalar extension.
Let $\Lambda$ denote the image of the upper intersection in $J/H$.
Its dimension is half that of $J/H$ by Lemma~\ref{dis:line}.
Writing $q=q_F$, put
$d_u=\dim_{k_F}\Lambda/(\Lambda\cap{}^u\Lambda)$ on the ground
space.

\begin{lemma*}[The modulus of a marked coefficient]
Every nonzero $F_{u,F}(j)$ has modulus $q^{-d_u/2}$.
\end{lemma*}
\begin{proof}
The trace of the product of the projectors onto the two eigenlines
is the reciprocal of $[\Lambda:\Lambda\cap{}^u\Lambda]$ if the
characters agree on the intersection and zero otherwise. This
follows by averaging the characters and using vanishing of the
Heisenberg trace outside the center.
\end{proof}

In the repeated space the copies are indexed by
$\alpha=(j,d)$, $0\le j<b$, $1\le d\le v$, with weight $j/b$
in ground units. We write $(\alpha,\alpha')$ for the matrix slot
from $\alpha'$ to $\alpha$ in the convention of \S\ref{vp:sec},
and $(\alpha',\alpha)$ for its opposite. The powers flag groups
all the copies of a given powers vector into one block as in
Lemma~\ref{dis:support}(iv). Write $k=k_F$ and let $\bar\psi_F$
be the character induced on $k$ by $\psi_F$. For a function $Q$
on a finite vector space $W$ put
\[
                 G(W,Q)=|W|^{-1}\sum_{x\in W}Q(x).
\]
\begin{definition*}[Normalized integrand]
For an integrand $I$ on $J$ and a contributing point $j_0$
(so $I(j_0)\ne0$), put
\[
 W=\{\bar a\in J/H:I(j_0a)\ne0\},\qquad
 Q(\bar a)=I(j_0a)/I(j_0)\quad(\bar a\in W)
\]
whenever the ratio descends to $J/H$. For an additive quotient
we use $I(z_0+z)/I(z_0)$ instead.
\end{definition*}

\begin{proposition}[Coefficients on repeated matrices]\label{dis:slots}
Use the notation $V_1,V_2,A,t_1,t_2$ of Lemma~\ref{dis:support}, with
$[B:F]=l=vb$. On either $K_i$ use its initial groups $H\subset J$
and the marked vectors in $X_i^0,X_{i,B}$. For $t\in K_i^\times$
and $j_0,j_1\in J$ with both ground coefficients nonzero, the
coefficients on the diagonal repetitions are nonzero and
\[
 \frac{F_{t,B}(j_1^{(l)})}{F_{t,B}(j_0^{(l)})}
     =\left(\frac{F_{t,F}(j_1)}{F_{t,F}(j_0)}\right)^l .
\]
In each integral below a contributing point exists, and any such
point defines $W,Q$ as above.
\begin{enumerate}
\item For $i=1,2$, $u,v'\in K_i^\times$ and $h_0\in J$ with
$F_{uv',F}(h_0)\ne0$, let
\[
 I(j)=F_{u,F}(h_0\,{}^u j)F_{v',F}(j^{-1}),\qquad j\in J,
 \quad {}^u j=uju^{-1}.
\]
With $M$ the initial Heisenberg space and $W\subset J/H$,
\[
 F_{uv',F}(h_0)=q^d I(j_0)G(W,Q),\qquad
 q^d=\dim M\,\frac{|W|}{|J/H|},\qquad d\in\mathbf Z.
\]
\item In \eqref{vp:forward}--\eqref{vp:reverse} the initial
vectors are $X_1^0(t_1)e_1,e_2$, where $e_i$ are the marked
vectors and $\lambda_i(e_i)=1$. After cancellation of the common
lower volume and removal of the two flag characters the values are
\[
  q^{n_2A/2},\qquad
  q^{n_1A/2}\,q^{d+n_1n_2/2}I(z_0)G(W,Q),\qquad d\in\mathbf Z.
\]
Here $I$ is the reverse integrand on $\mathfrak j_{12}$,
$W\subset\mathfrak j_{12}/\mathfrak h_{12}$ and
\[
 q^{d+n_1n_2/2}=|W|\operatorname{vol}(\mathfrak h_{12}).
\]
The forward value divided by the reverse value has modulus
$q^{A/2}$. On ground arguments the flag characters and the
central sign become their $l$-th powers over $B$.
\item In both cases $W$ is a $k$-vector space, $G(W,Q)\ne0$,
$Q(0)=1$, and for some symmetric $k$-bilinear form $B_0$ on $W$,
\[
 \frac{Q(x+y)}{Q(x)Q(y)}=\bar\psi_F(B_0(x,y))\qquad(x,y\in W).
\]
At a diagonally repeated contributing point the support equations
on the repeated ground space separate by slots.
Single off-diagonal slots have value one and pair only with their
opposites. On each weight $j/b$, $0\le j<b$, the normalized
function on $M_v(k)\otimes_k W$ is
\[
 Q_j(X)=\prod_{r=1}^v Q(x_{rr})\,
    \bar\psi_F\left(\sum_{1\le r<s\le v}B_0(x_{rs},x_{sr})\right).
\]
Its polar form on $M_1\otimes x,M_2\otimes y$ is
$\operatorname{tr}(M_1M_2)B_0(x,y)$. The actual supports and
normalized functions over $B$ are the restrictions to the
coefficient fixed spaces of Lemma~\ref{dis:polar}, and their
averages are nonzero.
\end{enumerate}
The assertions hold with a common sufficiently small initial cut
for any finite list of pairs and with the first realization fixed.
\end{proposition}
\begin{proof}
In (ii) the measure factor can also be written as
\[
 |W|\operatorname{vol}(\mathfrak h_{12})=
 \frac{|W|}{|\mathfrak j_{12}/\mathfrak h_{12}|}
               \operatorname{vol}(\mathfrak j_{12}),
\]
since all strict cosets have the same volume.
Starting from Lemmas~\ref{dis:polar} and \ref{dis:line}, we
determine the support of a coefficient and track its
multiplication law through the projections. This gives the
quadratic averages in (i) and (ii). We then factor the exchange
of the two induced products over $B$ and prove (iii) by tracing
the same operations on the individual copy entries.

For a weak group $J$ and strict group $H$ at any cut, write
$V=J/H$. We use the additive
identification with the quotient of the corresponding lattices.
The commutator paired with the strict character $\chi$ is
$\bar\psi_F$ applied to an alternating bilinear form on $V$.
Indeed the trace formula following Lemma~\ref{vp:polar} applies
on the direct sum. Its exponent is integral, since multiplication
of either increment by every element of $\mathfrak p_F$ puts
it in the strict lattice and the annihilator of $\mathfrak p_F$
is $\mathfrak o_F$. This argument
also shows that the bilinear form is determined by the pairing,
even if $\bar\psi_F$ has a kernel.

\medskip
\noindent\emph{Step 1. The initial coefficient.}
Let $S$ be the preimage of the upper subspace $\Lambda$ in $J$,
and let $\eta$ be its character on the marked line. It is obtained
by multiplying the upper and strict characters on the two factors
of $S=(U\cap J)H$. For a field translation $t$, a coefficient at
$j_0$ is nonzero precisely when
\begin{equation}\label{slots:match}
 \eta={}^{j_0t}\eta\quad\text{on }S\cap{}^{j_0t}S .
\end{equation}
Here $\,{}^g S=gSg^{-1}$ and $\,{}^g\eta(gsg^{-1})=\eta(s)$.
Indeed the two rank-one projectors give the character test and
the squared modulus stated above. Such a point exists because
the $J$-translates of the marked vector span the initial
space. If $j_0$ is one such point,
replacing it by $j j_0$ adds the pairing with $\bar j$ on
$\Lambda\cap{}^t\Lambda$. Since both spaces are Lagrangian, the
kernel of this condition is $\Lambda+{}^t\Lambda$.
The support is therefore the double coset $S j_0\,{}^t S$, and
\begin{equation}\label{slots:base}
 \frac{F_{t,F}(u j_0\,{}^t v)}{F_{t,F}(j_0)}
             =\eta(u)\eta(v)\qquad(u,v\in S).
\end{equation}
No translation operator has been assumed to preserve the marked
line.

For a row $f$ on a weak group supported on $Kj_0$, where
$H\subset K\subset J$, put
\[
              r(a)=f(a j_0)/f(j_0)\qquad(a\in K).
\]
We use left translations of the support throughout. The function
$r$ still transforms by $\chi$ under multiplication by $H$ on
either side. In particular $r$ itself need not be a function on
$K/H$. Its defect has the form
\begin{equation}\label{slots:defect}
    r(aa')=r(a)r(a')\,
              \bar\psi_F\bigl(d(\bar a,\bar a')\bigr)
\end{equation}
with $d$ bilinear on $K/H$. For the initial coefficient this follows
from \eqref{slots:base}. Factor $a$ into $u$ and $\,{}^{j_0t}v$,
and commute the second factor past the first factor of $a'$.
The commutator is strict, giving just its bilinear pairing.
We choose linear decompositions on the quotient and lift the
summands individually. The choice of lifts has no effect on the
defect since the strict character is invariant under $J$.
Changing $j_0$ to another point of the support multiplies $r$
by a linear character of $K/H$, by \eqref{slots:defect} itself.
The form $d$ need not be symmetric on this group.

\medskip
\noindent\emph{Step 2. Passage through the successive projections.}
We index the successive weak and strict groups along
a line by $J_i,H_i$, $0\le i\le N$, starting at $J_0=J,H_0=H$.
For $1\le i\le N$ put $S_i=J_i\cap J_{i-1}$ and $U_i=U\cap J_i$.
For an initial vector translated by $t$, start with its marked
coefficient $F_{t,F}$. Its successive rows satisfy
\begin{equation}\label{slots:move}
        f_i(us)=\psi_U(u) f_{i-1}(s),\qquad
                   u\in U_i,\quad s\in S_i,
\end{equation}
by \eqref{vp:propagate}. This recursion also makes sense on
the auxiliary groups of Step 6 without a choice of generic
representation.

The two factorizations in \eqref{vp:factor} give existence in
\eqref{slots:move} and agreement on the strict intersections.
Two choices of $u,s$ differ by an upper element of $S_i$, on
which the preceding function has the required equivariance. The
new row transforms under $H_i$ by $\chi_i$. Indeed for $h\in H_i$
factor $shs^{-1}$ into its upper strict and common strict factors.
The former contributes the flag character and the latter acts on
the preceding row by its strict character. Their product is
$\chi_i(shs^{-1})=\chi_i(h)$. This proves right equivariance and,
by invariance, left equivariance.

Suppose the old support meets $S_i$ in a point $j_i$. Rebasing
there, the new support is $K_i'j_i$ with
\[
                      K_i'= U_i(S_i\cap K_{i-1}'),
\]
where $K_{i-1}'$ translates the old support. This description
contains full $H_i$-cosets by the equivariance just proved.
The simultaneous image of $S_i$ in
$J_i/H_i\oplus J_{i-1}/H_{i-1}$ is a linear subspace, being the
image of the intersection of the two additive lattices. Thus
$K_i'/H_i$ is a subspace, so $K_i'$ is a subgroup. If the
intersection is empty the new row is zero. A nonzero terminal
evaluation guarantees that the required preceding intersections
are nonempty.

For the new defect, factor two increments as $us,u's'$ in
$K_i'$. Besides the preceding defect on $s,s'$ there is just
the commutator of $s$ with $u'$. All the arguments in these
two terms can be chosen by linear sections on the simultaneous
quotient. The two terms are bilinear and their sum gives
\eqref{slots:defect} at stage $i$. This proves the assertion by
induction. In particular every nonzero value of a propagated row
is an initial coefficient times a root of $p$-power order, since
each discarded upper or strict factor has such order.

\medskip
\noindent\emph{Step 3. The Schur integral (i).}
In this step $h=h_0$, $v=v'$ and $J$ has mass one.
The identity
\begin{equation}\label{slots:schur}
 F_{uv,F}(h)=\dim M\int_J
             F_{u,F}(h\,{}^u j)\,F_{v,F}(j^{-1})\,dj
\end{equation}
follows by averaging the conjugates of the rank-one projector
on the marked line. The left side is nonzero by hypothesis.
On the right the
strict actions cancel, since $u$ preserves the strict character.
The support in $J/H$ is the intersection of inverse images of
the two affine supports under affine maps. We choose a contributing
point $j_0$ and write $j=j_0 a$. The two left increments at
the corresponding base points are $\,{}^{h u j_0}a$ and $a^{-1}$.
Thus \eqref{slots:defect} gives the defect on the translated
support as the sum of the first bilinear form transported by
conjugation and the second with its arguments negated and
interchanged. The interchange is due to inversion. This defect
is symmetric, since the function now descends to an additive
space. Symmetry holds for the bilinear form itself by scaling
one argument over $k$. The remaining positive factor is
$\dim M$ times the fraction of the quotient in the support,
an integral power of $q$. Nonvanishing of the mass-one average
follows from \eqref{slots:schur}.

\medskip
\noindent\emph{Step 4. The integral on the reverse rectangle (ii).}
Let $X=\mathcal X_1$ and $Y=\mathcal X_2$ be the powers spaces
with multiplications $A_1,A_2$. We use $L':X\to Y$ as in \eqref{vp:graphs} and put
\[
              R=L'A_1-A_2L',\qquad T=t_2^{-1}.
\]
To distinguish a rectangular variable from the unramified degree
$v$, we use $z,z'$ for maps from $Y$ to $X$. For the chosen marked vectors
$e_1,e_2$, we normalize each Whittaker
functional to have value one there. This is possible by the
coinvariant argument of Lemma~\ref{dis:line}. Its restriction
to the initial space is then the inner product against the marked
vector, by the same lemma. We start the projections on the two
sides with $X_1^0(t_1)e_1$ and $e_2$. The field translations
commute with the projectors on their own lines. Consequently
both evaluations in \eqref{vp:forward} are one by
\eqref{slots:move}. Moving $T$ to the right in \eqref{vp:reverse}
gives the two rows propagated from $t_1$ and $T$. In detail, let
$u_1,u_2$ be the projected terminal vectors and $\pi_i=X_i^0$.
For $z\in\mathfrak j_{12}$ the integrand is
\[
 \begin{aligned}
 I(z)&=\psi_F(-\operatorname{tr}(Rz))\,
           \lambda_1(\pi_1(1+zL')u_1)\\
     &\quad{}\cdot
       \lambda_2\bigl(\pi_2(t_2^{-1})
                      \pi_2((1+L'z)^{-1})u_2\bigr).
 \end{aligned}
\]
Here $L':\mathcal X_1\to\mathcal X_2$ is the graph map of
\eqref{vp:graphs}. The two rows come from $F_{t_1,F}$ and
$F_{t_2^{-1},F}$ by successive projections.

On the terminal
strict character spaces the operator to be evaluated against the
two rows is
\[
 P(z)=\psi_F(-\operatorname{tr}(Rz))\,
       \pi_1(1+zL')\otimes
       \pi_2\bigl({}^T((1+L'z)^{-1})\bigr),
                        \qquad z\in\mathfrak j_{XY}.
\]
It is the identity for $z\in\mathfrak h_{XY}$. Indeed the graph
shear then has strict diagonal factors, and the strict character
of the conjugated shear is
$\psi_F(\operatorname{tr}(Rz))$ by
Proposition~\ref{align:conj} applied to the upper increment
$-z$. Its two triangular factors have trivial character. The
conjugation by $T$ preserves the character of the second diagonal
factor. The product law is
\begin{equation}\label{slots:law}
 \begin{split}
 P(z)P(z')&=\psi_F(c(z,z'))P(z+z'+zL'z'),\\
 c(z,z')&=\operatorname{tr}\bigl(RzL'z'
                              +A_2[L'z,L'z']\bigr).
 \end{split}
\end{equation}
In fact the first diagonal factors multiply in the given order,
whereas the inverse on the second side requires the opposite
order. The discrepancy is the commutator of the two inverse
factors. Their symbols in the weak quotient are $-L'z,-L'z'$,
so the weak trace pairing gives the second term, with matrix
brackets. The first term comes from the change in the graph
character.

By Lemma~\ref{vp:weak} the correction $zL'z'$ is strict.
With one strict argument the commutator pairing is trivial and
$\operatorname{tr}(RzL'z')$ has positive valuation, since $R$
has degree at least $-y$ at the cut $y$. Hence $P$ is constant
on strict cosets. Indeed for $h$ strict write
$z+h=z+h'+zL'h'$ with $h'=(1+zL')^{-1}h$ strict.
Thus \eqref{slots:law} is a scalar product law on the additive
quotient $\mathfrak j_{XY}/\mathfrak h_{XY}$ with bilinear
exponent $\bar c$. This conclusion concerns the combined
operator, including its graph character.

The two diagonal symbols are linear maps $p_1,p_2$ of this
quotient, so their simultaneous support condition is affine.
At a contributing ground point $z_0$ translate this support
to a subspace $W$. Let $d_i'$ be the row defects
\eqref{slots:defect} at the corresponding two diagonal base
points. The bilinear exponent of the normalized integrand on
$W$ is
\[
 B_0(x,x')=d_1'(p_1 x,p_1 x')+
           d_2'(p_2 x,p_2 x')-\bar c(x,x').
\]
Indeed use $P(x)P(z_0)$ to translate the argument, with a
correction linear in $x$. We apply \eqref{slots:defect} to the
two diagonal increments of $P(x)P(x')$ and divide by the
scalar in \eqref{slots:law}. As for the Schur integral the
result is symmetric on the additive space. In particular the
commutator term in \eqref{slots:law} cannot simply be dropped
before passing to this space.

By Lemma~\ref{dis:polar} these calculations exhaust the
integral. The self-dual volume of $\mathfrak o_F$ is $q^{1/2}$
since its annihilator is $\mathfrak p_F$. A full rectangular
lattice thus has volume $q^{j+n_1n_2/2}$ for some integer $j$,
and the support fraction changes $j$ by an integer. Since
$|\det t_i|=q^A$, the two outside factors in
\eqref{vp:forward} and \eqref{vp:reverse} are $q^{n_2A/2}$ and
$q^{n_1A/2}$. The modulus of \eqref{vp:ratio} is $q^{A/2}$,
so the reverse integral is nonzero. Consequently a contributing point exists at every stage
of \eqref{slots:move}. The reverse integral is the volume of
the weak rectangle times the support fraction times
$I(z_0)G(W,Q)$. Indeed the contributing set consists of $|W|$
cosets of $\mathfrak h_{12}$, each of the same measure. This
gives both expressions for the measure factor in (ii).

\medskip
\noindent\emph{Step 5. The local coefficient for products over $B$.}
 Every supercuspidal block
of the first product is on an inertial line distinct from
every line in the second product. By transitivity
of normalized induction, exchange the two products by a reduced
sequence of adjacent exchanges of individual blocks. In this
sequence each crossing pair occurs once. The unnormalized
intertwining integrals compose without an extra constant.
Indeed the root rectangles in the reduced expression give
coordinates on the integration group by ordered multiplication,
with triangular change of variables of Jacobian one. The
permutations are the ordinary block permutations. Similarly the
open-cell Whittaker integral with the product functionals is the
integral with the individual block functionals. To see the latter
factorization, first use the exchange of the groups of blocks,
then the exchanges within each group. The inversion sets give
the disjoint sets of coordinates in the full reversal. The upper
character restricts to the prescribed characters on the internal
simple roots and multiplies on this factorization. The integral
identities are first taken in the convergence chambers for the
respective reduced decompositions, with independent twists of
the blocks, then continued. Grouping the adjacent two blocks
at each step now applies \eqref{vp:lc} to their inner integral.
The resulting factors multiply, and the signs multiply to
$\omega_{X_{2,B}}(-1)^{n_1}$. Regularity of the exchange at
the required point follows from the individual exchanges.
The Whittaker functionals specialize as well. The twisted
coinvariant proof of Theorem~\ref{lc:raw} applies over the
Laurent polynomial ring in the separate twist variables.
In the filtration by shuffles the only word without an
adjacent rise of block labels lists the blocks in reversed
order. Every other word has a simple root acting trivially on
the inducing fiber and nontrivially under the Whittaker
character. Thus only the open orbit contributes, giving the
tensor product of the individual Whittaker quotients and
fixing the normalization at specialization. Adjointness and
the norm factor follow by composing the reverse sequence of
adjoints. Each adjacent exchange is induced with the other
blocks unchanged and the scalar norm identity persists under
unitary normalized induction. This proves \eqref{vp:ratio}
with the product factors and conductor excess over $B$.
It also proves the identity with repeated unitary inputs on
one side whenever all crossing pairs are disjoint. No exchange
within that side enters the intertwining operator.

The two monic elimination characters are evaluated
on ground arguments and so become their $l$-th powers by trace.
For a ground scalar $a$ the upper center is also the $l$-th
power of the lower center, by PP2 on the constituents and
$\det(V_i|_{W_B})=(\det V_i)|_{W_B}$, evaluated by the norm.
This includes the block sign.

\medskip
\noindent\emph{Step 6. The repeated calculation (iii).}
We repeat the ground spaces with the offsets $j/b$ of
Lemma~\ref{dis:occurrence}. We first work on the entire repeated
space over $F$, with functions defined by the preceding formulas.
We will need a representation only after restriction to the
coefficient centralizer. We use the flag with the ground powers
index as block index and the whole space of copies at each
index. Thus every copy matrix is allowed strictly above the
diagonal, and the diagonal blocks are identities. The character
uses the traces of the first superdiagonal blocks. This flag
group on the centralizer is the required powers flag over $B$,
with character defined by $\psi_F\circ\operatorname{Tr}_{B/F}$.
Inserting a simple root between adjacent copies of one powers
vector would change this calculation.

Each weak quotient is a direct sum of its copy entries, or
slots, including the diagonal ones. On a single off-diagonal
slot $ij$ the additive lift $1+E_{ij}a$ is a shear. If strict
it has trivial strict character by the direct-sum rule, including
the trace of the perturbation. If upper it has trivial flag
character. The commutator pairs $ij$ with $ji$ alone, by the
matrix trace. All the ground translations, polynomial changes of
basis, graphs and chosen ground points are repeated diagonally.

At the initial stage define the normalized function by
\eqref{slots:base} on the indicated double coset and by zero
off it, using a repeated ground $j_0$. The character $\eta$
exists on the upper times strict subgroup because of agreement
on the intersection and invariance of the strict character.
To check \eqref{slots:match}, the ratio on the intersection is
a character trivial on the strict group. Modulo that group the
intersection is the direct sum of its slot intersections. On a
diagonal slot the test is the ground one. On a single other
slot a common symbol lifts on either side by a shear, since
the two polarizations on that slot are given by the upper
lattices and their translates. After conjugation by the repeated
$j_0t$ the two lifts differ by a strict shear. All three values
are one. This proves consistency without requiring maximal
isotropy of the auxiliary upper space.

The fixed part of this initial calculation is the actual
normalized coefficient over $B$. Indeed the coefficient action
in Lemma~\ref{dis:polar} preserves the upper intersections,
all the lattices and their characters. Taking invariants commutes
with images and sums on the residual spaces by averaging. Fixed
points lift through the relevant pro-$p$ kernels by the coprime
action argument of Lemma~\ref{dis:line}. In particular a fixed
product of two factors in stable subgroups admits fixed
factors. The possible first factors form a coset of the
intersection, and the obstruction to a fixed element in this
coset is the same cocycle killed in that argument. The repeated
$j_0,t$ are themselves fixed. Consequently \eqref{slots:match}
holds on the actual intersection, and the two polarizations on
the fixed quotient are Lagrangian by Lemma~\ref{dis:line}. The
rank-one projector test gives nonvanishing at $j_0$, the exact
support and the asserted normalized values.

During the projections we subdivide the parameter intervals at
every jump of every shifted slot. We use the same subdivision on
the ground space, where an unchanged projector acts as the
identity on its image. In the elimination for \eqref{vp:factor}
group all the copies of a polynomial block together. The
offset of a slot is constant throughout each motion. Thus the
change of degree on and below the polynomial diagonal is the
same as in that proof, with the same monotonicity. Pivots and
triangular factors commute with the coefficient action on
fixed inputs by uniqueness of block elimination. At a change
of polynomial basis use the single repeated basis change.
The strict agreements follow on diagonal blocks by direct-sum
transfer, on triangular blocks by triviality, and on the
perturbation by the trace of the repeated multiplication.
This proves both factorizations and the character agreements
needed for \eqref{slots:move} on the auxiliary and the fixed
groups.

In particular one may apply the function recursion on the
auxiliary groups. At every step the simultaneous linear
relation from the common lattice and the image of the upper
lattice separate by slots. Taking the sum with the upper image,
intersecting with the old support condition and projecting to
the new quotient are all operations on those linear spaces
after translation by the repeated ground point. They preserve
the separation. They also commute with fixed parts by averaging.
Together with the fixed factorizations, this proves by induction
that the restriction is the actual propagated row normalized
at the corresponding point. In this assertion, the ratio of
the values at any two repeated ground points is the $l$-th
power of the ground ratio. This holds initially by
\eqref{slots:base} and then by \eqref{slots:move}, since
diagonal repetition multiplies the flag trace by $l$ and gives
$l$ copies of the strict character. Only ratios are asserted
here. The scalar of a field translation on the initial
representation is still to be compared.

On the subgroup translating the support the
initial normalized function is one on any single off-diagonal
shear. Indeed factor its symbol in the two polarization images
in that slot. The two shear lifts multiply additively and any
remaining strict shear has value one. At a projection use the
same slot for both the upper and common increments. Their
product is again additive, so the assertion follows by
\eqref{slots:move}. The defects at both stages pair opposite
slots only. In the two calculations of \eqref{slots:defect}
choose linear sections slot by slot. Each commutator is then
a matrix trace pairing, and the old defect has the assertion
by induction. Rebasing by diagonal points preserves the
single-shear values, because the linear correction pairs the
increment with a diagonal symbol.

\medskip
\noindent\emph{Step 7. The two forms on the repeated space.}
For the Schur integral the two linear increments after
conjugation and inversion still preserve the individual slots.
For the other integral both terms of $c$ in \eqref{slots:law}
are traces with one factor in each argument and with only
ground matrices inserted. They pair opposite slots only. The
graph trace vanishes on a single off-diagonal increment, and
both diagonal-group increments are then single shears, even
after inversion. The correction from the base point in
\eqref{slots:law} is trivial there. Thus in both cases the
translated support separates, the normalized function is one
on each individual off-diagonal slot, and the bilinear form has
the required vanishing. Strict cancellation in this argument
uses only the strict action of the functions. In particular
\eqref{slots:law} can be used on the auxiliary space by its
matrix multiplication proof, evaluating each strict discrepancy
by its character.

On a group of $v$ copies of equal weight the offset of every
internal slot is zero. Its support equations on each slot
are precisely the ground equations. We choose the same linear
sections on all these slots. Every term in the defect is now
the ground bilinear expression with an additional trace over
the copy indices. Hence the space is $M_v(k)\otimes W$ and
the form on $M\otimes x,N\otimes x'$ is
$\operatorname{tr}(MN)B_0(x,x')$. On each diagonal slot the
function is the ground one by restriction of the character
calculations to that copy. Adding the entries of $X$ one at a
time in the polar identity of (iii) now gives $Q_j(X)$. Each
diagonal entry contributes its own value of $Q$. The only
other factors come from pairs of opposite slots, each counted
once. The formula therefore also holds in characteristic two.
The actual upper supports and
functions are the fixed ones, with offsets as computed in
Lemma~\ref{dis:polar}. Nonvanishing of their averages follows
from the actual Schur and functional identities. All the
subdivisions here are finite, so a common sufficiently small
initial cut may be used for a finite list. The procedure did
not change the first presentation.
\end{proof}

\begin{corollary}[The complementary determinant at two]\label{slots:dyadic}
For $p=2$ and the two disjoint full lines one has
\begin{equation}\label{slots:dyadicformula}
              [\Gamma_F(X_1,X_2)]=a_1(y_1)/a_2(y_2).
\end{equation}
The identity holds for the individual interior lines over each
$M$ in \eqref{dis:resultant}, with the corresponding ordered
translations and determinant characters.
\end{corollary}
\begin{proof}
We use only the one-copy calculation in
Proposition~\ref{dis:slots}. In particular the argument does
not use any comparison of complementary parts of local factors.
Let $\Lambda_i$ be a unitary extended type on the initial space
of dimension $D$. For a field translation $t$ put
$u=\operatorname{ph}F_{t,F}(j_0)$ at any nonzero point.
The translates of the marked vector by representatives of
$J/S$ form an orthonormal basis. Indeed they have distinct
characters of $S$ by the perfect pairing, and the index is
the Heisenberg dimension. Moving a right translate past $t$
expresses each matrix entry of $\Lambda_i(t)$ as a coefficient
of the same translation. By \eqref{slots:base} every entry is
zero or $u q^{-d_t/2}$ times a root of unity of $2$-power order.

Consequently $D_0=\det(u^{-1}\Lambda_i(t))$ belongs to
$\mathbf Q(\mu_{2^a})$ for sufficiently large $a\ge3$, since
this field contains $\sqrt{2}$. It is integral away from two.
Unitarity gives $D_0\overline{D_0}=1$, and the unique prime
above two in this cyclotomic field is fixed by conjugation.
Thus $D_0$ is a unit there as well. Every embedding commutes
with conjugation, so every conjugate has absolute value one.
By Kronecker's theorem $D_0$ is a root of unity, necessarily
of $2$-power order in this field. As $D$ is a power of two,
\[
                 [u]=[\det\Lambda_i(t)]^{1/D}=a_i(t).
\]
This reasoning imposes no finite-order condition on $u$.

The nonzero quadratic average in the reverse integral also has
phase of $2$-power order. We regard its domain as an
$\mathbf F_2$-space and write the defect as $(-1)^{b(x,x')}$.
On the radical of $b$ the function is a character, necessarily
trivial by translation invariance of the nonzero sum. Thus the
function descends to the nonsingular quotient. There we split
off lines generated by vectors with $b(x,x)=1$ orthogonally
until the remainder is alternating and hence an orthogonal sum
of symplectic planes. The function multiplies on
orthogonal summands. On a line its sum is $1\pm i$ since
$Q(x)^2=-1$. On an alternating plane its values are signs
and its sum is real and nonzero. This proves the assertion
without a choice of a half in the residue field.

By \eqref{slots:move}, rebasing either propagated row alters
its phase only by roots of $2$-power order. The additive flag
and graph characters and the block sign also disappear in
$\mathscr C$. The reverse integral therefore contributes
$a_1(t_1)a_2(t_2^{-1})$ in that group. The small functional
is the numerator in \eqref{vp:ratio}, so the answer is the
inverse of this expression. Since $a_2(-1)=1$ in $\mathscr C$,
this is \eqref{slots:dyadicformula} with the stated order of
subtraction.

Finally use the interior characters and actual component
multiplications in the two-line version following
Proposition~\ref{vp:interior} on the two embeddings into $M$.
Only the two specified components are used. On either side
the restriction first to the tame interior and then the
extension along its given embedding are defined over $M$.
For an earlier common term its tame part embeds in $M$
through the chosen embedding on that side, so comparison on
the common tame parts requires no normality of $M/F$.
The common approximation and
coprime separation there allow the same one-copy argument with
$P_i$ replaced by the component polynomial over $M$. Its two
ordered translations have norms $Y_M$ by the determinant
calculation of \eqref{dis:ordered} on this factor. This proves
the interior assertion.
\end{proof}

\begin{lemma}\label{dis:gauss}
For either average let $G_F,G_B$ be its ground and upper values,
and put $R=\operatorname{rank}_{k_F}B_0$. Then
\begin{equation}\label{dis:sign}
 \operatorname{ph}G_B\doteq
        \varepsilon^R(\operatorname{ph}G_F)^l,\qquad
 \varepsilon=\begin{cases}
 1,&p\ne2,\\
 (q/b),&p=2,
 \end{cases}
\end{equation}
where $(q/b)$ is the Jacobi symbol.
\end{lemma}
\begin{proof}
We first take the $v$ copies of equal weight. On a pure tensor
$M\otimes x$ the quadratic function is
\[
 Q((\operatorname{tr}M)x)\,
           \bar\psi_F(-e_2(M)B_0(x,x)),
\]
where $e_2$ is the sum of the principal minors of order two.
Indeed the product of the diagonal terms removes the cross terms
between distinct diagonal entries, and each pair of opposite
off-diagonal entries adds its product. We apply this formula to
multiplication matrices for $k_{F_v}$ and write $\phi$ for
$q$-Frobenius. On the fixed space $W\otimes k_{F_v}$ the result is
\begin{equation}\label{dis:trace}
 Q_v(z)=Q\left(\sum_{j<v}\phi^jz\right)
  \bar\psi_F\left(-\sum_{i<j<v}B_0(\phi^i z,\phi^j z)\right).
\end{equation}
This holds first on pure tensors by the eigenvalues of a
multiplication matrix and then by addition, since the defect
on either side is the trace of the extended bilinear form.
The formula works in characteristic two without dividing by two.

The nonzero average implies that $Q$ is trivial on the radical.
The radical remains trivial in \eqref{dis:trace}. On the
nondegenerate quotient the absolute square of the normalized
average is $q^{-R}$, by translating one summation variable in the
double sum and using character orthogonality. The unramified
average is $(-1)^{(v-1)R}G_F^v$. For a nonisotropic line with
coefficient $a$ this follows by assigning to a monic polynomial
with roots $z_i$ the weight
\[
                Q(\textstyle\sum_i z_i)\,
           \bar\psi_F(-a\textstyle\sum_{i<j}z_i z_j).
\]
The weight is multiplicative by the defect identity. In every
degree at least two its sum is zero by summing the second
coefficient freely. Its generating series is therefore
$1+t\sum_{x\in k_F}Q(x)$. Taking $t$ times the logarithmic
derivative of the Euler product, the coefficient of $t^v$ is
the sum of \eqref{dis:trace} on the extension field. Each
irreducible of degree dividing $v$ contributes its degree times
its weight to the power $v/\deg$. Comparing with the linear
series proves the assertion. On an alternating plane at two,
write the function as $\bar\psi_F(a xy+dx+ey)$ with $a\ne0$.
Summing over $x$ gives $q^{-1}\bar\psi_F(-de/a)$, and the
extension average is its $v$-th power. Orthogonal decomposition
proves the formula.

For the ramified step the coefficient weights are indexed by
$i\bmod b$ as in Lemma~\ref{dis:polar}. A nonzero weight with
$2i\ne0$ has no two opposite slots. Its function is identically
one. On pairing with the opposite weight the sum is positive
by orthogonality. A weight $b/2\ne0$ is possible only at odd $p$.
Its function is a product of bilinear terms between opposite
slots, hence even. Its phase is a fourth root by diagonalizing
the resulting quadratic form. The zero weight gives $Q_v^b$.
At odd $p$ completion of the square scales the linear correction
in the phase by the $b$-th power, leaving only fourth roots.

At two, $b,v$ are odd. Put $\omega$ equal to the phase of the
average of $Q_v$ and $D=[k_{F_v}:\mathbf F_2]R$. We have
$\omega^4=(-1)^D$ by decomposing the trace form over
$\mathbf F_2$ into lines and alternating planes. A line gives
the phase of $1\pm i$ and a plane a sign. The function takes
fourth-root values, by its defect identity at $x+x=0$. Thus
raising it to $b$ gives the same function or its conjugate, and
the ratio of the new phase to $\omega^b$ is
\[
      \omega^{(-1)^{(b-1)/2}-b}=(2/b)^D=(q/b)^R .
\]
The middle equality follows by checking $b$ modulo eight. The
unramified sign is one at two and is discarded at odd $p$.
This proves \eqref{dis:sign}.
\end{proof}

\subsection{The two signs in restriction}

For a field $K_i$ and $u\in K_i^\times$ choose a point $j_0$
where $F_{u,F}$ is nonzero. In $\mathscr U/\mu_{p'}$ set
\begin{align}
 D_i(u)&=\varepsilon^{d_u}
  \frac{\operatorname{ph} F_{u,B}(j_0)}
       {(\operatorname{ph} F_{u,F}(j_0))^l},\notag\\
 \delta_i(u)&=\varepsilon^{(n_i-1)v_F(\det_F u)}D_i(u).
                                                       \label{dis:D}
\end{align}
The coefficient ratio uses the same ground point repeated
diagonally. It is independent of $j_0$ by the base-point assertion
of Proposition~\ref{dis:slots}. These $\delta_i$ are characters of
the field line, distinct from the permutation determinants denoted
by a subscript $A/B$.

\begin{proposition}\label{dis:weight}
Each $\delta_i$ has a unique representative of the form
$u\mapsto\omega_i^{v_{K_i}(u)}$ with $\omega_i\in\mu_{d_i}$.
For two full disjoint entries put $r=n_1$, $s=n_2$ and $A=A(V_1,V_2)$.
Then
\begin{equation}\label{dis:auto}
 \frac{\Gamma_B(X_{1,B},X_{2,B})}{\Gamma_F(X_1^0,X_2^0)^l}
     \doteq\varepsilon^{rs+A}\delta_1(t_1)^{-1}\delta_2(t_2).
\end{equation}
\end{proposition}
\begin{proof}
With $J$ of mass one and initial Heisenberg space $M_0$, Schur
orthogonality gives
\[
 F_{uv,F}(h)=\dim M_0\int_J
          F_{u,F}(h u j u^{-1}) F_{v,F}(j^{-1})\,dj .
\]
The same identity holds upstairs. Comparing ground absolute values
at a nonzero coefficient of $uv$, Proposition~\ref{dis:slots}(i)
and the modulus $q^{-R/2}$ of the normalized sum give
$R\equiv d_{uv}-d_u-d_v\pmod 2$. We apply Lemma~\ref{dis:gauss}
to the phases. The factor $\varepsilon^{d_u}$ in \eqref{dis:D}
now gives $D_i(uv)=D_i(u)D_i(v)$. The determinant term is already
multiplicative. For $u\in U_{K_i}^1$ take $j_0=u^{-1}$, $d_u=0$.
For ground scalars take $j_0=1$ and use equality of the upper
center with the $l$-th power on those scalars. The determinant
correction is one there since $n_i(n_i-1)$ is even. Thus
$\delta_i$ factors through
$K_i^\times/(F^\times U_{K_i}^1)$. This finite group has order
$e_i d_i(q^{f_i}-1)/(q-1)$. Its unit subgroup has order prime
to $p$, whereas the valuation quotient has $p$-part $d_i$.
On finite order elements of $\mathscr U/\mu_{p'}$ there is a
unique representative of $p$-power order. This proves the first
assertion.

The modulus of the reverse integral after canceling the common
volume is $q^{(s-r-1)A/2}$ by the two Jacobians and the local
coefficient in Proposition~\ref{dis:slots}(ii). The measure,
marked coefficients and remaining average give the same modulus
as $q^{j+rs/2}q^{-(d_{t_1}+d_{t_2^{-1}})/2}q^{-R/2}$. Thus
\[
        2j+rs-d_{t_1}-d_{t_2^{-1}}-R=(s-r-1)A ,
\]
and in particular
\[
    R+d_{t_1}+d_{t_2^{-1}}\equiv rs+(r+s+1)A\pmod 2.
\]
In the phase of the quotient the reverse integral is inverted.
Since each $D_i$ is a character, Lemma~\ref{dis:gauss} therefore
gives
$\varepsilon^{rs+(r+s+1)A}D_1(t_1)^{-1}D_2(t_2)$.
Both translations have determinant valuation $-A$. Replacing
$D_i$ by $\delta_i$ changes the exponent by $(r+s-2)A$ modulo
two, giving \eqref{dis:auto}. The determinant correction at two
is necessary for this calculation.
\end{proof}

\begin{lemma*}[Arithmetic variation]
Let $Y_0$ be a nonzero Weil representation over $L$ without tame
constituents. For every virtual tame $D$ of dimension zero,
\begin{equation}\label{dis:DH}
 \varepsilon_L(1/2,Y_0\otimes D,\psi_L)
                     =(\det D)(c_L(Y_0,\psi_L))^{-1}
\end{equation}
for the class $c_L(Y_0,\psi_L)\in L^\times/U_L^1$ of
Lemma~\ref{labels:include}, independent of $D$. At conductor one,
$v_L(c_L(Y_0,\psi_L))=-\Sw_L(Y_0)$.
\end{lemma*}
\begin{proof}
The least break $\alpha(Y_0)$ is positive, and the breaks of $D$
are bounded above by $0<\alpha(Y_0)/2$. Thus
\cite[Th.~4.6 and \S\S4.7--4.8]{DH} gives \eqref{dis:DH}.
Here $D$ may include unramified characters. One may absorb
the fixed unramified normalization at $1/2$ in $Y_0$.
For conductor one the valuation of this element is
$-\Sw_L(Y_0)$, as one sees by taking
$D=\nu-\mathbf1$ with variable unramified $\nu$ and using
the unramified twist law. Indeed the absence of wild invariants
makes the Artin conductor minus the dimension equal to the Swan
conductor. All applications below use the positive-break
hypothesis on the fixed tensor, including after tame restriction.
\end{proof}

\begin{proposition}\label{dis:arith}
For $Y=V_1\otimes V_2^\vee$ with no wild invariants,
\begin{equation}\label{dis:Weil}
     \frac{\varepsilon_B(1/2,Y|_{W_B},\psi_B)}
          {\varepsilon_F(1/2,Y,\psi_F)^l}
                 \doteq\varepsilon^{rs+A}.
\end{equation}
\end{proposition}
\begin{proof}
On the unramified step to $H=F_v$ the projection formula and
Lemma~\ref{ar:ind} give the product of the constants of unramified
twists by the characters of $\Gal(H/F)$, divided by
$\lambda_{H/F}^{rs}$. The product of their uniformizer values
is $(-1)^{v-1}$, and the shift exponent for $Y$ is $A$.
For the trivial representation the shift exponent is $-1$,
so $\lambda_{H/F}=(-1)^{v-1}$. The resulting sign
$(-1)^{(v-1)(rs+A)}$ is immaterial in the quotient, since $v$
is odd at two.

Put $P=\Ind_{B/H}\mathbf 1$. The quotient by the ordinary
$b$-th power for the second step is
\begin{equation}\label{dis:variation}
 \lambda_{B/H}^{-rs}\,
 \varepsilon_H(1/2,Y|_{W_H}\otimes(P-b\mathbf1),\psi_H)
      =\lambda_{B/H}^{-rs}(\det P)(c_H)^{-1}.
\end{equation}
In \eqref{dis:DH} take $Y_0=Y|_{W_H}$ and $D=P-b\mathbf1$.
The extension $H/F$ is unramified, so the breaks are still
positive and $c_H=c_H(Y_0,\psi_H)$ has valuation $-A$.
The permutation action is tame and $\det D=\det P$ is its
own inverse. At odd
$p$ the determinant and the induction constant have orders
dividing four by self-duality, which suffices.

At two, $b$ is odd. In the action on the roots of $X^b-\varpi_F$,
inertia acts by translations of $\mathbf Z/b\mathbf Z$, all even.
Frobenius acts, up to translation and inversion of the automorphism,
by multiplication by $q^v$. Its sign is the Jacobi symbol
$(q^v/b)=(q/b)$. For completeness, for an odd prime modulus the
Vandermonde product on the residue classes changes by the sign,
which is the quadratic character of the multiplier by Euler's
criterion. For prime powers lift the permutation one level at a
time. Each fiber has odd size and the affine translations on it
are even, so each new level multiplies the sign by one further
copy of the sign modulo the prime. The Chinese remainder theorem
then gives the asserted formula.

To see why $\lambda_{B/H}$ has this same sign, we diagonalize
the inertia cycle on the permutation representation. Nontrivial
characters are permuted by Frobenius on their indices. An orbit
of length $a$ gives the induction from the unramified extension
of degree $a$ of its character on one eigenline. We use a Frobenius
lift fixing $w$, so its return on that line is one. Distinct
dual orbits cancel by the functional equation, since the tame
characters are trivial on $-1$ at two. A nontrivial self-dual
orbit has even length $2a$ and its residual character is
trivial on the multiplicative group of the subfield of size
$q^{va}$. Indeed $q^{va}$ acts by inversion, so the order divides
$q^{va}+1$. Its normalized Gauss sum for the trace character is
one. To see this, sum on the lines over this subfield. The
trace-zero line is the subfield itself, where the character is
one. The additive sum on its nonzero elements is $q^{va}-1$,
and the corresponding sum on every other line is $-1$. The
nontrivial character sums to zero on the group of lines, giving
the unnormalized value $q^{va}$. Unramified induction contributes
$-1$ for this orbit, exactly the permutation sign. The trivial
orbit contributes one. This proves $\lambda_{B/H}=\varepsilon$,
and \eqref{dis:variation} gives \eqref{dis:Weil}.
\end{proof}

\subsection{Removing the field character simultaneously}

\begin{lemma*}[The remaining root of unity]
The following equality holds in $\mu_{p^\infty}$.
\begin{equation}\label{dis:power}
                 Q_{12}^{\,l}=\omega_1^{-A/f_1}\omega_2^{A/f_2}.
\end{equation}
\end{lemma*}
\begin{proof}
By PP3 and multiplicativity the two upper constants coincide.
Since $v_{K_i}(t_i)=-A/f_i$, we divide \eqref{dis:auto} by
\eqref{dis:Weil} and apply Proposition~\ref{dis:complement}.
Both exponents are integers by the ground determinant valuations.
Indeed the weighted calculation first gives \eqref{dis:power}
in $\mathscr U/\mu_{p'}$. The complementary calculation puts
$Q_{12}$ in $\mu_{p^\infty}$, where the quotient map is
injective, and the chosen representatives $\omega_i$ belong
to this same subgroup.
\end{proof}

The right side uses the individual coefficient spaces of the
two entries. It is essential that the first space can be reused
without any change when the test on the other side changes.

\begin{lemma}\label{dis:detector}
For a full parameter $V=\Ind_{E/F}\rho$ with $d=\dim\rho>1$ and
$f=f(E/F)$, there is a full parameter $Z$ disjoint from $V$, of
rank at most $\dim V/p$, such that
\begin{equation}\label{dis:unit}
                  A(V,Z)/f\in\mathbf Z\setminus p\mathbf Z .
\end{equation}
\end{lemma}
\begin{proof}
Starting from the field line of $V$, we take the first proper
change toward the scalar field at which the ramification
index loses a factor of $p$. Write $e_-,e_0$ for the indices
before and after that change, $y$ for the depth and $\gamma$
for the coarser element. By the graded generator property
of \S\ref{align:sec}, the order of $b_\gamma-y$ modulo
$e_0^{-1}\mathbf Z$ is $e_-/e_0$, with $e_0 b_\gamma$ integral.
Thus $e_-y$ is prime to $p$. We choose a full parameter $Z$ for
that coarser class using Theorems~\ref{descent:min} and
\ref{w:ind}. Its degree is the degree of the coarser field,
at most $\dim V/p$ by divisibility of graded degrees. The two
symbols at the meeting are the nonzero generator and zero, hence
the distance is $y$. On the coarser side the structure function
there is $(y-b_\gamma)/[F[\gamma]:F]$. This follows by continuity
and the slopes of \eqref{swan:law}, using the powers-coordinate
identity for $b_\gamma$ at each change. Consequently
\[
 \frac{A(V,Z)}f
   =e(K/F)(y-b_\gamma)
   =\frac{e(K/F)}{e_-}
      \left(e_-y-\frac{e_-}{e_0}e_0 b_\gamma\right).
\]
The outer factor is prime to $p$ by the choice of change. The
parenthesis is an integer prime to $p$ since $p\mid e_-/e_0$.
\end{proof}

Lemma~\ref{dis:detector} thus supplies a detector in the sense
of \S17.6. Raising to the power $A(V,Z)/f$ is an automorphism of $\mu_d$, the group of possible changes of
the uniformizer scalar in \eqref{dis:reference}.

\begin{proposition}\label{dis:simultaneous}
Suppose a detector has been fixed for each full parameter with
$d>1$. Among the centered full types satisfying \eqref{dis:reference}
there is a unique family giving exact comparison with these
detectors when they are normalized in increasing rank. This family
gives exact comparison on every disjoint full pair.
\end{proposition}
\begin{proof}
We may take a finite-image representative on each test class.
For any finite list we adjoin the tests and their successive
tests. This process terminates by the rank decrease. We use the same $B$ for the resulting list
and choose cuts small enough throughout. All upper ranks remain
bounded separately by the corresponding ground rank, also for
the added parameters.

We induct on rank, with the additional assertion that the character
of \eqref{dis:D} is trivial in every admissible first presentation
over every such common field containing the required test data.
For $d=1$ the character is already trivial by
Proposition~\ref{dis:weight}, and there is no choice left in
\eqref{dis:reference}. For $d>1$, use the first presentation
against its test $Z$. The second presentation can be aligned
with this one, and its character is trivial by induction.
For the reference type we obtain
\[
        Q(V,Z)^l=\omega^{-A(V,Z)/f},\qquad \omega\in\mu_d.
\]
Since $p\nmid l$ and $Q(V,Z)$ has $p$-power order, it lies in
$\mu_d$. There is a unique $u\in\mu_d$ for which
$u^{A(V,Z)/f}=Q(V,Z)$. We multiply the field uniformizer scalar
of the reference by $u^{-1}$. This is an ordinary unramified
twist with ground value $z^{-1}$, where $z^f=u$. Such $z$
exists in $\mu_{d f_{(p)}}$, with $f_{(p)}$ the $p$-part
of $f$. The twist preserves the center since $df_{(p)}$ divides
the rank, and different choices have the same action on the
normalizer. Its effect on the test constant is $z^{-A(V,Z)}$.
This gives precisely the required equality. The defining quotient
is a ground calculation, independent of the auxiliary extension.

We now repeat \eqref{dis:power} for the corrected type, using the
same first presentation and its test. The left side is one, and
the second character is still trivial. Equation \eqref{dis:unit}
forces $\omega=1$ in this first presentation. The argument works
for every admissible presentation, so it applies in particular
to a presentation that was used as the second member of another
pair. For the latter application one keeps that presentation
fixed as first against its own test. This proves the induction.
If $E=F$ the coarser degrees on the test chain are powers of $p$
with residue degree one, by graded divisibility. They are totally
wild. Starting with the supplied types along this chain, PP3 gives
$u=1$ at every step.

For an arbitrary disjoint full pair, \eqref{dis:power} now gives
$Q_{12}^l=1$. Raising to $l$ is injective on $\mu_{p^\infty}$,
which proves the exact identity. Uniqueness follows from
\eqref{dis:unit}. It also proves independence of the choice of
tests, since the resulting family agrees on all of them.
\end{proof}

\begin{corollary}\label{dis:variationfull}
If $V=\Ind_{E/F}\rho$ is full and $\lambda\in\tx(E)$, then
the normalized type of $\Ind_{E/F}(\rho\lambda)$ differs on the
same simple character from the type of $V$ by
$\lambda\circ\Nr_{K/E}$.
\end{corollary}
\begin{proof}
First take $\lambda$ of finite order prime to $p$. The stated
character realizes the determinant change on ground scalars and
the character change in \eqref{dis:reference}. The remaining
discrepancy therefore has uniformizer value in $\mu_d$ and is
trivial on units. If $d>1$, compare against the same $Z$ as
above. The proposed character changes the split factor by a root
of order prime to $p$. Indeed, by the first-slot variation in
Lemma~\ref{dis:support}, the new scalar on the forward
translation is $\lambda(\Nr_{K/E}t_1)^{-1}$. The reverse
action on the weak group is unchanged.
On the arithmetic side the projection formula expresses the
difference as induction from $E$ of
$(\rho\otimes Z^\vee|_{W_E})\otimes(\lambda-\mathbf1)$.
The tensor in parentheses has no wild invariants by disjointness.
Induction in dimension zero and \eqref{dis:DH} therefore
express the quotient as a value of $\lambda$, of order prime
to $p$. Exact comparison for the two normalized pairs
therefore makes the remaining $p$-power discrepancy raised to
$A(V,Z)/f$ equal to one. This suffices by \eqref{dis:unit}.
When $d=1$ the discrepancy was trivial already.

For unramified $\lambda$ take an unramified character $\nu$ of
$F^\times$ such that $\nu\circ\Nr_{E/F}=\lambda$. The ground
twist by $\nu$ has the asserted type action, and preserves the
comparison by translation in $s$ since the conductor exponents
agree. For finite-order $\nu$ it also preserves the reference
condition, so uniqueness proves the assertion. This extends
the construction from finite-image parameters to all unramified
translates, independently of the choice of $\nu$. Every tame
character is the product of an unramified one and a residue
character of order prime to $p$.
\end{proof}

\subsection{Passage to arbitrary multiplicity}

Let $U=\Ind_{E/F}\rho$ be full, $T/E$ unramified of degree $m$,
$\tau=\Ind_{T/E}\chi$ tame irreducible, and
$V=\Ind_{E/F}(\rho\otimes\tau)$. We use the types of
\eqref{rect:Xlabel}--\eqref{rect:Xprime} with $X_1$ now given by
Proposition~\ref{dis:simultaneous}. Put
\[
 U'=\Ind_{E/F}(\rho\det\tau),\quad
 V^\circ=(m-1)U\oplus U',\quad
 \Pi^\circ=X(U)^{\times(m-1)}\times X(U').
\]
Here $X(U)$ denotes the chosen one-copy representation. We use
normalized generic products for the moment with unitary inputs.
By Corollary~\ref{dis:variationfull} the one altered factor
has type character changed by $\det\tau\circ\Nr_{K/E}$.
The use of precisely one altered factor will determine the
uniformizer action at multiplicity divisible by $p$.

\begin{lemma}\label{dis:arithrepeat}
For any test $W$ on a disjoint wild orbit, the arithmetic factors
for $V,W$ coincide with those for $V^\circ,W$, in either order.
\end{lemma}
\begin{proof}
The virtual tame representation $\tau-(m-1)\mathbf1-\det\tau$
over $E$ has dimension zero and trivial determinant.
The factor $\rho\otimes W^\vee|_{W_E}$ has no wild invariants.
We use this as $Y_0$ in \eqref{dis:DH} with the displayed virtual
difference as $D$. Its determinant gives one, and the projection
formula and induction in dimension zero leave this value
unchanged over $F$. The Euler polynomials are one. In particular
the same proof with an unramified twist gives the entire factor
as a function of $s$. For the reverse ordering one uses the
dual virtual representation, also of determinant one.
\end{proof}

For the split comparison let $P$ be the polynomial of the
full line $K=F[\beta]$, $r=[K:F]$, $e_K=e(K/F)$, and
$m\ge1$ an integer. On $F[X]/(P^m)$ let $A$ be multiplication
by $X$. For a scalar line we first remove the common scalar
character by twisting, so $\beta=0$. Let
$b_\beta=-\nu(\ell_\beta)$ and let $Q_\beta$ denote the critical
depth, infinite for a scalar. We write $\operatorname{den}$ for
the denominator in lowest terms. The bounds in the next proposition
can be met simultaneously for any finite list of pairs by choosing
a sufficiently small positive rational cut $a$.

The polynomial blocks $K P^i$, $0\le i<m$, use representatives
of degree less than $r$ for their coefficients and have offsets
$i(b_\beta-a)$. Write $H_a\subset J_a$ for the strict and weak
groups at $a$, $\chi_a$ for the strict character, and
$\mathfrak h=H_1^1-1$, $\mathfrak j=J_1^1-1$ for the one-copy
lattices. Let $T_a$ be the subgroup of $F[A]^\times$ consisting
of operators that shift the initial norm by a constant, and let
$\operatorname{ev}$ denote reduction modulo $P$.

\begin{proposition}[The initial split space in multiplicity $m$]
\label{dis:repeat}
With the preceding notation on $F[X]/(P^m)$, suppose $a\in\mathbf Q_{>0}$
is below every positive distance in the given finite list of pairs,
$ma$ is below every positive gap in their lattice recursions, and
\[
 2a<Q_\beta,\qquad ma<1/e_K,\qquad
              \operatorname{den}(e_Ka)>2m .
\]
\begin{enumerate}
\item For $z\in K^\times$ with $\nu(z)=b_\beta$, the change of
coordinate $x\mapsto z^ix$ on block $i$ gives offsets $-ia$.
The entry lattices for $0\le i,j<m$ are
\[
\begin{array}{c|ccc}
 & i<j & i=j & i>j\\ \hline
 (H_a-1)_{ij}&\mathcal O_K+\mathfrak j&\mathfrak h&\mathfrak h\\
 (J_a-1)_{ij}&\mathcal O_K+\mathfrak j&\mathfrak j&\mathfrak h .
\end{array}
\]
On diagonal blocks $\chi_a$ is the one-copy character. It is
trivial on upper $\mathfrak j$ and lower $\mathfrak h$ shears
and on field shears more than one place above the diagonal.
For $0\le i<m-1$ and $x\in\mathcal O_K$ its value on
$1+E_{i,i+1}x$ is $\psi_F(\ell_\beta(zx))$.
If $\Pi$ is unitary and generic with Whittaker multiplicity
one and $\Pi[\chi_a]\ne0$, then $\Pi[\chi_a]$ is a single
copy of the irreducible $J_a$-module above $\chi_a$. The
Whittaker functional is nonzero on this space.
\item The map $\operatorname{ev}:T_a\to K^\times$ is onto,
and $\operatorname{ev}^{-1}(U_K^1)\subset J_a$. For every
$g\in F[X]$ with $\deg g<r$ and $x=g(\beta)\ne0$, the operator
$g(A)$ belongs to $T_a$ and has shift $\nu(x)$. For every
$t\in T_a$ with $\operatorname{ev}(t)=x$,
\[
    (xI_m)^{-1}t\in H_a,\qquad \chi_a((xI_m)^{-1}t)=1 .
\]
\item Suppose $\Pi,\widetilde\Pi$ as in (i) have the same
center and realize the same class in rank $mr$. Let $\Pi_D$ be
the other member of an aligned disjoint pair, with companion
$D$ and polynomial $P_D$ including multiplicity. Suppose each
entry is a unitary supercuspidal or a normalized unitary generic
product whose blocks have a common class. On the initial modules
identified as in (i), there is a character $\xi$ of
$K^\times/U_K^1$ such that for every $t\in T_a$,
\[
 \widetilde\Pi(t)|_{\widetilde\Pi[\chi_a]}
       =\xi(\operatorname{ev}(t))\,\Pi(t)|_{\Pi[\chi_a]} .
\]
For this character one has
\[
     \frac{\Gamma_F(\widetilde\Pi,\Pi_D)}
          {\Gamma_F(\Pi,\Pi_D)}=\xi(P_D(\beta)^{-1}).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
We compute the character at the cut and prove multiplicity one
by injecting an upper eigenspace into the Whittaker coinvariants.
We then identify the polynomial translations on this module.
Finally we follow the projectors to the meeting and compare the
two evaluations in the joint flag.

\smallskip
\noindent\emph{Step 1. The character at the first cut.}
The cyclic vector is $v=1$. The ordered basis $X^jP^i$,
$0\le i<m$, $0\le j<r$,
is related to the ordinary powers by an upper unitriangular
matrix, since the polynomials are monic of consecutive degrees.
The upper group $U$ and its character
$\psi_A(u)=\psi_F(\operatorname{tr}(A(u-1)))$ are therefore
unchanged. On the polynomial blocks $A$ has diagonal part
$\beta$ and first subdiagonal $1\otimes\ell_\beta$, with all
other entries zero. The last coefficient functional has degree
$-b_\beta$. We choose $z\in K^\times$ of valuation $b_\beta$,
possible since this number belongs to the value group of $K$.
In the $i$-th block use the new coordinate $x$ for the old
element $z^{-i}x$. Its weight is now $-ia$. The subdiagonal
map from block $i$ to block $i+1$ is
\[
                 x\longmapsto z^{i+1}\ell_\beta(z^{-i}x).
\]
It has shift $-a$, including the offset. The diagonal flags
in these coordinates are the transports of the powers flags by
$z^i$.

An entry in position $(i,j)$ has its old
degree increased by $(j-i)a$. In the recursion for the two
group lattices, each positive critical half index was a strict
boundary for $\mathfrak h$ and a weak one for $\mathfrak j$.
By the choice of $a$ no positive gap is crossed. On an upper
entry every equality at a boundary is now admitted in both
lattices, on a lower entry it is excluded in both. This applies
at each term of the recursion, since the offsets of two copies
change the degrees of all their internal slots by this same
amount. At the last centralizer index $a/2$, the upper entries
admit $\mathcal O_K$ and the lower entries admit only
$\mathfrak p_K$, since $ma<1/e_K$. On the diagonal there is
no change from the original positive index. Thus the strict
entry lattices above, on and below the diagonal are respectively
$\mathcal O_K+\mathfrak j,\mathfrak h,\mathfrak h$, and the
weak lattice has $\mathfrak j$ on the diagonal instead.
The block factors generate the resulting groups by elimination,
since every increment has positive shift. These statements apply
also to a scalar, with $\mathfrak h=\mathfrak j=\mathfrak p_F$.

The least positive shift in the weak lattice is at least $a$.
Consequently the linear perturbation
$\psi_F(\operatorname{tr}((A-\beta)(g-1)))$ is a character
there, since products of two increments have shift at least $2a$.
It is trivial on diagonal and lower blocks, and on upper
$\mathfrak j$ entries. On the adjacent upper field shear with
entry $x\in\mathcal O_K$ its value is
\begin{equation}\label{repeat:psi}
                      \psi_F(\ell_\beta(zx)).
\end{equation}
This is a nontrivial residual character, since the functional
$x\mapsto\ell_\beta(zx)$ has degree exactly zero. The old
character is the transferred character on diagonal blocks and
trivial on both radicals. This proves the asserted description
of $\chi_a$ on $H_a$, including
$\chi_a|_{H_m^1}=\theta_m$, the equal-weight repeated simple
character. On $U\cap H_a$ the old diagonal restrictions agree
with the powers characters by Lemma~\ref{com:row} and transport
by the field multipliers. Adding the perturbation gives
$\chi_a|_{U\cap H_a}=\psi_A|_{U\cap H_a}$.

\smallskip
\noindent\emph{Step 2. Multiplicity on the initial space (i).}
The quotient $J_a/H_a$ consists of the
$m$ diagonal copies of $J_1^1/H_1^1$. The commutator form is the
orthogonal sum of the individual forms, since the perturbation
extends to $J_a$. Thus the irreducible $J_a$-representation above
$\chi_a$ is unique. Each copy of it contains the character
$\psi_A$ of $U\cap J_a$ by the individual upper characters in
Lemma~\ref{com:row}, with the strict character on the upper
off-diagonal factors. It suffices to show that the resulting
eigenspace in $\Pi[\chi_a]$ injects into the twisted coinvariants.

Let $v_0$ be a nonzero vector in this eigenspace. The compact
projection $P_\theta$ onto $\Pi[\theta_m]$ fixes $v_0$. As a
module for $J_m^0$ this latter space has the form
$\kappa_m\otimes R$, where $R$ is a representation of
$\GL_m(k_K)$, possibly reducible. This follows by taking the
multiplicity space of the unique Heisenberg representation over
$\theta_m$. The vector $v_0$ is fixed by the strictly upper
$\mathfrak j$ shears. In that fixed space of $\kappa_m$ the
upper integral field shears act trivially by
Lemma~\ref{com:levi}. Thus $v_0$ belongs to the tensor product
of this fixed space with the eigenspace in $R$ for the
nondegenerate character
\[
     \lambda(1+X)=\psi_F\left(\ell_\beta
                           \left(z\sum_{i=0}^{m-2}X_{i,i+1}\right)\right)
\]
of the upper unipotent group over $k_K$. In this formula entries
are lifted to $\mathcal O_K$. We use the same notation for the
inflation to $I^+$, the inverse image of this group in
$\GL_m(\mathcal O_K)$.

Suppose $g\in U$ and
$\langle\Pi(g)v_0,v_0\rangle\ne0$. By simple-character
intertwining write
\[
           g=j_1 b j_2,\qquad j_i\in J_m^1,\quad b\in\GL_m(K).
\]
The map $P_\theta\Pi(b)P_\theta$ on $\kappa_m\otimes R$ is
of the form $A_b\otimes B_b$. Indeed the intertwining space
on $J_m^1\cap b^{-1}J_m^1b$ of the Heisenberg representation
has dimension one by \cite[(5.1.7)--(5.1.8)]{BK}, also recalled in
\cite[\S5.4]{SS4}. By Input~\ref{com:input}(iii) and
\cite[(5.2.1)(ii)]{BK} a nonzero
intertwiner $A_b$ of the compact extension exists on
$J_m^0\cap b^{-1}J_m^0b$. Its restriction spans that
one-dimensional space. Hence every matrix coefficient of
the compressed operator in the multiplicity variables is a
scalar times the same $A_b$, giving the factorization.
The projection $P_\theta$ commutes with $J_m^0$, so comparing
the actions on the larger intersection shows that $B_b$
intertwines the inflated $R$ there. In the null case one simply takes the
one-dimensional Heisenberg factor. The two $j_i$ act on the
Heisenberg factor only. The nonzero coefficient therefore gives
a nonzero matrix coefficient of $B_b$ between two
$\lambda$-vectors. In particular
\begin{equation}\label{repeat:intertwine}
 \lambda(h)=\lambda(bhb^{-1})\quad
                     (h\in I^+\cap b^{-1}I^+b).
\end{equation}

We verify what this forces on the leading map of $b$ in the
weights $-ia$. Write $s$ for its least shift. The subgroup
$I^+$ consists of $1+X$ with $K$-linear $X$ of strictly positive
shift. The degree-$a$ slots of such an $X$ are precisely the
adjacent upper residue entries. Indeed a field entry has
unshifted degree in $e_K^{-1}\mathbf Z$ and $ma<1/e_K$.
Write $N$ for the graded shift sending each block generator to
the next and the last to zero. It has degree $-a$, and
$\lambda(1+X)$ evaluates \eqref{repeat:psi} on the degree-zero
trace of $NX$. For a $K$-linear matrix $Y$ of shift at least
$a-s$, the elements $1+Yb$ and $1+bY$ are both in $I^+$.
Equation~\eqref{repeat:intertwine} says that the degree-zero
trace of $(\operatorname{in}_s(b)N-N\operatorname{in}_s(b))Y$
has trivial residual character. Here only the component of $Y$
of degree $a-s$ enters. The graded trace pairing between opposite
matrix slots of complementary degrees is perfect, since a
nonzero entry can be paired with its inverse times any residue
scalar. It follows that $\operatorname{in}_s(b)$ commutes with
$N$.

Every increment of $J_m^1$ has positive shift also in these
weights, since $1/e_K-(m-1)a>0$. Thus $g$ has the same leading
map as $b$. Since $gv=v$, a negative $s$ would force that
leading map to annihilate the first graded generator, hence
all generators by commutation with $N$. A positive $s$ is
impossible as well. For $s=0$ the leading map fixes the first
generator and is the identity. Hence $b\in I^+$, so
$g\in J_m^1 I^+$. Finally $g$ is upper block triangular in
the powers flag. Its diagonal blocks lie in $J_1^1$, its
upper entries in $\mathcal O_K+\mathfrak j$ and its lower
entries vanish. Thus $g\in J_a$.

The upper matrix coefficient of $v_0$ is consequently supported
on $U\cap J_a$. Its integral against $\psi_A^{-1}$ over every
sufficiently large compact open subgroup of $U$ equals
$\operatorname{vol}(U\cap J_a)\|v_0\|^2$. A vector in the
kernel of twisted coinvariants is a finite sum of twisted
translation differences and has zero such average on all
sufficiently large subgroups. This proves the desired injection.
Whittaker uniqueness gives exactly one Heisenberg copy and
a nonzero Whittaker functional on it, unique there up to scalar.

\smallskip
\noindent\emph{Step 3. Polynomial translations (ii).}
Reduction modulo $P$ is a homomorphism $T_a\to K^\times$. Given $x=g(\beta)\ne0$ with
$\deg g<r$, the diagonal blocks of $g(A)$ are multiplication by
$x$. The only other terms are the first carries in multiplication
by $g$ in the polynomial blocks. By the proof of
Lemma~\ref{align:carry} their shifts are at least
$\nu(x)+Q_\beta-a$, with the scalar case having no carries.
Thus $g(A)$ is a translation by $\nu(x)$, proving surjectivity.

In fact every $t\in T_a$ with evaluation $x$ has that same shift.
Its matrix is lower block triangular with diagonal $xI_m$, so
comparison of determinant valuations gives this assertion.
Consequently $R=(xI_m)^{-1}t-1$ is strictly lower triangular
of nonnegative shift. The distinct offsets modulo
$e_K^{-1}\mathbf Z$ make its shift at least
$1/e_K-(m-1)a>a$. Also
\[
            \nu([\beta,R])\ge -a ,
\]
since $t$ commutes with $A$ and $A-\beta$ has shift $-a$.
For a nonscalar line \eqref{align:crit} writes $R=R_0+R_1$
with $R_0$ a centralizer map of shift $>a$ and $R_1$ of
shift at least $Q_\beta-a>Q_\beta/2$. We apply
Lemma~\ref{align:membership} to $R_1$ with $s=Q_\beta-a$,
$z=Q_\beta$. This puts $1+R$ in $H_a$ by the recursion.
For a scalar all entries are already centralizer maps.
In either case the strict character is trivial on this lower
unitriangular element. This proves (ii), since a simultaneous
principal unit is in $J_a$. It also proves that $t$ preserves
the initial character space, by Lemma~\ref{vp:weak} or directly
from the action of $xI_m$ on the diagonal and the two radicals.

\smallskip
\noindent\emph{Step 4. Propagation to the meeting.}
For the test side we also use the companion of the corresponding
polynomial power.
At a predecessor $\gamma$ use the $P_\gamma$-expansion on both
modules with weight $b_\gamma-t$ at a moving cut $t$. The norm
at a change is independent of which expansion is used. Indeed
the minimal polynomial of the finer field is monic in
$P_\gamma$, with initial relation of full relative degree by
Corollary~\ref{align:relation}. Replacing successive powers of
this monic polynomial in the basis is triangular with filtered
inverse by Lemma~\ref{align:carry}. For the $m$-fold module the
graded relation is its $m$-th power, by multiplicativity. The
coefficient and last-column calculations therefore apply at
the change with all $m$ copies. The transferred strict
characters agree at the endpoint by the defining recursion
and the transport law \eqref{align:transport}. The same holds
for the weak groups by their weak boundary recursion.

At the meeting depth $y$ the graded relations of the two lines
are coprime, and so are their respective powers. If $D$ is the
test companion, the translations
$T=P_D(A)$ and $T'=P^m(D)$ are thus invertible on the graded
modules after the shift given by the degree of the evaluated
relation. In particular, if $P_D$ has block degree $s$ at
$\gamma$ and $w=b_\gamma-y$, the shift of $T$ is $sw$.
These translations remain norm translations back to the
initial cut. Within an interval the graded operator of
$P_\gamma(A)$ is a cyclic nilpotent shift toward the next
block on the finer side of the meeting. At the upper endpoint
of such an interval one uses the quotient by that shift.
An invertible homogeneous multiplication has invertible constant
coefficient there. All its higher terms acquire strictly higher
relative weight on returning to a smaller cut. At a change
this same assertion uses the quotient by the image of the
finer initial relation in the module defined by its power.
In the ordered finer blocks multiplication by that relation
moves each block to the next and kills the last. This verifies
the backward assertion across changes. In particular $T\in T_a$
with evaluation $P_D(\beta)$, and similarly on the other side.
At every stage a translation commuting with the companion has
the commutator bound of Lemma~\ref{vp:weak}, since the companion
differs from the repeated predecessor by a map of shift at least
minus the current cut. It therefore commutes with each strict
character projector.

The change of weights in \eqref{vp:factor} is
computed on all the polynomial blocks, including those in the
same power of the final relation. The shift change in position
$(i,j)$ is $(i-j)$ times the change of $b_\gamma-t$.
The diagonal and lower entries satisfying the later bound
still satisfy the earlier one. Upper, diagonal and lower
elimination gives the two factorizations in \eqref{vp:factor}
and the strict characters agree on the intersection by
direct-sum transfer and the common perturbation. The purely
group-theoretic projector identity \eqref{vp:propagate} now
applies to the successive stages. Its initial Whittaker row
is nonzero by (i), just proved.

The rectangular norm and flag argument also allows powers of
the two separating relations. For the polar calculation of
Lemma~\ref{dis:polar}, a failure of the degree estimate would
give a nonzero map intertwining the graded modules over the
common predecessor. B\'ezout's identity for the two coprime
powers forbids this. The same polar proof gives the two
rectangular volumes with determinant equal up to sign to the
resultant of the polynomial powers. Equivalently the shift
$sw$ multiplied by the first block's total dimension gives
the valuation of the determinant of $T$. This is minus the
shifted conductor by the structure function at $y$, since
$s$ is the total test dimension divided by $[F[\gamma]:F]$.
For products one uses multiplicativity, each inducing block
having this same distance from every block on the other side.
The grouped exchange in the proof of
Proposition~\ref{dis:slots} only interchanges such disjoint
blocks. Thus the reverse rectangle again exhausts the support
by the norm identity in Corollary~\ref{vp:analytic}.

\smallskip
\noindent\emph{Step 5. Character transport in the two graphs.}
Write $X,Y$ for the cyclic spaces of $A,D$
with starting vectors $1_X,1_Y$ and last coefficients
$\ell_X,\ell_Y$ in their ordinary powers bases. Let $L:Y\to X$
send $D^j1_Y$ to $A^j1_X$ for $0\le j<\dim_F Y$, and define
$L':X\to Y$ by interchanging the two modules. Both have
nonnegative shift by filtered monic division. On all but
the last vector in the relevant basis the two defects vanish.
On the last vector, substituting the monic relation of the
source into the target gives exactly
\[
 AL-LD=T1_X\otimes\ell_Y,\qquad
 DL'-L'A=T'1_Y\otimes\ell_X .
\]
This uses the full relation $P^m$ on $X$, including its
nilpotent part. In the first identity the two shifts are
$sw$ and $-sw-y$, so the defect has shift $-y$. The second
identity has the same bound by interchange.

Put $\Delta=A\oplus D$ and let
\[
 g_1=\begin{pmatrix}1&L\\0&1\end{pmatrix},\qquad
 g_2=\begin{pmatrix}1&0\\L'&1\end{pmatrix}.
\]
Since $\Delta$ differs from the repeated predecessor by a
map of shift at least $-y$, both shears are units of
$\mathcal R_y$. They preserve the strict and weak lattices.
For the strict character, Lemma~\ref{vp:weak}(i) gives
\begin{equation}\label{repeat:transport}
 \frac{\chi_{\Delta,y}(g(1+V)g^{-1})}{\chi_{\Delta,y}(1+V)}
    =\psi_F\bigl(\operatorname{tr}((g^{-1}\Delta g-\Delta)V)\bigr)
       \qquad(1+V\in H_y,\ g=g_1,g_2).
\end{equation}
The degree $-y$ of a defect allows a nontrivial character
on this intersection. For instance take the zero scalar
predecessor, $X=Y=F$, $A=\varpi_F^{-1}$, $D=0$ and $y=1$.
Then $L=1$ and $H_y=1+\varpi_F M_2(\mathcal O_F)$.
For $V=\varpi_F cE_{21}$ with $c\in\mathcal O_F$,
the ratio for $g_1$ is $\psi_F(c)$, since
$g_1^{-1}\Delta g_1-\Delta=\varpi_F^{-1}E_{12}$.

In the forward chart, after removing $T$ from the monic
frame, conjugate the lower shear of entry $z$ by $g_1$.
The lower coordinate $(1-zL)^{-1}z$ belongs to the strict
rectangle exactly when $z$ does, by the inverse substitution
and the bimodule property. There the original shear has
character one, so \eqref{repeat:transport} gives the factor
\[
   \psi_F(\operatorname{tr}((AL-LD)z))
        =\psi_F(\ell_Y(zT1_X)).
\]
This cancels the inverse Jacquet character from the exchanged
simple root, leaving the first evaluation on $T^{-1}$ as
in \eqref{vp:forward}.

In the other frame remove $T'$ and negate the upper variable.
The conjugated shear is
\[
 g_2\begin{pmatrix}1&-v\\0&1\end{pmatrix}g_2^{-1}
        =\begin{pmatrix}1+vL'&-v\\L'vL'&1-L'v\end{pmatrix}.
\]
Its upper coordinate $-(1+vL')^{-1}v$ is in the weak
rectangle exactly for $v$ in that rectangle. The two Levi
factors are $1+vL'$ and $(1+L'v)^{-1}$. The inverse Jacquet
character now equals
\[
  \psi_F(\ell_X(vT'1_Y))
       =\psi_F(-\operatorname{tr}((L'A-DL')v)).
\]
On the strict rectangle this is inverse to the character in
\eqref{repeat:transport} for the upper increment $-v$.
On the full weak rectangle retain this factor and the actions
of the two Levi factors, as in \eqref{vp:reverse}. In
particular the entire first-slot argument $1+vL'$ belongs to
the terminal weak group. The elimination characters, Jacobians
and the translation to the common joint flag are identical
for the two representations being compared.

\smallskip
\noindent\emph{Step 6. Comparison of the two sections (iii).}
By (i) the two initial $J_a$-modules are isomorphic and the
isomorphism can be scaled to identify the Whittaker functionals. By Schur's lemma
the actions of $T_a$ differ by a character, and by (ii) it is
inflated from a character $\xi$ on $K^\times/U_K^1$. We choose
matching initial vectors with nonzero Whittaker evaluation
after $T^{-1}$, and a test vector with nonzero evaluation.
Such vectors exist since the translations preserve the initial
spaces. After projection at the successive cuts the unshifted
first rows in the reverse integral remain equal by \eqref{vp:propagate}.
In the forward integral the evaluation after $T^{-1}$ is
unchanged by projection, since $T$ commutes with the projectors
and \eqref{vp:propagate} preserves the value at the identity.
The two forward values therefore differ by exactly
$\xi(P_D(\beta)^{-1})$. The common central and measure factors
cancel in \eqref{vp:ratio}, proving (iii).

\end{proof}

\begin{proposition}\label{dis:splitrepeat}
For every supercuspidal or unitary generic product whose
constituents have classes disjoint from the one under
consideration, replacement of $X_m(\chi)$ by $\Pi^\circ$
leaves the factors unchanged in either order, when the
constituents of the test have a common class.
\end{proposition}
\begin{proof}
The centers agree by Lemma~\ref{rect:repeated} and
\eqref{rect:inddet}. In the repeated type take the subspace
of the Heisenberg factor fixed by the strictly upper copy
entries of $J_m^1$. It is the tensor of the individual
Heisenberg spaces by the diagonal and opposite-slot
decomposition of \S\ref{com:sec}. Lemma~\ref{com:levi}
makes the upper integral field shears trivial on this subspace,
including over the field of two elements. In the finite
cuspidal factor take the line for the prescribed regular
upper character, using finite cuspidal genericity and
multiplicity one. The tensor just obtained has the strict
character in Proposition~\ref{dis:repeat}(i), so gives the
whole initial space by the weak irreducibility and multiplicity
assertion there.

For a product of supercuspidals of the same class we group
consecutive polynomial blocks according to the multiplicities
of its factors. The restriction of $\chi_a$ to each diagonal
group is the corresponding character of
Proposition~\ref{dis:repeat}(i). Indeed the offsets on each
group change by a common constant, and the adjacent field
shears retain the character \eqref{repeat:psi}. The preceding
cuspidal construction gives a vector for each such character.
For the lower parabolic of these groups of blocks, a section
supported on its product with $H_a$ is determined by the tensor
of these vectors at the identity and right transformation by
$\chi_a$. The two prescriptions agree on the intersection
because the lower off-diagonal character is trivial and the
modulus there is one. This gives occurrence also on the test
side for every product in the statement.

For $\Pi^\circ$ the groups of blocks are single copies and the
value at the identity ranges over the entire tensor product of
the diagonal Heisenberg spaces. The section space exhausts the
initial module by Proposition~\ref{dis:repeat}(i). On the two
spaces the diagonal weak groups act by the identical tensor of the
one-copy Heisenberg representations. All remaining entries
of $J_a$ already lie in $H_a$. This identifies the two weak
modules.

For $x=g(\beta)\ne0$ with $\deg g<\deg P$,
Proposition~\ref{dis:repeat}(ii) identifies the actions of
$g(A)$ and $xI_m$ on these modules. On the repeated type the action is
\[
           r_1(x)^m(\det\tau)(\Nr_{K/E}x)\,T_1(x)^{\otimes m}
\]
by \eqref{rect:Xprime} and Lemma~\ref{com:levi}. On the
parabolic section the modulus is one since every diagonal
determinant has the same absolute value. The $m-1$ ordinary
factors and the single altered factor give exactly the same
operator by Corollary~\ref{dis:variationfull}. Since every
$x\in K^\times$ has a representative $g$ of degree less than
$\deg P$, the translation quotient is trivial. Proposition~\ref{dis:repeat}(iii)
proves the result for the first slot. For the reverse slot
use the functional equation pairing the two orders at $s$
and $1-s$ with inverse additive characters. Returning to
$\psi_F$ costs only the central characters evaluated at $-1$
with exponents given by the opposite ranks. These agree for
the two replacements by the equality of centers above.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{dis:main}]
For unitary inputs replace each entry successively on the Weil
side by Lemma~\ref{dis:arithrepeat} and on the split side by
Proposition~\ref{dis:splitrepeat}. Each resulting pair of full
inputs remains disjoint. We apply Proposition~\ref{dis:simultaneous}
and multiplicativity to the two products. This gives
\eqref{dis:goal}. The matching exponents extend the result to
the variable $s$. Unramified twists on either side act by
translation of that variable, on the types by
\eqref{descent:internal} and \eqref{rect:formulaX}.
Thus the result holds also for nonunitary inputs. Finally,
changing the additive character multiplies both constants by
the same factor by the determinant and central character
identities. These choices depend only on the oriented orbit
and the multiplicity, by Corollary~\ref{dis:variationfull}
and Theorem~\ref{rect:formula}.
\end{proof}

\section{The one-copy phase in odd residue characteristic}\label{odd:sec}

For odd \(p\) we prove \eqref{dis:oddrow} and express its
homogeneous phase by a determinant over \(\mathbf F_p\).
Each change of rectangular polarization contributes a coefficient
on each diagonal space. The two terminal Weil operators cancel
these coefficients. We evaluate the determinant on the totally
wild components here. Section~\ref{gr:sec} uses the same
determinant for the ground-field comparison in \eqref{dis:graded}.

We denote the disjoint full lines of \S\ref{dis:sec} by
\(A,B\), their ranks by \(m=n_A,n=n_B\), and the corresponding
supercuspidals by \(\pi_A,\pi_B\). Thus the second entry
of the Rankin--Selberg pair is \(\pi_B^\vee\). Write
\[
 y_A=P_B(\beta_A)^{-1},\qquad
 y_B=\big((-1)^m P_A(\beta_B)\big)^{-1},
\]
where \(P_i\) is the monic polynomial of the actual field
multiplication \(\beta_i\). For each nonzero coefficient we use
the class of \(\operatorname{ph}(z)=z/|z|\) in \(\mathscr C\).
Positive measure factors and values of characters of finite
\(p\)-groups thus drop out. Quadratic signs and fourth roots
of unity remain.

\subsection{Local preliminaries and the two sections}

We subdivide the scale so that the two field uniformizers have
shifts divisible by four, the separating depth is \(2h\) with
\(h\ge2\) integral, and all defining depths are even integers.
For each \(j\in\mathbf Z\) we add \(j\) to the weights of the first
line. At this offset \(\mathfrak a_i\), \(i\in\mathbf Z\), denotes
the lattice of maps of degree at least \(i\), and
\(\beta=\beta_A\oplus\beta_B\). We use the matrix slots of \S\ref{vp:sec}
with these shifts.

\begin{lemma}[Whittaker normalization and graded centralizers]
\label{odd:input}
Let \(\pi_A,\pi_B\) be as above, with \(m,n\ge1\), possibly equal.
\begin{enumerate}
\item For the opposite normalized inductions to \(\GL_{m+n}(F)\),
the raw intertwiners \(J_{-|+},J_{+|-}\) in trace-dual measures
are regular and adjoint on the unitary axis. At relative parameter
zero the Jacquet integrals for the same Levi functionals satisfy
\[
 \lambda_+J_{+|-}=\omega_{\pi_B}(-1)^m
         \gamma_F(1,\pi_A\times\pi_B^\vee,\psi_F)\lambda_-.
\]
The product \(\pi_A\times\pi_B\) is irreducible. For the mirabolic
subgroup \(R_{m+n}\) fixing the last coordinate row,
\[
 W\in\mathcal W(\pi_A\times\pi_B,\psi_F),\quad
 W|_{R_{m+n}}=0 \quad\Longrightarrow\quad W=0 .
\]
\item Let \(j\in\mathbf Z\) and \(s\in\mathbf Z_{>0}\).
The assertions below hold on either individual line and,
for \(s\ge h\), on their sum. Let \(\delta\) be the coarser term at
depth \(2s\), so \(Q_\delta>2s\) and
\(\deg(\beta-\delta)\ge-2s\) on the space in question.
Put \(D=F[\delta]\) and \(w=b_\delta-2s\).
The degree-\(s\) symbol of every \(U\in\mathfrak a_s\) with
\([\beta,U]\in\mathfrak a_{-s}\) is linear over
\(\operatorname{gr}D\). For \(D\)-linear lifts \(U,V\) of degree
at least \(s\) the commutator character is
\[
 \psi_F\!\left(\ell_\delta\!\left(
       \operatorname{tr}_{D}(C_\delta[U,V])\right)\right),
 \qquad \operatorname{in}_w C_\delta=\operatorname{in}_w P_\delta(\beta),
\]
where \(C_\delta\) is the last-coefficient projection of
\(\beta-\delta\), given by \eqref{align:projection} divided by
\(\kappa\).
At a change this symbol generates the next graded field over
\(\operatorname{gr}D\) on each line. For \(0<s<h\) the individual initial centralizers
commute with the separating symbol. These assertions hold also
for each pair of interior lines over a factor \(M\) of
\eqref{dis:resultant}, with the corresponding scale and trace
character.
\end{enumerate}
\end{lemma}
\begin{proof}
The unsigned block permutation and the tensor flip identify the
opposite induction with the switched upper induction. For (i), Corollary~\ref{vp:analytic} gives regularity,
adjointness and the formula with the indicated sign. The block
exchange is the one in \eqref{vp:lc}. Disjointness excludes an
unramified twist between the inducing representations. Their
singleton segments are unlinked, giving irreducibility by
\cite[Th.~4.2]{Zel}. The Whittaker realization is admissible
and finitely generated, with twisted coinvariants of dimension
one. Mirabolic injectivity follows by specializing the Kirillov
model theorem of Matringe and Moss \cite{MM} to complex coefficients.
Their proof uses separation by Whittaker functions and the
adjacent-rank functional equation.

For (ii), \([\delta,U]\in\mathfrak a_{-s}\), so
\eqref{align:crit} gives a \(D\)-linear lift modulo
\(\mathfrak a_{s+1}\). For scalar \(\delta\) this is immediate.
On two such lifts the exponent of the commutator character is
\(\operatorname{tr}_F((\beta-\delta)[U,V])\) by
Input~\ref{com:input}. Choose \(\kappa\in D^\times\) of valuation
\(-b_\delta\). With \(\ell_\delta\) the last coefficient in the powers
basis, put \(C_\delta=\kappa^{-1}s_\delta(\beta-\delta)\).
By \eqref{align:projection} this is independent of \(\kappa\).
For a rank-one entry
\(u\otimes\ell_\delta(t\,\cdot)\) paired with the opposite
\(D\)-linear entry \(x\), the trace is \(\ell_\delta(t x u)\).
Summing and using \eqref{align:projection} gives the displayed
character. Since the last coefficient has degree \(-b_\delta\),
only the degree-\(w\) part of \(C_\delta\) can contribute.
The last-column calculation \eqref{align:lastcol} and the proof of
Proposition~\ref{align:full} identify it with the stated return.
Corollary~\ref{align:relation} gives the graded extension at a
change. Below separation the intervening graded field extensions
contain the separating symbol, so linearity over the finer field
implies commutation with that symbol. The coefficient restriction
at the end of \S\ref{vp:sec} gives the assertions on interior lines.
\end{proof}

For \(j\in\mathbf Z\) let \(X_j,Z_j\) denote the lower and
upper weak rectangles at
the half index \(h\) of Lemma~\ref{dis:support}(ii).
Put \(X=X_j/X_{j+1}\), \(Z=Z_j/Z_{j-1}\). Let \(d\) be the tensor
of the two individual powers vectors of Lemma~\ref{com:row}.
In the lower chart let \(f_j\) be \(d\) on \(X_j\) and zero elsewhere.

\begin{lemma*}[Adjacent offsets]
The strict rectangles are \(X_{j+1}\) and \(Z_{j-1}\). The quotients
\(X,Z\) are perfectly paired. On sections for the transition from
\(j\) to \(j+1\), their actions are translation and multiplication
by the corresponding characters.
\end{lemma*}
\begin{proof}
In the lower direction the weak summand of
index \(t\ge h\) at \(j+1\) has bounds \(t+1,1-t\) at \(j\) on
degree and commutator degree. In a strict summand of index
\(i>h\) the bounds are \(i,1-i\). The actual degrees have the
same parity since the prime shifts are even. Thus one bound
improves by one, giving the weak summand at \(t=i\) or \(i-1\).
The opposite rectangle uses the negative offset. Lemma~\ref{dis:polar}
now pairs \(X\) with \(Z\) perfectly.
The transition space consists of functions on \(X\) with values in
the tensor product of the two diagonal Heisenberg spaces.
Lower shears translate the argument. For the upper action,
triangular factorization of a lower times an upper shear
changes the lower coordinate by terms containing at least three
weak increments. The product of two terms of weak indices
\(i,k\ge h\) has degree at least \(i+k\) and commutator degree
at least \(\min(i-k,k-i)\ge1-i-k\), hence is strict. The
diagonal factors therefore act by strict characters, with product
the commutator value. For a strict upper shear this is one.
Diagonal weak elements act on coefficients and fix the lower
coordinate modulo \(X_{j+1}\).
\end{proof}

Let \(w\) be the block permutation and \(M=T_wJ_{-|+}\).
In the reversed chart we use \(g\mapsto (Mf_0)(gw^{-1})\)
with the tensor flip understood.

\begin{lemma*}[The two initial evaluations]
The forward and reversed sections start at offsets zero and one,
respectively, up to positive scalars. One can choose a translate
\(g_0\) carrying \((1,1)\) to the first vector with both evaluations
nonzero. Their quotient, forward over reverse, has the phase of
\(\omega_{\pi_B}(-1)^m\Gamma_F(\pi_A,\pi_B)\).
In either chart the evaluation can be kept nonzero through
any finite sequence of successive subdivisions.
\end{lemma*}
\begin{proof}
At \(j=0\) the same factorization with a strict upper variable
gives \(\operatorname{vol}(X_0)d\) on \(Z_{-1}\) for the opposite
intertwiner. By Lemma~\ref{dis:polar} its relative squared norm
there, \(\operatorname{vol}(X_0)\operatorname{vol}(Z_{-1})\),
exhausts the norm. Thus the switched section starts at index
\emph{one} in the opposite order.
Evaluation after translation by \(g_0w\) is switched evaluation
at \(g_0\). By Lemma~\ref{odd:input}(i) the phase of the forward
evaluation divided by the reverse one is that of
\(\omega_{\pi_B}(-1)^m\Gamma_F(\pi_A,\pi_B)\).
Indeed the composition of intertwiners is a positive scalar, and
the disjoint \(\gamma\)-factor changes by a positive multiplier
from \(1\) to \(1/2\).

There is a \(g_0\) carrying \((1,1)\) in the two fields to the
first vector and giving nonzero evaluations. Indeed, let \(g_*\)
be any matrix carrying this column to the first vector. For the induction \(\pi\),
the function \(g\mapsto\lambda_+(\pi(g g_*)f_0)\) is nonzero by
irreducibility. Its restriction to the first-column stabilizer is
nonzero by mirabolic injectivity. Indeed the automorphism
\(g\mapsto w_0\,{}^tg^{-1}w_0\), with \(w_0\) the reversal
matrix, interchanges this subgroup and the last-row mirabolic.
It carries the upper unipotent character to its inverse,
again nondegenerate. The intertwining
identity gives reverse nonvanishing there. In the subdivision
of \(X_j\) into cosets of \(X_{j+1}\), some summand has nonzero
evaluation. Right translation of \(g_j\) by its lower shear
gives \(g_{j+1}\) and preserves the old constant section.
This procedure reaches any prescribed terminal offset in either
chart.
\end{proof}

The \emph{evaluation flag} at \(j\) consists of the successive
spans of the columns of \(g_j^{-1}\).

\subsection{Putting the evaluation flag into powers coordinates}

At the current offset write \(\mathfrak h_i,\mathfrak j_i\)
for the strict and weak sums starting in degree \(i\), as in
Lemma~\ref{com:volume}, with the coefficient \(\beta\).
The strict sum is used for \(i>h\), the weak one for \(i\ge h\).

\begin{lemma*}[Polarity and normalization]
For \(i>h\) ordinary trace polarity gives
\begin{equation}\label{odd:polar}
        \mathfrak h_i^\perp=\mathfrak a_{1-i}+[\beta,\mathfrak j_i].
\end{equation}
At every cut \(i\ge h\) the weak group normalizes the strict
character above the cut.
\end{lemma*}
\begin{proof}
Write \({}^\circ\) for the polar under
\(\psi_F\operatorname{tr}([\beta,X]Y)\). The weak and strict
summands in degree \(j\) are
\(\mathfrak a_j\cap\mathfrak a_{j+1}^{\circ}\) and
\(\mathfrak a_j\cap\mathfrak a_j^{\circ}\), respectively.
The ordinary trace polar of the right side of \eqref{odd:polar} is
\[
 \mathfrak a_i\cap
     \bigcap_{j\ge i}(\mathfrak a_j^\circ+\mathfrak a_{j+1}).
\]
The computation can be made modulo the radical of the
commutator form, which every commutator polar contains.
Each strict summand belongs to the intersection by nesting.
Conversely, a remainder there in \(\mathfrak a_j\) is the
sum of an element of \(\mathfrak a_{j+1}\) and an element
of \(\mathfrak a_j^\circ\), necessarily in \(\mathfrak a_j\)
as well. Subtracting this strict summand raises the degree.
For sufficiently large \(j\) all of \(\mathfrak a_j\) is
strict. Taking ordinary trace polars again proves the formula.

A weak element \(1+Q\) at the cut normalizes the strict character
above it. The product bound proves the multiplier property.
We apply Lemma~\ref{com:conj} to the common term and insert the
linear perturbation. The remaining trace on a strict increment
\(Y\) is that of \([\beta,Q]Y(1+Q)^{-1}\), trivial by polarity.
At the bottom index \(h\) we use \eqref{odd:polar} at \(h+1\)
for the deeper summands of \(Q\). The remaining weak summand
has commutator degree at least \(-h\) and the strict increment
has degree at least \(h+1\), giving the same conclusion.
If the graded pieces of the shifted chain are unequal, we add copies
at the missing shifts to make a uniform period for the coarser
defining term and extend the multiplier by the identity.
The test on each added slot follows from the same product bound.
Restriction to the original summands gives the identity.
\end{proof}

\begin{lemma}\label{odd:frame}
After a change by a weak element of increment degree at least
\(h\), and unit upper triangular column operations, the columns
of \(g_j^{-1}\) are consecutive powers on one vector for
\[
                  T=T_A\oplus T_B,\qquad T-\beta\in\mathfrak a_{-h}.
\]
\end{lemma}
\begin{proof}
The flag character and the strict character agree on the strict
intersection with the upper group of the columns by nonvanishing
of the evaluation. On a sufficiently deep intersection the
linear rule and trace duality give an operator \(T\) with ones
on the subdiagonal, zeros below it in this flag and
\(T-\beta\in\mathfrak a_{-i}\). Indeed
the annihilator of the strictly upper algebra is the upper
triangular algebra, and the trace polar of \(\mathfrak a_{i+1}\)
is \(\mathfrak a_{-i}\).

We descend from this index \(i\) through \(h+1\).
At the start of a step let
\(\mathfrak n\) denote the strictly upper algebra in the
current flag, and let \(E_0=T-\beta\in\mathfrak a_{-i}\).
We use ordinary trace polars with respect to \(\psi_F\).
The lattice for the trace test will be
\[
             \mathcal H_i=\mathfrak h_i+\mathfrak a_{i+1}.
\]
We claim
\begin{equation}\label{odd:enlarged}
 \mathfrak n\cap\mathcal H_i
   =(\mathfrak n\cap\mathfrak h_i)+
                  (\mathfrak n\cap\mathfrak a_{i+1}).
\end{equation}
This intersection identity uses the cyclic flag of \(T\).

In fact take the defining term \(\delta\) with preceding and
current indices \(\rho<2i\le R\). Put \(s_0=\max(i,\rho)\).
Then \(\deg(T-\delta)\ge-s_0\) and \(R-s_0\ge1\).
We use the construction of \eqref{com:transport} with \(T\) in
place of the final multiplication, \(s_0\) as error index,
and the first flag vector as cyclic vector. The subdiagonal
ones make the consecutive powers a basis with the same flag.
The construction needs only this cyclicity and the error bound.
It gives an adapted \(F[\delta]\)-basis \(z_j\), each a monic
polynomial of degree \(j[F[\delta]:F]\) in \(T\) applied to
the first vector, and a transport \(U\) with
\[
 \deg(U-1)\ge R-s_0,\qquad \deg[\delta,U]\ge-s_0.
\]
It fixes the \(z_j\) and carries the field blocks on them to
the consecutive blocks of the flag. Here we use the rectangular
critical estimate \eqref{align:crit} in this construction on
the shifted chain.

For \(X\in\mathfrak n\cap\mathcal H_i\) its degree-\(i\)
part is linear over the graded field of \(\delta\).
Indeed only the strict summand at \(i\) can contribute.
Its commutator with \(\delta\) has degree at least \(1-i\),
since \(\deg(\beta-\delta)\ge-\rho\), and the critical bound
puts its noncentralizing remainder in degree
\(R+1-i\ge i+1\). For a scalar \(\delta\) the linearity
is automatic. Moreover \(Xz_j\) belongs to the span of the
preceding flag blocks, since \(z_j\) is their next first
column modulo that span. Those completed blocks have graded
span exactly the preceding field blocks because \(U\) is
the identity on grades. The initial map is therefore a sum
of strictly upper field entries. We lift each entry to a
field-linear block \(B\) of degree at least \(i\), using
adaptedness. Its transport \(X_B=UBU^{-1}\) is strictly
upper in the flag and has the same initial map. Also
\(\deg[\beta,X_B]\ge i-s_0\ge1-i\), so \(X_B\in\mathfrak h_i\).
Subtracting the lifts leaves a strictly upper element of
\(\mathfrak a_{i+1}\), proving \eqref{odd:enlarged}.
At a scalar endpoint the argument uses individual entries and \(U=1\).

On these lifts the strict character is
\(\psi_F(\operatorname{tr}(\beta X_B))\).
Indeed \(1+B\) has trivial character for the repeated
\(\delta\)-line and \(\operatorname{tr}(\delta B)=0\).
We apply Lemma~\ref{com:conj} and then the linear change from
\(\delta\) to \(\beta\). The multiplier condition in that
lemma follows on each strict summand at \(j\ge i\) from
\(j-s_0\ge1-j\). Agreement with the flag character now says
that \(E_0\) annihilates each such lift. It already annihilates
\(\mathfrak a_{i+1}\) by degree. Thus it annihilates all of
\(\mathfrak n\cap\mathcal H_i\).

By duality and \eqref{odd:polar},
\[
 \begin{aligned}
 E_0&\in\mathfrak n^\perp+\mathcal H_i^\perp,\\
 \mathcal H_i^\perp
   &=\bigl(\mathfrak a_{1-i}+[\beta,\mathfrak j_i]\bigr)
                                         \cap\mathfrak a_{-i}.
 \end{aligned}
\]
Indeed the intersection with a vector subspace is a saturated
submodule of the lattice and hence a direct summand over
\(\mathcal O_F\). A trace functional taking values there in
\(\mathfrak p_F\) extends to one taking values in
\(\mathfrak p_F\) on the lattice, with the difference vanishing
on the vector subspace. The ideal \(\mathfrak p_F\) occurs
because the character has conductor one and the intersection
is stable under \(\mathcal O_F\).
In particular write
\[
    E_0=N+E_1,\qquad
    E_1=Z_0+[\beta,Q]\in\mathfrak a_{-i},\qquad
    Z_0\in\mathfrak a_{1-i},\quad Q\in\mathfrak j_i ,
\]
with \(N\in\mathfrak n^\perp\) upper triangular. Replacing
\(T\) by \(T-N\) preserves the subdiagonal and the zeros
below it. The intersection with \(\mathfrak a_{-i}\)
ensures \(\deg[\beta,Q]\ge-i\), a bound that need not
follow from membership of \(Q\) in the weak sum alone.
We conjugate this operator and its flag by \(1+Q\). Its new
error is
\[
  (1+Q)(T-N)(1+Q)^{-1}-\beta
                 =(Z_0+QE_1)(1+Q)^{-1}\in\mathfrak a_{1-i}.
\]
Indeed \(\deg(QE_1)\ge i-i=0\). The weak conjugation
normalizes the strict character, preserving the hypothesis
on the flag for the next step. This gives the error bound
\(-h\) upon completing the descent.

Finally write the error as \(D+C\), with \(D\) diagonal by
the two lines and \(C\) off-diagonal of degree \(b\ge-h\).
We solve \([\beta,Q]=C\) off the diagonal. The inverse estimate
in Lemma~\ref{dis:polar} gives \(\deg Q\ge b+2h\), so
\(Q\) satisfies both weak tests at \(h\). The new error is
\((D+Q(D+C))(1+Q)^{-1}\), congruent to \(D\) modulo
\(\mathfrak a_{b+h}\). Iteration converges because \(h>0\)
and the increments tend to zero. The limiting weak change
leaves a block diagonal operator, and the subdiagonal ones
allow passage to powers by unit upper triangular operations.
\end{proof}

\subsection{The symplectic space seen by the section}

Let \(V_i=J_i^1/H_i^1\) on each full line, with the subscript
denoting its label. Write \(V_i^{\ge h}\) for the image of the
weak lattice at the cut.

\begin{lemma*}[The symplectic quotient]
The symplectic space acting on the
sections modulo strict scalars is
\begin{equation}\label{odd:space}
           V_A^{\ge h}\oplus V_B^{\ge h}\oplus X\oplus Z.
\end{equation}
The transported upper spaces impose eigenconditions on the
evaluation, unchanged up to \(p\)-power scalars by the weak
change of frame.
\end{lemma*}
\begin{proof}
We remove the individual strict summands already acting by scalars,
including any at degree \(h\). At degree \(s\ge h\) we lift the
initial map in the centralizer of the coarser term \(\delta\)
of Lemma~\ref{odd:input}(ii) by the critical bound.
The difference has degree at least \(s+1\) and commutator degree
at least \(-s\), hence is strict. On the lifts the commutator
character is
\[
       \psi_F\bigl(\operatorname{tr}((\beta-\delta)[U,V])\bigr).
\]
The centralizer part cancels by the determinant and all higher
products have positive trace degree. Distinct degrees are
orthogonal since a lift at \(s\) has commutator degree at least
\(-s\). These lifts span by removing successive leading terms.
The radical of each layer is the commuting algebra of its
graded symbol by opposite-slot trace duality. Quotienting by
these radicals gives the orthogonal sum in \eqref{odd:space}.
In the separating cross slots the radical is zero by coprimality.

The upper spaces in the transported powers flags lift to actual
eigenconditions on the evaluation. Indeed apply
\eqref{com:transport} to \(T\) with error at least \(-2s\)
and critical bound \(>2s\). For a centralizer lift of degree
\(s\) the transported lift differs by a map of degree
\(\ge s+1\) and commutator degree \(\ge-s\), hence is unchanged
in the quotient. The earlier weak change acts trivially on the
quotient too. Its possible change of a scalar has \(p\)-power
order.
\end{proof}

For the dimension calculation a \emph{string} is the ordered
list of independent successive powers of the return symbol on
one cyclic generator over the graded coarser field, modulo the
previously completed strings. If two strings start in the same
adjusted degree, we call the equality a \emph{tie}. Their joint
cyclic generator is then the pair of starting vectors. The
ordered construction below gives the adjusted degrees explicitly.

\begin{lemma*}[The upper Lagrangian]
In each layer of \eqref{odd:space}, the upper image in the
powers flag is Lagrangian. With the individual lower factors
fixed, the joint upper character selects a single line of
evaluation rows.
\end{lemma*}
\begin{proof}
Consider one string, or the joint cyclic list at a tie.
Let \(l\) be the order of \(2s\) modulo the value group
of the coarser field. If \(s\) is outside the group generated by
\(2s\) modulo those values there are no internal slots.
Otherwise \(l\) is odd, and the allowed differences of column
and row indices are \((l+1)/2\bmod l\). In this count only, \(m\ge0\) and \(\delta_0\in\{0,1\}\)
denote the quotient and remainder of the list length on division
by \(l\). The remainder \(1\) allows a zero symbol in a tie
when \(l>1\). For length \(ml+\delta_0\) the counts over the
residue field are
\[
\begin{array}{c|ccc}
 &\text{all}&\text{commuting}&\text{strictly upper}\\ \hline
 &m^2l+2m\delta_0&m&m(ml-1)/2+m\delta_0 .
\end{array}
\]
For \(l=1\) include the full length in \(m\).
For instance put \(d=(l+1)/2\). With \(l>1\) the strictly
upper count is the sum of \(ml+\delta_0-d-jl\) for
\(0\le j<m\), and for \(l=1\) it is \(\binom m2\).
The extra column in a tie contributes \(m\) positions in
each direction to the unrestricted count. A commuting map is
multiplication on each cyclic
field factor. The exceptional zero line has no self-slot for
\(l>1\), and a strictly upper commuting map kills the cyclic
generator and vanishes. The upper image is isotropic since
a product of two strictly upper matrices has zero first
superdiagonal in a companion basis. Between distinct strings
one whole direction is upper, paired perfectly with the other
after quotient by the radical. Completed prefixes can be split
by invariant graded complements since the symbol algebra is
a graded field or a product of two coprime graded fields.
Changing a generator by earlier columns leaves the flag
unchanged.

Thus the upper image in each layer is Lagrangian. The same holds
on each individual line, also below \(h\). We keep the individual
vectors fixed in the lower orthogonal factors. The two sections
then lie in a single irreducible Heisenberg space for
\eqref{odd:space}. The actual nonzero evaluation is an eigenrow
for the joint upper Lagrangian \(L\). Its projector has trace
one, since only the identity displacement has nonzero trace.
On the discarded layers the terminal multipliers centralize
the initial maps by Lemma~\ref{odd:input}(ii), so their
homogeneous operators are the identity.
\end{proof}

\subsection{The ordered flags and the terminal multipliers}

Let \(E=F[\gamma]\) be the common approximation field at
separation, \(P=P_\gamma\), \(b_0=[E:F]\) and
\(\mathcal E=\operatorname{gr}E\). Write \(-\omega\) for the
return weight of \(P\), and \(c_A,c_B\) here for the two
symbols of that weight. They are unchanged by
Lemma~\ref{odd:frame} since \(-h>-2h\). In this calculation put
\[
 \begin{gathered}
 C_i=\mathcal E[c_i],\qquad p_i=\min_{\mathcal E}(c_i),\qquad
 e_i'=\deg p_i,\qquad q_i'=[\operatorname{gr}K_i:C_i],\\
 a=p_B(c_A),\qquad b=p_A(c_B).
 \end{gathered}
\]
A zero symbol has polynomial \(Y\). The two relations are
coprime, so \(a,b\) are invertible. The primes on \(e_i',q_i'\)
distinguish these dimensions from ramification indices and
residue cardinalities.

For \(i=A,B\), let \(z_i\) be the corresponding component of the
straightened starting column. It is cyclic since the joint column
is cyclic. For \(0\le k<e_i'q_i'\), let \(Q_k^i\) be a monic
polynomial of degree \(kb_0\) maximizing the unshifted degree
\(\nu_k=\deg Q_k^i(T_i)z_i\). At \(k=e_i'q_i'\) we use the monic
annihilator. Write \(d_k=\nu_k+k\omega\) below the annihilator.

\begin{lemma*}[The opposite multiplier]
The values \(d_k\) are constant on each successive string of
length \(e_i'\) and increase strictly between strings. At each
boundary \(k=ue_i'\), \(0\le u\le q_i'\), on the opposite side \(i'\),
\begin{equation}\label{odd:opposite}
         \operatorname{in}_{-k\omega} Q_k^i(T_{i'})
                                =p_i(c_{i'})^u .
\end{equation}
\end{lemma*}
\begin{proof}
The adapted basis argument of \eqref{com:transport} gives these
maxima and the powers within each field block. The values \(d_k\)
are nondecreasing by multiplication by \(P\). At a boundary
\(k=u e_i'\) the earlier graded span is stable under \(c_i\).
The next initial vector gives \(e_i'\) independent powers modulo
that span, because \(C_i\) is a graded field. The monic choices
\(P^t Q_k^i\) for \(0\le t<e_i'\) therefore give \(d_{k+t}=d_k\)
and cancellation by the monic relation gives a strict increase
at the next boundary.

To compute the multiplier, expand the next boundary polynomial as
\(P^{e_i'}Q_k^i+\sum_{l<k+e_i'}R_l Q_l^i\), \(\deg R_l<b_0\).
Adaptedness implies
\[
   \deg R_l(\gamma)-l\omega
              \ge -(k+e_i')\omega+d_k-d_l .
\]
All earlier strings disappear on the opposite leading grade.
The coefficients in the current string give its unique monic
relation. Induction proves \eqref{odd:opposite}, including the
annihilator. The same computation applies to the original
multiplications.
\end{proof}

For \(i=A,B\) and \(0\le u<q_i'\), let \(w_{i,u}\) be the
initial vector starting string \(u\), taken modulo the completed
span. We call this class the \emph{mark} of the string. Put
\(d_{i,u}=\deg w_{i,u}+u e_i'\omega\). At offset \(j\) the
two increasing lists of adjusted degrees are \(d_{A,u}+j\)
and \(d_{B,v}\). A tie is precisely an equality
\(d_{A,u}+j=d_{B,v}\), \(0\le u<q_A'\), \(0\le v<q_B'\).

\begin{lemma*}[Merging the flags]
The adjusted degrees order the two lists of marks independently
of the choice of straightening. When strings \(u,v\) tie, their
joint mark is
\begin{equation}\label{odd:marks}
                       (a^v w_{A,u},b^u w_{B,v}).
\end{equation}
The individual lists of marks are preserved through the successive
subdivisions and the reversal of charts.
\end{lemma*}
\begin{proof}
In the merged list, after \(u,v\) completed strings, the next
columns come from the monic products
\(P^t Q_{u e_A'}^A Q_{v e_B'}^B\), followed by the powers within
each field block. Here \(t\) runs from zero to one less than
the length of the next string, or the sum of both lengths at
a tie. Equation~\eqref{odd:opposite} gives the earlier
of \(a^v w_{A,u}\) and \(b^u w_{B,v}\), or at equality the pair
in \eqref{odd:marks}.
At equality the first \(e_A'+e_B'\) powers are independent by
coprimality. At each higher layer refine these flags by the same
construction inside the \(E\)-lines. The completed spans are
stable under the coarser fields, and the leading return is the
common one since \(-2h>-2s\) there.

The individual lists are constant during the calculation.
We compare the two straightened frames of adjacent offsets
at \(j+1/2\). The two straightenings and the subdivision
shear have increments of degree at least \(h-1/2>0\) there.
Such a change, and unit upper triangular operations, preserve
the initial class of a column of maximal degree modulo the
preceding span. There are no ties at the half-integer. The side of
the next string is determined by its first nonzero component
modulo the two completed spans. Its length is determined by
that side, and dividing by the known opposite multiplier in
\eqref{odd:marks} recovers its individual mark modulo the
completed span on that side. This suffices since the span is
stable under the symbol and hence under this multiplier and
its inverse. Changing a representative only adds previous
columns to the subsequent powers in the same string. Continue
inductively. At the junction use \(-1/2\), identifying the two
frames by the swap. Both possible first shears have the same
positive bound there. The starting components have leading
values \(1,1\) by the choice of \(g_0\).
\end{proof}

\begin{lemma*}[The ends of the two charts]
At the forward end the individual second flag is recovered with
its marks and the first multiplier is \(y_A\) modulo principal
units. The reverse end recovers the first flag with multiplier
\((-1)^m y_B\) on the second line. Each pair of strings ties
at exactly one integer offset.
\end{lemma*}
\begin{proof}
In the forward direction write a contributing translate, with
row blocks of lengths \(n,m\) and column blocks of lengths
\(m,n\), as \(g_j=\left(\begin{smallmatrix}C&D_0\\
 E_0&F_0\end{smallmatrix}\right)\). Direct multiplication gives
\[
 w\begin{pmatrix}1&Y\\0&1\end{pmatrix}g_j
   =\begin{pmatrix}R_A&F_0\\0&R_B\end{pmatrix}
       \begin{pmatrix}1&0\\ T_0&1\end{pmatrix},
 \quad
 \begin{aligned}
 R_A&=E_0-F_0T_0,\\
 Y&=(D_0T_0-C)R_A^{-1},\\
 R_B&=D_0+YF_0 .
 \end{aligned}
\]
Here \(T_0\in X_j\) is the chart variable. Before straightening
write \(g_j^{-1}e_1=(1,z_B^{(j)})\). The identity gives
\(R_B(z_B^{(j)}+T_0(1))=1\) on the second field. At a nonzero
integrand \(R_B\) is an upper unipotent times a field multiplier
times a principal type element by the one-copy Whittaker
construction. The input is primitive of leading value one and
the unipotent fixes the first vector. Thus the multiplier has
shift zero and leading value one. In particular
\(|\det R_B|=1\).

All \(g_j\) lie in a compact set of invertibles, since the
increments are in \(X_0\). The bounded matrix \(R_A\) now has
determinant of fixed absolute value, since
\(|\det R_A\det R_B|=|\det g_j|\) and the subdivision shears
have determinant one. Hence its inverse is bounded,
and so are \(R_B,R_B^{-1}\) by the same formulas. Since \(X_j\)
shrinks to zero, these bounds at one contributing point extend
to the whole terminal chart for large \(j\). The differential
is \(dY=R_B\,dT_0\,R_A^{-1}\). Uniform local constancy gives
the value at zero times a positive measure and modulus factor.

At zero the first \(n\) columns of \(g_j^{-1}\) are
\(\binom{-E_0^{-1}F_0}{1}R_B^{-1}\).
The graph has positive shifted degree at this end. Since
\(R_B\) is upper unipotent times principal, these columns
recover the individual second flag with precisely its marks.
The reverse end recovers the first flag. Thus the two constant
lists are the original lists, and each pair of strings ties at
exactly one integer offset.

Let \(W_j\) denote the weak change of frame and \(C_j\) the bottom
\(m\) rows of \(g_j\). For \(R_A'=C_jW_j^{-1}\binom{1}{0}\)
one has \(R_A^{-1}R_A'=(W_j^{-1})_{AA}+o(1)\in J_A^1\)
at this end, since the lower block tends to zero.
The first column after eliminating the second flag uses
\(Q=\det(X-T_B)\), so \(R_A'Q(T_A)z_A=1\).
By \eqref{odd:opposite} the leading term of \(Q(T_A)z_A\)
is that of \(P_B(\beta_A)\). Thus the first multiplier is
\(y_A\) modulo principal units. At the reverse end the multiplier
is \(P_A(\beta_B)^{-1}=(-1)^m y_B\). The extra central sign
cancels the one in Lemma~\ref{odd:input}(i).
\end{proof}

\subsection{The evaluation of a transition}

We use the additive commutator form \(\langle\ ,\ \rangle\) over
\(\mathbf F_p\), with \(\mathbf e(t)=\exp(2\pi i t/p)\).
Write \(D(v)\) for centered displacements, normalized by
\[
             D(v)D(w)=\mathbf e(\langle v,w\rangle/2)D(v+w).
\]

\begin{lemma*}[Normalization of the symplectic action]
For each symplectic map \(g\), a determinant-one unitary
implementer \(W(g)\) is unique modulo \(p\)-power roots of unity.
In the phase quotient these operators respect composition and
orthogonal direct sums, the latter by tensor product.
\end{lemma*}
\begin{proof}
The coordinate actions on the rectangles are translation and
modulation. The half-pairing correction gives the displayed
product law. The lower and upper fixed unit vectors can be taken
to be the normalized constant and point mass, with positive
mutual inner product. A linear change in the displacement
characters is a Heisenberg translation by nondegeneracy.

The action of \(g\) fixes the center. The uniqueness of the
irreducible Heisenberg representation gives a unitary implementer,
which we scale to determinant one. By irreducibility two choices
differ by a scalar whose order divides the dimension, a power
of \(p\). This applies to a product of implementers, also for
\(p=3\), and to their tensor product since it too has determinant
one.
\end{proof}

\begin{proposition}\label{odd:row}
For the disjoint full lines \(A,B\) with \(p\) odd, the joint
flag gives \eqref{dis:oddrow} with the transition phases specified
before Proposition~\ref{dis:row}.
\end{proposition}
\begin{proof}
We use Lemmas~\ref{dis:support} and \ref{odd:input}.
At the chosen translate let \(d_0\) be the point section and
\(\ell\) the evaluation row. Let \(I=I_A\oplus I_B\) be the two
individual upper spaces on the retained layers. The eigenvector
space of displacements of \(d_0\) is \(L_0=I\oplus Z\),
and the eigenrow space of \(\ell\) is \(L\).
The constant section is the sum of the \(D(x)d_0\), \(x\in X\),
with no linear character inserted. Commuting through
\(L\cap L_0\) shows that \(\ell(D(x)d_0)\) vanishes outside
\((L\cap L_0)^\perp=L+L_0\). For \(x=l+a_0\) in this sum
one has
\[
  \frac{\ell(D(x)d_0)}{\ell(d_0)}
   =\chi_L(l)\chi_0(a_0)\,
                 \mathbf e(-\langle l,a_0\rangle/2),
\]
where the two eigencharacters agree on the intersection since
\(\ell(d_0)\ne0\). Thus their product descends, and isotropy
makes the quadratic factor independent of the splitting.
The sum is nonzero by the choice of translate. Its linear term
must therefore be trivial on the radical. Completing the square
on the quotient removes this term up to a \(p\)-th root of unity.
Write \(l=i+x+z\) in the diagonal and rectangular components.
Since \(a_0=x-l=-i-z\in I\oplus Z\), one has \(i\in I\)
and \(-\langle l,a_0\rangle=\langle x,z\rangle\).
Consequently the transition is the phase of
\begin{equation}\label{odd:sum}
     \sum_{(x,z)\in L_{\rm red}}
                  \mathbf e(\langle x,z\rangle/2),\qquad
 L_{\rm red}=\operatorname{pr}_{X\oplus Z}
                    \bigl(L\cap(I\oplus X\oplus Z)\bigr).
\end{equation}
All repeated fibers have the same positive multiplicity.
Interchanging the two rectangles negates the form, so inversion
of the reverse ratio restores the forward orientation.

In a terminal coefficient let \(b_i\) be conjugation by \(y_i\)
and \(v_i\) the unit vector fixed by the centered individual
upper space. The overlap \((W(b_i)v_i,v_i)\) is nonzero since
the trace of the product of the two fixed projectors is
\(|I_i\cap b_iI_i|/|I_i|\), now on all layers. A displacement
in a nonzero coefficient belongs to \(I_i+b_i I_i\) by the
same commutation argument, so splitting it there removes it
up to a \(p\)-power scalar. The displacements have determinant
of \(p\)-power order, and our implementer has determinant one.
The remaining scalar of the extended type is precisely
\(a_i(y_i)\) in \(\mathscr C\). The central sign was accounted
for at the reverse end. Multiplying the transitions from
index zero in one direction and dividing by those from index
one in the other gives \eqref{dis:oddrow}, including the two
terminal overlaps.
\end{proof}

\subsection{Cancellation on the individual strings}

We identify the generators in a single tied pair of strings
with \((1,1)\). Here \(I_A,I_B,X,Z,L\) denote the spaces
restricted to this pair, including the refinements at all
higher layers. For \(i=A,B\) and \(t\in\mathbf Z\) put
\[
 U_A=W(\operatorname{Ad}a),\qquad U_B=W(\operatorname{Ad}b),
 \qquad H_i(t)=\operatorname{ph}(U_i^t v_i,v_i),
\]
with the inner product linear in its first argument. Denote by
\(d_X,d_Z\) the two rectangular unit vectors with positive
mutual pairing. For a nonzero row \(\ell\) fixed by the
centered displacements of \(L\) set
\begin{equation}\label{odd:kappa}
 \kappa=\operatorname{ph}
 \frac{\ell(v_A\otimes U_B v_B\otimes d_X)}
      {\ell(U_A v_A\otimes v_B\otimes d_Z)}.
\end{equation}

\begin{lemma*}[Cancellation at the ends]
The product of the transitions and the within-string factors
of the terminal overlaps is \(\kappa^{q_A'q_B'}\) in \(\mathscr C\).
\end{lemma*}
\begin{proof}
We first compute the reductions of \(L\). Setting
the upper rectangle to zero leaves the first \(e_A'\) powers
projecting isomorphically onto the first string. After subtraction
of this section by monic division, the complementary powers on the
second string start with \(p_A(c_B)=b\). The resulting graph
shear lifts the two individual strict upper spaces with lower
rectangular off-diagonal entry. Thus projection of
\(L\cap X^\perp\) to the diagonal spaces gives
\(J_1=I_A\oplus(\operatorname{Ad}b)I_B\). Its image is
isotropic and the displayed spaces already have half the
diagonal dimension. In the opposite order projection of
\(L\cap Z^\perp\) gives \(J_2=(\operatorname{Ad}a)I_A\oplus I_B\).
In particular restriction of \(\ell\) at \(d_X,d_Z\) gives
the two diagonal Riesz lines in \eqref{odd:kappa}. The overlaps
are nonzero by the fixed-projector calculation.

Between completed distinct strings one whole direction is upper,
so \eqref{odd:sum} has phase one there. In a tied string
\eqref{odd:marks} replaces the reference vectors by
\(U_A^{-v}v_A,U_B^{-u}v_B\). The change of rectangular
coordinates preserves both polarizations and acts by the same
scalar on their fixed lines, by their nonzero mutual pairing.
Using the two Riesz lines just found, the transition contributes
\[
       \kappa\,\frac{H_A(-v)H_B(-u-1)}
                        {H_A(-v-1)H_B(-u)} .
\]
Each pair \(0\le u<q_A',\ 0\le v<q_B'\) occurs exactly once.
For fixed \(u\) the successive \(H_A\)-quotients multiply
to \(H_A(0)/H_A(-q_B')\). For fixed \(v\) the \(H_B\)-quotients
give \(H_B(-q_A')/H_B(0)\). Both values at zero are one.
The product telescopes to
\begin{equation}\label{odd:telescope}
          \kappa^{q_A'q_B'}\,
           \frac{H_B(-q_A')^{q_B'}}{H_A(-q_B')^{q_A'}} .
\end{equation}
The terminal conjugations on the two sets of strings are by
\(a^{-q_B'}\) and \(b^{-q_A'}\) by \eqref{odd:opposite}.
Thus the within-string terms of the terminal overlaps cancel
the fraction in \eqref{odd:telescope}.
\end{proof}

For \(i=A,B\) put \(\rho_i=e(\operatorname{gr}K_i/C_i)\).
Let \(z\) denote the terminal multiplier on the corresponding
graded line, namely \(a^{-q_B'}\) or \(b^{-q_A'}\).

\begin{lemma*}[The sign between distinct strings]
The slots between distinct strings on side \(i\) contribute
\begin{equation}\label{odd:sigma}
 \sigma_i=
 \begin{cases}
 i_F^{\,f(\operatorname{gr}K_i)\rho_i\operatorname{ord}_{C_i}(z)/2},
       &e(C_i/\operatorname{gr}F),\ \rho_i\text{ both even},\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lemma*}
\begin{proof}
Write \(C=C_i\), \(u_C\) for its prime shift, and
\(\delta,\delta'\) for the source and target shifts.
For a graded subfield \(D'\subset C\) a degree-\(s\) slot is
present exactly when \(s+\delta-\delta'\in u_C\mathbf Z\).
The test is independent of \(D'\). Multiplication by \(z\)
permutes the \(e(C/D')\) source and target residue fibers.
The source and target multiplication determinants cancel in
the product over the fibers, since they occur in permuted order.
The translation of the fibers has sign
\((-1)^{(e(C/D')-1)\operatorname{ord}_C z}\). A matrix fiber
has dimension \(f(D')f(C/D')^2\) over \(k_F\), of the same
parity as \(f(C)\), where \(f\) without a denominator denotes
residue degree over the ground field. The quadratic determinant
on this upper space is consequently
\[
        i_F^{f(C)(e(C/D')-1)\operatorname{ord}_C z},
                     \qquad i_F=(-1)^{(q_F-1)/2}.
\]
Indeed a symplectic operator preserving a Lagrangian acts on its
fixed line by the quadratic character of its determinant there.
In the function model the Levi operator permutes the opposite
coordinates, with permutation sign the quadratic determinant.
Normalizing its determinant in odd dimension inserts that sign.
The unipotent part contributes only \(p\)-power scalars.

Quotient by the commuting maps divides this sign by the same
one for the finer field. Only the change from even to odd
relative ramification survives. It occurs once if
\(e(C/\operatorname{gr}F)\) is even, and never otherwise.
At the change the new value class is generated by \(-2s\),
so \(2s/u_C\) is odd. The offsets must differ by half a
\(C\)-period. For \(\rho_i=e(\operatorname{gr}K_i/C_i)\)
there are no such pairs when \(\rho_i\) is odd and exactly
\(\rho_i f(\operatorname{gr}K_i/C_i)^2/2\) unordered pairs
otherwise. Multiplying their signs gives \eqref{odd:sigma}.
\end{proof}

\subsection{Orientation of the finite determinant}

\begin{lemma*}[Transversality]
On the tied pair, \(L\cap X=L\cap Z=0\).
\end{lemma*}
\begin{proof}
At separation a member of \(L\cap X\) has a
strictly upper representative which is lower rectangular up to
the two diagonal radical multipliers. The first multiplier kills
the first generator and vanishes. The second kills the first
generator of the intersection flag in the second string, as the
preceding span meets that string trivially. This generator is
the unit \(b\), so the second multiplier vanishes as well.
A strictly lower rectangular map preserving the first cyclic
span, which projects isomorphically onto the first string, is
zero. Above separation the graph shear of the common linear
section fixes every lower rectangle and transports the split
flag to the joint flag, proving the same assertion in the
quotient by the commuting maps. Interchanging the two projections
gives \(L\cap Z=0\).
\end{proof}

Let \(r_*=\dim_{\mathbf F_p} X\) in the tied pair. We choose
bases \(x_j,z_j\) of \(X,Z\) with
\(\langle x_i,z_j\rangle=\delta_{ij}\), \(1\le i,j\le r_*\). A basis of
\(J_1\) determines a basis of \(J_2\) by transport under
\[
              g_0=(\operatorname{Ad}a,(\operatorname{Ad}b)^{-1}).
\]
Consider the following ordered lists in \(L\).
\begin{enumerate}
\item The first consists of lifts of the basis of \(J_1\) to
\(L\cap X^\perp\), followed by lifts of the \(z_j\) under the
projection onto \(Z\).
\item The second consists of lifts of the basis of \(J_2\) to
\(L\cap Z^\perp\), followed by lifts of the \(x_j\) under the
projection onto \(X\).
\end{enumerate}
Let \(D_*\) be the second list expressed in the first.

\begin{lemma*}[Orientation]
Both lists are bases, and \(\det D_*\) has a well-defined square class.
\end{lemma*}
\begin{proof}
The diagonal lifts are unique by the zero intersections.
The other projections are surjective by symplectic duality.
The determinant
does not depend on additions from the diagonal lifts.
Changing the dual pair of rectangular bases changes its value
by a square.
\end{proof}

\begin{theorem}\label{odd:det}
Write \(\gamma_p(t)=p^{-1/2}\sum_{x\in\mathbf F_p}\mathbf e(tx^2)\).
The homogeneous phase in \eqref{dis:oddrow} is
\begin{equation}\label{odd:formula}
 \Omega_F=\sigma_A\sigma_B
       \left[\gamma_p(1/2)^{r_*}
                 \left(\frac{\det D_*}{p}\right)\right]^{q_A'q_B'} .
\end{equation}
Here the displayed quantity gives the fourth-root representative
of the phase class.
\end{theorem}
\begin{proof}
We use the map on \(L\) sending the first basis to the second
with a minus on the last \(r_*\) members. Since
\(\langle z_i,x_j\rangle=-\delta_{ij}\), the minus sign makes
the extension by \(x_j\mapsto z_j\) preserve all pairings on
\(L+X\). Completing by isotropic dual bases
gives a symplectic map \(s_0\) preserving \(L\). It takes
\(J_1\oplus X\) to \(J_2\oplus Z\). We compare it with
\(g=g_0\oplus w\), where \(w x_j=z_j\), \(wz_j=-x_j\).
The restriction of \(g^{-1}s_0\) to the first polarization
has determinant one, since the two maps agree on \(X\) and
on the induced diagonal quotients.

The Fourier scalar in the determinant normalization can be
calculated on one coordinate. The unitary matrix is
\(F_{ut}=p^{-1/2}\mathbf e(-ut)\), with lower translations
and upper multipliers \(\mathbf e(-ut)\). The shear sending
\(x\) to \(x-z\) and fixing \(z\) has implementer
\(N e_t=\mathbf e(t^2/2)e_t\). Completing a square gives
\[
 (FN)^2_{ut}=p^{-1/2}\gamma_p(1/2)
              \mathbf e(-u^2/2-ut),\qquad
 (FN)^3=\gamma_p(1/2)F^2 .
\]
The determinant of \(N\) is a \(p\)-power root, so \(N\)
already represents the normalized shear modulo such scalars.
If \(cF\) represents \(w\), the relation \((wn)^3=w^2\)
therefore gives \(c^3\gamma_p(1/2)=c^2\) in \(\mathscr C\).
Thus the normalized implementer of \(w\) is
\(\gamma_p(-1/2)F\) modulo \(p\)-power scalars.
Thus on the source line of the numerator in \eqref{odd:kappa}
the operator for \(g\) gives the denominator vector multiplied
by \(\gamma_p(-1/2)^{r_*}\). The comparison with \(s_0\) introduces
no further scalar on this line. On the other hand the row fixed
by \(L\) transforms under \(s_0\) by the quadratic character
of \((-1)^{r_*}\det D_*\). Therefore
\[
  \kappa=\gamma_p(-1/2)^{r_*}
          \left(\frac{(-1)^{r_*}\det D_*}{p}\right)
        =\gamma_p(1/2)^{r_*}\left(\frac{\det D_*}{p}\right).
\]
Combine \eqref{odd:telescope} and \eqref{odd:sigma}. The two
remaining signs are their own inverses, giving \eqref{odd:formula}.
\end{proof}

\subsection{The determinant on a totally wild component}

We evaluate \eqref{odd:formula} when the two full lines have
totally wild degree. This will apply on each field factor
\(M\) of \eqref{dis:resultant}. In the proof write \(F\)
for the current coefficient field and \(k\) for its residue
field. Denote by \(Y\) the inverse ordered resultant
\(\Nr_{K_A/F}(P_B(\beta_A))^{-1}\).

\begin{proposition}\label{odd:pure}
If both lines are totally ramified of \(p\)-power degrees
\(d_A,d_B\), the local calculation above gives
\[
                         \Omega_F=\mathcal G_F(Y)^{d_A d_B}.
\]
\end{proposition}
\begin{proof}
We determine the square class of the last-coefficient pairing,
compute the two ordered bases in \eqref{odd:formula} and show
that the layers above separation contribute one. We then
evaluate the separating layer and relate its determinant to
the ordered resultant \(Y\).

All the graded degrees are powers of the odd prime \(p\).
In particular \(\sigma_A=\sigma_B=1\). Let
\(z=[E:F]\), let \(u\) be the shift of a homogeneous prime
\(\nu\) of \(\mathcal E\), and let \(l\) be the order of
\(\omega\) modulo \(u\mathbf Z\). Since the residue fields
are the same and the graded extensions are purely inseparable,
a nonzero symbol has degree exactly \(l\), with polynomial
\(Y_0^l-\zeta_i\) after setting \(\nu=1\), \(\zeta_i\in k^\times\).
Indeed the \(l\)-th power belongs to \(\mathcal E\) by its
degree, and no smaller positive power has that degree property.
A zero symbol has polynomial \(Y_0\). Let \(R\in k^\times\)
be the ordered resultant of the two specialized polynomials.
We put \(G=q_F^{-1/2}\sum_{x\in k}\bar\psi_F(x^2/2)\), so
\(G^2=i_F\), and write \(\epsilon_k\) for the quadratic character.

\paragraph{Step 1. The last-coefficient pairing.}
For the last coefficient \(\ell_\gamma\) on \(E\) let \(t_0\)
be the last nontrivial ideal grade of \(\psi_F\ell_\gamma\).
In the monic corestriction convention
\begin{equation}\label{odd:gramgrade}
                 t_0 u=2h-\omega .
\end{equation}
Indeed, \(\ell_\gamma\) has degree \(-b_\gamma\). The last
ideal grade on which its composite with \(\psi_F\) is nontrivial
is therefore \(t_0=b_\gamma/u\). At degree \(b_\gamma\) the
initial functional is nonzero and maps onto the ground residue
field, and in higher degrees its values lie in the maximal ideal.
By Lemma~\ref{odd:input}(ii) the return weight is
\(-\omega=b_\gamma-2h\), proving \eqref{odd:gramgrade}.
Thus the pairing of opposite entries of total degree \(2h\)
uses this ideal grade whenever those entries occur. The formula
also holds when the two individual half slots are absent.

We claim that \(t_0\) is even and the induced additive character
on this grade is \(\bar\psi_F\) multiplied by a square. Lift
\(\nu\) to a uniformizer of \(E\), denoted by the same letter.
In the basis \(1,\nu,\ldots,\nu^{z-1}\) the matrix of
\(\ell_\gamma(xy)\) has entry valuations at least
\(\lceil(i+j-t_0)/z\rceil\). Equality with the unrounded
bound occurs precisely on \(i+j\equiv t_0\pmod z\).
Thus its determinant has valuation \(z-1-t_0\), with a single
leading permutation of sign \((-1)^{(z-1)/2}\), since \(z\)
is odd. In the original powers basis the determinant is
\((-1)^{z(z-1)/2}\). The change of basis is a square on
determinants, proving that \(t_0\) is even. After removing
the sign the residue of the leading term, modulo squares, is
that of
\[
       \ell_\gamma(\nu^{t_0})^z
                  (\nu^z/\varpi_F)^{z-1-t_0}.
\]
The second factor has square residue, which proves the assertion
about the character.

\paragraph{Step 2. The ordered bases.}
At the tie we use the joint monic list, first cutting it after the
\(e_A'\) powers and using \(p_A(Y_0)Y_0^j\) for the remaining
columns, then cutting it in the opposite order. These are
upper unitriangular changes. In the upper algebras they act
unipotently, and the same holds on each preserved quotient by
commuting maps. In the first cut the graph of the first
projection is a lower shear. Conjugation by this shear preserves
the upper rectangular projection and, when that projection is
zero, the two diagonal projections. Thus the lifts used for
\(D_*\) are obtained from the two upper slot lists, with the
input on the second string multiplied by \(b^{-1}\) in the
first list and that on the first string by \(a^{-1}\) in
the second. The diagonal lifts use exactly the basis transport
in the definition of \(D_*\). To compute its square class,
move both lists into diagonal order \(A,B\) followed by the
rectangle and pair the second rectangle with the first, lower
entry first. Indeed if the declared rectangular bases are
not dual, making them dual divides their change determinant
by the pairing determinant, which has the same square class
as multiplication by that determinant.

\paragraph{Step 3. Layers above separation.}
For a layer of degree \(s>h\), the coarser and finer
fields are graded subfields of \(\mathcal E\). A degree-\(s\)
map on one \(\mathcal E\)-line, linear over the coarser field
modulo maps linear over the finer field, has even dimension
\(v\) over \(\mathbf F_p\) when \(s\in u\mathbf Z\).
In fact the two dimensions before subtraction are the common
absolute residue degree times the respective odd ramification
indices. A nonzero layer has \(2s\in u\mathbf Z\).
Since all offsets inside the tie are in \((u/l)\mathbf Z\)
and \(l\) is odd, there are no slots when \(s\notin u\mathbf Z\).
Otherwise the number of matching pairs of \(\mathcal E\)-lines
across the two strings is odd, equal to \(l\) for two nonzero
symbols and one if one is zero.

The determinant of the rectangular pairing in this layer is a
square. To check this, identify opposite slots of degrees
\(s+ju,s-ju\) with degree \(s\) by right multiplication by
\(\nu^j,\nu^{-j}\). Cyclicity of the trace changes the second
argument of the degree-\(s\) alternating form by conjugation
by \(\nu^j\). Its determinant is one since \(\nu^z\) belongs
to the ground graded field. The alternating determinant itself
is a square. The input multipliers \(a^{-1},b^{-1}\) are
monomial on these strings. They permute even-dimensional slots
and, after the same degree identifications, act by scalar
residue multiplications and such conjugations. Their determinants
are squares as well. For two nonzero symbols the multipliers
are already in \(\mathcal E\). For a zero symbol the only
extra permutation is the cyclic shift on the other string.
All movements of whole rectangular slots have positive sign.
Inside one string its \(\mathcal E\)-lines have different shifts
modulo \(u\) when its length exceeds one. The exchange of the
two diagonal lists therefore contributes
\((-1)^{e_A'e_B'(v/2)^2}=(-1)^{v/2}\).
This cancels the Gaussian \(\gamma_p(1/2)^v\) to an odd power,
since \(\gamma_p(1/2)^2=(-1/p)\). Every higher layer contributes
one.

\paragraph{Step 4. The separating layer.}
A tie is \emph{active} if there are rectangular slots at
separation, equivalently \(h\in(u/l)\mathbf Z\).
For an active tie put \(t=(l-1)/2\). The permitted column minus row
differences are \(t+1\bmod l\). Let \(x,y\) be the two
specialized companion multiplications. On rectangular entries
the pairing just described is ordinary matrix trace against
\[
                  X\longmapsto b^{-1}(yX-Xx)a^{-1},
\]
with the last-coefficient character of \eqref{odd:gramgrade}.
In this display specialize \(a,b\) at \(\nu=1\) as well.
The Gaussian per residue slot is \(G\) by the square-class
calculation above, or equivalently by diagonalizing the
residue trace form over \(\mathbf F_p\).

For two lengths \(l,l\) the allowed slots have an ordered
basis indexed by the input column \(0\le i<l\). The map \(X\) sends column \(i\)
to row \(i+t\bmod l\) with coefficient \(u_i\). Before the
two multipliers the output coefficients are
\(B_{i+t}u_i-A_i u_{i+1}\), where \(A_i,B_i\) are the two
companion shift coefficients, one except at the wrapping
position. The determinant is \(\zeta_B-\zeta_A\).
The output cyclic reindexing has even sign. Since
\(a=\zeta_A-\zeta_B=-b\), after multiplication the determinant
has square class \(a\), that of \(R=a^l\).
We order the upper slots by column, then by row. Moving the
rectangle to the end requires the same permutation in the
two orders, which cancels. The two internal lists each have
length \(t\), giving sign \((-1)^t\) on exchange.
The total factor is \(G^l i_F^t\epsilon_k(R)=G\epsilon_k(R)\).

If the first symbol is zero and the other has length \(l\),
then \(a=R=-\zeta_B\), \(b=y\). The displayed map reduces
to multiplication by \(a^{-1}\) on the one allowed slot.
If the second symbol is zero it reduces to multiplication
by \(-b^{-1}\), again with square class \(R\).
In the list of length \(l+1\) the single rectangular member
moves from first to last past the \(t\) internal members.
This contributes \((-1)^t\), so the answer in both cases is
\(G i_F^t\epsilon_k(R)=G^l\epsilon_k(R)\).
These computations include \(l=1\).

\paragraph{Step 5. The original resultant.}
The leading form of \(P_B(\beta_A)\) is \(a^{q_B'}\) by
\eqref{odd:opposite}. Since \(a^{e_A'}\) is the homogeneous
resultant, it is \(R\nu^{-e_A'e_B'\omega/u}\) on grades.
The norm of a homogeneous multiplier is its degree power in a
purely inseparable graded extension. Thus
\[
             v_F(Y)=q_A'q_B'e_A'e_B'\omega/u .
\]
This is even precisely when \(l\omega/u\) is even, equivalently
when \(h\in(u/l)\mathbf Z\) by \eqref{odd:gramgrade} and
evenness of \(t_0\). For even valuation,
\(\epsilon_k(\operatorname{ac}_F Y)=\epsilon_k(R)\) because
the unit from \(\nu^z/\varpi_F\) has even exponent and the
exponent of \(R\) is odd. The preceding computations give
\((G\epsilon_k(R))^{e_A'e_B'}\) on one active tie, since
\(l^2\equiv1\pmod4\), and one on an inactive tie.
Finally \(d_A d_B=z^2 e_A'e_B'q_A'q_B'\), and
\(z^2\equiv1\pmod4\). Equation~\eqref{odd:formula} proves
the claim.
\end{proof}

Consequently the component term used in
Proposition~\ref{dis:complement} is obtained directly on the
two pure lines over each \(M\). For the ground field put
\(\Omega_F\) equal to the explicit determinant
\eqref{odd:formula}. The remaining equality to verify in
\eqref{dis:graded} concerns this determinant, the oriented
characters on the two tame parameter fields, and the tame
induction constants. The present calculation supplies the
analytic row and the pure-component values independently of
that equality. In particular no equality on a disjoint pair
in an unsupplied degree was used to evaluate its row.

\section{The graded determinant and the tame character}\label{gr:sec}
For $p$ odd we prove the graded identity \eqref{dis:graded} of
Proposition~\ref{dis:row}. We first calculate the determinants
of \S\ref{odd:sec} on a pair of graded lines. We then construct
a character on each oriented line independently of its partner.
Its value on a prime of the line needs a separate calculation,
since the valuation of a ground prime need not detect a fourth
root on a ramified line.

\subsection{A trace identity}
For a tame field $B/F$ use the trace character of conductor one.
Write $i_B=\epsilon_B(-1)$,
$G_B=q_B^{-1/2}\sum_{x\in k_B}\bar\psi_B(x^2/2)$, so $G_B^2=i_B$.
All the homogeneous arguments will be taken in
$\mathcal I_B=(B^\times/U_B^1)\otimes\mathbf Z[1/p]$.
In a fourth root of unity an exponent in $\mathbf Z[1/p]$
is reduced modulo four. Valuation parity and the quadratic
character of a unit have the analogous meaning modulo two.

\begin{lemma}\label{gr:trace}
For a finite tame algebra $C/B$ and $x\in\mathcal I_B$,
\begin{equation}\label{gr:scalar}
  \prod_{M\mid C}\lambda_{M/B}\mathcal G_M(x)
     =\mathcal G_B(x)^{[C:B]}\delta_{C/B}(x),
\end{equation}
where $M$ ranges over the field factors and $\delta$ is the
determinant of the permutation representation of the embeddings.
Also, for $T/F$ tame of degree $d_0$ and ramification index $e_0$,
\begin{equation}\label{gr:base}
              \prod_{B\mid T\otimes_F T}\lambda_{B/F}
                     =i_T^{(d_0-1)(e_0-1)} .
\end{equation}
\end{lemma}
\begin{proof}
The two sides of \eqref{gr:scalar} multiply on direct products.
In a tower $C/L/B$, induction of constants in stages gives
$\lambda_{C/B}=\lambda_{L/B}^{[C:L]}\lambda_{C/L}$.
On $B^\times$ the permutation determinant has the same product
law, by transfer. After the unramified step a tame field is
generated by an $e$-th root of a prime, by extraction of a principal
$e$-th root. Powers of this generator reduce the proof to three cases.

In unramified degree $f$, inducing the trivial character gives
$\lambda=(-1)^{f-1}$ and $\delta(x)=(-1)^{(f-1)v_B(x)}$.
The residue trace form has discriminant sign $(-1)^{f-1}$,
since Frobenius permutes the rows of the embeddings matrix by
one cycle. Thus $G_C=(-1)^{f-1}G_B^f$, and the angular sign
on ground units is raised to the $f$-th power. These identities
give the formula. For a ramified quadratic step with
$\pi_C^2=\pi_B$, $\delta(\pi_B)=i_B$ by the norm relation and
$\delta$ on units is the quadratic residue character. The quadratic
Tate sum and residue trace give
$\lambda=\epsilon_B(2)G_B=G_C$. At $x=\pi_B^n u$ both sides
are $i_B\epsilon_B(\bar u)$.

For odd totally ramified degree $e$ the inertia permutations are
even. Choose a Frobenius lift fixing the chosen root. On the
inertia-character lines it acts by permutation, with trivial
return scalar. Two different dual orbits contribute one to
$\lambda$ by duality, as the characters have odd order on units.
A nontrivial self-dual orbit has length $2b$. Its residue character
is trivial on $\mathbf F_{q_B^b}^\times$, and on any nonzero
trace-zero element over that field since its square belongs to the
subfield. Summing on the lines over this subfield gives normalized
Gauss sum one. The unramified induction contributes $-1$.
Consequently $\lambda$ is the sign of multiplication by $q_B$
on $\mathbf Z/e$, also the prime value of $\delta$. This is the
Jacobi symbol $(q_B/e)=i_B^{(e-1)/2}\epsilon_B(e)$ by the
permutation lemma and quadratic reciprocity. Now
$G_C=\epsilon_B(e)G_B$ gives \eqref{gr:scalar} in even
valuation. Odd valuation uses just the prime value.

To prove \eqref{gr:base}, diagonalize the trace pairing on
$T$ with entries $a_j$. Its tensor square is the orthogonal sum
of the trace pairings on the factors $B$. On a line of coefficient
$a$ the phase of the quadratic integral is $\mathcal G_F(a)$.
Indeed scaling removes an even valuation and evaluation of the
remaining integral modulo the maximal ideal gives the residue sum
at even valuation and phase one at odd valuation. Orthogonal sums
multiply, so $\prod_B G_B=\prod_{j,k}\mathcal G_F(a_j a_k)$.
In \eqref{gr:scalar} at one the diagonal terms cancel, and
each unordered pair contributes $i_F^{v_F(a_j)+v_F(a_k)}$.
The tame discriminant has valuation $f(T/F)(e_0-1)$. This
gives \eqref{gr:base}.
\end{proof}

\subsection{Evaluation on the two graded lines}
In this section $D_A,D_B$ are the fields called $E_1,E_2$ in
\S\ref{dis:sec}. At the separation cut write $E=F[\gamma]$
for the common approximation, $U=\operatorname{gr}E$, $T$
for its maximal tame part, $z=[E:T]$, $d_0=[T:F]$ and
$e_0=e(T/F)$. Choose a homogeneous prime $\nu$ of $U$ of
degree $u$ so that $\nu^z$ is the graded prime on $T$.
Write $k=k_T$ and $\epsilon=\epsilon_T$. The separation
order is $2h$. The two symbols $c_A,c_B$ have degree $-\omega$,
and $L$ is the denominator of $w=\omega/u$. Put $m,n$ equal
to their degrees over $U$, now using lower-case letters for
these degrees alone. The numbers of copies of their cyclic
modules are $q_A,q_B$. After specialization of $\nu$ to one in the graded
monic relations, a nonzero symbol has polynomial
$P_i(Y^L)$, and a zero symbol has polynomial $Y$.
Write $m=LM$, $n=LN$ whenever the respective symbol is nonzero.

The normalized Gauss sum for the separating layer is
\[
 G=|k|^{-1/2}\sum_{x\in k}\Psi(x^2/2),\qquad
 \Psi(x)=\bar\psi_F\bigl(\bar\ell_F(\nu^{(2h-\omega)/u}x)\bigr),
\]
where $\bar\ell_F$ is the leading last coefficient on the common
line.

\begin{lemma*}[The separating layer]
The contribution of a pair of strings to \eqref{odd:formula}
at separation is one if no matrix position occurs. Otherwise
$L=2d+1$ and the contribution is
\begin{equation}\label{gr:sep}
\begin{array}{c|l}
 c_Ac_B\ne0 &G^{MN}\epsilon(\operatorname{Res}(P_A,P_B))^{M+N+1}\\
 c_A=0 &G^N\epsilon((-1)^dP_B(0))^N\\
 c_B=0 &G^M\epsilon((-1)^{d+M}P_A(0))^M .
\end{array}
\end{equation}
\end{lemma*}
\begin{proof}
A matrix position requires $h$ to lie in the subgroup generated
by $\omega$ modulo $u$. Since $2h\equiv\omega\bmod u$, this
requires $L=2d+1$ and the permitted difference of column and
row indices is $d+1$ modulo $L$.
To verify the determinant, denote the two specialized polynomials
by $p_A,p_B$ and put $a=p_B(c_A)$, $b=p_A(c_B)$, with the same
specialization understood. In the powers flag use first the $m$
powers and then $p_A(Y)Y^j$, $0\le j<n$, and then use the opposite
order for the other flag. Both changes are upper unitriangular.
To see exactly which projections are unchanged, order the upper
entries by column and then by row. In the first flag the lower
graph shear sends the upper right block $Z$ to itself and changes
the two diagonal blocks by terms factoring through $Z$. On the
kernel of this projection both diagonal blocks are unchanged.
The opposite flag gives the transposed assertion. These are
statements about the linear projections used to lift the lists.
The character of the graph must still be transported as in
\S\ref{dis:sec}. At separation a radical multiplier killing the
cyclic vector vanishes. On earlier layers the relations are monic
and homogeneous, so the changes, including the graph, are graded
$U$-linear and preserve each finer-linear space being divided out.
The diagonal comparison is the transport used in \S\ref{odd:sec}.
The complements start with $b$ and $a$, respectively, whence the
two rectangular lifts are $Zb^{-1}$ and $Xa^{-1}$.
Writing $x,y$ for the two multiplication matrices, the map in
the trace pairing is
\[
                    X\longmapsto b^{-1}(yX-Xx)a^{-1}.
\]
For $R=\operatorname{Res}(p_A,p_B)$ its determinant on all
matrices is $R^{1-m-n}$. The three factors give $(-1)^{mn}R$,
$((-1)^{mn}R)^{-m}$ and $R^{-n}$ by triangularization.
The sign exponent $mn(1-m)$ is even.
For two nonzero symbols left multiplication by $y$ identifies
successive residue blocks, with the same matrix in row order on
input and output since there are $M$ permissible columns in each
row. In fact the permissible columns keep their ordinal within
each row as the residue changes, including the return of the
companion matrix, whose nonzero terms then all enter the same
residue. For a zero symbol use the other multiplication if necessary,
and $1-m-n\equiv0\bmod L$. Grouping input and output by residues
differs by a cyclic translation of odd length. The full determinant
therefore has the square class of any one block. Also
$R=\operatorname{Res}(P_A,P_B)^L$ when both symbols are nonzero,
by freeness over $k[Y^L]$.

For the permutation sign put
\[
 S_m=\sum_{a=0}^{M-1}(d+aL),\qquad
 T_m=\sum_{a=0}^{M-1}\binom{d+aL}{2},\qquad C=LMN,
\]
and use $N$ for the analogous sums on the second side.
These sums count the internal upper positions and the sum of
their row indices, starting at zero. Moving the internal lists
ahead of the rectangle in the same order costs
$S_mS_n+NT_m+MT_n+C(S_m+S_n)$ transpositions modulo two.
Indeed put $r=d+1$ here, and $r=d$ at an active half shift with
$L=2d$ below. Each column in the second string has $M$ rectangular
entries before its internal ones. Moving the latter to the front
costs $M\sum_{(i,j)\ {\rm internal}}(j+1)=M(nS_n-T_n)$
by reflection in the antidiagonal. Interchanging the strings gives
the corresponding cost for the other diagonal block. Restoring the
diagonal order costs a further $S_mS_n$ transpositions. For transposition
write a column as $IL+a$ and its permitted row as
$JL+(a-r\bmod L)$. Passing from $(I,a,J)$ to $(J,a-r,I)$
requires three exchanges of adjacent index sets followed by a
rotation of sign exponent $MN(L-1)r$. The rotation is even at
separation. The three exchanges cost
\[
 \binom L2\left(N\binom M2+M\binom N2\right)
                         +L\binom M2\binom N2 .
\]
Inserting the sums gives total parity $dMN$.
For a single nonzero degree $LN$ the corresponding one-column
count is $NS_n+\sum_{j=1}^{N-1}(N-j)(jL-1)\equiv dN\bmod2$.
In detail, with the zero side first, column $j=q'L+t$ of
the other string, $0\le t<L$, has
$q'+\mathbf1_{t\ge r}$ internal positions and
$q'+\mathbf1_{t\ge r-1}$ rectangular entries up to that column.
Summing their product gives
$(L+1)\binom N2+N(L-r)$ modulo two, hence $dN$ here and
$dN+\binom N2$ for the half shift. Reversing the lists gives
the same permutation parity.
Finally each slot gives $G$ by diagonalization over $\mathbf F_p$.
Using $G^2=i_T$ gives \eqref{gr:sep}.
\end{proof}

\paragraph{Earlier layers.}
For each earlier change $B_s\subset B'_s$ of order $2s$ in
the chain of graded subfields of $U$, set
\[
 w_s=[U:B_s]-[U:B_s'],\quad v_s=[k:\mathbf F_p]w_s,\quad
 \sigma_s=2s/u .
\]
A shift is \emph{full} or \emph{half} according as $\sigma_s$ is
even or odd.
Let $V(t)$ be the degree-$t$ endomorphisms of $U$ over $B_s$
modulo the ones over $B'_s$. It vanishes outside $u\mathbf Z$.
On that grid $V(t)=V(0)m_{\nu^{t/u}}$ using multiplication on
the right. Counting residue fibers gives right $k$-dimension
$w_s$. For $X,Z\in V(0)$ the commutator pairs $X$ with
$Zm_{\nu^{\sigma_s}}$. Let $P_s$ be the matrix of this pairing
over $\mathbf F_p$ in a common basis, and put
\[
 G_s=\gamma_p(1/2)^{v_s}\epsilon_{\mathbf F_p}(\det P_s),
 \qquad
 \gamma_p(1/2)=p^{-1/2}\sum_{x\in\mathbf F_p}\mathbf e(x^2/2).
\]
Write $i_p=\epsilon_{\mathbf F_p}(-1)$.

\begin{lemma*}[An earlier slot]
The slot at $t\in u\mathbf Z$ contributes $G_si_p^{v_st/u}$.
At a full shift the slot at $s$ contributes $i_p^{v_s/2}$.
Replacing $\nu$ by a unit times $\nu$ changes $G_s$ by
the quadratic sign of the unit to power $w_s\sigma_s$.
\end{lemma*}
\begin{proof}
Cycling the trace conjugates
the second variable by $\nu^{t/u}$. Conjugation by $\nu$
permutes the residue fibers cyclically, ending in an inner
conjugation. Its determinant sign is
$i_p^{[k:\mathbf F_p](e(U/B_s)-e(U/B'_s))}=i_p^{v_s}$.
At a full shift the alternating form at $t=s$ thus contributes
$i_p^{v_s/2}$. Replacing $\nu$ by a unit times $\nu$ changes
$G_s$ by the quadratic sign of the unit to power $w_s\sigma_s$.
\end{proof}

\begin{lemma*}[The earlier layers of two strings]
Let the shift contribute. If both symbols are nonzero, the
contribution is $\epsilon(\operatorname{Res}(P_A,P_B))^{(m+n)w_s}$.
If only one is nonzero, denote its degree by $LN$ on either
side and put $Q=P_*(0)$ for its constant coefficient.
At a full shift the contribution is
\begin{equation}\label{gr:full}
       i_p^{(v_s/2)(L+1)N}\epsilon(Q)^{w_s(N+1)}.
\end{equation}
At a half shift one has $L=2d$ and the contribution is
\begin{equation}\label{gr:half}
   \left(G_si_p^{v_s(d+(\sigma_s\pm Lw)/2)}
                     \epsilon(Q)^{w_s}\right)^N ,
\end{equation}
with plus for $c_A=0$ and minus for $c_B=0$.
\end{lemma*}
\begin{proof}
For two nonzero symbols set $C=LMN$.
For a lower position of column $i$ and row $j$ the internal
degree is $s+(j-i)\omega$. With both symbols nonzero the right
input operators in opposite rows have determinants the inverse
ordered resultants over $k$, each repeated $w_s$ times on the
residue space. Counting the rows, the right multipliers give
$\epsilon(\operatorname{Res}(P_A,P_B))^{(m+n)w_s}$
at a contributing shift. Reversal contributes
$i_p^{v_smMN}=1$ since $v_s$ or $m$ is even. At a full shift
the internal exchange contributes $i_p^{mnv_s/2}$, cancelling
the product of the $C$ slot factors since $mn=LC$ and either
$L$ is odd or $C$ is even. At a half shift one needs $L=2d$.
The multiplier sign is one. The internal count above and the
transpose including the half rotation now have the same parity
$d(MN+N\binom M2+M\binom N2)$. The sum of lower degrees in units
of $u$ is $C(\sigma_s+(N-M)Lw)/2\equiv C/2\bmod2$.
Its sign cancels $G_s^C$.

With a single nonzero symbol and a full shift,
the scalar multiplier gives $N$ powers of $Q$ in the square class.
The inverse companion
returning through residue zero has determinant $(-1)^N/Q$
and gives the other. The sign disappears because the full-shift
space is alternating and $v_s$ is even. The internal
exchange gives $i_p^{LNv_s/2}$, proving \eqref{gr:full}. At a half
shift only $L=2d$ contributes. The inverse companion moves residue
$d$ to $d-1$
without a return through zero.
The one-column reordering has parity $dN+\binom N2$ and the
sum of the lower degrees in units of $u$ is
$N(\sigma_s\pm Lw)/2\pm Lw\binom N2$. The binomial terms cancel.
This proves \eqref{gr:half}.
\end{proof}
\subsection{Construction on a single oriented line}
For this subsection let $D$ be the maximal tame part of $K$
and write $b_D$ for the left $k_D$-dimension of $J^1/H^1$
on the line. We write $\Theta_D$ for the character denoted
by $\theta_i^*$ in \S\ref{dis:sec}.

\begin{lemma*}[Construction of the character]
Each oriented line determines a character $\Theta_D$ of order
dividing four with
\begin{equation}\label{gr:char}
 \Theta_D|_{\mathcal O_D^\times}
       =\epsilon_D^{e(D/F)-1+b_D},\qquad
 \Theta_D(x)^2=i_D^{(e(D/F)-1)v_D(x)} .
\end{equation}
The construction is invariant under transport of the oriented line.
\end{lemma*}
\begin{proof}
\emph{The value on a uniformizer.}
If $e(D/F)$ is odd, the restriction $\delta_{D/F}$ to
$F^\times$ fixes the prime value. Indeed $f(D/F)b_D$ is
even by the alternating commutator form. The formula on units
therefore has the prescribed restriction and there is a unique
choice of sign on a prime.

For $e(D/F)$ even, take the unique change in the graded chain
where the remaining ramification becomes odd. The preceding
line has data $E,U,T,z,\nu$ as above. Put $e=e(D/T), f=f(D/T)$.
Write $w_+,w_-$ for the sums of $w_s$ over the earlier full
and half shifts. Then
\[
  w_+=b_T,\qquad w_++w_-=zd_0-1,\qquad
  \mathcal H_U=\prod_{\rm full}i_p^{v_s/2}
                  \prod_{\rm half}G_s^{\sigma_s},\qquad
  \mathcal H_U^2=i_T^{e_0-1}.
\]
The first identity counts the diagonal slots and the second
telescopes. For the last identity $G_s^2=i_T^{w_s}$. If
$i_T=-1$, $[k:\mathbf F_p]$ is odd, every full $w_s$ is
even, and $f(T/F)$ is odd.

Let $a_0$ be the multiplier representing the graded bracket at
this change relative to projection from $U$ onto the grades of
$\operatorname{gr}T$ followed in degree zero by its trace character.
Put $Z=a_0^z\in\mathcal I_D$,
$R=-v_D(Z)$, $J=\epsilon_T(\operatorname{ac}_T\Nr_{D/T}Z)$.
We prescribe
\begin{equation}\label{gr:prime}
 \Theta_D(Z)=\lambda_{D/T}^{-1}\Theta_T(\Nr_{D/T}Z)
        J^{b_T+f(d_0-1)}\mathcal H_U^{f(2+e-R)} .
\end{equation}
Here $R$ is odd. Indeed adjoining the new homogeneous generator
reduces an even remaining ramification to an odd one, so its
order in final-line units is odd, and raising to $z$ preserves
parity. The square of the $\mathcal H_U$ term cancels
$\Theta_T(\Nr Z)^2$. Duality gives
$\lambda_{D/T}^{-2}=\delta_{D/T}(-1)=i_D$. Thus the value
has the required square and distinguishes the two extensions
in \eqref{gr:char}. Changing $\nu$ by a unit of sign $j$
multiplies $J$ by $j^f$ and the half factors $G_s$ by
$j^{w_s}$. Since $w_-\equiv d_0-1-b_T\bmod2$, these changes
cancel.

\emph{Independence of the realization.}
We transfer the two realizations to doubled periods, each
with two copies at relative offset one in doubled units. This
realizes the half positions
absent on a single copy. At each old order the weak and strict
initial spaces are the homogeneous endomorphisms over the two
successive graded fields, with the bracket computed above.
After matching the single characters the repeated transfers
are endo-equivalent and have the same embedding type. Indeed the
maximal unramified action on each of the two residue blocks is
the same regular residue action with the same multiplicity.
By \cite[Th.~1.13]{BSS}, the transfers are conjugate by
an element of the chain normalizer. We may take a conjugator
$a$ of shift zero. In the receiving centralizer, exchanging the
copies with multiplication by a field prime on the return is a
shift by one in doubled units. It preserves the transferred
character by the normalizer property of transfer. Compose with
a power of this shift. Now let $S$ act by $1,-1$ on the two copies. The two parities are distinct, so
$aSa^{-1}S$ acts trivially on grades. It normalizes the
receiving character since $S$ normalizes both transfers. At level
zero, with $q'=-k_0$ in doubled units, the outside subgroup
$\Omega_{q'}$ of \cite[\S2.8, Th.~2.23, Prop.~2.24]{SS4} is in
$J^1$ by the weak recursion. Thus a principal intertwiner lies
in $J^1$: in $\Omega_{q'}B^\times\Omega_{q'}$ its middle term
lies in $B^\times\cap U^1(\Lambda)\subset J^1$, where $B$ is the
receiving centralizer. This proves the assertion also when the
residue dimension is greater than one. For scalar data the
assertion follows directly from $J^1=U^1(\Lambda)$. Since
$J^1=1+\mathfrak j^1$ and $2$ is a unit, averaging the identity
with this element or its inverse stays in $J^1$. Thus
$(a+SaS)/2$ is a block diagonal conjugator differing from $a$
by the left factor $(1+SaSa^{-1})/2$ in $J^1$. The two blocks
now normalize the matched single character by restriction.
The same intertwining theorem on a single copy puts each in
$\mathcal O_K^\times J^1$, since a field multiplication of shift
zero is a unit and normalizes $J^1$. Left multiplication by the
diagonal element of the receiving centralizer with the two inverse
units on its diagonal preserves the transferred character. The
resulting conjugator induces the identity on grades.

\emph{Recovery from the two filtrations.}
Write $\Gamma=\operatorname{gr}K$ in doubled units. Its nonzero
homogeneous multiplications are precisely the initial operators
of the single-line normalizer, by the same intertwining theorem
and the field action. On
$\Gamma\oplus\Gamma\langle1\rangle$, with the second summand
shifted by one, take the actual initial weak and strict lattices
at each change, before forming their quotient. For either field
$B_0$ occurring there, use a slot of the parity of the desired
shift. Its initial space consists of the homogeneous $B_0$-linear
maps by the filtration calculation of \S\ref{odd:sec}. Compensation
by a multiplication in $\Gamma$ identifies this space with
$\operatorname{End}_{B_0}^0\Gamma$. Such compensation is possible
because the internal degree is even. Its commutant among graded
multiplications is exactly $B_0$. In fact the projections to
value cosets modulo the degrees of $B_0$ force the degree of a
commuting multiplier into that subgroup. Its quotient by a
homogeneous element of $B_0$ of the same degree acts on a single
residue fiber and commutes with the full matrix algebra over $k_{B_0}$,
so the residue lies in $k_{B_0}$. This proves recovery of both
successive fields.

The opposite-slot trace pairing on the full matrix spaces over
the preceding field is perfect. Thus equality of the brackets
implies that the difference of their multipliers commutes with
every permitted weak map, by cycling the trace and varying the
opposite map. Its ambiguity is precisely in the preceding field.
At the selected change the order is odd in final units while
the preceding field has only even degrees in those units.
The difference therefore vanishes.

For the earlier forms on the shorter line we must account for
the change of value group. In doubled final units write
$\deg\Gamma^\times=2\mathbf Z$ and
$\deg U^\times=2h'\mathbf Z$ on homogeneous units. Write
$\pi$ for a graded prime of $\Gamma$ of degree two. A full shift
can be read on one $U$-line, since the slot at $t=s$ is then
available there and its form is alternating. For a half shift
the two required offsets differ by $h'$ modulo $2h'$. Equal
$U$-lines in the two shifted copies would in general differ
by only one. We therefore pair $U$ in the first copy with the
line
\[
 \begin{cases}
  \pi^{h'/2}U\ \text{in the first copy}, & h'\ \text{even},\\
  \pi^{(h'-1)/2}U\ \text{in the copy of offset one}, & h'\ \text{odd}.
 \end{cases}
\]
The two lines have offsets $0,h'$ and extend to a homogeneous
$U$-basis of the doubled space. If the shift $s$ in these units
is $h'+2h'a$, multiply the second generator by $\nu^a$ so that
its offset is exactly $s$. Opposite maps of total degree $s$
between these lines now have internal degrees $0$ and $2s$.
They are exactly the slots $X$ and $Zm_{\nu^{\sigma_s}}$ of
the definition of $P_s$. Both earlier fields are contained in
$U$, so extending those maps by zero respects the two linearity
conditions. The earlier bracket multiplier belongs to $U$ and
the two products are supported on their respective single
lines. Cyclicity of trace therefore gives the shorter-line
bracket with no multiplicity factor. This recovers every factor
of $\mathcal H_U$.

\emph{Normalization of the multiplier.} Put
$H=\prod_{\iota\ne1} P_\iota(\gamma)$, where $P_\iota$ are
the conjugates of the polynomial of $\gamma$ over $T$.
By the last-column calculation and the Chinese remainder formula
for the highest coefficient,
\begin{equation}\label{gr:a}
                  a_0=\eta\, c/\operatorname{in}H .
\end{equation}
Here $c$ is the new symbol and $\eta$ represents the last
coefficient on $E/T$ relative to the projection just used.
It is a square on grades. Indeed its multiplication pairing in
the powers basis has determinant $(-1)^{z(z-1)/2}$. In a valuation
basis, if the degree of the multiplier is $ju$, entry $(a,b)$
has valuation at least $(a+b+j)/z$ in $T$-units, with equality
precisely for $a+b+j\equiv0\bmod z$. The unique minimizing
permutation has one fixed index and $(z-1)/2$ pairs, hence the
same sign. Its total valuation $z-1+j$ is even by the change of
basis formula. The leading coefficient to the $z$-th power is
a square after removing prime powers. Both assertions give the
claim since $z$ is odd. The factor $\eta^z$ in $\mathcal I_T$
can consequently be omitted in \eqref{gr:prime}. Its valuation
in $D$ is a multiple of $2e$, its angular norm is square, and
the square laws on the two fields kill the corresponding factors.
This argument also proves invariance under transport of the
oriented line.
\end{proof}

\begin{lemma}\label{gr:restrict}
For any earlier tame part $T$, on $\mathcal I_T$ one has, with
$e=e(D/T)$, $f=f(D/T)$ and $l=ef$,
\[
 \Theta_D(x)=
 \begin{cases}
 \delta_{D/T}(x), &e\ \text{even},\\
 \Theta_T(x)^l\lambda_{D/T}^{v_T(x)}, &e\ \text{odd}.
 \end{cases}
\]
In particular $\Theta_D|_{F^\times}=\delta_{D/F}$.
\end{lemma}
\begin{proof}
For $e$ even the ordinary angular factor and the square law give
$i_D^{ev_T(x)/2}\epsilon_D(\operatorname{ac}_D x)$, which is
$\delta_{D/T}(x)$ by \eqref{gr:scalar} at $x$ divided by its
value at one. If $b_D$ is odd there is an extra unit sign.
The diagonal count shows that the change from even to odd
remaining degree occurs at even physical order. Indeed modulo
two only this change contributes a dimension difference of one
and a diagonal position occurs precisely at even order.
At that predecessor the remaining ramification is already odd,
since at order $t$ a remaining ramification $h$ becomes
$\gcd(h,t)$. The remaining residue degree is even. Elements
of $T$ have even valuation in this predecessor, and their unit
parts become squares in the final residue field. This removes
the extra sign.

For $e$ odd the restrictions on units agree by the even residue
degree when $l$ is even. When $l$ is odd the earlier dimension
differences are multiplied by odd integers and the later ones
are even. The two sides have equal squares. If $e(T/F)$ is
odd, restriction to $F$ detects the sign by the determinant
tower formula, since $\delta_{D/T}$ is unramified with prime
value $\lambda_{D/T}$ by \eqref{gr:scalar}. If $e(T/F)$ is
even, the selected change defining \eqref{gr:prime} is the same
for $T$ and $D$. Relative to its predecessor the degree of the
residue field is multiplied by $f$, the ramification and $R$
by $e$, and $J$ is raised to $l$. The difference of the new
exponent of $\mathcal H$ from $l$ times the old one is $2f(1-e)$
times the old relative residue degree, divisible by four. The
angular terms agree since $l(f-1)$ is even. Induction of $\lambda$
in stages proves the identity on the common $Z$, sufficient by
its odd valuation in $T$.
\end{proof}

\subsection{The matched and unmatched factors}
To compare the Gauss sums from the two lines $A,B$, we separate
the factors of $D_A\otimes_F D_B$ according to the two induced
embeddings of $T$. Here $P_\iota$ denotes the $\iota$-conjugate of
the minimal polynomial of $\gamma$ over $T$, and
$H=\prod_{\iota\ne1}P_\iota(\gamma)$ as in the proof of
\eqref{gr:a}. With $U,E,T,z,w$ as at the separation cut, put
\[
 \begin{gathered}
   d_i=[K_i:D_i],\quad j_i=d_i/z,\quad j=j_Aj_B,\quad
   e_i=e(D_i/T),\quad f_i=f(D_i/T),\quad l_i=e_if_i,\\
   \ell=l_Al_B,\qquad m q_A=j_A l_A,\qquad n q_B=j_B l_B,\\
   h_T=\Nr_{E/T}H,\qquad h_0=v_T(h_T),\qquad v=w+h_0 .
 \end{gathered}
\]
The $j_i$ are powers of $p$. In this subsection $M$ indexes
the field factors of $D_A\otimes_F D_B$. Put $Y'_M=Y_M^{1/j}$. A factor is \emph{matched} if
the two embeddings agree on $T$.

\begin{lemma*}[Initial values of the resultants]
In the groups of homogeneous elements with $p$ inverted,
\[
 Y'_M=
 \begin{cases}
 \operatorname{in}(\operatorname{Res}(P_s,P_t))^{-1}, & M\text{ unmatched, with embeddings }s\ne t,\\
 ((c_A-c_B)/\operatorname{in}H)^{-z}, & M\text{ matched}.
 \end{cases}
\]
\end{lemma*}
\begin{proof}
Over a common tame splitting field for the tame parts, the
interior adjustment in the proof of Proposition~\ref{vp:interior},
applied at the old cut on both blocks, makes the old approximations commute with that field without
altering their initials or the error bound. Write $C$ for their
cross commutator on an unmatched rectangle and $\Delta$ for its
perturbation. In the present units
$\nu(\Delta X)\ge\nu(X)-2h$. On the other hand
\[
        \nu(CX)<\nu(X)-2h\qquad (X\ne0).
\]
Indeed the opposite inequality on the repeated old space would
make the initial of $X$ linear over $\operatorname{gr}E$
by \eqref{align:crit}, since the old critical order exceeds
$2h$. A map linear over the splitting field cannot then have
nonzero initial between the two distinct actions of
$\operatorname{gr}T$. Distinct tame embeddings are already
distinct on grades. Thus $C$ is invertible and $C^{-1}\Delta$
strictly raises the filtration. Its sum with the identity has
principal determinant, by reduction on the finite flag of a
lattice modulo its prime. Faithfulness of tame extension on
initials gives the claimed determinant over the factor itself.
Each old pair occurs $j$ times. On a matched factor apply this
calculation to every complementary old line. It determines the
initial of each complementary value from its norm. On a totally
wild line the graded norm sends $x$ to $x^{p^a}$ for the degree
$p^a$, as follows by the determinant of graded multiplication.
This map is injective even in characteristic $p$. The product of
the complementary initials is therefore $\operatorname{in}H$,
so division of the full relation gives the new symbols relative
to $P_s$ as $c_i/\operatorname{in}H$. By the monic calculation,
\[
                   Y'_M=((c_A-c_B)/\operatorname{in}H)^{-z}.
\]
The second polynomial contributes exponent $j_B$ by the purely
inseparable graded degree and the multiplicity, and taking the
norm contributes $d_A$. All equalities here are in the groups
of homogeneous elements with $p$ inverted.
\end{proof}
Let $e=\operatorname{lcm}(e_A,e_B)$, $g=\gcd(e_A,e_B)$,
$a_i=e/e_i$, $t=ev$. Put
\[
     P_i^*=\prod_{\rm matched}\Nr_{M/D_i}Y'_M,\qquad
     N_i^*=(\Nr_{K_i/D_i}y_i)^{1/j}.
\]

\begin{lemma*}[The norm identities]
With $i'$ denoting the other side,
\begin{equation}\label{gr:norms}
\begin{aligned}
   N_A^*&=P_A^*h_T^{-l_B},&
   N_B^*&=P_B^*((-1)^{d_0-1}h_T)^{-l_A},\\
   v_{D_i}P_i^*&=gf_{i'}t,&
   v_{D_i}N_i^*&=e_i l_{i'}w .
\end{aligned}
\end{equation}
\end{lemma*}
\begin{proof}
Multiplication of the ordered resultants gives \eqref{gr:norms}.
The reversal uses that $z$ is odd, and the total matched
residue degree is $\ell/e$ over $T$.
\end{proof}

As $d_A d_B/j=z^2\equiv1\bmod4$, it suffices to prove
\begin{equation}\label{gr:target}
        \Omega_F^{1/j}
          \frac{\Theta_{D_A}(N_A^*)}{\Theta_{D_B}(N_B^*)}
        =\prod_M\lambda_{M/F}\mathcal G_M(Y'_M).
\end{equation}
The odd roots leave both parity and angular square class unchanged.

Put $\delta_i=\delta_{D_i/T}$ and $\lambda_i=\lambda_{D_i/T}$.

\begin{lemma*}[The unmatched contribution]
After extracting the base constant \eqref{gr:base} to power
$\ell$ from all factors, the unmatched contribution is
\begin{equation}\label{gr:unmatched}
    \delta_A(h_T)^{l_B}\delta_B((-1)^{d_0-1}h_T)^{l_A}.
\end{equation}
\end{lemma*}
\begin{proof}
On the unmatched factors the Gaussians for reversed arguments
cancel, since reversal negates the argument. If a factor of
$T\otimes_F T$ is preserved by reversal, the quadratic form
with the antisymmetric coefficient has a half-dimensional
isotropic subspace, its fixed field. We apply \eqref{gr:scalar}
to the fibers over these base factors. The determinant of
the product action is the product of the two permutation
determinants to powers $l_B,l_A$, restricted by norm.
This gives \eqref{gr:unmatched}.
\end{proof}

It remains to include the matched product over $T$.

\subsection{Comparison of the signs}
\begin{proposition}\label{gr:comparison}
Suppose $p$ is odd. Let $A,B$ be oriented full lines of distinct
classes, with the separation data of Proposition~\ref{dis:row}.
For the characters $\Theta_{D_A},\Theta_{D_B}$ of
\eqref{gr:char}--\eqref{gr:prime}, identity \eqref{gr:target}
holds. Consequently the pair satisfies \eqref{dis:graded}.
\end{proposition}
\begin{proof}
We compare the product over the matched factors with the character
quotient after extracting \eqref{gr:unmatched}. When both relative
ramification indices are odd, the angular signs suffice. Otherwise
we order the lines by the powers of two in their ramification
indices. In the mixed case the parity of $t=ev$ determines whether
the prime value in \eqref{gr:prime} is needed.

In \eqref{odd:formula} the multiplicities are $q'_i=q_i$ in the present notation.
Thus the layer factors just computed have exponent $q_Aq_B/j$
and each active sign in \eqref{odd:sigma} has exponent
$f(T/F)\ell w/2$ on $i_F$ by \eqref{gr:norms}.
Write $\iota=i_T=\epsilon_T(-1)$ and
$\Theta_i=\Theta_{D_i}$ for $i\in\{A,B\}$.

\smallskip
\noindent\emph{1. Both relative ramification indices odd.}
Then $L$ is odd. Put $I=1$ for even $v$, zero otherwise, with
parity read in the localization at two. Write
\[
 Z_i=\epsilon_T(\operatorname{ac}_T\Nr_{D_i/T}N_i^*),\quad
 Z_0=\epsilon_T\left(\operatorname{ac}_T
                     \prod_{\rm matched}\Nr_{M/T}Y'_M\right),
 \quad \eta_0=\epsilon_T(\operatorname{ac}_T h_T).
\]
Then $Z_A=Z_0\eta_0^\ell$, $Z_B=Z_A \iota^{(d_0-1)\ell}$.
The two signs \eqref{odd:sigma} are trivial. Write
$r=v_U(\eta)\in2\mathbf Z$ in \eqref{gr:a}. The leading
last-coefficient grade is $h_0-r$ in $U$-units, since the
functional is divided by $H$. Thus $2h/u=w+h_0-r=v-r$.
The subgroup generated by $w$ has odd order, so a separating
position occurs exactly at $I=1$. The square $\eta$ contributes
trivial residue sign, giving Gaussian $G_T\eta_0$.
Taking the graded determinant to $U$ and the odd norm to $T$
identifies the resultant sign at exponent $q_Aq_B/j$ with $Z_A$.
The Gaussian exponent $\ell/L^2$ equals $\ell$ modulo four.
For a zero symbol the exponent is $\ell/L$ and the sign with
$d=(L-1)/2$ in \eqref{gr:sep} gives the same answer.
The earlier layers therefore give
\begin{align*}
 \Omega_F^{1/j}
 &= (G_T\eta_0)^{\ell I}
        Z_A^{(m+n)w_++(m+n+1)I}\\
 &= G_T^{\ell I}Z_0^I Z_A^{b_{D_A}+b_{D_B}} .
\end{align*}
Indeed $Z_A=1$ when either multiplicity is even. Otherwise
the earlier dimensions scale by $m,n$ modulo two, the new
ones add $(m-1)I,(n-1)I$, and later differences are even.

After removing the angular norm sign of exponent
$e_0-1+b_{D_i}$, each character is unramified. By
Lemma~\ref{gr:restrict} and \eqref{gr:norms} their quotient is
$(\lambda_A^{l_B}\lambda_B^{l_A})^w$. The unit signs cancel
the $b_{D_i}$ terms and leave $\iota^{(e_0-1)(d_0-1)\ell}$, the
base constant. In this cancellation a reversal sign with
$b_{D_B}$ is trivial since $\iota=-1$ and $\ell$ odd imply
$b_{D_B}$ even.
For even $v$ the matched factor is $G_T^\ell Z_0$ by
\eqref{gr:scalar} at one and odd relative ramification. For
odd $v$ it is the unramified determinant
$\lambda_A^{l_B}\lambda_B^{l_A}$. Together with
\eqref{gr:unmatched} this gives exponent $v-h_0=w$.

\smallskip
\noindent\emph{2. Reduction when a relative ramification index is even.}
We order the lines by decreasing $2$-part of ramification, so that $a_A$ is odd.
To check reversal directly, \eqref{gr:sep},
\eqref{gr:full} and \eqref{gr:half} invert $\Omega_F$ on exchanging
the two lists. In \eqref{gr:sep} use $G^2=i_T$ and the resultant
sign $(-1)^{MN}$ for the two nonzero symbols. In
\eqref{gr:half} the change of sign of $Lw$ contributes
$i_p^{v_s}$ per slot, equal to $G_s^2$, and the full factors
are signs. Each $Y'_M$ is negated, inverting its Gaussian.
The residual multiplier is
\[
 \prod_M\lambda_{M/F}^2=
 \delta_{D_A/F}(-1)^{[D_B:F]}
 \delta_{D_B/F}(-1)^{[D_A:F]},
\]
by the determinant of the tensor permutation action. These are
exactly the extra signs in the character quotient by
Lemma~\ref{gr:restrict} and the norm of $-1$. The base constant
is one and the unmatched part is $\delta_A(h_T)^{l_B}$.
Write $Z_i^*=\epsilon_{D_i}(\operatorname{ac}_{D_i}P_i^*)$.
For even $e_i$ and even $gf_{i'}t$, the restriction formula gives
\[
 \Theta_i(N_i^*)=i_{D_i}^{gf_{i'}t/2}
                         Z_i^*\delta_i(h_T)^{l_{i'}} .
\]
In the applications the reversal factor on the second argument
is raised to even $l_A$. For odd $b_{D_i}$ let $B_0$ precede the unique change from
even to odd remaining graded degree. As in
Lemma~\ref{gr:restrict} the change is at even physical order,
so already at $B_0$ the remaining ramification is odd and the
remaining residue degree even. Since $e_i$ is even this change
occurs strictly after $U\subset U[c_i]$ (the latter is an equality
for a zero symbol). The powers calculation gives
$\operatorname{in}(y_i)\in U[c_i]\subset B_0$. In the case at
hand its final valuation is even by \eqref{gr:norms} and the
odd totally ramified norm degree. It is thus even in $B_0$.
After division by a square with that valuation the residue
becomes square in the final field by even residue degree.
Taking norms and odd roots preserves this property, removing
the possible extra unit sign.

If $t$ is even, let
$R_0=\prod_{\rm matched}\epsilon_M(\operatorname{ac}_M Y'_M)$.
Then $Z_i^*=R_0^{a_i}$, since the prime parts are squares and
the norm raises the angular sign by the relative ramification
index. The matched product is $\iota^{\ell/2}R_0$ by
\eqref{gr:scalar} at one.

\smallskip
\noindent\emph{3. Both relative ramification indices even.}
In this case
$\Omega_F^{1/j}=1$. For odd $L$ the two multiplicities are
even and $4\mid\ell w$. For even $L$ there is no separating
position. With two nonzero symbols the earlier product is one,
and if $\ell w$ has exactly one factor of two both ramification
indices remaining after the two symbols are odd. With one zero
symbol \eqref{gr:full}--\eqref{gr:half} leave
$\iota^{\ell w_-/(2L)}$, cancelling the zero side's sign
$\iota^{(e_0-1)\ell w/2}$ since $Lw$ is odd. An active sign on the
nonzero side forces $4\mid\ell w$.
The character quotient is $Z_A^* Z_B^*$. For even $t$ this is
$R_0$ if $a_B$ is even.
If both $a_i$ are odd then $R_0=1$. Choose a nonzero side,
say $A$, and divide the matched arguments by an element of
$\mathcal I_{D_A}$ of valuation $t/a_A$. This exists because
$t/a_A=e_Av\in\mathbf Z[1/p]$ on a nonzero side by the
homogeneous degree of its symbol and the odd wild degree. The
valuation is even since $a_A$ is odd. Its total norm
is square since $l_B$ is even. Negating a normalized prime of
$D_A/T$ preserves the normalized residues, since $c_A^z$ has
even valuation and $z$ is a Frobenius power. It pairs the
residue embeddings without fixed points by negating the residue
of $\pi_A^{e_A/g}/\pi_B^{e_B/g}$. The pairing commutes with
Frobenius, so the product is square over the base.

For odd $t$ and both $a_i$ odd, divide all matched arguments
by a common $x\in\mathcal I_{D_A}$ of odd valuation. The remaining
even arguments give one to $Z_A^* Z_B^*$ by the norm rule.
If $a_B$ is even, $L$ exhausts the $2$-part of $e$ so the
second symbol vanishes. The matched arguments already come
from one such $x$. The norm products of this common element
are $x^{l_B}$ and $\Nr_{D_A/T}x$. The angular sign is
$\lambda_A^{l_B}\delta_B(\Nr_{D_A/T}x)$ by the even-index
discriminant formula, using
$v_T(\Nr x)\equiv f_A\bmod2$. This is exactly the matched
product by \eqref{gr:scalar} over $D_A$ at odd valuation.

\smallskip
\noindent\emph{4. Mixed ramification and even $t$.}
Here $e_A$ is even and $e_B$ is odd. Thus $q_A$ is even
and $y_B$ is square by the symbol power $-q_A$. Removing the
unmatched term leaves respectively the character quotient and
the homogeneous phase
\[
   R_0 \iota^{\ell v/2+(e_0-1)\ell w/2},
   \qquad \iota^{\ell(1+v)/2+(e_0-1)\ell w/2}.
\]
For odd $L$ the second formula follows from \eqref{odd:sigma}
on $A$ and \eqref{gr:sep} at even $v$. For even $L$ the
second symbol vanishes and $4\mid e_A$. The half shifts give
$\iota^{(e_0-1)\ell/(2L)}$ and the first sign gives
$\iota^{\ell w/2}$. Since $Lw$ is odd and $v-w=h_0$ is integral,
these give the displayed exponent. Multiplying before reducing
parity, and using $\ell v=gf_Af_Bt$, gives $\iota^{\ell/2}R_0$.

\smallskip
\noindent\emph{5. Mixed ramification and odd $t$.}
Since $e_B$ and $t$ are odd, the second symbol vanishes.
At this change on $A$ the remaining ramification becomes odd. Let
$Z=(c_A/\operatorname{in}H)^z$, $x=\Nr_{D_A/T}Z$ and write
$\Phi$ for the product of the $J$ and $\mathcal H_U$ terms of
\eqref{gr:prime}. All matched arguments are $Z^{-1}$.
The right side of \eqref{gr:target} is
$\delta_A(h_T)^{l_B}\lambda_A^{l_B}\lambda_B^{f_A}$
by \eqref{gr:scalar} over $D_A$. By \eqref{gr:norms},
$N_A^*=(Zh_T)^{-l_B}$ and $N_B^*=(x h_T^{l_A})^{-1}$.
Lemma~\ref{gr:restrict} gives the character quotient
\[
 \delta_A(h_T)^{l_B}\lambda_B^{f_A}
       \left(\frac{\Theta_T(x)}{\Theta_A(Z)}\right)^{l_B}
                         \iota^{(e_0-1)\ell h_0/2}.
\]
There is no diagonal sign or separating term. In
\eqref{gr:full}--\eqref{gr:half}, $J=\epsilon_T(Q)^{q_A}$
by norm transitivity and odd $z,j_A$.
Set $\alpha=q_Aq_B/j$, $X=M\alpha=(l_A/L)l_B$ and
$R=e_Av$. Since $m=LM$, $q_B=j_B l_B$ and $e_A/L$ is odd
at two, the angular exponent on $\epsilon_T(Q)$ is
\[
 \alpha w_++X(w_++w_-)
          \equiv q_A l_B\bigl[b_T+f_A(d_0-1)\bigr]\pmod2.
\]
Indeed for even $q_A$ the product $M q_A=j_A l_A/L$
forces $f_A$ even. For odd $q_A$ we have
$M\equiv l_A/L\bmod2$. This gives the angular factor in
$\Phi^{l_B}$. For a half shift use
$(1-\sigma_s)(1+L-Lv)\equiv0\bmod4$,
since $\sigma_s,Lv$ are odd and $L$ even. This replaces
$1+L+\sigma_s-Lv$ by $\sigma_s(2+L-Lv)$.
The required fourth-root exponent follows from
\[
 X(2+L-Lv)-f_A l_B(2+e_A-R)
                   =2(X-f_A l_B)\equiv0\pmod4.
\]
In \eqref{gr:half} the minus term uses $Lw$ in place of $Lv$,
leaving
\[
             \Omega_F^{1/j}=\Phi^{l_B}\iota^{w_-\ell h_0/2}.
\]
Since $\iota^{w_-}=\iota^{e_0-1}$, \eqref{gr:prime} now gives
\eqref{gr:target}. This completes the proof.
\end{proof}

\section{The arithmetic comparison on one wild orbit}\label{cmp:sec}

We prove the pair identities \eqref{cmp:L} and \eqref{cmp:e}
on a fixed wild orbit. This supplies the common-orbit case of
\eqref{pair:goal} and the ordered comparisons needed in
\S\ref{sec:agreement}. The tensor product has two contributions.
The wild invariants give a tame representation over the stabilizer
field. On their complement, varying the multiplicities
affects the local constant through determinants. We shall identify
the argument of these determinants with the change of additive
character in Theorem~\ref{com:result}. In this step the equal-degree
comparison in \textup{PP3} enters twice, once for an adjoint
representation and once for two distinct interior lifts.

\subsection{The normalization on a repeated line}

Let \(\alpha\) be a wild constituent of dimension \(d\) with
stabilizer \(W_D\), and let \(\eta\) be an extension of \(\alpha\)
to \(W_D\). Put
\[
 U=\Ind_{D/F}\eta,\qquad r=d[D:F],\qquad
 T(\tau)=\Ind_{D/F}(\eta\otimes\tau)
\]
for irreducible tame \(\tau\) over \(D\). In this section \(D\) denotes
a field. The Heisenberg dimension of \S\ref{com:sec} will no longer
be needed. We realize the assigned class on its parameter field
\(K=F[\beta]\) and identify the maximal tame part with \(D\)
using the lift of \(\alpha\). Thus \(K/D\) is totally ramified of
degree \(d\) and \(k_K=k_D=k\). Write \(D_h/D\) for the unramified
extension of degree \(h\), \(K_h=KD_h\), and \(k_h\) for the common
residue extension. In the null class \(K=D=F\).

Proposition~\ref{dis:simultaneous} supplies the representation
\(X(U)\) in multiplicity one on this line, with
\(\omega_{X(U)}=\det U\). We denote its finite label by \(\lambda_*\)
and its scalar on simultaneous field elements, relative to
\(T_1\) of \S\ref{com:sec}, by \(r_*\). Thus \(r_*\) is a tame
character of \(K^\times\) restricting to \(\lambda_*\) on residue
units. In degree one we first remove the common scalar character.

Let \(\tau=\Ind_{D_h/D}\chi\) have regular residue character
\(\bar\chi\). For the image \(B(T(\tau))\) we take the extended type
with finite Green label and simultaneous scalar
\begin{align}
 \lambda_h&=(\lambda_*\circ\Nr_{k_h/k})\,
       \bar\chi^{\,d}\epsilon_{k_h}^{(h-1)c},\label{cmp:label}\\
 r_h(y)&=r_*(y)^h(\det\tau)(\Nr_{K/D}y),\qquad y\in K^\times .
                                                        \label{cmp:prime}
\end{align}
Here \(c\) is as in \S\ref{com:sec},
\(\epsilon_{k_h}=\epsilon\circ\Nr_{k_h/k}\), and \(c=0\) for a scalar class.

\begin{lemma}\label{cmp:bij}
Equations \eqref{cmp:label}--\eqref{cmp:prime} define a bijection
on the fixed class in multiplicity \(h\). Its central character is
\(\det T(\tau)\).
\end{lemma}
\begin{proof}
On \(k^\times\) the quadratic term in \eqref{cmp:label} has exponent
\(h(h-1)c\) and is trivial. The norm on residue units from \(K\) to
\(D\) is the \(d\)-th power, and the determinant of the unramified
induction on units is \(\bar\chi|_{k^\times}\). Thus the two
prescriptions agree on units. They specify an extended type by
Lemma~\ref{com:levi}. The power \(d\) acts invertibly on the whole
residue character group, of order \(|k|^h-1\) prime to \(p\).
It commutes with Frobenius, and both remaining factors of the label
are norm lifts and hence Frobenius invariant. Thus the map on
labels and its inverse preserve the exact orbit length.
For a fixed residue orbit the determinant of \(\tau\) on a prime
of \(D\) is \((-1)^{h-1}\) times the value of \(\chi\) on that
prime. Since \(v_D(\Nr_{K/D}\varpi_K)=1\), varying the unramified
part of \(\chi\) gives every extension scalar exactly once.
The classification of maximal types proves the bijection.

On \(x\in F^\times\) the simultaneous operator on the repeated
space acts by the \(h\)-th power of the one-copy operator, since
conjugation on the off-diagonal coordinates is trivial. Hence
\[
 \omega_{B(T(\tau))}(x)
  = (\det U)(x)^h(\det\tau)(x)^d
  = (\det T(\tau))(x).
\]
The second equality follows by applying the determinant of induction
to the virtual dimension-zero difference
\(\eta\otimes\tau-h\eta\) and using transfer.
\end{proof}

\begin{theorem}\label{cmp:theorem}
Assume \textup{PP1--PP3}. Let \(T_i=T(\tau_i)\), \(i=1,2\), be two
parameters of ranks below \(p^{k+1}\) on the fixed orbit, and let
\(B(T_i)\) be given by the prescription
\eqref{cmp:label}--\eqref{cmp:prime}, with the one-copy choice of
Proposition~\ref{dis:simultaneous}. Then
\begin{align}
 L_F(s,B(T_1)\times B(T_2)^\vee)&=L_F(s,T_1\otimes T_2^\vee),
                                                        \label{cmp:L}\\
 \varepsilon_F(s,B(T_1)\times B(T_2)^\vee,\psi_F)
      &=\varepsilon_F(s,T_1\otimes T_2^\vee,\psi_F).\label{cmp:e}
\end{align}
\end{theorem}

The proof uses the tame lift identity \eqref{eq:tl},
Theorem~\ref{com:result}, the raw local coefficient of
Corollary~\ref{vp:analytic} and the finite results in
Input~\ref{cmp:finin} below. No identification of \(B(T_2)^\vee\)
with the value of \(B\) at another parameter is presumed.

\subsection{A finite identity for the depth-zero calculation}

We give the finite argument since the case of contragredient
cuspidals in equal degrees controls an Euler factor. Let \(k\) now
be a finite field of order \(q\), with nontrivial additive character
\(\psi\). Write \(N_{j/i}\) for the norm \(k_j^\times\to k_i^\times\).
For positive integers \(a,b\) set \(g=(a,b)\), \(l=\operatorname{lcm}(a,b)\).
For characters \(\alpha,\beta'\) on \(k_a^\times,k_b^\times\) put
\begin{align*}
 G_j(\xi)&=q^{-j/2}\sum_{z\in k_j^\times}
       \xi^{-1}(z)\psi(\operatorname{Tr}_{k_j/k}z),\\
 \mathcal A(\alpha,\beta')&=(-1)^{ab-g}
   \prod_{i=0}^{g-1}G_l\bigl((\alpha\circ N_{l/a})
                   ((\beta')^{q^i}\circ N_{l/b})\bigr).
\end{align*}
Arbitrary labels are allowed. If \(\alpha\) has orbit length \(s\mid a\),
it is the norm lift of a regular label in degree \(s\).
Write \(P_\alpha\) for the unique generic constituent of the parabolic
product of \(a/s\) copies of the corresponding cuspidal, and similarly
for \(P_{\beta'}\). For a product of tori the cuspidal multiset is the union
of those of the factors. In the normalization of \cite[\S\S3--4]{SZ}, put
\[
 \mathcal E(\alpha,\beta')=\omega_{P_{\beta'}}(-1)^a\,
        \Gamma^*(P_\alpha\times P_{\beta'}^\vee,\psi),
       \qquad \Gamma^*=q^{-ab/2}\Gamma .
\]
The dual on the second argument belongs to the finite Shahidi
convention.

\begin{inputthm}[Finite representation and trace formulas]\label{cmp:finin}
We use the following three finite-field results.
\begin{enumerate}
\item For the virtual character of \(\GL_n(k)\) attached to a
labeled torus, Green's formula sums over torus elements with
the prescribed characteristic polynomial. We use the form of
Green's formula and the accompanying symmetric-group expansion
given by He \cite{He}.
Parabolic product corresponds to multiplication under the
characteristic map \cite[IV (4.1)]{Mac}. The coefficients of
\(K_{\lambda\nu}\) are nonnegative and, for a nonzero polynomial,
its degree is \(n(\nu)-n(\lambda)\) by \cite[III (6.5)]{Mac}.
Our normalization of the primary Green polynomials is
\cite[III (7.6$'$), (7.8), (7.11)]{Mac}.
\item The generic line of a parabolic product and the Whittaker
sums are given by \cite[Ths.~2.2, 3.14]{SZ}.
In our convention \(\mathcal E\) is symmetric by
\cite[Th.~3.7 and Cor.~3.8]{SZ} and multiplicative in both
cuspidal multisets by \cite[Prop.~4.1]{SZ}. For two cuspidals
of degrees \(a,b\), its absolute value is \(q^{-a/2}\) if
\(a=b\) and the two cuspidals are contragredient, and one
otherwise \cite[Prop.~4.2]{SZ}.

Against the trivial character, a degree-\(j\) cuspidal of regular
label \(\xi\) gives \((-1)^{j-1}G_j(\xi)\).
For \(j\ge2\) this follows from \cite[Th.~1.1 and \S3.2]{Nien}
and \cite[Cor.~3.15 and Prop.~4.9]{SZ}. With trivial second
character, inversion of the summation variable in Nien's formula
gives \((-1)^{j-1}q^{1-j}\sum_{x\ne0}\xi^{-1}(x)
\psi(\operatorname{Tr}x)\). The conversion of
\cite[Cor.~3.15]{SZ} and the normalization of \(\Gamma^*\)
multiply this by \(q^{j-1-j/2}\). For \(j=1\) inversion in
\cite[Th.~3.14(2)]{SZ} gives the same formula directly.
\item The compactly supported Grothendieck--Lefschetz trace formula
over a finite field is \cite[Rapport, 3.2 and Applications,
(1.1.1)]{Trace}. For the Lang covering of a torus and the
Artin--Schreier covering of the additive group, the associated
character sheaves give the prescribed values on rational points
and their norm pullbacks on extensions
\cite[Applications, 1.4--1.7, especially (1.7.6)--(1.7.7),
and (1.9.2)]{Trace}. The norm on the additive group is the trace.
For a label \(\xi\) on
\(k_s^\times\) and \(s\mid l\), the Hasse--Davenport norm-lift
identity \cite[Th.~5.14]{LN} gives
\[
 G_l(\xi\circ N_{l/s})=(-1)^{l/s-1}G_s(\xi)^{l/s}.
\]
\end{enumerate}
\end{inputthm}

\begin{lemma}\label{cmp:finite}
For all labels \(\alpha,\beta'\), including those of shorter orbit,
one has \(\mathcal E(\alpha,\beta')=\mathcal A(\alpha,\beta')\).
\end{lemma}
\begin{proof}
The proof has four steps. We compute the generic projection even
for singular labels, express its values over extensions as traces
of Frobenius, and use their absolute values to bound the order of
\(\mathcal E/\mathcal A\). Fourier inversion on the full label
groups then determines this ratio.

\smallskip
\noindent\emph{Step 1. Generic projection.}
For a torus with factor lengths \(s_j\), the
Whittaker projection of its virtual torus character multiplied by
\((-1)^{\sum_j(s_j-1)}\) gives the Bessel function of the generic
constituent. Indeed the Green expansion for a fixed cuspidal
multiset is supported on its packet of irreducibles. In the
symmetric-group expansion the identity cycle type for each
multiplicity gives, up to the torus sign, the parabolic product
of the cuspidals. This follows by multiplication of the degree-one
power sums in each primary factor. Every irreducible in the packet
occurs there since its coefficient is a product of dimensions of
symmetric-group representations. The open parabolic cell gives
precisely one generic line in that product, also with repetitions.
Thus at most one irreducible in the packet contributes to the
projection. Its signed multiplicity is the trace of the Whittaker
projector. At unipotent arguments Green's formula has all torus
eigenvalues one, so the trace is independent of the label on the
fixed torus. Computing with regular labels on the separate factors
gives the stated sign. This proves the projection formula also at
singular labels.

\smallskip
\noindent\emph{Step 2. Traces over extensions.}
We extend the two tori to \(k_m\) for every \(m\ge1\), using
torus norms on the labels and trace on the additive character.
Let \(\mathcal E_m\) be the resulting value. We claim that
\begin{equation}\label{cmp:powers}
                    \mathcal E_m=\sum_i n_i z_i^m
            \qquad(n_i\in\mathbf Z,\ z_i\ne0)
\end{equation}
with finitely many terms independent of \(m\).
Here the integrality of the multiplicities matters. We give the
trace construction in detail.

For each torus we consider the variety of pairs of a matrix and
torus coordinates with the same characteristic polynomial. Over
an algebraic closure the strata record the equal-coordinate blocks
and the Jordan partition \(\nu\) at each distinct eigenvalue. The
coordinates are indexed by the geometric points of the permutation
set defining the torus. For a block with partition \(\nu\) we use
the graded symmetric-group representation with class polynomial
\[
   \sum_{\lambda\vdash |\nu|}
        X^{n(\nu)}K_{\lambda\nu}(X^{-1})[\operatorname{Sp}_\lambda],
        \qquad n(\nu)=\sum_{i\ge1}(i-1)\nu_i .
\]
Here \(K_{\lambda\nu}\) is the Kostka--Foulkes polynomial and
\(\operatorname{Sp}_\lambda\) the Specht representation. The
polynomial coefficients in this class are nonnegative integers,
with exponents nonnegative since
\(\deg K_{\lambda\nu}\le n(\nu)\) for a nonzero coefficient. The
graded trace at a permutation of cycle type \(\rho\) is
\(Q_\rho^\nu(X)\), by the expansion of a power sum in Schur
functions. We form the tensor product over the blocks, taking the
representation on the coordinate set of each block, so that
bijections of the sets act functorially. We take coefficients in
\(\overline{\mathbf Q}_{\ell_0}\) for a prime
\(\ell_0\ne p\), with an identification with \(\C\).
On each orbit of strata the spaces are constant on the geometric
strata. Permutations of the finite sets give their descent maps.
We tensor the part of degree \(j\) with the Tate twist
\(\overline{\mathbf Q}_{\ell_0}(-j)\) and extend by zero from
that orbit. Equivalently, the construction sums the extensions by
zero from the geometric strata with their permuted descent data. The spaces
are in cohomological degree zero. Frobenius therefore permutes
the factors with no cohomological sign and acts by \(q^j\)
on the twist in degree \(j\). For its \(m\)-th power a cycle of \(h\) blocks
has trace given by the return permutation at \(X=q^{mh}\),
by the trace of a cyclic tensor permutation. These are exactly
the primary Green polynomials on that stratum.

We tensor with the Lang character sheaf normalized to give the
label on rational points, hence its norm pullback over an
extension, and sum along the projection to the matrix. For each
matrix the sum is over the torus elements with its characteristic
polynomial, each once, as in Green's formula in
Input~\ref{cmp:finin}(i). In particular
no division by the order of a Weyl group is introduced.
The torus sign is also
an exponential in \(m\), since a cycle of length \(s\) contributes
\((-1)^{s-(s,m)}=((-1)^{s-1})^m\). This realizes the signed
torus character sums in all extensions. The Whittaker projector
is a sum over an upper unipotent group, with its additive
character, divided by its order. The finite formulas of
\cite[Th.~3.14]{SZ} likewise use sums of products of these
Bessel functions over matrices, with a possible additive
character of an inverse entry. For example in equal degree \(n\),
writing \(P=P_\alpha\), \(P'=P_{\beta'}\), one has
\begin{equation}\label{cmp:finite-equal}
 \Gamma^*(P\times(P')^\vee,\psi)
  =q^{-n^2/2}\omega_{P'}(-1)
       \sum_{X\in\GL_n(k)}
       \psi((X^{-1})_{n1})J_{P,\psi}(X)J_{P',\psi^{-1}}(X).
\end{equation}
In every degree each unipotent quotient sum equals the full
sum divided by the unipotent order. Central character factors can
be inserted by multiplying an argument by a central matrix.
The normalizing powers of \(q^{m/2}\) rescale the bases in
\eqref{cmp:powers}. All sums now run over fixed varieties with the
trace functions just described. The compactly supported trace
formula gives \eqref{cmp:powers}, with the multiplicities given
by alternating dimensions of generalized eigenspaces.

\smallskip
\noindent\emph{Step 3. Absolute values and torsion.}
Let \(k_0\) count the pairs of geometric character coordinates
whose product is trivial, among the \(ab\) pairs. This number is
unchanged by base extension. Indeed the geometric coordinates
are characters in the direct limit under norm pullback, which
is injective since finite field norms are surjective. Extension
replaces the Frobenius permutation by its \(m\)-th power without
changing that list of characters. A matching pair of length-\(s\) cuspidal
orbits contributes \(s\) trivial coordinate pairs. Thus the
cuspidal absolute values and multiplicativity give
\( |\mathcal E_m|=q^{-mk_0/2}\).
After rescaling the bases in \eqref{cmp:powers}, the sum has
absolute value one for every \(m\). We combine equal bases and
let \(R\) be the largest modulus of the remaining bases. In the
absolute square, the coefficient of \(R^2\) is the sum of the
squares of the integer multiplicities at modulus \(R\). Indeed,
\(z_i\overline{z_j}=R^2\) forces \(z_i=z_j\) and \(|z_i|=R\). The same is true for the
smallest squared modulus. Linear independence of the distinct
exponentials forces both moduli to be one, and the sum of the
squares to be one. Undoing the rescaling gives
\(\mathcal E_m=\pm z^m\) with a fixed sign.
Over \(k_l\) the tori split. The rank-one calculation gives
\(ab\) Gauss sums in \(g\) cycles of length \(l\), hence
\(\mathcal E_l=\mathcal A^l\) since \((ab-g)l\) is even.
In particular \((\mathcal E/\mathcal A)^{2l}=1\).

\smallskip
\noindent\emph{Step 4. Fourier inversion.}
We expand the ratio in characters on the product of the two
\emph{entire} label groups. The coefficients of \(\mathcal E\)
are integral away from \(p\). Indeed Green's sums evaluate the
labels on torus elements, and all the remaining denominators in
the displayed construction are powers of \(q^{1/2}\).
The coefficients of \(1/\mathcal A\) are integral there too,
by the identity
\[
 G_j(\xi)^{-1}=\overline{G_j(\xi)}
                    -q^{-j/2}\sum_{x\in k_j^\times}\xi^{-1}(x),
\]
which includes the trivial character. At primes above \(p\)
the Fourier coefficients of the ratio are integral by torsion
and the orders of the label groups. Under each complex embedding
Parseval gives total squared modulus one. A nonzero coefficient
is therefore an algebraic integer all of whose conjugates have
modulus at most one, so they all have modulus one by its norm.
There is a single term, of the form \(c_0\alpha(x)\beta'(y)\).

On setting either label to one the ratio is one. For example, if
\(\alpha\) has regular ancestor \(\xi\) of length \(s\mid a\)
and \(\beta'=1\), the finite rank-one comparison gives
\(\big((-1)^{s-1}G_s(\xi)\big)^{ab/s}\).
The same follows for \(\mathcal A\) by
\(G_l(\xi\circ N_{l/s})=(-1)^{l/s-1}G_s(\xi)^{l/s}\).
The other axis follows by symmetry. These two restrictions force
the single term to be one.
\end{proof}

\subsection{Depth zero, including the unramified Euler term}

\begin{proposition}\label{cmp:zero}
Let \(H\) have residue field \(k\) and additive character of conductor
one inducing \(\psi\). To a depth-zero cuspidal of degree \(a\),
with regular Green label \(\alpha\) and central prime value \(c_1\),
attach the induction from the unramified extension of degree \(a\)
of the tame character with unit label \(\alpha\) and prime value
\((-1)^{a-1}c_1\). This prescription matches the \(L\)-,
\(\varepsilon\)- and \(\gamma\)-factors of pairs.
\end{proposition}
\begin{proof}
Let the second cuspidal have label \(\beta'\), degree \(b\) and
central prime value \(c_2\). We may suppose \(a\ge b\). The two entries here are the
actual entries of the pair. Write \(P,P'\) for their finite cuspidals
and \(\omega=\omega_{P'}(-1)\).
On the arithmetic side the unramified Mackey decomposition gives
the \(g\) characters occurring in \(\mathcal A\), over the
unramified extension of degree \(l\). The induction constant of
that extension is \((-1)^{l-1}\), by decomposing the permutation
representation into unramified characters at conductor one.
Thus the product of signs is \((-1)^{ab-g}\).
A character nontrivial on units gives the indicated normalized
Tate sum. A trivial unit product is possible only for \(a=b\)
and dual finite cuspidals, by regularity.

On the representation side we use the integral calculation of
\S\ref{com:sec} with the integral lattice itself, no Heisenberg
factor and unit scale. For \(a>b\) we write \(j=a-b-1\).
The direct finite sum modulo upper unipotents is one by
Lemma~\ref{com:finite}. The dual finite first argument is
\(\left(\begin{smallmatrix}0&I_{a-b}\\ X&x\end{smallmatrix}\right)\)
with \(x\) having first column zero. Right translation by the
upper shear with entry \(X^{-1}x\) has trivial generic character,
so the value is independent of the \(bj\) free residue entries.
Each residue cell has volume \(q^{-bj/2}\). After the functional
equation sign the factor is therefore
\[
  \omega^{a-1}q^{bj/2}
    \sum_{X\in N_b(k)\backslash\GL_b(k)}
    J_{P,\psi}\left(\begin{smallmatrix}0&I_{a-b}\\ X&0\end{smallmatrix}\right)
                  J_{P',\psi^{-1}}(X)=\mathcal E(\alpha,\beta')
\]
by \cite[Th.~3.14(1)]{SZ}. Indeed the power in the finite formula
after normalization is
\(b(2a-b-1)/2-ab/2=bj/2\), and the signs are
\(\omega^{a+1}=\omega^{a-1}\).
Lemma~\ref{cmp:finite} gives precisely
the arithmetic value.

For \(a=b=n\), put \(C=c_1c_2\), \(z=C^{-1}q^{n(s-1)}\).
The Fourier transform of the last-row test of \eqref{com:fourier}
is
\(q^{-n/2}\) times the integral-column indicator times the additive
character of the last entry. The direct integral is a nonzero
constant, since only the unit shell contributes and the finite
mirabolic sum equals one by Lemma~\ref{com:finite}. The dual shells
have central exponent \(-i\), \(i\ge0\).
After the functional equation sign the result is
\begin{equation}\label{cmp:shells}
 \omega^{n-1}q^{-n/2}
 \sum_{X\in N_n(k)\backslash\GL_n(k)}
  J_{P,\psi}(X)J_{P',\psi^{-1}}(X)
     \left(\psi((X^{-1})_{n1})+\frac{z}{1-z}\right).
\end{equation}
The oscillatory term is \(\mathcal E\) by
\eqref{cmp:finite-equal}, since the full sum there contributes
\(|N_n(k)|=q^{n(n-1)/2}\) times the quotient sum.
If \(P'\ne P^\vee\), both Euler factors are one by
Lemma~\ref{pair:poles}, since the finite types preclude an
unramified twist of the dual. Corollary~\ref{pair:shell} then
forces the coefficient of \(z/(1-z)\) to vanish, as a nonzero
coefficient would give a pole at \(z=1\). This also follows
from orthogonality. Thus the oscillatory term alone gives the
required factor by Lemma~\ref{cmp:finite}.

In the dual case the sum of the squared coefficients for each
fixed nonzero \(X^{-1}e_1\) is one, modulo the upper unipotents.
Indeed the stabilizer of \(e_1\) is the column version of the
mirabolic in Lemma~\ref{com:finite}, by inverse transpose and
reversal. Orthogonality over this stabilizer gives its order
divided by the degree, which is the unipotent order.
Consequently the oscillatory and constant sums are \(-1\) and
\(q^n-1\). Expression \eqref{cmp:shells} becomes
\[
 \omega^{n-1}C^{-1}q^{n(s-1/2)}
             \frac{1-Cq^{-ns}}{1-C^{-1}q^{n(s-1)}} .
\]
Exactly one Mackey character has trivial unit label and its prime
value is \(C\). In \(\mathcal A\) we replace \(G_n(1)=-q^{-n/2}\)
by the unramified Tate \(\gamma\)-factor with that prime value.
Indeed the oscillatory part alone in \eqref{cmp:shells} is
\(-\omega^{n-1}q^{-n/2}\), so after division by \(G_n(1)\)
the other terms of the product, including the permutation signs,
give \(\omega^{n-1}\). The unramified Tate factor at conductor
one over the degree \(n\) extension is
\(C^{-1}q^{n(s-1/2)}(1-Cq^{-ns})/(1-z)\),
giving the displayed expression.
Both Euler factors are \((1-Cq^{-ns})^{-1}\) in this case and
one otherwise, by the unramified twist criterion. Dualizing gives
the companion Euler identity, hence also the \(\varepsilon\)-identity.
\end{proof}

\subsection{The endomorphism sign}

Write \(\Delta_H(V)=\varepsilon_H(1/2,V,\psi_H)\).
We give a proof of the sign needed at the reference representation,
allowing both residue and field characteristic two.

\begin{lemma}\label{cmp:sign}
For every irreducible Weil representation \(V\) over \(F\),
\[
         \Delta_F(\operatorname{End}V)
                    = (\det V)(-1)^{\dim V-1}.
\]
\end{lemma}
\begin{proof}
Put $n=\dim V$ and $\chi=\det V$. A power of Frobenius
acts by a scalar. An unramified twist thus makes the image
finite without changing either side. Choose an invariant
Hermitian form and let $H$ be the real space of Hermitian
endomorphisms with the conjugation action. Let $D$ be the
oriented real plane underlying $\chi$. The virtual real
representation
\[
             H-(n-1)D-(n^2-2n+2)\mathbf1
\]
has dimension zero and determinant one, since both actions
factor through the connected group $\mathrm U(n)$. Its second
Stiefel--Whitney class is zero. Indeed on the diagonal torus
$H$ is a sum of trivial lines and the planes for the characters
$z_i/z_j$, $i<j$. With $x_i$ the first Chern classes of the
coordinate characters, this gives
\[
        w_2(H)=\sum_{i<j}(x_i-x_j)
            =(n-1)\sum_i x_i=(n-1)w_2(D)\pmod 2 .
\]
This suffices by the splitting principle for the universal
unitary bundle, followed by restriction to the finite image.

By Deligne's local formula \cite[(1.4)--(1.5), \S\S2--3]{Del76}
the root number of the virtual representation is one, also in
characteristic two. Its complexification involves
$\operatorname{End}V$ and $\chi\oplus\chi^{-1}$. The trivial
character has central constant one, and the two constants for
$\chi,\chi^{-1}$ have product $\chi(-1)$ by duality. This
proves the formula.
\end{proof}

\subsection{The determinant argument on an interior line}

We normalize \(\psi_F\) to have conductor one and residue character
given by the absolute trace into \(\mathbf F_p\), followed by a fixed
nontrivial character there. Let
\(\psi_D=\psi_F\circ\operatorname{Tr}_{D/F}\). It has conductor one,
with residue character defined by the same absolute trace multiplied
by \(e(D/F)\in\mathbf F_p^\times\).

\begin{lemma*}[The variation class and its dual]
For a Weil representation \(V\) over \(H\) without wild invariants,
let \(A_V=c_H(V,\psi_H)\) as in Lemma~\ref{labels:include}, with
\(A_0=1\). For every virtual tame \(R\) of dimension zero,
\begin{equation}\label{cmp:var}
      \varepsilon_H(s,V\otimes R,\psi_H)=(\det R)(A_V)^{-1}
\end{equation}
At conductor one, \(v_H(A_V)=-\Sw_H(V)\). If \(V'\) also has no
wild invariants, then
\begin{equation}\label{cmp:dual}
 A_{V\oplus V'}=A_VA_{V'},\qquad
 A_{V^\vee}=(-1)^{\dim V}A_V
                    \pmod{1+\mathfrak p_H}.
\end{equation}
\end{lemma*}
\begin{proof}
For \(V=0\) the assertions are immediate. Otherwise the smallest
break of \(V\) is positive. Every break of a tame change is at
most zero, hence strictly below half this smallest break.
Thus \cite[Th.~4.6]{DH} applies. Our \(A_V\) is the inverse of the
element on the right of (4.6.1) there modulo \(1+\mathfrak p_H\).
Unramified twists give its valuation. Multiplicativity gives the
first identity in \eqref{cmp:dual}.
For the second identity we take the ratio of the duality equations
at the center for \(V\chi\) and \(V\), using the same additive
character on both dual terms. The determinant ratio at \(-1\)
is \(\chi(-1)^{\dim V}\). Tame characters separate the quotient.
\end{proof}

For \(i=F,D\) let \(\ell_i\) be the last coefficient in the
powers basis of \(K\) over \(i\), using the same \(\beta\).
We choose \(C_i\in K^\times\) so that
\(x\mapsto\psi_i(\ell_i(C_i x))\) has conductor one and residue
character \(\bar\psi_D\). This determines \(C_i\) modulo
\(1+\mathfrak p_K\), by the perfect pairing of residue fields
with their additive characters. Put
\[
   Y=(\eta\otimes U|_{W_D}^{\vee})-\mathbf1,\qquad A=A_Y.
\]
Here the notation means the complementary summand to the scalar
line. It exists since the summand \(\operatorname{End}\eta\)
splits off by Mackey and its scalars split by normalized trace.
There are no remaining wild invariants. The other restrictions
have mutually distinct wild constituents, while \(\eta|_{P_F}\)
is irreducible.

\begin{lemma}[Interior realizations and the first translation]
\label{cmp:int}
Let \(N/F\) be a finite tame normal extension containing the normal
closure of \(D\). For each embedding \(i:D\hookrightarrow N\)
put \(L_i=N\otimes_{D,i}K\), and let \(\beta_i\) be the image of
\(\beta\). The following assertions hold for the
realizations of the lifted simple characters.
\begin{enumerate}
\item The lift over \(D\) corresponding to \(\alpha\) is realized
by interior restriction on \(K\), retaining multiplication by
\(\beta\), with additive character \(\psi_D\). The same holds
over \(N\) on each \(L_i\), with the trace character from \(F\).
\item For different embeddings the two actual multiplications over
\(N\) admit the common approximation and relatively prime terminal
relations of Proposition~\ref{vp:translation}. That proposition
therefore applies with the first type twisted by the determinant, the
second type dualized, and the first multiplication unchanged. In particular
the possible central sign in the ordered functional equation is
the sign of the second slot and is unchanged by this twist.
\end{enumerate}
\end{lemma}
\begin{proof}
Proposition~\ref{vp:interior} gives \textup{(i)} and the assertion
about the two actual polynomials in \textup{(ii)}. We retain its simultaneous
approximation with the displayed multiplication maps fixed, so the
polynomial in \eqref{vp:eval} is the characteristic polynomial
on the second \(L_j\) evaluated at \(\beta_i\) on the first.
By \eqref{vp:ratio} the extra
sign involves only the second center. On the forward row the
first-slot determinant changes by $\det(T^{-1})$ and on the
reverse row it takes values in principal units. Thus
Proposition~\ref{vp:translation} applies also when this twist changes
the first center.
\end{proof}

The second assertion specifies the local calculation on distinct
interior classes. The mere assignment of an abstract endo-class
does not fix the last coefficient in a powers basis. We need that
the translation is evaluated on the displayed multiplication, even
when a different realization of the same class would be convenient.

\begin{proposition}\label{cmp:resultant}
Assume \textup{PP1--PP3}. Then
\[
                     A=\Nr_{K/D}C_F\pmod{1+\mathfrak p_D}.
\]
\end{proposition}
\begin{proof}
We begin with \(Y_0=\operatorname{End}\eta-\mathbf1\). Its representative
is \(\Nr_{K/D} C_D\). For \(d=1\) both sides are one, taking
\(C_D=1\). For \(d>1\) we compare the supplied supercuspidal over
\(D\) with its dual, twisting only the first by a tame character
\(\lambda\). By \textup{PP2} and equal-degree \textup{PP3} this
is the arithmetic pair for \(\operatorname{End}\eta\otimes\lambda\).
The interior lift identifies the common line. In
Theorem~\ref{com:result} the two finite multiplicities are one.
The original labels and prime scalars cancel. The remaining
character is \(\lambda\circ\Nr_{K/D}\), since a determinant
twist on the line evaluates on the norm. The exterior sign is
unchanged, even when nontrivial at \(p=2\). We divide the
\(\varepsilon\)-identity at the center by the untwisted one
and then remove the scalar Tate ratio over \(D\).
For the normalized conductor-one character on \(K\) the two
Tate ratios agree. For ramified tame characters this is the
substitution \(x\mapsto x^d\) in the residue sum, preserving the
trace character since \(d\) is a power of \(p\). For unramified
characters it follows from \(v_D(\Nr_{K/D}\varpi_K)=1\).
The change from the normalized character to
\(\psi_D\circ\ell_D\) thus leaves exactly
\(\lambda(\Nr_{K/D} C_D)^{-1}\). Equation~\eqref{cmp:var} gives
the assertion for \(Y_0\).

Write
\[
 g(X)=\Nr_{K/D}(X-\beta),\qquad P(X)=\Nr_{K/F}(X-\beta),
               \qquad G=(P/g)(\beta).
\]
The factors \(g^i\) of \(P\) over \(N\) are irreducible.
Indeed the ramification degrees of \(K/D\) and \(N/i(D)\)
are relatively prime, so the compositum has degree \(d\)
over \(N\) on each component. Two factors with a common root
would give embeddings agreeing on \(F[\beta]\) and hence on
\(D\), so the factors are pairwise coprime. To reconstruct
an element modulo \(P\), we multiply the remainder on the \(i\)-th
component, divided there by \(P/g^i\), by the monic polynomial
\(P/g^i\) and sum. Taking the highest coefficient gives
\begin{equation}\label{cmp:crt}
      \ell_F(x)=\operatorname{Tr}_{D/F}\ell_D(x/G),\qquad
               C_F\equiv G C_D\pmod{1+\mathfrak p_K}.
\end{equation}
This calculation uses no derivative, so inseparability within a
factor is harmless.

We fix the initial inclusion \(i:D\hookrightarrow N\). Over \(N\)
the other summands of \(Y\) are tensors of the restriction of
\(\eta\) with the duals of the other conjugate restrictions.
Their supplied images have the required classes by \eqref{eq:tl}
and equivariance. We apply Lemma~\ref{cmp:int} with a first-slot
tame determinant twist \(\lambda\) over \(N\). The residue and
prime value of the resulting type character on \(L_i^\times\)
are those of \(\lambda\circ\Nr_{L_i/N}\). The application over
\(N\) is to those two fixed type realizations, before any
identification of factors over \(F\). The ratio of the two factors is therefore
\[
           \lambda\bigl(\Nr_{L_i/N}(g^j(\beta_i))\bigr)^{-1}
                         \qquad (j\ne i).
\]
The degrees of both supplied representations are \(d\), so
\textup{PP2--PP3} identify this ratio with the arithmetic one.
Since \(\lambda\) is arbitrary, the representative is the actual
norm in this formula, with its sign. The product over \(j\ne i\)
is the image of \(\Nr_{K/D}G\). Lemma~\ref{labels:include}
identifies restriction of the representative with inclusion.
That inclusion is injective on valuation and residue classes for
every tame extension, even if the extension degree divides the
order of a residue character group. Combining the product with
the adjoint term and \eqref{cmp:crt} proves the assertion.
\end{proof}

\subsection{Varying both tame factors}

Let \(a=\dim\tau_1\), \(b=\dim\tau_2\), and write
\(Z=\tau_1\otimes\tau_2^\vee\). Set
\(\psi_{D,A}(x)=\psi_D(x/A)\). For a tame representation the
choice of representative of \(A\) in this definition has no
effect on its factors.

\begin{proposition}\label{cmp:arith}
For \(T_i=T(\tau_i)\) as above one has
\begin{align}
 L_F(s,T_1\otimes T_2^\vee)&=L_D(s,Z),\label{cmp:arL}\\
 \varepsilon_F(s,T_1\otimes T_2^\vee,\psi_F)
   &=(\det T_2)(-1)^{(r-1)a}\,
         \varepsilon_D(s,Z,\psi_{D,A}).\label{cmp:are}
\end{align}
\end{proposition}
\begin{proof}
The diagonal Mackey component over \(D\) is
\(\operatorname{End}(\eta)\otimes Z\). Its wild invariants are
\(Z\), and all other components have none since the two copies
of \(\alpha\) there are inequivalent. Thus the full wild-invariant
summand is \(\Ind_{D/F}Z\). This proves \eqref{cmp:arL} by
\eqref{ar:ind-L}.

At the center we start with \(ab\) copies of \(\operatorname{End}U\)
and put \(R_1=\tau_1-a\mathbf1\), \(R_2=\tau_2-b\mathbf1\)
in the tame representation ring. We expand the tensor product
bilinearly in the two changes. In the term linear in \(R_1\),
the tensor identity places \(b\) copies of
\(R_1\otimes(\mathbf1+Y)\) over \(D\).
The other linear term puts \(a\) copies of
\(R_2^\vee\otimes(\mathbf1+Y^\vee)\) over \(D\).
In the mixed term, on every Mackey field we have the tensor
of two restricted virtual tame representations of dimension zero.
Its determinant is trivial since
\(\det(V\otimes V')=(\det V)^{\dim V'}(\det V')^{\dim V}\).
Equation~\eqref{cmp:var} thus makes its contribution on the
positive-break part one. In all three changes induction constants
cancel by dimension zero. On the scalar line the three changes
together are \(Z-ab\mathbf1\) over \(D\).

Since \(\Delta_D(\mathbf1)=1\), the result of the expansion is
\begin{align*}
 \Delta_F(T_1\otimes T_2^\vee)
  &=\Delta_F(\operatorname{End}U)^{ab}\Delta_D(Z)\\
  &\quad\cdot(\det\tau_1)(A)^{-b}
          (\det\tau_2)((-1)^{dr-1}A)^a .
\end{align*}
Here \(dr-1=\dim Y\), so the second argument is the dual
representative in \eqref{cmp:dual}. The factors evaluated at
\(A\) give \((\det Z)(A)^{-1}\). For the sign we need the
character identity
\[
      (\det\tau_2)(-1)^{dr-1}
                        =(\det\tau_2)(-1)^{d(r-1)} .
\]
If \(d\) is odd the difference of the exponents is even.
If \(d\) is even then \(p=2\), so \(-1\) is a principal unit and
the tame determinant kills it. There is no such argument for
\(\det U\). Retaining this determinant, Lemma~\ref{cmp:sign}
and the formula
\[
           (\det T_2)(-1)=(\det U)(-1)^b(\det\tau_2)(-1)^d
\]
give exactly the sign of \eqref{cmp:are}. Additive covariance
at the center gives the asserted change of character.

To check the variable \(s\), on every positive-break Mackey
component the two tame factors multiply the Swan conductor by
\(ab\), as follows directly on positive ramification groups.
The reference positive part is \(\Ind_{D/F}Y\), of Swan
conductor \(f(D/F)\Sw_D(Y)\) by tame induction. Thus the
positive contribution to the exponent over \(F\) is
\(-ab f(D/F)v_D(A)\). The tame summand \(\Ind_{D/F}Z\)
contributes \(-f(D/F)\dim Z^{I_D}\) at conductor one.
Together these are the exponent over \(D\) for \(Z\) and
\(\psi_D(\,\cdot\,/A)\), expressed in powers of \(q_F\).
This proves \eqref{cmp:are}.
\end{proof}

\subsection{Identification of the two depth-zero labels}

\begin{proof}[Proof of Theorem~\ref{cmp:theorem}]
We use \(a=\dim\tau_1\) and \(b=\dim\tau_2\) as above.
For \(a<b\) we apply the calculation in the reverse order. The
Euler factors then equal one by unequal ranks on both sides,
using Lemma~\ref{pair:poles} and the inertia criterion.
For the local constant we use duality at \(1-s\) with the inverse
additive character, since the reverse pair is precisely the
dual pair up to exchange. Suppose now \(a\ge b\). If \(r=1\) the
fixed character cancels in the pair, and
Proposition~\ref{cmp:zero} gives the result. For \(r>1\), write
\(h_i=\dim\tau_i\) and \(\tau_i=\Ind_{D_{h_i}/D}\chi_i\).
We define tame representations over \(K\) by
\[
   \widetilde\chi_i=\chi_i\circ\Nr_{K_{h_i}/D_{h_i}},
 \qquad \widetilde\tau_i=\Ind_{K_{h_i}/K}\widetilde\chi_i,
 \qquad \widetilde Z=\widetilde\tau_1\otimes\widetilde\tau_2^\vee .
\]
This uses norms on characters and unramified induction, also if
\(K/D\) is inseparable. The unit label is \(\bar\chi_i^{\,d}\).
On a field prime the determinant satisfies
\begin{align*}
 (\det\widetilde\tau_i)(\varpi_K)
   &=(-1)^{h_i-1}\chi_i(\Nr_{K/D}\varpi_K)\\
   &=(\det\tau_i)(\Nr_{K/D}\varpi_K).
\end{align*}
Indeed the norm after unramified extension is obtained by base
change and \(\Nr_{K/D}\varpi_K\) has valuation one.
The same identity holds on units by the determinant of induction.

We apply Theorem~\ref{com:result} to \(B(T_1),B(T_2)^\vee\).
We first identify the second depth-zero factor before dualization.
By \eqref{cmp:label} the quadratic exponents on these two
undualized factors, after the Levi correction, are
\[
                    (a-1)c,\qquad (b-1)c+(a-b)c .
\]
They coincide. The corresponding characters are extended by one
on the prime. The factor \(\lambda_*\circ\Nr_{k_{h_i}/k}\)
and the power \(r_*(\varpi_K)^{h_i}\) in \eqref{cmp:prime}
are exactly the effect of a second common twist, by \(r_*\).
Thus under Proposition~\ref{cmp:zero} the two undualized
representations are the \(\widetilde\tau_i\) with the same twist
\(r_*\epsilon^{(a-1)c}\). After dualizing the second, both twists
cancel. In particular it is the tensor \(\widetilde Z\), with its
actual prime values, that occurs on the right of
\eqref{com:gamma} and \eqref{com:L}.

It remains to compare the factors over \(K\) and \(D\).
We first use on \(K\) the conductor-one character
\(x\mapsto\psi_F(\ell_F(C_Fx))\) and on \(D\) the character
\(\psi_D\). On the common unramified extension of degree
\(\operatorname{lcm}(a,b)\), the two Mackey decompositions
correspond term by term by norm transitivity and commutation
with unramified conjugation. Each unit character upstairs is the
\(d\)-th power pullback of the corresponding one downstairs.
The trace character over each residue extension is invariant
under this Frobenius power, since the base multiplier is in
\(\mathbf F_p^\times\). Every ramified Tate sum therefore agrees.
For each unramified character the prime values agree by residue
degree one, giving the same Euler factor and unramified local
constant. The unramified induction signs also agree. This proves
the two identities at the normalized characters.

We replace these characters by \(\psi_F\circ\ell_F\) and
\(\psi_{D,A}\), respectively. On the first side the multiplier
of the \(\varepsilon\)-factor is
\[
 (\det\widetilde Z)(C_F)^{-1}|C_F|_K^{-ab(s-1/2)}
          =(\det Z)(A)^{-1}|A|_D^{-ab(s-1/2)}.
\]
Here we used the determinant identities above, the equality
\(|C_F|_K=|\Nr_{K/D}C_F|_D\), and
Proposition~\ref{cmp:resultant}. This is the multiplier on the
second side. Finally the exterior sign in Theorem~\ref{com:result}
is precisely \((\det T_2)(-1)^{(r-1)a}\) by
Lemma~\ref{cmp:bij}. Proposition~\ref{cmp:arith} gives
\eqref{cmp:L} and \eqref{cmp:e}. By central character compatibility,
additive covariance extends the result to every nontrivial
\(\psi_F\).
\end{proof}

The two supplied comparisons in Proposition~\ref{cmp:resultant}
use only degree \(d\le r\). The extensions carrying those
comparisons are \(D\) and \(N\), both tame over \(F\).
The possibly wildly ramified field \(K\) enters through the
integral, the polynomial norm and the local depth-zero calculation.
No supplied correspondence over \(K\) occurs in this argument.
\clearpage
\part{Agreement and completion of the proof}

\section{Agreement in the supplied degrees}\label{sec:agreement}

We prove that the corrected bijection agrees with the supplied maps
in every supplied degree. This verifies the agreement hypothesis of
Proposition~\ref{pair:finish}. On each wild orbit the local constants
determine the extension of a simple character in its minimum degree
and distinguish the finite cuspidal labels when that character is
repeated. The second application uses
the valuations of the constants for ordered pairs. Taking the product
of the two orders would lose the information used below.

\subsection{Reduction to one wild orbit}

Write $B=\mathcal B$ for the corrected bijection of
\S\ref{sec:local}, and $C=C_F$ for the supplied maps. For $V$ of supplied
degree, write
\[
                 n=dfh,\qquad d=\dim\alpha,\qquad
                 f=[D:F],\qquad W_D=\Stab_{W_F}(\alpha),
\]
where $\alpha$ is the chosen wild constituent and $h$
is its multiplicity. All three numbers are powers of $p$. The tame
extension $D/F$ is therefore unramified. The class
$\Theta_F[V]$ has degree $df$, ramification index $d$ and residue
degree $f$ by Theorem~\ref{descent:min}.

\begin{theorem}\label{agree:main}
Assume \textup{PP1--PP3}. Suppose that $B$ preserves central
characters in the determinant convention and satisfies
\eqref{pair:goal} on ordered pairs of supplied degrees.
Then $B(V)=C(V)$ for every $V$ of degree in $S_k$.
\end{theorem}

Only the indicated part of \eqref{pair:goal} is used. The proof
compares two images over $F$ and requires no identification of either
image with a prescribed cyclic induction. Besides the split local
statements of Lemma~\ref{agree:split} below, it uses the class
identification
\begin{equation}\label{agree:classes}
              \vartheta(C(V))=\Theta_F[V]
        \quad\text{for full $V$ of degree in $S_k$},
\end{equation}
which is a case of Theorem~\ref{supply:all}.

Put $J=B^{-1}C$ in the supplied degrees. We argue by induction
on $n\in S_k$, starting with $n=1$, where the determinant suffices.
We assume agreement in all smaller supplied degrees.

\begin{lemma*}[Preservation of the wild orbit]
In rank $n$, $J$ preserves the wild orbit. It also commutes with
unramified twists and preserves determinants and the factors of
ordered pairs in the supplied degrees.
\end{lemma*}
\begin{proof}
The determinant and twist assertions follow from PP2 and
Proposition~\ref{pair:euler}. By that proposition, \eqref{pair:goal}
and PP2--PP3, $J$ preserves the
arithmetic $L$- and $\varepsilon$-factors of $V\otimes W^\vee$ with
both arguments transformed. In particular it preserves the Swan
conductor, since the dimension of the inertia invariants is the
degree of the inverse Euler polynomial. The class of $B(V)$ is
$\Theta_F[V]$, so \eqref{agree:classes} determines the wild orbit of
$J(V)$ for full $V$.

For $h>1$, extend $\alpha$ to $\eta$ on $W_D$ and put
$U=\Ind_{D/F}\eta$. Then $U$ is full and
$V|_{P_F}\simeq h\,U|_{P_F}$. Here $\dim U=n/h$ is a strictly
smaller supplied degree. Since $J(U)=U$, we have
\[
 \frac{\Sw_F(J(V)\otimes U^\vee)}{n\dim U}
       =\frac{\Sw_F(U\otimes U^\vee)}{(\dim U)^2}.
\]
We apply Corollary~\ref{descent:base} and \eqref{swan:law} with $U$
first on both sides. This is legitimate since the Swan conductor
is invariant under duality. Both sides therefore use the same
strictly increasing function $\Phi_{\Theta_F[U]}$, at the distance
from $\Theta_F[U]$ to $\Theta_F[J(V)]$ on the left and at zero on
the right. Hence $\Theta_F[J(V)]=\Theta_F[U]$.
Theorem~\ref{descent:min} gives the assertion on wild orbits.
\end{proof}

\subsection{The field-line calculation used for agreement}

The next lemma collects the results of \S\S\ref{align:sec}
and~\ref{vp:sec} used to compare extensions of a simple character.
We use the valuation $\nu(\varpi_F)=1$ on all fields and the
minimum shift $\nu$ on maps. Thus $\mathfrak a_t$ and
$\mathfrak a_{t+}$ impose shifts $\ge t$ and $>t$, respectively.
For a field generator $\delta$ we write $P_\delta$ for its monic
minimal polynomial, $\ell_\delta$ for the last coefficient in the
powers basis, $b_\delta=-\nu(\ell_\delta)$ and $Q_\delta$ for its
critical depth as in \S\ref{align:filt}. For a scalar,
$b_\delta=0$ and $Q_\delta=+\infty$. We write $\operatorname{in}$
for the initial form. The character $\psi_F$ is trivial on
$\mathfrak p_F$ and nontrivial on $\mathcal O_F$.

\begin{lemma}[Changes of approximation and the split coefficient]
\label{agree:split}
Let $E=F[\gamma]$, $m=[E:F]$, $U_0=\operatorname{gr}E$,
$0<y<Q_\gamma$ and $w=b_\gamma-y$.
\begin{enumerate}
\item Let $\gamma$ be the adjacent coarser approximation on
$K=F[\beta]$ at a proper change of degree $N=[K:F]/m>1$.
Thus $E$ acts on shifted lines, $Q_\beta=y$ and
$\nu(\beta-\gamma)\ge-y$. Then
$\operatorname{gr}K=U_0[c]$ for $c=\operatorname{in}_w P_\gamma(\beta)$.
For $g_i\in F[X]$ of degree $<m$,
\[
 \nu\left(\sum_{i=0}^{N-1}g_i(\beta)P_\gamma(\beta)^i\right)
     =\min_{0\le i<N}\{\nu(g_i(\gamma))+iw\},\qquad
 b_\beta-y=Nw .
\]
Nonzero coefficients act initially by $\operatorname{in}(g_i(\gamma))$,
and carries strictly raise the product weight at every proper step.

\item At such a step, including those of Proposition~\ref{align:companion},
each transferred $\theta_\gamma$ admits a continuation $\theta_\beta$
with $H_\beta^{y/2+}=H_\gamma^{y/2+}$ and, on this group,
\[
 \theta_\beta(1+x)=\theta_\gamma(1+x)
          \psi_F\bigl(\operatorname{tr}((\beta-\gamma)x)\bigr).
\]
Two classes with this common approximation and character above
$y$ have distance $y$ if their initial relations at $y$ are
relatively prime. At a proper change the initial relation is
the minimal polynomial of $c$ over $U_0$.

\item Let $K=F[\beta],K'=F[\beta']$ have degrees $Nm,N'm$,
$N,N'\ge1$. Suppose the full lines are aligned at $y$ with the
same transferred $\theta_\gamma$ and have coprime initial relations.
Either may equal the predecessor. For extended types
$\Lambda,\Lambda'$ inducing $\pi,\pi'$ put
$G(\Lambda,\Lambda')=\gamma_F(\tfrac12,\pi\times(\pi')^\vee,\psi_F)$.
For characters $\xi,\xi'$ of $K^\times/(F^\times U_K^1)$ and
$(K')^\times/(F^\times U_{K'}^1)$ inflated trivially on
$J^1,(J')^1$, respectively,
\begin{equation}\label{agree:eval}
 \begin{aligned}
 \frac{G(\Lambda\xi,\Lambda')}{G(\Lambda,\Lambda')}
       &=\xi(P_{\beta'}(\beta)^{-1}),\\
 \frac{G(\Lambda,\Lambda'\xi')}{G(\Lambda,\Lambda')}
       &=\xi'(P_\beta(\beta')) .
 \end{aligned}
\end{equation}
The same formulas hold for the central $\varepsilon$-factors,
including when the two ranks are equal.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(i)} Let $Z$ denote the weight-$w$ symbol of $P_\gamma$
in \eqref{align:weight}. The action of $\gamma$ on shifted copies
of $E$ is diagonal. Write $fg=qP_\gamma+r$ with $f,g$ nonzero and
$\deg f,\deg g,\deg r<m$. The strict carry assertion means
\[
 \nu(q(\gamma))+w>\nu(f(\gamma))+\nu(g(\gamma)),
 \qquad \nu(0)=+\infty .
\]
This is the coefficient estimate of Lemma~\ref{align:carry}.
Proposition~\ref{align:full} identifies the powers norm with
\eqref{align:weight}, gives the formula for $b_\beta$, and shows
that for $g_i\ne0$ the initial action of $g_i(\beta)$ is multiplication
by $\operatorname{in}(g_i(\gamma))$.
The symbol $c$ generates by that proposition and is nonzero since
$N>1$. Corollary~\ref{align:relation} gives the value and residue
degrees of this extension.

\smallskip
\noindent\textup{(ii)} On $N\ge1$ weighted $E$-lines let
$M=\operatorname{End}_E(E^N)$. For $u\in\operatorname{End}_F(E^N)$
and $t\in\mathbf R$ one has
\[
 u\in\mathfrak a_t,\quad [\gamma,u]\in\mathfrak a_{t-y}
 \quad\Longrightarrow\quad
 u\in(M\cap\mathfrak a_t)+\mathfrak a_{t+}.
\]
Indeed for nonscalar $\gamma$ the error in
\eqref{align:crit} has shift at least $t-y+Q_\gamma>t$.
For scalar $\gamma$ every map is in $M$. Thus the degree-$t$
map is $U_0$-linear and lifts in $M$. For $\kappa\in E^\times$
with $\nu(\kappa)=-b_\gamma$, the corestriction of
\eqref{align:projection} and its bimodule property give, entrywise,
\[
 s_\gamma(\mathfrak a_t)\subseteq M\cap\mathfrak a_t,\qquad
 s_\gamma([\gamma,u])=0,\qquad
 s_\gamma(z\otimes\ell_\gamma)=\kappa z\quad(z\in E).
\]
For a perturbation $D$ of shift $\ge-y$, its initial relation is
the minimal relation over $U_0$ of the degree-$w$ map obtained by
dividing the degree-$(-y)$ component of $s_\gamma(D)$ by
$\operatorname{in}(\kappa)$. In the proof of Proposition~\ref{align:full} the
degree-$(-y)$ component of $s_\gamma(\beta-\gamma)$ is
multiplication by $\operatorname{in}(\kappa)c$, which gives the
stated normalization of the relation. The field and critical depth
at a prescribed irreducible
graded relation of degree $N>1$ are given by
Proposition~\ref{align:companion}. The proper-step case of
Lemma~\ref{align:equal} gives the continuation and
\eqref{align:strict}. On $H_\gamma^{y+}$ the perturbation trace
lies in $\mathfrak p_F$, so the strict truncations agree.
Lemma~\ref{vp:distance} gives equality of the distance with $y$
when the relations are relatively prime.

\smallskip
\noindent\textup{(iii)} The perturbations have shifts at least $-y$
by alignment. If one line equals the predecessor, its symbol is
zero and its relation is $Z$. In either case \textup{(ii)} gives
disjoint lines with aligned strict truncations. We view $\xi,\xi'$
as characters of $K^\times J^1$ and $(K')^\times (J')^1$,
respectively, where $U_L^1=1+\mathfrak p_L$ for either field $L$. In the forward integral
of Proposition~\ref{vp:translation} the translation is
$P_{\beta'}(\beta)^{-1}$, while the reverse integral uses only
the unchanged Heisenberg action. This proves the first ratio.
Applying the proposition in the other order and then using the
functional equation inverts the ratio for the dualized slot.
The ground sign disappears because $\xi'$ is trivial on
$F^\times$. Both Euler factors are one by Lemma~\ref{pair:poles},
since the endo-classes differ.
\end{proof}

\begin{lemma}\label{agree:prime}
In the induction step, suppose $J(V)$ is an unramified twist of $V$.
Then $J(V)=V$.
\end{lemma}
\begin{proof}
Write $J(V)=V\chi_z$ with $\chi_z(\phi_F)=z$. Determinants give
$z^{dfh}=1$, and the order of the unramified self-twist group is
$fh$ by \eqref{type:torsion} and Proposition~\ref{pair:euler}.
It suffices to prove $z^{fh}=1$. This is immediate if $d=1$.

For $d>1$ we take the field line of $\Theta_F[U]$, where
$U=\Ind_{D/F}\eta$ is full on the orbit of $V$ (with $U=V$ if
$h=1$). We follow the sequence toward the scalar line to the first
decrease of ramification index, from $d$ to $e_0$. All degrees at
the successive changes divide the preceding degrees, by the graded
inclusions. Write $\gamma$ for the coarser element at this change,
$k_0=[F[\gamma]:F]$ and $y$ for its depth. Here $d/e_0>1$ is a
power of $p$. The value group of the finer graded field is generated
by that of the coarser one and $b_\gamma-y$. Since
$e_0 b_\gamma\in\mathbf Z$, the denominator of $e_0y$ in lowest
terms is exactly $d/e_0$.

We choose a full parameter $Z$ for the coarser class, using
Theorems~\ref{descent:min} and~\ref{w:ind}. It has degree $k_0<df$
in $S_k$. The two symbols at the change are nonzero and zero,
respectively, so the classes have distance $y$. By \eqref{swan:law}
the structure function at the change equals $(y-b_\gamma)/k_0$.
Indeed, we start with the scalar formula $t$ and integrate the slopes
$1/[F[\gamma]:F]$ on the successive intervals, using the identity
for $b$ in Lemma~\ref{agree:split}(i) at each endpoint.
Consequently
\begin{equation}\label{agree:unit}
 \frac{\Sw_F(V\otimes Z^\vee)}{fh}
 =\frac{\Sw_F(U\otimes Z^\vee)}{f}
 =d(y-b_\gamma)\in\mathbf Z\setminus p\mathbf Z .
\end{equation}
Here $dy$ is prime to $p$, whereas $db_\gamma$ is divisible by $p$.
The tensor has no wild invariants, so its Artin conductor minus its
dimension is its Swan conductor. With $n_F(\psi_F)=-1$ the effect of
$\chi_z$ on its $\varepsilon$-factor is therefore
$z^{\Sw_F(V\otimes Z^\vee)}$. This is one since $J(Z)=Z$.
Now $z^{fh}$ has order dividing $d$, so \eqref{agree:unit} kills it.
\end{proof}

\subsection{Changing the final graded generator}

Suppose $h=1$. Put $q=q_F$, $k'=k_K$, $N=q^f$.

\begin{lemma*}[The discrepancy on the field]
On a common realization of the full simple character,
the extended type for $C(V)$ is that for $B(V)$ twisted by a character
\[
             \xi_V\colon K^\times/(F^\times U_K^1)\longrightarrow
                                     \C^\times.
\]
If $\xi_V$ is trivial on units, then $J(V)=V$.
\end{lemma*}
\begin{proof}
The stabilizer is $K^\times J^1$, the Heisenberg representation
on $J^1$ occurs with multiplicity one in either type, and the two
centers agree. This uses the maximal type classification of
\S\ref{sec:types}. Once $\xi_V$ is trivial on units, the difference
is an ordinary unramified twist, since the determinant valuation
of a field uniformizer is $f$ and any complex number has an
$f$-th root. Lemma~\ref{agree:prime} then applies.
\end{proof}

The group on which $\xi_V$ is defined
has order $d(N-1)/(q-1)$ by valuation and reduction on units. We are
done for $f=1$. Otherwise let $\ell$ be a prime dividing
$(N-1)/(q-1)$. It differs from $p$, and it cannot divide $q-1$ since
$1+q+\cdots+q^{f-1}\equiv f\pmod\ell$ in that case. The order of
$q$ modulo $\ell$ is thus a nontrivial power of $p$, so $\ell$ is odd.

Assume that the $\ell$-primary component of $\xi_V$ is nontrivial.
For a nonzero homogeneous element $z$ of degree $t$ in
$\operatorname{gr} K$, put
\[
         A(z)=z^d/\operatorname{in}(\varpi_F)^{dt}\in (k')^\times .
\]

\begin{lemma*}[The residue test]
If the $\ell$-part of $\xi_V(x)$ is one, then
$A(\operatorname{in}(x))\in(k'^\times)^\ell$.
\end{lemma*}
\begin{proof}
The $\ell$-part is nontrivial on units since the valuation quotient
has order $d$. The element $x^d\varpi_F^{-d\nu(x)}$ is a unit in its
kernel. On the cyclic residue group that kernel is contained in
the subgroup of $\ell$-th powers.
\end{proof}
At the proper change adjacent to $\beta$ let $E,\gamma,y,w,c,U_0$
be as in Lemma~\ref{agree:split}. Put
\[
 L=d/e(E/F),\qquad r=f/f(E/F),\qquad Q=|k_E|.
\]
Both $L,r$ are powers of $p$ and $Lr>1$. The order of $w$ modulo
the value group of $E$ is $L$. We choose a nonzero homogeneous $v\in U_0$ of
degree $Lw$ and set
\[
 \delta=c^L/v,\qquad
 u=v^{d/L}/\operatorname{in}(\varpi_F)^{dw},\qquad
 a=A(c)=u\delta^{d/L}.
\]

\begin{lemma*}[The coarser test]
The element $a$ has degree $r$ over $k_E$ and belongs to
$(k'^\times)^\ell$. Moreover
\begin{equation}\label{agree:coarse}
                        \xi_V(P_\gamma(\beta))=1 .
\end{equation}
\end{lemma*}
\begin{proof}
Here $u\in k_E^\times$ and $\delta$ generates $k'$ over $k_E$,
since $c$ generates the graded extension and only powers of $c^L$
can contribute to its degree-zero part. Raising to $d/L$ is a
Frobenius power, so $a$ also has degree $r$.
A full parameter for the coarser line has degree $n/(Lr)$.
The induction hypothesis identifies its two images. The two pair
identities and \eqref{agree:eval} now give \eqref{agree:coarse}.
The residue test applied to $P_\gamma(\beta)$ gives the assertion
on $a$.
\end{proof}
\begin{lemma}\label{agree:change}
For every $b\in k'^\times$ of degree $r$ over $k_E$, define
$\delta_b$ by $u\delta_b^{d/L}=b$. There is a full field line of
degree $n$ with the same coarser character and initial relation
\[
              R_b(Z)=\prod_{j=0}^{r-1}(Z^L-v\delta_b^{Q^j}).
\]
It can be chosen with monic defining polynomial $P_b$ such that,
if $b$ is outside the $Q$-orbit of $a$, then
$\operatorname{in}(P_b(\beta))=R_b(c)$.
\end{lemma}
\begin{proof}
We multiply $c$ by the unique $d$-th root of $b/a$ in $k'$ to obtain
$c_b$. It has degree $w$ and $c_b^L/v=\delta_b$. The powers
$1,c_b,\ldots,c_b^{Lr-1}$ are graded independent over $U_0$ because
distinct exponents modulo $L$ have distinct value classes, and in
each such class the assertion reduces to independence of the first
$r$ powers of $\delta_b$. Thus $R_b$ is its minimal graded relation.

We lift each coefficient of $Z^i$ in $R_b$ to a polynomial $g_i$ of
degree less than $[E:F]$ by evaluation at $\gamma$, taking zero
for a missing coefficient. Put
\[
              P_b=P_\gamma^{Lr}
                      +\sum_{i<Lr}g_i P_\gamma^i .
\]
On $F[X]/(P_b)$ we use the minimum of the weights in the
$P_\gamma$-expansion of the representative of degree $<n$.
The strict carry assertion of Lemma~\ref{agree:split}(i)
and monic reduction give the graded algebra $U_0[Z]/(R_b)$.
Indeed products can first be reduced in the coefficients and then
in powers of $P_\gamma$, with no decrease of weight. The graded
surjection is an isomorphism by the $Lr$ coefficient lines.
This algebra embeds in $\operatorname{gr}K$ by evaluation at $c_b$.
Hence the product of two nonzero initial terms is nonzero. The
filtered quotient is a field, and the image $\beta_b$ of $X$ has
degree $n$.

We verify the critical depth for the use of the character recursion.
On the coefficient lines the difference of $\beta_b$ from repeated
multiplication by $\gamma$ is supported on the last columns. Their
shift is at least $w-b_\gamma=-y$. We use \eqref{align:projection}
entrywise with $\nu(\kappa)=-b_\gamma$, so a last column
$z\otimes\ell_\gamma$ goes to $\kappa z$. In degree $-y$ the
result is $\operatorname{in}(\kappa)$ times the companion action
of $R_b$, namely multiplication by $c_b$ on the graded field.
In particular the normalizing factor is common to all columns
and is invertible in the graded field. If a map of shift $t$
commutes with $\beta_b$ to shift
$>t-y$, its commutator with $\gamma$ has shift at least $t-y$.
The critical estimate for $\gamma$ applies since its critical depth
is strictly greater than $y$. We lift the resulting $U_0$-linear initial map in the
centralizer of $\gamma$. The error in the lift has shift $>t$ and
contributes nothing against $\beta_b-\gamma$ at $t-y$.
Corestriction kills the commutator with $\gamma$ and is a bimodule
map for its centralizer. Thus the degree $t-y$ component gives
$\operatorname{in}(\kappa)$ times the commutator of the initial
map with $c_b$, and it vanishes. Thus the map is linear over the
whole graded field. Conversely the projection onto the first
coefficient line commutes with $\gamma$, has commutator of shift
at least $-y$ with $\beta_b$, and is not linear over the graded
field since $Lr>1$. This proves the critical depth assertion.
Lemma~\ref{agree:split}(ii) supplies the character with the
specified restriction. Finally $R_b(c)\ne0$ when the two orbits
differ. The initial evaluation of $P_b$ at $\beta$ therefore has
no cancellation and equals $R_b(c)$.
\end{proof}

\begin{lemma*}[The equal-degree test]
The discrepancy forces the implication
\begin{equation}\label{agree:impossible}
 b\notin (k'^\times)^\ell,\quad [k_E(b):k_E]=r
 \quad\Longrightarrow\quad
 F_a(b):=\prod_{j<r}(a-b^{Q^j})\in(k'^\times)^\ell .
\end{equation}
\end{lemma*}
\begin{proof}
We choose a full parameter $V_b$ for this new class by
Theorems~\ref{descent:min} and~\ref{w:ind}. Its degree is
the same supplied degree $n$. If the $\ell$-part of $\xi_{V_b}$
were nontrivial, the coarser test \eqref{agree:coarse} for $V_b$
and the residue test would force $b\in(k'^\times)^\ell$.
Thus $b\notin(k'^\times)^\ell$ implies that this part is trivial. The graded relations
are coprime, since all conjugates of $a$ are $\ell$-th powers.
We compare $V$ and $V_b$ in equal rank, changing the two types one at
a time. Here the comparison for $C$ is the ordered equal-degree
instance of PP3. The ratio from $V_b$ has trivial $\ell$-part,
also in the dualized slot since $\xi_{V_b}$ is trivial on the
ground sign. Consequently
\eqref{agree:eval} and equality of the two pair factors force
$A(R_b(c))$ to be an $\ell$-th power. As $d/L$ is a power of $p$,
\[
  A(R_b(c))=\prod_{j<r}
       \left(u\delta^{d/L}-u(\delta_b^{Q^j})^{d/L}\right)^L
            =\left(\prod_{j<r}(a-b^{Q^j})\right)^L .
\]
Since $\ell\nmid L$, this proves \eqref{agree:impossible}.
\end{proof}
\subsection{Excluding a nontrivial character on the residue field}

\begin{lemma}\label{agree:residue}
In the preceding notation \eqref{agree:impossible} cannot hold.
\end{lemma}
\begin{proof}
On $k'$ the polynomial function $F_a$ can be written
\[
            F_a(B)=\prod_{j<r}(a^{Q^{r-j}}-B)^{Q^j}.
\]
It has $r$ distinct roots, each of multiplicity prime to $\ell$.
After removal of its leading scalar this is a monic polynomial
which cannot be an $\ell$-th power, since each root multiplicity
is prime to $\ell$. The scalar changes the character sum by a
factor of modulus one. For any character of order $\ell$ the sum
is thus bounded in absolute value by $(r-1)\sqrt N$ by the Weil
bound \cite[Th.~5.41]{LN}. The finite-field proof by the
Stepanov--Schmidt method uses \cite[Ths.~5.39, 6.56]{LN}.
Averaging the $\ell$ characters,
all extended by zero at zero, bounds the number of $b$ giving
nonzero $\ell$-th powers by
\[
              \frac{N-r+(\ell-1)(r-1)\sqrt N}{\ell}.
\]
There are at least $(1-1/\ell)(N-\sqrt N)$ nonpowers of degree
$r$. For $r=1$ none need be excluded for their degree. Otherwise
every proper intermediate field lies in the subfield of size
$N^{1/p}$, since $r$ is a power of $p$. The character of order
$\ell$ restricts there either trivially or with order $\ell$.
This proves the stated lower bound.

The difference of the lower and upper bounds multiplied by $\ell$
is $(\ell-2)N-(\ell-1)r\sqrt N+r$, positive as soon as
$\sqrt N\ge r(\ell-1)/(\ell-2)$. For odd $p$, one has
$\ell\ge7$ since the order of $q$ modulo $\ell$ is divisible by
$p$. Also $f\ge3$ and $3^{f/2}\ge 6f/5\ge 6r/5$.
At $p=2$, the estimate $\sqrt N\ge 2r$ holds except possibly for
$(N,r)=(4,2),(16,4)$. Indeed, $2^{f/2}\ge 2f$ for $f\ge8$, and for
$f=2,4$ the exceptions follow from $r\mid f$.

In $\mathbf F_4$ a nonzero cube has degree one. In $\mathbf F_{16}$
a fifth power has degree at most two. Thus the only case left has
$N=16$, $r=4$, $\ell=3$, and $a$ has order five. Let $b$ be a root
of $B^4+B+1$. This polynomial has no linear or irreducible quadratic
factor over $\mathbf F_2$, and $b^5\ne1$, so $b$ is primitive.
Then
\[
   F_a(b)=a^4+a+1=a^2(1+a),\qquad (1+a)^5=a+a^4\ne1.
\]
Equality to one would imply $a^2+a+1=0$. Thus $F_a(b)$ is not a
cube, completing the proof.
\end{proof}

This excludes every prime dividing the order of the discrepancy
on units. Lemma~\ref{agree:prime} proves agreement for all full
parameters of degree $n$.

\subsection{The ordered matrix of tame Gauss sums}

Now assume $h>1$. We keep $D,\eta,U$ fixed on the chosen orbit, taking
$\eta$ of finite image by unramified twisting. Put $T=D_h$, the
unramified extension of $D$ of degree $h$, and for this subsection
and the next put
\[
              Q=|k_D|=p^a,\qquad N=ah,\qquad M=p^N-1.
\]
We use a compatible identification of roots of unity with $p$-adic
roots of unity. For $x\in\mathbf Z/M\mathbf Z$ let $\chi_x$ be
trivial on $\varpi_F$ and principal units of $T$, and have value
$[u]^x$ on the Teichm\"uller lift of $u\in k_T^\times$. Define
\[
      S_x=\Ind_{D/F}(\eta\otimes\Ind_{T/D}\chi_x).
\]
The power $x$ here is chosen so that the inverse character in the
Tate sum has exponent $-x$.

\begin{lemma*}[The permutation of tame labels]
The map $J$ induces a permutation $\sigma$ of the $Q$-orbits
of length $h$. For each regular $x$ there is a finite-order
unramified character $\nu_x$ of $F^\times$ such that
$J(S_x)\simeq S_{\sigma x}\nu_x$. Extending $\sigma$ by the
identity on shorter orbits preserves the pair comparisons for
the corresponding sums with these twists included.
\end{lemma*}
\begin{proof}
Theorem~\ref{w:ind} identifies the $Q$-orbits of length $h$ on
$\mathbf Z/M\mathbf Z$ with the unramified twist classes of
irreducibles of degree $n$ on this wild orbit. Indeed the character
on a uniformizer can be changed arbitrarily by restriction of an
unramified twist from $F$. The map $J$ induces an injection of this
finite set into itself and thus a permutation $\sigma$. In writing
$S_{\sigma x}$ we use any representative of the image orbit.
The twist $\nu_x$ relating $J(S_x)$ to $S_{\sigma x}$ has finite order,
since the two displayed models have finite determinant and $J$
preserves determinants. We extend $\sigma$ by the identity on the
shorter orbits. For an orbit of length $l<h$ the character $\chi_x$
extends to $W_{D_l}$ for the unramified extension $D_l/D$ of
degree $l$, since it is invariant and $W_{D_l}/W_T$ is cyclic. Its $h/l$
extensions induce to irreducibles of degree $dfl$ over $F$, whose
sum is $S_x$. Each is fixed by the induction hypothesis. Hence
multiplicativity gives the same pair comparisons also for the
shorter orbits.
\end{proof}

For $t\bmod M$ write $s_p(t)$ for the sum of the digits of its
representative in $[0,M-1]$. Define
\begin{equation}\label{agree:kernel}
     H(x,y)=\sum_{j=0}^{h-1}\frac{s_p(x-Q^j y)}{p-1}.
\end{equation}
It is constant on each orbit in either variable, since multiplication
by $p$ rotates the digits.

\begin{lemma}\label{agree:preserve}
The permutation $\sigma$ preserves $H$.
\end{lemma}
\begin{proof}
We compare the central $\varepsilon$-factors of $S_x\otimes S_y^\vee$
and $S_{\sigma x}\otimes S_{\sigma y}^\vee$. For two orbits of
length $h$ this uses PP3 on the ordered pair of degree $n$
and the corresponding comparison for $B$. For shorter orbits
we apply the same identities to the irreducible summands just described.
The omitted unramified
twists contribute roots of unity. In the Mackey decomposition for
$D/F$, the summands with distinct embeddings have factors
$\eta\otimes({}^g\eta)^\vee$ with no wild invariants. On the
diagonal the same is true of the complement of the scalars in
$\operatorname{End}(\eta)$ by Schur's lemma on $P_F$.
In each such term the two tame tensor multipliers have the same
dimension and finite image. Their virtual difference has dimension
zero. The tame twisting law for a representation with no wild
invariants \cite[Th.~4.6]{DH} evaluates its effect as a determinant
at a fixed field element by \eqref{cmp:var}. It is a root of
unity by finite image, regardless of the valuation of that element.
All induction
constants cancel in these quotients. This cancellation is made
before taking valuations.

The scalar summand over $D$ is
\[
 \Ind_{T/D}\chi_x\otimes(\Ind_{T/D}\chi_y)^\vee
     \simeq\bigoplus_{j<h}\Ind_{T/D}\chi_{x-Q^j y}.
\]
Its induction constants down to $F$ are again independent of $x,y$.
For $t\ne0$ the conductor-one Tate sum at $1/2$ is the Gauss sum
of Lemma~\ref{labels:gauss} times $p^{-N/2}$ up to a root of unity.
Changing the nontrivial residual additive character just rescales
the summation variable. With $v_p(p)=1$ its valuation is
$s_p(t)/(p-1)-N/2$. At $t=0$ the character is trivial and the central
constant has valuation zero. The number of zero differences is zero
for distinct orbits and $h/l$ on an orbit of length $l$. This number
is unchanged by $\sigma$. Equality of valuations therefore gives
the assertion, including on the diagonal.
\end{proof}

\subsection{Rigidity of the digit sums}

\begin{proposition}\label{agree:rigid}
Let $Q=p^a$ and $h>1$ be as above, with $h$ a power of $p$.
A permutation of the $Q$-orbits preserving \eqref{agree:kernel}
and fixing the orbits of length less than $h$ is the identity.
\end{proposition}
\begin{proof}
On functions constant on $Q$-orbits consider the operator
\[
                  Af(x)=\sum_{y\bmod M}H(x,y)f(y).
\]
It weights each orbit by its length, which the permutation preserves
since all short orbits are fixed. Thus it commutes with the
permutation. The operator
is $h$ times cyclic convolution with $s_p/(p-1)$. Put
$\zeta=\exp(2\pi i/M)$. A basis of eigenfunctions, indexed by
frequency orbits, is
\[
              E_b(x)=h^{-1}\sum_{j<h}\zeta^{b Q^j x}.
\]
For $b\ne0$ the eigenvalue divided by $h$ equals
\[
        -\frac N2+\frac{i}{2}
                   \sum_{j<N}\cot\left(\frac{\pi p^j b}{M}\right).
\]
In fact $s_p(x)/(p-1)=\sum_{j<N}\{p^j x/M\}$ by digit rotation.
The Fourier coefficient of $x/M$ on $0\le x<M$ at $b\ne0$ is
$-1/(1-\zeta^{-b})$, by differentiating the geometric sum.
The inverse powers of $p$ in the change of variables run through
the same list as the positive powers. The constant eigenvalue is real.

\smallskip
\noindent\emph{The largest imaginary part.}
We show that it occurs exactly at the powers of $p$ modulo $M$.
For $p=2$, $N=2$ there is only one orbit of length $h$, so the
proposition holds directly. Otherwise $N\ge4$ at two and $N\ge3$
at odd $p$. We multiply the cotangent sum by $\pi/M$. At $b=1$ the
first term is at least $1-\pi^2/(2M^2)$ by the elementary cosine
and sine inequalities. All the others are nonnegative except
possibly the last one for $p=2$, which equals
$-(\pi/M)\tan(\pi/(2M))\ge-2\pi^2/(3M^2)$ since $M\ge15$.
Thus we have a lower bound $1-7\pi^2/(6M^2)$.

For any $b\ne0$ each scaled term is at most $1/r_j$ for the
positive representative $r_j$ of $p^j b$. A single nonzero digit
of size at least two gives a sum at most $p/(2(p-1))\le3/4$.
With at least two nonzero digits, start a group of rotations each
time the units digit is nonzero. If the next such rotation is $g$
steps later, the starting representative is at least $1+p^{N-g}$.
The next $g-1$ multiplications by $p$ have no wrap. Summing the
geometric progressions thus gives an upper bound
\[
 \frac p{p-1}\sum_g B_0(g)
 \le\frac p{p-1}\bigl(B_0(N-1)+B_0(1)\bigr),\qquad
 B_0(t)=\frac{p^t-1}{p^t+p^N}.
\]
Indeed $B_0(0)=0$ and $B_0$ is convex on $[0,N]$ by differentiation.
The positive integral gaps sum to $N$, so moving their mass to two
gaps of sizes $N-1,1$ can only increase the sum.
The final bound is at most $2/3+1/9$ for $p=2$, and at most
$3/8+1/4$ otherwise. Both are strictly below the preceding lower
bound.

It follows that the span of the $E_{p^i}$, $0\le i<a$, is invariant
under the permutation. At the fixed points $x=tM/(Q-1)$ of
multiplication by $Q$ these functions are the distinct characters
of frequencies $p^i\bmod Q-1$, with a single character when $Q=2$.
Restriction to the fixed points is injective on this span. The
permutation fixes these points since $h>1$, hence fixes $E_1$.

\smallskip
\noindent\emph{Separation of orbits by $E_1$.}
For a root of unity $\alpha$ of order $L\mid M$, let $P(\alpha)$
be the average over its $Q$-orbit. We show that $P(\alpha)$
determines the orbit, even when its order is unknown.

For fixed $L$ we decompose $\mathbf Q(\mu_L)$ as the tensor product
of the cyclotomic fields for the prime powers exactly dividing $L$.
At exponent one the primitive $\ell$-th roots form a rational
basis of $\mathbf Q(\mu_\ell)$. For $\ell^b\Vert L$ with $b\ge2$,
the first $\ell^{b-1}$ powers of a primitive $\ell^b$-th root
form a basis over $\mathbf Q(\mu_\ell)$ by degree. Thus primitive
monomials lie in independent rational subspaces indexed by their
exponents modulo
\[
                  L_0=L\Big/\prod_{\ell^2\mid L}\ell .
\]
Projection to these indices is injective on a $Q$-orbit since the kernel
on units has order prime to $p$, whereas $Q$ has $p$-power order
modulo $L$. Each occupied subspace therefore has exactly one term
of the average. In particular the average is nonzero. For two
averages of order $L$ in rational proportion, the orbit lengths
are equal and comparison in one such subspace makes the ratio a
rational root of unity. It is $1$ or $-1$, with the second case
impossible for odd $L$. Equality implies equality of the orbits,
so the stabilizer of the period in the cyclotomic Galois group is
precisely $\langle Q\bmod L\rangle$. This includes $L=1$.

Suppose two equal averages have orders $L,L'$ and put
$g=\gcd(L,L')$. The common value lies in $\mathbf Q(\mu_g)$,
by the cyclotomic intersection formula (or by computing degrees in
the compositum). Thus the kernel of reduction on units from $L$
to $g$ is a subgroup of $\langle Q\bmod L\rangle$. Since no prime
of $L$ is $p$, losing any higher prime exponent would give a
nontrivial factor prime to $p$ in the order of this kernel.
Consequently $L/g$ is squarefree and prime to $g$, and the same
holds for $L'/g$.

For odd $p$ only the prime $2$ can disappear, since an odd prime would give
a kernel of even order. If one order is twice the other, its
primitive roots are negatives of primitive roots of the odd order.
As $Q$ is odd this would give opposite averages at odd order, which
was excluded. For $p=2$ all orders are odd. At most one prime can
disappear on either side, since two odd primes would give a
noncyclic kernel. Write $s=L/g$, either one or an odd prime.
The decomposition $\alpha=\alpha_g\alpha_s$ into components of
coprime orders gives, by averaging over the kernel,
\[
 P(\alpha)=
 \begin{cases}
    P(\alpha_g), & s=1,\\
    -P(\alpha_g)/(s-1), & s\text{ an odd prime}.
 \end{cases}
\]
Indeed the average of the primitive $s$-th roots is $-1/(s-1)$
in the second case. Applying the same calculation to $L'$ and
using rational proportionality at order $g$ shows that the two
multipliers have equal absolute value. Since $L/g$ and $L'/g$
are coprime, both are one. This proves separation in all cases.
Applying it to $E_1(x)=P(\zeta^x)$ proves the proposition.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{agree:main}]
For $h>1$, Lemma~\ref{agree:preserve} and
Proposition~\ref{agree:rigid} give $J(S_x)\simeq S_x\nu_x$
for every orbit of length $h$. As $J$ commutes with unramified
twists, the same holds on the entire fiber. Lemma~\ref{agree:prime}
gives $J(V)=V$. Together with the full case this completes the
induction. The two uses of equal-degree pair comparison are the
change of graded generator in \eqref{agree:impossible} and the
ordered matrix \eqref{agree:kernel}. Every smaller test in
\eqref{agree:coarse} and \eqref{agree:unit} has degree dividing
the full degree under consideration.
\end{proof}
\section{Proof of the bounded reduction}\label{sec:proof}

We now assemble the bijections of Theorem~\ref{main}. We first
record which local results enter the construction, since the
conductor formula and the comparison of integrals for a common
class occur in a different order in the proof and in the exposition.

\subsection{Local results used in the reduction}\label{proof:inputs}
The following inputs concern one side of the correspondence at a
time. The only identifications of Weil and supercuspidal data
assumed in the proof are PP1--PP3.

\begin{enumerate}
\item On the Weil side we use local reciprocity, induction of
local constants for virtual representations of dimension zero,
the tame variation formula for a representation with no wild
invariants, and the rank-one computation. Our induction theorem
is \cite[Th.~A]{LanglandsEps} with the two local main lemmas
of \cite{UedaFirst,UedaSecond}, applied in
\S\ref{ar:pair} and in \eqref{gr:scalar}. The proof of the tame
variation law in \cite[\S\S4.6--4.8]{DH} uses local induction,
the character calculation on high units and the local norm
and ramification estimates of that paper. For the induced
terms one can throughout use the constants of \S\ref{ar:pair}.
The character specialization and the inclusion of its parameter
are the only assertions needed from \cite[\S2]{BHtwist}.
For a virtual representation of rank zero we use the determinant
version \eqref{dis:DH}. Its positive-break hypothesis is checked
after removing the invariant summand on a common orbit.
For Lemma~\ref{cmp:sign} we use the orthogonal root number
formula of \cite[(1.5)]{Del76}, whose proof in \S\S2--3 uses
only local constants and finite groups. The
Weil--Deligne determinant in \S\ref{fin:section} is a definition
applied to these same Weil constants.

\item On general linear groups we use the simple-character
recursion, transfer, intertwining, the classification by maximal
simple types and the theory of tame lifting and algebraic
induction stated in \S\S\ref{sec:types}, \ref{align:sec},
\ref{sec:descent} and \ref{com:sec}. In particular we use
Input~\ref{com:input} on repetitions. The lifting and orbit
statements from \cite{Effective} are the constructions on types
through \S5 of that paper. Neither its comparison theorem nor
a ramification comparison is used. The distance is defined by
truncation of compact characters. In \cite{Ramification} the
metric in \S5.1 and the minimum in \S5.5 precede the comparison
with Weil groups. In particular the latter minimum follows from
\cite[(9.8), (9.12)]{TameI}. The slopes are the approximation
degrees of \cite[\S\S4.2--4.4]{Ramification}. The pair conductor
itself is proved in Appendix~\ref{cond:sec} using the local
two-block cover of \cite{SS4,SS6}.

\item For the integrals we use Rankin--Selberg functional
equations and multiplicativity, Whittaker uniqueness and
mirabolic restriction, and normalized parabolic induction.
Theorem~\ref{lc:raw} in Appendix~\ref{lc:section} derives
the raw intertwining identity \eqref{vp:lc} in trace-dual measures
from the local Rankin--Selberg functional equation, including
equal blocks in positive characteristic. This gives the scalar
and the absolute norm in \eqref{vp:norm}. The sign used for changing
one type is the sign for that same ordered intertwining operator.
For the finite calculations we use the Green and Whittaker
formulas and the trace formula specified in
Input~\ref{cmp:finin}, and the finite Heisenberg and Weil
representations in \S\S\ref{com:sec} and \ref{odd:sec}.
\item The final steps use the local converse theorem for split
general linear groups and the segment, quotient and local-factor
rules of \S\ref{fin:section}. They do not provide a prior
assignment of parameters to supercuspidals.
\end{enumerate}

\subsection{Assembly of the correspondence}
\begin{proof}[Proof of Theorem~\ref{main}]
\emph{Order of dependence.}
The construction starts with the local type results and the coordinate lemmas of
\S\ref{align:sec}. The supercuspidal pole criterion in
Lemma~\ref{pair:poles} uses the Rankin--Selberg integrals alone.
Theorem~\ref{com:result} for a fixed class uses that lemma,
the type actions and the two direct integral calculations.
It does not use the agreement of conductors in \eqref{pair:a}.
Appendix~\ref{lc:section} works with arbitrary distinct inertial
lines. These results give Appendix~\ref{cond:sec}, hence
\eqref{swan:law}, before the averaging of \S\ref{sec:swan}.
In particular the equalities of volumes used to exhaust support
in \S\S\ref{vp:sec} and \ref{dis:sec} are consequences of the
conductor calculation. Neither support calculation enters the
proof of that calculation. The common-class integral in this
order is distinct from the subsequent comparison with a Weil
tensor in \S\ref{cmp:sec}.

\emph{The class of a wild orbit.}
For a finite comparison we can choose a common tame Galois
extension fixing every wild constituent, since the stabilizers are
open and contain wild inertia. The ambiguity in
extending one fixed constituent to a totally wild representation
is a tame character. By Proposition~\ref{type:onefield} the
corresponding endo-class over this field is therefore independent
of that choice. Theorem~\ref{swan:onefield} evaluates all the
normalized conductors of the resulting descent. It uses the
supplied map on that field alone.

Proposition~\ref{swan:metric} and Corollary~\ref{swan:bounded}
turn this information into an isometry problem. On the totally
wild classes the prime-to-$p$ case follows by applying
Theorem~\ref{rigid:theorem} to the balanced products. In the
unramified step of degree $p$ the comparison in
Theorem~\ref{tame:tl} separates one coefficient on a smaller
class. Thus \eqref{eq:tl} holds. Theorem~\ref{descent:min} and
Corollary~\ref{descent:base} now identify the stabilizer field
and remove the choice of the common field. Theorem~\ref{supply:all}
identifies the endo-class of a supplied representation, including
those with nontrivial tame orbit or multiplicity. Up to this
point no value of a map in a nonsupplied rank has been used.

\emph{The representation attached to a parameter.}
Let $\sigma$ have rank below $p^{k+1}$. Fix a wild constituent
$\alpha$ of degree $d$, let $W_E$ be its stabilizer, and choose
an extension $\rho$ over $E$. Then
\[
   \sigma=\Ind_{E/F}(\rho\otimes\tau),\qquad
   \tau=\Ind_{T/E}\chi,\qquad m=[T:E]=\dim\tau ,
\]
where $T/E$ is unramified and the tame character $\chi$ is
regular. Write $K$ for a field realizing the oriented class,
so $[K:E]=d$. In particular $d\in S_k$ and the rank
$d[E:F]$ of the full parameter $\Ind_{E/F}\rho$ is at most
$\dim\sigma$.

Proposition~\ref{dis:simultaneous} specifies the one-copy type
of this full parameter simultaneously for all disjoint tests. The complementary phase fixes the determinant of the
type up to $p$-power roots. The restriction identity
\eqref{dis:power} and the test \eqref{dis:unit} then specify
the remaining uniformizer value without choosing a root whose
order is divisible by the order of the ambiguity. These choices
are invariant under transport, by the uniqueness in that
proposition. Equivalently one can make the choices on orbit
representatives and transport them.

Define $\mathcal B(\sigma)$ by \eqref{rect:Xlabel} and
\eqref{rect:Xprime}. These are the same prescriptions as
\eqref{cmp:label} and \eqref{cmp:prime}, with $D=E$ and $h=m$.
Both use the intertwiner for the simultaneous field prime
chosen before Theorem~\ref{com:result}. Replacing $T_1$ by an
unramified multiple $\zeta T_1$ changes $r_1$ to $\zeta^{-1}r_1$
and $T_m$ to $\zeta^m T_m$, by Lemma~\ref{com:levi}. Hence the
extended action in multiplicity $m$ is unchanged.
Changing $\rho$ to $\rho\lambda$ replaces $\tau$ by
$\tau\lambda^{-1}$. Corollary~\ref{dis:variationfull} multiplies
the one-copy scalar at $y$ by $\lambda(\Nr_{K/E}y)$, which
cancels to the $m$-th power against the change of determinant.
On residue units the norm from $K$ acts by the $d$-th power,
so the changes of the two Green label factors cancel as well.
The remaining ambiguity of $\chi$ is its unramified Galois orbit,
already the equivalence on finite labels. Thus the construction
is independent of the choices. Theorem~\ref{rect:formula} gives
the correction of \eqref{descent:correct} and Lemma~\ref{cmp:bij}
proves bijectivity on each class and the central character identity.
Theorem~\ref{descent:naive} shows that these classes exhaust both
sides in every rank in question.

\emph{Pair identities and agreement.}
For $\sigma,\tau'$ of the two permitted ranks there are two
cases. If their wild orbits are distinct, Theorem~\ref{dis:main}
applies, with Proposition~\ref{dis:splitrepeat} if either
multiplicity exceeds one. If their orbits coincide,
Theorem~\ref{cmp:theorem} applies with the same one-copy type. These
comparisons dualize the second variable. Applying them in the
order $(\tau',\sigma)$ and using symmetry of pair factors gives
the left side of \eqref{pair:goal} equal to the arithmetic
constant of $\sigma^\vee\otimes\tau'$. By
Proposition~\ref{ar:mackey} and PP2--PP3 this is exactly its
right side. No commutation with contragredients of the newly
constructed map has been used. Both comparisons hold for
arbitrary additive characters by the common central character
and the change-of-character law.

Theorem~\ref{supply:all} and the ordered identities just obtained
supply the class and scalar comparisons in Theorem~\ref{agree:main}.
It follows that $\mathcal B=C_F$ on $S_k$. Proposition~\ref{pair:finish}
therefore gives \eqref{main:L} and \eqref{main:e}. Uniqueness,
naturality and the passage to all Frobenius-semisimple
parameters follow from Proposition~\ref{fin:rigidity} and
Theorem~\ref{fin:extension}.
\end{proof}

\subsection{Where the bound is used}
The degrees of the two pure factors in a comparison are bounded
separately by $p^k$. In particular a pure factor may be compared
with another of the same degree, including its own dual.
This occurs in the conductor descent and again in the adjoint
calculation in Proposition~\ref{cmp:resultant}. The product of
the two dimensions is never the rank of a map required by PP3.
The smaller tests used for rigidity belong to proper steps in
the chain, and the one-copy test in Lemma~\ref{dis:detector}
has smaller degree than the full line. On a repeated line the
calculation takes place on the initial group of that line.
In particular it does not require a map in the degree of an
induced top-rank representation over a cyclic extension of
degree $p$.

\begin{remark*}[The role of the local converse theorem]
The ordered pair comparisons are proved for \emph{all} pairs in
the bounded range before the local converse theorem is applied.
In Proposition~\ref{pair:finish} it identifies the image of a dual
with the dual of the image. In Proposition~\ref{fin:rigidity} it
gives uniqueness and compatibility with twists. In both applications
Lemma~\ref{pair:generic} supplies the generic tests of rank at most
half the rank being considered. Neither application deduces the full
pair comparison from comparisons through half rank.
\end{remark*}

\section{Uniqueness and the passage to Weil--Deligne representations}
\label{fin:section}

We complete Theorem~\ref{main} by proving uniqueness in the
supercuspidal range and comparing the factors of the extensions
to Weil--Deligne representations. Only the supercuspidal identities
enter the local converse argument.

Fix \(F\) and put \(B=p^{k+1}\). In this section suppose that for each
\(1\le n<B\) we have a bijection
\[
  \mathcal L_{F,n}\colon \G_n(F)\longrightarrow\A_n(F)
\]
which in degree one is reciprocity, carries determinant to central character
and preserves \(L\)- and \(\varepsilon\)-factors for every pair of members of
these sets. We suppress the subscripts on \(\mathcal L\). Throughout, the two
degrees are bounded \emph{separately}. For instance we shall use the pair
\((\rho,\rho^\vee)\) even when \((\dim\rho)^2\ge B\).

\subsection{Rigidity within the given range}

\begin{proposition}\label{fin:rigidity}
There is at most one family with these properties. It respects
contragredients and character twists. Its restriction to a smaller range
agrees with any such family in that range. The families over isomorphic
fields correspond under transport of structure, provided that the local
identities hold for all nontrivial additive characters.
\end{proposition}

\begin{proof}
For \(\pi=\mathcal L(\rho)\) let \(\tau\) be the inverse image of
\(\pi^\vee\). By Lemma~\ref{pair:poles},
\(L(s,\pi\times\pi^\vee)\) has a pole at zero.
On the Weil side this says that Frobenius has eigenvalue one on
\((\rho\otimes\tau)^{I_F}\). A fixed vector there gives a nonzero map
\(\rho^\vee\to\tau\), whence \(\tau\simeq\rho^\vee\).
Consequently the two given identities imply the equality of
\(\gamma\)-factors, with convention
\[
 \gamma(s,X,\psi)=\varepsilon(s,X,\psi)
                  \frac{L(1-s,X^\vee)}{L(s,X)} .
\]
For a pair on the automorphic side the dual here means the pair of duals.

We prove uniqueness by induction on the rank. Suppose two
families agree below rank \(n>1\) and fix \(\rho\in\G_n(F)\).
For any supercuspidal \(\xi\) of rank \(r\le\lfloor n/2\rfloor\), there
is a common inverse image \(\tau\) of \(\xi\). The two images of \(\rho\)
therefore have the same \(\gamma\)-factor against \(\xi\), namely
\(\gamma(s,\rho\otimes\tau,\psi)\). Lemma~\ref{pair:generic}
gives the same assertion for every irreducible
generic test in these ranks. Both images are generic and have the same
central character. The local converse theorem
of Jacquet and Liu \cite{LocalConverse} identifies them. Since the maps in rank
one are fixed, induction proves uniqueness. Restricting the larger family,
or transporting a family along an isomorphism of fields, now gives the two
compatibility assertions.

For twists we use the identity, for \(n>r\),
\begin{equation}\label{fin:twist}
 \gamma(s,\pi\chi\times\xi,\psi)
  =\gamma(s,\pi\times\xi\chi,\psi),
\end{equation}
where \(\chi\) denotes a character of \(F^\times\) composed with the
appropriate determinant. To check the sign, let \(w_a\) be the reversing
permutation matrix in degree \(a\). In the two direct integrals in
\cite[Th.~(2.7)(iii), formula~(2)]{JPSS} the twist contributes the
same \(\chi(\det g)\), for \(g\in\GL_r(F)\). In the dual integrals
the common variable factor is \(\chi^{-1}(\det g)\). The ratio of the
constant factors from the two choices of twisted vector is
\[
 \chi\left(\frac{\det w_n}{\det w_{n-r}\det w_r}\right)
    =\chi(-1)^{r(n-r)} .
\]
Here the right translation on the larger dual Whittaker function is by
\(\operatorname{diag}(1_r,w_{n-r})\). Moving the twist to the smaller
representation changes the central character term
\(\omega_\xi(-1)^{n-1}\) by \(\chi(-1)^{r(n-1)}\), the same sign since
\(r(r-1)\) is even. The functional equations give \eqref{fin:twist}.

Argue again by induction, starting with reciprocity. For each such test
\(\xi=\mathcal L(\tau)\), twist compatibility in degree \(r\) gives
\[
\begin{aligned}
 \gamma(s,\mathcal L(\rho\chi)\times\xi,\psi)
  &=\gamma(s,\rho\otimes(\tau\chi),\psi)\\
  &=\gamma(s,\pi\times\xi\chi,\psi)
   =\gamma(s,\pi\chi\times\xi,\psi).
\end{aligned}
\]
The two rank-\(n\) representations have central character
\((\det\rho)\chi^n\). Multiplicativity and local converse finish the proof.
\end{proof}

\subsection{The centered segment rule}

Write \(\nu\) for the absolute value on \(F^\times\), also viewed as a
character of \(W_F\) or composed with a determinant. Thus
\(\nu(\mathrm{Fr})=q^{-1}\), where \(q\) is the residue cardinality and
\(\mathrm{Fr}\) is geometric Frobenius. For \(j\ge1\) put
\[
 u_i^{(j)}=i-\frac{j-1}{2}\qquad(0\le i<j).
\]
Let \(\operatorname{Sp}_j\) have basis \(e_0,\ldots,e_{j-1}\) of Weil
weights \(\nu^{u_i^{(j)}}\), with \(Ne_i=e_{i+1}\) and \(Ne_{j-1}=0\).
This gives \(r(w)Nr(w)^{-1}=\nu(w)N\). The kernel of \(N\) is the line of
weight \(\nu^{(j-1)/2}\).

\begin{theorem}\label{fin:extension}
In each degree \(n<B\) there is a unique extension of \(\mathcal L\) to a
bijection from Frobenius-semisimple Weil--Deligne representations onto
irreducible smooth representations of \(\GL_n(F)\), subject to the following
rules.
\begin{enumerate}
 \item The block \(\rho\otimes\operatorname{Sp}_j\), for irreducible
 \(\rho\), corresponds to the essentially square-integrable representation
 \(\operatorname{St}_j(\mathcal L(\rho))\) of the centered segment.
 \item A sum of blocks corresponds to the Langlands quotient of the
 normalized induction of their images in decreasing order of real exponent,
 allowing equal exponents.
\end{enumerate}
The extension respects twists, duals, central characters and temperedness.
It preserves \(L\)-, \(\varepsilon\)- and \(\gamma\)-factors of pairs in the
same range, with the standard-module convention for arbitrary irreducibles.
\end{theorem}

\begin{proof}[Proof of the classification assertions]
The Weil module of a Frobenius-semisimple parameter is semisimple. Indeed
a positive power of Frobenius centralizes the finite image of inertia.
On each eigenspace of that power, an unramified twist makes the image
finite. We group the irreducible constituents into orbits under
\(\nu^{\mathbf Z}\). These orbits have no periods by determinants.
In one orbit choose a representative \(\rho_0\) and write the module as
\(\bigoplus_{a\in\mathbf Z}\rho_0\nu^a\otimes M_a\). By the relation
between \(r\) and \(N\), the operator \(N\) is given by maps
\(M_a\to M_{a+1}\).

For clarity, take a longest nonzero string \(v,Nv,\ldots,N^{b-a}v\)
starting with homogeneous \(v\in M_a\) and ending in \(M_b\). A functional
on \(M_b\) taking value one on \(N^{b-a}v\), pulled back by \(N^{b-i}\)
in each degree \(a\le i\le b\), defines a retraction onto the string.
It vanishes on the incoming image from degree \(a-1\) by maximality.
The string splits off, and induction gives a decomposition. If
\(R(a,b)\) is the rank of \(M_a\to M_b\) for \(a\le b\), the multiplicity
of the interval \([a,b]\) is
\[
 R(a,b)-R(a-1,b)-R(a,b+1)+R(a-1,b+1).
\]
This proves uniqueness. Centering the interval gives the block
\(\rho_0\nu^{(a+b)/2}\otimes\operatorname{Sp}_{b-a+1}\).

On the automorphic side, the Langlands classification in the
form recalled in \cite[(9.5), (1)--(3)]{JPSS} recovers the multiset
of essentially square-integrable blocks from the irreducible
quotient. We use the segment description of these blocks in
\cite[\S\S9.1--9.3, 9.7--9.11]{Zel} and \cite[(8.2)]{JPSS}. Each
\(\operatorname{St}_j(\pi)\) is the unique essentially square-integrable
constituent of the normalized induction of
\(\pi\nu^{u_i^{(j)}}\) for \(0\le i<j\). In the notation of
\cite[\S9.3]{Zel} this is \(\langle\Delta\rangle^t\) for that
segment. The order among blocks of equal
real exponent does not affect the quotient. Inverting \(\mathcal L\) on
the segment centers gives the inverse to the asserted map.

Twisting shifts the centers together. Duality dualizes each center and
reverses the exponents. The central character of one block is
\(\omega_\pi^j=(\det\rho)^j\) because the weights sum to zero. The same
finite-image argument as above shows that an irreducible Weil
representation with unitary determinant has bounded image. On the
automorphic side a supercuspidal with unitary central character is unitary,
by square integrability modulo center. Hence the tempered quotients
correspond precisely to sums of blocks with bounded centers, equivalently
to boundedness on \(W_F\) in the \(W_F\times\mathrm{SL}_2(\C)\)
description.
\end{proof}

\subsection{The two products for a pair of segments}

\begin{proof}[Proof of the factor assertions of Theorem~\ref{fin:extension}]
We first treat two blocks with centers \(\rho,\rho'\), lengths \(j,l\), and images of
the centers \(\pi,\pi'\). Write \(R=\rho\otimes\rho'\). The monodromy of
the tensor product is the sum of the two operators acting in their
respective slots. Clebsch--Gordan for the two strings gives
\[
 (\rho\otimes\operatorname{Sp}_j)\otimes
 (\rho'\otimes\operatorname{Sp}_l)
 \simeq \bigoplus_{h=0}^{\min(j,l)-1}
        R\otimes\operatorname{Sp}_{j+l-1-2h}.
\]
Taking inertia invariants in the kernel of monodromy leaves one endpoint
per summand. Thus the arithmetic \(L\)-factor is
\begin{equation}\label{fin:L}
 \prod_{h=0}^{\min(j,l)-1}
 L\left(s+\frac{j+l-2}{2}-h,R\right).
\end{equation}
By \cite[(8.2), formula~(5)]{JPSS} the automorphic product has the
same form with \(\pi\times\pi'\) in place of \(R\).
Indeed, if the centers have different degrees their pair factors
\(L\) are identically one. In equal degrees ordering by total rank orders
the lengths, and the formula pairs the final twist of the longer segment
with every twist of the shorter. Supercuspidal \(L\)-matching gives
\eqref{fin:L}. For arbitrary irreducibles we take the factors of their
inducing representations of Langlands type as in
\cite[(9.4)--(9.5)]{JPSS}.
The product of these block-pair factors, with multiplicities, agrees with
the arithmetic product by direct sum. This proves the \(L\)-identity
without using any \(\varepsilon\)-identity.

To compute the \(\gamma\)-factor, let \((r,N)\) act on \(V\). In the
normalization of \cite[\S8.12]{Deligne} the correction to the Weil
\(\varepsilon\)-factor is
\begin{equation}\label{fin:epsilon}
 \varepsilon(s,(r,N),\psi)=\varepsilon(s,r,\psi)\,
 \det\!\left(-q^{-s}r(\mathrm{Fr})\,\middle|\,
                  V^{I_F}/(\ker N)^{I_F}\right).
\end{equation}
We claim that \(\gamma(s,(r,N),\psi)=\gamma(s,r,\psi)\). On one string
\(R\otimes\operatorname{Sp}_j\) abbreviate \(u_i=u_i^{(j)}\) and put
\(A_i=q^{-s-u_i}R(\mathrm{Fr})|_{R^{I_F}}\). The determinant in
\eqref{fin:epsilon} equals \(\prod_{i=0}^{j-2}\det(-A_i)\). Passing from
the full Weil module to the kernel deletes indices \(0,\ldots,j-2\).
On the dual it deletes indices \(1,\ldots,j-1\) in the dual basis.
Since \(1-s-u_{i+1}=-s-u_i\) and dual inertia invariants are dual to
invariants, the ratio contributed by the two \(L\)-terms is
\[
 \prod_{i=0}^{j-2}\frac{\det(1-A_i^{-1})}{\det(1-A_i)}
       =\prod_{i=0}^{j-2}\det(-A_i)^{-1}.
\]
This cancels the correction as an identity of rational functions of
\(q^{-s}\). The claim follows by direct sum.

Consequently the desired arithmetic \(\gamma\)-factor for the pair of
blocks is the product
\begin{equation}\label{fin:gamma}
 \prod_{i=0}^{j-1}\prod_{t=0}^{l-1}
 \gamma\bigl(s+u_i^{(j)}+u_t^{(l)},R,\psi\bigr).
\end{equation}
On the automorphic side the generic constituent of the induction of
the individual twists of a segment is its essentially square-integrable
block. To see why it gives the same functional-equation scalar, realize
the constituent as a quotient \(U/U'\) of submodules of the induction.
Exactness of twisted unipotent coinvariants and uniqueness of the generic
constituent imply that the Whittaker functional restricts nontrivially to
\(U\) and vanishes on \(U'\). The resulting Whittaker functions of the
block are therefore available in the functional equation of the
induction. Using a nonzero integral for the block identifies the scalars.
Multiplicativity \cite[Th.~(3.1)(i)]{JPSS}, applied first to the
standard modules of the two quotients and then within their blocks,
gives exactly \eqref{fin:gamma} with the supercuspidal pairs on the
automorphic side. This argument requires no Whittaker model for a
nongeneric quotient.

Finally the supercuspidal identities identify the products in
\eqref{fin:gamma}. The equality of \(\gamma\)-factors and of both
\(L\)-terms now gives the equality of \(\varepsilon\)-factors, including
the determinant in \eqref{fin:epsilon}.
\end{proof}

For example, with \(j=l=2\) the \(L\)-factor is
\(L(s+1,R)L(s,R)\), whereas the four \(\gamma\)-factors have shifts
\(-1,0,0,1\). Replacing the block \(L\)-factor by the four shifted
\(L\)-factors would already give a wrong answer for two trivial centers.

\subsection{Compatibility as the bound increases}

\begin{corollary*}[Passage to all ranks]
For compatible prime-power data the full correspondences agree
on overlaps. In particular, if the hypotheses hold for all $k$
for the same data, the construction gives a single correspondence
in all ranks.
\end{corollary*}
\begin{proof}
Every center has degree at most the dimension of its block.
Proposition~\ref{fin:rigidity} therefore identifies the maps on
all centers in the smaller range. The two rules in
Theorem~\ref{fin:extension} identify the full maps there, so
we may take their union as $k$ increases.
\end{proof}

Agreement with prescribed supercuspidal maps in the ranks $p^a$
carries over to prescribed full maps in these ranks if they use the
same two rules and agree on the lower centers. A center in a sum of
blocks of total degree $p^a$ need not itself have prime-power degree.

\clearpage
\part{Tests of unequal prime-power degrees}

\section{Conductors and tame characters}\label{eqr:sec}

Throughout this part we assume \textup{PP1}, \textup{PP2} and
$\mathrm{PP3}^{\ne}$ for all $p$-power degrees over every finite
separable extension $K/F$, as in Theorem~\ref{main:unequal}.
We use $F$ also for any of the fields $K$. In particular the
hypotheses are inherited on changing the ground field. We use
the local calculations of the preceding parts independently
of the construction of $\LL_F$ there.

\subsection{The conductor matrix}

For irreducible $X,Y$ over $F$ put
\[
 s_F(X,Y)=\frac{\Sw_F(X^\vee\otimes Y)}{\dim X\dim Y},
 \qquad \Lambda(X)=\vartheta(C_F(X))
\]
when the latter is defined. Recall that $X$ is full if its wild
constituents have multiplicity one. Thus a full representation of
prime-power degree is of the form $\Ind_{D/F}\eta$, with $D/F$
unramified and $\eta$ totally wild.

\begin{proposition}\label{eqr:matrix}
For all prime-power degrees the maps $C_F$ preserve the Euler
factors and conductors of pairs. Moreover
\begin{equation}\label{eqr:swan}
             s_F(X,Y)=s_F(\Lambda(X),\Lambda(Y)).
\end{equation}
The assignment $\mathcal O_F(X)\mapsto\Lambda(X)$ is a
bijection from the wild orbits occurring in these degrees to
the endo-classes of prime-power degree. If the orbit consists of
$f$ constituents of dimension $d$, the class has residue degree
$f$ and ramification index $d$.
\end{proposition}
\begin{proof}
The Euler factors agree by the lemma in \S\ref{intro:hypotheses}.
In particular the two corrections on an unramified twist orbit
coincide. Comparison of exponents in
$\mathrm{PP3}^{\ne}$ gives \eqref{eqr:swan} for unequal dimensions.

Fix $Y$ of degree $m$ and vary $Z$ in degree $pm$. The least
value of $s_F(Y,Z)$ is attained precisely when $Z$ has the wild
orbit of $Y$. Indeed for $t>0$ let $H=G_F^t$ be the ramification
group in upper numbering. On $H$ the constituents of $Y$ form a
single orbit, with constant multiplicity. If this orbit has size
$l$ and its members have dimension $b$, then
\[
 \frac{\dim\Hom_H(Y,Z)}{m\dim Z}
  =
 \begin{cases}
  1/(lb^2)&\text{if the two orbits agree},\\
  0&\text{otherwise}.
 \end{cases}
\]
The Swan integral has integrand one minus this expression. For
all sufficiently small positive $t$ the image of $H$ on $Y\oplus Z$
is the image of wild inertia, by passage to a finite quotient.
Thus distinct wild orbits give a strict inequality on an interval
of positive length. Proportional restrictions to $P_F$ give the
maximum invariant proportion at every $t$. Such $Z$ exist by
Theorem~\ref{w:ind}, using a regular residue character in
multiplicity $p$ times that of $Y$.

On the split side \eqref{swan:law} and strict increase of the
structure function show that the minimum is attained exactly
at the class $\Lambda(Y)$. This class occurs in degree $pm$
since it occurs in degree $m$. By surjectivity and the unequal
comparison the two sets of minimizers correspond. For any $X$
of degree $m$ choose one such $Z$. Then
\[
 s_F(X,Y)=s_F(X,Z)=s_F(\Lambda(X),\Lambda(Z))
                    =s_F(\Lambda(X),\Lambda(Y)).
\]
This proves \eqref{eqr:swan}, and restoring the Euler correction
gives the conductor assertion.

In any two degrees the integral criterion now identifies equality
of wild orbits with equality of classes by comparison with the
diagonal. Surjectivity follows from \textup{PP1} and existence in
the minimum degree. The minimum degrees on the two sides are
respectively $df$ and $\deg\Lambda(X)$. Finally
$t(X)=t(C_F(X))$ by \textup{PP1--PP2}. Apply
Proposition~\ref{w:torsion} and \eqref{type:torsion} at the
minimum degree.
\end{proof}

In particular Theorem~\ref{swan:onefield} and the reconstruction
of distances in \S\ref{sec:swan} apply. The only use of comparison
of factors in those arguments was the equality of the corrected
conductors. The minimum argument above uses a degree larger
than either argument of an equal pair.

\subsection{Replacement on a disjoint class}

We take $\psi_F$ of conductor one and extend it to unramified
extensions by the trace. Let $U=\Ind_{D/F}\eta$ be full,
$[D:F]=f$, $\dim\eta=d$, $r=df$. Choose a parameter field
$K=F[\beta]$ for $\Lambda(U)$ with its simple character. Write
$r_\pi$ for the character multiplying the simultaneous operator
$T_h$ of Lemma~\ref{com:levi} on an extended type of multiplicity
$h$. This use of $K$ does not yet require an embedding of $D$.

\begin{lemma}\label{eqr:repeat}
Let $\pi$ be of class $\Lambda(U)$ in multiplicity $h$. There are
full supercuspidals $\pi_1,\ldots,\pi_h$ on the same character
such that $r_\pi=\prod_i r_{\pi_i}$. For every such choice and
every supercuspidal $\pi'$ of different class,
\[
 \gamma_F(s,\pi\times(\pi')^\vee,\psi_F)=
         \prod_{i=1}^h\gamma_F(s,\pi_i\times(\pi')^\vee,\psi_F).
\]
The identity holds also in the other slot. For the arithmetic
argument $\Ind_{D/F}(\eta\otimes\tau)$, with $\tau$ tame irreducible
of degree $h$, the corresponding replacement is
$(h-1)U\oplus\Ind_{D/F}(\eta\det\tau)$.
\end{lemma}
\begin{proof}
Take $h-1$ copies of any full type and twist the last full type
by the quotient of simultaneous characters. This quotient is
trivial on principal units. The centers agree since on ground
scalars the simultaneous operator is the tensor power of the
one-copy operator. We may take unitary data. Indeed unramified
changes of the individual factors contribute by the conductor
formula, with the same exponent on each full factor, so that
only their product enters.

We apply Proposition~\ref{dis:repeat} on the two given models.
For the cuspidal take the upper fixed space of Lemma~\ref{com:levi}
tensored with the finite Whittaker line. Its diagonal weak action
is that on the tensor product of the $h$ Heisenberg spaces. The
integral upper field shears act trivially on the first factor,
also when $|k_K|=2$. The adjacent shears on the finite line
supply \eqref{repeat:psi}. For the product take the sections on
the lower parabolic times $H_a$ of \S\ref{dis:sec}, with the same
diagonal tensor and right character $\chi_a$. These prescriptions
agree on the intersection, since the lower shears have trivial
character. The Whittaker row on these sections is the tensor of
the one-copy rows up to a nonzero volume, by upper integration.
The initial actions thus agree. For $x=g(\beta)\ne0$ with
$\deg g<r$, the translation $g(A)$ acts on both spaces by
\[
                  r_\pi(x)\,T_1(x)^{\otimes h}.
\]
Indeed Proposition~\ref{dis:repeat}(ii) removes the strictly
triangular factor, and the modulus in the product is one.
This holds for all $x$, including a uniformizer. Part (iii)
now gives the asserted quotient one. The functional equation
gives the other order since the centers agree. The arithmetic
assertion is Lemma~\ref{dis:arithrepeat}, whose proof uses only
the virtual tame difference of dimension zero and determinant
one.
\end{proof}

\subsection{Pairs of different multiplicities}

Take $\eta$ of finite image. Put $Q=|k_D|=p^a$ and write $D_j$
for the unramified extension of $D$ of degree $j$. Use $[\,\cdot\,]$
as in \S\ref{sec:labels}. On the orbit of $U$ index the parameters
in multiplicity $j$, up to unramified twist, by the regular
$Q$-orbits of $x\bmod Q^j-1$. The corresponding tame representation
of $W_D$ is induced from the character of $D_j^\times$ with
residue character $[\,\cdot\,]^x$ and value one on $\varpi_F$.
On the split side choose an identification of the residue fields
over $k_F$, and write $\lambda_*$ for the Green label of $C_F(U)$.
Use indices $x'$ for the Green labels
\[
               (\lambda_*\circ\Nr_{k_{D_j}/k_D})[\,\cdot\,]^{dx'} .
\]
The exponent $d$ is a power of $p$. By Proposition~\ref{eqr:matrix}
and unramified equivariance we have a permutation $\sigma_j$ of
the regular orbits for every $p$-power $j$, with $\sigma_1(0)=0$.
These conventions include $r=1$, after opposite scalar twists.

\begin{lemma}\label{eqr:gauss}
Let $u>v$ be powers of $p$ and $L=(Q^u-1)/(Q^v-1)$. On regular
indices $z,x$ in multiplicities $u,v$ the permutations
$\sigma_u,\sigma_v$ preserve
\begin{equation}\label{eqr:array}
                  \sum_{i=0}^{v-1}s_p(z-LQ^ix),
\end{equation}
where the arguments are taken modulo $Q^u-1$.
\end{lemma}
\begin{proof}
Take the larger argument first, the smaller one dualized.
Compute the ratios at $s=1/2$ as the indices vary. On the Weil
side the diagonal Mackey term over $D$ contains the tensor of
the two tame representations, with the second dualized. The
remaining terms have no wild invariants. On each Mackey field
their variation is by a virtual tame representation of dimension
zero with determinant of finite order. Hence their ratios are
roots of unity by \eqref{cmp:var}. Induction constants cancel.
The tame tensor gives $v$ characters over $D_u$ with indices
$z-LQ^ix$, all nontrivial on units by regularity. The Tate sums
and Lemma~\ref{labels:gauss} give changes of \eqref{eqr:array}
divided by $p-1$ as the changes of valuation.

On the split side use Theorem~\ref{com:result} and
Proposition~\ref{cmp:zero}, both calculations on the given
representations. The quadratic character to exponent $c(u-v)$
is trivial since $u-v$ is even at odd $p$, and the character
itself is trivial at two. The common label cancels by norm
transitivity. Ratios of simultaneous prime values are roots
of unity, since raising a prime to the power $d$ gives a ground
prime times a unit and the centers have finite order. Changing
the additive character to conductor one with prescribed residue
trace thus affects the ratios only by roots of unity. We obtain
the same expression with indices $d\sigma_u(z),d\sigma_v(x)$.
Multiplication by $d$ rotates the digits. Consequently
$\mathrm{PP3}^{\ne}$ gives equality up to an additive constant.
Summing over both sets of regular orbits removes the constant.
\end{proof}

\subsection{The first translation on a full line}

Write $D/F$ for the unramified extension of degree $f$. A full
parameter of degree $df$ has the form $X=\Ind_{D/F}\eta$, where
$\eta$ is totally wild of degree $d$ and the stabilizer of
$\eta|_{P_F}$ is $W_D$. Both $d$ and $f$ are powers of $p$.
By Proposition~\ref{eqr:matrix} the parameter field $K=F[A]$ of its image
has ramification index $d$ and residue degree $f$. We use the
inverse convention for $c_D$ of Lemma~\ref{labels:include}.

\begin{lemma}\label{eqr:first}
One can identify the maximal unramified subfield of $K$ with $D$
so that for every full parameter $Y$ disjoint from $X$ on wild
inertia,
\begin{equation}\label{eqr:firstnorm}
 c_D(\eta\otimes(Y|_{W_D})^\vee,\psi_D)
                =\Nr_{K/D}(P_B(A))\pmod {1+\mathfrak p_D}.
\end{equation}
Here $B$ is a full multiplication for the image of $Y$, aligned
with $A$ as in Corollary~\ref{labels:translation}. The identification
is unchanged when $\eta$ is varied by a tame character
$\lambda$. The corresponding change of extended type is by
$\lambda\circ\Nr_{K/D}$.
\end{lemma}

\begin{proof}
Use the notation of Lemma~\ref{eqr:gauss} with
$u=p$, $v=1$ and a finite-image origin. Put $M=Q-1$ and
$H=(Q^p-1)/M$. The regular indices in multiplicity $p$
are exactly the $z$ with $H\nmid z$. By \eqref{eqr:array}
the permutations $\sigma_1,\sigma_p$ preserve $s_p(z-Hx)$,
independently of the representative of $z$.

For any $x,y$ one has
\[
 \max_{H\nmid z}\{s_p(z-Hx)-s_p(z-Hy)\}=p\,s_p(y-x).
\]
Cyclic carrying gives the upper bound, since the word for $H(y-x)$
is a $p$-fold repetition. For equality take $z=Hy+p^i$, with
$i$ a nonmaximal digit of this word. There is no carry, the
result is not the all-maximal word, and $H\nmid z$.
Thus the permutation on the full line satisfies
\eqref{labels:digits}. It commutes with the residue translations
of order dividing $q_F-1$ by \textup{PP2}. Lemma~\ref{labels:graph}
allows us to choose the identification so that this permutation
preserves all differences. This includes $M=1$.

It follows that the change of extended type for
$\eta\mapsto\eta\lambda$, $\lambda\in\tx(D)$, is by
$(\lambda\circ\Nr_{K/D})\epsilon_\lambda$ with
$\epsilon_\lambda$ unramified of order dividing $d$.
Indeed the residue characters agree and the ratio is trivial on
$F^\times$ by \textup{PP2} and the determinant of induction, as in the
proof of Proposition~\ref{labels:extract}. The unramified
increments follow by \textup{PP2} since every unramified character of
$D^\times$ comes from $F^\times$ by norm. These statements
concern increments, so the same identification works at every
origin.

Write $Y=\Ind_{D_B/F}\rho$. If $\dim Y=\dim X$ replace $Y$ by
$\Ind_{D_B/F}(\rho\otimes\tau)$ with $\tau$ irreducible tame of
degree $h=p$. Otherwise put $h=1$, $\tau=\mathbf1$. The new
test has degree different from that of $X$. Its wild orbit is
unchanged and the split multiplicity is $h$ by Proposition~\ref{eqr:matrix}.
On the arithmetic side decompose the restriction to $D$ over
$DD_B$. On each summand the virtual tame twist of rank zero is
\[
   ((\lambda\circ\Nr_{DD_B/D})-\mathbf1)
                 \otimes({}^\sigma\tau|_{W_{DD_B}})^\vee .
\]
Its determinant is $(\lambda\circ\Nr_{DD_B/D})^h$. Dimension-zero
induction and the tame variation law give the $h$-th power of
the variation against $Y$. On the split side Lemma~\ref{eqr:repeat}
allows the column to be replaced for this variation by $h$ full
entries of its class. Each gives the same first translation
by Corollary~\ref{labels:translation}. The first realization
can be kept fixed by Proposition~\ref{align:start}. Consequently
\[
  \lambda\bigl(c_D(\eta\otimes(Y|_{W_D})^\vee,\psi_D)
                      /\Nr_{K/D}P_B(A)\bigr)^h
                  \in\mu_{p^\infty}.
\]
The unramified characters first give equality of valuations.
A faithful residue character then gives \eqref{eqr:firstnorm},
since $h$ is prime to $Q-1$.

If $d>1$, take for $B$ the predecessor at the last increase
of the ramification index. This is a smaller full test by
Proposition~\ref{eqr:matrix}. The integer $d\nu_F(P_B(A))$ is prime to
$p$ by Proposition~\ref{leading:local}(i), since the order of
this valuation modulo the preceding value group is the whole
ramification ratio. In this test $h=1$. Comparing the two
variations again, now using \eqref{eqr:firstnorm}, gives
$\epsilon_\lambda(P_B(A))=1$. Thus $\epsilon_\lambda=1$.
For $d=1$ this follows from its order.
\end{proof}

\subsection{The higher multiplicities}

Choose the identification of residue fields in Lemma~\ref{eqr:gauss}
so that $\sigma_1$ is the identity, as in Lemma~\ref{eqr:first}.

\begin{proposition}\label{eqr:higher}
All the permutations $\sigma_h$ are the identity.
\end{proposition}
\begin{proof}
We proceed by induction on $h>1$. Put $n=ah$, $M=p^n-1$,
$M'=p^{pn}-1$ and $L=M'/M$. On $\mathbf Z/(p^b-1)\mathbf Z$
write
\[
 g_b(x)=\frac{s_p(x)}{p-1}
       =\sum_{i=0}^{b-1}\left\{\frac{p^ix}{p^b-1}\right\},
 \qquad B(t)=t^2-t .
\]
Braces denote fractional parts. Extend $\sigma_h$ by the identity
on shorter orbits. The array
\[
              \sum_{i=0}^{h-1}g_{pn}(z-LQ^ix),\qquad L\nmid z ,
\]
is preserved under $\sigma_h$ on the rows and $\sigma_{ph}$ on
the columns. Indeed a row of orbit length $j<h$ is a norm lift,
and its sum is $h/j$ times \eqref{eqr:array} for $ph,j$ divided
by $p-1$. The induction hypothesis applies to $j$.
All regular columns have the same orbit length $ph$.

\smallskip
\noindent\emph{The scalar products of the rows.}
We claim that the permutation on the rows preserves the kernel
\begin{equation}\label{eqr:gram}
 \sum_{j=0}^{h-1} B_n(x-Q^jy),\qquad
 B_n(x)=\sum_{i=0}^{n-1}B(\{p^ix/M\}).
\end{equation}
For $b=mn$ with $m=1,p$, put $H=p^b-1$, $u=Hx/M$,
$0\le x<M$. We calculate
\[
 \sum_{v\bmod H} g_b(v)\bigl(g_b(v+u)-g_b(v)\bigr)
  =\frac{(p+1)Hm}{2(p-1)}B_n(x)
        +m^2g_n(x)(n-g_n(x)).
\]
In fact set $S_i(u)=\sum_{v=0}^{H-1}(v/H)\{p^i(v+u)/H\}$.
Translation by one gives
$S_i(u+1)-S_i(u)=\{p^iu/H\}-(H-1)/(2H)$.
For $l=\lfloor p^iu/H\rfloor$ one has
\[
 \sum_{t=0}^{u-1}\lfloor p^it/H\rfloor
      =lu-p^{b-i}l(l+1)/2
\]
by counting from the thresholds $\lceil jH/p^i\rceil=jp^{b-i}$
for $1\le j\le l$. Thus twice $S_i(u)-S_i(0)$ is
\[
 p^{b-i}B(\{p^iu/H\})+p^iB(u/H)
             +2(u/H)(1-\{p^iu/H\}).
\]
Expand the two sums of fractional parts in the scalar product.
Changing the residue variable by the power of $p$ in the first
sum gives these differences for all $i<b$ and all rotations of
$u$. Summing the geometric progressions gives the displayed
calculation. The omitted columns $z=Lz_0$ contribute $p^2$ times
the calculation for $b=n$, since $g_{pn}(Lz_0)=p g_n(z_0)$.
Subtraction cancels the second term and leaves a positive
coefficient of $B_n$, since $M'>pM$. Summing over the two sets of
$Q$-translates gives \eqref{eqr:gram} up to a positive multiple
and a constant independent of the rows.

\smallskip
\noindent\emph{The largest nonconstant eigenvalue.}
On the invariant functions for multiplication by $Q$, with
counting measure on residues, \eqref{eqr:gram} acts by $h$ times
convolution with $B_n$. The permutation acts unitarily since it
preserves orbit lengths. In the notation of
Proposition~\ref{agree:rigid}, the eigenvalue on $E_b$ for
$b\ne0$ is proportional, with a common positive multiplier, to
\[
                   C(b)=\sum_{i=0}^{n-1}
                         \csc^2(\pi p^ib/M).
\]
Indeed the cyclic second difference of $B(x/M)$ is
$2/M^2-(2/M)\mathbf1_{x=0}$. The case $p=n=2$ has only one
regular orbit. Otherwise $1,-1$ have disjoint $p$-orbits of
length $n$, since $p^{n-1}+1<M$.

Recall $\sum_{j=1}^{R-1}\csc^2(\pi j/R)=(R^2-1)/3$, by
differentiating the cotangent multiplication formula and removing
the pole at zero. For a unit $b$ outside the two
orbits, the four orbits of $1,-1,b,-b$ are disjoint. If
$C(b)\ge C(1)$ they contribute at least $4C(1)>4M^2/\pi^2$,
exceeding the sum for $R=M$. For a nonunit of additive order
$R>1$ let $s$ be the order of $p$ modulo $R$, $k=n/s$ and
$D=M/R$. We have $D\ge2$ and
$D\ge(p^n-1)/(p^s-1)\ge2^k-1$, so $D^2\ge4k$. Consequently
\[
                C(b)\le k(R^2-1)/3<M^2/12<C(1).
\]

\smallskip
\noindent\emph{The two signs.}
The maximal nonconstant space therefore has the orthogonal
basis $E_{\pm p^i}$, $0\le i<a$, with equal norms. On the
subgroup of order $Q-1$ these restrict to the characters of
frequencies $\pm p^i$. A given frequency occurs at most once
with either sign, including $Q=2$ when $a=1$. The points of
this subgroup are fixed. Projecting their delta functions onto
the space and taking Fourier sums on the subgroup shows that
the sum of the basis vectors for each frequency is fixed.

For each such point $y$, the function $x\mapsto g_n(x-y)$ is
also fixed, by the comparison for $h,1$ on regular orbits and
the induction hypothesis on the others. The same projections
now give the sums weighted by
\[
       -n/2\ \pm\ \frac{\sqrt{-1}}2
                      \sum_{j=0}^{n-1}\cot(\pi p^j/M)
\]
by the Fourier calculation in Proposition~\ref{agree:rigid}.
The cotangent sum is positive. For odd $p$ all terms are
positive, and at two only the last is negative, of absolute
value $\tan(\pi/(2M))<\cot(\pi/M)$ for $M>3$. The two weights
therefore separate the two signs. In particular $E_1$ is fixed.
The separation of orbits by $E_1$ proved at the end of
Proposition~\ref{agree:rigid} gives the assertion.
\end{proof}

\subsection{The simultaneous field action}

For a tame irreducible $\tau$ over $D$ of $p$-power dimension $h$
put $T(\tau)=\Ind_{D/F}(\eta\otimes\tau)$. Use $C_F(U)$ as the
origin of \eqref{cmp:label} and \eqref{cmp:prime}, with $U=T(\mathbf1)$.
The quadratic correction in \eqref{cmp:label} is trivial in these
multiplicities. Denote by $\pi(\tau)$ the representation prescribed
by these two formulas. Lemma~\ref{cmp:bij} applies to this choice
of origin, since its proof uses only the center of the origin.

\begin{proposition}\label{eqr:prime}
We have $C_F(T(\tau))=\pi(\tau)$.
\end{proposition}
\begin{proof}
For $h=1$ this is Lemma~\ref{eqr:first}. By
Proposition~\ref{eqr:higher} the compact type is the prescribed
one for every $h$, so $C_F(T(\tau))=\pi(\tau)\chi_z$ for some
unramified $\chi_z$. Thus $z^{dfh}=1$ by the centers, and the
desired assertion is $z^{fh}=1$ by \eqref{type:torsion}.
This proves the case $d=1$.

For $d>1$ let $Y$ be the smaller full parameter at the last
increase of ramification index in the proof of
Lemma~\ref{eqr:first}. Then
\[
        \Sw_F(T(\tau)\otimes Y^\vee)=fh\,j,\qquad p\nmid j.
\]
In fact the full lines separate at that change, say over
$\gamma$ at depth $y$. By \eqref{eqr:swan} the calculation
of \eqref{agree:unit} gives $j=d(y-b_\gamma)$, since $dy$ is
prime to $p$ and the denominator of $b_\gamma$ divides the
preceding ramification index.

In the comparison with $C_F(Y)$ replace $\pi(\tau)$ by $h-1$
copies of $C_F(U)$ and one copy of $C_F(T(\det\tau))$.
Indeed \eqref{cmp:prime} and Lemma~\ref{eqr:first} give the
required equality of simultaneous characters, including the
factor $(-1)^{h-1}$ in the determinant at a prime. Apply
Lemma~\ref{eqr:repeat} on both sides. The full factors agree by
$\mathrm{PP3}^{\ne}$ since $\dim Y<df$. Comparing with the
test of $T(\tau)$ against $Y$, also unequal, we get $z^{fhj}=1$.
Here the exponent is the Swan conductor since the classes are
disjoint and $n_F(\psi_F)=-1$. As $z^{fh}$ has order dividing
$d$, this finishes the proof.
\end{proof}

\begin{theorem}\label{eqr:common}
The identities in \textup{PP3} hold for $X,Y^\vee$ whenever
$X$ and $Y$ have the same wild orbit.
\end{theorem}
\begin{proof}
Use Proposition~\ref{eqr:prime}, writing $X=T(\tau_1)$ and
$Y=T(\tau_2)$. We may take the residue character of $\psi_F$
to be the absolute trace followed by a fixed character on
$\mathbf F_p$. Denote by $A$ the class attached to
$(\eta\otimes U^\vee|_{W_D})-\mathbf1$ in \S\ref{cmp:sec}, and
by $B$ the norm to $D$ of the normalizing element for the
last coefficient $\ell_F$ there. If $r=1$, take $A=B=1$
and remove the common character. Put $Z=\tau_1\otimes\tau_2^\vee$
and $a=\dim\tau_1$.

The arithmetic calculation of Proposition~\ref{cmp:arith}
gives the factor
\[
     (\det Y)(-1)^{(r-1)a}
             \varepsilon_D(s,Z,\psi_D(\,\cdot\,/A)).
\]
It uses the endomorphism sign and \eqref{cmp:var}, independently
of the value of $A$. On the split side Theorem~\ref{com:result}
and Proposition~\ref{cmp:zero} give the same expression with
$B$ in place of $A$. Indeed the two copies of the origin cancel.
The remaining inducing characters over $K$ are pulled back by
norm from the unramified extensions of $D$, as in the proof of
Theorem~\ref{cmp:theorem}. In the residue sums the power $d$
preserves the absolute trace, and on the unramified terms the
valuation of a norm from $K$ to $D$ is unchanged. Thus this
calculation includes the two shells in the dual case. At this
point we have used no identification of $A$ with $B$.

Take $\dim\tau_1=p$ and vary the character $\tau_2$ from
$\mathbf1$ to $\lambda\in\tx(D)$. The two comparisons are
unequal. Dividing at the center and applying the change of
additive character gives
\[
                       \lambda(A/B)^p=1.
\]
Unramified characters give equality of valuations, and
$|k_D^\times|$ is prime to $p$, whence $A=B$ modulo principal
units. The two expressions therefore agree in all multiplicities.
The Euler factors were treated in Proposition~\ref{eqr:matrix}.
The determinant law restores arbitrary additive characters.
\end{proof}

\subsection{Reduction to two full representations}

For the rest of the proof put
\begin{equation}\label{eqr:error}
 E_F(X,Y)=
 \frac{\varepsilon_F(s,C_F(X)\times C_F(Y)^\vee,\psi_F)}
      {\varepsilon_F(s,X\otimes Y^\vee,\psi_F)}.
\end{equation}
By \eqref{eqr:swan} and the determinant law this is independent
of $s$ and $\psi_F$. It is unchanged by separate unramified twists.
Duality gives $E_F(Y,X)=E_F(X,Y)^{-1}$.

\begin{proposition}\label{eqr:full}
For distinct wild orbits of full degrees $r,r'$, let $U,V$
be full parameters on these orbits. The value $E_F(U,V)$
depends only on the ordered orbits and belongs to $\mu_p$.
For $X,Y$ on the same respective orbits in multiplicities $h,j$,
\[
                       E_F(X,Y)=E_F(U,V)^{hj}.
\]
In particular the only comparisons left are between disjoint
full representations of the same degree.
\end{proposition}
\begin{proof}
If $r\ne r'$ all full comparisons are given. Otherwise vary $U$
through $T(\lambda)$, $\lambda\in\tx(D)$. Lemma~\ref{eqr:first}
and Corollary~\ref{labels:translation} show that the change on
the split side is evaluation of $\lambda^{-1}$ at the right
side of \eqref{eqr:firstnorm}. On the arithmetic side induction
in dimension zero and \eqref{cmp:var} give its left side with
the same convention. Thus $E_F(U,V)$ is unchanged. Duality
does the same for the second argument.

Apply Proposition~\ref{eqr:prime} and Lemma~\ref{eqr:repeat}
successively to the two entries, using multiplicativity. On
each side the exceptional full factor is the one with the
determinant twist by \eqref{cmp:prime} and Lemma~\ref{eqr:first}.
All $hj$ quotients therefore have the indicated common value.
Taking $h=p$, $j=1$ when $r=r'$ gives $E_F(U,V)^p=1$ by
$\mathrm{PP3}^{\ne}$. All multiplicities are powers of $p$.
\end{proof}

\section{Tame lifting from pairs of unequal degrees}\label{eqr:tame}

We compare the classes in
a cyclic tame extension of prime degree. The induction in the
comparison is on the ramification index of the parameter field.

\subsection{The two assignments in a tame step}

Let $P/F$ be cyclic tame of prime degree $b$. For a wild orbit
over $F$ of full degree $df$, take its $W_P$-orbits, the corresponding
classes over $P$ by Proposition~\ref{eqr:matrix}, and their common descent
$A$ to $F$. Write $A^\#$ for the class of the original orbit
given by Proposition~\ref{eqr:matrix} over $F$. As before we also use $A,A^\#$
for multiplications on the corresponding lines.

\begin{lemma}\label{eqr:isometry}
The map $\#$ is an isometry on the classes of $p$-power degree,
preserving the ramification index and residue degree. With a
single identification of the two row residue fields,
\[
        B_{F[A]}(P_C(A))=B_{F[A^\#]}(P_{C^\#}(A^\#))
\]
for every distinct column $C$ on the list, and the valuations
of the two polynomial arguments coincide.
\end{lemma}
\begin{proof}
In an unramified step there are $g=(b,f)$ components of degree
$df/g$, and in a ramified step $g=1$. This holds on wild
constituents by the stabilizer description, and on classes by
the factors of the tensor product of the parameter field with
$P$. Indeed its tame parameter field is unramified. Conversely
on either side take the Galois orbits upstairs of length a power
of $p$. Their unions on wild inertia and their descents on classes
give precisely the two ground lists, by the lifting theorem in
\S\ref{types:facts}. Equivariance and Proposition~\ref{eqr:matrix} thus give
a permutation preserving $d$ and $f$. It fixes the zero class.

Here we give an argument for the isometry requiring only the
minimum-distance assertion of \cite[\S5.5]{Ramification}.
Let $c=e(P/F)$ and take independent uniform lifts $A',C'$ of
$A,C$. For noncritical $t>\mathbb A_F(A,C)$ take a right
approximation of $A$ of degree $D_A(t)$ within $t$ of both
classes. If it has $h$ lifts, each has degree $D_A(t)/h$.
Every lift of either class is within $ct$ of one of these
centers. If the centers give $j\le h$ distinct balls, each
distribution on the balls is uniform by transitivity. The
common truncated degree in a ball divides the degree of its
center. Therefore
\[
  \mathbf E\,\frac{\mathbf1_{\mathbb A_P(A',C')\le ct}}
                         {D_{A'}(ct)}
                   \ge \frac1j\,\frac h{D_A(t)}
                   \ge \frac1{D_A(t)} .
\]
For smaller $t$ use the bound zero. Lemma~\ref{swan:int},
Proposition~\ref{eqr:matrix} and the scaling of the arithmetic Swan conductor
under tame restriction give
\[
 s_F(A^\#,C^\#)=c^{-1}\mathbf E\,s_P(A',C')\le s_F(A,C).
\]
The equality uses the decompositions of the two restricted
parameters, with independent averages even for a self-pair.

At fixed degree there are only finitely many classes with
$s_F(A,0)$ bounded. This quantity is the normalized level by
\eqref{swan:law} with first argument zero. On a line of the
given degree the possible lattice chains up to conjugacy and
the integer levels are thus bounded. The groups and simple
characters factor through choices in a fixed finite quotient,
since on a sufficiently deep common congruence subgroup the
defining linear character is trivial. Coincident characters
on the same chain intertwine. The inequality with $C=0$ now
makes every class periodic. Applying the inequality around
a common period gives equality on every pair.
Proposition~\ref{swan:metric} gives the isometry, since the
degrees of right approximations divide the given degree.

Choose one row component over $P$, corresponding to
$\eta|_{W_{DP}}$ over $DP$. Apply Lemma~\ref{eqr:first} there
with all components of the restricted column. By
Lemma~\ref{labels:include} the product of the arithmetic
elements is the image under inclusion of the ground element
over $D$. On the descended lines use the component polynomials for
the selected row and all the columns. We give the verification
when $P$ does not contain both unramified fields.

If $b\ne p$, every field in either approximation sequence
stays a field. A lifted residue basis in the unramified case,
or powers of a tame uniformizer in the ramified case, split
the extended norms. Indeed the residue degrees are powers
of $p$ and in the latter case the shifts $i/b$, $0\le i<b$,
are distinct modulo every parameter value group. Thus the
coefficientwise critical estimate and the fixed-subgroup
proof of Proposition~\ref{align:lift} apply unchanged. On
the fixed diagonal the strict cutoff is the original one on
every shifted copy, and the trace and both characters give
$b$-th powers. The invariant discrepancy character on the
common pro-$p$ group is trivial by lifting fixed cosets, as there.
Coprime relations stay coprime under extension.

If $b=p$, intersect the earlier terms with $P$. They are
either disjoint from $P$ or contain $P$. Until the first term
containing $P$, use the repeated residue basis and the unramified
restriction argument of Proposition~\ref{align:lift}. From that
term on use the coefficient adjustment preceding
Lemma~\ref{supply:joint}, averaging over the Teichm\"uller
units of $P$. The initial action and strict comparison are
unchanged by \eqref{align:transport}. The proof of
Corollary~\ref{vp:twointeriors} now applies to these components.
Indeed with the same preceding action a common factor would give
an intertwiner of the two ground initial corestrictions on
repeated spaces. With different actions one stops at the first
term where the embeddings of $P$ differ. A nonzero initial
intertwiner there would have to commute with two different
scalar actions of a residue generator of $P$. Thus in either
case one obtains the required coprime relations with the actual
component polynomials.

The column polynomials multiply
to $P_C$, and the norm on this row over $DP$ is scalar extension
of the norm over $D$. The chosen component and its orientation
identify $D$ in $F[A]$. In particular when $P\subset D$ the
component specifies the embedding of $P$ as well. When $P$ and
$D$ are disjoint the unramified field of degree $f$ over $F$
is recovered inside $DP$ with the same embedding. The
identification is independent of the column. Comparing with
\eqref{eqr:firstnorm} downstairs proves the assertion by
\eqref{labels:norm} and injectivity of inclusion on the tame
quotient.
\end{proof}

\subsection{Classes of ramification index one}

\begin{lemma}\label{eqr:scalar}
Let $D/F$ be unramified of $p$-power degree and $\xi$ a character
of $D^\times$ with full orbit on $1+\mathfrak p_D$. The class of
$C_F(\Ind_{D/F}\xi)$ is the descent of the class of $\xi$.
Consequently $\#$ fixes every class of ramification index one.
\end{lemma}
\begin{proof}
Compare the two assignments in the first assertion for all
such $D$ at once. They are bijections on the list of classes
of ramification index one and $p$-power residue degree, by
Proposition~\ref{eqr:matrix} and rank-one reciprocity. They preserve
distances relative to one another. Indeed, average over a
common unramified splitting field. The conductor identity of
Lemma~\ref{eqr:isometry} for independent lifts iterates up a
tower of unramified steps of degree $p$, since all fibers at
each step have equal cardinality over conjugate classes.
At the top use rank-one reciprocity. Now apply
Proposition~\ref{swan:metric} on this list, which contains the
right approximations by graded inclusion. The residue comparison
of Lemma~\ref{eqr:isometry} also holds for these two assignments.
For a pair on the list use \eqref{eqr:firstnorm} on the actual
line, and over the common splitting field use the rank-one
translation on one specified row against all conjugates of the
column. Inclusion of the twisting element and multiplication
of the linear polynomials give the comparison as before.

Suppose a class $A$ of least degree moves to $A'$. Every
proper predecessor is fixed. By Proposition~\ref{leading:fix}
the last leading relation agrees. Use the notation of
Proposition~\ref{supply:residue} with $d=1$. In particular
the column has residue degree $f_0r$, the moving rows $B,B_1$
have residue degree $f_0s$, where $s\mid r/p$, and their
change is at $z=y-x$ with $x=\mathbb A_F(A,A')$.
We verify the mixed equality used there without a test against
a second column.

Since the fields are unramified, $\nu(P_A(B))=rw$ is integral.
Balance the column by the scalar $\varpi_F^{-rw}$ in
\eqref{rigid:J}. Use finite-image inducing characters for the
rows, chosen to be trivial on $\varpi_F$. The change of
determinant at the balancing scalar is then trivial by transfer.
Over $F$ the two degrees are unequal, so the arithmetic ratio
gives the expression with column $A'$ by the central correction.
The rows are fixed by minimality.

For the other calculation induce the column from $D$, the
unramified field of degree $f_0r$, and take the conjugates
of each row character over its inducing field $D_s$ of degree
$f_0s$, pulled back by norm to $D$. This gives $f_0s$
rank-one pairs over $D$. The row characters are those of the
corresponding components of $B,B_1$. They are aligned by
Lemma~\ref{supply:joint}, and all contacts exceed $z$. On each
pair remove the power of $\varpi_F$ in its translation. The
exponent agrees for the two rows, and the scalar again
contributes one. Norm the remaining row arguments back to
$D_s$, transporting each to the same row embedding. The
embeddings of $D_s$ followed by their extensions to $D$ run
once through $\Gal(D/F)$, so their product before removal
of the prime powers is $P_A(B)$, and similarly for $B_1$.
On the fixed column the product is $P_{B_1}(A)/P_B(A)$.
The sum of the monic exponents is the trace over $D_s/F$
of the row change multiplied by $[D:F]$. Thus dimension-zero
induction and the rank-one equation give \eqref{rigid:J}
with column $A$.

The two corrected expressions agree. The common scalar
cancels between the columns, so Proposition~\ref{mixed:prop}
gives
\[
 \psi_F\left(\ell_A\left((P_{A'}-P_A)(A)
                       \frac{(P_{B_1}-P_B)(A)}{P_B(A)}\right)\right)=1 .
\]
The interpolation in the proof of
Proposition~\ref{supply:residue} applies verbatim. Its
numerator has degree less than $r$ and vanishes on the
subfield of degree $r/p$ over $k_0$, including zero. The
nonzero leading difference at $A$ contradicts this vanishing.

This proves the first assertion on every field. On a component
over $DP$ the restricted inducing character is
$\xi\circ\Nr_{DP/D}$. This is also the lift of its rank-one
class on principal units. Transitivity of lifting gives the
second assertion.
\end{proof}

\subsection{Variation on one row component}

Write $d_A,f_A$ for the ramification index and residue degree
of a row field, and similarly for a column.

\begin{lemma}\label{eqr:balance}
Use the two assignments of Lemma~\ref{eqr:isometry}. Let the
rows be aligned at a depth strictly below their critical depths
and their contacts with all columns, on both sides. Assume
$f_C\mid f_A$ and $d_A f_A>d_C f_C$ for each column. If $b=p$
assume also
\begin{equation}\label{eqr:ranks}
       p\mid f_A,\qquad d_A f_A/p>d_C f_C/(p,f_C).
\end{equation}
Then $\#$ preserves \eqref{rigid:J} for all balancing weights.
On either side the same expression can be calculated over the
unramified field of degree $f_A$ with a chosen row component
and all column components.
\end{lemma}
\begin{proof}
Choose finite-image parameters. For $b\ne p$ the arithmetic
variation over $P$ gives the $b$-th power of the ground
variation modulo roots of unity of order prime to $p$.
Indeed induction of the restriction gives all the twists by
characters of $\Gal(P/F)$. On disjoint pairs the extra factors
have order dividing $b$ by Lemma~\ref{labels:include}.
The permutation factors cancel and the ground scalar in the
central correction has norm its $b$-th power. For the descended
lines the ground polynomials remain unchanged over $P$ with
the strict alignment proved in Lemma~\ref{eqr:isometry}.
Keep the same balancing scalar, including its unit factor in
$P$. Ground principal units give $b$-th powers by restriction
to the diagonal copies, and so does the monic term by trace.
Unequal comparison on both fields now identifies the two
$b$-th powers of \eqref{rigid:J}. Its values have $p$-power
order, giving the assertion.

Suppose $b=p$. On the descended side choose one component of
each of the two rows over $P$, with the embeddings agreeing
on grades. This gives aligned rows by the proof of
Lemma~\ref{supply:joint}, applied to the subgroup of residue
units of $P$. The corresponding arithmetic components induce
to the two ground parameters. Indeed the Galois orbit of each
has length $p$, and the upstairs classes are precisely those
used to define the descent. Against the whole restricted column
use dimension-zero induction. On the ground scalar the change
of inducing determinant restricts to the change of determinant
downstairs. By \eqref{eqr:ranks} the component comparisons
over $P$ use unequal degrees.

Let $R_i$ be the polynomial of the chosen component
of $A_i$ and $K_C=F[C]$. On the chosen row the product of all
component polynomials of $C$ is $P_C$, and the row field is
unchanged. For the reverse arguments one has
\[
 \Nr_{K_C\otimes_F P/K_C}
       \left(\frac{R_1(C\otimes1)}{R_0(C\otimes1)}\right)
                  =\frac{P_{A_1}(C)}{P_{A_0}(C)} .
\]
This follows by taking the product over the second structure
map. If $C$ stays a field the character on principal units
is the norm pullback by the determinant on the repeated line.
If it splits the product uses all embeddings, each once. The
quotient is principal on every component since lift contacts
are at least the ground contacts. The monic term agrees by
trace of the subleading coefficient, since the sum of the
column degrees over $P$ is the ground column degree. This
gives the descended expression. Over $F$ unequal comparison
gives the actual expression, proving equality.

Finally apply the same polynomial and character calculation
over the whole unramified field of degree $f_A$, on either
list separately. For a split column first take each component
and then the norm from the extended component field. This is
again the displayed tensor norm. Lemma~\ref{supply:joint}
gives the row alignment and Corollary~\ref{vp:twointeriors}
the component contacts. After balancing, the resulting value
is independent of the aligned realizations by
Corollary~\ref{vp:balanced} with its scalar variant. In
particular one can change to powers coordinates afresh
on the chosen totally ramified row. This last calculation
concerns only split types.
\end{proof}

\subsection{Constancy of the first displacement}

We adapt the argument of \S\ref{sec:rigid} to allow further
increases of the residue degree. These supply rows of unequal
degrees. Fix $d>1$ and suppose that all classes of ramification
index strictly less than $d$ have been fixed by $\#$.
Use the notation of \S\ref{rigid:digits} at the last increase
of the ramification index, from $e_0$ to $d=e_0L$. Thus
\[
 E=F[\gamma],\quad Z=P_\gamma,\quad t=dy,\quad
 T=d(b_\gamma-y),\quad k_0=k_E,\quad k=k_0(a),\quad f_0=[k:k_F].
\]
In particular $L>1$, $p\nmid tT$ and the relation at this
increase is $v^r m_a(Z^L/v)$, with the residue generator $a$
specified. We allow all continuations of this relation with
ramification index $d$ and residue degree a power of $p$.

\begin{lemma}\label{eqr:constant}
The family just specified is preserved, with the prescribed
embedding of $k$. If a member moves, there is a first digit
at which some member moves on the totally ramified components.
The displacement at this digit is constant on the whole family
in common graded coordinates. In particular it is nonzero
already on the lines of residue degree $f_0$.
\end{lemma}
\begin{proof}
First take a continuation of degree $df_0$ with no later
residue increase. It exists by Proposition~\ref{align:companion}
and strict continuation. All its proper predecessors have
smaller ramification index. Proposition~\ref{leading:fix} and
Lemma~\ref{eqr:isometry} fix its relation and the embedding
of $k$. Every later continuation has distance less than $y$
from that class. The same is true of the images. Testing again
against the successive predecessors in \eqref{leading:generator}
fixes the embedding of $k$ on every continuation.

We specify the coordinates used for the rest of the proof.
Pass on the split side to unramified fields of $p$-power
degree containing the residue fields in question. Choose a
component over the specified embedding at each occurrence.
The last ramification increase on this component is at $y$.
Indeed the relative value group still increases by $L$, and
subsequent residue extensions split into components. This
also follows by the critical test in the proof of
Proposition~\ref{vp:interior}. On the totally ramified line
use the digits of \S\ref{rigid:digits}, in units of $1/d$.
For each preceding list of digits choose a center defined
over its residue field and make the choices equivariantly.
Such choices exist successively by the one-block construction
of Proposition~\ref{align:companion} and Lemma~\ref{align:equal}.
They extend to larger unramified fields by
Proposition~\ref{align:lift}. At digit $i$, $0<i<t$, the
difference is the initial value of the new polynomial minus
the old at excess $i$. Fix a homogeneous basis for each
such line over $k$.

By Proposition~\ref{leading:local}(iii) two different values
give contact index $t-i$, equal values give the next ball,
and every value occurs. The stabilizer of a list is therefore
the group fixing its successive values. Indeed one first
fixes the preceding list and works over its field of definition,
where the chosen center is fixed. The graded coordinate is
then equivariant and separates the new balls. Descent of the
completed list gives the ground class. Its residue field is
generated over $k$ by the coordinates, since the conjugate
components are indexed precisely by its embeddings.
For the image use the component paired by
Lemma~\ref{eqr:isometry}. This convention commutes with
conjugation. More explicitly, the identification in
Lemma~\ref{eqr:first} is specified by all residue character
increments on a full type. Transport of that type transports
the increments, and changing the inducing constituent
conjugates the identification. Thus it pairs the embeddings
of the unramified subfields also when the lines are presented
in different powers coordinates.

Let $h$ be the first digit moved somewhere and put $j=t-h$.
For a fixed list through $h-1$ compare two continuations
over the field of this list with distinct values at $h$.
On the chosen row exactly one component of the column has
the specified list through $h-1$. The other factors separate
earlier and retain their initial values. The normalized $d$-th
power in Lemma~\ref{eqr:isometry} therefore gives equality
of the two differences at $h$, by \eqref{leading:diff}. The
valuation comparison excludes a collision of the two image
values. Compare any larger continuation as row against one
of these two columns with a different value at $h$. Again
just one factor agrees up to $h-1$. Thus the displacement
$\Delta$ depends at most on the list through $h-1$.

Suppose it depends at most on the digits through $s$, with
$1\le s<h$. Fix those through $s-1$, with residue field $k_b$.
Take a column $C$ with next value $c_1$ and no subsequent
residue increase. The conjugates $c_i$ of $c_1$ over $k_b$
occur once each among the components agreeing through $s-1$.
Take a row $A$ with next value $x$ generating an arbitrarily
large extension of $k_b$ of $p$-power degree and with no later
residue increase. Choose $f_A>p f_C$. The last proper change
on this row over $F$ has index $a_1=t-s$. Indeed the
preceding list has a continuation of smaller degree over $k_b$
in the closed ball at that index. At every smaller radius the
$f_A$ conjugate row components over the unramified field of
degree $f_A$ lie in different balls. A ground class in that
radius must have a lift in each ball by the minimum-distance
formula. Every such lift has degree at least $d$, since the
critical index on the totally ramified line is still $t$.
This proves the assertion by minimality of the truncated degree.
Put
\begin{align*}
 W_C(A)&=P_C(A)^T Z(A)^{-b_C}, & b_C&=d\nu_F(P_C(A)),\\
 H_C(x)&=\sum_i(c_i-x)^{-1}=-\frac{M_C'(x)}{M_C(x)},
 & M_C(X)&=\prod_i(X-c_i).
\end{align*}
The exponents give a unit. Lemma~\ref{eqr:balance} applies
to $C$ and $\gamma$ for all row changes strictly below $a_1$,
in index units. Their critical and contact bounds on the
image side are the same by the agreement through digit $s$
and the isometry.

On the totally ramified component, varying digit $s+i'$ of
the row by $\xi$, $0<i'<a_1$, changes relative grade $i'$ of
the unit by $-T\xi H_C(x)$ in the corresponding homogeneous
coordinates. For the matching factors subtract the row
polynomial before evaluating. The difference starts at
excess $s$ and the error in multiplication gains $s+i'$
by the precision rule of \S\ref{rigid:digits}. For any
earlier contact $a'>a_1$ the relative gain is at least
$a'-(a_1-i')>i'$. In fact on passing from the critical
cut to $a'$ the loss on a reduced representative is at most
the change of the weight of the last coefficient functional.
On each interval this follows from \eqref{align:powers} by
taking the largest block number, and the bounds add. At the
separating cut the denominator has this last coefficient
weight minus $a'$, as in the proof of
Lemma~\ref{rigid:middleinput}. This also deals with the
factors of $Z$. Since $M_C$ is separable and $x$ has degree
greater than $\deg M_C$, $H_C(x)\ne0$. We can therefore
make $\langle W_C(A)\rangle$ trivial successively through
any grade below $a_1$, without changing the displacement
of the row.

Write $l=h-s=a_1-j$. Let $\Delta_A$ be the displacement
on this row and $\Delta_i$ the displacement on the column
component with value $c_i$. We claim that
\begin{equation}\label{eqr:poles}
                    \sum_i\frac{\Delta_i-\Delta_A}{c_i-x}=0 .
\end{equation}
All comparisons below use the last assertion of
Lemma~\ref{eqr:balance}. In particular the column characters
on the totally ramified lines are pulled back by norm.
On a single grade this is the trace, so their top characters
are given by the same last coefficient pairing as on the
row over the larger field. Only the product of the component
variations is being compared.

If $2l<a_1$, make the unit trivial through grade $l$ and
change the row character at fixed multiplication by any
character through $l$. This is possible by
Lemma~\ref{rigid:weak}(i). The edited line descends with
the same residue field, since digit $s$ is unchanged.
The image edit has the same top character. Indeed between
the two rows only one component agrees through $s$,
and the residue and valuation comparison of
Lemma~\ref{eqr:isometry} gives the same leading difference,
as in the proof for digit $h$. A smaller edit has trivial
top character on both sides. By the strict calculation in
Lemma~\ref{rigid:weak}(iv) the two evaluations on the
respective units agree. The first possible relative change
of the unit is at grade $l$, and there it is $T$ times
the left side of \eqref{eqr:poles} by the polynomial
subtraction above. The top characters separate this grade.

If $2j<a_1$, present the motions by characters through $j$
at fixed multiplications on the totally ramified lines.
Make the unit trivial below $j$ and vary row digit $s+j$
by $\xi$. The change has index $a_1-j<a_1$. The two row
motions have identical top character because their
displacements agree, so their quotient is trivial on
the new principal unit. In the reverse readings the
relative change on each matching component is again
$-\xi/(c_i-x)$ in grade $j$, before raising to $T$,
since reversing the difference reverses both signs.
All earlier factors have zero change in this grade.
Thus the strict calculation gives the product of the
quotients of column and row top characters at
$-T\xi/(c_i-x)$ equal to one. By the perfect pairing of
Lemma~\ref{rigid:weak}(i) this gives \eqref{eqr:poles}.

Finally suppose $2j=a_1$. Again make the unit trivial below
$j$. Since $2j<t$, change the row at fixed multiplication by
a character $\kappa$ through $j$ on the totally ramified
line. The difference of the two row motions below $j$
drops out by the strict calculation. As in the boundary
case of Lemma~\ref{rigid:constant}, the field translations
cancel. For each matching component the quotient of the
weak sums gives $\kappa(v_i)^T$ by \eqref{rigid:finite},
where $v_i$ represents the ratio of the two top characters
under the polar form. By Lemma~\ref{rigid:weak}(ii) this form
is induced by $-\operatorname{tr}((A-C_i)uu')$, whereas
the ratio is induced by the difference of the last-column
changes. Thus $v_i$ is $(\Delta_A-\Delta_i)/(x-c_i)$
up to the same nonzero homogeneous factor for every $i$.
Indeed the same last coefficient functional pairs the
leading difference with $uu'$ and the displacement with
$u$. Varying $\kappa$ proves \eqref{eqr:poles} also in
this case, including residue characteristic two.

For a column value in $k_b$, \eqref{eqr:poles} yields
$\Delta_A=\Delta_0$, the displacement for that value.
Use the same $x$ with an arbitrary $C$, readjusting later
digits independently. The numerator of
$\sum_i(\Delta_i-\Delta_0)/(c_i-X)$ has degree less than
$\deg M_C$ and vanishes at arbitrarily many distinct $x$.
Evaluation after clearing denominators at each $c_i$ gives
$\Delta_i=\Delta_0$. This removes dependence on digit $s$.
Descending to $s=1$ gives the asserted constancy.
\end{proof}

\begin{theorem}\label{eqr:orientation}
Under \textup{PP1}, \textup{PP2} and $\mathrm{PP3}^{\ne}$, the class attached
to each wild orbit of $p$-power degree commutes with tame
lifting. More precisely, over a finite tame Galois extension
the classes of the restricted wild orbits are exactly the
lifts of the original class.
\end{theorem}
\begin{proof}
It suffices to prove that $\#$ is the identity. We induct on
the ramification index $d$, starting with Lemma~\ref{eqr:scalar}.
At a fixed $d>1$ use the notation preceding
Lemma~\ref{eqr:constant}.

First consider all relations with $f_0>1$. If one moves,
that lemma gives a nonzero constant first displacement
already on the continuations of degree $df_0$. In the
ground polynomial coordinate it is again constant. Indeed
in the product of the conjugate polynomials evaluated at
the old root only the change in the vanishing factor
contributes at the first grade. The other factors have
nonzero initial terms determined by the earlier separations
and their changes have positive relative index. Thus the
two coordinates of the displacement differ by multiplication
by a fixed nonzero homogeneous element.

On the family of degree $df_0$ use the unit $U$ of
\eqref{rigid:H}. All nonconstant columns defining $U$ have
ramification index less than $d$ and residue degree dividing
$f_0$. They are fixed by induction. The ranks are unequal,
and \eqref{eqr:ranks} holds. Indeed if $f_C>1$ both degrees
are divided by $p$, and otherwise $d_C<d\le df_0/p$.
Consequently the variation for $U$ is invariant by
Lemma~\ref{eqr:balance}.

We recall which parts of the rigidity argument are needed.
Once constancy is known, only the variation for $U$ is used
in the proof of Proposition~\ref{rigid:away}. For $h=t-j$
with $2j>t$ make $U$ trivial through $h$ and change the
character through $h$. The same top change on the image
forces its unit to be trivial also at $h$, contradicting
\eqref{rigid:derivative}. For $2j<t$ present the motion
by a character through $j$. Its top character is constant
and its value on $U$ is constant by the strict variation.
Make $U$ trivial below $j$ and vary its $j$-th grade freely
by Lemma~\ref{rigid:unit}. This makes the top character
trivial. If $2j=t$, then $p$ is odd. The proof of
Theorem~\ref{rigid:theorem} after constancy again uses only
the variation for $U$. The polar form of
\eqref{rigid:quadratic} is perfect, so no nonzero translation
preserves all ratios. This proves the assertion for every
$f_0>1$ at the present ramification index, including all
subsequent increases in residue degree.

Suppose now $f_0=1$. A first displacement occurs already
on a totally wild line $A$ by Lemma~\ref{eqr:constant}.
Here $E$ is totally ramified of degree $e_0$, and the
relation is $Z^L-v\alpha$ with $\alpha\in k_F^\times$.
For $A'=A^\#$ the aligned difference $D_A=P_{A'}-P_A$
has index $LT+t-j$ with $0<j<t$. Its evaluation at $A$
has nonzero initial value by the powers norm.

Take $m=p^2$, choose $\beta$ of degree $m$ over $k_F$ and
let $m_\beta$ be its minimal polynomial. Choose a row $B$
at the same proper change with relation
\[
                         v^m m_\beta(Z^L/v).
\]
This is a graded field relation of degree $Lm$. The value
has order $L$ modulo the preceding group and its $L$-th
power divided by $v$ generates the indicated residue extension.
Lift the coefficients over $E$ by polynomials of degree
less than $e_0$. Proposition~\ref{align:companion} and
strict continuation give the line of degree $md$ and
critical depth $y$. Choose $0\le i<L$ with $iT\equiv j\bmod L$
and change the polynomial by
\[
              D_B=gZ^i,\qquad \deg g<e_0,\qquad
                 d\nu_F(g(\gamma))=mLT+j-iT .
\]
This last index is divisible by $L$. We may prescribe the
leading value arbitrarily on that line and allow the zero
change separately. The excess is $j$, so
Lemma~\ref{align:equal} supplies a continuation $B'$ at
index $t-j$. Both $B,B'$ are fixed by the case just proved,
as their residue degree at the ramification increase is $m$.

Use the two columns $A,\gamma$ with weights $1,-L$. The
unit is $P_A(B)/Z(B)^L$ since the relations are coprime.
Both contacts are at $y$ and the weighted dimension is zero.
The ranks $md$ against $d,e_0$ remain unequal on taking one
component over $P$, since even for $b=p$ the row degree is
$pd>d$. Lemma~\ref{eqr:balance} gives invariance. Cancel the
common column $\gamma$ and use Proposition~\ref{mixed:prop}
at the complementary depths $j/d,(t-j)/d$. We obtain
\[
       \psi_F\left(\ell_A\left(D_A(A)
                         \frac{g(A)Z(A)^i}{P_B(A)}\right)\right)=1
                         \qquad\text{for every }g .
\]
At $A$ the initial denominator is $v^m m_\beta(\alpha)\ne0$
of index $mLT$. The quotient runs through the entire grade
of index $j$ on the smaller line. Multiplication by the
initial value of $D_A(A)$ therefore gives the entire grade
$LT+t$ detected by $\psi_F\ell_A$, a contradiction. This
closes the induction.

Finally a finite tame Galois extension is a tower of cyclic
steps of prime degree, by taking first its unramified part
and then its cyclic inertia part. The wild degrees and the
orbit lengths in every restriction remain powers of $p$.
Transitivity of lifting proves the theorem.
\end{proof}

\subsection{Tame extensions of degree prime to \texorpdfstring{$p$}{p}}

\begin{proposition}\label{eqr:power}
Let $X,Y$ be disjoint full parameters of $p$-power degrees.
For a finite tame extension $B/F$ of degree $l$ prime to $p$,
write $X_B=X|_{W_B}$ and similarly for $Y$. These restrictions
are full and irreducible, and
\begin{equation}\label{eqr:powerlaw}
                  E_B(X_B,Y_B)=E_F(X,Y)^l .
\end{equation}
\end{proposition}
\begin{proof}
The stabilizer field of a wild constituent of $X$ is unramified
of $p$-power degree, hence linearly disjoint from $B$. Thus the
orbit stays transitive, giving the assertion about $X_B$.
The same applies to $Y$. On the split side the tensor product
of the parameter field with $B$ is a field, by the value and
residue degrees. Its class is that of the supplied image over
$B$ by Theorem~\ref{eqr:orientation}. Indeed over a tame Galois
closure of $B/F$ the two assertions of that theorem for the
ground fields $F$ and $B$ give the same set of lifts, and one
can descend any one of them to $B$.

Take finite-image parameters and use a character of conductor
one with its trace pullbacks. First let $B=F_v[w]$ with
$F_v/F$ unramified of degree $v$, $w^b=\varpi_F$, $l=vb$.
We apply the two sign calculations of \S\ref{dis:sec} to the
actual supplied representations on the two fields. We detail
the hypotheses for this application, since no comparison of
equal-degree phases is yet available over $B$.

For either ground field line $K=F[\beta]$, on $K\otimes_F B$
the valuation is split on a residue basis of $F_v$ at each
weight $j/b$, $0\le j<b$. The shifts are distinct modulo
the value group of $K$ and the residue basis remains independent
over $k_K$. Thus \eqref{dis:isometry} has just one factor.
As in the occurrence calculation of Lemma~\ref{dis:occurrence},
restriction of the transferred character to the $B$-linear
group gives its interior character, by
\cite[(2.3.1)--(2.3.2)]{Effective}. At the initial cut the
groups are the full $H^1,J^1$. The class identification just
proved and conjugacy on the field-ideal chain give this
precise character in $C_B(X_B)$ or $C_B(Y_B)$. On ground
scalars its center is the $l$-th power of the original center
by \textup{PP2}.

Write $m=\dim X$, $s=\dim Y$, $A=\Sw_F(X\otimes Y^\vee)$.
By Proposition~\ref{eqr:matrix} the two shifted conductors
are $A$ and $bA$. This supplies the norm calculation at
the end of the proof of Lemma~\ref{dis:polar} directly.
In particular the resultant valuation upstairs is $-bA$
and the two rectangles exhaust the support there. The
initial character spaces and upper lines are those of
Lemma~\ref{dis:line}. Hence Proposition~\ref{dis:slots}
and Lemma~\ref{dis:gauss} apply to these given models.
They require the marked coefficient at a point of its
support, which need not be the identity.

Let $t_1,t_2$ be the two translations of
Lemma~\ref{dis:support}. With $\doteq$ as in \S\ref{dis:sec},
Proposition~\ref{dis:weight} gives the split quotient
$\varepsilon^{ms+A}\delta_1(t_1)^{-1}\delta_2(t_2)$.
Here $\varepsilon=1$ for odd $p$ and
$\varepsilon=(q_F/b)$ at two. In particular both the
coefficient correction and the determinant correction of
\eqref{dis:D} are included. Proposition~\ref{dis:arith}
gives the same sign $\varepsilon^{ms+A}$ on the arithmetic
side. Division gives
\[
 \frac{E_B(X_B,Y_B)}{E_F(X,Y)^l}
                    \doteq\delta_1(t_1)^{-1}\delta_2(t_2).
\]

We show that the field characters on the right are trivial
in every presentation, by induction on the full degree.
By Proposition~\ref{dis:weight} each is unramified of order
dividing the ramification index $d$ of its field. If $d>1$,
keep the first realization fixed and take the smaller test
used at the end of Lemma~\ref{eqr:first}, aligning it in the
second position. The two comparisons with this test are of
unequal degrees over $F$ and $B$, and the second character
is trivial by induction. The first translation has valuation
prime to $p$ in the first field. Thus the first character
is trivial also. Here the character defined by \eqref{dis:D}
depends on just its own presentation, and one initial cut
can be used for the given pair and the finite list of
successive smaller tests by Proposition~\ref{dis:slots}.
This proves \eqref{eqr:powerlaw} in the stated case since
the quotient belongs to $\mu_p$ by Proposition~\ref{eqr:full}.

For arbitrary $B$ write $F_v$ for its maximal unramified
subextension and $b=[B:F_v]$. A uniformizer of $B$ has
$b$-th power $u\varpi_F$ after removing a principal unit,
where $u$ is a residue lift in $F_v$. The unit $u$ has a $b$-th root
in $F_{vb}$, since $k_{F_v}^\times$ embeds in the $b$-th
powers of $k_{F_{vb}}^\times$ on the subgroup of orders
supported on primes dividing $b$, and taking $b$-th powers
is invertible on the complementary subgroup. Indeed, for
each prime dividing both $b$ and $q_F^v-1$, successive
raising to that prime shows that $q_F^{vb}-1$ has valuation
at least the sum of its valuations in $b$ and $q_F^v-1$.
Apply the result to $BF_{vb}/F$ and the unramified extension
$BF_{vb}/B$ of degree $b$. Cancel $b$ on $\mu_p$.
\end{proof}

\section{The comparison in degree two}\label{eqr:two}

For $p=2$ the unequal tests against characters give a direct
calculation in the first nontrivial degree. We use the convention
without a dual on the second argument throughout this section.
Take $\psi$ trivial on $\mathcal O_F$ and nontrivial on
$\mathfrak p_F^{-1}$. For a finite \'etale algebra $B/F$ write
$N_B,\operatorname{Tr}_B$ for norm and trace to $F$, $\psi_B$
for the trace character, $dx_B$ for its self-dual measure and
$d^\times x_B=dx_B/|N_Bx|$. Factors and induction constants for
products are products over the fields. We suppress $F$ on ground
factors and write $\lambda_B=\lambda_{B/F}(\psi)$.

\begin{lemma}\label{eqr:mellin}
Let $\pi,\tau$ be unitary supercuspidals of $\GL_2(F)$ and
$\omega=\omega_\pi\omega_\tau$. Assume that both twists by characters of
sufficiently large conductor $j$ have conductor $2j$. With dual measure for $d^\times t_F$,
on the strip $0<\Re s<1/2$ one has
\[
 \omega_\tau(-1)\frac{\gamma(2s,\omega,\psi)}
                         {\gamma(s,\pi\times\tau,\psi)}
  =\int_{\widehat{F^\times}}
     \frac{d\rho}{\gamma(s/2,\pi\times\rho^{-1},\psi)
                     \gamma(s/2,\tau\times\rho,\psi^{-1})}.
\]
Here the dual consists of unitary characters.
\end{lemma}
\begin{proof}
Put $v=1-q_F^{-1}$, $a(h)=\operatorname{diag}(h,1)$,
$u(x)=1+xE_{21}$. Take Whittaker functions $W,V$ with characters
$\psi,\psi^{-1}$ so that
$\widetilde W(a(h))=\widetilde V(a(h))=\mathbf1_{\mathcal O_F^\times}(h)$.
Indeed the compact restriction is obtained by upper translations,
which multiply a nonzero restriction by additive characters, and
diagonal translations. Fourier inversion on a compact open ball
first gives its characteristic function wherever the restriction
is constant and nonzero. Translates and finite sums then give the
indicated restrictions. The tilde operation is involutive.

Use \cite[Th.~(2.7)(iii), (1)]{JPSS} with
$\Phi_L(y)=\psi(-y_2)\mathbf1_{(\mathfrak p_F^{-L})^2}(y)$.
Modulo the upper unipotent write $g=t a(h)u(x)$ off the line
$g_{22}=0$. The quotient measure is
$|h|^{-1}d^\times h\,dx\,d^\times t$, by eliminating $g_{12}$
in $|\det g|^{-2}dg$. The Fourier transform is the probability
density on $(0,1)+(\mathfrak p_F^L)^2$. Near this row the Jacobian
from $(x,t)$ to $(tx,t)$ is a unit, and right invariance gives
the transformed integral $v$ for large $L$. In the direct integral
the center contributes
\[
 \int_{|t|\max(1,|x|)\le q_F^L}
             \omega(t)\psi(-t)|t|^{2s}d^\times t
           \longrightarrow \gamma(2s,\omega,\psi)^{-1}.
\]
This is the rank-one equation. The integrals are bounded uniformly
by convergence at zero and cancellation on large shells. The
remaining integral is absolutely convergent. Indeed the supports
modulo the center and upper unipotent are compact by cuspidality.
Normalize the last row to have maximum norm one. On the chart
with first entry one, in coordinate $z$ for its second entry,
rescaling to second entry one introduces the factor $|z|^{-2\Re s}$
from the determinant. This is integrable. We obtain the left
side of the lemma as the limit of
\[
 \frac1v\int_{\mathfrak p_F^{-R}}\int_{F^\times}
 W(a(h)u(x))V(a(h)u(x))|h|^{s-1}\,d^\times h\,dx .
\]

Apply multiplicative Fourier inversion in $h$ to the two compact
restrictions with exponent $(s-1)/2$ each. In both transforms use
\cite[Th.~(2.7)(iii), (2)]{JPSS} at $s/2$. The two signs
$\rho(-1)$ cancel. On the transformed unit restrictions the
right translations become upper translations with opposite
characters $\psi(hx)$ and $\psi(-h'x)$. Thus the multiplier of
the integrand on the right of the lemma is
\[
 \frac{q_F^R}{v}\int_{(\mathcal O_F^\times)^2}
     \mathbf1_{h-h'\in\mathfrak p_F^R}\rho(h/h')\,
                              d^\times h\,d^\times h'
     =\mathbf1_{\rho|_{1+\mathfrak p_F^R}=1}
       \qquad(R\ge1).
\]
The integrations at fixed $R$ use compact families of locally
constant restrictions. The contribution of conductor $j$ for
large $j$ is $O(q_F^{j-2j(1-\Re s)})$, since the dual measure at
that conductor is $O(q_F^j)$. Here the exponent $2j$ for our
supplied representations follows from the character tests by
twisting above the last break. This proves the formula in the
case used below.
\end{proof}

\begin{proposition}\label{eqr:quadratic}
The comparison holds for two irreducible quadratic inductions
$X=\Ind_{L/F}\theta$, $Y=\Ind_{K/F}\eta$ in the supplied degrees.
The fields $L$ and $K$ may coincide.
\end{proposition}
\begin{proof}
By unramified twists take unitary data and put
$\pi=C_F(X)$, $\tau=C_F(Y)$. Let $C=L\otimes_F K$ and let $M$
be fixed by the product of the two quadratic involutions.
For a quadratic algebra $B$ let $\omega_B$ denote its quadratic
character, trivial for the split algebra. Put
\[
 \xi=(\theta\circ\Nr_{C/L})(\eta\circ\Nr_{C/K}),\qquad
 \kappa=\theta|_{F^\times}\eta|_{F^\times},\qquad
 \omega=\kappa\omega_M .
\]
We have $\omega=\omega_\pi\omega_\tau$ since
$\omega_M=\omega_L\omega_K$. The permutation representation on
pairs of embeddings is $1+\omega_L+\omega_K+\omega_M$, with
multiplicities. Thus $\lambda_C=\lambda_L\lambda_K\lambda_M$.
By Mackey and Lemma~\ref{ar:ind},
\begin{equation}\label{eqr:quadind}
     \gamma(s,X\otimes Y,\psi)=\lambda_C\gamma_C(s,\xi,\psi_C).
\end{equation}

Write $\mathcal H$ for the pairs $(x,y)\in L^\times\times K^\times$
with $N_Lx=N_Ky=a$, with quotient measure from
$d^\times x_L\,d^\times y_K$ and $d^\times(N_Lx/N_Ky)$ on
the open image. Define, by summing shells of $a$,
\[
 J(s)=\int_{\mathcal H}\theta(x)\eta(y)|a|^s
              \psi(\operatorname{Tr}_L x+\operatorname{Tr}_K y)
                  \,d\mathcal H .
\]
In Lemma~\ref{eqr:mellin} use $\mathrm{PP3}^{\ne}$ against
characters and apply induction. In each quadratic field use
Tate's equation
\[
 \gamma_B(z,\nu,\psi_B)^{-1}=\int_{B^\times}
                 \nu(x)|N_Bx|^z\psi_B(-x)\,d^\times x_B .
\]
The two multiplicative characters
$\theta(\rho^{-1}\circ N_L)$ and $\eta(\rho\circ N_K)$ are
ramified. An unramified character would be invariant under
the involution, contrary to irreducibility. Thus only one
valuation shell per character gives a nonzero integral, by unit
orthogonality. The preceding absolute estimate therefore also
justifies summing the products of integrated shells. Integration
over the unramified twists equates the norm valuations. On each
pair of shells the pushforward under the norm ratio has locally
constant density on the units, extended by zero off the image.
Fourier inversion at one gives precisely the quotient measure
above. Changing $x$ to $-x$ preserves its norm. We conclude that
\begin{equation}\label{eqr:quadJ}
 \omega_\tau(-1)\frac{\gamma(2s,\omega,\psi)}
                       {\gamma(s,\pi\times\tau,\psi)}
       =\frac{\theta(-1)}{\lambda_L\lambda_{K/F}(\psi^{-1})}J(s).
\end{equation}

It remains to compare two integrals on the affine plane
$V=\{v\in C:\operatorname{Tr}_{C/M}v=1\}$, with $dv=dx_C/dx_M$.
Every point is a unit, since in the product case $C=L\times L$,
$M=F\times F$ and both traces are one. The integral
\[
                I(s)=\int_V \xi(v)|N_Cv|^{s-1}\,dv
\]
converges absolutely on the indicated strip. At infinity the
norm in the field case is comparable with the fourth power of
a vector space norm in dimension two. In the product case use
the square on each affine line.

Off sets of measure zero the substitutions and densities are
\[
\begin{array}{ll}
 z=w v,\quad w=\operatorname{Tr}_{C/M}z\in M^\times,
      &d^\times z_C=d^\times w_M\,dv/|N_C v|,\\
 (x,y)=(r\Nr_{C/L}v,r\Nr_{C/K}v),\quad r\in F^\times,
      &d\mathcal H=d^\times r_F\,dv/|N_C v| .
\end{array}
\]
For the first, multiplication by $w$ on the trace kernel has
determinant $N_Mw$. For the second the inverse is
$r=\operatorname{Tr}_L x+\operatorname{Tr}_K y$, $v=(x+y)/r$,
since $\Nr_{C/L}(x+y)=rx$ and similarly over $K$.
Over splitting coordinates write $v=(b,c,1-c,1-b)$ in row
order. Then $x=(rbc,r(1-c)(1-b))$, $y=(rb(1-c),rc(1-b))$.
The quotient logarithmic form
$d\log x_1\wedge d\log x_2\wedge d\log y_1$ becomes, up to sign,
\[
            \frac{d\log r\wedge db\wedge dc}{bc(1-b)(1-c)} .
\]
The trace quotient form is $db\wedge dc$ up to sign. In a ground
basis the trace pairing has matrix $P^{\mathrm t} P$ for the
embedding matrix $P$, so the splitting determinant gives exactly
the self-dual density. This calculation uses no division by two.

Since $a=r^2N_Cv$ and $\xi(w)=\kappa(N_Mw)$, we get
\begin{align*}
 J(s)&=\kappa(-1)I(s)/\gamma(2s,\kappa,\psi),\\
 \gamma_C(s,\xi,\psi_C)^{-1}
       &=\frac{I(s)}{\gamma_M(2s,\kappa\circ N_M,\psi_M)}
        =\frac{\lambda_M I(s)}
          {\gamma(2s,\kappa,\psi)\gamma(2s,\omega,\psi)} .
\end{align*}
The last equality uses induction from $M$. For these integrations
truncate by an upper bound on $|a|$, respectively on each absolute
norm in $C$. At fixed $v$ this bounds $|r|$ or each absolute
norm in $M$. The partial Tate integrals are uniformly bounded
by convergence at zero and cancellation at infinity, so absolute
convergence of $I(s)$ gives domination.

Substitution in \eqref{eqr:quadind} now gives
\[
 \frac{\gamma(2s,\omega,\psi)}{\gamma(s,X\otimes Y,\psi)}
             =\frac{\kappa(-1)}{\lambda_L\lambda_K}J(s).
\]
Multiplication by $\omega_\tau(-1)=\omega_K(-1)\eta(-1)$
gives \eqref{eqr:quadJ}, since
$\lambda_{K/F}(\psi^{-1})=\omega_K(-1)\lambda_K$.
Cancel the common meromorphic factors. The Euler comparison
and the change of additive character finish the proof.
\end{proof}

\begin{corollary}\label{eqr:base}
For $p=2$ the comparison in degree two holds for all pairs.
\end{corollary}
\begin{proof}
It remains by Proposition~\ref{eqr:full} to consider disjoint
full pairs. A parameter with two distinct wild lines is induced
from their stabilizer. For a totally wild parameter let $P$ be
its finite wild image. This is a nonabelian $2$-group with scalar
center. Choose a noncentral element central modulo the center.
Conjugation on its matrix defines a nontrivial character of
order two by determinants. Thus the group of quadratic
self-twists on $P$, including the identity, has even order.
Each nontrivial twist gives a unique intertwining line by
Schur's lemma, with scalar square, hence an unordered pair of
eigenlines interchanged by $P$.

The product of the sets of such pairs for the totally wild
entries has odd size, since each pair determines its permutation
character. Wild inertia fixes every system. The Weil group thus
has an orbit of odd size whose stabilizer defines a tame extension
of odd degree. Over this extension both representations are
induced from characters of quadratic fields, since transitivity
on either pair of lines persists at odd index. Apply
Proposition~\ref{eqr:quadratic} there and descend by
\eqref{eqr:powerlaw}, since the error has order dividing two.
\end{proof}

\section{Pairs with a nontrivial unramified part}\label{eqr:unramified}

Let $S,T$ be disjoint full parameters of the same degree $m$,
a power of $p$. We prove the induction step when at least one
has more than one constituent on wild inertia. We shall also
need a comparison, independent of the induction, when a
residue extension occurs at the last proper change.

We use $G_F(S,T)$ for either of the two central epsilon
factors in \eqref{eqr:error}, with the second argument dualized.
On sums we use the product, on the split side taking normalized
parabolic induction. We may take finite-image data. Use a
character $\psi_F$ of conductor one and its trace pullbacks.
We write $\doteq$ for equality of phases modulo roots of unity
of order prime to $p$. This will suffice by
Proposition~\ref{eqr:full}. In particular all signs at two
must be retained. By Theorem~\ref{eqr:common} and the endomorphism
calculation of \S\ref{cmp:sec}, for a full parameter $T$ of
degree $m$ one has
\[
                       G_F(T,T)=(\det T)(-1)^{m-1}.
\]

\subsection{The last proper change}

Write $Q_S$ for the critical depth of a full line of
$\Lambda(S)$, and similarly for $T$. Put
$z=\mathbb A_F(\Lambda(S),\Lambda(T))$. Recall that the
critical depth of a scalar line is infinite.

\begin{lemma}\label{eqr:cases}
Either $z>Q_S$ or $z>Q_T$, or one of the following holds.
\begin{enumerate}
\item $z<\min(Q_S,Q_T)$ and the common truncation above $z$
has degree $m$.
\item $z=Q_S=Q_T$ and the two classes have the same proper
approximation at $z$. Their parameter fields have the same
ramification index and residue degree.
\end{enumerate}
In \textup{(i)} the two indices agree as well.
\end{lemma}
\begin{proof}
At a sufficiently close noncritical cut above $z$ the two
truncated classes agree. If the degree there is $m$, the
full graded fields are identified and the two critical depths
are strictly larger. Otherwise, if neither is below $z$,
both degrees increase to $m$ at $z$. For common predecessor
field $K=F[\beta]$ of ramification index $e$ and residue
degree $f$, the ramification ratio is the order $a$ of
$b_\beta-z$ modulo $e^{-1}\mathbf Z$, by
Proposition~\ref{leading:local}. Thus $a$ is the denominator
of $ez$ in lowest terms, and the residue ratio is $m/(efa)$
on either side.
\end{proof}

In studying the last proper change of $S$ use the notation
\[
 \begin{gathered}
 y=Q_S,\quad K=F[\beta],\quad e=e(K/F),\quad f=f(K/F),\\
 P=P_\beta,\quad w=b_\beta-y,\quad
 a=\operatorname{den}(ey),\quad m=efab .
 \end{gathered}
\]
Here $K$ belongs to the preceding approximation, $ab>1$ and
$Q_\beta>y$. Put $D_0=F_f$, $D=F_{fb}$, where $F_i/F$ is
unramified of degree $i$. Write $\Sigma=\Gal(D/F)$ and
$\Sigma_0=\Gal(D/D_0)$. We choose $Z=\Ind_{D_0/F}Z_*$
full of the class of $\beta$, using Proposition~\ref{eqr:matrix}.
Choose the inducing component of $S=\Ind_{D/F}U$ and that
of $Z$ with matching embeddings on $D_0$ by
Theorem~\ref{eqr:orientation}. Write
\begin{equation}\label{eqr:old}
       W_0=Z_*|_{W_D},\qquad M=W_0^{\oplus a},\qquad
       N=\Ind_{D/F}M .
\end{equation}
The field of $W_0$ is the chosen $KD$, of degree $b$ over $K$.
The summands of $N$ are $a$ copies of the $Z\widetilde\nu$
for $\nu\in\widehat{\Sigma_0}$, where $\widetilde\nu$ denotes
any unramified extension from $D_0$ to $F$ under reciprocity.
This follows by transitivity and the projection formula.
We retain these twists. The polynomial of $N$ is $P^{ab}$,
and that of $M$ is $P_*^a$ where $P_*$ is the selected
component polynomial of $\beta$.

\subsection{The calculation on the repeated approximation}

We give the local calculation used at $y$ and for tests of
distance strictly greater than $y$. We allow $r$ copies of
$K$ and use increasing powers of $P$ on them, of offsets
$iw$, $0\le i<r$. The multiplicative and additive measures
in the two opposite integrals are those of Corollary~\ref{vp:analytic}.
Only the phase of their ratio occurs below. We call the
one-dimensional eigenspace for the prescribed character of
the upper intersection the marked line, as in
\S\ref{dis:sec}.

\begin{lemma}\label{eqr:cut}
Suppose a multiplication $A$ on these copies has a monic
graded relation of degree $r$ over the graded field of $K$
at $y$. Use either a full simple character continuing the
given approximation, or the polynomial $P^r$ for a product
of $r$ copies of the preceding full representation with
unramified twists. The following descriptions apply to the
corresponding vectors in \eqref{vp:forward}--\eqref{vp:reverse}.
\begin{enumerate}
\item After removal of the linear perturbation on the preceding
weak group one obtains its common Heisenberg representation.
The remaining operators are on the homogeneous grade of
degree $y/2$ in the $K$-centralizer. On this grade they satisfy
\begin{equation}\label{eqr:grade}
        J_C(x)J_C(x')=
          \psi_0\bigl(\operatorname{tr}(Cxx')\bigr)J_C(x+x').
\end{equation}
Here $C$ is the homogeneous companion of the initial relation,
and the trace pairing includes the corestriction to $K$,
with residue character $\psi_0$. The strictly upper part
has trivial marking. For $P^r$ the companion is the nilpotent
shift and the lower triangular part has a fixed vector.
\item A polynomial translation with the same homogeneous
$K$-scalar on every position acts, up to a scalar, by the
common preceding operator for that homogeneous scalar and
the identity on \eqref{eqr:grade}. A polynomial unit of
initial map one acts by its principal character, for $P^r$
by the product of the $r$ diagonal readings.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the recursive lattices at the cut $y$ of
\S\ref{vp:groups}. The weak group is the product of the
preceding weak group and $1+\mathfrak b_{y/2}$, where
$\mathfrak b$ denotes the filtered centralizer of the repeated
$\beta$. For the strict group replace $y/2$ in the latter
factor by $y/2+$. In the preceding factor divide the action
on $1+u$ by $\psi_F\operatorname{tr}((A-\beta)u)$.
This is a character there since $Q_\beta>y$. The remaining
representation is the transferred Heisenberg representation
with its prescribed determinant character on the intersection.
For a scalar predecessor remove just its determinant character.
The two actions commute since mixed products of increments
have degree greater than $y$ and centralizer increments
commute with $\beta$, by \eqref{vp:weakcomm}. On
$1+\mathfrak b_{y/2}$ remove that determinant and the
same linear term. Multiplying two lifts gives \eqref{eqr:grade}
by \eqref{align:projection} and the last-column formula.
The two prescriptions agree on the intersection. In particular
the form uses multiplication in its indicated order.

We describe the relevant spaces. For a genuine field use the
inducing space on the full line, restricted to the groups at
its last change. The radical of the commutator form in
\eqref{eqr:grade} is the homogeneous centralizer of $C$, by
trace duality. Cyclicity identifies it with the indicated
grade of the field. Each of its increments can be lifted to
a field element modulo the strict group, so its action is the
prescribed field scalar after the two removals. The quotient
is nondegenerate and the resulting module is irreducible by
Heisenberg uniqueness. Indeed the weak group together with
the field units generates the inducing pro-$p$ group, and
the additional principal field units act by scalars. The
power flag gives the common preceding row and the upper
fixed row of \eqref{eqr:grade}. To see this, factor the
upper blocks by the two lattice summands. On a diagonal
block fixing the first vector the field part is trivial
modulo the preceding half group, as in Lemma~\ref{vp:row}.
The removed linear term supplies the change of the flag
character. The strictly upper part is isotropic, since $C$
has no entries below the first subdiagonal, and misses the
radical since the first vector is cyclic.

For the repeated product start at the small cut in
Proposition~\ref{dis:repeat} with the inducing section for
the lower parabolic, and apply \eqref{vp:propagate} up to
$y$. The marked value survives. At the endpoint we can
equivalently use a section on the lower parabolic times
the strict group at $y$, with the strict character on the
right. Indeed in increasing $P$-powers the multiplication
is lower triangular with diagonal $\beta$. On the lower
intersection the diagonal restrictions are those of the
preceding type, and the lower shears have trivial character.
The upper integral for the section gives the preceding
Whittaker rows times a positive volume by triangular
factorization. On the lower part of the centralizer grade
the removed determinant is the diagonal one and the trace
of the nilpotent shift against a lower triangular product
is zero. Evaluation at the identity therefore gives the
lower fixed functional. The radical consists of powers
of the shift and lies in this lower part. The lower and
strictly upper spaces are opposite polarizations modulo
the radical. In fact their sum is the whole grade, both
are isotropic and the upper intersection with the radical
is zero. Their two fixed lines have nonzero overlap by
orthogonality. Thus this model, generated from the lower
section, has the asserted upper marking. The same dimension
count holds for a field since its homogeneous centralizer
has the same dimension as for the shift.

For a translation in (ii) remove a $K$-linear lift of the
homogeneous scalar. The remaining $g$ has positive increment
and $\nu([\beta,g])\ge-y$. On the preceding weak group the
conjugation formula \eqref{align:transport} applies with
strict room since $Q_\beta/2>y/2$. Its linear term cancels
the change of the removed perturbation because the full
translation commutes with $A$. On a centralizer increment
$x$ at $y/2$ the commutator has degree strictly greater than
$y/2$ and the same cancellation holds. More explicitly, for
the commutator with $1+x$ the extra term after the linear
one pairs $[\beta,x]$ with the positive increment of $g$
and is zero. Products containing a further positive
increment and two half increments have degree greater than
$y$. Thus the removed action on the new grade is unchanged.
Schur's lemma gives the asserted operator. For the repeated
section the same calculation uses the lower polarization
preserved by a polynomial in the shift.

Choose a common operator for a $K$-prime, and an operator of
order prime to $p$ for a generator of $k_K^\times$.
The commutator of these operators is scalar and has order
dividing both the order of that generator and the preceding
dimension, a power of $p$, by determinants. Thus they commute.
The ratio of the actions on any two such models is consequently
multiplicative on pairs of translations with common initial map.
For a principal polynomial unit the resulting scalar on a
field is its principal character. On the product read it at
the identity of the section. The strictly lower entries have
trivial action there and each diagonal entry is evaluation
modulo $P$. This proves (ii).
\end{proof}

\begin{proposition}\label{eqr:exterior}
Suppose the moving rows are a full line $A_1$ as in
Lemma~\ref{eqr:cut} and the repeated line $A_0$ with
polynomial $P^r$. Let $L$ range over full columns with
contact strictly greater than $y$ with the predecessor.
Write $C_L$ for their multiplications, $P_L$ for their
polynomials and $P_i$ for the polynomials of $A_i$. For
integers $n_L$ suppose $V_i=\prod_L P_L(A_i)^{n_L}$ is a unit
on each row. Then the split variation is
\begin{align}\label{eqr:exteriorformula}
 \prod_L\left(\frac{G_F(A_1,L)}{G_F(A_0,L)}\right)^{n_L}
 &\doteq M_F(A_1,A_0)^{\sum_L n_L\dim L}
       \frac{\theta_\beta(\langle V_0\bmod P\rangle)^r}
            {\theta_{A_1}(\langle V_1\rangle)}
       \prod_L\theta_{C_L}
         \left(\frac{P_1(C_L)}{P_0(C_L)}\right)^{n_L}.
\end{align}
Here the split arguments on the left denote the representations
on the indicated lines. The same formula holds on comparing
two full rows continuing this approximation, with the corresponding
principal reading in the numerator.
\end{proposition}
\begin{proof}
Choose a cut $v>y$ sufficiently close to $y$, strictly below
all separations and the preceding critical depth. Avoid new
half grades. On the two rows use the same $P$-blocks. For
$\Delta=A_1-A_0$ the component of the last column into
block $i$ gains $(r-1-i)(v-y)$ in degree. Thus
$\nu_v(\Delta)\ge-y>-v$. The two initial relations at $v$
are the nilpotent one, and
\[
           l(1+x)=\psi_F\operatorname{tr}(\Delta x)
\]
is a character on the weak group, equal to the quotient of
the two characters on the strict group. Left multiplication
by upper unitriangular matrices does not change this function
since $\Delta$ has only a last column.

We check the initial comparison for the projection to $v$.
Factor an element of the weak group there into an upper
element and an element common to the two cuts by
\eqref{vp:factor}. A retained centralizer entry on or below
the block diagonal, say in position $(i,j)$, has degree
at $y$ at least
\[
                     y/2+(i-j+1/2)(v-y)>y/2 .
\]
It acts on the new factor by the strict character. The
preceding weak entries satisfy the corresponding bound
$Q_\beta/2+(i-j)(v-y)$ when $Q_\beta$ is finite. The
upper blocks use the common flag character. Consequently
the evaluations on the two rows differ just by $l$ for
corresponding vectors of the preceding representation
tensored with vectors of marked value one on the new
factors. Averaging over the strict group preserves this
identity since the extra character cancels its inverse
in the projector. This argument applies to every preceding
vector. In particular the translated evaluations may be
compared by Lemma~\ref{eqr:cut}(ii).

We justify these translations and the next projection.
At a separation the graded relations are coprime even on
the repeated row, since a power of a polynomial coprime to
the column is still coprime to it. The initial evaluation
of $P_L$ acts by an isomorphism after shift. Moving back
toward $v$ take the quotient by the image of the nilpotent
shift. The constant block remains invertible on this
quotient. Higher powers of the shift acquire strict excess
as the cut decreases, by the weights in \eqref{align:powers}.
At a change the norms coincide, so repeating this argument
gives the same scalar initial action $P_L(\beta)$ on all
blocks at $v$ and $y$. On the fixed column
$P_1(C_L)/P_0(C_L)$ is principal by the strict excess of
the differing last column. Thus the full translations
preserve the respective projectors along the path. One
may evaluate with the translated vector at the beginning
by \eqref{vp:propagate}. For a product the powers model and
the same strict projections are those of
Proposition~\ref{dis:repeat}. The comparison of weak row
values by $l$ propagates by the proof of
Theorem~\ref{vp:variation}. Equivalently factor at successive
cuts before applying the terminal projector. Upper factors
leave $l$ unchanged, and on the remaining common factors
the two evaluations have the stated ratio.

The support argument of Lemma~\ref{dis:polar} still applies.
The determinant of the rectangular commutator is the
resultant, with each factor repeated according to its
multiplicity. The shifted conductor has exactly this
multiplicity by the split conductor formula and local
multiplicativity. The volume product therefore exhausts
the norm in \eqref{vp:norm}. In the reverse integral the
map $L'$ in \eqref{vp:graphs} is common to the two rows,
as reduction there is by the fixed column polynomial.
The change of the graph character cancels $l(1+xL')$
pointwise by cyclicity of rectangular trace. The opposite
translation contributes the ratio of the column characters,
by the last paragraph of the proof of
Theorem~\ref{vp:variation}.

For each fixed column the preceding operators on the two
rows are the same up to the scalar in Lemma~\ref{eqr:cut}.
Choose a common preceding vector on which the translated
marked row is nonzero. The remaining scalar quotients multiply
on taking the product with weights $n_L$, since the preceding
prime and residue operators commute. The prime exponents
cancel and the common residue lift has order prime to $p$.
The two resulting scalars are exactly the principal readings
in \eqref{eqr:exteriorformula}. The column signs cancel in
each variation and the flag characters give the displayed
monic term by \eqref{vp:forward}--\eqref{vp:reverse}.
\end{proof}

\begin{proposition}\label{eqr:strict}
Suppose $\mathrm{PP3}$ holds in equal $p$-power degrees
strictly below $m$ over all the fields in question.
If at least one of $S,T$ has a nontrivial unramified part
and $z>\min(Q_S,Q_T)$, then $E_F(S,T)=1$.
\end{proposition}
\begin{proof}
By duality we may take $z>Q_S=y$. For a full column $L$
of contact greater than $y$ with $Z$ put
\[
 c_L=\Sw_F(Z\otimes L^\vee)/f
         =\Sw_D(W_0\otimes(L|_{W_D})^\vee).
\]
This follows by unramified induction from $D_0$ followed
by unramified restriction of the whole tensor to $D$.
The shift of $P_L(\beta)$ is $-c_L/e$, by
Lemma~\ref{dis:support}. Choose a full test $W$ of smaller
degree with $B=c_W$ prime to $p$. If $e>1$ take the
predecessor at the last increase in ramification on $Z$,
as in Lemma~\ref{eqr:first}. If $e=1$, choose a ground
character of integer depth $t>y$, prime to $p$, strictly
greater also than the depths of $S,Z$. Such a character
exists by extension from the last unit quotient.
Then $c_W=t$. In both cases the contact is strictly above
$y$. Put $A=c_T$.

Suppose first $fb>1$. For $L=T,W$ compare
\[
 R_L=\frac{G_F(S,L)}{G_F(N,L)},\qquad
 r_L=\frac{G_D(U,L|_{W_D})}{G_D(M,L|_{W_D})},
\]
with $M,N$ as in \eqref{eqr:old}. The arithmetic ratios
agree by dimension-zero induction. On the split side
\[
                       R_T^B R_W^{-A}\doteq r_T^B r_W^{-A}.
\]
Indeed apply Proposition~\ref{eqr:exterior} with $ab$
positions below and $a$ above, taking the whole restricted
column at each test. For $a=1$ this is the one-line
variation at depth $y$ even if the interior critical depth
is larger. All contacts are strictly greater by the minimum
formula. The component polynomials multiply to the original
polynomial, so the balanced unit on the genuine row is
unchanged. On the repeated row the unit is from $K$ and
the norm from $KD$ supplies the power $b$ on each of the
$a$ diagonal evaluations. The reverse arguments on a
fixed column combine by the tensor norm in the proof of
Lemma~\ref{eqr:balance}, since the row polynomials below
are products of all the conjugate interior polynomials.
The monic exponents agree by trace, with dimension weight
$B\dim T-A\dim W$. On $D$ the moving rank is $ea<m$.
All other ground comparisons have unequal or smaller
constituent degrees. It follows that $E_F(S,T)^B=1$.

If $fb=1$, $S$ is totally wild and $T=\Ind_{H/F}V$ for
an unramified extension of degree $h>1$. Now $N=Z^{\oplus a}$.
Write $A=hA'$ by unramified induction on the column.
Use the same $R_L$ and put
\[
 r_J=\frac{G_H(S|_{W_H},J)}{G_H(N|_{W_H},J)} .
\]
Compare $R_T^B R_W^{-A}$ with $r_V^B r_{W|_{W_H}}^{-A'}$.
Arithmetically $R_T=r_V$ and $r_{W|_{W_H}}=R_W^h$.
For the latter assertion all unramified twists cancel
in the quotient, since the dimensions and conductors
coincide. On the split side the norm of the balanced unit
on either extended row is the ground unit. Indeed the
conjugate polynomials of $V$ multiply to $P_T$ and the
ground polynomial of $W$ occurs with exponent $-hA'$.
The reverse argument on the chosen component of $T$ is
the same ground evaluation, while that on $W$ acquires
the factor $h$ by the determinant norm. Trace gives the
same factor on the monic change. Thus
Proposition~\ref{eqr:exterior} again gives equality of the
two expressions in the phase quotient. The tests over
$H$ both have degree less than $m$, though the moving
rank remains $m$. This gives $E_F(S,T)^B=1$ as before.
Since $p\nmid B$, Proposition~\ref{eqr:full} proves the
claim.
\end{proof}

\subsection{A common full truncation}

We record a form of the one-line calculation which does not
assume that the residue degree is one. Let $A,B$ be the
multiplications for $S,T$, aligned at $z<\min(Q_S,Q_T)$.
Write $m=df$ for their common degree, $d$ for the ramification
index and $f$ for the residue degree. In the following calculation
write $C$ for the multiplication of a full test $Z$ at contact
strictly greater than $z$.

\begin{lemma}\label{eqr:contact}
Put $c=\Sw_F(S\otimes T^\vee)/f$ and
$j=\Sw_F(S\otimes Z^\vee)/f$. On the split side put
\[
 \begin{aligned}
 L_A&=P_B(A)^j/P_C(A)^c,&
 L_B&=P_A(B)^j/P_C(B)^c,\\
 R&=\left(\frac{G_F(S,T)}{G_F(T,T)}\right)^j
         \left(\frac{G_F(T,Z)}{G_F(S,Z)}\right)^c .
 \end{aligned}
\]
The two arguments $L_A,L_B$ are units and
\begin{align*}
 R&\doteq
  (\det T)(-1)^j M_F(A,B)^{jm-c\dim Z}
     (\operatorname{ph}\mathcal G)^{-j}\\
 &\qquad{}\cdot\theta_A(\langle L_A\rangle)^{-1}
   \theta_B(\langle L_B\rangle)
     \theta_C\left(P_A(C)/P_B(C)\right)^{-c}.
\end{align*}
Here $\mathcal G$ is the weak average in
Lemma~\ref{rigid:weak}(ii) at index $dz$, taken to be one
when $dz$ is odd. For $d=1$ one may instead put $j=1$,
multiply the first ratio by
$\omega_{C_F(T)}(\varpi_F^c)/\omega_{C_F(S)}(\varpi_F^c)$,
replace the two inverse detector powers by $\varpi_F^c$ and
omit all terms involving $Z$.
\end{lemma}
\begin{proof}
By Lemma~\ref{dis:support} the translations $P_B(A)$ and
$P_A(B)$ have valuation $-c$ on the field lines, and both
translations against $Z$ have valuation $-j$. In particular
$c,j$ are integers. For the close pair apply
\eqref{vp:forward}--\eqref{vp:reverse} with a common full
approximation, taking one line as the approximation.
After the linear perturbations are removed, integration
on the preceding group gives the flip divided by the common
dimension, by matrix coefficient orthogonality. The remaining
average on the field increments is
$\operatorname{avg}_x R_A(x)R_B(x)^{-1}$ in the notation of
Lemma~\ref{rigid:weak}, by its proof. That proof needs only
that the preceding critical depth is strictly greater than
the contact. If the degree is one this is the ordinary
one-dimensional sum with the preceding character removed.
The average occurs in the reverse integral, hence inversely.
The column sign of \eqref{vp:ratio} after division by the
self factor gives $(\det T)(-1)$.

By \eqref{leading:diff} the two translations of the close
pair have the same initial map up to the sign. Remove the
ground residue lift of that sign, which is one at two.
On the common preceding representation compare the translated
rows by Lemma~\ref{vp:scalar}. One can take the common cut
slightly above $z$, since the field increments at the lower
cut act by scalars and the preceding representation and
marking are unchanged. Combine this relative scalar with
that for $Z$ from \eqref{vp:variationeq}. The translations
commute within each field, so the two arguments are $L_A,L_B$.
Their residue lifts have scalar quotient of order prime to
$p$ by the same lemma, leaving the indicated principal
readings. In particular an actual negative unit at two is
still evaluated. The opposite reading on $Z$ is the last
factor by \eqref{vp:variationeq}, and the monic terms combine
as stated. The central correction follows by the same
calculation with a ground scalar.
\end{proof}

\begin{proposition}\label{eqr:fullcut}
In case \textup{(i)} of Lemma~\ref{eqr:cases} let $D=F_f$,
$\Sigma=\Gal(D/F)$, and choose aligned inducing components
$S=\Ind_{D/F}U$, $T=\Ind_{D/F}V$. Then
\[
             E_F(S,T)=\prod_{\sigma\in\Sigma}
                      \frac{E_D(U,V^\sigma)}{E_D(V,V^\sigma)} .
\]
\end{proposition}
\begin{proof}
For $d>1$ take the test at the last loss of ramification of
the common full approximation as in Lemma~\ref{eqr:first}.
Its degree is less than $m$, every interior degree is less
than $d$, and $p\nmid j$. Use Lemma~\ref{eqr:contact}.
For $d=1$ use its scalar variant. Arithmetically
dimension-zero induction replaces the first ratio by the
product of the ratios against $V^\sigma$ with rows $U,V$
and the second by the ratio against $Z|_{W_D}$ with rows
$V,U$. The determinant correction transfers as well, the
permutation determinants canceling.

We check this product on the split side. We multiply over
all embeddings before balancing the translations, since a
single factor need not have the ground exponent $c$.
For the identity
embedding the weak average in Lemma~\ref{eqr:contact} is
unchanged. Indeed align the unramified actions as in
Lemma~\ref{supply:joint}. The averaging conjugator has
identity initial map and commutator with the approximation
of degree at least $-z$. On a field increment of degree
$s\ge z/2$ the removed linear term changes by precisely
the character of the commutator, by the calculation in
Lemma~\ref{eqr:cut}(ii). More explicitly the increment
agrees with a centralizer lift for the actual multiplication
modulo degree $s+Q-z>Q/2$, by \eqref{align:crit} at the
common critical depth $Q>z$. For a scalar approximation
the increment is already centralizer-linear. The lift is
$D$-linear and
the remainder is strict by Lemma~\ref{align:membership}.
Thus restriction on the strict part, the actual character
on field units and trace transitivity give the same two
scalars on the same field grade. The sign is unchanged
since $(\det T)(-1)=(\det V)(-1)$ by unramified induction.

For the other embeddings the two rows have contact strictly
smaller than their contact with the fixed column. Use
Theorem~\ref{vp:variation} there. Write $a_1,b_1$ for the
chosen multiplications over $D$ and $p_a,p_b$ for their
polynomials. On the first line the arguments multiply to
$P_B(a_1)=\prod_\sigma p_b^\sigma(a_1)$. On the second
line one obtains
\[
 p_a(b_1)\prod_{\sigma\ne1} p_b^\sigma(b_1)
       \prod_{\sigma\ne1}
         \frac{p_a^{\sigma^{-1}}(b_1)}{p_b^{\sigma^{-1}}(b_1)}
                     =P_A(b_1).
\]
The second product of ratios comes from the reverse readings
on the fixed columns. This explains the self-pair denominators
in the statement. The detector arguments and their reverse
readings combine by the same tensor norm as in
Lemma~\ref{eqr:balance}. The monic terms agree by trace,
with the fixed column dimensions summed over all components.
This proves the identity on the corrected expressions
modulo roots of order prime to $p$. The detector pairs have
unequal degrees on both levels. Cancel $j$ on $\mu_p$
using Proposition~\ref{eqr:full}.
\end{proof}

\subsection{Two simultaneous changes of degree}

Assume case \textup{(ii)} of Lemma~\ref{eqr:cases}. Use the
notation of \eqref{eqr:old} on both sides and write
$T=\Ind_{D/F}V$. The two initial relations are coprime by
Proposition~\ref{leading:local}. In particular their two
residue generators have disjoint orbits of degree $b$ over
$k_K$. We shall use either of the expressions
\[
 \frac{G_F(S,T)G_F(N,N)}{G_F(S,N)G_F(N,T)},\qquad
 \frac{G_F(S,T)G_F(T,N)}{G_F(S,N)} .
\]
When $a=1$ take $N=Z^{\oplus b}$ in both expressions.
We use the second only when $a=f=1$ and $b>1$.

\begin{lemma}\label{eqr:simultaneous}
Suppose $|k_F|>2$. Let $A_S,A_T$ be the two field multiplications and $P_S,P_T$
their polynomials. After removal of the factor at the new
grade in Lemma~\ref{eqr:cut}, the split phase in either
expression is
\begin{align}\label{eqr:threeunits}
 &\theta_S\left(\left\langle
                     \frac{P_T(A_S)}{P(A_S)^{ab}}\right\rangle\right)^{-1}
  \theta_T\left(\left\langle
                     \frac{P_S(A_T)}{P(A_T)^{ab}}\right\rangle\right)
  \theta_\beta\left(\left\langle
                     \frac{P_T(\beta)}{P_S(\beta)}\right\rangle\right)^{ab}
\end{align}
modulo roots of unity of order prime to $p$.
The new factor is trivial in this quotient for odd $p$
after adjoining a square root of $-1$ to the residue field,
and also when $eay$ is odd. At two with $eay$ even one
has $a=1$ and the new factor is a matrix average over $k_K$.
\end{lemma}
\begin{proof}
At two $m$ is even and the column signs of \eqref{vp:ratio}
are trivial. The self factor of the first expression occurs
with multiplicity $a^2$ on $\Ind_{D/F}W_0$. Its phase is one
if $a$ is even, by the self formula and the functional
equation on opposite pairs. If $a=1$ the self factor
occurs to the even power $b^2$ at two.
At odd $p$ the signs disappear in the quotient. The
monic terms cancel because all three ranks agree.

Partition the $ab$ successive powers of $P$ into $b$ groups
of length $a$. Choose a homogeneous scalar $v_1$ of $K$
of degree $aw$ and use $v_1^j$ to scale group $j$, starting
at zero. Only powers divisible by $a$ can occur with the
monic weight in the initial relation. Thus on the $b$
positions at any one of the $a$ offsets the operator
$P(A_i)^a/v_1$ on grades is the same companion $C_i$, of
monic polynomial $p_i$ of degree $b$. Here $i=S,T,N$, and
$p_N(Y)=Y^b$. Removing the common shift $v_1^b$, the initial
translations on an ordered pair of distinct vertices are
\[
               R_{ij}=p_j(C_i),\qquad
               R_{ij}^{-1}R_{ji}\in -U_b(k_K),
\]
where $U_b$ is upper unitriangular. Indeed for $\deg g<b$
the quotient in the division of $p_i g$ by $p_j$ is an
upper unitriangular function of $g$ in increasing powers.
Reduce the remainder modulo $p_i$ to obtain the assertion.

We explain the action of these matrices on the preceding
Heisenberg representation. Simultaneous substitutions on
the $a$ offsets by $\GL_b(k_K)$ act there projectively.
Integral lifts preserve the preceding character and the
congruence subgroup acts by scalars by the determinant rule.
The multiplier is killed by the preceding dimension, a
power of $p$, by determinants. It is trivial on the upper
unitriangular subgroup, by normalizing its operators on
the marked line. Indeed the upper substitutions preserve
the upper conditions on the blocks, with the preceding
character on the diagonal unchanged. Restriction followed
by corestriction, of index prime to $p$, therefore gives
a genuine action. In it each upper elementary shear acts
trivially on the marked line by conjugation by a diagonal
of nontrivial residue ratio. The analogous assertion holds
for the lower marking of the repeated section. The scalar
commutator with a simultaneous preceding prime is a character
killed by the preceding dimension. It is trivial on residue
diagonals by their order and on shears by the same conjugation.

For a polynomial translation remove a fixed lift of $v_1^b$
and then the integral lift of $R_{ij}$. The remaining
increment is positive. Exactly the commutator calculation
of Lemma~\ref{eqr:cut}(ii), with the variable first
conjugated by the integral lift, gives the above action on
the preceding space and the substitution
$x\mapsto R_{ij}xR_{ij}^{-1}$ on \eqref{eqr:grade}. On a
field line choose the new implementer of order prime to $p$
on the residue torus. On the repeated space the substitution
is lower triangular and we normalize its implementer to
fix the lower vector. Evaluation at the identity of the
inducing section gives the product of the $ab$ diagonal
readings. This evaluation is made after retaining the full
matrix $R_{Nj}$ in the preceding action.

Use \eqref{vp:forward}--\eqref{vp:reverse} on each distinct
pair. The two graphs on equal powers spaces are the identity.
Mixed products between the two factors of
Lemma~\ref{eqr:cut} have degree greater than $y$ and the
linear terms cancel the graph character. The preceding
average exchanges the factors with the positive multiplier
given by the reciprocal dimension. The translated preceding
rows agree up to a root of order prime to $p$ since their
quotient of substitutions belongs to $-U_b(k_K)$.
The preceding prime operator is on the same side of both
rows and its scalar cancels at each vertex of the product.
This leaves \eqref{eqr:threeunits}. The graph argument
also applies with the repeated representation as one
vertex by the resultant and norm calculation in the proof
of Proposition~\ref{eqr:exterior}.

It remains to describe the new grade. If $eay$ is odd there
is no such grade. If it is even and $a>1$, the denominator
condition implies $p$ odd. In general for odd $p$ put
$h=(a-1)/2$. The new entries have row minus column congruent
to $h$ modulo $a$, since the offsets are $iw$ and
$w\equiv-y\bmod e^{-1}\mathbf Z$. There are $ab^2$ such
entries. The radical of the alternating pairing has dimension
$b$ over $k_K$, given by the powers $h+aj$, $0\le j<b$,
of the homogeneous shift with suitable scalar weights. This
follows by the cyclic first vector and trace duality. The
strictly upper part has dimension $(ab^2-b)/2$ and is a
polarization modulo the radical.

For odd $p$ symmetrize \eqref{eqr:grade} by removing the
half-diagonal, leaving half the alternating form. On each
genuine line arrange that the radical character of the
result is trivial. This is a choice of presentation. Indeed
the last rows of the shift powers just listed have first
nonzero entries at $ab-1-h-aj$. The last-column pairing
is therefore onto the dual of the radical. Changing the
last column at the half grade, with this prescribed pairing,
changes the removed linear term by the given character.
The strict character is unchanged since its increments
have degree greater than $y/2$. On the field part the
pairing gives exactly the prescribed value on the remaining
grade, by \eqref{align:lastcol} and the strict continuation
of \S\ref{align:contsec}. All translations in
\eqref{eqr:threeunits} are taken with this presentation.
On the repeated vertex the radical is lower triangular
and the nilpotent shift has trace zero against lower
triangular products. Hence the normalized character there
is already trivial.

Let $\iota^2=-1$ in $k_F$. The substitution $x\mapsto\iota x$
negates the symmetrized form. By uniqueness on the symplectic
quotient there is an antiunitary operator implementing this
substitution on the displacement operators. Normalize it
to fix the upper vector. It fixes also the lower vector
of marked value one at the repeated vertex, since the two
polarizations are transverse. Each substitution by $R_{ij}$
commutes with multiplication by $\iota$, so its implementer
changes by a scalar. This scalar has order prime to $p$ by
the order of the field implementer, and is one on the
repeated space by the lower normalization. Apply these
antiunitaries to the two proportional nonzero rows of the
functional equation. The substitution permutes the variables
of integration and conjugates all quadratic factors.
The ratio of the finite phase to its conjugate thus has
order prime to $p$, which suffices since $p$ is odd.

At two, if $eay$ is even then $a=1$ and the new space is
the entire $M_b(k_K)$. Its averaging variable is the
centralizer increment in \eqref{vp:reverse}, with the
second operator inverted. This is the calculation below.
\end{proof}

\begin{lemma}\label{eqr:interiorgrade}
For a matching embedding of $D_0$, restriction to that
component preserves the new calculation in
Lemma~\ref{eqr:simultaneous}. After adjoining $D$, the
radical character on the selected component is the one
obtained by restricting the preceding calculation to the
corresponding field grade. In odd characteristic the same
half-diagonal normalization is valid there.
\end{lemma}
\begin{proof}
Use the residue-unit average in Lemma~\ref{supply:joint}.
At the selected old component write
$P=P_*\prod_{\tau\ne1}P_*^\tau$. The complementary product
is invertible after its fixed shift. On changing from powers
of $P$ to powers of $P_*$ the graded basis is scaled by
its successive powers. The reciprocal multiplier occurs
in the last coefficient functional. Indeed a representative
on the selected component is lifted by dividing there by
the complementary product and multiplying the reduced
representative by that product. The highest coefficient
is exactly the last coefficient of the divided representative.
This proves compatibility of the pairing without any
separability assumption on the ramified part.

For the further residue extension align the residue
action on the $a$ positions by the same average. Its
commutator with the predecessor has degree at least $-y$
and its initial map is one. For a radical increment $\xi$
take the actual field lift $\xi_A$ of its symbol. Then
$(1+\xi_A)^{-1}(1+\xi)-1$ has degree greater than $y/2$
and its commutator with the predecessor has degree at least
$-y/2$, since $\xi$ is centralizer-linear and $\xi_A$
commutes with $A$. Apply Lemma~\ref{align:membership}
at degree $s=y/2+\epsilon$ with cut $y+\epsilon<Q_\beta$
for sufficiently small $\epsilon>0$, so that
$s-(y+\epsilon)=-y/2$. This puts the remainder in the
strict group. The actual field value is unchanged on the
selected field, and the strict remainder transfers by
interior restriction. The preceding determinant character
uses the norm and the linear term uses trace transitivity.
Thus the removed scalar is preserved. The trace pairing
here uses every coefficient of the extended residue field,
without division by the residue degree.
\end{proof}

\subsection{A regular residue orbit and one fixed column}

Let $K=F[\beta]$ be totally ramified of $p$-power degree
$d$, $P=P_\beta$ and $0<y<Q_\beta$. Put $w=b_\beta-y$
and let $n$ be the denominator of $dy$. When $n>1$ the
first homogeneous relation giving a totally ramified field
of degree $nd$ at $y$ has the form
\[
                     P^n/v-u,\qquad u\in k_F^\times ,
\]
where $v$ is a fixed homogeneous scalar of degree $nw$ on
$K$. We call $u$ the return, using the same scale on
unramified extensions. We include the repeated column
$Z^{\oplus n}$ with polynomial $P^n$ and return zero,
where $Z$ is full on the line of $\beta$.

\begin{lemma}\label{eqr:packets}
Suppose $n>1$, $|k_F|>2$, and $\sqrt{-1}\in k_F$ if $p$
is odd. In Proposition~\ref{eqr:exterior} take two full
rows on $nb$ copies at $y$ with initial relations
$f_i(P^n/v)$, $i=0,1$, where $f_i$ are irreducible of
degree $b$ over $k_F$. One may include among the tests
any of the above columns of degree $nd$ whose returns
$u$ satisfy $f_i(u)\ne0$ for both $i$. In
\eqref{eqr:exteriorformula} take the principal part of the
reverse argument on each such column. For the repeated
column evaluate it at $\beta$ with multiplicity $n$.
\end{lemma}
\begin{proof}
Write $M$ for either row multiplication and $B$ for a
column at $y$. For this column alone change the large basis
to
\[
        H(M)P(M)^l P_B(M)^j,\qquad
   \deg H<d,\quad 0\le l<n,\quad 0\le j<b ,
\]
on the first vector, with $H$ running over the usual powers.
By monicity this is an upper unitriangular change. On the
graded field, grouping $n$ consecutive positions and
rescaling group $j$ by $v^j$, it changes the powers of
$Y=P^n/v$ to those of $Y-u$ at all $n$ offsets. In
particular it is a filtered isometry. Substitution at $B$
is exactly the projection $L$ to the first group. The initial
actions of $P_B(M)/v$ and $P_M(B)/v^b$ are respectively
the companion of $f_i(Y+u)$ on the $b$ groups and the
scalar $f_i(u)$ on the small space.

Here the change of basis preserves the preceding marking
and the calculation of the prime scalar in
Lemma~\ref{eqr:cut}(ii). Indeed within each group the
closing coefficients are those of $P_B$, followed by
the shift into the next group. At the last group reduce
$P_B^b$ modulo $P_M$. Filtered division lowers none of
the prescribed degrees. Thus $M$ in the new basis still
differs from repeated $\beta$ by an operator of degree
$\ge-y$, by \eqref{align:lastcol}. The change of basis
has commutator with $\beta$ of degree $\ge-y$. Remove
the $K$-linear upper lift of its graded substitution.
On the positive remainder the calculation with
\eqref{align:transport} in Lemma~\ref{eqr:cut}(ii)
identifies the preceding actions and transports
\eqref{eqr:grade} with its graph, since the two linear
terms differ by the commutator term. The substitution
commutes with the preceding prime operator by the
shear calculation of Lemma~\ref{eqr:simultaneous}.
This permits the same polynomial lift of a $K$-prime on
each row for all the tests.

In \eqref{vp:reverse} use $x=x_0+z+x_0Lz$, with $x_0$
in the preceding rectangle and $z$ at the centralizer
half grade. The product probabilities give the required
probability since $1+Lz$ preserves the preceding lattice
with modulus one. The cross term has degree $>y$.
Since $L$ commutes with the repeated $\beta$, the removed
linear terms cancel the graph character by cyclicity of
trace, and the two determinant terms cancel since
$\det_K(1+zL)=\det_K(1+Lz)$. After removal of the scalar
of the reverse translation the preceding integral is
therefore common to both rows. In \eqref{vp:forward}
the inverse of the first companion times the second fixes
the first $b-1$ vectors. Thus its action is a product
of an upper shear action and a diagonal action, the latter
of order prime to $p$. This comparison is made to the left
of the common preceding prime operator after inversion.

At two $ndy$ is odd, so there is no new half grade.
For odd $p$ the symmetrization in
Lemma~\ref{eqr:simultaneous} applies with $a=n$ to the
row and with $a=n,b=1$ to the column. The normalization
on the row can be made before changing the basis. It
agrees on its unramified interior by
Lemma~\ref{eqr:interiorgrade}. In the antiunitary
argument multiplication by $\sqrt{-1}$ commutes also
with $z\mapsto zL,Lz$, so the same proof applies to this
rectangular integral. The two rows are nonzero by the
local equation. Hence after division for the two choices
of $M$ only the translation scalars and monic terms
remain in the phase quotient. The signs cancel. The
shift on the moving row is $nw$, independently of the
test at $y$. Combine these scalars with the exterior
ones before removing the residue lifts. The chosen prime
powers cancel and the residual actions are of order prime
to $p$, leaving precisely the asserted principal readings,
by Lemma~\ref{eqr:cut}(ii).
\end{proof}

\begin{proposition}\label{eqr:residue}
Let $D/F$ be unramified of $p$-power degree $b>1$.
For a fixed totally wild $X$ of $p$-power degree and varying
totally wild $Y$ over $D$ of that degree, the value
$E_D(Y,X|_{W_D})$ is constant in each of the following cases.
\begin{enumerate}
\item The line of $X$ is that of $\beta$, of degree $d$.
The contact is $y=h/d<Q_X$, $h$ a positive integer, and
the coordinate of $Y$ relative to the lifted line at $y$
has degree $b$ over $k_F$.
\item With the above notation $n>1$, $X$ is of degree $nd$
with nonzero return at $y$, and $Y$ has return of degree
$b$ over $k_F$ at the same change.
\end{enumerate}
No induction hypothesis is required.
\end{proposition}
\begin{proof}
In both cases we may arrange $|k_F|>2$ and at odd $p$
that $\sqrt{-1}\in k_F$. Indeed apply
Proposition~\ref{eqr:power} over an unramified extension
of degree prime to $p$. Relative degrees and contacts
are unchanged and we can cancel this power on the errors.

Consider first \textup{(ii)}. For two choices $Y_i$ put
$S_i=\Ind_{D/F}Y_i$ and $N=Z^{\oplus n}$. By
Theorem~\ref{eqr:orientation} the initial relations of
the $S_i$ are the irreducible polynomials of their returns
in $P^n/v$. Compare
\[
       \frac{G_F(S_1,X)G_F(S_0,N)}
            {G_F(S_0,X)G_F(S_1,N)}
\]
with its counterpart on $D$ for the $Y_i$ and the two
restricted columns. Arithmetically this is induction in
dimension zero. On the split side apply
Lemma~\ref{eqr:packets} on both fields, with a single
group on $D$. The translations are balanced since both
columns have the same shift $nw$. The monic terms cancel.
The first arguments agree under interior restriction
and the reverse ones are norms because the two row
polynomials are products of their respective conjugate
interior polynomials. This includes the residue lifts and
the $n$ diagonal evaluations on $N$. Thus the expressions
agree in the phase quotient. Both ground comparisons
and the interior comparisons against $Z|_{W_D}$ are
unequal in degree, proving the assertion.

In \textup{(i)} the case $d=1$ follows from reciprocity.
For $d>1$ take a
smaller full test $Z$ at its last increase of ramification,
with multiplication $C$ and polynomial $P_Z$. Put
\[
  A=\Sw_D(Y\otimes(X|_{W_D})^\vee),\qquad
  B=\Sw_F(X\otimes Z^\vee).
\]
The first integer is independent of $Y$ by the conductor
formula, and $p\nmid B$ by Lemma~\ref{eqr:first}. For two
choices $Y_i$ write $S_i=\Ind_{D/F}Y_i$, with multiplication
$A_i$ and polynomial $P_i$. By Theorem~\ref{eqr:orientation}
and the coordinate description of Proposition~\ref{leading:local}
these are full entries whose last proper change is from
$\beta$ at $y$, with distinct conjugates of each leading
coordinate. Compare
\[
       \left(\frac{G_F(S_1,X)}{G_F(S_0,X)}\right)^B
       \left(\frac{G_F(S_1,Z)}{G_F(S_0,Z)}\right)^{-A}
\]
with the same expression on $D$ for $Y_i$ and the restricted
columns. For arithmetic factors they coincide by dimension-zero
induction. We check the split comparison for different
leading coordinates, including their weak characters.

On the $b$ blocks let $C_i$ be the companion of the residue
coordinate, in increasing powers. Write
$T_i=P(A_i)$, $H_i=P_Z(A_i)$, $T'_i=P_i(\beta)$ and
$H'_i=P_i(C)$. In units of the $K$-valuation the two
moving translations have shifts $-A,-B$. The leading
actions after removal of these shifts are $C_i$ and
a common scalar respectively, with a common choice of
homogeneous scale. The latter assertion follows by the
strict excess in Proposition~\ref{eqr:exterior}.
The opposite quotients are units. At the contact the
residue lift of $T'_1/T'_0$ is a ground scalar since
$K/F$ is totally ramified.

For the pair with $X$, the reverse graph in
\eqref{vp:reverse} is the projection $L$ on the first
$K$-block, since substitution of $\beta$ kills every
positive power of $P$. Factor the variable as
$v=v_0+x+v_0Lx$ with $v_0$ in the preceding rectangle
and $x$ a centralizer column at the weak half depth.
Thus $1+vL=(1+v_0L)(1+xL)$ and similarly for $1+Lv$.
The product probability gives the required probability
measure on the sum, since right multiplication by $1+Lx$
preserves the preceding lattice with modulus one.
The cross term has degree greater than $y$. The linear
terms cancel the graph character since $L\beta=\beta L$
on the repeated space, and the determinant terms cancel
by $\det_K(1+xL)=1+Lx$. On the single column the latter
unit acts by its actual character. Thus the preceding
reverse row is common after removal of the scalar of the
opposite quotient. If $h$ is even the new reverse row is
\[
        \operatorname{avg}_{x\in k_F^b}
                      \lambda_i J_{C_i}(x\bar L),
\]
where $\lambda_i$ is the upper marked row in
\eqref{eqr:grade}. If $h$ is odd the new factor is absent.

On the forward side use the preceding residue action of
Lemma~\ref{eqr:simultaneous}. The matrix $C_1^{-1}C_0$
fixes the first $b-1$ coordinate vectors. Its upper
unitriangular part fixes the preceding marked row and
its diagonal part preserves that line and acts by a
root of order prime to $p$, since diagonal residue lifts
can be taken in $F$. The common preceding prime operator
occurs on the right of both functionals. The new forward
row is $\lambda_i W_i(C_i)^{-1}$, with $W_i$ the torus
implementer. The tensor rows are nonzero by the local
equation. Thus their new factors are proportional.

For the column $Z$ the proof of Proposition~\ref{eqr:exterior}
compares the two genuine lines. In the two tests use the
same lift of a $K$-prime on each row. Its scalar cancels
by $-BA+AB=0$, and after removal of the monic terms the
principal readings are
\[
 \frac{\theta_{S_1}(\langle H_1^A/T_1^B\rangle)}
      {\theta_{S_0}(\langle H_0^A/T_0^B\rangle)}
 \theta_X(\langle T'_1/T'_0\rangle)^B
 \theta_Z(H'_1/H'_0)^{-A}.
\]
They agree with the readings on $D$ since the moving arguments
are unchanged there, and the reverse arguments combine
by the norm since $P_i$ is the product of all its component
polynomials. The monic changes are traces with the same
column dimensions and the external signs cancel.

It remains to compare the ratios of the new factors at
even $h$. The two finite rows just calculated and their
one-line versions over $D$ depend only on the companion,
the residual trace pairing and the actual refinement on
$k_F[C_i]$. By Lemma~\ref{eqr:interiorgrade} the latter
is precisely the scalar on the selected line over $D$.
Realize these same rows with predecessor zero of degree
one, one trivial column and regular characters over $D$
of depth $h$. Indeed prescribe the leading linear character
using the chosen residue coordinate and on the closed
half group use its linear term times the given refinement.
Equation~\eqref{eqr:grade} is exactly the multiplication
condition, and extension to $D^\times$ is possible by
abelian character extension. Lemma~\ref{eqr:scalar}
identifies their ground classes. In this calculation
the removed shift is $\varpi_F^{-h}$, whose scalar transfers
by the determinant of induction, the common permutation
factor canceling. The same norm and trace calculation
applies to the remaining unit and monic terms. Hence
comparison in degrees $b,1$ downstairs and reciprocity
upstairs identify the ratios of the new phases. This
also treats the unsymmetrized refinement at two.

The split expressions therefore agree in the phase
quotient. Both ground comparisons and the comparison
against $Z|_{W_D}$ are unequal. Canceling $B$ on the
errors proves the assertion.
\end{proof}

\subsection{The matrix average in residue characteristic two}

We treat the remaining factor for $a=f=1$ and $b>1$.
Write $k=k_K=k_F$, $Q=|k|$ and
$\psi_0(x)=(-1)^{\operatorname{Tr}_{k/\mathbf F_2}(\gamma x)}$
with $\gamma\ne0$. Write $C,D'$ for the two companions of
degree $b$ over $k$ and $N_0$ for the lower nilpotent shift
of size $b$. In this subsection $D'$ denotes a matrix.
For any finite extension $l$ of $k$ put
\[
 q_l(u)=\mathrm i^{\operatorname{Tr}_{W_2(l)/\mathbf Z/4}[u]},
 \qquad
 g_l=|l|^{-1/2}\sum_{u\in l}q_l(u),
\]
using the Teichm\"uller representative in the length-two Witt
ring. We denote the absolute trace on $l$ by $\operatorname{Tr}$.

\begin{lemma}\label{eqr:binary}
In the second expression of Lemma~\ref{eqr:simultaneous}
suppose $p=2$, $a=f=1$ and $ey$ even. Its finite phase is the
product of the one-line phases on the Frobenius orbits of
ordered pairs of roots of $p_C,p_{D'}$, with zero as the
third vertex. The assertion holds modulo roots of odd order
over sufficiently large residue fields.
\end{lemma}
\begin{proof}
Let $J_C$ be the operators of \eqref{eqr:grade} for $C$
and let $\lambda_C$ be the unit upper marked row. Use the
same convention at the other two vertices. For each root
$c$ put $r_c=\sqrt{\gamma c}$. On the radical $k[C]$ the
scalar is the product, over root orbits, of
\[
           q_{k(c)}(r_c u_c)
                (-1)^{\operatorname{Tr}(l_cu_c)} .
\]
Indeed the polar term is
$(-1)^{\operatorname{Tr}(\gamma c u_c u'_c)}$ by
\eqref{eqr:grade} and the quotient of two refinements is
a character. The parameters $l_c$ are arbitrary equivariant
values and can be given by a polynomial of degree less
than $b$ over $k$. On the shift radical take the trivial
scalar.

Write $P_C=\lambda_C^*\lambda_C$. On the edge $C,D'$
let $W_C$ implement the substitution by $p_{D'}(C)$, of
odd order on a field torus and fixing the lower vector on
the nilpotent model. Use the same convention on every edge.
With the common orientation for the three edges, the finite
scalar in the reverse integral is
\begin{equation}\label{eqr:av}
 F(C,D')=\operatorname{avg}_{x\in M_b(k)}
   \operatorname{tr}(P_C J_C(x)W_C)
        \overline{\operatorname{tr}(P_{D'}J_{D'}(x)W_{D'})}.
\end{equation}
Indeed evaluate the forward and reverse rows on
$W_C\lambda_C^*\otimes\lambda_{D'}^*$. The inverse operator
in the second slot gives the conjugate shown. For
$M(x)=J_C(x)\otimes J_{D'}(x)^{-1}$ one has
\[
 M(u+v)M(u)^*=
       \psi_0(-\operatorname{tr}((Cv-vD')u))M(v).
\]
Thus the average operator times its adjoint is
$Q^{-b^2}$ times the identity by coprimality and trace
duality. Proportionality of the finite rows in the local
equation gives $|F(C,D')|=Q^{-b^2/2}$. This includes the
two edges with $N_0$. We compare the phase of
$F(C,D')F(D',N_0)/F(C,N_0)$, inverting the entire expression
if it occurs in the denominator. Interchanging the two
lists inverts its phase.

For a scalar edge over $l=k(c,d')$ the phase is
\begin{equation}\label{eqr:witt}
  g_l\,q_l\left(
      \frac{l_c+l_{d'}+\sqrt{r_c r_{d'}}+r_{d'}}
           {r_c+r_{d'}}\right)^{-1}.
\end{equation}
For an endpoint zero put $r_0=l_0=0$. To check the formula,
Witt addition gives
$q_l(x+x')=q_l(x)q_l(x')(-1)^{\operatorname{Tr}(xx')}$.
Complex conjugation of the second value contributes the
additional linear term $r_{d'}$. Translation in the sum
now gives \eqref{eqr:witt}. For an edge take the symmetric
Witt sum of the corresponding Teichm\"uller arguments
over all $b^2$ pairs of roots, using repeated zeros for $N_0$,
and use $g_k^{b^2}$ for the constant. This expression gives
the product over orbits for two split lists, two $b$-cycles
or one of each. In the last two cases there are $b$ orbits
of length $b$ on a nonsplit edge, counting copies of zero
separately. The discrepancy $g_{k_b}/g_k^b$ is a sign by
the one-dimensional calculation in Lemma~\ref{dis:gauss}
and $b$ is even. For the edge from a split list to the
zeros all terms are defined over $k$.

We first verify the comparison when the two lists split
into distinct nonzero roots over $k$. Work over $k((\varpi))$
in degree one at depth two. For each root take the linear
character on the strict group given by a lift of that root
times $\varpi^{-2}$. On the weak group use its linear
term times the prescribed refinement, which is multiplicative
by \eqref{eqr:grade}. Extend to the field. Take the products
of these characters and for the zero list take $b$ copies
of the trivial character. In a regular list the integral
eigenbasis change to the companion is invertible by the
Vandermonde determinant. Use the lower inducing section
in the eigenbasis, and for the zero list in the powers
basis. On the strict intersection its character has the
prescribed diagonal values and trivial off-diagonal lower
values. On the weak quotient the lower triangular matrices
in the eigenbasis form a polarization modulo the diagonal
radical. For $N_0$ use the lower polarization including
the radical of the shift.

For these products the prescribed upper functional is
nonzero. Indeed an upper unipotent $g$ intertwining the
strict character satisfies
\[
       Cg-gC\in\varpi\bigl(M_b(\mathcal O)g+gM_b(\mathcal O)\bigr)
\]
for an integral companion lift, by dualizing the intersection
of the two strict lattices. The initial map commutes with
the companion. A negative shift would kill the first cyclic
vector on grades, hence give the zero map. At shift zero
that vector is fixed, so the initial map is one. This puts
$g$ in the weak group, also for $N_0$. The average of the
matrix coefficient of a marked vector against the inverse
upper character on a sufficiently large compact subgroup
is therefore strictly positive, being supported on the
upper intersection with the weak group. The marked line
survives in the twisted coinvariants. This verifies the
finite rows used in \eqref{eqr:av} for the split products.
Local multiplicativity gives the desired product of scalar
triangles. Indeed evaluations on regular lists are products
of linear evaluations, and at $N_0$ the lower section gives
the repeated diagonal reading. The monic terms cancel and
the scalar column signs occur $b$ times. Thus the finite
comparison holds on all split lists, with arbitrary $l_c$.

We explain why this identity suffices for two $b$-cycles.
On the space of the two monic polynomials with separate
simple nonzero roots, the interpolation coefficients of the
two refinements, and auxiliary choices specified below,
the discrepancy between the two triangle phases is locally
of the form
\[
                 \mathrm i^{\operatorname{Tr}_{W_2(k)/\mathbf Z/4} H},
\]
where $H$ is a regular Witt vector on the perfection of
an open set in these coordinates. This means that a fixed
power of Frobenius clears all inverse Frobenius operations
in each formula. We verify the assertion.

For a regular companion split the matrix space as
$k[C]\oplus\operatorname{im}(\operatorname{ad}C)$ by trace
duality. On the second summand the displacements are an
orthogonal basis of the operator algebra by their
nondegenerate commutator pairing. For a regular element $g$
of the torus let $s=\operatorname{Ad}(g)$. Since $s-1$
is invertible on that summand, the ratios of coefficients
of the implementer at $(s-1)x$ and zero are quadratic signs
in $x$ by moving $J_C(-x)$ past the implementer under the trace
and using \eqref{eqr:grade}. The trace at zero has absolute
value one. Its phase modulo odd roots is the sign of the
permutation of the roots by Frobenius. To verify this,
decompose the off-diagonal entries in an eigenbasis into
orbits of unordered pairs. On each pair over its field of
definition of size $R$ the ratio torus has order $R-1$ or
$R+1$ according as the two entries are fixed or exchanged.
It acts on a symplectic plane, and the representation of
the displacement group there has dimension $R$.
The squared absolute trace of a nonidentity torus element
is one by its action on the displacement basis. Orthogonality
of characters now gives the regular representation plus one
character or minus one character respectively. Indeed the
sum of the squares of the multiplicities minus the sum of
the multiplicities is two or zero respectively. Only the
exchanged pairs therefore give a minus sign. Their parity
is the sign on the roots, by taking oriented pairs and
multiplying the signs of the reorientations under Frobenius.
The decomposition into planes uses orthogonal commuting
displacement groups, so their implementers tensor up to
an odd root.

Factor each required torus element as the product of two
regular elements by varying the first in a nonempty open
of the torus. These are auxiliary coordinates. The two
signs just calculated cancel. The implementers commute
since the scalar commutator has odd order and order dividing
their dimension, a power of two. Their product therefore
has the required normalization up to an odd root.
For the shift the lower projector $P_-$ is an average of
the lower displacements. If $u$ runs over the strictly
upper matrices then $J_{N_0}(u)$ applied to the lower
vector gives an orthonormal basis by the opposite
polarizations. Hence for the lower substitution $s$ the
implementer fixing this vector is
\[
           \sum_u J_{N_0}(su)P_-J_{N_0}(u)^{-1}.
\]
The upper projector at every vertex is the average of
the upper displacements.

Expand \eqref{eqr:av} with these formulas. Products give
quadratic signs and a radical value on the sum of the
arguments. Impose membership of that sum in the radical
by an additional radical variable and a full matrix Fourier
average. The radical values are symmetric Witt sums on the
roots, by interpolation. Consequently each expression is
a quadratic sum on a fixed number of variables times an
integral power of $Q$ and an odd root. Its polar rank is
constant on the given formula and congruent to $b^2$ modulo
two, by $|F|=Q^{-b^2/2}$ and the radical formula for the
modulus of a quadratic sum. This rank assertion can be
checked over a splitting field at each geometric point.
The radical contributes trivially there on every further
extension by nonvanishing, so its linear coefficient vanishes.

On the nonsingular quotient adjoin a single line with
refinement $q_k$ to diagonalize locally by nonzero pivots.
Indeed a nonalternating nonsingular symmetric form in
characteristic two has an orthogonal basis after adjoining
this line, by splitting off lines and replacing an alternating
plane and a line by three orthogonal lines. Choose such
vectors at the point under consideration and use the same
pivots on a neighborhood. Each summation then uses translation
as in \eqref{eqr:witt}, with square roots allowed on the
perfection. The net difference of the exponents of $g_k$
is even. Since $g_k^2=\mathrm i^{[k:\mathbf F_2]}$ by the
one-dimensional formula, it too is a traced constant.
This proves the assertion about $H$. The nonempty opens
for the auxiliary choices admit rational points for fields
of sufficiently large size, by polynomial avoidance.

Pull back to ordered roots, leaving the auxiliary coordinates
free. On this open the trace of $H$ is zero on points over
every finite extension of $k$. With $\Phi$ the Witt Frobenius,
the finite \'etale cover $(\Phi-1)u=H$ therefore splits at
every such point. It splits over the function field as well.
Indeed after clearing inverse Frobenius the base is an
open of affine space, and the cover has degree four. The
Lang--Weil estimate \cite{LW} over extensions of a common sufficiently
divisible degree gives four geometric components of full
dimension, since the number of points is four times the
number on the base. Thus each has degree one. They are
defined over $k$ since otherwise, along degrees congruent
to one modulo a field of definition degree, fewer than four
components would contribute. Normality gives a regular
solution $u$ on the ordered open.

For $\sigma\in\mathfrak S_b\times\mathfrak S_b$ the difference
$\sigma u-u$ is a constant in $\mathbf Z/4$. It defines a
homomorphism, and its value on the permutation by Frobenius
is the trace of $H$, by telescoping. Each factor can therefore
contribute only a sign character. Their values on a $b$-cycle
are opposite. Indeed interchange the two lists, which inverts
both phases. On the intersection of the open with its transpose
choose a $b$-cycle on one side and a split list on the other,
allowing independent auxiliary choices. Such points exist
over large finite extensions. For the cycle take the conjugates
of a variable expanded in a basis of the degree-$b$ field.
Over the algebraic closure the change to the conjugates is
invertible by separability, so polynomial avoidance applies.
The homomorphism thus vanishes on a pair of $b$-cycles.
One may use any formula regular at the specified point.
This proves the lemma.
\end{proof}

\subsection{Comparison over the unramified field}

\begin{proposition}\label{eqr:double}
In case \textup{(ii)} of Lemma~\ref{eqr:cases}, suppose
$fb>1$ and assume the equal comparisons in degrees strictly
less than $m$ on every field. Then $E_F(S,T)=1$.
\end{proposition}
\begin{proof}
We may arrange that the residue field is sufficiently large
and, for odd $p$, contains a square root of $-1$. Indeed
use an unramified extension of degree prime to $p$ and
Proposition~\ref{eqr:power}. The residue degrees and the
ramification indices are unchanged, as are the coprime
initial relations after extension of scalars. All classes
in use extend by Theorem~\ref{eqr:orientation}.

Suppose first $a>1$. Use $M,N$ of \eqref{eqr:old}. We
compare
\begin{equation}\label{eqr:rectangles}
 \frac{G_F(S,T)G_F(N,N)}{G_F(S,N)G_F(N,T)},\qquad
 \prod_{\sigma\in\Sigma}
   \frac{G_D(U,V^\sigma)G_D(M,M^\sigma)}
        {G_D(U,M^\sigma)G_D(M,V^\sigma)} .
\end{equation}
The arithmetic equality follows from Mackey decomposition
and induction on $U-M,V-M$. In the split calculation
the aligned factors are the ones for
$\sigma\in\Sigma_0$. Their three distinct relations have
residue generators the chosen root for $U$, the corresponding
conjugate root for $V$ and zero. They are pairwise coprime.
Apply Lemmas~\ref{eqr:simultaneous} and
\ref{eqr:interiorgrade} over $F$ and on these components.
At two $eay$ is odd and both $m,ea$ are even, so both the
finite phase and the column signs are trivial. The self
factors at $N,M$ occur to powers divisible by $a^2$ and
are signs by the functional equation on pairs of opposite
constituents and the self formula on the diagonal. At odd
$p$ all these signs disappear in the phase quotient.

For $\sigma\notin\Sigma_0$ the two columns of the rectangle
over $D$ are at distance strictly greater than $y$ from the
two rows, since the embeddings on the preceding class
differ. Apply Proposition~\ref{eqr:exterior} to the change
from $M$ to $U$ against these two columns with weights $1,-1$.
The identical shifts give a unit and the monic terms cancel.
For a repeated column apply the same calculation to its
constituents.

We give the product of the readings explicitly. Write
$Q_U,Q_V,Q_0$ for the polynomials of $U,V,W_0$, with
multiplications $A_U,A_V,C_*$ on the chosen components.
Put $F_\sigma(B;J)=Q_J^\sigma(B)/Q_0^\sigma(B)^a$
for $J=U,V$. The factors on the two genuine lines are
\[
 \theta_U(\langle F_\sigma(A_U;V)\rangle)^{-1}\,
 \theta_V(\langle F_{\sigma^{-1}}(A_V;U)\rangle).
\]
For the second factor we have transported back by
$\sigma^{-1}$. On the repeated line the factors, collected
using the same inversion on the reverse readings, are
$\theta_{W_0}(\langle H_\sigma\rangle)^a$, with
\[
 H_\sigma=
 \begin{cases}
 Q_V^\sigma(C_*)/Q_U^{\sigma^{-1}}(C_*)&(\sigma\in\Sigma_0),\\
 F_\sigma(C_*;V)/F_{\sigma^{-1}}(C_*;U)&(\sigma\notin\Sigma_0).
 \end{cases}
\]
Indeed on the nonaligned terms the column contributes the
relative value of $Q_U/Q_0^a$, and the repeated row contributes
the direct quotient $Q_V^\sigma/(Q_0^\sigma)^a$. On the
aligned terms these are instead the three units of
\eqref{eqr:threeunits} on the interior.

Taking the product over $\Sigma$ gives $P_T,P_S$ on the two
genuine lines with denominator $P^{ab}$, since
$\prod_\sigma Q_0^\sigma=P^b$. In the product of the
$H_\sigma$ the extra $Q_0$ factors cancel on the complement
of $\Sigma_0$, which is stable by inversion. Thus the
remaining argument is $P_T(C_*)/P_S(C_*)$ from $K$.
Its norm from $KD$ gives the power $b$ on the $a$ diagonal
copies. This is exactly \eqref{eqr:threeunits}, proving the
comparison of \eqref{eqr:rectangles}. The other ground
constituent degrees are smaller and all interior degrees
are at most $ea<m$. The desired conclusion follows.

When $a=1$, $b>1$ and $f>1$, use the same rectangles over
$D_0$ alone. Take $U,V$ in these rectangles to be the inducing
components of $S,T$ over $D_0$, of degree $eb$, and take
$N=Z^{\oplus b}$, $M=Z_*^{\oplus b}$. Only the identity
embedding is aligned. At this embedding the entire new
matrix space and the two actual refinements are unchanged
by Lemma~\ref{eqr:interiorgrade}. The two graphs are identical
in the corresponding powers coordinates. Thus the finite
factor agrees, including when $ey$ is even at two. The
self factors occur to the power $b^2$. The nonidentity
embeddings use Proposition~\ref{eqr:exterior} as above.
In the product calculation replace $a$ by $b$, $\Sigma$
by $\Gal(D_0/F)$ and $\Sigma_0$ by the identity subgroup.
Now $\prod_\sigma Q_0^\sigma=P$ and the repeated line has
$b$ copies of the same field $K$. This again gives
\eqref{eqr:threeunits}. All interior degrees are at most
$eb<m$.

Finally let $a=f=1$. We compare
\[
 \frac{G_F(S,T)G_F(T,Z^{\oplus b})}{G_F(S,Z^{\oplus b})},
      \qquad
 \prod_{\sigma\in\Sigma}
       \frac{G_D(U,V^\sigma)G_D(V^\sigma,Z|_{W_D})}
            {G_D(U,Z|_{W_D})}.
\]
On the arithmetic side the last two terms follow by
induction and repetition. In the first term the unramified
induction sign has exponent $be^2$, even at two. On the
split side the ground column signs are trivial at two.
On each interior the factors with second entry $Z|_{W_D}$
have canceling signs, and the first sign is independent of
$\sigma$ and occurs $b$ times. The monic terms cancel on
both levels. The finite factors match by
Lemma~\ref{eqr:simultaneous} when $p$ is odd or $ey$ is
odd, and by Lemmas~\ref{eqr:interiorgrade} and
\ref{eqr:binary} otherwise. The ordered root pairs modulo
Frobenius are precisely the $b$ pairs $(U,V^\sigma)$.
The three remaining units agree by multiplication of the
conjugate polynomials and the norm on $Z|_{W_D}$, as in
\eqref{eqr:threeunits}. We have retained the full principal
arguments also when they include $-1$ in residue characteristic
two. This proves the comparison in this case. Each interior
degree is $e<m$, completing the proof.
\end{proof}

\begin{theorem}\label{eqr:nonpure}
Suppose the equal comparisons hold in all $p$-power degrees
strictly below $m$ over all the fields in question. Then
$E_F(S,T)=1$ whenever $S,T$ are disjoint full parameters of
degree $m$ and at least one is not totally wild.
\end{theorem}
\begin{proof}
Use Lemma~\ref{eqr:cases}. The strict inequality with a
critical depth below $z$ is Proposition~\ref{eqr:strict}.
For a common full truncation apply
Proposition~\ref{eqr:fullcut}. The residue degree is then
greater than one, so every degree on the right is smaller.
The remaining case is Proposition~\ref{eqr:double}.
\end{proof}

\section{The last change on a totally ramified line}\label{eqr:pure}

Fix a power $m>1$ of $p$. We assume the equal comparisons in
degrees strictly below $m$ on every finite separable extension
of $F$. In view of \S\S\ref{eqr:two} and \ref{eqr:unramified}
we may suppose that the two parameters are totally wild of
degree $m$, and that $m\ge4$ if $p=2$. We write $G^s$ for the
upper ramification groups and $G^{s+}$ for the group immediately
above $s$ in a finite quotient, passing to the inverse limit.
For a representation $X$ put
\[
           d_X(s)=\int_0^s\dim\operatorname{End}_{G^v}X\,dv.
\]
For a totally ramified separable extension $C/F$ write
$\Psi_{C/F}$ for the change of upper numbering, so that
$G^s\cap W_C=G_C^{\Psi_{C/F}(s)}$. Its derivative off the breaks
is the number of $G^s$-orbits on the embeddings of $C$, by the
subgroup theorem. Beyond the last permutation break we have
\[
 \Psi_{C/F}(s)=[C:F]s-w_{C/F},\qquad
 w_{C/F}=\Sw_F(\Ind_{C/F}\mathbf1).
\]
Indeed integration of the complementary dimensions gives the
permutation Swan conductor. Thus $n_C(\psi_F\circ\operatorname{Tr}_{C/F})
=w_{C/F}-1$ when $n_F(\psi_F)=-1$.

\subsection{The first smaller degree}

The separation of two disjoint irreducible parameters $X,Y$ will
mean the least break $u$ of $X\otimes Y^\vee$. Their restrictions
to $G^u$ are disjoint and those to $G^{u+}$ proportional.
Indeed a common constituent gives proportionality by Clifford
theory. With $m=\dim X$ and $e=\dim Y$ we have
\begin{equation}\label{eqr:distance}
 \frac m e\Sw_F(X\otimes Y^\vee)
             =\Sw_F(\operatorname{End}X)+d_X(u).
\end{equation}
This follows by integrating the invariant dimensions as in
Proposition~\ref{eqr:matrix}. The same calculation applies with
$u=0$ for the same wild orbit. In particular the open and closed
balls defined by common constituents at a given upper group
can be read from \eqref{eqr:swan} in every supplied degree.

\begin{lemma}\label{eqr:detector}
Let $X$ be totally wild of degree $m$. On its field line let
$Q$ be the first critical depth, counting from zero, and let $Z$
be a full parameter for the immediately coarser approximation.
Put $d=\dim Z$, $n=m/d$, $a=a(X)$ the separation from $Z$ and
$J=mQ$. Then $Z$ is totally wild, $n>1$ and
\begin{align}
 X|_{G^{a+}}&\simeq n Z|_{G^{a+}},&
 d_X(a)&=J,\qquad d_Z(a)=J/n,\label{eqr:det}\\
 A=\Sw_F(X\otimes Z^\vee)&=n\Sw_F(\operatorname{End}Z)+J,&
             &p\nmid A J.\label{eqr:detA}
\end{align}
Every irreducible representation meeting $X$ on $G^a$ has
dimension divisible by $m$.
\end{lemma}
\begin{proof}
The approximating field acts on the original complete chain.
Thus it has residue degree one and degree dividing $m$.
Use Proposition~\ref{eqr:matrix} at its minimum degree. The order of
$b_\gamma-Q$ modulo $d^{-1}\mathbf Z$ for the coarser element
$\gamma$ is $n$ by Proposition~\ref{leading:local}. Thus $J$ is
an integer prime to $p$. The distance of the two classes is
$Q$, since the nonzero generating symbol and zero are distinct.
Their structure functions up to $Q$ have slopes $1/m,1/d$,
respectively. Apply \eqref{eqr:distance} in both orders to get
\eqref{eqr:det} and \eqref{eqr:detA}. If $T$ meets $X$ on
$G^a$, its normalized restriction there agrees with that of $X$.
It is disjoint from $Z$ up to and including $a$, and proportional
to $X$ above $a$. Hence
$\Sw_F(T\otimes Z^\vee)=(\dim T)A/m$, proving the divisibility.
\end{proof}

\begin{lemma}\label{eqr:least}
Put $H=G^{a+}$, $U=G^a$ and $J_Z=(\operatorname{End}Z)^H$.
For every totally wild $Y$ of dimension $m$ with $Y|_H=nZ|_H$
and $\Hom_U(Z,Y)=0$, the representation
$V=(Y\otimes Z^\vee)^H$ is totally wild of sole break $a$ and
\[
 \dim V=n\dim J_Z=\operatorname{den}(a),\qquad
              \Sw_F(V)=J+n\Sw_F(J_Z).
\]
Here $\operatorname{den}$ means denominator in lowest terms.
The group $U$ acts trivially on $J_Z$ and by a nontrivial
scalar character $\lambda_Y$ on $V$. In particular
$Y|_U=n(\lambda_Y\otimes Z|_U)$.
\end{lemma}
\begin{proof}
The summands of breaks greater than $a$ in $Y\otimes Z^\vee$
and $n\operatorname{End}Z$ have the same dimensions at each
break by restriction to $H$. Subtraction gives the two formulas
for $V$, except for the denominator. If an irreducible constituent
$\alpha$ of $Z|_H$ has multiplicity $b$ and orbit length $l$,
then $d=l b\dim\alpha$ and $\dim J_Z=lb^2$. Thus $\dim V$ is
a power of $p$ and $\Sw_F(V)$ is prime to $p$. This proves the
denominator assertion and excludes a break $a$ in $J_Z$ by
integrality of Swan conductors.

More generally a representation of sole positive break of
denominator equal to its dimension, a power of $p$, remains
irreducible on wild inertia. Indeed take finite image after
unramified twists on the irreducible summands. In the finite
quotient restrict to the inverse image of the wild group, a
tame extension. Its ramification index is prime to $p$, so
the denominator is unchanged. Any constituent would have
dimension divisible by this denominator. Now $U$ centralizes
wild inertia modulo $H$, giving the asserted scalar on $V$.
The $n$ inclusions giving the decomposition on $H$ belong
to $V$, so become equivariant on $U$ after twisting by
$\lambda_Y$.
\end{proof}

The same argument works on every unramified extension. We will
use the separation $u$ either at $a$ or strictly on one side of
$a$. If $u=a$ and $Y$ meets $Z$ on $U$, then $a(Y)<a$. Indeed
otherwise $Z$ would meet $Y$ on $G^{a(Y)}$, contradicting
Lemma~\ref{eqr:detector}. Thus this boundary can be treated by
interchanging the two entries.

\subsection{The representation on the multiplicity space}

\begin{lemma}\label{eqr:mult}
Let $H=G^{v+}$, $v>0$, and let $\alpha$ be a constituent on
$H$ of a totally wild representation. Write $W_C$ for its
stabilizer. Then $C/F$ is totally ramified of $p$-power degree.
There are a representation $A_0$ of $W_C$ and a character $\gamma$
of $H$ such that $A_0|_H=\alpha\gamma^{-1}$. The correspondence
\[
           P\longmapsto I(P)=\Ind_{C/F}(A_0\otimes P)
\]
identifies irreducibles on which $H$ acts by $\gamma$ with the
irreducibles containing $\alpha$ over $F$, and preserves total
wildness in both directions. For two such arguments of the same
degree and any fixed $T$, put $T'=A_0^\vee\otimes T|_{W_C}$.
With $e$ denoting the arithmetic factor in the convention of
\eqref{eqr:error}, we have
\begin{equation}\label{eqr:ind}
 \frac{e_F(I(P_1),T)}{e_F(I(P_0),T)}
               =\frac{e_C(P_1,T')}{e_C(P_0,T')},
 \qquad\psi_C=\psi_F\circ\operatorname{Tr}_{C/F}.
\end{equation}
For $T=I(Q)$ the $\gamma$-isotypic summand of $T'$ is precisely $Q$.
\end{lemma}
\begin{proof}
Wild inertia is transitive on the constituents and has finite
$p$-group image. Hence $P_FW_C=W_F$, giving the assertions about
$C$. On the space of $\alpha$ the intertwiners give a projective
action of the absolute Galois group of $C$, factoring through a
finite group. In fact one can first remove an unramified twist
of the given totally wild representation. Choose determinant-one
intertwiners. Their multiplier takes values in the roots of
unity of order dividing $\dim\alpha$, with trivial Galois action.

This multiplier becomes a coboundary with values in
$\mathbf Q_p/\mathbf Z_p$. In characteristic zero, local duality
\cite[I, Th.~2.1]{Milne} identifies the dual of the direct limit
of $H^2(C,\mathbf Z/p^i\mathbf Z)$ with the inverse limit of
$\mu_{p^i}(C)$ under powering, which is zero. In characteristic
$p$ use Artin--Schreier and the vanishing of positive cohomology
of the separable closure with its additive action, then induction
on $i$. The correcting continuous cochain has finite image.
The resulting linear action $A_0$ differs on $H$ from $\alpha$
by a scalar character. Evaluation on the $\alpha$-isotypic
space gives the stated inverse, by taking the multiplicity
space with its action after the factor $A_0$ is removed.
The same proof on wild inertia works since $P_F\cap W_C=P_C$
and wild inertia is transitive. The projection formula and
dimension-zero induction give \eqref{eqr:ind}. For $T=I(Q)$,
only the identity coset contributes to the stated isotypic
space, and there it is $\mathbf1\otimes Q$ by Schur's lemma.
\end{proof}

\begin{lemma}\label{eqr:prepare}
For fixed $C,A_0$ as above one may make a tame extension of degree
prime to $p$ such that for any irreducible $T$ of $p$-power degree
every constituent of $T'$ has $p$-power degree. The same choice
works on the unramified tower. Each such constituent is induced
from a totally wild representation over an unramified extension
of $p$-power degree.
\end{lemma}
\begin{proof}
Take the finite image of the permutation on the cosets together
with $\Ind_{C/F}A_0$, and restrict to the inverse image of a Sylow
$p$-subgroup. It contains wild inertia. The stabilizer and the
action on its block restrict since wild inertia remains transitive.
The kernel of this finite action has $p$-power index and lies in
the stabilizer. On the kernel the constituents of $T$ have
$p$-power dimension by Clifford theory, and $A_0$ is trivial.
In passing to the stabilizer the orbit lengths are powers of
$p$. So are the dimensions of the projective multiplicity
representations of the inertia groups modulo the kernel. Indeed
the multiplier class of a finite $p$-group is killed by its order,
by restriction and corestriction, so one can use a central
extension by a finite $p$-group. All these assertions persist on
intersecting with the Weil group of an unramified extension.
Finally apply Theorem~\ref{w:ind} to the constituent of $T'$.
Its stabilizer field and the further field in that theorem are
unramified, and the inducing representation is totally wild.
\end{proof}

\section{Variation of the principal characters}\label{eqr:vary}

\subsection{Trace calculations on curves}\label{sc:curves}

Let $k$ be a finite field of cardinality $q$, $k_j$ its extension of
degree $j$, and $W_l$ the ring of $p$-typical Witt vectors of length
$l$. We write $\Phi$ for Witt Frobenius and $\operatorname{tr}_k$ for
the absolute trace to $W_l(\mathbf F_p)=\mathbf Z/p^l\mathbf Z$,
including $l=1$. We use regular functions on the perfection of a
variety over $k$. Thus a fixed $p$-power of each of finitely many such
functions is an ordinary regular function. A bound for their degrees
on a curve includes a bound for this power and for the degrees of
the resulting pole divisors on the smooth completion.

At a rational place with local parameter $x$, the constant coefficient
$\operatorname{ct}_x$ on Witt vectors is taken in the additive Laurent
expansion in $[x]$, where $[\,\cdot\,]$ denotes the Teichm\"uller lift.
Indeed, first expand modulo $p$, lift the coefficients multiplicatively,
subtract and continue on successive $p$-layers. At finite precision
the exponents are bounded below and belong to $p^{-b}\mathbf Z$ for
some $b$. This follows also by applying the Witt addition polynomials
to the finite truncations and passing to the limit in each coordinate.
Reduction successively modulo the powers of $p$ gives uniqueness.
Consequently this operation is additive, commutes with $\Phi$ and
gives evaluation at a regular point.

\begin{lemma}\label{sc:trace}
Let $U$ be a nonempty open of a smooth geometrically integral curve
$C/k$, and let $H$ be a Witt vector of length $l$ regular on the
perfection of $U$.
\begin{enumerate}
\item Suppose that, for $j$ running through the powers of $p$,
$\operatorname{tr}_{k_j}H$ is constant outside $o(q^j)$ points of
$U(k_j)$. The constant may depend on $j$. Then
\[
             H=c+(\Phi-1)g,\qquad
 c\in W_l(k),\quad g\in W_l(k(C)^{\rm perf}).
\]
In particular the value of the trace at any point over $k_e$ is
$e\operatorname{tr}_k c$.
\item Suppose instead that for every sufficiently large $j$ prime
to $p$, the trace on $U(k_j)$ has the constant value $j\eta$.
Then the same assertion holds with $\operatorname{tr}_k c=\eta$.
In particular $\operatorname{tr}_k\operatorname{ct}_x H=\eta$ at
any rational place, including a pole.
\end{enumerate}
\end{lemma}

\begin{proof}
Applying a power of $\Phi$ we can suppose that the coordinates are
ordinary. Consider the finite \'etale cover $\Phi z-z=H$ of $U$.
The group $G=W_l(\mathbf F_p)$ acts transitively on the geometric
components since every component dominates $U$ and the action is
transitive on each fiber. Frobenius commutes with translation. It
therefore acts by a translation on the set of components, a quotient
of $G$. A rational fiber has $|G|$ rational points or none, according
as the trace is zero or nonzero, by the trace exact sequence over a
finite field.

We use the estimate $q^j+O(q^{j/2})$ for a fixed geometrically
integral curve over $k$, by \cite{LW} applied to a projective
closure, since the omitted points contribute $O(1)$.
In (i) all components are defined over $k_j$ for sufficiently large
powers $j$ of $p$. Thus if their number is $b$, the cover has
$(b+o(1))q^j$ points. The common trace must be zero and $b=|G|$.
Each component has degree one. If the translation of Frobenius on
them is $\delta$, subtract $c$ of trace $\delta$ from $H$.
The new cover has rational sections, by telescoping the Frobenius
action on a solution of $\Phi z-z=c$. This proves (i). In (ii)
subtract $c$ of trace $\eta$ at the outset. All rational fibers split
on the indicated extensions. Only components fixed by the corresponding
Frobenius can contribute points. The estimate on each component,
over its field of definition, forces all $|G|$ components to be
present and fixed. A translation of $p$-power order whose $j$-th
power is trivial is trivial here. This gives the assertion over $k$.
A primitive $g$ is regular wherever $H$ is regular, by successive
coordinates. At a pole use commutation of $\operatorname{ct}_x$
with $\Phi$.
\end{proof}

\begin{lemma}\label{sc:recover}
Let $s$ be a nonconstant regular function on the perfection of $U$
and $f:U(\bar k)\to\bar k$ a Frobenius-equivariant function. Fix two
distinct elements $t_1,t_2$ of $k$. Suppose that for each finite
$k'/k$, $z\in k'$ and $t=t_1,t_2$, the function
\[
      P\longmapsto
      \operatorname{tr}_{k''}\frac{zf(P)}{s(P)-t},
             \qquad P\in U(k''),\quad s(P)\ne t ,
\]
over all finite $k''/k'$, is locally the trace of a regular Witt
vector over $k'$, up to a constant on each field. Here $\mathbf F_p$
is embedded in $W_l(\mathbf F_p)$ by multiplication by $p^{l-1}$,
with $l$ fixed. Suppose one such representative on a dense open
has bounded degree independently of $k'$ and $z$. Then $f$ is regular
on the perfection of $U$, of degree bounded in terms of these bounds,
the genus, the degree of $s$ and the degree of the boundary.
\end{lemma}

\begin{proof}
By a common Frobenius power or root on the fraction we may suppose
$s$ ordinary and separating, changing $z$ accordingly. We first show
that for fixed $t$, on the entire open $s\ne t$ in $U$, the readings
can be represented, up to constants, by ordinary functions in a
single space $L(D)$ of bounded degree. We can extend the constants
to make the boundary rational. We allow poles at the poles of $s$.

Apply a bounded Frobenius power to make the generic representative
ordinary. At each of its poles in the open compare with a regular
local representative. By Lemma~\ref{sc:trace}(i) their difference
is a constant plus a Witt Frobenius difference on the overlap.
In the first coordinate the principal part of the primitive is
unique. It has ordinary exponents, since a negative exponent with
largest nontrivial $p$-denominator would survive in the negative
term of $\Phi-1$. Its order is bounded by the original pole order.
The principal parts descend by uniqueness. Prescribe them
simultaneously by Riemann--Roch, allowing extra poles on a fixed
divisor of degree $>2g-2$ supported at poles of $s$. Subtract the
Frobenius difference of the Teichm\"uller lift of the resulting
function. In the next coordinate the preceding primitive coordinate
is regular at the indicated places, so all its carry terms are
regular. Continue by Verschiebung. The bounds stay uniform since
the initial total pole degree and the number of Witt operations
are bounded. Outside the open the pole multiplicities are thus
bounded on a fixed finite set.

The corrected representative gives the claimed differences at all
points. Indeed on each open compare again by
Lemma~\ref{sc:trace}(i). To compare any two rational points use an
extension of degree prime to $p$ large enough to meet the relevant
overlaps, then cancel its degree. This requires no uniform estimate
for the sizes of the moving opens. If $l>1$, the first coordinate
has constant trace. Remove a constant and a Frobenius difference by
the same lemma and divide by Verschiebung. The primitive in the
first coordinate is ordinary by separability and its poles are
bounded by those of that coordinate. Repetition gives the asserted
space $L(D)$.

Write $|k'|=rM$, with $M$ a sufficiently large fixed power of $p$
and $r$ tending to infinity. For $i=1,2$ write the trace readings
for a basis of $z$ over $\mathbf F_p$ and multiply by the dual
basis. Separating the powers of Frobenius below $r$ gives, on
rational points of the common open,
\[
 \frac{f(P)}{s(P)-t_i}=U_i(P)+V_i(P^{(r)}),\qquad
 U_i=\sum_{p^a<r} g_{ia}^{p^a}.
\]
Here the $g_{ia}$ belong to $L(D)$, including the field constants,
and $V_i$ is a function of bounded degree in terms of $M$ on the
Frobenius twist $C^{(r)}$. This follows by taking the corresponding
roots of the dual basis coefficients. Put
\[
 \begin{split}
 T&=(s-t_1)U_1-(s-t_2)U_2,\\
 W(P,Y)&=-(s(P)-t_1)V_1(Y)+(s(P)-t_2)V_2(Y).
 \end{split}
\]
Then $\deg(T)_\infty\le cr$ independently of $M$ and
$T(P)=W(P,P^{(r)})$ on the rational points.

Let $\pi:C^{(r)}\to C$ be the remaining Frobenius of degree $M$.
Fix $c_0>c+1$ integral and choose rational points $O,P_0$ on the
two curves. Take a basis $b_j$ of $L((M-c_0)O)$ with distinct
pole orders. Its size $b$ exceeds $M/2$ for $M$ sufficiently large.
Seek $H_i(P,Y)=\sum_j a_{ij}(P)b_j(Y)$ with
$a_{ij}\in L(dP_0)$ satisfying
\[
 H_1(\pi Y,Y)W(\pi Y,Y)=H_2(\pi Y,Y).
\]
The dimension of the source is at least $2b(d+1-g)$, and that of
the target at most $Md+M-c_0+\deg(W(\pi Y,Y))_\infty+1$.
Thus a fixed $d$ suffices. The pole orders modulo $M$ give
independence over $\pi^*k'(C)$, so for a nonzero solution
$H_1(\pi Y,Y)\ne0$. On the other graph $TH_1-H_2$ has pole degree
at most $(c+M-c_0)r+O_M(1)$ and vanishes at $rM+o(rM)$ points.
Also $H_1(P,P^{(r)})$ is nonzero at all but boundedly many rational
points since $\pi(P^{(r)})=P$ there. Thus for $B=H_2/H_1$ we have
the identity $T(P)=B(P,P^{(r)})$ of rational functions.

Differentiate with respect to $s$ in this identity. Since $r>1$,
\[
       U_1-U_2=(\partial_1B)(P,P^{(r)})
                   -(s-t_1)g_{10}'+(s-t_2)g_{20}' .
\]
This and the definition of $T$ have determinant $t_1-t_2$ up to
sign. Now substitute $P=\pi Y$ on rational points. The denominator
is nonzero generically on this graph, and the degrees of the
derivatives are bounded using the divisor of $ds$. We obtain a
bounded rational function on the perfection agreeing with $f$
outside boundedly many rational points, using the inverse $M$-th
power to recover $Y$. Along a cofinal nested sequence of fields
these representatives coincide by the zero bound applied on the
smaller field. The same bound after passing to a common extension
works on every sufficiently large field. Denote the resulting
rational function by $f_*$.

For each fixed $z,t$, subtract the ordinary reading from
$zf_* /(s-t)$. Its trace is constant off boundedly many points,
so Lemma~\ref{sc:trace}(i) applies. At a point of the open
$s\ne t$ a pole of $f_* /(s-t)$ is impossible. Indeed, clear
Frobenius denominators and group negative exponents by their
prime-to-$p$ parts. Reducing modulo $\Phi-1$, a nonempty group
would give a sum of distinct Frobenius powers of $z$ with a
nonzero coefficient. This cannot vanish for all $z\in\bar k$.
Thus $f_*$ is regular there. The constant in the trace comparison
is determined by one point of agreement on each sufficiently large
field, so the trace equality extends to all its points. For any
given point and coefficient $z$ pass to a large extension of degree prime to
$p$ and descend. Trace duality for all $z$ gives $f=f_*$. Each
point avoids at least one of the two fibers.
\end{proof}

We use a variant of Lemma~\ref{sc:recover}. The two tests used
to read a coefficient will now have the \emph{same} label, defined
over an extension of degree $p$. This gives readings on the
whole ground line, including the points where the induction
has several geometric inverse images.

\begin{lemma}\label{eqr:outsidepole}
Let $s$ be a nonconstant polynomial on the perfection of the
affine line over a finite field $k$, and let
$f:\bar k\to\bar k$ commute with Frobenius. For each sufficiently
large finite extension $k'/k$ let $l/k'$ have degree $p$. Suppose
there is a $t\in l\setminus k'$ such that for every $z\in l$
\[
       \operatorname{tr}_l\frac{zf(x)}{s(x)-t}
             =\operatorname{tr}_l H_z(x)+c_z
                       \qquad(x\in k'),
\]
where the left hand side is placed in the last Witt coordinate.
The Witt vectors $H_z$ have bounded length and degree on the
perfected line, with finite poles only over $s=t$.
Then $f$ is regular on the perfected line with a degree bound
depending only on the given bounds and on the degree of $s$.
\end{lemma}
\begin{proof}
By changing the variable by a fixed Frobenius power or root
we can take $s$ ordinary with $s'\ne0$. Let $D$ be the monic
minimal polynomial of $t$ over $k'$. As $z$ varies the functions
\[
       \operatorname{Tr}_{l/k'}\frac z{S-t}
\]
are precisely $h(S)/D(S)$ with $\deg h<p$. Indeed their
residues at the conjugate poles determine $z$, and both spaces
have dimension $p$. Use $h(S)=a$ and $aS$ for all $a\in k'$.
On the right sum the coefficient conjugates of the Witt vectors,
keeping $x$ fixed. For $g=f/D(s)$ we now have readings of
$\operatorname{tr}_{k'}(ag)$ and
$\operatorname{tr}_{k'}(asg)$ by bounded Witt traces over $k'$,
with poles in the same bounded set, disjoint from the finite
$k'$-points.

We give the finite-field detail needed because the pole may
vary with $k'$. A bounded rational function on the line whose
absolute trace is constant off boundedly many rational points
of a sufficiently large field is a constant plus a Frobenius
difference. Indeed clear inverse Frobenius powers and reduce
partial fractions modulo $\Phi-1$, grouping conjugate terms.
Any remaining pole has order prime to $p$ and gives a
geometrically integral Artin--Schreier curve of bounded genus.
After subtraction of a constant of the prescribed trace this
curve would have $p(|k'|-O(1))$ rational points, contrary to
the bound $|k'|+O(\sqrt{|k'|})$ of \cite{LW}. The bound is
uniform here, since clearing the denominator gives a plane
equation of bounded degree and we can take the closure of the
component over the complement of the poles. This argument also
applies at infinity.
Reduce the first Witt coordinate by this observation, subtract
a constant and a lifted Frobenius difference and pass to the
next coordinate. Until the last coordinate the trace is
constant. Thus we have ordinary rational readings, with the
same pole set and bounded orders, up to constants.

Here are the interpolation details. Write $|k'|=rM$ with $M$
a sufficiently large fixed power of $p$. Multiply the readings
for a basis of $a$ by its trace-dual basis and sum. As in
Lemma~\ref{sc:recover}, on $k'$ we get
\[
 g=U_0(x)+V_0(x^r),\qquad sg=U_1(x)+V_1(x^r),\qquad
 U_i=\sum_{p^j<r}g_{ij}^{p^j}.
\]
Each $g_{ij}$ has bounded degree with poles in the common set.
The degrees of $V_i$ are bounded in terms of $M$.
Thus $T=sU_0-U_1$ has pole degree at most $cr$, independently
of $M$, and agrees with $W(x,x^r)$ for $W(X,Y)=V_1(Y)-s(X)V_0(Y)$.
Choose an integer $c_0>c+1$ and polynomials $H_1,H_2$ of
$Y$-degree less than $M-c_0$ and $X$-degree at most $d$ such that
\[
    H_1(Y^M,Y)W(Y^M,Y)=H_2(Y^M,Y),\qquad H_1(Y^M,Y)\ne0.
\]
There are $2(M-c_0)(d+1)$ unknowns and at most $Md+O_M(1)$
conditions. Take $M>2c_0$ and then $d$ sufficiently large.
The substitution is injective on these polynomials by degrees
modulo $M$. On the other graph $TH_1(X,X^r)-H_2(X,X^r)$
vanishes on $k'$ and has pole degree less than $rM$.
It is zero. Differentiate the resulting identity
$T=(H_2/H_1)(X,X^r)$ with respect to $X$. Since
$U_i'=g_{i0}'$, this determines $U_0$ by division by $s'$.
Substitute $X=Y^M$ on rational points. We obtain a bounded
rational representative $g_*$ on the perfection agreeing
with $g$ except at boundedly many points, since
$H_1(Y^M,Y)$ is nonzero of bounded degree.

Apply the preceding Artin--Schreier argument to $ag_*$ minus
its reading for every $a\in k'$. No pole of $g_*$ outside
the allowed set can occur. At such a pole clear Frobenius
denominators. In each group of negative exponents $-hp^i$,
$p\nmid h$, the reduced coefficient would be
$\sum_i(a b_i)^{p^{-i}}$, with $b_i$ the Laurent coefficients.
These powers are distinct and bounded, so vanishing for all
$a$ forces all $b_i=0$. The trace equalities therefore hold
on all of $k'$ by regularity of the primitives there, and hence
$g=g_*$ there by trace duality. The bounded representatives
$D(s)g_*$ for $f$ agree by the zero bound upon passage to
common extensions. The resulting function has no finite pole,
since every point is rational over a sufficiently large field.
It descends by equivariance.
\end{proof}

\subsection{Coordinates below the first change}\label{eqr:coord}
For the moment let $X$ be any totally wild parameter of degree
$m>1$, with $Z,d,J$ as in Lemma~\ref{eqr:detector}. Consider a
closed ball on the full line of $X$ at index $D$, $0<D<J$,
corresponding to $d_X(u)=D$. In this subsection put
\[
 A=\Sw(\operatorname{End}X)+D,\qquad B=\Sw(X\otimes Z^\vee),
 \qquad \Delta=(m/d)B-A=J-D.
\]
We write $R=P_X$, $V=P_Z$ for the aligned
polynomials, $M_I$ for multiplication on a split line $I$, and
$\theta_I$ for the action on its principal units. We use
conductor-one additive characters. For phases of $p$-power order
we use additive notation in $\mathbf Q_p/\mathbf Z_p$, identifying
the class of $1/p^h$ with $\exp(2\pi\mathrm i/p^h)$. In taking
primary parts we may give the parameters finite image by
unramified twists. On a positive sole break the normalized
stationary sums on inducing lines have root-of-unity phase,
and the root-of-unity assertion for the split variation follows
from the compact calculation after the prime powers cancel.

Let $\nu(h)$, for $\deg h<m$, be the valuation of $h(M_X)$ in
ground units. Give $R$ weight $w=-A/m$. We use the filtration
\begin{equation}\label{sc:weight}
       \nu_D\bigl(\sum h_iR^i\bigr)=\min_i\{\nu(h_i)+iw\},
                    \qquad \deg h_i<m .
\end{equation}
Indeed $V$ has weight $-B/m$ in the $V$-powers basis. At the last
proper change the monic relation has weight $-B/d$.
Filtered monic division as in \S\ref{rigid:digits} shows that in
multiplying reduced representatives each occurrence of $R$ gains
$\Delta/m$ with the new weight. The remainder is multiplication
in the field of $X$. Thus the graded ring is a polynomial ring over
the graded field, localized at the symbol of $R$ when negative
powers are allowed. Write $\bar h$ for the symbol of a homogeneous
representative. Choose $L$ of degree $<m$ with $\nu(L)=w$. Define
the label $s(I)$ by the image of $R-P_I$ in the line of weight $w$,
namely $s(I)\bar L$. The labels distinguish the restrictions on
$G_F^u$. In particular $s(X)=0$.

\begin{lemma}\label{sc:coordinates}
The ball admits coordinates consisting of the polynomial digits
at weights $w+i/m$ for $0\le i\le D/2$, followed by the principal
character digits of indices $0<i<D/2$. They may be chosen compatibly
with unramified lifting. Every monic polynomial of degree $m$ with
$\nu(P-R)\ge w$ is allowed, provided the field character is chosen
with it. In particular the polynomial $R-[s]L$ admits a section
through $X$ with regular compact data on the perfected affine line.
\end{lemma}

\begin{proof}
In what follows we multiply operator degrees by $m$.
Changing the last column to the companion $M'$ of $P$ has degree
$\ge-D$ by \eqref{align:lastcol}. If $M=M_X$ and $\deg h<m$, the
difference $h(M')-h(M)$ has degree at least
$m\nu(h)+J-D$. Indeed the first changed monic reduction has this
gain and further reductions preserve the bound, as in
\S\ref{rigid:digits}. Thus every nonzero $h(M')$ has the invertible
initial action of $h(M)$. The new algebra is a totally ramified
field on the same chain. The critical exponent test at $-J$ is
unchanged since the perturbation is strictly higher and the initial
centralizer is unchanged. This proves simplicity, including in the
inseparable case.

Use \eqref{align:strict} on the strict half at $D$. The field part
of the recursion and Lemma~\ref{rigid:weak}(i) give exactly the
freedom of a character through $\lfloor D/2\rfloor$. Indeed these
changes are trivial on the intersection with the preceding group,
whose index is strictly larger than $J/2$. Conversely the strict
part and the field part generate the simple-character group. The
perfect last-column pairing in that lemma reads the successive
linear coefficients at indices $D-i>D/2$. At $2i=D$ normalize
the quotient of removed refinements relative to the origin.
For odd $p$ use the homogeneous refinement of the polar form.
At two, in a coordinate with polar coefficient $b$ in absolute
trace units, use
\[
      Q_0(\sqrt b\,v),\qquad
      Q_0(v)=\mathrm i^{\operatorname{tr}_k[v]} .
\]
Two refinements of one form differ by a linear character, so the
same pairing reads this digit too. In prescribing the polynomial
first one makes this linear adjustment in the field character.
A subsequent change of that character can be made at fixed
multiplication, without renormalizing.

We record explicitly how higher polynomial digits are discarded.
For a perturbation of relative grade $r>D/2$ at any multiplication
in the ball, the two positive units $u,u'$ in corresponding
polynomial sections with increment of index $j$ satisfy
\begin{equation}\label{sc:unitmove}
 \deg(u'u^{-1}-1)\ge j+J-D+r,\qquad
 \deg[C,u'u^{-1}]\ge j-D+r ,
\end{equation}
where $C$ is the repeated predecessor at $J$. The first inequality
is the monic reduction estimate just proved. For the second use
$[C,u'-u]=[C-M,u'-u]-[M'-M,u']$ and the inverse rule. Thus the
quotient is in the strict group by Lemma~\ref{align:membership}.
Its strict character times the old action on $u$ gives the new
action on $u'$. The perturbation pairs trivially with increments
of index $\ge D/2$. Hence this is a change of presentation of the
same character, preserving the middle normalization. The same
estimates with $r=0$ and $j\ge D/2$ justify the initial comparison
with the common sections in the strict and middle readings.

Here and below we use finite residue coordinates for principal
characters. For clarity we give the construction. In the perfect
coefficient ring take values in $W[1/p]/W$ before taking trace.
Extend a homomorphism from one grade to the next by the section
$v\mapsto1+[v]\varpi^i$. The value to assign on the section has
prescribed coboundary $g(v,w)$, a normalized symmetric two-cocycle.
For $\partial h(v,w)=h(v)+h(w)-h(v+w)$, put
$g_p(v)=\sum_{j=1}^{p-1}g(jv,v)$. Then $\partial g_p=pg$, by
adding $p$ copies in the commutative extension. Lift $g_p$ through
multiplication by $p$ and subtract the coboundary of this lift.
The remainder is killed by $p$ and has zero $p$-sum.

After clearing Frobenius denominators it suffices to solve the
last equation for a homogeneous polynomial cocycle of degree $n$.
Differentiation in the second argument gives
$c((v+w)^{n-1}-w^{n-1})$. For $p\nmid n$ subtract a multiple of
$\partial v^n$. For $p\mid n$, $n>p$, the coefficient of
$v^{n-p}w^{p-1}$ forces $c=0$, since
$\binom{n-1}{p-1}=1$ in the residue field. In degree $p$ the
exceptional divided binomial $((v+w)^p-v^p-w^p)/p$ has nonzero
$p$-sum. When both derivatives vanish divide exponents by $p$
and continue. This proves solvability. A prescribed character
after trace is obtained by the free correction $[bv]/p$, by trace
duality. Additivity before trace gives compatibility with norm on
every unramified extension. All these operations are regular on
the perfection and have bounded degree at bounded precision.

We also use the converse calculation. In an identity of trace
functions in free digits vanishing at the origin, group monomials
of the first coordinate by simultaneous Frobenius, applying inverse
Frobenius to coefficients. Distinct reduced exponent vectors have
disjoint Frobenius orbits over sufficiently large finite fields.
Indeed after clearing denominators the base-$p$ digits occupy a
fixed interval with some units digit nonzero. On a sufficiently
long digit circle the complementary gap determines the starting
position. Tracing and comparing polynomial coefficients therefore
detects each reduced coefficient separately. Subtract the lifted
Frobenius differences and repeat on successive Witt coordinates.
In particular an additive reading on one grade has a regular
linear trace coefficient, recovered in this manner. This proves
the regularity and norm assertions for all the coordinate choices.
Taking the successive free corrections equal to their values at
$X$ gives the asserted section.
\end{proof}

\subsection{Two exterior columns}\label{cy:ext}

We need a variation of \eqref{vp:variationeq} in which several
lines have the same initial polynomial. We give the details at
the repeated summand. All the fields of the defining sequences
in this calculation are totally ramified. The cut $t$ is in
ground valuation units and $H_t,J_t$ are as in \S\ref{vp:groups}.

\begin{lemma}\label{cy:mark}
Let $\beta$ be a common approximation of degree $k$ with
$0<t<Q_\beta$, and put $P=P_\beta$, $w=b_\beta-t$.
On $r$ copies with weights $iw$, $0\le i<r$, let $M$ be the
cyclic multiplication in the powers basis of
\eqref{align:powers}, with $\nu(M-\beta)\ge-t$.
In an irreducible unitary generic representation containing
$\chi_{M,t}$, the space of this character is irreducible under
$J_t$. The Whittaker functional for the power flag restricts to
a nonzero row on it, unique up to scalar for the upper intersection.
\end{lemma}

\begin{proof}
Put $\mathfrak j=\mathfrak j_t$, $\mathfrak h=\mathfrak h_t$,
$v$ equal to the first vector and $s_M=rw+t$. We first verify
\begin{equation}\label{cy:zero}
       Zv=0,\quad [M,Z]\in\mathfrak h^\perp
                         \quad\Longrightarrow\quad Z\in\mathfrak j
\end{equation}
and the assertion with the two lattices interchanged. Here
orthogonality is for the trace character. The commutator form
on weak increments $u,u'$ is
$\psi_F(\operatorname{tr}(M[u,u']))$. Indeed in the recursion
the centralizer pair gives determinant one for the old character,
the mixed terms vanish by \eqref{vp:weakcomm} for a positive
centralizer unit, and the preceding pair follows by induction.
For the perturbation cubic terms have degree $>t$. Thus
$[M,\mathfrak j]\subset\mathfrak h^\perp$ and conversely with
the lattices interchanged.

The map $Z\mapsto[M,Z]$ on $Zv=0$, modulo the last column, has
determinant a unit, since its successive columns are
$MZ_i-Z_{i+1}$ starting with $Z_0=0$. Its source and target
lattices have equal volumes. In fact $\mathfrak j v=X_{\ge t/2}$
on the underlying normed space $X$, and the last columns in
$\mathfrak h^\perp$ are $X_{\ge s_M-t/2}\otimes\ell_M$, where
$\ell_M$ takes the last coefficient. The bounds are sharp by
centralizer entries on the first and last lines and the perfect
last-coefficient pairing of \eqref{align:projection}. With
$F_0(a)=\lceil-a\rceil-\lceil a\rceil$, formula \eqref{vp:volume}
gives
\[
 \log_q(\operatorname{vol}\mathfrak j\operatorname{vol}\mathfrak h)
 =r^2k b_\beta+\sum_{i=0}^{r-1} F_0(k(i+1/2)t)
 =\log_q\frac{\operatorname{vol} X_{\ge t/2}}
                    {\operatorname{vol} X_{\ge s_M-t/2}} .
\]
For the first equality interchange the two indices in the first
ceiling, use $kb_\beta\in\mathbf Z$ and cancel the opposite
half-integers. The second follows by counting on the $r$ weights.
The strict bounds in the interchanged assertion give the same
quotient, by pairing indices $i,r-1-i$. This proves
\eqref{cy:zero}.

Suppose an upper unipotent $g$ intertwines $\chi_{M,t}$.
On the full index $t+$ use the intertwining formula in the
proof of Lemma~\ref{vp:distance}. The outside factors preserve
the value on centralizer increments of degree at least $t$ by
the calculation there. Write $d$ for the centralizer factor,
of least shift $a$. Test on $1+zd,1+dz$ for centralizer $z$
of degree at least $t-a$. The determinant parts agree, so by
trace duality the leading map of $d$ commutes with the graded
companion. This is the initial map of $g$. If $a<0$ it kills
the cyclic graded generator since $gv=v$, a contradiction.
Thus $g$ is a norm isometry by its determinant. Factoring the
outside terms as in Lemma~\ref{vp:distance} and using the
bimodule property, write $g=jn$ with $j\in J_t$ and
$n\in\mathcal R_t^\times$. Then $g$ normalizes the strict
group and preserves its character. Lemma~\ref{vp:weak} gives
$[M,n]\in\mathfrak h^\perp$ by the bimodule property.
Apply \eqref{cy:zero} to $n-j^{-1}$ to get $g\in J_t$.

The upper character on the strict intersection is the power
character by the block computation of Lemma~\ref{vp:row}.
The image of the weak upper intersection in $J_t/H_t$ meets
the radical of the commutator pairing trivially by the exchanged
form of \eqref{cy:zero}. Indeed a strictly upper increment kills
$v$. Hence every irreducible summand over $\chi_{M,t}$ contains
the prescribed upper character, by conjugation on the isotropic
image. The whole upper eigenspace injects into the twisted
coinvariants as in Lemma~\ref{dis:line}. The matrix coefficient
of a nonzero eigenvector against itself on the upper group is
supported on its weak intersection by the intertwining just
proved. Its twisted integral over any sufficiently large compact
subgroup is a positive multiple of the squared norm.
Whittaker uniqueness proves the assertions.
\end{proof}

\begin{lemma}\label{cy:exterior}
Let two rows have the common cyclic realization of
Lemma~\ref{cy:mark} at $t$, allowing different closing columns.
Write $M_i,R_i$ for their multiplications and monic polynomials,
$i=0,1$. Let $C_j$ be fixed full columns of degrees $n_j$ and
multiplications $D_j$, with polynomials $P_j$. Suppose they
separate strictly beyond $t$ on the common sequence. Put
$T_{ij}=P_j(M_i)$ and let $l_j$ be integers such that the
shifts of $T_{ij}^{l_j}$ sum to zero. Write
$W_i=\prod_j T_{ij}^{l_j}$. Then the primary part of the product
of the variations in the dual-second convention is
\begin{equation}\label{cy:formula}
\begin{split}
 \prod_j\left(\frac{\Gamma_F(M_1,D_j)}
                  {\Gamma_F(M_0,D_j)}\right)^{l_j}
 ={}& \psi_F\bigl(\textstyle\sum_j n_j l_j
                          \operatorname{tr}(M_1-M_0)\bigr)
      \frac{\theta_0(\langle W_0\rangle)}
           {\theta_1(\langle W_1\rangle)}\\
 &{}\cdot\prod_j \theta_{C_j}\bigl(R_1(D_j)/R_0(D_j)\bigr)^{l_j}.
\end{split}
\end{equation}
Here $\theta_i$ is the scalar action of positive polynomial
units on the initial space. In a rectangle with two columns of
the same degree and shift one removes the residue lifts separately
in each slot. For additive character $\psi_F(c\,\cdot)$ replace
$T_{ij}$ by $c^{-n_j}T_{ij}$ in the balance and leave the
conductor-one calculation on the right unchanged otherwise.
\end{lemma}

\begin{proof}
Write $\Delta_0=M_1-M_0$. At a subsequent cut $z$ before the
first change, its component into block $i$ gains
$(r-1-i)(z-t)$ in degree by \eqref{align:lastcol}. Thus it
has degree $\ge-t>-z$. The argument of
Theorem~\ref{vp:variation} iterates this estimate through the
subsequent changes. At each terminal cut the two relations are
coprime. For the first separation inside the old line they are
the nilpotent power of the old variable and a nonzero linear
translate of that variable. At a proper change use the powers
in the preceding variable. The row has the corresponding
power of its initial relation, since the closing perturbation
has disappeared. In particular at the immediate detector of
degree $d$ for a full line of degree $m$ the relations are
$(U^{m/d}-c_1)^r$ and $U$, $c_1\ne0$, since the weight has
order $m/d$ modulo $d^{-1}\mathbf Z$. The translations are
invertible in the graded algebras by coprimality. Going back
through the sequence as in \eqref{vp:trans}, take the quotient
by the image of the fine variable at each change. Its positive
powers gain strict excess going back. Hence on the initial blocks
the two row translations have the same scalar initial map
after the shift. The column quotient $R_1(D_j)/R_0(D_j)$ has
initial map one by the strict excess of the last-column difference.
These assertions concern the actual polynomials throughout.

Choose a rational cut $v$ strictly between $t$ and the first
of the separations and changes. Avoid equality at a centralizer
grade at $v/2$, and at the earlier weak indices in off-diagonal
slots. Only finitely many values are excluded, since the slopes
in the first condition are $1/2+i-j$, and in the second $i-j$
with $i\ne j$. At $v$ the last weak and strict centralizer
lattices agree. By the recursion the remaining weak quotient
is the sum of the diagonal old Heisenberg quotients, mutually
orthogonal with the usual nondegenerate pairings. Indeed the
off-diagonal bounds are strict and the perturbation is invisible
on products from the preceding layer. Thus the irreducible
weak representation over each strict character is unique, by
the Heisenberg argument. Put $l(1+x)=\psi_F(\operatorname{tr}
(\Delta_0 x))$. This is a character on $J_v$ and trivial on
upper unipotents there, since the difference has only a last
column. By Lemma~\ref{cy:mark} the representations at $v$
may be identified with twist $l$ and with the same Whittaker
row.

We spell out the projection used in this assertion. Let $e_z$
be normalized strict projection at $z$ and $\lambda$ the power
Whittaker functional. If $u$ belongs to the strict space at
$s<z$ on the sequence, then
\[
     \lambda\pi(h)u=\chi_{M,z}(h)\lambda(u)
            \quad(h\in H_z),\qquad \lambda(e_z u)=\lambda(u).
\]
Indeed factor $h$ successively by \eqref{vp:factor}, removing
upper factors on the left, and use agreement of the characters
on the intersections. This first gives occurrence at $v$.
On corresponding vectors $u_i$ there the row functions on
the terminal weak group differ by $l$, by the same weak
factorization. In removing an upper factor on the left the
identity $\Delta_0 g=\Delta_0$ for upper unipotent $g$ keeps
the same trace. Thus on the terminal weak group
\[
 \lambda_1\pi_1(g)e_{1,z}u_1
       =l(g)\lambda_0\pi_0(g)e_{0,z}u_0
\]
by averaging, since the twist cancels the change of projector
kernel. Each full translation normalizes the strict characters
by Lemma~\ref{vp:weak}, both at $v$ and at separation. Applying
the preceding evaluation to the translated vector gives
\[
   \lambda_i\pi_i(T_{ij}^{-1})e_{i,z}u_i
                   =\lambda_i\pi_i(T_{ij}^{-1})u_i .
\]
Only one terminal projection is used for this identity.

For two translations $T_i$ with the same shift and initial
map at $v$, the operators on the identified spaces differ by
a scalar $\alpha(T_1,T_0)$. Indeed for $g=T_1T_0^{-1}$ the
commutator with $M_0$ has degree $>-v$ since $T_1$ commutes
with $M_1$. The same holds with $\beta$ since $g-1$ has positive
degree. For $1+x\in J_v$ and $x'=T_0xT_0^{-1}$ the calculation
of Lemma~\ref{vp:scalar} gives
\[
 \operatorname{tr}\bigl((g^{-1}M_0g-M_0)x'
                           +\Delta_0 gx'g^{-1}\bigr)
                         =\operatorname{tr}(\Delta_0 x).
\]
Thus conjugation agrees by \eqref{vp:weakcomm}, and Schur's
lemma applies. Composition proves multiplicativity. A polynomial
unit of initial map one acts by a scalar by the same calculation
with one multiplication. If its initial map is one also at
$t$, this scalar is the original one, by projecting a vector of
nonzero Whittaker value from $t$ to $v$. In particular the
product of the $\alpha$'s with the prescribed exponents on
primary parts is
$\theta_1(\langle W_1\rangle)/\theta_0(\langle W_0\rangle)$,
since the remaining common initial map is a residue scalar.

The support and graph calculations \eqref{vp:support} and
\eqref{vp:forward}--\eqref{vp:reverse} apply with a single
column of degree $n_j$. To verify support, at least one
invertible terminal symbol supplies complete weight cycles in
\eqref{vp:volume}. Thus the volume product is exactly
$q^{-c_*}$ as in \eqref{vp:product}. This exhausts the norm
in \eqref{vp:norm}. For a unitary product on either side
factor the swap into the individual disjoint exchanges, using
Whittaker heredity and the same root measures. The conductors
add and there are no poles. In particular there is no factor
from extra copies of the fixed test.

The reverse graph uses the map $L'$ taking \emph{all} the row
powers to the corresponding powers on $D_j$, hence the same
map for both rows. The row factor at $1+xL'$ changes by
$\psi_F(\operatorname{tr}(\Delta_0 xL'))$, cancelling the
change of graph phase by rectangular trace. The column
translation $R_i(D_j)^{-1}$ is on the left of the weak action.
Remove its scalar quotient on the terminal column space, as
above. On the forward graph the change is
$\alpha(T_{1j},T_{0j})^{-1}$ by the translated projection.
Choose the common vector at $v$ outside the finitely many
kernels of the translated rows and a column vector of nonzero
Whittaker value. The functional equation now permits division.
The sign $\omega_{C_j}(-1)^{kr}$ cancels even at two. The monic
factor is the varying subleading coefficient with opposite
multiplicity $n_j$, as in \eqref{vp:variationeq}. Multiplying
gives \eqref{cy:formula}. Finally the determinant law on changing
the additive character contributes the ratio of moving central
characters on $c^{n_j}$, absorbed in the inverse translation
as stated.
\end{proof}

\section{Specialization at the first change}\label{eqr:critical}

We return to Lemma~\ref{eqr:detector}. Put $C=M_Z$, $K=F[C]$,
$P=P_C$ and $w=b_C-Q=-A/m$, with $A$ as in \eqref{eqr:detA}.
Use the character of $Z$ on the common approximation. For a
polynomial of degree below $m$ use the filtration
\[
    \nu\left(\sum_{j=0}^{n-1}h_jP^j\right)
        =\min_j\{v_K(h_j(C))+jw\},\qquad \deg h_j<d,
\]
in ground units. The $n$ offsets are distinct modulo
$d^{-1}\mathbf Z$. Fix a representative $v$ of degree below $d$
of a generator of the grade $nw$. For a monic relation $R$ of
degree $m$ write $s$ for the residue coefficient in
\[
           P^n-R\equiv [s]v\pmod{\nu>nw}.
\]
We call $s$ the return. We normalize $v$ so that $X$ has return
one. By Proposition~\ref{leading:local} and \eqref{eqr:swan},
two members of this ball agree on $G^a$ up to proportionality
precisely when their returns agree. The class of $Z$ has return zero.

\subsection{Coordinates at the change}

\begin{lemma}\label{eqr:criticalcoords}
Every such $R$ with $s\ne0$ gives a full simple realization with
a suitable field character. There are coordinates on these classes
given by the return, the digits of $P^n-R$ of weights $nw+i/m$,
$0<i\le J/2$, and the free principal character digits of indices
$0<i<J/2$. The choices can be made over the residue field and
used with unramified transfer. In particular if $R_1$ is the
polynomial of $X$, then
\[
                   R_s=P^n+[s](R_1-P^n)
\]
admits a family of principal characters regular on the perfected
line, taking at one the given character and at zero the character
$b\mapsto\theta_Z(b\bmod P)^n$ on the positive units of the
power algebra.
\end{lemma}
\begin{proof}
Use the basis of \eqref{align:powers}. For $s\ne0$ the graded
relation is binomial with invertible right side. The distinct
offsets show that the graded ring is a graded field.
Proposition~\ref{align:companion} applies. At zero we still
have filtered multiplication in $F[D]/(R)$, since reduction of
$P^n$ either increases degree or, for $R=P^n$, kills the term.
In all cases evaluation on $1$ shows that multiplication by an
element has precisely its filtered degree.

Write $M$ for multiplication by $D$. On increments $z$ of
degree $>Q/2$ the action is prescribed by \eqref{align:strict}.
Indeed $[C,z]=[C-M,z]$ has degree at least $\nu(z)-Q$, so
Lemma~\ref{align:membership} applies with $C$ repeated. For
$R=P^n$ the perturbation has trace zero against these increments
by triangularity and the old action is the product of the
diagonal actions. At a middle grade $J/2$, necessarily with
$p$ odd, choose the homogeneous quadratic refinement after
removing the preceding action as in \eqref{eqr:grade}. Thus
on a commuting grade the value on $x$ is given by the pairing
on $(x,x)$ to the power $-1/2$. A change of the linear character
there is represented by the last-column digit of weight
$nw+J/(2m)$ by \eqref{align:lastcol} and the perfect last-row
pairing of Lemma~\ref{rigid:weak}. The normalized middle
condition agrees with the diagonal action for $P^n$, since
the pairing on this polynomial grade vanishes. At a specified
nonzero endpoint take the corresponding normalized representative.

For fixed nonzero return the remaining changes of polynomial have
relative grade at least one. As in Lemma~\ref{sc:coordinates}
read the last-column changes in order at complementary indices
$J-i$, using the perfect pairing, until the middle has been
included. In fact the first change of relative grade $i<J/2$
has operator index $-J+i$ and, applied to the field grade
$J-i$, gives the trace of its last column against that grade.
The graded field has a single residue coordinate there and
the graded last row is nonzero. The remaining changes are
precisely the arbitrary field characters of index $<J/2$ by
the simple character recursion. A change of multiplication of
relative grade $r>J/2$ is absorbed by strict transport as in
\eqref{sc:unitmove}, where the two bounds for index $j>0$ are
now $j+r$ and $j-J+r$. These arguments include $J=1$, with
both lists empty.

We detail regularity, also for polynomial families with nilpotent
initial relation at zero. The strict prescription is a bounded
Witt trace in the coefficients. Indeed the old lattices are fixed.
Factor through their grades by fixed linear splittings, using
the determinant on centralizers and the linear trace at each
perturbation. The additional trace uses the companion matrix
itself. All operations on positive units, including inversion,
use only finitely many grades since the perturbation has degree
at least $-Q$. At a middle grade the homogeneous correction is
polynomial as well. To obtain a homomorphism before trace,
start at the common trivial depth, extend one grade at a time
by the symmetric cocycle calculation in
Lemma~\ref{sc:coordinates}, and on each prescribed grade correct
the trace by the linear coefficient of the discrepancy there.
Use the same polynomial sections on each fiber, including at zero.
They have invertible change of coordinates on every grade by
the distinct offsets. On the free grades interpolate the two
endpoint corrections in the residue coefficient. This gives
the indicated family. As before exact additivity before trace
gives compatibility with the norm, and all degrees are bounded
at fixed precision.
\end{proof}

\begin{lemma}\label{eqr:angular}
Let $I_s,I_{s'}$ be totally wild rows of degree $m$ with
distinct nonzero returns, and twist each by the same tame
character $\xi$ of $F^\times$. In the ratio of their factors
against $Z$, in that order, the multiplier on either side is
\[
                       \bar\xi((s/s')^d)^{-1},
\]
where $\bar\xi$ is the residue character. At an interior
index $D$ of \S\ref{eqr:coord}, against a column of label $t$,
the corresponding multiplier for labels $s,s'\ne t$ is
$\bar\xi(((s-t)/(s'-t))^m)^{-1}$.
\end{lemma}
\begin{proof}
Use Corollary~\ref{labels:translation} before passing to
primary parts. The multiplier for one row of multiplication
$M$ against a column of polynomial $P_0$ is
$\xi(\det P_0(M))^{-1}$. The valuations on the two rows
are equal. At the first change the graded action of $P$ is a
shift through $n$ positions, with closing block $s\bar v$
on the graded $K$-line. Thus the quotient of the determinants
has residue $(s/s')^d$. At an interior index $P_0(M)$ has
symbol $(s-t)\bar L$ on every grade, giving the second formula.
In degree one the same calculation is the character change
in the Tate integral. The arithmetic multipliers agree by
Proposition~\ref{eqr:full}, since the twist preserves the
wild orbits.
\end{proof}

\subsection{The compact action at zero}

\begin{lemma}\label{eqr:zeroproduct}
Let $I$ be a sum of full parameters of degrees $dr_i$, where
$r_i$ are powers of $p$ with $r_i\le n/p$ and $\sum_i r_i=n$,
each proportional to $Z$ on $G^a$.
On the split side the product admits the cyclic realization at
$Q$ with return zero, the homogeneous middle action when $J$
is even, and a scalar character on positive polynomial units.
In the coordinates of Lemma~\ref{eqr:criticalcoords} one may
discard all polynomial terms of relative grade $>J/2$ by strict
transport. The resulting data are compatible with unramified
lifting, taking the sum of the components over the new field.
\end{lemma}
\begin{proof}
Let $R_i$ be the actual polynomials of the terms, in common
powers at $Q$. The contact with $Z$ is strictly below $Q$.
Thus the initial relation of $R_i$ is $P^{r_i}$. Indeed, on
moving out to $Q$ the closing column acquires strictly positive
relative degree. At intervening changes use the filtration by
powers of the next relation as in Proposition~\ref{eqr:exterior}.
Use $R_*=\prod_i R_i$ and in block $i$ multiply the powers
basis by $\prod_{j<i}R_j$. This is a filtered triangular change
with initial map one, shifting each block by the weights of the
preceding relations. The multiplication is now block lower
triangular. The section on the lower parabolic times the strict
group with the given diagonal vectors has the requisite strict
character. In fact the strictly lower entries pair trivially
with the block lower triangular perturbation, and on diagonal
blocks one has the characters projected to $Q$. The section
exists by the intersection calculation of Lemma~\ref{eqr:cut}.
Thus Lemma~\ref{cy:mark} gives the irreducible space and marking.
We use here normalized induction of unitary cuspidals, including
repetitions.

If $J$ is even then $p$ is odd. On the new grade the radical
in \eqref{eqr:grade} is the homogeneous centralizer of the
nilpotent shift. It is spanned, up to the required power of
a $K$-prime, by its $h$-th power, $h=(n-1)/2$. Indeed the
offset advances by $h$ since $-hJ\equiv J/2\bmod n$.
As $r_i\le n/p\le h$, every entry goes strictly to a later
parabolic block. Lift it in those rectangles. Evaluation at
the identity of the section is unchanged by these unipotents.
The removed determinant, linear trace and quadratic correction
are trivial there. This gives exactly the normalized action
on the radical, since it acts by scalars.

A positive polynomial unit acts by a scalar by the same
commutator calculation as in Lemma~\ref{eqr:cut}. It preserves
the strict character, acts trivially after removal of the
linear perturbation on the old weak module and centralizes
the new module, since it centralizes the multiplication and
has initial map one. For $R_*$ read the scalar on the section.
It is the product of the diagonal evaluations. The positive
excess persists on the original field lines, by reversing the
projection through each nilpotent quotient as in the proof of
Lemma~\ref{cy:exterior}. Equivalently translate the individual
vectors before projecting. Under unramified extension split
each term according to the residue embeddings. By
Theorem~\ref{eqr:orientation} the polynomial product is
unchanged and the principal readings are the norm lifts,
taken separately on the component fields. Their product is
the norm reading on the algebra, by triangular evaluation.
Finally a change beyond the closed half leaves both the
strict character and the removed weak action unchanged by
\eqref{align:lastcol}. On corresponding positive units the
change is in the strict group by the estimates at the end
of Lemma~\ref{eqr:criticalcoords}. Its action therefore also
commutes with the unramified lift. This proves the assertion.
\end{proof}

\subsection{Variation against two tests}

We may assume that $|k_F|>2$ and that $-1$ is a square in
$k_F$ by Proposition~\ref{eqr:power}. Let $T$ be a full test
of return $t\ne0$ at $Q$. All representatives at this cut
are taken with the middle normalization of
Lemma~\ref{eqr:criticalcoords}. Write $V$ for a totally wild test
of degree $e$ with contact strictly greater than $Q$ with $Z$.
Put $B=\Sw_F(Z\otimes V^\vee)$. In the formulas below denote
the multiplication, polynomial and principal character of an
entry $L$ by $M_L,P_L,\theta_L$. On a sum as in
Lemma~\ref{eqr:zeroproduct} take the compact data of that lemma.

\begin{lemma}\label{eqr:mixed}
Let $I_0,I_1$ be two full rows of degree $m$ with nonzero
returns different from $t$, allowing either to be replaced by
the sum of Lemma~\ref{eqr:zeroproduct}. Put
\[
 R_L=\frac{G_F(I_1,L)}{G_F(I_0,L)},\quad
 W_i=P_V(M_{I_i})^A/P_T(M_{I_i})^B,\quad
 D_L=P_{I_1}(M_L)/P_{I_0}(M_L).
\]
On the split side
\[
\begin{split}
 R_V^A R_T^{-B}
 &\doteq M_F(M_{I_1},M_{I_0})^{eA-mB}
       \frac{\theta_{I_0}(\langle W_0\rangle)}
            {\theta_{I_1}(\langle W_1\rangle)}\\
 &\qquad{}\cdot
     \theta_V(\langle D_V\rangle)^A
     \theta_T(\langle D_T\rangle)^{-B}.
\end{split}
\]
For two tests $T_1,T_0$ of return $t$, the same formula
holds with $(V,T)=(T_1,T_0)$ and both exponents $A,B$
replaced by one. Moreover, on an unramified extension of
$p$-power degree $b>1$, if the two returns have degree $b$
and the columns are lifted from the ground field, the
arithmetic and split values of $R_V^A R_T^{-B}$ agree in
the phase quotient, provided $e\le m$.
\end{lemma}
\begin{proof}
On the moving space the two shifts are $-B/d$ and $nw=-A/d$.
In fact the constant block $P_V(C)$ has valuation $-B/d$
by the conductor formula, and all other terms have strictly
higher degree by the strict separation. To see this, take
the quotient by the image of the nilpotent shift on moving
inwards from the separating depth. The constant term acts
invertibly after shift on this quotient, and each positive
power gains strictly on decreasing the depth. At a change
use the powers filtration as in Lemma~\ref{cy:exterior}.
The second assertion about shifts follows at once from
the distinct returns.

For full entries apply Lemma~\ref{eqr:packets} with $b=1$.
For a sum the graph against $T$ still has a scalar initial
translation after shift, now with return difference $-t$.
The preceding linear and determinant terms cancel in exactly
the same way. The only extra input in the middle integral is
the radical character. It is normalized by
Lemma~\ref{eqr:zeroproduct}, so the symmetrization and
conjugation by a square root of $-1$ give the same phase
calculation. Against $V$ use the projection in
Lemma~\ref{cy:exterior}. On a given moving row use the same
polynomial lift of a $K$-prime for both translations. Before
removing the residues its exponent is $-AB+BA=0$.
The remaining initial action is a ground residue scalar,
and a lift of this scalar has order prime to $p$. The
principal reading is therefore the one on positive polynomial
units even on the sum. The opposite readings are the indicated
polynomial quotients. The monic factor in \eqref{rigid:J}
has exponent $eA-mB$. This also proves the assertion for two
tests of the same return, with equal shifts and opposite
weights $1,-1$.

For the last assertion induce the two rows to $F$. They are
irreducible of degree $mb$ by the degree of their returns.
The arithmetic ratios transfer by induction in dimension
zero with the trace character. On the split side apply
Lemma~\ref{eqr:packets} with the given $b$. The moving
unit is the same on the selected interior. The reverse
arguments are its corresponding polynomial quotients on
the fixed columns, combined by the norm, because each
induced polynomial is the product of the conjugate
polynomials. The subleading difference passes by trace,
with unchanged exponent $eA-mB$. Thus the two mixed
products transfer in the phase quotient. Both comparisons
over $F$ are unequal, as required.
\end{proof}

\subsection{The arithmetic variation}

Put $U=G^a$, $H=G^{a+}$ and let $\alpha$ be a constituent of
$Z|_H$, of multiplicity $b$. We work after a tame extension of
degree prime to $p$ as in Proposition~\ref{eqr:power}, using
the letters $X,Z,a,J,A$ for the resulting data. We may enlarge
the residue field by degree prime to $p$ to have more than two
elements and, for odd $p$, a square root of $-1$.

\begin{lemma}\label{eqr:criticalfamily}
After such an extension there is a family $Y_x$ of degree $m$,
defined on wild classes over the algebraic residue field,
commuting with unramified restriction. We have $Y_1=X$ and
for $x\ne0$ the representations are totally wild with
$Y_x|_H=nZ|_H$ and return
\[
 s(x)=
 \begin{cases}
       x^{1/\dim\alpha}&(b<d),\\
       x^n&(b=d).
 \end{cases}
\]
At zero $Y_0|_U=nZ|_U$, and each constituent of $Y_0$ has
degree $rd$, with $r$ a power of $p$ at most $n/p$.
These assertions hold over every unramified extension.
\end{lemma}
\begin{proof}
First suppose $b<d$. Use Lemmas~\ref{eqr:mult} and
\ref{eqr:prepare}, writing $L$ for the stabilizer field of
$\alpha$, $l=[L:F]$. Thus
\[
 I(\Pi)=\Ind_{L/F}(A_0\otimes\Pi),\qquad
       Z=I(\rho),\quad X=I(\Pi_1),\quad
       \dim\rho=b,\quad\dim\Pi_1=N=nb<m.
\]
By Lemma~\ref{eqr:least}, $U$ fixes the isotypic projectors
and centralizes the full matrix algebra on each multiplicity
space of $Z|_H$. Hence $G_L^y=U$, $G_L^{y+}=H$ for
$y=\Psi_{L/F}(a)$, and $\rho$ is scalar on $U$. The two
representations $\Pi_1\otimes\rho^\vee$ and
$\operatorname{End}\rho$ induce respectively to
$(X\otimes Z^\vee)^H$ and $(\operatorname{End}Z)^H$.
Indeed the common $H$-type on each block leaves just the
identity on its irreducible factor. The first tensor has
sole break $y$, and induction of the virtual difference of
dimension zero gives
\[
       Nb y=\Sw_L(\Pi_1\otimes\rho^\vee)
                  =J+n\Sw_L(\operatorname{End}\rho).
\]
In particular $\operatorname{den}(y)=Nb$.

No irreducible of smaller degree than $N$ meets $\Pi_1$ on
$U$, since its tensor with $\rho^\vee$ would have sole break $y$
in dimension less than $Nb$. Nor can one of degree less
than $b$ meet $\rho$ on $H$, by the same argument with
$\Pi_1^\vee$, using the first exclusion on $U$.
Thus the first smaller separation of $\Pi_1$ is $y$.
Indeed a smaller separation would give a smaller test
meeting $\Pi_1$ on $U$, and a larger one is excluded by
$\rho$ and Lemma~\ref{eqr:detector}. The immediate predecessor
has degree $b$. For its own first smaller separation, if
defined, is strictly larger than $y$ by \eqref{eqr:det}
and the strict increase of critical depths. Hence $\rho$,
which agrees proportionally with it on $H$, cannot have
smaller degree. We can use $\rho$ itself as predecessor by
the common truncation criterion. Its index on the large
line is $J$ by \eqref{eqr:detA}.

Apply Lemma~\ref{eqr:criticalcoords} over $L$ with return
$x$ and take arithmetic inverses $\Pi_x$, putting
$\Pi_0=n\rho$. Then $Y_x=I(\Pi_x)$ has the required
restrictions and degree, with $Y_0=nZ$. Indeed $\Pi_x|_H$
is the common scalar, and for $x\ne0$ its restriction to
$U$ is disjoint from $\rho|_U$. The latter disjointness
persists on inducing, by taking $H$-intertwiners on each
block.

Now suppose $b=d$, allowing $d=1$. Both $Z$ and $X$ are
scalar on $U$ by Lemma~\ref{eqr:least}, and
$md a=A$ is prime to $p$. After unramified twists and
restriction to the inverse image of a Sylow $p$-subgroup
of their joint finite image, take a monomial realization
of $X$. Stop a chain of index-$p$ steps to the line stabilizer
at index $n$. This gives
\[
 [L:F]=n,\qquad I(\Pi)=\Ind_{L/F}\Pi,\qquad
       X=I(\Pi_1),\qquad \Pi_0=Z|_{W_L}.
\]
The extension is totally ramified by wild transitivity.
The permutation representation on its embeddings occurs
in $\operatorname{End}X$ by the block projectors. Its last
break is strictly less than $a$. Put
\[
 y=\Psi_{L/F}(a)=na-w_{L/F},\qquad
 c=d^2y=A-d^2w_{L/F}.
\]
Again $G_L^y=U$, $G_L^{y+}=H$. The two degree-$d$ rows
$\Pi_1,\Pi_0$ have distinct scalar characters on $U$
and the same one on $H$. Their tensor with the second
factor dualized has sole break $y$. For $d>1$ we have
$p\nmid c$, so both rows are totally wild by the denominator
argument of Lemma~\ref{eqr:least}.

No smaller test meets this scalar on $H$. Indeed for any
such test the whole restriction to $H$ is scalar by normality. Its
constituents on wild inertia are scalar on $U$, since the
commutators of $U$ with wild inertia over $F$ belong to
$H$ and are killed by the character of $Z$ there.
Tensor one such constituent with the dual of whichever
of $\Pi_1,\Pi_0$ has different scalar. To apply integrality
one may first pass to the inverse image of wild inertia
in a common finite quotient, after unramified twists.
The tame ramification index leaves the denominator $d^2$
unchanged, a contradiction. Thus for $d>1$ the separation
$y$ is strictly below the first smaller separation at $\Pi_0$.
The index on its full line is
\[
             j=d_{\Pi_0}(y)=c-\Sw_L(\operatorname{End}\Pi_0)
\]
by \eqref{eqr:distance}. In particular $j$ is a positive
integer. For $d=1$ take $j=y$, with no condition on $c$
modulo $p$.

Use Lemma~\ref{sc:coordinates} at $j$, taking the leading
label to be $x$, normalized to be one at $\Pi_1$. Interpolate
the other free digits between the two prescribed sets of
values. In degree one use the same construction on the
principal character through index $j$, starting with the
fixed character at higher indices. This gives the family
$\Pi_x$ by arithmetic inversion. Its character on $U$
is invariant under wild inertia over $F$ by the commutator
calculation just made. Since wild inertia acts transitively
on the embeddings, $Y_x=I(\Pi_x)$ has the same scalar on
$U$. For $x\ne0$, $Y_x\otimes Z^\vee$ has sole break $a$
of denominator $md$, proving total wildness. At zero we get
\[
                    Y_0=Z\otimes\Ind_{L/F}\mathbf1 .
\]
The permutation contains the trivial line, so each constituent
has degree at most $n/p$ since the degrees are powers of $p$.
Each tensor constituent then has degree at most $m/p$ and
is still of $p$-power degree. Tensoring with $X^\vee$ and
using the denominator $md$ proves divisibility by $d$.

It remains to identify the two returns. Compare nonzero
$x,x'$ against $Z$ before and after twisting the moving
entry by a residue character of $F^\times$. On the upper
split side the ratio of the two angular determinants is
$(s(x)/s(x'))^d$ by Lemma~\ref{eqr:angular}.
Below, dimension-zero induction gives the comparison against
$Z'=A_0^\vee\otimes Z|_{W_L}$, taking $A_0=\mathbf1$ in
the second case. For $b<d$ its matching part is $\rho$,
by Lemma~\ref{eqr:mult}. The other terms are disjoint
already on $H$, so their translations have constant initial
map by the strict inequality of separations, as in
Proposition~\ref{eqr:exterior}. For $b=d$ the only term is
$\Pi_0$. The two lower angular ratios are therefore
$(x/x')^b$ and $(x/x')^d$, respectively, by the two
calculations of Lemma~\ref{eqr:angular}.
In rank one this is the leading coefficient in the Tate
sum. The trace-character correction has fixed angular
ratio under this twist. Pullback by norm supplies the
power $[L:F]$. All these comparisons are unequal or of
smaller equal degree. Separation by residue characters
gives
\[
               (s(x)/s(x'))^d=(x/x')^{b[L:F]}.
\]
As $s(1)=1$, this proves both claims. The construction
commutes on wild classes with extension of constants by
the norm rule on the compact coordinates and restriction
of the induction, since $L/F$ is totally ramified.
\end{proof}

\begin{proposition}\label{eqr:criticalarith}
Let $T$ be totally wild of degree $m$ with $T|_H=nZ|_H$ and
nonzero return $t$. Let $V$ be totally wild of $p$-power degree,
disjoint from $Z$ on $H$. Put
\[
          R_W=\frac{e_F(Y_x,W)}{e_F(Y_{x'},W)},\qquad
          B=\Sw_F(Z\otimes V^\vee).
\]
Use the same notation for tests $T_i$ of returns $t_i$.
The primary parts of
\[
             R_{T_1}/R_{T_0},\qquad R_V^A R_T^{-B}
\]
are differences at $x,x'$ of bounded rational Witt traces on
the perfected line. The only possible finite poles are over the
indicated returns, $s(x)=t_i$ or $s(x)=t$, respectively.
At zero these are the values for the actual sum $Y_0$.
The assertions hold over any residue field of definition
of the tests and on all its finite extensions, with compatible
trace expressions. The bounds for the first quotient are uniform
in the tests. In particular one may take $t_1=t_0$ outside the
ground residue field in an extension of degree $p$, and evaluate
at every ground point by unramified lifting.
\end{proposition}

\begin{proof}
Keep $I,L,\Pi_x$ of the preceding proof and put
$W'=A_0^\vee\otimes W|_{W_L}$, again with $A_0=\mathbf1$
in the second case. By \eqref{eqr:ind}, also for the sums
at zero,
\[
               R_W=r_{W'},\qquad
       r_D=\frac{e_L(\Pi_x,D)}{e_L(\Pi_{x'},D)} .
\]
We use $r_D$ also over the unramified extension $L_h/L$ of
degree $h$, with both rows restricted and with the trace
additive character. By Lemma~\ref{eqr:prepare} we can compute
$r_{W'}$ as the product of $r_D$ for totally wild columns $D$
over such fields, by dimension-zero induction. For $b=d$ the
same proof applies with just the finite permutation action.
The moving rank is strictly less than $m$, hence every factor
can be computed on the split side. At a sum this follows
term by term.

Off the indicated returns the exponents on a free unramified
twist of $Y_x$ are $nA$ against $T$ and $nB$ against $V$,
including at zero. Indeed the two tensors have the same
invariant dimensions as $nZ\otimes T^\vee$ and
$nZ\otimes V^\vee$, respectively, by disjointness up to
separation and proportionality thereafter. For a lower
column $D$ put
\[
    a_D=\Sw_{L_h}(\Pi_x\otimes D^\vee)
                +w_{L/F}(\dim\Pi_x)\dim D .
\]
These numbers are independent of the moving point off the
collisions, as will also follow below. The sums $\sum_D h a_D$
are $nA,nB$ respectively. This follows by twisting the induction
identity before taking the variation, since $L/F$ is totally
ramified and the further unramified restriction raises the
twist parameter to the power $h$. For a fixed ground reference
$D_0$ with constant exponent we have
\begin{equation}\label{eqr:refpower}
                 r_{(D_0)_{L_h}}=r_{D_0}^h .
\end{equation}
Indeed induce back the virtual tensor difference. Each
unramified twist in the permutation contributes the same
ratio since the exponents agree.

We specify the calculation of the primary phases. In a
conductor-one calculation write $M_x,F_x$ for multiplication
and polynomial on the lower moving line, and $M_D,F_D$ for
a fixed column. For its trace additive character choose
$\psi_L^0(c_0\,\cdot)$ with $\psi_L^0$ of conductor one and
$v_L(c_0)=w_{L/F}$. In the inverse translation on the row
use
\[
                        c_0^{-\dim D} F_D(M_x)
\]
by the determinant law. The column part of the correction
cancels. With integer weights making the total exponent zero
the inverse translations multiply to a unit. The remaining
terms are the inverse principal reading of this product on
the row, the direct principal readings of $F_x(M_D)$ relative
to the baseline on the columns and the monic term
\[
        \psi_L^0\bigl((\dim D)\operatorname{tr}(M_x-M_{x'})\bigr)
\]
per column with its weight. Here all three prescriptions are
taken over the field of calculation, removing the Teichm\"uller
lifts of residue units. A weak average at equality must be
retained. We verify the use of these rules in the two cases.

Suppose $b<d$. For each $T$ the matching term of $T'$ is
a single column $Q$ of degree $N$ with return
$\tau=s^{-1}(t)$, by Lemma~\ref{eqr:mult} and the return
calculation, which applies to any two nonzero points.
The complement and all of $V'$ are disjoint from the
moving scalar on $H$. Put
\[
      L_0=J+n\Sw_L(\operatorname{End}\rho)+w_{L/F}Nb .
\]
Then $p\nmid L_0$ and $a_Q=nL_0$, by comparison at the
first cut also with $n\rho$. Each disjoint column $D$
satisfies
\[
        a_D=n\bigl(\Sw_{L_h}(\rho\otimes D^\vee)
                              +w_{L/F}b\dim D\bigr),
\]
since it separates strictly above $y$. In a product with
either set of weights in the assertion use one of the
matching columns, say $Q$, as reference. For every term
over $L_h$ form
\[
                 r_D^{L_0}\,r_{Q_{L_h}}^{-a_D/n}.
\]
These are integer exponents. In particular the power of
the reference is $-L_0$ for another matching column.
By \eqref{eqr:refpower} the compensating powers cancel in
the weighted product. It suffices to invert $L_0$ on the
primary part.

Here the common preceding prime is that of the $\rho$-line.
Each occurrence has unramified exponent $n$ by determinant
valuation, including on the triangular product. Thus each
displayed balance has zero shift on that line. Apply the calculation of
Lemma~\ref{eqr:mixed} over $L_h$ with $n$ positions and
predecessor $\rho$. For a disjoint $D$ the two shifts in
units of the preceding prime, including the factors
$c_0^{-\dim D}$ and $c_0^{-N}$, are $-a_D/n,-L_0$.
For two matching columns the shifts are both $-L_0$.
Here the two fixed returns may differ. Indeed in the proof
of that lemma each graph is evaluated separately and the
two row translations need only have the same shift and
scalar initial maps. For a matching column the initial map
is the fixed generator times $x-\tau$, the opposite map
having the reversed difference. This holds even on the
nilpotent relation at zero. The preceding operators therefore
cancel with the indicated weights, leaving the prescribed
principal readings. At zero we obtain the $n$ diagonal
readings on $\rho$. At two $J$ is odd.

Filtered division now inverts only fixed nonzero coefficients
and the indicated return differences. This is so even at
zero since it is the shifted translations that are inverted,
and their initial maps are invertible on the whole chain.
Lemma~\ref{eqr:criticalcoords} therefore gives the assertion
in this case.

Suppose next $b=d$, and put $\tau=s^{-1}(t)$. On $U$ we
have $T|_U=n\Pi_\tau|_U$. Every totally wild column $D$
of its restriction over $L_h$ has dimension $rd$.
Indeed tensor with a lower point of label different from
$\tau$. The sole break $y$ has denominator $d^2$, proving
divisibility, which is automatic in degree one. Thus
$\sum_D hr=n$ and $a_D=rA$. We first treat
\[
                        r_D/r_{(\Pi_\tau)_{L_h}}^r .
\]
For $r=1$ use Lemma~\ref{eqr:contact} for the two fixed
columns of the same label. The equal shifts cancel on
the moving space. In both directions the shifted initial
coefficient is proportional to $x-\tau$. At a middle grade the normalized weak average in that lemma
is used inversely. In odd characteristic its homogeneous
quadratic phase has order prime to $p$. At two put $b_1,b_2$
for the two polar coefficients, $b_1+b_2$ proportional to
$x-\tau$. For the normalized refinements of
Lemma~\ref{sc:coordinates}, scaling the summation variable
gives, with $\beta=\sqrt{b_2/(b_1+b_2)}$,
\[
 \frac{Q_0((1+\beta)z)}{Q_0(\beta z)}
     =Q_0(z)(-1)^{\operatorname{tr}(\sqrt\beta\,z)} .
\]
This is Witt addition. Translation contributes
$Q_0(\sqrt\beta)^{-1}$ to the average, and the remaining
constant average cancels in the variation. An additional
linear character merely translates by the vector dual to
its coefficient under the same nondegenerate polar form.
This gives bounded Witt readings with the stated pole.
The same calculation is the one-dimensional stationary
sum if $d=1$.

For $r>1$ let $u_0$ be the separation of $D$ and $\Pi_\tau$
over $L_h$. It is strictly less than $y$, since both have
the same scalar on $U$. By \eqref{eqr:distance},
\[
 d_{\Pi_\tau}(u_0)
      =r^{-1}\Sw_{L_h}(D\otimes\Pi_\tau^\vee)
                  -\Sw_{L_h}(\operatorname{End}\Pi_\tau)
      \le j-1/r .
\]
Indeed the left side is strictly less than $j$ and belongs
to $r^{-1}\mathbf Z$. Choose a cut strictly between
$(j-1/r)/d$ and $j/d$ in ground valuation units on the
split side. The full line of $\Pi_\tau$ persists there.
By the truncation criterion the powers spaces of $D$ and
$r\Pi_\tau$ have the common strict approximation with
nilpotent initial relation at this cut. Explicitly, follow
the power flags out to the cut by \eqref{vp:factor}.
In powers of $F_{\Pi_\tau}$ the two monic relations agree
to strictly higher weight than the monic weight, since
their separation in these units is $d_{\Pi_\tau}(u_0)/d$.
The difference is a strict last-column perturbation by
\eqref{align:lastcol}.

Apply Lemma~\ref{cy:exterior} with these two large rows and
the two smaller columns $\Pi_x,\Pi_{x'}$, interchanging
the arguments by duality. The determinant signs cancel in
this rectangle. The volume calculation uses separation
$j/d$, strictly greater than the intermediate cut.
On each large row $F_x$ after its shift has the same
initial scalar proportional to $x-\tau$ on all positions,
since the image of $F_{\Pi_\tau}$ has strictly greater
weight there. On the small row the quotient of the large
polynomials has initial value one by the same inequality.
Thus the variation uses only principal values on fixed
large rows and on the given regular smaller family.
The divided coefficients invert only $x-\tau$ besides
constants, and the changes of additive character cancel.
This proves regularity of the displayed quotient for
all $r$, including its value when a moving argument is zero.
Multiplying over the orbit fields and using
\eqref{eqr:refpower} gives the same assertion for
$R_T r_{\Pi_\tau}^{-n}$.

To combine this calculation with disjoint columns take
for $\rho$ the immediate smaller test of $\Pi_0$ if $d>1$.
It separates strictly above $y$ and
\[
     L_0=\Sw_L(\Pi_0\otimes\rho^\vee)+w_{L/F}d\dim\rho
\]
is prime to $p$ by \eqref{eqr:detA}. If $d=1$ use instead
a character of depth $q_0$ greater than $y$ and the depth
of $\Pi_0$, chosen so that $L_0=q_0+w_{L/F}$ is prime to
$p$. Since $a_{\Pi_\tau}=A$, the product
\[
                  r_{\Pi_\tau}^{L_0} r_\rho^{-A}
\]
is regular off $\tau$ in the asserted sense. Indeed apply
Lemma~\ref{eqr:contact} with the disjoint column $\rho$,
taking a further ratio between moving points. The two
translations at contact and the weak average are as in
the case $r=1$. For conductor one this is exactly the
balance in that lemma. For the trace additive character
the additional scalar $c_0^{-\dim D}$ in each inverse
translation gives precisely the indicated change of
exponents. In rank one one can equally use the central
correction there and cancel the prime by the disjoint
character. There is no condition on $c$ modulo $p$.

For $V$ every column $D$ of $V'$ is disjoint on $H$.
The variation $r_D^{L_0} r_{\rho_{L_h}}^{-a_D}$ is regular
on the entire finite line by \eqref{vp:variationeq},
since both separations are strictly greater than $j/d$
and the corrected translations have total shift zero.
In particular the initial maps are constant. The principal
readings in both calculations are regular by
Lemma~\ref{sc:coordinates}. Combining over the orbit
fields we have obtained the trace expressions for
\[
            R_T^{L_0}r_\rho^{-nA},\qquad
            R_V^{L_0}r_\rho^{-nB}.
\]
Divide two of the first expressions, or raise the second
to $A$ and the first to $-B$ and multiply. Inverting
$L_0$ proves the two assertions with the stated weights.

Finally the trace over each orbit field sums the conjugate
coefficients of the Witt expression with the variable fixed.
After a further extension of degree $f$ an orbit of length
$h$ gives $(f,h)$ terms of relative degree $h/(f,h)$,
hence the same sum. This uses the norm on principal units
in Proposition~\ref{align:lift} and trace transitivity
for the monic term. The finite operations above have
bounded length and degree at fixed rank, depth and precision.
For the tests of return $t$ the ranks and orbit lengths
are bounded by the fixed dimensions. The depths are bounded
as well since the restriction above $a$ and the extra
factor $A_0$ are fixed. Thus the bounds are independent
of their remaining digits and of the residue stage.
\end{proof}

\subsection{Recovery of the upper characters}

\begin{proposition}\label{eqr:upper}
The compact coordinates at $Q$ of the family $Y_x$ in
Lemma~\ref{eqr:criticalfamily}, including the sum at zero,
are regular on the perfected affine line.
\end{proposition}
\begin{proof}
The constituents at zero are full. Indeed in the second case
of Lemma~\ref{eqr:criticalfamily} the finite image is a
$p$-group. Inertia then acts through wild inertia and each
inertia constituent extends to its stabilizer, since the
quotient is cyclic. In the first case the terms are copies
of $Z$. Choose the data of Lemma~\ref{eqr:zeroproduct} at
zero, and the normalized representatives of
Lemma~\ref{eqr:criticalcoords} elsewhere. Use fixed sections
of the grades over $k=k_F$, with higher terms discarded.
Make these choices on each Frobenius orbit by lifting from
its field of definition. This is possible on classes by
Theorem~\ref{eqr:orientation}. Only principal readings and
polynomials will be used.

Let $k'/k$ be any sufficiently large finite extension, $l/k'$
of degree $p$, and $t\in l\setminus k'$. Over the corresponding
unramified fields take two tests $T_1,T_0$ of return $t$.
The arithmetic and split values of
\[
           \frac{G(Y_x,T_1)}{G(Y_x,T_0)}
           \frac{G(Y_0,T_0)}{G(Y_0,T_1)},\qquad x\in k',
\]
agree over the field with residue field $l$. In fact for
$x\ne0$ use Proposition~\ref{eqr:residue}(ii) in the other
order, since $s(x)\in k'^\times$. At zero every comparison
is unequal. The arithmetic value in the phase quotient is
a bounded Witt trace with possible finite poles only above
$s=t$ by Proposition~\ref{eqr:criticalarith}. On the split
side use the equal-shift formula of Lemma~\ref{eqr:mixed}.

First read the polynomial. Suppose its digits before relative
grade $i$, $0<i\le J/2$, have been obtained, and write $f(x)$
for the next digit. At fixed multiplication $M_T$ change the
test character by a character through index $i$ with arbitrary
coefficient there. For $2i<J$ the only varying reading involving
the unknown digit is evaluation by this character on the
principal part of $P_{Y_x}(M_T)$. The initial term before
removal of the residue is $(t-s(x))v$. For $2i=J$ use two
opposite changes on the same multiplication starting with the
normalized test. For these two unnormalized realizations use
the integrals in the proof of Lemma~\ref{eqr:packets} before
removing the weak factor. The ratio gives the same reading with twice
the coefficient. Indeed after symmetrization of
\eqref{eqr:grade} the two linear characters on the test radical
are interchanged by negation. Simultaneous negation on both
grades preserves the cocycles, the graph, the upper markings
and the normalized radical of the row, including at zero.
The initial translations are scalar after shift. Hence the
two weak proportionality factors are equal before taking
primary parts. Here two is invertible.

The grade section evaluated on the test has nonzero initial
coefficient by distinctness of the offsets. Absorbing this
constant and the sign into $z$, we have obtained readings
\[
              \operatorname{tr}_l\frac{z f(x)}{s(x)-t},
                       \qquad z\in l,
\]
by bounded Witt traces up to constants. Indeed terms of lower
index use the already known polynomial digits and a fixed
test character. Filtered division after shift inverts only
$t-s(x)$, and the bounds are uniform in the coefficients of
the test by the finite grade calculation of
Lemma~\ref{eqr:criticalcoords}. The monic terms in the
two-test ratio cancel. Apply Lemma~\ref{eqr:outsidepole}.
This proves regularity through the closed half.

Now descend through the free character grades $0<i<J/2$.
Extend the known character by one grade by the cocycle
calculation. Its quotient from the actual action is a
linear character on the grade, say of coefficient $f(x)$.
Change the test polynomial at relative grade $i$ by an
arbitrary coefficient, choosing permitted characters.
In the moving space the argument is now
\[
              1+\frac{(P_{T_1}-P_{T_0})(M_{Y_x})}
                            {P_{T_0}(M_{Y_x})}.
\]
At grade $i$ its coefficient is an arbitrary multiple of
$1/(s(x)-t)$, with multiplier independent of $x$. Indeed
the sections for $nw+i/m$ and $i/m$ use the same power of
$P$, since $nw\in d^{-1}\mathbf Z$. Their quotient on the
grade is $v$ times a nonzero ground scalar. This argument
works without inverting the symbol of $P$ at zero.
The reverse evaluations are now known and the trial
extension is regular. We may therefore apply
Lemma~\ref{eqr:outsidepole} again, completing the descent.
\end{proof}

\begin{theorem}\label{eqr:far}
Let $X,Y$ be totally wild of degree $m$ with distinct wild
restrictions and separation $u$. If $u\ge\min(a(X),a(Y))$,
then $E_F(X,Y)=1$.
\end{theorem}
\begin{proof}
Work first at $a=a(X)$, after the extensions permitted in
Lemma~\ref{eqr:criticalfamily}. In Lemma~\ref{eqr:mixed}
take $t\ne0,1$ and $e\le m$. Compare $Y_x$ with $Y_0$.
The quotient of the two values of $R_V^A R_T^{-B}$ in the
phase quotient is an absolute Witt trace on the perfected line
away from $s(x)=t$, by Propositions~\ref{eqr:criticalarith}
and \ref{eqr:upper}. In fact on the split side we only invert
the leading differences at $Q$ and fixed nonzero initial
coefficients at the greater separation. The monic factor
is the trace of the subleading difference with its indicated
weight. At zero the trace is zero.

Over $k_j$, $j$ a positive power of $p$ greater than one,
this trace is constant for $x$ of degree $j$. Indeed $s(x)$
has the same degree, and any two such arguments can be
compared by the last assertion of Lemma~\ref{eqr:mixed}.
The complement has size $|k_j|^{1/p}$. Lemma~\ref{sc:trace}(i)
therefore gives equality of the ground readings at one and
at zero. The endpoint factors at zero agree by unequal
comparison or induction in degree less than $m$. Hence
\[
                        E_F(X,V)^A=E_F(X,T)^B .
\]
Here we have used Proposition~\ref{eqr:full} to pass from
the phase quotient to equality.

For $d>1$ take the immediate smaller test of $Z$ for $V$.
Its contact with $Z$ is strictly greater than $Q$ and
$p\nmid B$ by Lemma~\ref{eqr:detector}. For $d=1$ take
a character of sufficiently large positive integral depth
prime to $p$, so that $B$ is that depth. Unequal comparison
now gives $E_F(X,T)=1$ for every different nonzero return.
With any one such return, $p\nmid A$ then gives
$E_F(X,V)=1$ for every $V$ of degree $m$ with separation
from $X$ strictly greater than $a$. These conclusions descend
by Proposition~\ref{eqr:power}.

For $u=a$ the remaining possibility is return zero.
Then $Y$ meets $Z$ on $G^a$, so $a(Y)<a$ by the divisibility
assertion of Lemma~\ref{eqr:detector} for $Y$. Reverse the
arguments and use the strict inequality just proved.
This also treats $u\ge a(Y)$ by duality.
\end{proof}

\section{An interior comparison with nonscalar restriction}
\label{eqr:interior}

Let $X,Y$ be totally wild of degree $m$ with distinct wild
restrictions. We write $u$ for the least break of
$Y\otimes X^\vee$ and $e_X$ for the last break of
$\operatorname{End}X$. We now assume
\[
                     u<\min(a(X),a(Y)),\qquad u\le e_X .
\]
Write $Z$ for the immediate smaller test for $X$, of degree $d$,
and put
\[
 S=\Sw(\operatorname{End}X),\quad
 D=d_X(u),\quad J=d_X(a(X)),\quad
 B=\Sw(X\otimes Z^\vee).
\]
By Lemma~\ref{eqr:detector} and \eqref{eqr:distance},
$0<D<J$, $p\nmid B$ and the pair Swan conductor is $S+D$. Tame extensions of degree prime to $p$ are
permitted by Proposition~\ref{eqr:power}. In such an extension
all the positive indices and integrated dimensions are
multiplied by the ramification index.

We first describe the two inductions to be used below. Write
$\Psi_C$ for the change of upper numbering from $F$ to $C$.
The points of the balls are wild classes. We use as labels
the leading residue coefficients of \S\ref{eqr:coord}.
A subball of index one less is thus specified by a label.

\begin{lemma}\label{eqr:interiorballs}
After a tame extension of degree prime to $p$ there is a totally
ramified field $C/F$ and a map on wild classes
\[
             I(P)=\Ind_{C/F}(A_0\otimes P),\qquad I(Q)=X,
                        \qquad \dim P=\dim Q=b<m .
\]
It maps the ball at $Q$ of the indicated height $K$ onto that
at $X$ over the algebraic residue closure, with the following
properties.
\begin{enumerate}
\item For $u<e_X$ we can take $2<D<J'<K<\min(2D,J)$,
with $J',K$ odd. The map is an isometry and the leading labels
$x,v$ at $Q,X$ can be chosen so that
$v^m=c x^{b[C:F]}$, $c\ne0$.
\item For $u=e_X$ we can take $K=D>2$ with $p\nmid D$.
The field $C/F$ is cyclic of degree $p$, $A_0=1$ and
$v=\phi(x)=cx^p+c_1x$ with $cc_1\ne0$.
Each lower subball of index $D-1$ maps isometrically onto
its upper counterpart. Every fiber consists of the $p$ conjugate classes,
one at each root of $\phi(x)=v$.
\end{enumerate}
Both balls are strictly inside the first proper change of
degree, with no such restriction in degree one.
\end{lemma}
\begin{proof}
First take $u<e_X$. Choose a short interval immediately above
$u$ below $e_X,a(X)$ on which the ramification images in the
fixed data are those of $G^{u+}$. For $s$ in this interval
put $H=G^{s+}$. The two restrictions to $H$ are isomorphic
by Clifford theory. Choose a constituent $\alpha$, let $W_C$
be its stabilizer and use Lemma~\ref{eqr:mult} on
its isotypic space. Thus
\[
 A_0|_H=\alpha\gamma^{-1},\qquad Q|_H=b\gamma,\qquad
                m=[C:F]\dim(\alpha)b .
\]
Here $\gamma$ is a character. The nonscalar restriction gives
$b<m$. Wild inertia permutes the constituents transitively,
so $C/F$ is totally ramified. The multiplicities are totally
wild over $C$ by the same Clifford calculation. There is no
smaller test meeting $Q$ on $H$, since tensoring by $A_0$ and
inducing would give a constituent of dimension less than $m$
meeting $X$ on $G^{a(X)}$. Thus $\Psi_C(s)$ is strictly below
the first smaller separation at $Q$.

For $0\le w\le s$ we have
\begin{equation}\label{eqr:intprofile}
                   d_X(w)=d_Q(\Psi_C(w)).
\end{equation}
Indeed $(\operatorname{End}X)^H=\Ind_{C/F}\operatorname{End}Q$.
For the $G^w$-invariants each orbit on the constituents contributes
the dimension of the $G_C^{\Psi_C(w)}$-invariants in the lower
module. The orbit count is $\Psi_C'(w)$ off the breaks by the
subgroup theorem. Integration proves the identity. The same
calculation for relative Hom gives equality of distances, even
if $G^u$ permutes the constituents. Conversely on a prescribed
isotypic space taking the multiplicity inverts the construction.
This works over every extension of constants. Make the preparation of
Lemma~\ref{eqr:prepare} before choosing the heights. It
preserves the blocks by wild transitivity. After sufficiently
large further tame scaling choose $J',K$ as stated in the image of the
interval by $d_X$, and take $d_X(s)=K$. Both heights are
strictly inside the two actual first changes by
\eqref{eqr:intprofile}.

Now take $u=e_X$, $U=G^u$, $H=G^{u+}$. The common action on
$H$ is scalar, say by $\alpha$. For $z\in U$ and $g$ in wild
inertia the scalar of $[g,z]$ is prescribed by $\alpha$.
Thus the elements of $U$ acting by scalars are the same for
every row in the ball, by wild irreducibility. The pair has
sole break $u$ and $m^2u$ is integral. The denominator of $u$
also divides the dimension of a nonzero break summand of
$\operatorname{End}X$ of dimension less than $m^2$. Hence
$p\mid m^2u$. With $n=m/d$ the first change formula
$S=n^2\Sw(\operatorname{End}Z)+(n-1)J$ gives
$D=m^2u-S\equiv J\bmod p$. In particular $p\nmid D$.

Make a tame extension of degree prime to $p$ so that the
conjugation action on the wild image is by a $p$-group, and
take $D>2$. The nontrivial elementary abelian projective
image of $U$ has a nonidentity fixed element. Take $z$ above
it and define $\lambda$ by
\[
          X(g)X(z)X(g)^{-1}=\lambda(g)X(z).
\]
It has order $p$ since $X(z)^p$ is scalar, and is nontrivial
on wild inertia by irreducibility. Let $C/F$ be its cyclic
field and $y=\Psi_C(u)$. Then $z\in W_C$ and
$G_C^y=U\cap W_C$, $G_C^{y+}=H$. The $p$ eigenspaces give
$X=\Ind_{C/F}Q$, with conjugates $Q_i$ of degree $b=m/p$,
$Q_0=Q$. They are totally wild and are already disjoint on
$U\cap W_C$ by their eigenvalues at $z$. This applies also
when the break of $\lambda$ is $u$. In the induction of
$\bigoplus_i Q_i\otimes Q^\vee$ only the diagonal summand
contributes invariants through $u$. The orbit calculation
of \eqref{eqr:intprofile} gives $d_Q(y)=D$. Again a smaller
test meeting $Q$ on $H$ is excluded by induction to $F$.

For any lower point $P$ in this ball, $P|_H=b\alpha$ and
$P(z)$ is scalar by the wild commutator criterion over $C$.
Its conjugates have distinct eigenvalues, so $I(P)$ is
totally wild. Conversely for any upper point $T$, the
elements $gzg^{-1}z^{-1}$ act by scalars on $T$, as they
do on $X$. The corresponding conjugation character on $T(z)$
agrees with $\lambda$ on wild inertia. Its quotient by
$\lambda$ is unramified since it has order dividing $p$.
Thus the eigenspaces of $T(z)$ descend individually or
are a single unramified orbit of length $p$. Over the
residue closure they give exactly the $p$ points in the
fiber by Clifford theory. In one lower subball only the
matching term contributes to the relative invariant integral
through $u$, proving the isometry there.

It remains to calculate the labels. For a fixed test $T$ put
$T_C'=A_0^\vee\otimes T|_{W_C}$. Write $e_F(P,T)$ for
the arithmetic local constant at $1/2$ with the second
variable dualized, and $g_F(P,T)$ for its split counterpart.
We use $n_F(\psi_F)=-1$ and trace characters. The identity
\eqref{eqr:ind} applies also in the cyclic case, by induction
in dimension zero, with $T_C'=T|_{W_C}$.
In the first case, for $T=I(Q)$ the matching summand of
$T_C'$ is exactly $Q$, from the identity in
$\operatorname{End}\alpha$. Every other term is disjoint
on $H$. In the second case there are the $p$ conjugates
$Q_i$. In both cases $Z_C'$ is entirely disjoint on $H$.

Compare two points outside the reference subball and twist the first
slot at both by the same residue character. By
Proposition~\ref{eqr:full} the errors do not change.
By Lemma~\ref{eqr:angular} the leading determinant ratio on the
upper field is $(v/v')^m$. The exterior terms have fixed
initial action since the perturbation is strictly above
their defining grade. The lower matching determinant gives
$(x/x')^b$ in the first case, with the additional exponent
$[C:F]$ on pulling back the residue character. In the second
case it gives
\[
       (v/v')^m=
            \left(\prod_i\frac{x-x_i}{x'-x_i}\right)^{pb},
\]
where $x_i$ are the distinct labels of $Q_i$. These comparisons
use only lower equal or unequal tests on $C$. In degree one
the determinant is the leading residue in the Tate sum.
Since $pb=m$ in the second case, the formula gives
$v=c\prod_i(x-x_i)$. Its zeros are precisely the labels of the $Q_i$ by the
relative invariant calculation. Each geometric
fiber contains $p$ distinct labels by the eigenspace argument.
The derivative is consequently a nonzero constant, proving
the asserted form and the bijection for each chosen root.
\end{proof}

\begin{proposition}\label{eqr:intregular}
The map in Lemma~\ref{eqr:interiorballs} is regular on the
perfected affine spaces of compact coordinates. In the second
case its inverse is regular upon adjoining a root $\phi(x)=v$.
No choice of a scalar on a prime is included in this assertion.
\end{proposition}
\begin{proof}
We first explain how to evaluate the primary parts of the
arithmetic variations. For disjoint comparisons the exponent
on a free unramified twist of $P$ against a column $R$ over
$C$ is
\[
         b_R=\Sw_C(P\otimes R^\vee)+(1+n_C(\psi_C))b\dim R .
\]
The same formula is used on unramified orbit fields.
Decompose $Z_C'$ into pure terms over these fields by
Lemma~\ref{eqr:prepare}. If $h_R$ denotes the orbit length,
$\sum_R h_R b_R=B$ by twisting induction. As the $h_R$ are
powers of $p$, there is a ground term $R_0$ with
$p\nmid b_{R_0}$. For a variation $r_R$ between two rows
against $R$ on its orbit field of degree $h_R$ use
\[
       r_R^{b_{R_0}}\, r_{(R_0)_{h_R}}^{-b_R},\qquad
                     r_{(R_0)_{h_R}}=r_{R_0}^{h_R}.
\]
The second equality follows by induction in dimension zero,
since the unramified twists of the reference comparison have
identical variations. In a product with total signed exponent
zero all compensating powers cancel. We invert only $b_{R_0}$
on primary phases. The rule is unchanged on a further residue
stage of degree $a$: there are $(a,h_R)$ terms of relative
degree $h_R/(a,h_R)$, and their traces sum the coefficients
over the original embeddings. This uses the norm on principal
characters. Thus there is no unbalanced choice of a prime
scalar on an orbit field.

On an affine line in the lower coordinates take the leading
label $x$ as variable and the other digits affine in $x$.
The upper label $s(x)$ is given by Lemma~\ref{eqr:interiorballs}.
Fix a ground residue stage $k'$, and over its extension $l$
of degree $p$ take two upper tests $T,T'$ with the same
label $t\in l\setminus k'$. Against any $I(P)$ on the ground
line both tests have full residue degree at this contact.
Thus by Proposition~\ref{eqr:residue} and duality
\[
       \frac{g(I(P),T')}{g(I(P),T)}
               =\frac{e(I(P),T')}{e(I(P),T)}
\]
over this extension. Vary $P$ from a fixed point of the line.
By \eqref{eqr:ind} the right hand variation uses
the two transformed tests. The matching terms have rank
$b<m$ and the remaining terms are exterior. In the cyclic
case all $p$ matching terms have contact $D$ since $s(x)\ne t$.
Use their orbit fields as above. Each comparison can be
made on the split side by smaller equal or unequal comparison.
The two tests have identical total shift, so the preceding
balance applies.

Consequently this variation has a bounded Witt trace expression
with finite poles only where $s(x)=t$. In fact the leading
units of the translations in Lemma~\ref{eqr:contact} are the label
differences. For exterior terms the leading units are fixed,
and each subsequent division uses a unit after removing the
fixed shift. The common graded field stays fixed even at
$x=0$. The number of digits is bounded by the actions above
the cut, which are fixed. The monic terms enter with their
respective opposite dimensions, and changing the additive
character on $C$ contributes the corresponding determinant
evaluation. If $K$ is even then $p$ is odd, and the finite
sum of a homogeneous quadratic form contributes no primary
phase. This proves the assertion for all test changes of the
given label, uniformly over the stages.

For clarity we describe the coordinate readings on the split
side. We use the full-field construction in the proof of
Lemma~\ref{sc:coordinates}, which only needs an integral
height strictly below the first proper change. Relative
polynomial digits are taken in increasing order $i\le K/2$.
Vary the character of $T$ through grade $i$ on the same
multiplication. Its last coefficient is arbitrary in $l$.
The translation on the moving field is unchanged. On the
test field divide the evaluated polynomial difference by its
leading term. The new digit $f_i$ contributes a fixed nonzero
multiple of $f_i/(s-t)$ in grade $i$ because reduced
representatives have the same initial action on all these
fields. Higher digits are invisible. At $2i=K$ take
opposite changes at the test. The homogeneous quadratic
refinement of the moving row is even, so negating the weak
variable interchanges the two averages. The remaining
translation is read by the squared character, still arbitrary
since $p$ is odd.

Then descend through the free character digits $0<i<K/2$.
Use the prescribed extension of the already known part and
change the test polynomial at relative grade $i$. The quotient
of translations on the moving field, with multiplication $M$,
is
\[
                 1+\frac{(P_{T'}-P_T)(M)}{P_T(M)} .
\]
Its first increment is an arbitrary multiple of $1/(s-t)$
in grade $i$. The opposite evaluations are now known. In
both calculations retain the monic terms, which cancel in
the rectangle of two rows and two tests of the same degree.
After subtraction of the preceding digits the only unknown
term is $\operatorname{tr}_l(zf_i/(s-t))$. All known divisions
are by units after removing the fixed shifts and the leading
difference. Thus Lemma~\ref{eqr:outsidepole} gives regularity
and a uniform bound for each successive coordinate. In
particular this argument does not require a rational inverse
of $s$.

Choose independent affine coordinate directions each having
nonzero leading component. On every parallel line the bounds
just obtained are uniform. Clear a common inverse Frobenius
and interpolate on a grid with more elements in each
direction than the degree bound. Successive one-variable
uniqueness shows joint regularity. The result descends by
equivariance. At each fixed leading label the remaining
coordinates are triangular by the isometry. At fixed prefix
the next digit is a polynomial bijection on geometric points
up to perfection, hence is $aX^{p^j}+b$ with $a\ne0$ and
$j$ integral, by removing the purely inseparable degree.
Two different nonconstant exponents would both occur on a
dense open. The coefficient has no zero on the affine prefix
space, hence is a nonzero constant. Solve for the digits in
order to obtain the regular inverse after fixing the root.
\end{proof}

\begin{lemma}\label{eqr:intsphere}
In case \textup{(i)} of Lemma~\ref{eqr:interiorballs}, at
every height $0<D_1\le J'$ in the ball at $X$ of height
$J'$, the error for pairs of separation of line index $D_1$
is constant for a fixed ball of height $D_1$. In case
\textup{(ii)} the error for different labels at height $D$
is constant. These assertions hold on each residue stage.
In either case the square of the constant is one.
\end{lemma}
\begin{proof}
Fix the second row, again called $X$, and use the corresponding
$Q$. In the first case interpolate between two lower rows
with distinct labels at $D_1$ different from the fixed one,
using the leading digit and all later digits. Their upper
coordinates are regular by Proposition~\ref{eqr:intregular}.
To change from the cut $K$ to $D_1$, the first changed monic
reduction against a unit of index $i\ge D_1/2$ gains at
least $i+J-D_1>J/2$ in field units. The commutator with
the preceding term has degree at least $i-D_1$. These
are the two membership inequalities in
Lemma~\ref{align:membership}, as in \eqref{sc:unitmove}.
They give the actual transported character, including its
value at the weak grade. The lower calculation uses its
own first index in place of $J$.

For a moving point $T$ of label different from the fixed one
use the product on each side
\begin{equation}\label{eqr:intbalance}
  \left(\frac{G_F(T,X)}{G_F(X,X)}\right)^B
  \left(\frac{G_F(T,Z)}{G_F(X,Z)}\right)^{-L},
                 \qquad L=S+D_1 .
\end{equation}
The quotient is $E_F(T,X)^B$ by the self and smaller
comparisons. For the split side use Lemma~\ref{eqr:contact}.
For the arithmetic side use \eqref{eqr:ind} on
variations and the orbit calculation above. These give
bounded Witt traces on the punctured line up to a stage
constant, since all moving prime exponents cancel. At an
even index for $p=2$ the separate normalized refinements
with polar coefficients $b_1,b_2$ must be divided before
summing. With $Q_0(x)=\mathrm i^{\operatorname{tr}[x]}$ and
$\beta=\sqrt{b_2/(b_1+b_2)}$, Witt addition gives
\[
       Q_0((1+\beta)x)/Q_0(\beta x)
               =Q_0(x)(-1)^{\operatorname{tr}(\sqrt\beta\,x)}.
\]
Hence the normalized sum is a fixed sum times a Witt trace
factor by translation. This also works at either zero
coefficient. The only denominators on the line come from
the contact differences.

In case \textup{(ii)} we must allow a nonsplit fiber. Use
the entire restriction $Z_C$ and put
\[
 A'=\Sw_C(\operatorname{End}Q)+D+w_{C/F}b^2,\qquad
 X_*=\Ind_{C/F} Z_C=\bigoplus_{j=0}^{p-1}Z\lambda^j,\qquad
 W=BQ^\vee-A'Z_C^\vee .
\]
Here $A'=b^2(y+w_{C/F})$. Each lower point above a nonzero
upper label has signed exponents $A',B$ against $Q,Z_C$,
respectively, by \eqref{eqr:ind} and exteriority.
In particular the signed exponent against $W$ vanishes.
Use variations of
\[
                 G_F(T,X)^B G_F(T,X_*)^{-A'} .
\]
Induction in the fixed slot gives the exponents $pA',pB$
upstairs. Each summand of $X_*$ is exterior and has smaller
degree, since $\lambda$ is trivial on $H$. Thus the same
split calculation applies, and the discrepancy is still
$E_F(T,X)^B$.

Fix a lower point $P^\flat$ off the root set, extending the
constants by degree prime to $p$ if necessary. For an orbit
of length $h$ in the fiber write $P$ for a representative over
the unramified extension $C_h/C$ and subscript $h$ for
restriction. In this formula write $\varepsilon$ for the
arithmetic local constant at $1/2$. We have
\[
 \frac{\varepsilon_C((\Ind_{C_h/C}P)\otimes W)}
      {\varepsilon_C(P^\flat\otimes W)^h}
 =
 \frac{\varepsilon_{C_h}(P\otimes W_h)}
      {\varepsilon_{C_h}(P^\flat_h\otimes W_h)} .
\]
Indeed induce the difference on the right, of dimension zero.
All unramified twists of the induced reference have the
same factor by the zero signed exponent. This accounts for
the permutation constant without cancelling $h$. The right
side is computed by lower comparison. Its primary argument
is a Witt trace over the orbit field. By
Proposition~\ref{eqr:intregular} the sum of the arguments
over the roots is regular on the open $v\ne0$, by finite
\'etale trace. Variations in the fixed-slot induction incur
no further constant since the dimensions agree. Interpolate
now in the upper coordinates with varying leading label.

In either case use the unramified stages of degrees $M$
running through powers of $p$. Except at $O(q^{M/p})$
parameters the moving leading label has full degree, by
the isometry and equivariance in the first case and by
the choice of the upper line in the second. By Proposition~\ref{eqr:residue} the trace is constant there. Apply
Lemma~\ref{sc:trace}(i) to compare the two original values,
and cancel $B$ in $\mu_p$. For equal moving labels use an
intermediate different label. We may first enlarge the
residue field by degree prime to $p$ and descend by
Proposition~\ref{eqr:power}. The argument works for every
fixed second row. In case \textup{(ii)} choose its cyclic
field anew, since scalarity on $U$ is common to the entire
ball. Duality and a third label now give one value equal
to its inverse.
\end{proof}

This proves the required comparison for odd $p$, by
Proposition~\ref{eqr:full}. For the rest of this subsection
suppose $p=2$ and enlarge the residue field by odd degree,
if necessary, to have $q>2$.

\begin{lemma}\label{eqr:intone}
In case \textup{(i)} of Lemma~\ref{eqr:interiorballs} the
bijection on principal character changes through
$R=(J'-1)/2$ is a filtered group isomorphism commuting with
unramified norm lifts. The sign at height one is one.
\end{lemma}
\begin{proof}
Keep the lower and upper multiplications fixed and denote
their fields by $M,M'$, respectively. Since $2R<J'$ the
points at distance at most $R$ from the references are
precisely the character changes through grade $R$. The
isometry gives a filtered bijection $\nu\mapsto f(\nu)$.
It commutes with unramified norm lifts since the isotypic
space is specified already on wild inertia, and on the
split side the principal action lifts by norm.

Use two tests with the same nonzero label at $J'$.
Compare the changed row against the two tests and divide by
the analogous quotient for the reference. The signs cancel
by Lemma~\ref{eqr:intsphere}. On the upper side this reads
$f(\nu)$ on the ratio of the evaluated test polynomials,
up to inversion. Those ratios exhaust the principal units
through $R$. Indeed if the first polynomial is $P_0$ and
the fixed multiplication is $M_X$, add to $P_0$ the reduced
representative of $P_0(M_X)(u_1-1)$ for a prescribed principal
unit $u_1$. This leaves the leading coefficient unchanged.
In \eqref{eqr:ind} there is one matching summand at
$J'$ for each test and all others are exterior. On the
unchanged multiplication the variation in each summand is
evaluation of $\nu$ on a fixed translation, since $2R<J'$.
The opposite and monic terms are fixed. The prime cancels
in the quotient and the determinant correction from the
additive character is multiplicative too. Thus evaluation
of $f(\nu)$ on every such unit is multiplicative.

On either field line, say $M$, of degree $r>1$ and actual
first index $J_M$, write
\[
 J_* = J^1\cap(1+\mathfrak a_{\lceil J_M/2\rceil}).
\]
Here the chain indices are in field units. The last step
of the recursion gives $J^1=U_M^1 J_*$. Extend $\nu$ to
$M^\times J_*$ trivially on $J_*$, residue lifts and a
chosen prime. This is possible since $2R<J_M$ and the field
normalizes $J_*$. In degree one use the same convention
on $M^\times$. Use this normalization on the lower row,
choosing the parameter by PP1. On the upper row use the
corresponding extension of $f(\nu)$, apart from the scalar
required on a prime and a possible residue character. The
primary part of the prime correction is multiplicative.
Indeed compare with the single test $Z$. On both sides
all the terms computed on fixed multiplications vary by
characters in $\nu$, and the exponent of the upper prime
correction is $B$, which is odd.

Take now a change of exact index one. Dividing by the
unchanged self factor on either field line gives the quotient
of Tate factors of the change and of the trivial character.
We verify this assertion for the indicated extensions.
In the power basis keep the original unit Whittaker row
$\lambda$ of the type $\Lambda$. For an upper unipotent
$yz$ with $y\in J_*$, $z\in M^\times$, the first vector
shows $z\in U_M^{\lceil J_M/2\rceil}$, so the row is
unchanged. Use the Whittaker functions supported on
$N_r M^\times J_*$ as in \S\ref{com:sec}. On summing the
functional equations for an orthonormal basis $v_i$ the
product on $yz$ becomes
\[
          \nu(z)\sum_i|\lambda\Lambda(yz)v_i|^2=\nu(z).
\]
Identify rows by the pairing $\ell(xy)$ with $\ell$ the
last coefficient, and columns by the power basis. Take
the row test $\mathbf1_{1+\mathfrak p_M^2}$. Both it and
its transform are invariant under $U_M^2$. The last row
of $y$ and inverse first column contribute errors of grade
at least two by the dual-chain calculation of
\eqref{com:fourier}, since $\lceil J_M/2\rceil\ge2$.
Consequently the direct and transformed integrals are the
Tate integrals for $\psi\circ\ell$, with the same quotient
volume. The Gram determinant of $\ell(xy)$ is a unit, and
$|\det z|=|z|_M$. The direct integral is nonzero. The fixed
column sign cancels, and at $1/2$ the Euler quotient in the
self equation is one. Changing to any conductor-one character
$\Psi$ contributes evaluation on a fixed argument.

Use \eqref{eqr:ind} for the arithmetic quotient
by the self case. Only the single matching summand gives
such a Tate quotient. The other terms, the prime correction
and changes of additive characters are multiplicative in
$\nu$. Thus with $\epsilon$ the common sign at index one
and a fixed character $\xi$ of the change group we have
\[
      \mathcal T_{M',1}(f(\nu))=
                \epsilon\,\xi(\nu)\mathcal T_{M,1}(\nu)
                \qquad(\nu\ne1).
\]
Here $\mathcal T$ denotes the central Tate factor with the
specified trivial prime and residue values and conductor-one
additive character. These terms are already primary. In fact
if $\nu(1+\pi_M z)=\Psi([c]z)$ for $c\ne0$ then
\[
 \mathcal T_{M,1}(\nu)=
    q^{-1}\sum_{x\in\mathcal O_M^\times/U_M^2}
             \nu(x)^{-1}\Psi(\pi_M^{-1}x)
              =\Psi(\pi_M^{-1}[c])
\]
by summing first over $1+\pi_M z$. The product over all
$c\ne0$ is one since the nonzero residue lifts sum to zero.
The product of the nontrivial changes is trivial as well,
since their binary dimension is at least two. The bijection
permutes these changes, so $\epsilon^{q-1}=1$.
\end{proof}

\begin{proposition}\label{eqr:intconclusion}
If $u<\min(a(X),a(Y))$ and $u\le e_X$, then $E_F(Y,X)=1$.
\end{proposition}
\begin{proof}
It remains to treat the prime two. We prove case \textup{(i)}
first, then case \textup{(ii)}. In either case take a lower
family $P_c$ through $Q$ at height $D$ with monic polynomial
difference $[c]g$, where $g$ is a fixed representative of
the leading grade. Use the strict perturbation and, for an
even index, normalize the quotient of the removed refinements
against the reference to $Q_0(\sqrt{\rho_c}\,x)$, with
$\rho_c$ the polar coefficient. The required linear adjustment
is free since $D$ is strictly below the actual first index.
Choose the remaining digits regularly, with the reference
values at zero. This is the construction of
Lemma~\ref{sc:coordinates}, also in degree one by principal
characters. The upper data of $Y_c=I(P_c)$ are regular by
Proposition~\ref{eqr:intregular}. Keep $c$ off zero in
case \textup{(i)} and off the roots of $\phi$ in case
\textup{(ii)}. We need continuation only at zero.

With the analogous upper normalization put
\[
       F_c=P_{Y_c}-P_X,\qquad
       u_c=\langle F_c(M_X)\rangle .
\]
Here the brackets remove the fixed prime power and the
leading residue lift. We prove that the digits of $u_c$
through $\lfloor D/2\rfloor$ are regular at zero.
Change the lower reference by a character $\nu$ through
grade $i\le D/2$. In case \textup{(i)} the upper change
$f(\nu)$ is given by Lemma~\ref{eqr:intone}, since
$D<J'$. In case \textup{(ii)} prescribe the upper change
first and take its unique inverse in the subball of $Q$.
The isometry gives a principal change on the same lower
multiplication, and uniqueness in this subball gives
compatibility with norm lifts. Here $D$ is odd.

The errors against the two references agree by
Lemma~\ref{eqr:intsphere}. In the quotient the upper change
is evaluated on $u_c$, up to orientation, constant terms
and the middle term at equality, by Lemma~\ref{eqr:contact}.
On the lower matching term the principal part of $g(M_Q)$
is fixed. The exterior terms are regular through zero.
Indeed in \eqref{eqr:ind} use the two references
as fixed columns. Their equal shifts cancel the moving
prime. In case \textup{(ii)} the other conjugates have
nonzero labels $x_i$, so the additional denominators $c-x_i$
are units at zero.

For $2i=D$ in case \textup{(i)} write $b,b'=g_0(b)$
for the two top characters in absolute trace coordinates.
The map $g_0$ is an additive bijection. Write $\rho'_c$
for the upper polar coefficient. The two changes of the
finite sums are $Q_0(b/\sqrt{\rho_c})$ and
$Q_0(b'/\sqrt{\rho'_c})$ in the same orientation, by
translation. Every other term is multiplicative in $\nu$.
For the exterior factors apply \eqref{eqr:ind}
also in the other variable, with $Y_c$ fixed. The matching
term is the same by duality and the exterior terms are
evaluations on fixed arguments. The determinant at $-1$
from duality is multiplicative as well. Polarization gives
\[
 \operatorname{tr}\frac{g_0(b_1)g_0(b_2)}{\rho'_c}
                 =\operatorname{tr}\frac{b_1b_2}{\rho_c}.
\]
The images of the lower subballs exhaust the upper ball.
Comparing $(b_1,b_2)$ and $(b_1b_2,1)$ and using all
$\rho'_c\ne0$ gives $g_0(b)=g_0(1)\sigma(b)$ for a field
automorphism $\sigma$. It follows that
$\rho'_c=g_0(1)^2\sigma(\rho_c)$. Absolute Witt trace
invariance identifies the two changes including their
linear terms.

Thus every prescribed upper character has a trace reading
on $u_c$ regular at zero, up to constants over all further
residue stages. Subtract evaluations on the preceding
regular unit digits. For the next rational digit $v(c)$
we obtain the same assertion for
$\operatorname{tr}(b'v(c))$ with arbitrary $b'$. Place this
reading in the last Witt coordinate. By Lemma~\ref{sc:trace}(i)
the difference from its regular reading is, up to a
constant, $(\Phi-1)w$. All earlier coordinates of $w$ are
regular at zero by successive valuations. In the last
coordinate, after clearing inverse Frobenius, a negative
Laurent chain of exponents $-2^jh$, $h$ odd, with coefficients
$a_j$ in $v$, would therefore satisfy
$\sum_j(b'a_j)^{2^{-j}}=0$. Since $b'$ is arbitrary over
the residue closure, all $a_j$ vanish. This proves the
required regularity by induction.

Lift the normalized argument through the indicated precision
by the filtered polynomial sections, taking the unused digits
zero. We can now write
\[
                      F_c=[c']h_c
\]
with $c'$ the leading upper coefficient and $h_c$ regular of
fixed graded order through zero. Indeed the discarded column
has shift strictly above the half. By \eqref{sc:unitmove}
this is a change of presentation on the same marked space,
with the principal character transported and the weak
normalization unchanged. At zero the presentation is the
reference. Take a second path through the same lower
reference at height one. Its upper distance is one by the
isometry on the subball, and no positive precision is required for
its normalized argument. Its sign is one by
Lemma~\ref{eqr:intone} in case \textup{(i)}. In case
\textup{(ii)} the separation on this second path is below
$e_X=u$, so we may use the completed case \textup{(i)}.

Compare \eqref{eqr:intbalance} on these two paths at
$D_1=D,1$ using the same variable $c$. The arithmetic
variation in the moving slot has one matching contact with
$Q$. In case \textup{(ii)} include the other $p-1$ contacts,
whose labels stay different at zero. The total signed
exponent against $X$ in that case is
\[
 \Sw_C(\operatorname{End}Q)+D_1+w_{C/F}b^2+(p-1)A'
                     =S+D_1 .
\]
This follows at $D_1=D$ by induction and at one by
subtracting $D-1$. In both cases the exponent against $Z$
is $B$. Thus on each field the moving scalar on a prime
cancels before passage to zero. We can evaluate it using
the reference scalar on the same lift. No regularity of
a choice of this scalar is needed.

The detector quotients and all other exterior quotients
then specialize to one. The opposite polynomial evaluations
and the determinant corrections have the same property.
When $D$ is even the two normalized weak factors cancel
on the punctured line by the common refinement and nonzero
residue scaling. At odd height there is no middle. For the
matching contact the preceding operators cancel by the flip
in Lemma~\ref{eqr:contact}. After removing the leading lift
the two translations specialize on each field to
$-h_0(M_X),h_0(M_X)$, with $M_Q$ on the lower field. Hence
only one evaluation at $-1$ remains, independently of the
height. The monic difference vanishes. The fixed flag signs
and the self denominator on each field are the same for
the two paths. Thus the ratio of the two errors to the
power $B$ has a regular Witt trace expression at zero with
value one there.

By Lemma~\ref{eqr:intsphere} this expression is constant
on this open subset over every sufficiently large residue field.
Lemma~\ref{sc:trace}(i) gives value one also at the
original points of this open subset. Since $B$ is odd, the sign at $D$
is one. Descend the preliminary extensions by
Proposition~\ref{eqr:power}.
\end{proof}

Interchanging the entries gives the same conclusion for
$u\le e_Y$. Thus in the remaining interior case both rows
are scalar on $G^u$. In particular they are scalar on the
open groups at their respective first smaller separations,
since these separations are strictly larger than $u$.

\section{Scalar action of the ramification group}\label{sc:unit}

Let $X,Y$ be totally wild of degree $m$, with separation
$u<\min(a(X),a(Y))$. Suppose that $G^u$ acts by scalars
on both. The two characters agree on $G^{u+}$. In the
notation of \S\ref{eqr:coord} we have
\[
 A=m^2u,\qquad B=md a(X)
\]
since $X\otimes Y^\vee$ and $X\otimes Z^\vee$ have sole
breaks $u$ and $a(X)$ respectively. Indeed the second tensor
is trivial on $G^{a(X)+}$ by \eqref{eqr:det}.

\subsection{Induction from characters}
\begin{lemma}\label{sc:prepare}
A common totally tamely ramified extension $K/F$ of degree $c$
prime to $p$, followed by a bounded extension of the residue field
of degree prime to $p$, suffices to write each of the full
parameters under consideration as induced from a character of a
totally ramified field. Over geometric residue constants, count
the towers of steps of degree $p$ giving this induction, up to
isomorphism respecting the last principal character. Their number
is bounded and congruent to one modulo $p$.
\end{lemma}

\begin{proof}
Let $P$ be the finite wild image on an irreducible space of
dimension $m$. Count full nested systems of imprimitivity with
$p$ subspaces in each refinement, without marking a path. The systems
of $p$ blocks correspond to lines of self-twists of order dividing
$p$. Indeed an intertwiner is unique up to scalar and its
$p$-th power is scalar. Its eigenspaces give the blocks. Conversely
the transitive permutation image on $p$ blocks is cyclic of
order $p$, giving the line of twists by diagonal intertwiners.
For $m>1$ this space is nonzero by monomiality of finite $p$-groups.
It has at most $m^2$ elements by the endomorphism representation.
The number of lines is one modulo $p$. A stabilizer acts
irreducibly on its block, and a system there determines the
refinement uniquely. Induction proves both count assertions.

Fix a complement to wild inertia in inertia and a lift of
Frobenius normalizing it, by coprime splitting and conjugacy on
finite quotients and passage to the limit. If the count is at
most $b$, take $c$ divisible by the prime-to-$p$ part of $(mb)!$,
also for the detector. The $c$-th powers of the complement fix
every final line. In any one line basis they act diagonally by
roots of prime-to-$p$ order. Their commutators with the monomial
wild image are diagonal of order prime to $p$ and belong to $P$,
hence are trivial. Thus these powers act by scalars. Take $K$
by adjoining a compatible $c$-th root of a prime. The Frobenius
lift may be taken to fix this root, since adjustment of a lift
fixing the tame roots to normalize the complement is by wild
inertia. A Frobenius orbit of systems has length prime to $p$
by the count. Extend the residue field by that length and take
the successive stabilizers on one path. Wild transitivity gives
the asserted totally ramified tower and the line character gives
the induction.

Over geometric constants the stabilizers are inertia stabilizers.
Two extensions of an irreducible wild action differ by scalar
characters, so the successive stabilizers and the principal
character on the last field are intrinsic. Changing the path
conjugates the data by wild inertia. Conversely induction recovers
the system, since the wild intertwiner is unique up to scalar.
An automorphism of a tower preserving the principal character
is trivial. Indeed an automorphism of the last field can be
represented by a wild element by transitivity. A nonidentity
automorphism preserving the character would give a second
intertwining double coset in the irreducible wild induction.
\end{proof}

\begin{corollary}\label{cy:full}
Let $X$ be a fixed column in the scalar ball, $Z$ its smaller
test, with exponents $A,B$ as above and $p\nmid B$. In a
strictly smaller ball in a different label from $X$, take
two rows over an unramified extension of degree $r>1$ a power
of $p$, whose leading labels in that smaller ball have full
residue degree $r$. Their errors against the lift of $X$ agree.
\end{corollary}

\begin{proof}
Induce the two rows on the Weil side. The distinct conjugate
labels give irreducible rows of degree $mr$. On the split side
take the unramified interiors in the indicated order. In the
powers basis the polynomial is the product of the conjugate
polynomials. Indeed the initial relation is cyclic, since on
splitting the residue field the conjugate leading labels are
distinct and the evaluation matrix is Vandermonde. The
unramified compatibility on full lines identifies the principal
action on this algebra with the indicated interior action.
Apply Lemma~\ref{cy:exterior} with weights $B,-A$ on $X,Z$.
On the moving side the shifts are $-A/m,-B/m$ on every block.
Their product with these weights is a unit and the scalar
is read on the original space. On each fixed column the
polynomial quotient is the norm of the interior quotient.
The subleading difference passes by trace separately with
opposite dimensions $m,d$. Thus the ratio of balanced products
is the same over the two fields. The arithmetic assertion is
induction in dimension zero. The two ground comparisons and the
upper comparison with $Z$ are unequal. The quotient of the
two errors to the power $B$ is therefore one. Cancel $B$ in
$\mu_p$.
\end{proof}

\subsection{Restriction to a cyclic field}\label{cy:step}

We continue with the scalar restriction on the open group,
allowing now either divisibility of $A$. We denote by $e_X$
the last positive break of $\operatorname{End}X$, taking zero
if necessary. Thus $e_X<u<a$. We use equal comparison only in
degrees smaller than $m$, besides the unequal comparisons in
all degrees. In particular no equal comparison over a cyclic
field in degree $m$ will enter.

\begin{lemma}\label{cy:lower}
After a tame extension of degree prime to $p$ we may write
$X=I(Q)$, $I=\Ind_{L/F}$, with $L/F$ cyclic totally ramified
of degree $p$. Put
\[
 b=m/p,\qquad l=\text{break of }L/F,\quad
 \omega=(p-1)l,\quad y=pu-\omega,\quad
 K=b^2y-\Sw_L(\operatorname{End}Q).
\]
Then $l<u$. If $p\mid A$, $K$ is a positive integer and
induction from the ball of $Q$ at index $K$ reaches every
label at $D$, by a map $x\mapsto c x^p$, $c\ne0$.
If $p\nmid A$ and $Y$ has label different from that of $X$,
then $Y|_{W_L}$ is totally wild of degree $m$ with immediate
test $Q$, separation $y$ and first index $pK$ prime to $p$.
\end{lemma}

\begin{proof}
Make the image of $X$ finite by unramified twist. As in
Lemma~\ref{sc:prepare} pass to a tame root of a prime killing
the prime-to-$p$ part of tame inertia, and raise Frobenius to
the prime-to-$p$ part of its order. The remaining finite image
is a $p$-group. Monomiality and a subgroup chain give a cyclic
step of index $p$, totally ramified by wild transitivity.
The permutation module is in $\operatorname{End}X$, so $l<u$.
By the subgroup rule
\[
    G_F^u=G_L^y,\qquad G_F^{u+}=G_L^{y+},\qquad
                     b^2y=A/p-b^2\omega .
\]
Write $U,H$ for these closed and open groups. The action of
$U$ on $X$ is scalar. For any irreducible wild constituent
with the same scalar on $H$, commutators of $U$ with wild
inertia lie in $H$ and act trivially there, by comparison with
$X$. Hence $U$ acts by a scalar invariant under ground wild
inertia. A smaller tester agreeing on $H$ with $Q$ would
induce a tester of degree $<m$ agreeing with $X$ above $u$,
contradicting the exclusion at the immediate test $Z$.
Equivalently, tensoring with $Z^\vee$ would give a Swan
number equal to $B$ times the degree ratio, impossible since
$p\nmid B$. This also shows that induction of any degree-$b$
row in the indicated ball remains irreducible on wild inertia.
Thus $y$ is interior on the lower line, with $K>0$ by the
invariant integral. For $b=1$ the lower line consists of
characters and its index is $y$.

If $p\mid A$, the $p$ conjugates of $Q$ have the same closed
scalar. The lower label line exists in full by
Lemma~\ref{sc:coordinates}. To see the effect of induction
compare the responses to a residue twist on $I(P)$ against
$X$ at two nonzero labels. By dimension-zero induction the
lower responses are those of $P$ against the $p$ conjugates
of $Q$. The error is invariant under tame twist by
Proposition~\ref{eqr:full}. The upper angular determinant
ratio is the $m$-th power of the upper label ratio. Below each
conjugate gives the $b$-th power of the lower ratio, with an
additional $p$ from norm pullback on residue units. Thus by
Frobenius injectivity the upper label is $c x^p$ off zero.
At zero this follows by scalar agreement.

If $p\nmid A$, put $T=Y|_{W_L}$. Its tensor with $Q^\vee$
has sole break $y$ with $mb\,y=A-mb\omega$ prime to $p$.
The full denominator forces wild irreducibility. Indeed restrict
to a tame stabilizer of one wild constituent and apply Swan
integrality to its extension. The ramification index is prime
to $p$, so its dimension must be a multiple of $mb$. No smaller tester can meet $T$ on $U$,
by tensoring with $Q^\vee$. On $H$ it agrees with $pQ$.
The immediate test therefore occurs at $y$ by the smaller
degree exclusion, has degree $b$ by the denominator of $y$,
and its first index is $pK$ by the invariant integral.
\end{proof}

We normalize the additive character on $L$ by trace. Relative
to a conductor-one character this is scaling by an element of
valuation $\omega$, since the different exponent is
$\omega+p-1$. Thus the exponent for an unramified twist against
a positive sole break $v$ in dimension $n$ is $n(v+\omega)$.
Put $a_L=pa-\omega$. We have
\[
            bd a_L=B-bd\omega,\qquad Z_L=Z|_{W_L}
                         \text{ totally wild}.
\]
Indeed $Q\otimes Z_L^\vee$ has sole break $a_L$ by the scalar
criterion at $a$. Its numerator is prime to $p$ if $bd>1$,
and if $bd=1$ the assertion is immediate.

Fix a nonzero label in the ball of $X$ and a reference $Y_*$
in it, chosen of the form $I(P_0)$ if $p\mid A$. After fixing
these data make a further sufficiently large prime-to-$p$ tame
scaling, of even degree at odd $p$. We continue to use the
scaled units. By \eqref{eqr:powerlaw} the comparison descends.
Put
\[
          D_1=D-1,\qquad u_1=u-1/m^2,\qquad
              y_1=pu_1-\omega .
\]
We can require $u_1>\max(l,e_{Y_*})$. In the integral distance
the specified label is precisely the ball of $Y_*$ at $D_1$,
since $m^2u_1-\Sw(\operatorname{End}Y_*)=D-1$.
Write $x$ for its first label relative to $Y_*$.

\begin{lemma}\label{cy:insert}
For $Y$ in this last ball put $T=Y|_{W_L}$. The following
are the lower compact coordinates at $y_1$.
\begin{enumerate}
\item If $p\nmid A$, the rows $T$ are totally wild in the ball
of $T_*=Y_*|_{W_L}$ at index $J_1=pK-p$.
\item If $p\mid A$, use the powers of $P=P_{P_0}$ on $p$ blocks
at index $J_1=pK-1$. For $x\ne0$ the row $T$ is totally wild
of degree $m$ with immediate test $P_0$ there. At $x=0$ the
graded relation is the nilpotent power of length $p$.
\end{enumerate}
In each case $J_1$ can be taken positive and odd. The lower
leading coefficient is a nonzero constant multiple of $x$.
\end{lemma}

\begin{proof}
For (i) apply Lemma~\ref{cy:lower} to the entire prescribed
label and use $m^2(y-y_1)=p$. The lower rows have the same
closed scalar at $y$ and the same endomorphism Swan.
For (ii) apply that lemma with $Y_*$ as center at $u_1$,
using $m^2u_1=A-1$. At zero the restriction agrees with
$pP_0$ on the closed group at $y_1$, so the graded relation
has zero return. Here the old line index is $K-1/p$.
At odd $p$ the preliminary scaling makes $K$ even in (ii)
and $pK$ even in (i). At two $pK$ is odd in (i). The asserted
parities follow.

For (i) compare the tame responses of $T$ against $T_*$ at
two nonzero first labels. Induction in the fixed column gives
the upper columns $Y_*\lambda^j$, $0\le j<p$, for $\lambda$
cutting out $L$. They have the same label since $l<u_1$.
The determinant ratio on each side is the $mp$-th power of
the label ratio, including the residue norm power $p$ below.
For (ii) compare instead by twisting $Y_*=I(P_0)$ in the
fixed slot. The upper ratio is the $m$-th power of the label
ratio. Below the evaluation of the degree-$m$ polynomial on
$P_0$ has leading coefficient proportional to its return,
and the determinant gives the $b$-th power followed by
the norm power $p$. Proposition~\ref{eqr:full} permits these
twist comparisons without the equal phase. The zero sets
agree by the closed group equality. Rescale the lower coefficient
to be $x$.
\end{proof}

We give the compact realization at zero in
Lemma~\ref{cy:insert}(ii). It will be used against fixed columns
and also against large tests. Let $w_0=b_{P_0}-J_1/m$ in
the powers of $P$. Since $mw_0$ is prime to $p$, each relative
grade $i$ of the polynomial has a single section
\begin{equation}\label{cy:position}
 f_jP^j,\qquad \deg f_j<b,\quad 0\le j<p,\qquad
       \nu(f_j(M_{P_0}))+jw_0=pw_0+i/m .
\end{equation}
The initial relation sets the $p$-th power of the symbol of
$P$ equal to $x$ times a fixed homogeneous generator of the
old field. At zero evaluation on the first vector still
measures the filtration.

\begin{lemma}\label{cy:nil}
In Lemma~\ref{cy:insert}(ii), at $x=0$, one may use the
degree-$m$ polynomial in the cyclic powers basis and its
principal action, retaining only polynomial digits through
$(J_1-1)/2$ with the corresponding correction of the action.
This holds for balanced variations against $Q,Z_L$ with
exponents $B,-A/p$, and for quotients of two tests of the
same degree and separation strictly inside a fixed different
label at $J_1$. In the latter case the two tests are taken
in the first slot.
\end{lemma}

\begin{proof}
If $T$ is totally wild, follow its own polynomial to the
indicated cut by \eqref{vp:factor}. The closing coefficients
have strictly higher weight since agreement holds on the
closed group. The resulting chain has the nilpotent relation
$P^p$ and the original positive reading by projection as in
Lemma~\ref{cy:exterior}. Otherwise cyclic Clifford theory
on wild inertia gives $p$ distinct constituents of degree
$b$. The quotient action of $W_L$ commutes on these classes
with the regular cyclic permutation, hence acts by translations.
It is trivial on inertia since the tame quotient has order
prime to $p$ on a finite image. Thus either there are $p$
separate rows or one row induced from the unramified extension
$L'/L$ of degree $p$.

For $p$ separate rows use the product of their actual monic
polynomials $F_i$ before truncating. In block $i$ use the
basis $F_1\cdots F_{i-1}T^j$, $0\le j<b$, with $T$ here the
polynomial variable. This is a filtered unitriangular change
from the $P$-powers with initial map one, since
$\nu(F_i-P)>w_0$. Multiplication is lower block triangular,
with diagonal the individual companions and adjacent entry
sending the last vector to the next first vector. Its degree
there is $w_0-b_{P_0}=-J_1/m$. Both multiplications differ
from the repeated $M_{P_0}$ by degree at least $-J_1/m$.
Inserting these multiplications in the commutator of the
basis change with $M_{P_0}$ gives the same bound. Thus
Lemma~\ref{vp:weak} transports the strict character.

Take normalized induction from the lower parabolic of the
unitary rows. On the intersection of the strict group with
that parabolic its character restricts to the diagonal strict
characters and is trivial on the radical, by direct-sum
transfer and lower triangularity in the perturbation trace.
The section supported on the parabolic times the strict group
with the given character on the right and a tensor of projected
vectors at the identity gives occurrence. The compact modulus
is one. The induction is irreducible generic by the unitary
supercuspidal criterion. Lemma~\ref{cy:mark} applies, and a
positive polynomial unit acts by a scalar by the commutator
calculation of Lemma~\ref{cy:exterior}. Evaluate on this section
at the identity to get the product of its actions on the
diagonal blocks, including coincident factors.

Write $M'$ for the companion after terms of relative grade
$>J_1/2$ are dropped from the actual polynomial of $M$.
For $u'=1+f(M')$ of positive increment of degree $s$, put
$u=1+f(M)$ using $\deg f<m$. In ground units
\[
 \nu(u'-u)>s+J_1/(2m),\qquad
 \nu([M_{P_0},u'u^{-1}])\ge s-J_1/(2m).
\]
Indeed the first changed monic reduction gains strictly more
than the half, and the commutator calculation is that of
\eqref{sc:unitmove} on the repeated space. The strict group
criterion gives the transferred action
\begin{equation}\label{cy:correction}
          \theta'(u')=\chi_{M,J_1/m}(u'u^{-1})\theta(u).
\end{equation}
The last-column change has degree $>-J_1/(2m)$, so leaves
both the strict character and the weak marking unchanged.
There is no centralizer half grade since $J_1$ is odd.
Use the new companion and action together on both graphs of
the integral. At the test inside the different label the two
initial relations are coprime at the separation. Against the
farther columns use Lemma~\ref{cy:exterior}. The product case
uses multiplicativity, as in its proof.

For the unsplit orbit we first check the normalization. Let
$\mathcal D(U)$ denote either the arithmetic balance against
$Q,Z_L$ or the quotient of the two arithmetic tests against
$U$. Divide by the auxiliary reference $P_0^{\oplus p}$,
which need not be $Y_*|_{W_L}$. On each zero block the twist
exponents against $Q,Z_L$ are respectively
\begin{equation}\label{cy:individual}
          b^2(y+\omega)=A/p,\qquad bd(a_L+\omega)=B .
\end{equation}
In the test quotient the exponents agree. Thus in either case
$\mathcal D(P_0\nu)=\mathcal D(P_0)$ for any unramified $\nu$.
For $T=\Ind_{L'/L}T_1$, $P'_0=P_0|_{W_{L'}}$, this gives
\[
 \frac{\mathcal D(T)}{\mathcal D(P_0^{\oplus p})}
 =\frac{\mathcal D(\Ind T_1)}{\mathcal D(\Ind P'_0)}
 =\frac{\mathcal D'(T_1)}{\mathcal D'(P'_0)} .
\]
Indeed $\Ind P'_0$ is the sum of the $p$ unramified twists
of $P_0$ of order dividing $p$, and the second equality is
dimension-zero induction with the trace additive character.
The prime denotes restriction of the fixed entries. In
the applications all these comparisons have unequal ranks
or equal ranks below $m$. Divide separately by the $p$
ordinary variations for the reference $\bigoplus_\sigma P_0^\sigma$.

It remains to descend the compact computation, without dividing
any phase by $p$. The distance of $T_1$ from $P'_0$ is at
most $K-1$ by closed agreement at $K-1/p$. Join these two
points by an affine line in the normalized smaller ball of
Lemma~\ref{sc:coordinates}, using character digits in degree
one. Denote the parameter by $v$, with the reference at
zero and the given point at one. Form the product polynomial
by conjugating the coefficients and keeping $v$ fixed.
The calculation over $L'$ gives fixed character evaluations
on norms and moving evaluations by the sum of conjugates of
the Witt argument \emph{before} absolute trace. Over any
extension of the residue field use the total trace of the
corresponding finite \'etale algebra. This convention includes
the monic term with its actual opposite dimension.

Compare this reading with the truncated product using
\eqref{cy:correction} and that same diagonal sum. The two
are regular Witt traces over the base in $v$. Indeed all
initial translations have constant nonzero leading coefficients
on this ball, and prime powers cancel by \eqref{cy:individual}
or equality of the test exponents. Over extensions splitting
the orbit the readings agree for all $v$ by the product argument.
At $v=0$ the normalized readings already agree over the base
since the product is $P^p$. The free-digit calculation in
Lemma~\ref{sc:coordinates} applied to the difference shows
that the nonconstant terms form a Witt Frobenius difference
over the base. Indeed it suffices there to test over arbitrarily
large fields containing the splitting field, since the reduction
of monomials is over the base. Thus equality holds at $v=1$
on the original field. The same argument in unit digits,
normalized at the identity, gives multiplicativity of the
transferred reading and agreement on the strict subgroup.
This proves the assertion also for the orbit.
\end{proof}

\begin{proposition}\label{cy:regular}
In both cases of Lemma~\ref{cy:insert} the normalized compact
data of the restriction $T$ at $J_1$ are regular on the
perfection of the entire affine ball at $D_1$.
If $p\mid A$, the compact data of $I(P)$ at $D$ are also
regular in $P$ on the ball of $Q$ at $K$.
\end{proposition}

\begin{proof}
We first treat restriction. For each of two distinct nonzero
labels $t$ take a fixed upper row $Y_t$ and its restriction
$T_t$. Enlarge the residue field by a degree prime to $p$ if
necessary. Let $R$ be the aligned polynomial of $T_t$,
$C=m^2y_1$. In case (ii), $C=-mpw_0$ in the notation of
\eqref{cy:position}. Choose a sufficiently large power $h>m^2$
of $p$ and construct tests $V$ over $L$ of degree $hm$ with
polynomial
\begin{equation}\label{cy:test}
            R^h-g,\qquad \deg g<m,\quad
                m\nu(g(M_{T_t}))=-hC+1.
\end{equation}
The new variable has shift $-C+1/h$ in the old line units.
Its powers are in $h$ distinct value classes modulo the
old group, so Proposition~\ref{align:companion} applies.
The strict prescription \eqref{align:strict}, followed by the
field extension of the character, gives actual tests, allowing
higher relative terms and all free character changes below
the half. Their first index is $W=hJ_1-1$. The separation from
$T_t$ is $y_2=y_1-1/(hm^2)$ and the separation of $I(V)$ from
$Y_t$ is $u_2=u_1-1/(phm^2)$. Indeed the scalar criterion gives
the common scalar through the open endpoint and the two
distinct closed restrictions for the new relation. The
references are scalar through the required interval. They
are scalar at the closed group at $u_1$ by the commutator
argument, and a smaller adjoint break is separated from $u_1$
by at least $1/m^4$, by the denominator bound in degree $m^2$.
The subgroup rule and induction above $l$ now give the sole
breaks with Swans
\[
 \Sw_L(V\otimes T_t^\vee)=hC-1,\qquad
 \Sw_F(I(V)\otimes Y_t^\vee)=ph(A-1)-1 .
\]
Each is prime to $p$, forcing wild irreducibility. The open
restriction contains the indicated old line and admits no
smaller tester by the exclusion in Lemma~\ref{cy:lower},
applied at the respective old line. The denominator excludes
any smaller closed match. Hence the immediate tests are
$T_t,Y_t$ respectively. This remains true for all changes
in \eqref{cy:test} preserving its initial relation.

For two such tests $V_i$ put $S_i=I(V_i)$. For $x\ne t$ and
a baseline $x^\circ\ne t$ use
\begin{equation}\label{cy:rectangle}
 \frac{\Gamma_L(V_1,T)\Gamma_L(V_0,T^\circ)}
      {\Gamma_L(V_0,T)\Gamma_L(V_1,T^\circ)}
 =
 \frac{\Gamma_F(S_1,Y)\Gamma_F(S_0,Y^\circ)}
      {\Gamma_F(S_0,Y)\Gamma_F(S_1,Y^\circ)} .
\end{equation}
All ranks in the first slot are larger than $m$. Thus this
is unequal comparison and induction of a virtual difference.
Use Lemma~\ref{cy:nil} at a zero with several constituents.
The large rows on either side have the same coarser line,
and the smaller column is strictly exterior. Below, the
initial term of $(R_T-R)(M_V)$ is proportional to $x-t$
after removing the shift $-C$, whereas $R(M_V)$ starts
one grade later in the new line. In the other direction
$R(M_T)^h$ has initial weight strictly smaller than that of
$g(M_T)$, also on the nilpotent chain. Thus the quotient of
the two large polynomials there is principal. Upstairs the
same inequalities hold with $ph,D_1,A-1$ in place of
$h,J_1,C$.

By Lemma~\ref{cy:exterior} the varying terms below are the
inverse evaluations on the large fields of
$R_T(M_{V_i})/R_{T^\circ}(M_{V_i})$, and the direct evaluations
on the small fields of $R_{V_1}(M_T)/R_{V_0}(M_T)$ and its
baseline, with the indicated signs of the rectangle. For a
product column the same calculation uses its cyclic space by
Lemma~\ref{cy:nil}, since the column quotient has initial map
one on the whole chain. The monic and central terms cancel.
In particular on every affine line in the upper coordinates
with $x$ nonconstant linear, the right side is a bounded Witt
trace on the perfection with possible finite pole only at
$x=t$. Bounds depend on the fixed ranks, cuts and precisions.
The upper test data are fixed in this calculation and need
not vary regularly as the tests vary.

For $1\le i\le(J_1-1)/2$ change the character of $V$ at the
unchanged polynomial through grade $hi$, with arbitrary last
coefficient. This is allowed since $2hi<W$. In dividing the
first argument just displayed retain the fixed grade-one
term $R(M_V)$. The unknown relative polynomial digit $f_i$
of $R_T$ contributes at grade $hi$ with a nonzero scale.
In case (ii) this is because \eqref{cy:position} evaluates
nontrivially on the graded field at $t\ne0$. Thus after removing
earlier digits the reading is
\begin{equation}\label{cy:reading}
                  \operatorname{tr}\frac{z f_i(x)}{x-t}
\end{equation}
up to a constant, with arbitrary $z$ on the field of evaluation.
Use Lemma~\ref{sc:recover} successively. Its compatibility
hypothesis holds since restriction commutes with unramified
extension, the full-field actions lift by norm, and at zero
the computation of Lemma~\ref{cy:nil} uses the total trace,
including when the orbit splits. These assertions also give
compatibility of the normalized coefficients themselves by
successive trace duality. The two poles suffice on every
line. We obtain all polynomial digits through the prescribed
half with bounded degrees independent of the line.

Set the unused higher terms equal to zero, transporting the
action by \eqref{cy:correction} or \eqref{sc:unitmove}.
To recover the free principal digits in decreasing order,
change the large polynomial by $R^{h-1}f$, with $f$ the
section of weight $(-C+i)/m$ in degree below $m$. Its relative
grade on the large field is $hi-1$, positive and below $W/2$.
On $M_T$ the relative grade is $i$, with initial increment
$f(M_T)/R(M_T)$. In case (ii) the denominator is an old field
scalar times $t-x$ and the old homogeneous generator. The
section $f_jP^j$ remains in position $j<p$ on the first
vector including at $x=0$. There is no additional factor $x$.
A normalizing correction of relative grade $s\ge W/2$ in
position $R^a$, $0\le a<h$, satisfies $s\equiv a\bmod h$.
Substituting $-C$ for $-C+1/h$ gives relative grade at least
$1+\lfloor s/h\rfloor\ge(J_1+1)/2$ on the small column.
The other evaluations now use only known multiplications.
Subtract a trial extension of the known character by the
construction in Lemma~\ref{sc:coordinates}. That construction
uses only the filtered multiplication and additive graded
lines, hence applies to the cyclic algebra at zero too. This
gives \eqref{cy:reading} for the next free digit. Repeating
Lemma~\ref{sc:recover} gives bounded regular functions on every
line. For a basis of directions take $u,u+v_i$ where the linear
part of $x$ takes $u$ to one and the $v_i$ form a basis of
its kernel. After one bounded Frobenius power interpolate on
a product grid in those directions. This proves joint regularity.

For the last assertion, enlarge the lower ball first to index
$K_2=K+j$ with $j=1$ or $2$, so that $D_2=D+pj$ is odd.
At two $D$ is odd here. Indeed with $n=m/d$ the invariant
integral gives
$\Sw(\operatorname{End}X)=n^2\Sw(\operatorname{End}Z)+(n-1)J$,
and $J$ is odd since $p\nmid B$. At odd $p$ choose the parity
of $j$. The preliminary scaling leaves room below both first
changes for $y_2=y+j/b^2$, $u_2=u+j/(pb^2)$. By
Lemma~\ref{cy:lower} the label upstairs is $v=c_2x_2^p$ for
the lower label $x_2$. Use $v$ as coordinate after perfection.
Choose the tests \eqref{cy:test} now \emph{over $F$} with
detector $I(P_t)$ and first index $hD_2-1$, where $P_t$
is over the upper label $t$. On restriction to $L$ the test
is totally wild with detector $P_t$. Indeed the tensor with
$P_t^\vee$ has sole break $y_2-1/(phb^2)$ and Swan
$phb^2y_2-1$ by restriction of the upper tensor. Its denominator
and the open exclusion give the assertion as before.
Use \eqref{cy:rectangle} with $(V,I(P))$ upstairs and
$(V|_{W_L},P)$ below by induction in the second slot. The lower
expression is regular away from $v=t$ by the same exterior
calculation with $ph$ blocks, whether or not $K_2$ is even.
The upper changes at $hi,hi-1$ give \eqref{cy:reading} with
$D_2$ in place of $J_1$. This proves regularity on the enlarged
ball. Restrict to the original prefix and realign at $D$ by
Lemma~\ref{sc:coordinates}. The odd enlarged index avoids any
inference at the middle from strict readings alone.
\end{proof}

\begin{proposition}\label{eqr:child}
In the scalar ball at $D$ the error against a fixed point is
constant on each different label. If $p\mid A$ it is constant
on all ordered pairs of distinct labels.
\end{proposition}

\begin{proof}
Keep $X,Y_*$ as in Lemma~\ref{cy:insert}. We first prove
$E_F(Y,X)=E_F(Y_*,X)$ for every point of the specified label.
Write $G$ for either factor in the dual-second convention and
divide each expression by its value at the reference. On $L$
always use the trace additive character.

Suppose $p\nmid A$. Use a further test $V^\flat$ of degree
$hm$ with detector $T_*$, now at index $pK-1/h$ on the old
line. This is strictly inside its first change. By the same
construction as \eqref{cy:test} its first index is $hpK-1$
and $S^\flat=I(V^\flat)$ is totally wild with detector $Y_*$
at $D-1/(ph)$. For the upper pair of tests $X,S^\flat$ and
the lower pair $Q,V^\flat$ the twist exponents in the moving
slot are respectively $A,N=phA-1$. Indeed below the exponents
are $mb(y+\omega)$ and $hm^2(y+\omega)-1$. Take
\[
   G_F(Y,X)^N G_F(Y,S^\flat)^{-A},\qquad
   G_L(T,Q)^N G_L(T,V^\flat)^{-A}.
\]
Dimension-zero induction in the fixed variables identifies the
arithmetic variations. The second upper comparison and both
lower ones are unequal. The quotient of the two split variations
is therefore $(E_F(Y,X)/E_F(Y_*,X))^N$. Both columns on each
side are strictly exterior to the respective varying ball.
By Lemma~\ref{cy:exterior} and Proposition~\ref{cy:regular}
the quotient has a regular Witt trace expression in the upper
affine coordinates. Indeed the moving prime cancels by the
integer balance, the fixed quotients are principal and all
leading translations have fixed nonzero residues after their
shifts. The additive determinant correction is included in
this balance.

Suppose now $p\mid A$. Put
$X_*=I(Z_L)=\bigoplus_{j=0}^{p-1}Z\lambda^j$, with
$\lambda$ as in Lemma~\ref{cy:insert}. Use
\[
        G_F(Y,X)^B G_F(Y,X_*)^{-A/p},\qquad
        G_L(T,Q)^B G_L(T,Z_L)^{-A/p}.
\]
The upper exponents are $A,pB$, since each twist is trivial
at the separation. Below they are also $A,pB$ on $T$, and
$A/p,B$ on \emph{each} degree-$b$ block at zero by
\eqref{cy:individual}. In particular the prime cancellation
already holds on each such block, including after unramified
splitting. For the lower translation on a column of degree
$e$ use $c^{-e}P_{\rm col}(M_T)$ with $v_L(c)=\omega$ as in
Lemma~\ref{cy:exterior}. Its negative shift in old line units
is $b^2(y+\omega)$ or $bd(a_L+\omega)$. Each upper comparison
against a summand of $X_*$ is unequal. Below we use unequal
comparison on a totally wild row of degree $m$, and at a split
or orbit zero the comparisons of Lemma~\ref{cy:nil} are unequal
or have equal degree at most $b$. Thus the quotient of split
variations is $(E_F(Y,X)/E_F(Y_*,X))^B$. Both columns are again
strictly exterior on each field. Lemmas~\ref{cy:exterior} and
\ref{cy:nil} and Proposition~\ref{cy:regular} give a regular
Witt trace on the entire upper ball. The exponent $-A/p$
is integral from the outset. Clearing a denominator would
lose the assertion on $\mu_p$.

In either case interpolate between two upper points of different
$x$ by an affine line. At residue degree $r>1$ a power of $p$
all but $q^{r/p}$ arguments have full $x$-degree. On these
the trace is constant by Corollary~\ref{cy:full}, using the
single smaller test $Z$ and the weights $B,-A$ in both cases.
Lemma~\ref{sc:trace}(i) gives equality at the ground endpoints.
For equal $x$ insert a point of different $x$. Cancel $N$ or
$B$ in $\mu_p$. This proves the first assertion for the chosen
reference and label.

For $p\mid A$ we must still compare the inducing representatives
of the different nonzero labels. Here keep $X=I(Q)$ fixed, so
its restriction is the actual sum of the $Q^\sigma$.
For $P$ in the ball at $K$ with nonzero label take the variation
of
\[
 G_F(I(P),X)^B G_F(I(P),Z)^{-A},\qquad
 G_L(P,\textstyle\bigoplus_\sigma Q^\sigma)^B
                         G_L(P,Z_L)^{-A}.
\]
The signed exponents in the lower moving slot are $A,B$,
by \eqref{cy:individual} summed over the first column only.
All lower equal comparisons have degree less than $m$.
Induction of the difference in the moving slot identifies the
arithmetic variations. Away from the zero label the split
variations have regular Witt traces up to field constants
by Proposition~\ref{cy:regular}, the contact calculation
\ref{eqr:contact} and the exterior formula. At a middle keep
the quotient of the two actual refinements. For odd $p$ the
homogeneous Gauss factor has trivial primary part. At two, for
polar coefficients $a_1,a_2$ put $c=\sqrt{a_2/(a_1+a_2)}$.
After scaling, the quotient is $Q_0((1+c)x)/Q_0(cx)$, equal
by Witt addition to $Q_0(x)(-1)^{\operatorname{tr}(\sqrt c\,x)}$.
Thus translation gives the fixed normalized sum divided by
$Q_0(\sqrt c)$, regular off the collision. The balancing argument uses
the integer exponents before evaluating the principal units.
Interpolate on a lower line with nonconstant leading label.
By Lemma~\ref{cy:lower} the upper label has full residue degree
exactly when the lower one does. Thus \ref{eqr:residue} and
Lemma~\ref{sc:trace}(i) give equality at the ground endpoints
after cancelling $B$. Choose a further distinct label if necessary.
Consequently every representative in a label different from
that of $X$ gives the same error against $X$.

Repeat with each fixed reference, choosing its own cyclic
step. The scalar criterion and first index are unchanged
throughout the ball. Duality gives the first assertion in
the other slot. In the divisible case use a third label and
transposition to get one common value of square one. All
preparations used for the original pairs have degree prime
to $p$, so \eqref{eqr:powerlaw} descends these conclusions.
\end{proof}

\subsection{The scalar case with \texorpdfstring{$p\nmid A$}{Swan number prime to p}}

For the rest of this argument suppose $p\nmid A$.
For distinct labels let $\epsilon(s,t)$ be the additive error,
split minus arithmetic, in the convention with the second argument
dualized. By Proposition~\ref{eqr:child} this is independent of the remaining
digits in each argument. We use Proposition~\ref{eqr:power} under tame
extensions of degree prime to $p$. We will first establish
constancy off finitely many geometric labels and then specialize
at an arbitrary prescribed label.

\begin{lemma}\label{sc:tate}
Let a full row vary on a smooth curve over a finite residue field,
after the tame preparation of Lemma~\ref{sc:prepare}. Suppose it
is induced from a character of a totally ramified extension with
regular multiplication in powers of a prime, fixed different and
regular principal character digits. Normalize the character to be
trivial on the prime and on residue lifts. Off the fiber of a
fixed column label, the $p$-primary part of the arithmetic factor
against the column is locally a regular Witt trace up to a constant
on each field. The same holds against $Z$. The generic
representatives have bounded degrees independently of the fixed
column of given label and of its field of definition.
\end{lemma}

\begin{proof}
We can first make a further bounded preparation of degree prime
to $p$ for a monomial presentation of the column. On a variation
between rows the effect on primary parts is multiplication by
its degree. Indeed apply induction in dimension zero and tame
variation to the permutation module minus its dimension. At odd
$p$ the determinant has order at most two and at two a tame
extension of odd degree has unramified permutation determinant,
which cancels by equality of conductors. For a residue extension
in the preparation take the trace on coefficients and divide by
the degree on primary parts. Over a later field use the base
change of the coefficient extension as a finite \'etale algebra,
summing over its components. This gives the same trace rule on
every later field.

Put $q_1=m^2$ or $md$, and write $v$ for the corresponding
separation in the prepared units. The sole break $v$ has full
denominator $q_1$ since $p\nmid q_1v$. Restricting to a tame
stabilizer of a wild constituent and applying Swan integrality
forces that constituent to have degree $q_1$.
Consequently the tensor product of the two inducing fields is one
totally ramified field $M$, also after extension of residue
constants, by Mackey's formula. Its permutation breaks are
strictly smaller than $v$ since each factor of the permutation
module embeds in the corresponding endomorphism module. Write
$\chi$ for the quotient of the norm characters, $\delta$ for the
different exponent of $M$, and $h=q_1v-\delta+q_1-1>0$ for its
depth by the last linear part of the subgroup formula.

We explain the dependence on the field algebra, since the joint
different may change. In the product order $\mathcal A$ the trace
inverse has bounded denominator by the two input differents.
The discriminant exponent of $\mathcal A$ is
$\delta+2\operatorname{length}(\mathcal O_M/\mathcal A)$.
Thus the parity of $h$ is fixed. To compute the maximal order and
its ideals generically start with $L=\varpi^{-b}\mathcal A$
containing the trace dual. Starting at $j=-bq_1$, on
$L_j=L\cap\mathfrak p_M^j$ reduce $\varpi^{-j}\Nr(x)$ modulo the
ground prime and take the $q_1$-th root. This is a linear form on
$L_j/\varpi L_j$ since the leading grade is one dimensional and
the norm raises residue scalars to the $q_1$-th power. Its kernel
lifts to $L_{j+1}$. Thus a prime, multiplication and the needed
ideals use boundedly many determinants, pivots and inverse
Frobenius operations. These bounds give bounded degrees on a dense
open.

At an omitted point work over the perfection of the parameter
valuation ring, with power series in the ground prime in equal
characteristic and the original Eisenstein relation over Witt
vectors otherwise. Extend the generic lattices
\[
   I=\mathfrak p_M^{\lfloor h/2\rfloor+1},\qquad
   U=\mathfrak p_M^{\lceil h/2\rceil}
\]
as a chain from $L$, dividing each hyperplane row by a coefficient
of least parameter valuation. The lifted row has a unit entry.
The resulting free models consist exactly of the regular sections
of the generic lattices, by induction on the length. Hence
inclusions, products and lengths specialize, and so do trace duals
by matrix inversion. Positive valuation persists by the characteristic
polynomial inequalities. On the models $U^2\subset I$, the character
on $1+I$ is additive in the increment and trivial on $1+IU$.
These identities specialize by the calculation with free digits
in Lemma~\ref{sc:coordinates}, applied to norm evaluations.
We do not identify a specialized lattice with the intrinsic ideal
of its special fiber.

Write $\Psi$ for the trace additive character. Take a regular
representative $y$ of the additive functional on $I$ for the trace
pairing, reading digits in a dual basis. At the point require the
same representation on the intrinsic strict half as well. The
two functionals agree on the intersection and extend to the sum.
The correction to a preliminary representative belongs to the
specialized dual of $I$ and lifts regularly in a dual basis.
Now $v_M(y)=-q_1v$ in both fibers by the last nonzero digit.
Multiplication by $y$ and its inverse are regular by the determinant.
The conductor-one dual of exponent $j$ has exponent $q_1-\delta-j$.
Thus the generic equalities $I^\perp=yU$, $U^\perp=yI$ specialize
on the models.

Averaging the central Tate integral over $1+I$ restricts it to
$y(1+U)$. Its phase is
\begin{equation}\label{sc:stationary}
 \Psi(y)\chi(y)^{-1}|U/I|^{-1/2}
          \sum_{x\in U/I}\Psi(yx)\chi(1+x)^{-1}.
\end{equation}
Indeed additive measure gives Haar measure on the small groups,
and the summand has perfect polarization $\Psi(yxx')$ by the two
dualities. This fixes the positive normalization by unit modulus.
The norms of $y$ have constant valuations and regular unit parts.
The middle quotient has dimension zero or one by the parity just
proved. For odd $p$ complete the square. The homogeneous Gauss
factor has order dividing four. At two scale the polar coefficient
to one by inverse square root and divide the summand by $Q_0$.
The result is a linear character with regular coefficient by the
free-digit calculation. Translation leaves the fixed Gauss factor
times the inverse value of $Q_0$ at that coefficient.

At two we include the induction constant as follows. Choose a
ground character $\eta$ of sufficiently large even depth $r$ with
strict linearizer $\varpi^{-r}$, taking $r/2$ strictly above the
permutation breaks. The determinant of the permutation module is
quadratic, hence trivial on this square. By local stability applied
to that module minus $q_1$ and by dimension-zero induction, the
central constant of the induced character is
\begin{equation}\label{sc:permutation}
        e_M(\chi)\,e_K(\eta)^{q_1}/e_M(\eta\circ\Nr_{M/K}),
\end{equation}
where $K$ denotes the prepared ground and all upper additive
characters are trace characters. The auxiliary depth is
$q_1r-\delta+q_1-1$, so the same calculation applies. For odd $p$
the permutation constant has order dividing four by duality.
This proves the assertion.
\end{proof}

\begin{proposition}\label{sc:generic}
There is a finite Frobenius-stable set $\Sigma\subset\bar k$ such
that over every finite residue extension
\[
 s,s'\notin\Sigma,\qquad t\ne s,s'
             \quad\Longrightarrow\quad
            \epsilon(s,t)=\epsilon(s',t).
\]
The set may be chosen using a single curve over the label line,
of degree prime to $p$, with a place over $0$ of ramification
index and residue degree prime to $p$. Generically on this curve
the section $R-[s]L$ has an arithmetic inducing field and principal
character as in Lemma~\ref{sc:tate}.
\end{proposition}

\begin{proof}
First take any smooth geometrically integral curve of the kind
in Lemma~\ref{sc:tate}, with regular nonconstant label. We recover
the original split coordinates over $F$. No algebraic dependence
of the given bijections is assumed. Choose two distinct fixed
labels $t$, extending the residue field by degree prime to $p$ if
needed. Take two tests $T,T'$ of label $t$. By Proposition~\ref{eqr:child},
for any row $Y$ of different label the quotient of the split
factors against $T',T$ equals the arithmetic quotient. On taking
the variation between two rows its arithmetic primary part is a
Witt trace as in Lemma~\ref{sc:tate}. Indeed restriction to $K$
raises the primary variation to the $c$-th power. The prepared
row differs from the restricted one by a tame character. Its
unramified factor cancels since the two exponents are equal and
the residue character contributes only a prime-to-$p$ root.
Hence the reading descends, without a choice of the moving value
on a prime.

Use the one-block calculation of \ref{eqr:contact}, in the common
power bases. In the rectangle of two rows and two tests, the
translations in each slot have the same shift. Their quotients
therefore act by the actual unit characters. The monic and central
terms cancel. The remaining scalar is the inverse phase of the
average in Lemma~\ref{rigid:weak}(ii) when $D$ is even. Indeed
after the two perturbations are removed the preceding action is
common and irreducible, and orthogonality gives the flip divided
by its dimension. The cross product of an old increment and a
middle increment is strictly beyond index $D$. The two unshifted
rows are proportional also by comparing the second factors after
the flip in the nonzero functional equation.

Read the polynomial digits of Lemma~\ref{sc:coordinates} in
increasing order. Change the test character on its unchanged field
through index $i\le D/2$ with arbitrary last coefficient $z$.
This is possible since $i<J/2$. The moving translation is
unchanged. In the other translation divide $P_Y(M_T)$ by its
initial term, whose coefficient is proportional to $s(Y)-t$.
The unknown digit $f_i$ contributes a nonzero fixed multiple of
$f_i/(s-t)$ at index $i$, since the initial action on the reduced
representatives is common. Higher digits are invisible. Removing
the known lower terms and absorbing the nonzero scale in $z$
therefore gives
\[
                     \operatorname{tr}\frac{zf_i}{s-t}
\]
up to constants. Here and below the trace is the absolute residue
trace on the field of evaluation.

If $2i=D$, let $Q$ be the quotient of the two removed refinements.
The linear change in its summand is the polar pairing with a
unique vector $v$. Translation changes the average by $Q(v)^{-1}$,
a known trace term since the polar coefficient is proportional
to $s-t$. At two, for the separate polar coefficients $b_1,b_2$
and $\beta=\sqrt{b_2/(b_1+b_2)}$, one must retain
\[
 Q_0((1+\beta)x)/Q_0(\beta x)
           =Q_0(x)(-1)^{\operatorname{tr}(\sqrt\beta\,x)} .
\]
This follows by Witt addition. In particular the normalized sum
contains the factor $Q_0(\sqrt\beta)^{-1}$. No squaring of the
test change is involved.

Now descend through the free character digits $0<i<D/2$.
Extend the known part by the construction of
Lemma~\ref{sc:coordinates}. Change the test polynomial at relative
grade $i$ by an arbitrary coefficient $z$. The quotient of moving
translations is
\[
             1+\frac{(P_{T'}-P_T)(M_Y)}{P_T(M_Y)} .
\]
Its first increment is a fixed nonzero multiple of $z/(s-t)$ at
index $i$. The opposite evaluations involve only known
multiplications. Dividing by the chosen extension gives the same
trace reading for the next unknown character coefficient.
In both inductions the known operations have bounded degree,
with division only by units off the specified fiber. Each test
lifts over all further residue fields. Lemma~\ref{sc:recover}
successively gives regularity, with bounded degrees, of all the
coordinates on the perfected curve.

For a fixed column $C$ remove its label fiber. For either the
split or the arithmetic factor $G$, take the product
\begin{equation}\label{sc:balance}
                  G(Y,C)^B G(Y,Z)^{-A}.
\end{equation}
In the split calculation the exponent of the moving prime is
$BA-AB=0$. The remaining terms, including the monic terms, are
regular Witt traces up to field constants, by the recovered
coordinates, the middle calculation and the single test $Z$
in \ref{eqr:contact}. The arithmetic product has the same
regularity by Lemma~\ref{sc:tate}. The quotient has additive
value $B\epsilon(s(Y),s(C))$. Over extensions of degree $j$ a
power of $p$, this is constant on the points whose label has
full degree by \ref{eqr:residue}. The exceptions number
$O(q^{j/p})$ since the label is nonconstant. Apply
Lemma~\ref{sc:trace}(i), using local representatives on overlapping
opens if necessary. The values at any two ground points agree
since $p\nmid B$. This proves the curve assertion needed below.

We construct the requisite curve. First note that the label
over $K$ is the original label up to scale. After centering
let $s\mapsto w(s)$ be the injection on geometric labels given by
the closed scalar criterion. The angular determinant of a split
translation has ratios equal to the $m$-th powers of the ratios
of label differences, by the common graded multiplication.
Apply all residue twists in the first slot. The tame independence
of the error and the arithmetic tame variation formula give
\[
 \left(\frac{w(s)-w(t)}{w(s')-w(t')}\right)^{mc}
          =\left(\frac{s-t}{s'-t'}\right)^{mc}.
\]
Indeed norm pullback on residue units gives the power $c$, and
the permutation term in the arithmetic twist quotient cancels
in dimension zero. Cancel $m$ by Frobenius injectivity. With
$w(1)=1$, on an infinite set $w(s)=\zeta s$ for one $c$-th
root of unity. Compare the coefficient of $s^{c-1}$ in
$(\zeta s-w(t))^c=(s-t)^c$ for arbitrary $t$. This gives
$w(t)=\zeta t$ and $\zeta=1$.

Fix a test of a different label on this open subset, induced
from a field $L_0/K$ with character $\xi$. We describe a finite
constructible set of presentations in the sense of finitely many
varieties, allowing arbitrary choices of primes. Record the prime
polynomial of a totally ramified separable field $E/K$ of degree
$m$, the intermediate fields of a tower as in
Lemma~\ref{sc:prepare}, and a principal character $\theta$ of
$E$. Record also a prime in $E\otimes_K L_0$ in the product
basis. Test that its characteristic polynomial is Eisenstein,
that the last permutation break of this field $M$ is strictly
below $cu$, and that
\[
   \Sw_M\big((\theta\circ\Nr_{M/E})
             (\xi\circ\Nr_{M/L_0})^{-1}\big)
                =cA-\delta_M+m^2-1>0 .
\]
Here $\delta_M$ is its different exponent. This is exactly the
sole-break test by the final linear part of the subgroup formula.
The full denominator implies irreducibility on wild inertia,
so the induced row has the prescribed open scalar and a different
closed scalar from the test. Conversely every such row passes
these tests. In the last digit of the quotient character use
the trace dual to get the angular coefficient of its linearizer.
Take the norm to the ground \emph{before} removing the prime
power. The ratio of these angular norms for two rows equals the
$m$-th power of the ratio of their label differences from the
test. This follows from the same tame twist calculation and
induction for the twist quotient, where the permutation constant
cancels. A second fixed row determines the scale. Thus the label is
regular on a finite stratification of the perfection.

Require also that the induced wild class be invariant under the
original inertia. Check the conjugate by one generator of the
quotient of tame complements of order $c$, over geometric
constants. By Mackey this means that for some pair of embeddings
the norm characters agree on principal units of their compositum.
Indeed the wild stabilizers intersect in the wild group of that
compositum. Invariance suffices for extension to the original
inertia. The tame complement acts through a finite cyclic
quotient on the wild image. Scale the implementing operator to
have that order dividing the order of the quotient, then normalize
its determinant to one by coprimality with $m$. This extension is
unique with that normalization. Any power of Frobenius fixing
the class preserves it and extends it to the corresponding Weil
group, up to unramified twist.

All these tests, as well as isomorphism of towers carrying the
principal character, require only finitely many residue digits.
Indeed the input permutation breaks are bounded by $cu$ and
the depths of the inducing characters by the fixed upper
restriction and the subgroup rule. Differents of intermediate
fields are bounded by transitivity. In a tensor product the
discriminant of the product order bounds both the differents
and the loss of precision in writing integral elements in that
order. A factor in a compositum test can be specified by a prime
equation and both embeddings, testing generation by a minor
within that same bound. For the last permutation break use
the Newton polygon of the translated prime equation and the
subgroup rule. To test embeddings and containment of intermediate
fields use approximate roots beyond twice the derivative
valuation with an additional margin for all stored digits.
Hensel lifting gives unique roots in these neighborhoods, and
the different bounds root separation. Conversely arbitrary
sufficiently close prime equations preserve the fields and their
stored digits by the same argument. Finally norm evaluations
and vanishing of character coefficients are finite digit
operations by Lemma~\ref{sc:coordinates}. Project away the extra
digits and witnesses. This proves constructibility with its
geometric meaning. It also proves the criterion for equivalence
by testing an isomorphism of the last fields on all intermediate
generators and the final principal character.

We explain why the recovery on curves suffices on these varieties.
Stratify them into smooth geometrically integral pieces with
fixed input different and regular data. Discard pieces with
constant label. On a piece of dimension $b$ shrink to a finite
\'etale cover of a principal open $\{\Lambda\ne0\}$ of affine
$b$-space with a single generator $T$ and separable monic
relation. Choose a separating transcendence basis starting with
a Frobenius root or power of the label, and axes along which it
varies in every direction. This is possible by the primitive
element theorem and a linear change over finite constants.
On a coordinate line meeting this open each component maps onto
the open line and has bounded genus, boundary and data degrees.
Indeed its plane equation divides the equation in $T$ obtained
after clearing a fixed power of $\Lambda$, and the functions
in question have fixed presentations in these coordinates.
The curve bounds just proved are therefore uniform. For each
recovered digit $f$ take the sums over geometric fibers of
$T^j f$, $0\le j<\deg_T P$ for the monic relation $P$.
After a fixed Frobenius power these are ordinary finite \'etale
traces on the coordinate lines. Multiply by a sufficiently high
fixed power of $\Lambda$ and extend by zero. On every axis line
the functions are polynomials of bounded degree. Interpolation
on one product grid over $\bar k$ gives polynomials on the whole
affine space. The Vandermonde matrix in the distinct roots of $P$
recovers $f$ without division by the degree. Repeat on the
lower-dimensional complements. This proves constructibility
outside finitely many constant labels.

Take the inverse image of the section through $X$ in
Lemma~\ref{sc:coordinates}. For each remaining geometric label
the number of inequivalent towers is one modulo $p$ by
Lemma~\ref{sc:prepare}. The same holds at the geometric generic
point since having at least $j$ inequivalent representatives is
a constructible condition. Choose an orbit of size prime to $p$
there. Over its field of definition descend the tower and final
principal character. Indeed the isomorphisms to conjugates are
unique by Lemma~\ref{sc:prepare}, hence satisfy descent. Concretely
one may work over a finite Galois extension of the perfected
residue function field containing a representative and witnesses.
Unramified descent of the corresponding rings of integers is
finite free descent modulo each power of the prime, followed
by inverse limit. The principal character descends by the unique
linear coefficients on the successive grades in a descended
basis. Forget the choices of primes and take new ones there.
Only finitely many digits are needed, so a fixed Frobenius level
suffices.

Finite separable extensions are unchanged by passing to the
perfection. Take the ordinary separable model of the resulting
cover, retaining Frobenius roots in the coefficient functions.
Its degree is prime to $p$. At $0$
choose a place with ramification index and residue degree prime
to $p$ by the degree sum. Extend the constants by its residue
degree and take the component through the place. Its degree is
still prime to $p$, since the degree of the full constant field
divides the original degree. Away from finitely many fibers
every specified label has a point over an extension of degree
prime to $p$, again by the degree sum. For two labels take the
compositum. The curve comparison above applies there, deleting
also the column fiber. Descend by \eqref{eqr:powerlaw} and release
the later coordinates by Proposition~\ref{eqr:child}. Including all Frobenius
conjugates of the omitted labels proves the proposition.
\end{proof}

\subsection{Specialization of an inducing character}\label{sc:shift}

Fix the place over $0$ of Proposition~\ref{sc:generic}. Absorb
its residue extension in the ground field, let $x$ be a local
parameter and write $s=s(x)$, of strictly positive order there.
For a fixed original column $C$ of label $y\ne0$, put
\[
 \delta_X(y)=\epsilon(0,y)-\epsilon(s_0,y),
             \qquad s_0\notin\Sigma,\quad s_0\ne y .
\]
Choose $s_0$ over an extension of degree prime to $p$
if necessary. Proposition~\ref{sc:generic} and transposition show
that $\delta_X$ is constant for good $y$, that is, $y\notin\Sigma$,
$y\ne0$. Indeed for distinct good labels the error is constant
in either slot, and against $0$ use the proposition with column
$0$. On extending the residue field by degrees prime to $p$,
$\delta_X(y)$ scales by the degree by \eqref{eqr:powerlaw}.

Write $S_C(I)$ and $W_C(I)$ for the additive primary parts of
\eqref{sc:balance} divided by its value at $X$, on the split and
arithmetic sides respectively. Thus for $I$ of good label different
from $y$,
\[
                     W_C(I)=S_C(I)+B\delta_X(y).
\]
The split section $I_s$ through $X$ has $S_C(I_s)$ regular with
value zero at $s=0$. Indeed the initial coefficient of the
translation is nonzero there, the moving prime cancels and the
middle factor is given by translation of the quotient of the
actual two refinements. In the prepared field $K$ use the
arithmetic presentation $Y(x)$ of Proposition~\ref{sc:generic}.
By Lemmas~\ref{sc:trace}(ii) and \ref{sc:tate} and the tame
calculation in its proof,
\begin{equation}\label{sc:first}
         \operatorname{tr}_k\operatorname{ct}_x W_{C_K}(Y(x))
                         =cB\delta_X(y).
\end{equation}
Here a Witt representative is taken before absolute trace.
For the actual variation at odd $p$ the normalized homogeneous
averages have trivial primary part. At two the middle and
permutation constants together have a trace representative,
as checked in the next proof. We use only residue degrees prime
to $p$ in \eqref{sc:first}.

\begin{lemma}\label{sc:shiftlemma}
There is a totally tamely ramified extension $F'/K$, of degree
$n$ and with $N=cn$, and one full row $Y'$ over $F'$ having the
label of $X'$, such that for every original column $C$ of label
$y\ne0$, also after residue extension of degree prime to $p$,
\begin{equation}\label{sc:specialize}
                S'_{C'}(Y')=NB\delta_X(y)+h(y).
\end{equation}
Primes denote ordinary lifts except for $Y'$. The weights in
$S'$ are still $B,-A$. The function $h$ is a regular Witt trace
on $y\ne0$, regular with value zero at infinity. It is independent
of the later digits of $C$.
\end{lemma}

\begin{proof}
We give the construction on finite sets of digits. In particular
no specialization of the inducing field at $x=0$ is required.

\emph{The fields.}
Write the original prime as $t^c$, $t$ a prime of $K$. In mixed
characteristic write its equation as
$P(t^c)=0$, $P(v)=p-v^{e_0}u(v)$ with $e_0=v_F(p)$ and $u(0)$
a Witt unit. In equal characteristic take $P=p$ on the lifted
ring. For any of the inducing fields or their tensor fields of
degree $b$ over $K$ normalize a prime $z$ by
\[
 t=f(z)=z^b U(z),\qquad U(0)=1,\qquad
 \mathcal E_z=P(f(z)^c),\qquad D_z=\partial_z\log f(z),
 \qquad \partial_z=z\,d/dz .
\]
The normalization is possible since $b$ is a $p$-power. All
series are lifted to the Witt ring of the perfected coefficients.
The quotient by $\mathcal E_z$ gives the line ring, by the
initial order $bce_0$ modulo $p$ in mixed characteristic. Write
$w_z$ for the valuation of $D_z$ in the line, namely the
different exponent minus $b-1$ by the derivative of $f(z)-t$,
and $\Delta_z$ for the leading coefficient of $cD_z$ there.
Use as additive character on $F$ the trace modulo $\mathbf Z_p$
of the constant coefficient of the lifted argument divided by
$P(v)$, expanded at zero over $W[1/p]$. This is well defined
since a multiple of $P$ gives an integral constant. It has
conductor one by the constant $1/p$. The error is invariant
under this choice by the determinant law.

At fixed Witt precision write $X_0=[x]$ and make the substitution
\begin{equation}\label{sc:subst}
 \mathcal T_b(X_0^\lambda z^i)=Z^{ni+bb_0\lambda},\qquad
             t=T^n,\qquad T=Z^b(U')^{1/n}.
\end{equation}
Here $Z$ denotes a new prime in this calculation, $U'$ an
integral lift of the retained part of $\mathcal T_b U$ with
constant one, and the new relation is exactly $P((Z^{nb}U')^c)$.
Choose $b_0$ highly divisible, then $n$ sufficiently large, prime
to $b_0$ and the finite list of integers specified below, with
$n\equiv1\bmod 8$. This can be done by taking $n$ congruent to
one modulo a common multiple. The structural unit admits the
indicated root with constant one. The order modulo $p$ of the
new relation in mixed characteristic, or the order of $T$ in
equal characteristic, gives degree $b$ over the new ground.

We detail the uniformity needed to fix the moving field before
choosing the column. For any actual column the presentation of
Lemma~\ref{sc:prepare} is available after a residue extension
of bounded degree prime to $p$. The two tensor fields of degrees
$b=m^2,md$ have a uniform strict gap between the last permutation
break and the separation. Indeed the separate permutation
modules lie in the corresponding endomorphism modules and
the degrees of their normal closures are bounded. The two
input differents bound the tensor discriminant. At any fixed
precision the construction of Lemma~\ref{sc:tate} uses boundedly
many operations, including minor tests. After a fixed Frobenius
power their numerators and denominators range over fixed finite
dimensional spaces of functions with constant coefficients.
The orders at $x=0$ of their nonzero elements are bounded, also
after extension of constants, since a sufficiently long Laurent
truncation is injective on each space. This applies separately
to each of the finitely many pivot patterns. It requires no common
open for all columns.

Choose the old local precisions first, allowing the losses of
the inverse bases and the derivative bounds in the following
calculations. Use finite Laurent polynomials in $z$ at this
step. In an identity modulo $(\mathcal E_z,z^K)$ retain also
the witnessing multiple of $\mathcal E_z$, after clearing any
local poles. The finite coefficients of a witness may be read
by division at zero, allowing the resulting finite loss of Witt
precision. Clear fixed scalar denominators and choose the
Witt precision $p^s$ with that loss included. At this precision
the Laurent exponents in $X_0$ are bounded below and have bounded
$p$-power denominators. Choose $b_0$ clearing them with arbitrarily
high additional $p$-divisibility. A remainder of order $K$ in
the finite operations has new order at least $nK-O(b_0)$.
In mixed characteristic a $p^s$-ambiguity on retained support
with pole bound $nI+O(b_0)$ has field order at least
$n(bce_0s-I)-O(b_0)$. For formal coefficient calculations
keep the two bounds separately. Thus only finite old jets are
used, and no bound on the tails of an infinite list of lifted
coefficients is needed.

To the required precisions $Z^{bb_0\lambda}$ may be replaced
by $T^{b_0\lambda}$. In fact $T/Z^b=1+O(Z^{n/2})$ and a power
divisible by $p^h$ of this unit agrees with one modulo $p^s$
through orders $<p^{h-s+1}n/2$ for $h\ge s$, by the binomial
formula, also for negative powers. The parameter derivatives
have coefficients divisible by arbitrarily high fixed powers
of $p$. Consequently
\[
  \partial_Z\log T\equiv \mathcal T_bD_z,\qquad
       w'_Z=n w_z+bb_0\operatorname{ord}_x\Delta_z .
\]
For the second assertion write $cD_z$ as $z^{w_z}$ times a
unit with prescribed leading coefficient, retaining the witness
modulo the relation. Its first transformed monomial gives the
asserted order.

For an embedding $z=u^j U_1(u)$ of normalized primes start with
$Z=U_2^j(\mathcal T_{bj}U_1)^{1/n}$, where $U_2$ is the new prime
corresponding to $u$. The same binomial estimate gives the
composition identity to any prescribed multiple of $n$.
The derivative valuation of the prime equation is bounded by
a fixed multiple of $n$ by the preceding calculation. Hensel
correction therefore gives actual embeddings with the required
precision. To check that the new joint field is the compositum,
express the old joint prime in the product basis, with denominator
bounded by the discriminant. The transformed combination of the
$n$-th powers of the two new primes agrees with the $n$-th power
of the new joint prime through order $>n$. The compositum thus
contains an element of order $n$, and its value group also
contains $b$. Since $(n,b)=1$ it is the whole field.

We check persistence of the permutation bound. For a prime
equation $P_z$ of the moving line of degree $b>1$ put
$c_i=[V^i]P_z(z(1+V))/z^b$, $1\le i\le b$. Thus $c_b=1$ and
$v_z(c_1)=w_z$. By the Newton polygon and the subgroup formula
the greatest relative displacement and the last upper break are
\[
 \max_{2\le i\le b}\frac{w_z-v_z(c_i)}{i-1}=\delta,\qquad
                       (w_z+\delta)/b.
\]
Indeed the sum of the relative displacements is $w_z$, and at
their maximum the final linear part of the subgroup function
applies. Transform the multiplication matrix of the old prime
in the basis of powers of $Z^n$. Its inverse basis loses at most
$(b-1)n$ orders since the values are distinct modulo $b$.
Thus the translated coefficients for $Z^n$ have orders
$n v_z(c_i)+O(b_0)$ up to the necessary cutoff. Conjugate
prime ratios have residue one by the normalization, so passing
from $Z$ to $Z^n$ preserves all relative displacements.
The last upper break is multiplied by $n$ up to $O(b_0)$.
The fixed opposite line undergoes ordinary tame extension.
The strict gap therefore persists for the product permutation
module.

\emph{The character on the moving field.}
For a series unit $v$ use the $p$-adic logarithm of its constant
term, zero on residue lifts, plus the formal logarithm after
division by that term. With $\operatorname{CT}_z$ denoting the
local constant coefficient, represent a principal character by
the absolute unramified trace modulo $\mathbf Z_p$ of
\begin{equation}\label{sc:log}
      \operatorname{CT}_z L(z)\log v+\sigma(v),\qquad
              L(z)=\sum_{i=0}^I L_i z^{-i}.
\end{equation}
Here $\sigma=0$ at odd $p$. At two, if
$v(0)=[\overline{v(0)}](1+2a_v)$, use
$\sigma(v)=[\gamma\bar a_v]/2$. Indeed pull the character back
to lifted series units. Starting at the last positive index
where it is nontrivial, recover the additive functional on each
$W$-grade by the trace pairing, subtract its logarithm term
and descend. On constants use $\log(1+pW)=pW$ at odd $p$.
At two first use $\log(1+4W)=4W$, then the quotient
$(1+2W)/(1+4W)$, giving the displayed extra term. In equal
characteristic one can take $L_0=\gamma=0$. In families this
procedure uses regular coefficients on a dense open of the
perfection. Indeed recover each additive functional on its
deepest $p^jW$ first by the free-digit argument of
Lemma~\ref{sc:coordinates} and descend. The denominator loss
is bounded by the order of the original character and the
finitely many logarithm denominators through degree $I$.
For a defined character this representation is compatible
with norm on extensions of residue fields.

Take the nonpositive terms of $n\mathcal T_bL$ with fixed lifts
to the chosen precision. We check descent to the field and give
the correction at two. The kernel on units is generated
topologically by
$1+\mathcal E_z p^h[\rho]z^j$, $j,h\ge0$, by successive
approximation in $(p,z)$. In the logarithm put
\[
 K_d=(-1)^{d-1}p^{hd}L\mathcal E_z^d/d,\qquad
 C_{j,d_0}=\sum_{d=d_0p^\alpha}
            \Phi^{-\alpha}\bigl([z^{-jd}]K_d\bigr),
                \quad p\nmid d_0 .
\]
Brackets with an exponent denote coefficient extraction. The
grouping follows by taking traces against $[\rho]^d$ on all
residue fields. Distinct prime-to-$p$ exponents are detected
separately by the free-digit argument. Thus the $C_{j,d_0}$ are
integral except at two for $j=h=0$, $d_0=1$, where the residue
modulo integrals is $-[\gamma]/2$.

Only boundedly many $d,h$ matter here, including on the new
field. Indeed the new pole is at most $n(I+1)$ and every
nonconstant factor of the new relation starts at least at $n/2$.
At most $2(I+1)$ such factors can occur. All others contribute
$p$, and $d-v_p(d)$ tends to infinity. Require $n$ prime to
all retained $d$, and $d\mid b_0\lambda$ for each retained
parameter exponent. A monomial $X_0^\lambda z^{-i}$ contributing
at new index $j'$ satisfies
$ni-bb_0\lambda=j'd$. Thus $i=jd$ with $j\ge0$, by the lower
bound on $\lambda$ and the size of $n$. After inverse Frobenius
the requested exponent is independent of $\alpha$, giving
\begin{equation}\label{sc:grouped}
 C'_{j',d_0}\equiv
       n\sum_{j\ge0}[X_0^{d_0(nj-j')/(bb_0)}]C_{j,d_0}
                       \pmod{\text{integral coefficients}} .
\end{equation}
In particular coefficient extraction is made after grouping.

At two the defects are $-[\Gamma_j]/2$ at the new indices
$j\ge0$ for $h=0,d_0=1$, with
$\Gamma_j=[x^{-j/(bb_0)}]\gamma$. Take $\Gamma_0$ for the
new constant correction in \eqref{sc:log} and add to the new
multiplier
\[
       \sum_{j>0}[\lambda_j]Z^{-j}/4,\qquad
          \lambda_j=\Gamma_j+\sqrt{\lambda_{2j}},
\]
starting with zero above the support bound $O(b_0)$. Through
these indices the relation is $2$. For $j>0$ the first two
powers of the logarithm give
$([\lambda_j]-[\sqrt{\lambda_{2j}}])/2$ modulo integrals in
the grouped test. All powers $d\ge3$ are integral since
$d-2-v_2(d)\ge0$, as are the terms with $h>0$. At $j=0$
this addition has no constant term. This proves descent in
both characteristics. Give the moving prime additive value
zero. We have fixed one character on the new moving field
independently of any column. On an ordinary fixed field use
norm pullback, given on positive series by $nL(Z^n)$ by
multiplication over the tame conjugates.

\emph{The last digit and the middle.}
On a joint field the pullback of \eqref{sc:log} on units with
constant one under the norm for $z=f_1(u)$ has multiplier
$L(f_1(u))\,\partial_u\log f_1(u)$. Indeed the formal extension
is finite free in powers of $u$ by the initial order of $f_1$.
The lower relation maps into the upper relation with unit
quotient, so its norm specializes to the field norm. Take the
trace of the formal logarithm over the coefficient fraction field
and use residue substitution. Explicitly the coefficient of
$z^0$ is the residue with differential $dz/z$, and summing
the residues on the conjugates gives the trace. In the same
way the additive multipliers for the two trace characters are
\[
          S_z=cD_z/\mathcal E_z,\qquad
          S'_Z=cn(\partial_Z\log T)/P(T^{nc}).
\]
Use the inner expansion at zero in both expressions. At grade
$-w_z$ the additive coefficient is $\Delta_z$ in residue trace
units, since a discarded multiple of the relation contributes
integrally.

Let $L^*$ be the signed sum of the pulled-back multipliers for
the quotient character $\chi$, of depth $H$, and put $M=H+w_z$.
Let $\omega$ be its last digit and $\ell=\omega/\Delta_z$.
For a column of nonzero label $y$ the angular norm calculation
in Proposition~\ref{sc:generic} gives
\begin{equation}\label{sc:angular}
 \operatorname{ord}_x\ell=0,\qquad
              \ell(x)/\ell(0)=(1-s(x)/y)^{1/m}.
\end{equation}
Indeed in the normalized prime basis the angular norm raises the
leading coefficient to the $m^2$-th power up to a fixed factor,
while the angular determinant ratio is the $m$-th power of the
label ratio. For the smaller test the leading value is fixed by
the common restriction at $a$, so the ratio is one.

On increments of order at least $nH/3$ the new multiplier is
$n\mathcal T_b L^*$ to the chosen precision. The $n$ from
differentiation of the old powers cancels the root exponent
in the embedding of primes and the parameter derivatives
disappear. Norm increments on either constituent have order
at least $nH/(3b)$, so the correction supported in $O(b_0)$
at two is invisible. Only bounded logarithm powers enter this
calculation, at most $3(I+1)/H$ for a pole bound $I$ of the
joint multiplier. In the additive expressions the number of
nonconstant factors in the reciprocal is bounded by the same
positive-order argument. These and the kernel bounds above
justify the choice of all old precisions before $b_0,n$.

Apply \eqref{sc:grouped} with $K_d=(-1)^{d-1}L^*/d$. For
$j>H$ all groups are integral. At $H$ only the group $d_0=1$
remains, with coefficient $[\omega]/p$ modulo integrals.
For $j'\ge nH-bb_0\operatorname{ord}_x\omega$ no lower $j$
can contribute, by the integer gap and the lower bound on
parameter exponents. The leading monomial of $\omega$ gives
precisely the new last digit. Thus
\begin{equation}\label{sc:depth}
 H'=nH-bb_0\operatorname{ord}_x\omega,\qquad
 H'+w'_Z=nM,\qquad H'\equiv H\pmod2 ,
\end{equation}
where we used \eqref{sc:angular} and an extra factor of two
in the divisibilities of $b_0$.

Choose an old strict linearizer $v=z^{-M}[\ell]u$ with
$u\in1+zW[[z]]$. For odd $p$ prescribe on the closed half the
additive pairing with $v$ applied to the logarithm truncated
through degree $p-1$. This is multiplicative since
$p\lceil H/2\rceil>H$. Its linearizer is obtained by additive
duality on the truncated logarithm ideal. Subtract
$(-1)^{d-1}S_zv/d$ for $1\le d<p$ in the grouped calculation.
All groups vanish modulo integrals for $j\ge\lceil H/2\rceil$.
At $j'\ge\lceil H'/2\rceil$ smaller $j$ are excluded by the
same integer gap. This proves the corresponding prescription
with $\mathcal T_b v$ in the new field.

At two subtract only $S_z v$ at $d=1$. For $H=2j$ prescribe
in addition, in additive notation,
\[
 \chi(1+[\rho]z^j)-\Psi(v[\rho]z^j)
            =\operatorname{tr}\bigl([\sqrt\omega\,\rho]/4\bigr).
\]
Both sides have polar coefficient $\omega$ by multiplication
and Witt addition, respectively. A free relative digit of $v$
therefore supplies the required linear correction. This rule
holds on all residue extensions. Indeed modulo grade $2j+1$
the norm of $1+[\rho]z^j$ has terms
$1+\operatorname{Tr}[\rho]z^j+[e_2]z^{2j}$, with $e_2$ the
second elementary symmetric function of the conjugates.
The extra defect is the trace of $[\omega e_2]/2$. In the sum
of the Witt lifts of the conjugates the second digit in powers
of two is $\sqrt{e_2}$, giving exactly that trace after
multiplication by $[\sqrt\omega]/4$.

Thus at the old middle the only nonintegral grouped defect is
$[\sqrt\omega]/4$ at $d_0=1$. For $j'\ge H'/2$ the requested
exponent $(nH/2-j')/(bb_0)$ is at most
$\operatorname{ord}_x\omega/2$. Factoring out the first monomial
shows that only equality contributes, even modulo four.
Since $n\equiv1\bmod8$, this is precisely the new middle rule.
In particular the old middle contributes nothing on new strict
grades. For odd $H$ the integer gap suffices.

\emph{The stationary value.}
Apply \eqref{sc:stationary} using these linearizers. For the
additive term the new constant coefficient is $n$ times the
old Laurent constant at $x=0$. Indeed a retained
$ni+bb_0\lambda=0$ with $i<0$ is impossible by taking the
$p$-divisibility of $b_0\lambda$ above the fixed bound for
$-i$. Positive $i$ remain positive. Only $i=\lambda=0$ can
contribute.

For the multiplicative term omit $[\ell]$ first. Compute the
norm of $z^{-M}u$ on each inducing field in the relative power
basis. Its transformed matrix computes the norm of
$\mathcal T_b(z^{-M}u)$ on the basis of $n$-th powers of the
new prime, by the embedding calculation. The orders are distinct
modulo the relative degree $j$, so the inverse basis loses at
most $(j-1)n$ orders. Thus the determinant is correct to the
required precision. Divide the old norm by its prime power
and residue lift, using a series with formal constant one.
Indeed normalized prime embeddings give residue one for the
norm of the prime divided by the lower prime, including at two
where any actual minus sign is retained in the positive digits.
The transformed series starts in positive order at least $n/2$
after its constant, hence only bounded logarithm powers matter.
The same constant-coefficient argument gives $n$ times the old
traced constant. The extra positive correction at two is invisible
here as well.

At two the normalized average in \eqref{sc:stationary} at an
even depth is
\[
  \mathcal G(k)=|k|^{-1/2}\sum_{\rho\in k}
                   \mathrm i^{-\operatorname{tr}_k[\rho]},
             \qquad \mathcal G(k)^2=\mathrm i^{-[k:\mathbf F_2]} .
\]
For the square sum first over pairs of fixed sum $v$.
The polar form gives the linear character with coefficient
$v+1$, so only $v=1$ contributes. Use \eqref{sc:permutation}
with $r$ so large that the strict stability bound persists
after substitution and $br>2w_z$. For the auxiliary norm
character at its last grade the nonlinear norm terms have
order $\ge2(br-w_z)/b>r$, so trace gives its last digit.
Its angular ratio is one. Its depth $br-w_z$ and $H$ have
opposite parity, since $M=cA$ or $cB$ is odd. Use the preceding
calculation also for this character, pulling the fixed auxiliary
character up by norm. Its linearizer on the ground is still a
square for the trace additive character. The exponent of
$\mathcal G$ in the quotient of the two factors is $1$ or $-1$.
On division by the reference the exponent is even, giving a
traced constant preserved by \eqref{sc:depth} and
$n\equiv1\bmod4$. The remaining auxiliary ground factors cancel.
This verifies the trace convention in \eqref{sc:first} and
accounts for the permutation constant under substitution.

There remains the genuine unit
\[
                U_\ell(T)=\mathcal T_1[\ell(x)/\ell(0)] .
\]
By the binomial estimate after \eqref{sc:subst} this is a ground
unit to the required precision. On an ordinary fixed line the
norm lift is trivial on it. Indeed its series uses powers of
$T^{b_1}$ with $b_1=b_0/p^e$ above all old depths, after clearing
the fixed Frobenius denominators. The product over the $n$
rotations uses powers of $T^{nb_1}$ since $(n,b_1)=1$. This
calculation of the norm is valid after adjoining the rotations
and descends as an identity of units. On the moving inducing
field $E'$ keep the actual character $\theta'$ constructed above.
The correction for the smaller test is zero and that for the
column in the balanced product is
\[
               h(y)=-Bm\,\theta'(U_\ell(T)).
\]
The sign is from $\chi(v)^{-1}$ and $m$ is the relative degree
of the joint field. By \eqref{sc:angular} the digits of this
unit are regular on $y\ne0$ and specialize to one at infinity
since $s(x)$ has positive order. Lemma~\ref{sc:coordinates}
applied to the fixed principal character gives the asserted
regularity. This step uses no bounded logarithm on a shallow
unit.

Finally \eqref{sc:depth} and the permutation bound give the
two separations $Nu,Na$, of full denominators. Thus the induced
new row $Y'$ is irreducible on wild inertia. One column places
it in the ball of the given open scalar. Every nonzero original
label is excluded as a closed label of $Y'$ by its corresponding
column. The label calculation in Proposition~\ref{sc:generic}
applies with $N$ in place of $c$. The label of this one row is
defined over the ground residue field by equivariance and hence
is the label of $X'$. By Proposition~\ref{eqr:child} their errors against
$C'$ cancel. Against the smaller test use the unequal comparison.
Consequently the new arithmetic variation equals the split
variation. Equation~\eqref{sc:first} and the calculation above
give \eqref{sc:specialize}. Any additional residue extension
of degree prime to $p$ used for the column is removed by the
norm rule for $h$, the power rule for the original error and the
arithmetic expression for the new variation. Indeed the
unramified permutation determinant in that expression cancels
between rows of equal conductor.
\end{proof}

\begin{proposition}\label{sc:constant}
If $p\nmid A$, the error in the scalar ball is constant on the
ordered pairs of distinct labels.
\end{proposition}

\begin{proof}
Keep the row $Y'$ of Lemma~\ref{sc:shiftlemma} fixed. In the
following $Z$ again denotes the smaller test. We take the
constant at infinity in the column variable of
\eqref{sc:specialize}. The calculation uses a norm of a single
polynomial. No inducing character will be varied in this step.

Choose the actual aligned polynomial $P'$ of $Y'$ relative to
$X'$ and put
\[
 H(z)=\Nr_{F'(z)/F(z)}(P'(z)/R(z)).
\]
This has denominator dividing $R^N$ and positive excess over one
in \eqref{sc:weight}, since the labels agree and each embedding
preserves the extended filtration. Write $\langle\ \rangle$
for removal of the multiplicative residue lift of a unit.
For a proper perturbation $H$ of one whose evaluations are units,
put in additive notation
\begin{equation}\label{sc:functional}
 \begin{split}
 L_C(H)={}&\psi_F\bigl(-(mB-dA)[z^{-1}]_\infty H\bigr)\\
    &+B\theta_C(\langle H(M_C)\rangle)
             -A\theta_Z(\langle H(M_Z)\rangle).
 \end{split}
\end{equation}
This is additive on products. For our norm it is exactly the
contribution from the two fixed tests and the monic factors
in $S'_{C'}(Y')$. The other contributions are the inverse
moving evaluation and the direct reference evaluation on
\[
              \left\langle P_C(M)^B/V(M)^A\right\rangle
                   \qquad(M=M_{Y'},M_{X'}).
\]
Indeed use \ref{eqr:contact} and the monic convention of
\eqref{vp:variationeq}. The subleading difference of the norm
is already a trace, with weights $mB-dA$, and acquires no
further factor $N$. Evaluation commutes with the determinant
defining the norm, also for inseparable split fields. The two
rows may be given identical removed refinements since their
labels agree, so the weak quotients cancel.

For precision on the fixed tests, the ordinary lift has the
original multiplication on the extended field and principal
character composed with norm. On an original unit its value
is the $N$-th power by the determinant prescription on the
repeated centralizer, unchanged by \eqref{sc:unitmove} since
the strict correction is repeated with the trace multiplier.
After adjoining the tame rotations the lifted action is
invariant. Its $N$-th power on any principal unit is therefore
its value on the norm, giving the assertion by cancellation of
$N$. In descending through the aligned linear readings the
residual character is invariant at each step. The rotation
acts on grade $i$ by the $i$-th power of a primitive $N$-th
root up to choice of generator, so the reading vanishes unless
$N\mid i$. At old middle grades use the actual $N$-th power
of the refinement, including its linear part at two. A new
middle when $N$ is even is at odd $p$, and the invariant
linear defect on the nontrivial rotation grade vanishes.
The principal character assertion descends from the auxiliary
constant field by surjectivity of the unramified norm on
principal units, grade by grade by the residue trace. The
linear and middle readings descend by the same perfect pairing.
In particular this argument divides no phase by the degree
needed to adjoin the rotations.

Change the character of $C$ at fixed multiplication through
$\lfloor D/2\rfloor$ as in Lemma~\ref{sc:coordinates}. Neither
the right side of \eqref{sc:specialize} nor the moving evaluations
change. At an integral middle the weak terms still cancel.
Since $p\nmid B$, these changes annihilate $H(M_C)$ after
removal of the residue. We claim that
\begin{equation}\label{sc:strict}
                            m\nu_D(H-1)>D/2 .
\end{equation}
Indeed expand $H=1+\sum_{i=1}^N h_i/R^i$, $\deg h_i<m$.
At the first nonzero relative grade $r$ the evaluation on
$R-[y]L$ gives a nonzero Laurent polynomial in $y^{-1}$, since
different denominator indices give distinct powers. If
$r\le D/2$, choose a good $y$ detecting it over a sufficiently
large residue extension of degree prime to $p$ and take a
character of index $r$ nontrivial there. This is a contradiction.

We choose the columns for the calculation at infinity. In the
graded field put $\tau=\bar L^B/\bar V^A\in k^\times$.
There are monic polynomials $P_y$ of degree $m$ such that
\begin{equation}\label{sc:rotation}
 R^B+[-\tau][y]^B V^A=\prod_{\zeta^B=1}P_{\zeta y},
       \qquad P_y=R-[y]L+\text{terms of weight }>w .
\end{equation}
The sign inside the residue lift matters at two. The initial
factorization holds in the graded ring. At each higher grade
write the error as a polynomial in the symbol of $R$ of degree
$<B$, since $mB-dA>0$. For the factor at $\zeta y$ evaluate
this polynomial at $\zeta y\bar L$ and divide by
$B(\zeta y\bar L)^{B-1}$. Interpolation gives exactly the change
required in the product. Completeness and uniqueness give the
factors over their respective fields of definition with Laurent
digits at every finite precision. Take the tests $C_y$ of
Lemma~\ref{sc:coordinates} with this multiplication and regular
choices on a nonempty open.

For either fixed multiplication $M$ on the moving side the
Laurent constant of its character evaluation is zero. Indeed
$r_M=R(M)^B/V(M)^A$ is integral. By \eqref{sc:rotation} the
product of the principal arguments over the rotations is the
principal part of $(r_M+[-\tau][y]^B)^B$. Divide by the entire
multiplicative residue lift. The result is regular at infinity
with value one. Apply the homomorphism before trace constructed
in Lemma~\ref{sc:coordinates}. All rotations have the same
additive Laurent constant, by invariance of exponent zero.
Cancel $B$ on Witt vectors and use injectivity of coefficient
extension. This proves vanishing without dividing by the
splitting degree. The argument works on any fixed split row
in the ball with any one principal character.

It remains to show that the traced Laurent constant
$\mathcal L(H)$ of \eqref{sc:functional} along these columns
is zero. It respects identities of phases over the indicated
residue extensions by Lemma~\ref{sc:trace}(ii). First, for
$a_1$ in the residue field and $\deg h_1<m$,
\begin{equation}\label{sc:elementary}
  \mathcal L(1+h_1/(R-[a_1]L))=0
       \qquad\bigl(m(\nu(h_1)-w)>D/2\bigr).
\end{equation}
Use the row with polynomial $R-[a_1]L$ and change its
presentation by $h_1$. By \eqref{sc:unitmove} these are the
same row with the strict correction on the positive action,
and the middle reading is unchanged. The full variation against
$C_y,Z$ is zero. Both moving constants vanish by the preceding
paragraph applied over $F$ itself. This gives
\eqref{sc:elementary}, including the monic factor.

We give the finite precision argument for generation by these
fractions. Expand in negative powers of $R$, allowing infinitely
many denominator indices. A term $h_i/R^i$ of relative grade
$r=m(\nu(h_i)-iw)$ has valuation at least $(r+i\Delta)/m$
on $M_Z$, since only the constant $V$-block survives and
$R(M_Z)$ has valuation $-B/d$. Only index one contributes
to the subleading term at infinity in $z$. On $M_{C_y}$ the
term has grade at least $r$, and at any fixed precision $K$
its coefficients at $y=\infty$ have orders at least $i-c_K$
for a constant $c_K$ independent of $i$ and the numerators of
nonnegative relative grade. Indeed the initial coefficient of
$R(M_{C_y})$ is a fixed multiple of $y$. Factor out $[y]^{-i}$.
Normalized numerator monomials in a valuation basis are products
of one of finitely many representatives and powers of normalized
ground units. Each coefficient through precision $K$ in any
integral power of a principal series uses at most $K$ positive
factors, also for negative powers. The remaining pole orders
are thus bounded. The character evaluation is regular at the
identity with additive value zero. Consequently for large $K$
only grades $\le K$ matter and, through these grades, indices
above some fixed $i_0$ are invisible to the constant. This
also justifies the geometric expansion of the fractions in
\eqref{sc:elementary} at $y=\infty$.

At grade $r>D/2$ the first terms of the fraction minus one in
\eqref{sc:elementary} have coefficients
$\bar h_1\bar L^{i-1}a_1^{i-1}$ at denominator indices $i\ge1$.
Each belongs to a single homogeneous line. After a residue
extension of degree prime to $p$ take sufficiently many distinct
$a_1$ and use the Vandermonde matrix to match any prescribed
list through index $i_0+K-r$. Divide out the product and
proceed in increasing grade. Cross terms have higher grade and
each loss of a denominator index costs at least $\Delta\ge1$
grades by \eqref{sc:weight}. Thus discarded terms cannot enter
a later retained range. This proves $\mathcal L(H)=0$ under
\eqref{sc:strict}. Descend the auxiliary residue degree by
the trace rule.

Take the constant at infinity in \eqref{sc:specialize} on the
open set of good labels. All contributions on the left vanish and $h$ has
value zero there. Since $\delta_X$ is constant there and
scales by residue degree, Lemma~\ref{sc:trace}(ii) gives
$NB\delta_X=0$. Both integers are prime to $p$. For a prescribed
$y\ne0$ now take the straight section $R-[y]L$. On this section
the left side less $h$ is a regular Witt trace near the point,
since both row labels are zero and all the required initial
units are nonzero. Its trace vanishes on this open set. The
regular-point assertion of Lemma~\ref{sc:trace}(ii) gives
$\delta_X(y)=0$ also at the specified point.

This proves equality with any good row against every distinct
column. Repeat with each prescribed center and, for any finite
list of centers, choose a common auxiliary label outside the resulting
finite sets over a residue extension of degree prime to $p$.
Transposition gives the same assertion in the other slot.
Varying one slot at a time and descending by \eqref{eqr:powerlaw}
proves the proposition.
\end{proof}

\begin{proposition}\label{eqr:constancy}
Let $X$ be totally wild of degree $m$, and let $0<u<a(X)$.
Suppose that $X$ is scalar on $G^u$. In the ball of totally
wild representations of degree $m$ agreeing with $X$ on
$G^{u+}$ the error is constant on ordered pairs with distinct
restrictions to $G^u$. Its value is one if $p$ is odd.
\end{proposition}
\begin{proof}
The scalar on $G^{u+}$ kills the commutators of $G^u$ with
wild inertia since it extends to a character of $G^u$.
Hence every member of the ball is scalar on $G^u$, by
irreducibility on wild inertia. If two different restrictions
occur, the index $D=d_X(u)$ is integral by \eqref{eqr:distance}.
The restrictions are precisely distinguished by the labels
in Lemma~\ref{sc:coordinates}. All the members have the same
self conductor, since their endomorphisms are trivial on
$G^u$ and agree above it. They have the same first smaller
separation by Lemma~\ref{eqr:detector}. Apply
Proposition~\ref{eqr:child} if $p\mid A$ and
Proposition~\ref{sc:constant} otherwise. By transposition
the common value is its own inverse, and it belongs to
$\mu_p$ by Proposition~\ref{eqr:full}.
\end{proof}

\subsection{Three split factors and the arithmetic presentations}
\label{eqr:bridges}

Suppose $p=2$ and $m\ge4$. In this subsection and the next
section we use the scalar restriction and the constancy of
Proposition~\ref{eqr:constancy}. In particular the equality of
errors for two columns of one label is available over each field
separately. We use the notation of \S\ref{sc:unit}, allowing both
parities of $A$. Thus $D=A-\Sw(\operatorname{End}X)$,
$0<D<J$, and $B$ is odd. As before $Z$ denotes the immediate smaller test.

\begin{proposition}\label{eqr:cycle}
For a fixed reduced column $g$ of the leading grade at $D$ the
polynomials $R-\alpha g$, with $\alpha$ ranging over integral
lifts, admit aligned compact data varying regularly in the
residue digits. After a totally ramified tame extension of odd degree $c$
the same polynomials can be used with index $cD$, taking the
norm on principal units and the $c$-th power of the removed
refinement at the middle, if present.

Let $Y_r$ be the totally wild parameters of three such lines
whose polynomial differences are given by one column times $\alpha_r-\alpha_s$, with the three residues
distinct. In cyclic order put $l_r=(\alpha_r-\alpha_{r^-})/
(\alpha_r-\alpha_{r^+})$. Then
\[
       \prod_{r\to s}G_F(Y_r,Y_s)
       \doteq\prod_r\omega_{C_F(Y_r)}(l_r)
                    \prod_{r\to s}(\operatorname{ph}\mathcal G_{rs})^{-1}
\]
on the split side. Here $\mathcal G_{rs}$ is the average of the
quotient of the two removed refinements in the common coordinate
of Lemma~\ref{rigid:weak}, and is one for odd $D$.
\end{proposition}
\begin{proof}
The first assertion follows from Lemma~\ref{sc:coordinates}
by prescribing the polynomial first. Its construction uses
$D<J$ and is valid for arbitrary lifts of the first digit.
For transfer let $M$ be the full field on any one line and
$K/F$ the totally ramified tame extension. The degrees are coprime.
In the weighted basis of \eqref{dis:isometry} the valuations
on $MK$ are therefore split and the old indices are multiplied
by $c$. On the repeated space use the direct sum of the
original fields with the indicated lattice shifts. The simple
character on positive units of the matrix centralizer acts by
the original principal character on the determinant over $M$.
On $U_{MK}^1$ this determinant is the norm to $M$.
The interior calculation of Proposition~\ref{eqr:power} identifies
the resulting character on the $K$-linear group with the one on
the supplied line.

In particular the strict equality \eqref{align:strict} transfers
on this very multiplication. Indeed on the repeated strict
group the diagonal blocks give the original equality, and
both characters and the perturbation trace character are
trivial on the two triangular parts. Use the decomposed
lattices of \S\ref{align:contsec}, with the weights on the
summands. The trace of a $K$-linear endomorphism over $F$ is
the trace over $F$ of its $K$-trace. At a middle grade, $c$
odd implies $D$ even. Every residue direction there is given
by an original increment on the diagonal copies. Its character
and its removed trace term are both raised to the $c$-th
power. This proves the assertion over any residue stage, by
making the totally ramified extension after the residue
extension.

Apply Lemma~\ref{eqr:contact} on each edge with the same $Z$.
In the product all the $Z$-quotients, the readings at its
multiplication and the monic terms telescope. The self factor
and the column sign together have exponent $mB$ on the
determinant at $-1$. In the remaining two evaluations at
$M_{Y_r}$ the common column cancels, giving $l_r^B$.
On principal ground units this is the central character,
and residue lifts have odd order. Cancel the odd power $B$
on primary phases. This also proves the formula for any
common column obtained by taking a fixed linear combination
of several columns of different grades, provided its leading
grade is the indicated one.
\end{proof}

We next justify the use of presentation spaces when the pair
Swan conductor is even. A tensor of the two inducing fields
can be a product. We shall choose the two auxiliary columns
together, so that the Tate calculation on a curve is needed
only where both tensors are totally ramified fields.

\begin{proposition}\label{eqr:recovery}
Suppose that $A$ is even, $D>2$, and that, outside
finitely many geometric labels, each label has a representative
scalar on the closed group at $u-1/m^2$. Then, after excluding
finitely many labels, the split compact coordinates of the wild
classes are constructible functions of their arithmetic
presentations. The same conclusion holds for odd $A$ without
the extra conditions.

More precisely, one may use the presentations after the fixed
tame extension of Lemma~\ref{sc:prepare} and test invariance
under the original inertia. One may also record a totally
ramified inducing field over the original ground field, when
it exists, by its prime equation and principal character.
The assertion includes the break functions $d_Y$, the
different exponents, wild irreducibility of a pair tensor,
and orbit sizes of the ramification groups on single lines
and on pairs of lines.
\end{proposition}
\begin{proof}
For odd $A$ the coordinate assertion is the construction
in the proof of Proposition~\ref{sc:generic}, before taking
the inverse image of a section. We give the extra argument
for even $A$ and the ramification tests for both cases.
In this proof the field on which we want the split coordinates
is denoted by $F$. Any earlier tame extension is included in
$F$. A further extension $K/F$ as in Lemma~\ref{sc:prepare}
is used for the presentations only.

Write $v=u-1/m^2$. Fix an allowed label $t$ and a
representative $T_0$ as in the assertion. Then
$d_{T_0}(v)=D-1$. The rows at $t$ have distance at most
$D-1$ from it by integrality, so all have the same open
scalar at $v$. They are scalar on the closed group there
by the wild commutator criterion. For two different next
digits the tensor with the second row dualized has sole
break $v$ and Swan conductor $A-1$. The full denominator
forces total wildness as in Lemma~\ref{sc:tate}. Thus for
such rows $T_1,T_2$ one has
\[
 \dim\Hom_{P_F}(\operatorname{End}T_1,\operatorname{End}T_2)
          =\dim\operatorname{End}_{P_F}(T_1\otimes T_2^\vee)=1 .
\]
For any fixed totally wild $Y$, at most $m^2-1$ choices of
the next digit can fail to give a totally wild tensor
$Y\otimes T^\vee$, even allowing every continuation of each
digit. Indeed each failure requires a different nontrivial
constituent of $\operatorname{End}Y$.

Use $m^2$ fixed comparisons of one label and distinct next
digits, and a second set at another label. For every row
one of the comparisons at a different label gives a totally
wild tensor. In particular its joint field is totally
ramified of degree $m^2$ over $K$. This provides the prime
presentations in the proof of Proposition~\ref{sc:generic}.
In the converse direction test individual wild irreducibility
as well. In Mackey's formula, on every nonidentity orbit of
pairs of embeddings of the inducing field, the two norm
characters must be distinct on principal units of the
compositum over geometric constants. Indeed the stabilizer
intersection in wild inertia is its wild subgroup. For
the comparison with the fixed column require the joint
prime, the strict bound on the permutation breaks and the
stated character depth in that proof. These conditions give
sole break $[K:F]u$ for the tensor, with $K/F$ taken totally
tamely ramified. Thus the inducing row agrees with the
column on the open group and differs on the closed group.
Scalarity there follows again by the commutator criterion.
Use the angular norm of the last character digit to read
the label, with a second comparison fixing the scale. The
tame twist calculation for the labels in
Proposition~\ref{sc:generic} only uses ratios of leading
determinants, so applies here as well. In particular the
label set before and after the auxiliary preparation is
identified up to the same fixed change of scale.

We detail the finite tests on products. On the prepared
field, record the towers, the prime bases and the principal
character digits as in Proposition~\ref{sc:generic}. Work
over geometric residue constants for decompositions. For two
fields $E_1,E_2$ with different exponents $\delta_1,\delta_2$
and degrees $m_1,m_2$, the tensor order in the two prime
bases has discriminant exponent
\[
                 m_2\delta_1+m_1\delta_2 .
\]
It lies in the product maximal order and contains that
order multiplied by the ground prime to this exponent,
by the trace dual. The sum of the discriminant exponents
of the components and twice the index length equals the
displayed bound. These statements apply also to a comparison
with the conjugate of a tower, and to a line over $F$ after
extension to $K$. The individual differents are bounded since
the permutation representations are included in the
endomorphism representations, and their last breaks are
below the given scalar cut. The subgroup theorem bounds
the depths of the inducing characters by the degree times
the last break of the row, which is bounded by its prescribed
open restriction. Thus all these bounds are independent
of the residue field.

One can specify the components by orthogonal idempotents
summing to one and a prime equation and basis on each image.
Equivalently give their prime equations, the two embeddings
in each and an invertible change from the product basis
with the indicated index bound. The equations are finite
tests: take approximate roots beyond twice the bounded
derivative valuations with an additional margin for the
basis denominators and the character precision. Hensel
lifting gives exact roots, and the change of basis retains
its determinant valuation. Conversely actual embeddings
provide the approximate roots. Over geometric constants
all component extensions are totally ramified. Before
extension of constants a Frobenius orbit of components is
one factor with the corresponding residue degree. Thus a
test of a character on a product means a test on every
component, and traces of conjugate readings are summed.
This also tests equality of the original wild class with
that of another proposed line field over $F$. The latter
test is made after restriction to $K$ by the same norm
characters. It does not require an inducing tower over $F$.

For clarity, the change of numbering of a component $B_1$
of ramification index $e_1$ can be computed over geometric
constants from its prime $\pi_1$. Its inverse is
\[
      \varphi_{B_1}(z)=\frac1{e_1}
      \sum_\sigma \min\{z,v_{B_1}(\sigma\pi_1-\pi_1)-1\},
\]
where the valuation is extended to a normal closure. Indeed
in a totally ramified normal closure with group $G$ and
subgroup $H$ for $B_1$, the displacement in the displayed
formula is the average of the lower displacements on the
coset $\sigma H$. For a nonidentity coset evaluate the prime
polynomial of the normal closure over $B_1$ at the conjugate
prime. Its constant term is up to sign a prime of $B_1$.
On subtracting the conjugate polynomial the difference of
the constant terms has strictly least valuation, since all
other coefficient differences have at least that valuation
before multiplication by a positive power of the prime.
This proves the average formula. At each lower index the
coset intersects the ramification group in either the empty
set or a coset of the corresponding subgroup for $H$.
Integrating the resulting sizes gives the minimum formula
after the change of index for $H$. The displacements are
read by the Newton polygon of the translated prime polynomial.
For positive upper groups the derivative of the inverse
change $\Psi_{B_1}$ counts orbits, using the one-sided limit
at a break. In a summand induced from a character the
invariant dimension is this orbit count if the character
is trivial on the corresponding subgroup, and zero otherwise.
This is tested by its depth by reciprocity. Apply this to the
Mackey summands of the endomorphism module, and for a pair
to the product of the two endomorphism modules. This gives
the asserted finite tests. For wild irreducibility the
invariant dimension in the endomorphism module on wild
inertia must be one. All bounds persist for these repeated
products by the same discriminant calculation.

It remains to recover the actual split coordinates in even
parity. First work on a smooth geometrically integral curve
in the presentation space with nonconstant label $s$, regular
prime data and principal characters, and fixed individual
different. We need representatives on an open through every
specified point of $s\ne t$, for two fixed labels $t$.
Choose them among the allowed labels, extending the finite
base of the curve so that they and the two chosen
representatives are rational. This concerns geometric
coordinates only. Fix one of them, a finite residue extension
$k'$ of this base, and any test coefficient $z\in k'$.

Use the two variations of the test described in the proof
of Proposition~\ref{sc:generic}. With the first label $t$
fixed, allow the next digit $\beta$ of the first test to
vary freely. For the polynomial reading the character
change through $i\le(D-1)/2$ leaves $\beta$ fixed. For
the character reading change the polynomial at relative
grade $i$ with prescribed coefficient. The other test
then has next digit $\beta$ if $i>1$, and $\beta$ plus a
fixed multiple of $z$ if $i=1$. This follows by subtracting
the two last columns in the common graded basis. In
particular in each of the two lists the next digits are
distinct as $\beta$ varies. Here $D$ is odd and there is no
middle term at $D$. The lower free digits may be chosen
arbitrarily by Lemma~\ref{sc:coordinates}.

Choose an odd integer $h$ with
$|k'|^h>4h(m^2-1)$, bounded independently of $k'$.
Take $\beta$ over the extension of degree $h$. We can have
both comparisons totally wild at the specified point and
at the generic point, for every conjugate of the two tests
over $k'$. Indeed each list excludes at most $m^2-1$
digits at either point. For the generic point this follows
also by constructibility, since the intersection of finitely
many dense opens is dense. Taking $h$ conjugates gives the
stated bound. The good conditions therefore hold on an open
defined over $k'$ containing the specified point: on a
curve a constructible set containing the generic point
misses only finitely many points. This choice is made for
each test, with the same bound. In particular it works
at a point where a previous joint algebra was a product.

On this open both joint algebras are totally ramified
fields of degree $m^2$, after the auxiliary preparation.
Take a further bounded odd extension of constants for the
two inducing presentations by Lemma~\ref{sc:prepare}.
The proof of Lemma~\ref{sc:tate} now applies to both
fields. We spell out why no primitive denominator is
required at this point. That denominator was used there
to obtain wild irreducibility, already ensured by our
choice. The permutation breaks are strictly below the
sole break since both entries are scalar at the closed
group. Write $A_1=[K:F]A$ and $\delta_1$ for the joint
different exponent. The character depth is
$H=A_1-\delta_1+m^2-1>0$. The tensor permutation has
determinant one. Hence its embedding determinant belongs
to the ground field and $\delta_1$ is even. Thus $H$ is
odd even if the different changes. The two half lattices
in Lemma~\ref{sc:tate} coincide, and the sum in
\eqref{sc:stationary} is one. On specializing the lattice
the additive readings of the norm characters agree with
the intrinsic strict reading on the intersection. Extend
to the sum, lift the adjustment in the trace-dual basis
and use the last character digit as in that proof. The
valuation of the stationary element is $-A_1$ in both
fibers. The same argument works for the auxiliary character
of large even depth in \eqref{sc:permutation}. Thus the
permutation factor, including its sign, is retained. The
generic bounds in Lemma~\ref{sc:tate} are uniform in the
choice of the tests: the two input differents bound the
lengths of all lattice calculations, the depths bound the
digits, and only the coefficients of the fixed column
change.

By Proposition~\ref{eqr:constancy} the two-test quotient
on the split side equals the arithmetic quotient. In a
variation between two moving rows the arbitrary prime
scalar on each row cancels by equality of the exponents.
Changing a chosen inducing character by a residue character
has odd-order effect. Restriction to the auxiliary tame
extension raises the primary arithmetic variation to its
odd degree as in Lemma~\ref{sc:tate}. For the extension of
constants over $k'$ sum the conjugate Witt arguments before
taking absolute trace and divide by its odd degree. Indeed
over any later residue field the tensor of the constant
fields is a finite \'etale product. Evaluate on each
component and sum the traces. Each original reading occurs
with total multiplicity the extension degree, irrespective
of the number of components. This explains the requirement
on all conjugate tests above.

Consequently the readings of every successive digit $f$
have the form
$\operatorname{tr}(zf/(s-t))$ up to known regular terms
and a constant on each field, just as in
Proposition~\ref{sc:generic}. In the first variation the
arbitrary coefficient of the test character pairs with
the next polynomial digit on its actual multiplication.
In the second the ratio of translated arguments starts
with $1$ and has first increment $z/(s-t)$ in the chosen
scale. The initial maps are independent of $\beta$ and the
other terms use the preceding recovered digits only.
The preceding open neighborhoods therefore give the local
representatives and the uniform generic bound of
Lemma~\ref{sc:recover}. This proves recovery on the curve.

Finally stratify the finite presentation spaces as in
Proposition~\ref{sc:generic}, discarding the finitely many
constant labels. On a finite \'etale chart over affine
coordinates in which the label varies on each coordinate
line, all the curve bounds just obtained are uniform.
Indeed the plane equations and the degrees of the input
digits are bounded on the chart. For a primitive generator
$T$ of the chart of degree $n$, take the sums of $T^j f$
over the geometric fibers for $0\le j<n$. After a fixed
Frobenius power and multiplication by a fixed power of the
boundary equation they extend by zero as polynomials of
bounded degree on every coordinate line. Grid interpolation
and the Vandermonde inverse recover $f$ on the chart without
division by $n$. Repeat on the complement. This proves the
assertion for all the indicated presentations.
\end{proof}

\section{The sign in residue characteristic two}\label{eqr:signsec}

We shall use the equality of conductors in degrees larger than the
degree under consideration. The following ramification calculation
explains why this does not require induction on these degrees.

\subsection{A symmetry of the ramification groups}
We keep the functions $d_T$ and the ramification conventions
of \S\ref{eqr:pure}. For a totally ramified separable extension
$E/K$ abbreviate $\Psi_{E/K}$ and $w_{E/K}$ to $\Psi_E,w_E$,
and write $\varphi_E$ for the inverse of $\Psi_E$. Thus beyond
the last permutation break $\Psi_E(s)=[E:K]s-w_E$, with
different exponent $[E:K]-1+w_E$.

\begin{lemma}\label{eqr:reflection}
Let $T$ be totally wild of degree $N$ with sole break $V>0$
and $S=NV$ prime to $p$. Then
\[
 d_T(V)=S,\qquad f_T(s)=V-d_T(s)/N
\]
defines a decreasing involution of $[0,V]$. For $0<s<V$,
\begin{equation}\label{eqr:span}
 \operatorname{End}_{G^s}T=\C[T(G^{f_T(s)+})],\qquad
 \operatorname{End}_{G^{s+}}T=\C[T(G^{f_T(s)})],
\end{equation}
where brackets denote linear span. If $T$ is induced from a
character of $W_C$, then
$\Psi_C(f_T(s))=\Psi_C(V)-\Psi_C(s)$.
\end{lemma}
\begin{proof}
For $N>1$ comparison with the trivial character gives level $V$
on the split side. The denominator $N$ forces a totally ramified
parameter field of degree $N$, with a minimal defining element.
Indeed the valuation of the element in this field is $-S$.
The structure function in \eqref{swan:law} therefore has slope
$1/N$ up to $V$ and takes the value $V$ there. By Proposition~\ref{eqr:matrix}
its value at zero gives
$\Sw(\operatorname{End}T)=N^2V-NV$. This proves the first
assertion. For $N=1$ all assertions follow at once.

A tame extension multiplies the argument and the value of $d_T$
by its ramification index. We may make the calculation after a
finite tame extension over which a tame complement and a power
of Frobenius centralize the finite wild image. They act by scalars.
After a twist trivial on wild inertia we can work in the finite
$p$-group which is the image of wild inertia. For a specified
induction we retain its lines. The line stabilizer in this group
can be reached by successive normal steps of index $p$. This
procedure preserves the orbit counts defining $\Psi_C$, with
the same change of scale. It suffices to prove the assertions
on the new field.

Take any first cyclic step $B/K$ of degree $p$ in such an
induction, of break $a$, and write $T=\Ind_{B/K}P$, $q=N/p$.
The last nontrivial ramification group acts by scalars since
its commutators with wild inertia act trivially. Thus $a<V$.
The representation $P$ is totally wild by restriction of the
induction to wild inertia. Its sole break is $t_V=pV-(p-1)a$.
Put
\[
 S_P=qt_V=S-(p-1)qa,\qquad c=S-Na=q(t_V-a).
\]
If $q>1$, $S_P$ is prime to $p$ since $a$ is integral.
For $q=1$ we have $d_P(t_V)=S_P$ in any case.

Set $t=\Psi_B(s)$. Off the breaks the derivative of $d_T(s)$
with respect to $t$ is
\[
 \sum_{\gamma\in\Gal(B/K)}
          \dim\Hom_{G_B^t}(P,P^\gamma).
\]
Below $a$ use transitivity on the $p$ summands and Frobenius
reciprocity. Above $a$ the factor $p$ from the summands cancels
$\Psi_B'(s)$. On restriction to $G_B^t$, two summands with a
common constituent are isomorphic, by Clifford theory. The
stabilizer of the orbit of constituents in $\Gal(B/K)$ is
trivial or the whole group. Once the restrictions agree, they
continue to agree. Hence all $p-1$ additional terms occur from
one point on. Evaluating at $V$ shows that the value of $d_P$
at the change is $(pS_P-S)/(p-1)=c$. Consequently
\begin{equation}\label{eqr:cyclicreflection}
 d_T(s)=d_P(t)+(p-1)\max(0,d_P(t)-c),\qquad
 f_T=\varphi_B\circ f_P\circ\Psi_B .
\end{equation}
For the second equality distinguish $f_P(t)\ge a$ and
$f_P(t)\le a$. Induction gives the involution and the formula
for $\Psi_C$, by transitivity of the changes of numbering.

For \eqref{eqr:span} choose $a$ to be the first positive
break of $\operatorname{End}T$. We justify this choice of a
cyclic step. The action of $G^a$ is irreducible, whereas the
commutant of $G^{a+}$ contains a nontrivial weight for the
elementary abelian group $G^a/G^{a+}$. Its weight space is
one-dimensional by Schur's lemma, since it consists of
intertwiners with a character twist. A nonzero weight vector
is invertible and has scalar $p$-th power. Wild inertia
preserves this line since it centralizes the grade. Its action
on the line gives a character of order $p$ and break $a$.
The eigenspaces of the intertwiner give the induction from
the kernel.

Put $z=f_T(a)$. The slope of $f_T$ up to $a$ is $-1/N$.
By involutivity $z\ge a$ and $d_T'=N^2$ above $z$. Outside
$[a,z]$ the opposite actions are therefore irreducible and
scalar, which proves the span equality there. For $a<s<z$
both $s$ and $f_T(s)$ lie in $(a,z)$. On each group the
$p$ restrictions are pairwise disjoint, since
$d_P(\Psi_B(s))<c$ is equivalent to $f_T(s)>a$, and the same
holds with $s$ and $f_T(s)$ interchanged. The commutant is
the direct sum of the block commutants and the span on the
opposite side is the direct sum of the block spans by
semisimplicity. Apply induction and \eqref{eqr:cyclicreflection}.
The two one-sided limits give exactly \eqref{eqr:span}.
\end{proof}

\begin{lemma}\label{eqr:profiles}
Let $X,Y$ be totally wild of degrees $m,n$. Suppose that
$T=X\otimes Y^\vee$ has sole break $V$ with $mnV$ prime to $p$.
Then $T$ is totally wild and
\begin{equation}\label{eqr:reflectedprofiles}
 \frac{d_X(s)}m+\frac{d_Y(f_T(s))}n
      =\frac{d_X(V)}m=\frac{d_Y(V)}n .
\end{equation}
For $H=G^s$, $J=G^{f_T(s)+}$, the commutators on $H\times J$
in $X$ and $Y$ are equal scalars. If $J_0$ is the right kernel
of this pairing, then $\operatorname{End}_H X=\C[X(J_0)]$.
The same conclusions hold with the other convention for the
two groups in \eqref{eqr:span}.
\end{lemma}
\begin{proof}
After a tame extension separating the wild constituents,
the denominator of the break is still $mn$. Integrality of
the Swan conductor forces a single constituent of dimension
$mn$. Now \eqref{eqr:span} gives the assertion about commutators
since $X\otimes Y^\vee$ is a tensor product. Take a coefficient
in the second slot of the inclusion
$\operatorname{End}_H X\otimes1\subset\C[T(J)]$ and average
in the first slot under $H$. Only the elements of $J_0$ survive,
which proves the asserted equality. Averaging the whole span
in the first slot gives
\[
 \C[T(J_0)]=\operatorname{End}_H X\otimes
                         \operatorname{End}_H(Y^\vee).
\]
The cosets of $J_0$ give spaces of equal dimension with
distinct weights in the first slot. The analogous statement
holds in $Y$ alone. Thus, off the breaks,
\[
 d_T'(s)=d_X'(s)d_Y'(s)[J:J_0],\qquad
 d_Y'(s)[J:J_0]=n^2/d_Y'(f_T(s)).
\]
In the latter identity we used the equal multiplicities
of the constituents of $Y|_J$. The derivative of the left
side of \eqref{eqr:reflectedprofiles} is consequently zero.
Evaluation at the endpoints finishes the proof.
\end{proof}

\begin{lemma}\label{eqr:triangleprofiles}
Let $X,Y,Z$ be of the same degree $m$ and suppose that each
pair satisfies the hypotheses of Lemma~\ref{eqr:profiles}
at the same break $V$. At every $r\in[0,V]$ the maximum of
$d_X(r),d_Y(r),d_Z(r)$ occurs at least twice.
\end{lemma}
\begin{proof}
Write $x,y,z$ for the three functions, $D$ for their common
value at $V$, and $f,k,g$ for the involutions associated with
$XY,XZ,YZ$, respectively. By \eqref{eqr:reflectedprofiles},
$f=y^{-1}(D-x)=x^{-1}(D-y)$, and similarly for $k,g$.
For fixed $s$ both $y$ and $z$ are affine on
\[
                    \max(f(s),k(s))<t<g(s).
\]
Indeed the commutators for $Y,Z$ on $G^s\times G^t$ agree
through $X$. For $R=Y\otimes Z^\vee$ this gives
\[
 \C[R(G^t)]\subset\operatorname{End}_{G^s}R
   =\C[R(G^{g(s)+})]\subset\C[R(G^t)] .
\]
Taking commutants and intersecting with either single factor
gives the claimed constancy of the derivatives.

On a component $I$ of $x>\max(y,z)$ we have
$\max(f(r),k(r))<g(r)$. Choosing $s$ strictly between these
bounds puts $r$ in the preceding open interval by involutivity.
Thus $y,z$ are affine on $I$. If they meet at $r\in I$,
then $a=f(r)=k(r)<g(r)=b$ and they agree at both $a,b$ by
the reflection formulas. The preceding affinity with $s=r$
makes them equal on $[a,b]$. Reflection by $g$ then gives
equality on $[r,g(a)]$, hence on $I$. Thus $\max(y,z)$ is
affine on $I$ in either case. Convexity of $x$ and equality
at the endpoints rule out such a component.
\end{proof}

\subsection{The inducing lines}

Suppose from now on that $p=2$, $m=2^k\ge4$. We use the situation
of Proposition~\ref{eqr:constancy}. The original rows are scalar
at $G^u$, agree above $u$ and have different scalars at $u$.
Write $X$ for one row, $Z$ for its first smaller test of degree
$d$ and $a$ for the corresponding break. In particular $u<a$,
$X\otimes Z^\vee$ has sole break $a$, and $md\,a$ is odd.
Put
\[
 S=\Sw(\operatorname{End} X),\qquad A=m^2u,\quad
 D=A-S,\qquad J=m^2a-S.
\]
Thus $0<D<J$. Applying Lemma~\ref{eqr:profiles} at $a$ gives
$J=md\,a-(m/d)\Sw(\operatorname{End}Z)$ since $Z$ is scalar at
$G^a$. In particular $S$ and $J$ are odd. By a label we mean the
residue coordinate of the first difference at height $D$.
Distinct labels mean different scalars at $G^u$. All the rows
under consideration have the same scalar above $u$ and the
same self conductor. Scalarity on the closed group follows also
from the formula for the commutator of an element of this group
with wild inertia. It is determined by the common open scalar
and is trivial for $X$.

We will use odd tame extensions and arbitrary extensions of
constants. The latter are used for geometric calculations. For
the comparison of the original sign we will use only points
over odd extensions of constants. We write $K$ for the field
after a totally tamely ramified extension of odd degree $c$
and a possible extension of constants. Put
\[
 V=cu,\qquad A_*=cA,\qquad D_*=cD=2j+\delta,\qquad J_*=cJ,
                 \qquad\delta\in\{0,1\}.
\]
In particular $\delta=0$ if $A$ is odd. We take $c$ large enough
that $j>0$. By a general point of a parameter space we mean a
point in a suitable dense open after extension of the residue
field to an algebraic closure. All coordinates below use finite
precision. We work on perfections when taking roots of residue
coordinates.

\begin{lemma}\label{eqr:adapted}
One can choose $c$ and an aligned family with polynomial
\[
 R-\alpha g_D\quad(\delta=0),\qquad
 R-\alpha g_D-\beta g_{2j}\quad(\delta=1)
\]
where $\alpha$ ranges over integral lifts on the original
field and $\beta$ over integral lifts on $K$. Here $g_D$ is
a fixed column for height $D$ before extension and $g_{2j}$
one for height $2j$ afterwards. The first residue of $\alpha$
is the label. There is a common $s_0$ with $d_Y(s_0)=j$ for
the corresponding general rows $Y$. Each such row admits a
system of inducing lines, permuted by the Weil group after
an odd extension of its constants. For the field $E$ of one
line, the choices may be made so that
\begin{equation}\label{eqr:adaptedlines}
 \Psi_E(s_0)=j,\qquad G^{s_0+}\cap W_E=P ,
\end{equation}
where $P$ is independent of the row and normal in $W_K$ after
an initial odd extension of constants. For two independent
general rows the tensor of the first with the dual of the
second is totally wild.
\end{lemma}
\begin{proof}
Choose $c$ an arbitrarily large odd square so that a tame
complement over $K$ acts by scalars on $Z$ and on all the
original rows with polynomial $R-\alpha g_D$. Such a common
choice is possible. Indeed a finite $2$-subgroup of
$\GL_m(\C)$ is monomial, so it has an abelian diagonal
subgroup of generator number at most $m$ and index at most
$m!$. The order of an odd-order group of automorphisms is
therefore bounded in terms of $m$ by its faithful action on
the Frattini quotient. We shall impose a further finite
exclusion on $c$ below.

Use the one-column construction of Proposition~\ref{eqr:cycle}
with the actual strict character, the relative refinement at
a middle grade, and regular choices of the remaining digits.
The last column has shift $-D/m>-J/m$ and so leaves the
first graded field unchanged. The fixed polynomials still
represent these rows over $K$ by the same proposition. In particular the weak
refinement is raised to the $c$-th power. When $\delta=1$
insert the second column over $K$, of shift $-2j/m$ in the
same graded basis. The two strict thresholds are both $j+1$.
Subtracting the readings against the same origin gives the
relative strict character. The linear correction of the
weak character at $j$ is free since $2j<J_*$. This gives
the indicated polynomials, with columns common to all rows.

Suppose first that $\delta=0$. Compare rows of distinct labels
by Lemma~\ref{eqr:triangleprofiles} at $V$. There are only
finitely many functions $d_Y$ up to $V$. Indeed each break of
$\operatorname{End}Y$ times the dimension of its break summand
is integral. One function occurs at infinitely many labels.
Comparison with two such labels shows that it dominates all
the other functions pointwise. No other function can occur at
two distinct further labels, by the reverse comparison. Thus
$d_Y=x$ is common on an open set of labels.

When $\delta=1$ put $V_-=V-1/m^2$ and $L=2j=cD-1$.
The last adjoint break $e$ of any original row satisfies
$m^2(u-e)\ge 1/m^2$: the denominator of $e$ is at most $m^2$.
For $c>m^2$ its transfer is therefore scalar already at
$V_-$. The rows with the same first lift are scalar there
as well, by the commutator argument above. Those with different
second residues have pair Swan conductor $cS+L=cA-1$ and
sole break $V_-$. This includes comparison with the transferred
row at second coordinate zero. The tensor is totally wild by
the denominator. The transferred first rows supply the
representatives required in Proposition~\ref{eqr:recovery}
at every first label: the original leading column still
generates the same graded line after multiplying the indices
by $c$. That proposition gives constructibility of $d_Y$,
so $d_Y=x$ on a dense open of lift parameters by the finite
bound on possible functions. Its exclusion of at most
$m^2-1$ second digits against any fixed row gives total
wildness on a dense open of pairs. A general first lift
admits different second residues on the open with the same $x$.

Put $s_0=x^{-1}(j)$, $H=G^{s_0}$, $I=G^{s_0+}$. In the first
case compare two distinct general labels, and in the second
case two distinct general second residues through one first
lift. The involution of their tensor fixes $s_0$ by
\eqref{eqr:reflectedprofiles}. The restriction of either
row to $H$ is multiplicity free. In fact its commutant
lies in the span of its own $I$-action by Lemma~\ref{eqr:profiles},
hence in the center of the span of its $H$-action. The
commutators on $H\times I$ are scalar. When $\delta=0$ the
pairing is common to all rows by comparison with a third
label. The tame complement acts trivially on the quotient of $I$
by the right kernel since it acts by scalars.

For $\delta=1$ we give the extra argument to compare different
first lifts. Put $s_1=x^{-1}(j+1)$, $z=(m/d)d_Z$ in the new
units and denote by $b$ the function of the transferred row
through the given first lift before inserting the second
column. Use Lemma~\ref{eqr:profiles} on this pair and on its
two comparisons with $Z$. The three Swan conductors are
$cA-1,cmd\,a,cmd\,a$, all odd. We obtain the involutions
\[
 f=b^{-1}(L-x)=x^{-1}(L-b),\qquad
 g=z^{-1}(J_*-x),\qquad g_0=z^{-1}(J_*-b)
\]
on $[0,V_-]$ for $f$ and $[0,ca]$ for the other two.

We claim $f(w)\ne g(w)$ when $j\le x(w)\le j+1$. In the
coordinate $v=z(w)$ write $A_1=x\circ z^{-1}$,
$B_1=b\circ z^{-1}$ and put
$P_1=J_*-L+A_1$, $Q_1=J_*-L+B_1$.
Conjugation by $v\mapsto J_*-v$ takes $A_1,B_1$ to their
inverses. Substituting in the two formulas for $f$ gives
$P_1 Q_1=Q_1 P_1$ on $[0,z(V_-)]$, where the inner values
lie in $[J_*-L,J_*]$. Coincidence implies $Q_1(z(w))=z(w)$
by involutivity. The fixed points of $Q_1$ on this interval
are finite after excluding the finitely many $c$ for which
$D-1/c$ is a constant value on an interval of the old
function $b_{\rm old}+J-z_{\rm old}$. Here the old functions
are taken before scaling and there are finitely many of
them. A fixed point $r$ satisfies $J_*-L<r\le z(V_-)$.
Since $P_1(z(V_-))=J_*$, its inverse image by $P_1$ lies in
the interval and is fixed by $Q_1$ by commutation. This
increasing injection of a finite ordered set into itself
is the identity. In particular $x(w)=b(w)$ at coincidence.

The heights of the bends of $b_{\rm old}$ and $z_{\rm old}$
have odd denominator. To see this, make a tame preparation
as in Lemma~\ref{eqr:reflection} and use a tower of quadratic
inductions. For an arbitrary totally wild induction
$R=\Ind_{B/K}R'$ of this kind the derivative calculation in
\eqref{eqr:cyclicreflection} gives
$d_R=y+\max(0,y-b_*)$ with $y=d_{R'}\circ\Psi_B$. Here
$b_*=2y(T)-d_R(T)$ is integral for large integral $T$ by
the final affine formulas. The quadratic break is integral.
Induction thus gives integral values at integer arguments
and integral bend heights. Dividing back by the odd tame
index proves the assertion. If the claimed separation failed
for arbitrarily large $c$, passage to a fixed old profile
and a limit would give heights $D/2,J-D/2$ for $b_{\rm old}$
and $z_{\rm old}$ at the same point. Neither is a bend.
There the old detector involution fixes the point and is
affine of slope $-1$. Hence $b_{\rm old}+J-z_{\rm old}$ is
identically $D$ nearby, impossible at the approximating
points. This proves the claim. Also, if $h=g(s_0)>s_0$,
$P_1(z(s_0))=z(h)$, so $P_1(v)>v$ throughout
$[z(s_0),z(h)]$. Thus coincidence is excluded there as
well, within the domain of $f$.

For $0<w<V_-$ with $f(w)\ne g(w)$ choose $t<V_-$ strictly
between the two values. Then
$a'=\min(f(t),g(t))<w<b'=\max(f(t),g(t))$.
Let $\tau$ be in the tame complement. The partner giving
$a'$ has scalar tame action. Comparing its commutator with
that of $Y$ on $G^t\times G^w$ shows that $Y([\tau,u'])$
centralizes $Y(G^t)$ for $u'\in G^w$. Applying
\eqref{eqr:span} to the other tensor and taking a coefficient
in the other slot yields
\begin{equation}\label{eqr:deepspan}
                 Y([\tau,u'])\in\C[Y(G^{b'})].
\end{equation}
At an adjoint jump $w$ the subgroup of $G^w$ whose matrices
lie in $\C[Y(G^{w+})]$ is proper by double commutation
and contains $G^{w+}$.
The grade thus has a nonzero trivial quotient under the tame
complement. In a finite ramification quotient with tame order
$e$ and lower index $i$, the action on this grade is by the
$i$-th power of the fundamental tame character, so $e\mid i$.
In the upper index numerator
\[
 i|G_i|+\sum_{1\le r<i}r(|G_r|-|G_{r+1}|)
\]
each other summand is divisible by $e$ as well, by the tame
orbit sizes on nonzero elements of the $r$-th grade. Thus
$w$ has denominator a power of two, and so does
$x(w)=wx'(w-)-\Sw((\operatorname{End}Y)_{<w})$, with the
subscript denoting the sum of lower break summands. The
bend height has odd denominator by the quadratic calculation,
hence is integral. All adjoint jumps are below $V_-$.
Consequently $x$ is affine on $[s_0,s_1]$.

Moreover the tame complement acts trivially on $I$ modulo
the right kernel of the pairing on $H\times I$. Indeed for
$s_0<w\le h$ below $V_-$, \eqref{eqr:deepspan} realizes the
commutator weight under $H$ in a strictly deeper span, hence
on some element of that deeper group by independence of
weights. Above $h$ compare directly with $Z$. Above the last
adjoint break the weight is trivial. The action on all
successive images is therefore trivial, which suffices
because the acting group has odd order. The same argument
applies if $h\le s_0$, using $Z$ alone.

To compare two rows of profile $x$ on $I\times I$ we first
observe that their scalar commutators agree on $G^w\times G^v$
whenever $0<w,v\le V$ and $x(w)+x(v)>D_*$. In fact take
a tame index $l$ prime to two, arbitrarily large, and a
height $lD_*+i$ with $i>0$ bounded, $lA_*+i$ odd and
$D_*+i/l<\min(J_*,x(w)+x(v))$. At this larger height take
two different nonzero labels by the same one-column
construction, extending constants if necessary. Both old
rows are scalar and agree at the larger break. Their
comparisons with either new row, and the mutual comparison
of the two new rows, have sole break and odd Swan conductor.
By Lemma~\ref{eqr:triangleprofiles} one new row $T$
satisfies $d_T(lv)\ge lx(v)$. By \eqref{eqr:reflectedprofiles} the
reflections for both comparisons with it take $lw$ strictly
below $lv$. Compare commutators through this row and divide
the indices back. This use of an auxiliary extension concerns
only the ramification groups.

Taking $v=s_1$ now gives agreement on $I\times U$ with
$U=G^{s_1}$. The two spans of $U$ and $I$ on each row agree
by affinity of $x$ and double commutation. Hence the radical
on $I$ is detected by $U$ and is common. Each operator
from $I$ has an $I$-weight realized on some operator from
$U$. Thus $I$ is the product of $U$ with the radical and the
two pairings on $I\times I$ agree. This finishes the extra
argument for $\delta=1$.

In both cases let $P$ be the preimage in $I$ of an invariant
maximal isotropic subgroup of the common alternating quotient
by the radical. It exists after an odd extension of constants.
Indeed the tame complement acts trivially and we may make the
remaining finite action modulo inertia a $2$-group by such an
extension. A $2$-group fixes a nonzero element of order two
in any nonzero finite abelian $2$-group on which it acts.
Pass to its perpendicular modulo the fixed line and induct.

Inside the multiplicity-free $H$-constituents take $P$-weight
spaces. Wild inertia permutes them transitively, by Clifford
theory. After wild conjugacy a chosen space is stable under
the chosen tame complement, by conjugacy of complements in
its inertia stabilizer. Write $D_0$ for its stabilizer in
$H$. Then $D_0\cap I=P$ by maximal isotropy. The action of
$D_0$ on the space is irreducible, and commutators and squares
act by scalars since they belong to $P$. The tame complement
centralizes this projective action. For $\delta=0$ this is
immediate. For $\delta=1$ use \eqref{eqr:deepspan} at $s_0$.
The matrix in question preserves the chosen space and lies
in the span of $Y(I)$. On compression to the space, operators
outside $P$ vanish and those in $P$ are scalar.

The projective image is therefore elementary abelian, with
perfect commutator pairing by irreducibility. After a further
odd extension of constants the action of the space stabilizer
on this image is through a $2$-group. Indeed first remove the
odd part of the finite action modulo inertia, then take the
stabilizer, whose inertia is generated by its wild part and
the chosen tame complement. An invariant maximal isotropic
subgroup of the projective image now gives lines. Its inverse
image is abelian in the representation and is the stabilizer
of each of its weights in $D_0$, so the weight spaces are
one-dimensional. Translate the lines under the Weil group.
The stabilizer of a line meets $I$ in $P$. Each $H$-constituent
is one orbit of lines. For $t\le s_0$ the commutant of $G^t$
therefore consists of the scalar functions on the constituents
constant on $G^t$-orbits. Its dimension is the number of orbits
on the lines, giving $\Psi_E(s_0)=x(s_0)=j$ by integration.
\end{proof}

\subsection{Three local constants}

Take three points on an affine line in the preceding coordinates
with parameters $0,t,i$. More precisely, the coefficients of the
columns are $a_0+[r]v$ at $r=0,t,i$, where $[r]$ is the
multiplicative lift and $v$ a fixed tuple with first entry a unit.
Include $v$ in the column. The polynomial differences are then
multiples of one column by the actual differences $[r]-[s]$.
Use the cyclic order $0,t,i$ and put
\[
 l_r=\frac{[r]-[r^-]}{[r]-[r^+]},
\]
where $r^-,r^+$ are the preceding and following indices.
Write $Y_r=\Ind_{E_r/K}\theta_r$ for the chosen inductions.
We require the single and pair conditions of
Lemma~\ref{eqr:adapted} and take the different exponents
to have their generic values on a fixed irreducible family
of presentations. We justify the choice of this line below.

For $r\to s$ put $C=C_{rs}=E_r E_s$. This is totally ramified
of degree $m^2$ because the tensor is totally wild, so wild
inertia acts transitively on all pairs of lines. Its inducing
character is
\[
 \chi_C=(\theta_r\circ\Nr_{C/E_r})/
                     (\theta_s\circ\Nr_{C/E_s}).
\]
Its Swan conductor is $H_C=A_*-w_C>0$. Indeed $G^V$ fixes
all the lines and $\chi_C$ is nontrivial there. Write $k_0$
for the current residue field.

\begin{lemma}\label{eqr:relativehalf}
We have $H_C\equiv\delta\bmod 2$ and
\[
 H_C-2\Psi_{C/E_r}(j)
   \begin{cases}
     =0 &(\delta=0),\\
     \ge 1 &(\delta=1),
   \end{cases}
\]
and likewise at $s$. In particular, for
$\mathfrak l_C=\mathfrak p_C^{\lfloor H_C/2\rfloor+1}$
both endpoint norms of $1+\mathfrak l_C$ lie in $U^{j+1}$.
If $\delta=0$, the norm on grade $H_C/2$ to grade $j$ is
given by an additive polynomial with nonzero linear coefficient.
\end{lemma}
\begin{proof}
The tensor permutation has determinant one, so
the determinant of the embedding matrix belongs to $K$.
Thus the discriminant exponent $m^2-1+w_C$ is even, giving
the parity. By \eqref{eqr:adaptedlines}, $G_{E_r}^{j+}=P$
fixes all the conjugate lines, so $\Psi_{C/E_r}$ has slope
$m$ above $j$. For $\delta=0$ the assertion follows directly
by applying Lemma~\ref{eqr:reflection} to the tensor at its
fixed point $s_0$.

For $\delta=1$ use first a pair from the same irreducible
family with equal first lift and different second residues.
Such points exist on the open of individual presentations
by dominance over the coefficient space. Write $C_-$ for
their field. Their tensor has odd Swan conductor $A_*-1$.
Put $V_-=V-1/m^2$. The change of numbering to an individual field at $V_-$
has value $L_E-1/m$ with $L_E=mV-w_E$, since all the lines
are fixed there. By reflection on this tensor
\[
 h_-=\Psi_{C_-/E}(j)=m(L_E-j)-1,\qquad
           \Psi_{C_-}(V_-)=2h_- .
\]
The individual different is constant. With $\ell=w_C-w_{C_-}$
the two outer values at $j,V$ are consequently
$h_--\ell,2h_-+1-\ell$.

For the sign of $\ell$, specialize two independent presentations
to the preceding pair. In the tensor of their prime bases the
discriminant exponent is constant. The generic maximal order is
between this order and its trace dual. Extend it in this bounded
quotient by taking the closure in the Grassmannians of the
residue filtrations, after passing to a curve through the
special pair. The inclusion of the unit and stability under
multiplication are closed conditions. The limiting order has
the same index, hence the same discriminant exponent as the
generic maximal order. It is contained in the special maximal
order. Thus $\ell\ge0$.

The norm assertion follows by abelianizing the inclusion
of the open ramification groups. For $\delta=0$, put
$h=H_C/2$. Then $h=mj-w_{C/E_r}$ and the relative different
gives
$\operatorname{Tr}_{C/E_r}\mathfrak p_C^h=\mathfrak p_{E_r}^j$
and
$\operatorname{Tr}_{C/E_r}\mathfrak p_C^{h+1}=\mathfrak p_{E_r}^{j+1}$.
This is the nonzero linear term of the norm polynomial.
Evaluation over arbitrary residue extensions gives integrality
on these grades by interpolation. Additivity follows from
multiplicativity on units.
\end{proof}

Choose $\psi_K$ trivial on $\mathfrak p_K$ and nontrivial on
$\mathcal O_K$. Put $\psi_C=\psi_K\circ
\operatorname{Tr}_{C/K}$ as in \S\ref{ar:pair}. Choose $z_C$ by
\[
 \chi_C(1+x)=\psi_C(z_Cx)
                  \quad(x\in\mathfrak l_C).
\]
Its valuation is $-A_*$ and its additive freedom is the
annihilator $\mathfrak l_C^\perp$ under this trace pairing.
Set
\begin{align*}
 B_r&=\frac{\Nr_{C_{r^-r}/E_r}z_{C_{r^-r}}}
                {l_r\Nr_{C_{rr^+}/E_r}z_{C_{rr^+}}},&
 T(z)&=\sum_C\operatorname{Tr}_{C/K}z_C,\\
 x_r&=\det\Ind_{E_r/K}1,&
 \sigma&=\prod_C\lambda_{C/K}(\psi_K)\prod_r x_r(l_r),
\end{align*}
using \eqref{ar:lambda} for the separable extensions in question.

\begin{proposition}\label{eqr:dyadiccycle}
For all these choices $B_r\in U_{E_r}^{j+\delta}$.
If $\delta=0$ and $B_0,B_t$ are in $U^{j+1}$, the grade $j$
of $B_i$ belongs to a fixed finite set over the algebraic
closure, depending only on the edge $0i$. When all three
$B_r$ lie in $U^{j+1}$ the common sign of
Proposition~\ref{eqr:constancy} over $K$ equals
\begin{equation}\label{eqr:signvalue}
          \sigma\,\psi_K(T(z))\prod_r\theta_r(B_r).
\end{equation}
\end{proposition}
\begin{proof}
Make the images finite by unramified twists. We compare phases
modulo roots of unity of odd order, retaining full factors on
principal units. For $\delta=0$ put $h_C=H_C/2$,
$M_C=U_C^{h_C}/U_C^{h_C+1}$ and
\[
 q_z((u_C))=\prod_C\chi_C(u_C)
               \psi_C(-z_C(u_C-1)).
\]
The strict character identities make this well-defined.
Its polar form is the product of the nondegenerate pairings
$\psi_C(-z_Cxy)$ in increment coordinates. Write
$\mathcal G(q)=|\operatorname{dom}q|^{-1/2}\sum_v q(v)$.
Stationary summation in Tate's integral gives on the three
fields the product
\[
 \psi_K(T(z))\prod_C\chi_C(z_C)^{-1}\mathcal G(q_z^{-1}).
\]
Indeed summation over $1+\mathfrak l_C$ restricts the
multipliers of $z_C$ to $U_C^{\lceil H_C/2\rceil}$ by the
trace annihilator, leaving the stated normalized sum.
For odd $H_C$ this sum is one. Induction contributes the
three factors $\lambda_{C/K}(\psi_K)$.

On the split side the two differences at $r$ are evaluated
at the same multiplication, cancelling the common column.
By Proposition~\ref{eqr:cycle} the central contribution is
$\prod_r\omega_{C_K(Y_r)}(l_r)$. For $\delta=0$ the additional
contribution is the normalized sum of the inverse of the
product of the three relative refinements. In a common
residue coordinate their polar coefficients are the label
differences. Write the labels as $a,b,i$ in cyclic order,
put $u'=a+b$, $v'=(i+a)/u'$ and rescale the three variables
by $1/\sqrt{u'}$. The polar coefficients are now
$1,1+v',v'$ with respect to the absolute binary trace.
On the diagonal the refinements telescope to one. Summing
on that line leaves its perpendicular modulo the line, with
representatives $(0,v'y,(1+v')y)$. Denote the resulting
refinement by $q_{\rm sp}$. Its polar coefficient is
$v'(1+v')$ and the change in normalization is exactly
the order of the diagonal. This uses the actual three
refinements, including their linear terms.

For $\delta=0$ put
$\mathcal H=\bigoplus_C M_C\oplus k_0$ and
$Q_z=q_z^{-1}q_{\rm sp}$ on $\mathcal H$. For $\delta=1$
use the zero space and $Q_z=1$. Dividing the arithmetic
product by the split one and using
$\det Y_r=x_r\,\theta_r|_{K^\times}$ gives
\begin{equation}\label{eqr:stationarycycle}
 \prod_{r\to s}E(Y_r,Y_s)=
   \sigma\,\psi_K(T(z))\prod_r\theta_r(B_r)\mathcal G(Q_z).
\end{equation}
Indeed the incoming norm occurs directly and the outgoing
one inversely. Inverting the error is immaterial since it is
a sign. The three signs agree by Proposition~\ref{eqr:constancy}.

The $B_r$ are units by the valuations of the $z_C$. They
have residue one. Twist a vertex by every tame ground
character, using the exact variation before passage to the
$2$-primary part. The arithmetic change is evaluation at the
ground norm of the incident norm ratio and the split change
is evaluation at $l_r^m$. The error is independent of the
tame twist. The residue norm on $E_r/K$ is the $m$-th power
and is injective on $k_0^\times$.

Now vary $\theta_r$ by any character $\nu_r$ of the principal
units through grade $j$, extended trivially on a prime and
the residue lifts. The induced representation remains totally
wild. Indeed its restriction above $s_0$ is unchanged by the
subgroup theorem. After tame separation any smaller wild
constituent there would have Swan conductor against the
smaller test equal to its dimension times $cmd\,a/m$ times
the additional odd index, impossible by integrality. The
invariant integral bounds the distance to the original row
by $d_{Y_r}(s_0)=j$. Thus the label is unchanged. The
split multiplication may be kept since $2j<J_*$. The only
change apart from the weak character at equality is the
central evaluation at $l_r$. By Lemma~\ref{eqr:relativehalf}
the same $z_C$ still work. For variations through grade
$j-1+\delta$ the middle terms are unchanged. Constancy in
\eqref{eqr:stationarycycle} gives $B_r\in U_{E_r}^{j+\delta}$.
This proves the proposition for $\delta=1$.

Suppose $\delta=0$. Write $V_r=(U_{E_r}^j/U_{E_r}^{j+1})^\vee$
for the binary character space. The change of the weak
refinement at $r$ is a linear character with coefficient
$b_r(\nu_r)\in k_0$ in the common coordinate before rescaling.
We give the additivity argument since the correspondence on
the full principal characters is not assumed additive.
Write $Y_\nu=\Ind_{E_r/K}(\theta_r\nu)$.
Compare $(Y_\nu,Y_\mu)$ and $(Y_{\nu/\mu},Y_r)$. In each
Mackey summand the two quotient characters coincide on
$H\cap W_{E_r}\cap gW_{E_r}g^{-1}$, where $H=G^{s_0}$,
$I=G^{s_0+}$ and $g$ is taken in wild inertia. Indeed the commutator
with $g$ of an element of this intersection belongs to
$G^{s_0+}\cap W_{E_r}$, where $\mu$ is trivial. Above
$s_0$ all four restrictions agree. If there is overlap
on $H$ the distances are both strictly smaller than $j$
by the invariant integral. Otherwise both pairs have distance
$j$ and in every summand the last nontrivial characters
coincide. Their Tate constants therefore have identical
responses to every tame ground twist by the leading residue
and valuation of the stationary element. The same holds
for the split constants by the tame twist comparison. On
the fixed multiplication the first differing column is dual
to the difference of the grade $j$ characters by the last-row
pairing. Its angular determinant is the $m$-th power of
this coefficient in a fixed scale. Injectivity gives
$b_r(\nu)-b_r(\mu)=b_r(\nu/\mu)$. Thus $b_r$ is additive
on $V_r$ and its zero means distance strictly below $j$.

Let $F_{rs,r}:V_r\to M_{C_{rs}}$ be the transpose of the
grade norm via the arithmetic polar form. In the split
coordinate the character change has coefficient
$((1+v')b_a+v'b_b+b_i)/\sqrt{u'}$ in the above notation.
Together these changes define the polar translate
$w_\nu\in\mathcal H$ of $Q_z$ for
$\nu\in\bigoplus_r V_r$. Translation of the sum multiplies
it by $Q_z(w_\nu)^{-1}$. Consequently
\begin{equation}\label{eqr:middlerelation}
 Q_z(w_\nu)=\prod_r\nu_r(B_r),\qquad
                 W=\operatorname{im} w\subset W^\perp .
\end{equation}
The inclusion follows by polarization.

We prove that the projection of $\ker w$ to $V_r\oplus V_s$
is exactly $L_{rs}=\ker(F_{rs,r}+F_{rs,s})$. First $(b_r,b_s)$
is injective on $L_{rs}$. In fact if both coefficients vanish,
the two characters on $A_r=H\cap W_{E_r}$ and
$A_s=H\cap W_{E_s}$ agree on their intersection by closed
reciprocity, since the norm transposes agree. Both groups
are in the same $D_0=\{h'\in H:[Y_r(h'),Y_r(P)]=1\}$
of Lemma~\ref{eqr:adapted}, since the pairing on $H\times I$
is common for $\delta=0$. Both contain $P$ and $D_0\cap I=P$.
Thus the characters extend jointly to a character $\lambda$
of $H/I$. The $H$-constituent containing the chosen line at
$r$ is carried to its twist by $\lambda$ by induction from
$A_r$. It still occurs in the original restriction by the
strict distance inequality and Clifford theory. It is the
same constituent, since the right kernel of the pairing on
$H\times I$ distinguishes the constituents by
Lemma~\ref{eqr:profiles}. The same holds at $s$.
Tensor the two self-intertwiners, dualizing the second, and
extend by zero on the other constituent pairs. This gives an
$H$-endomorphism of the tensor with first-slot conjugation
weight $\lambda$. By \eqref{eqr:span} this is the commutator
character of some element of $I$. Triviality on $I$ puts this
element above the radical, hence in $P$. Therefore $\lambda$
is trivial on $D_0$ and both original characters are zero by
the closed subgroup theorem.

Put $n=[k_0:\mathbf F_2]$. By mixed polarization in
\eqref{eqr:middlerelation} the two maps
$(F_{rs,r},b_r),(F_{rs,s},b_s)$ have perpendicular images
in $M_{C_{rs}}\oplus k_0$ for the sum of the arithmetic polar
form and the binary trace of $xx'/(r+s)$. The coefficient
is obtained by dividing the product of the two split
coefficients by $v'(1+v')$ in the pairing of translates.
Each image has dimension $n$ by the injectivity just proved.
A vector perpendicular to both arithmetic images gives,
with second coordinate zero, a vector in both enlarged
images. It is zero by the same injectivity. Thus the two
arithmetic images span and $\dim L_{rs}=n$. Isotropy in
dimension $4n$ gives $\dim\ker w\ge n$. Its projection to
$L_{rs}$ is injective since a single remaining vertex in
the kernel has both arithmetic and split images zero.
This proves surjectivity and $W=W^\perp$.

If $B_0,B_t$ are trivial in grade $j$, the remaining digit
annihilates the projection of $L_{0i}$ by
\eqref{eqr:middlerelation}. Equivalently it belongs to
$N_i(\ker N_0)$ for the two grade norms on the fixed edge
$0i$. This is a fixed finite geometric set by the nonzero
linear coefficient in Lemma~\ref{eqr:relativehalf}. When all
three digits vanish, $Q_z|_W=1$ and summing by cosets of
$W=W^\perp$ gives $\mathcal G(Q_z)=1$. All factors remaining
on the right of \eqref{eqr:stationarycycle} are of $2$-power
order, the permutation factors by the orthogonal formula
used below. This proves \eqref{eqr:signvalue}.
\end{proof}

\subsection{Specialization of the norms}

We shall specialize the point $t$ to $0$. The tensor of the
two prime fields then acquires a diagonal factor. The following
calculation determines the exact freedom to vary the norm at
this factor.

\begin{lemma}\label{eqr:pointed}
The presentations in Proposition~\ref{eqr:dyadiccycle} can
be taken over a smooth geometrically integral curve over a
finite field obtained by an odd extension of constants, with
a rational point $o$ at $t=0$. The presentations at $0,i$ are
fixed. At $o$ the moving presentation specializes to the one
at $0$, including its principal character. The conditions
on the three pairs hold on a nonempty open, and those on the
pair $ti$ hold also at $o$.
\end{lemma}
\begin{proof}
Use the finite presentations in Proposition~\ref{eqr:recovery},
with \eqref{eqr:adaptedlines} imposed. To test the latter
condition, fix one line field already satisfying it and test
the index in $G^{s_0+}$ of the stabilizer in question and of
its intersection with the fixed stabilizer. These are orbit
sizes on single lines and on pairs of lines. They are determined
by the ramification groups in the finite presentations.
Normality of $P$ removes dependence on the embedding of the
fixed field. The first equality of \eqref{eqr:adaptedlines}
ensures that the $G^{s_0}$-orbits on lines span the individual
constituents. Indeed the orbit count is bounded by the
commutant dimension, with equality up to $s_0$ by integration
and left continuity. One may test ramification after a further
tame extension, rescaling the indices. The inducing field and
character used for the local constant are taken over $K$
itself.

Stratify the presentations with constant individual different,
discarding the closures of nondominant images in the lift
parameters. On each dominant irreducible stratum take a
relative transcendence basis. After shrinking we have a finite
\'etale map, up to perfection, to an open in the lift parameters
times an affine space. Indeed take the separable part of the
finite function field extension, and repeat on the complement
of the open. Separate the geometric components by stratifying
their intersections and make the choices over the stabilizer
field of each component. General lift parameters exist over
large odd extensions. By Lemma~\ref{eqr:adapted} they admit
presentations over further odd extensions. Thus we can take a
geometrically irreducible stratum defined over an odd extension,
with a rational point. On its square the bad pairs, including
changes of the generic joint different, project into a proper
closed subset after taking closure, by finiteness.

Take a general line $a_0+[t]v$ in the lift parameters and
vary the auxiliary coordinates along an ordinary affine line.
At any two distinct prescribed parameters the joint evaluation
is dominant, since the difference of the two multiplicative
lifts is a unit. Thus the three pairs at $0,t,i$ are good
simultaneously on a nonempty open. We can first choose the
point at $0$ and the direction generally over odd extensions,
then take the component of the pullback through that point.
It dominates the line and is geometrically integral after
normalization since it has a smooth rational point. To
justify all such choices, on a smooth geometrically integral
curve with a rational point take a function with its only pole
there, of sufficiently large odd order, by Riemann--Roch.
Over a large odd extension choose a finite value away from
the images of the excluded points. Its fiber has odd degree
with multiplicities and so has a point of odd degree. This
also lets one move the initial rational point into any smaller
open of the stratum, by pulling back a general line in the
\'etale coordinates through the point. Choose $i$ on the
pointed component by the same argument, retaining a nonempty
open of choices for the third point. Purely inseparable changes
do not affect residue degrees. This proves the assertion.
\end{proof}

\begin{lemma}\label{eqr:bothnorms}
Fix the stationary element on the edge $i0$ and put
$z_{0i}=-z_{i0}$, $E=E_0$,
$c_0=\Nr_{C_{0i}/E}z_{0i}/(-[i])$ and $\Delta=-[t]$.
Write $N_1,N_2$ for the norms to $E,E_t$ on $0t$.
After a pointed \'etale extension the stationary element
$z_{0t}$ can be chosen so that
\begin{equation}\label{eqr:endpoint}
        N_1 z_{0t}=\Delta c_0,\qquad
        N_2 z_{0t}/(-\Delta)\ \text{is regular at }o
                              \ \text{with value }c_0 .
\end{equation}
Here regularity is in the prime bases at every prescribed
finite precision. Also $\operatorname{Tr}_{C_{0t}/K}z_{0t}$
is regular with value zero.
\end{lemma}
\begin{proof}
In the two prime bases extend $\mathfrak l_{C_{0t}}$ as
a lattice of constant determinant valuation. In detail,
it contains a fixed power of the ground prime times the
tensor order and lies in the trace dual of that order.
Over the perfected generic field refine the inclusion from
below by successive residue lines. At each step divide
the coordinates of the line by one of least order at $o$
before lifting. This extends a basis with the same index
at every step. Denote its specialization by $L_0$ in
\[
        A_0=E\otimes_K E=E\times A',\qquad
        A'=\prod_\nu B_\nu ,
\]
where the first factor is multiplication. The lattice is stable
under both endpoint orders by specialization of the integral
action matrices. Its elements belong to the product radical,
as the characteristic polynomials of the basis elements
reduce to pure powers of the variable. Both norms of $1+L_0$
lie in $U_E^{j+1}$ by Lemma~\ref{eqr:relativehalf}, applied to
integral linear combinations over arbitrary residue extensions.
On the supported diagonal factor we therefore have
$L_0\cap E=\mathfrak p_E^b$ with $b\ge j+1$.

The functional in the extended lattice basis is
\[
            x\longmapsto
       \theta_0(N_1(1+x))/\theta_t(N_2(1+x)).
\]
It is represented by a regular stationary element in the
trace-dual basis, allowing bounded prime denominators. We
explain why the additive reading persists at $o$. The unit
readings are regular Witt trace characters of finitely many
residue digits. On the generic open the defect of additivity
has zero trace at every closed point and over every further
extension of its residue field. In the first Witt coordinate
reduce the nonconstant monomials modulo Frobenius differences
by replacing $cX^{2I}$ with $\sqrt c X^I$. Distinct reduced
monomials have disjoint Frobenius orbits as functions over
all sufficiently large residue extensions. Indeed, after
clearing inverse Frobenius powers, the binary digits of the
bounded exponents are shifted cyclically modulo $2^n-1$,
and at least one exponent is odd. For large $n$ the only
shift between two such bounded tuples is zero. Thus the
reduced coefficients vanish identically. The constant is
zero by normalization. Subtract the lifted coboundary and
continue by Verschiebung. All these operations preserve
regularity. On the highest tested grade the reading has
order at most two, so the same reduction, applied first to
the shorter Witt projections and then to additivity, leaves
an ordinary linear trace. Subtract a lift of its additive
coefficient and descend the grades. This gives the claimed
regular representative, with freedom the trace annihilator,
whose basis also specializes.

Write $\tau$ for interchange of the two factors. At $o$
the functional is trivial on $L_0\cap A_0^\tau$, since
the norms agree there. Factor it through $(1-\tau)L_0$,
extend the additive character and use trace duality. We can
therefore prescribe at the point the value
\[
        z_0=(1-\tau)w,\qquad (z_0)_{\rm diag}=0,\qquad
                       \tau z_0=-z_0 .
\]
Indeed the difference from the previous representative pairs
into $\mathfrak p_K$ with $L_0$, by testing every integral
ground multiple of every element. It belongs to $L_0^\perp$
and can be lifted in the dual basis. This prescription thus
works over every extension of constants, including in
characteristic two.

Let $f_\nu,w_\nu,H_\nu$ be the residue degrees, different
exponents less $e(B_\nu/K)-1$, and Swan conductors of the
off-diagonal characters in $\operatorname{End}Y_0$. Each
$H_\nu>0$ since the diagonal permutation already accounts
for the one wild invariant. Put $M=\operatorname{pr}_{A'}L_0$
and $R'=\frac12\sum_\nu f_\nu(H_\nu+1)$. We have
\begin{align*}
 w_E+\sum_\nu f_\nu(w_\nu+H_\nu)&=A_*-2j-\delta,\\
 v_K(\operatorname{disc}L_0)&=m^2+A_*+1-\delta,\\
 b+\operatorname{length}_{\mathcal O_K}(\mathcal O_{A'}/M)
                   &=j+1+R'.
\end{align*}
The first line is induction of the Swan conductor. For the
second add $2(\lfloor H_C/2\rfloor+1)$ to $m^2-1+w_C$.
For the third subtract the product maximal-order exponent
$m^2-1-\sum f_\nu+w_E+\sum f_\nu w_\nu$, divide by two and
project off the diagonal.

Give $\mathcal O_{A'}$ volume one and use the dual measure
for inversion. The product of the off-diagonal characters
on units, extended by zero, has Fourier transform of absolute
value $q_K^{-R'}$ on the product of the shells of valuations
$-w_\nu-H_\nu$ and zero elsewhere by the primitive Gauss
sum. On $1+M$ the function is the additive character of
$z'_0=\operatorname{pr}_{A'}z_0$ in the increment. Integrate
against the inverse character. Fourier inversion bounds
the resulting volume by $q_K^{-R'}$, since the dual coset
$z'_0+M^\perp$ has measure $1/\operatorname{vol}(M)$.
But the length calculation gives
$\operatorname{vol}(M)=q_K^{-R'+b-j-1}\ge q_K^{-R'}$.
Hence $b=j+1$ and by local constancy the full coset lies
in the indicated shells. In particular
\begin{equation}\label{eqr:normderivative}
 \begin{split}
 v_E(N_1^{\rm off}z'_0)&=-A_*+2j+\delta+w_E,\\
 (dN_1)_{z_0}(L_0^\perp)&=\mathfrak p_E^{-A_*+j+\delta}.
 \end{split}
\end{equation}
Here $N_1^{\rm off}$ is the norm on the complementary
factors. The diagonal projection of $L_0^\perp$ is the
annihilator of $\mathfrak p_E^{j+1}$, namely
$\mathfrak p_E^{-w_E-j}$, and the derivative multiplies
this projection by the off-diagonal norm.

Lift a dual vector realizing a generator in
\eqref{eqr:normderivative} to a regular vector $v$ and denote
the regular representative above by $z$. With $t_E$ a prime
of $E$, set
\[
 f(Y)=t_E^{A_*-j-\delta}\big(N_1(z+Yv)-\Delta c_0\big).
\]
The dual lattice is stable under $\mathcal O_E$, so
Proposition~\ref{eqr:dyadiccycle} gives integral values
at every integral argument on the specified open subset. Interpolation
at distinct residues over large residue extensions gives
integral coefficients. At $o$ zero is a root with unit
derivative. Solve the residue equation on a pointed \'etale
neighborhood and lift successively in prime digits. This
gives the first equality of \eqref{eqr:endpoint}.

For the second norm it matters that $\Delta$ is a single
multiplicative lift up to sign. Let $S_0$ be the perfection
of the henselian local ring at the point, with parameter
$d_0$ before perfection. Work in
\[
 \mathcal B=S_0[[\pi]]\quad\text{or}\quad
            W(S_0)\otimes_{W(k_0)}\mathcal O_K
\]
according to the characteristic, with $\pi$ a prime of $K$.
For nonzero $x\in S_0$, the prime expansions give
$[x]\mathcal B[1/\pi]\cap\mathcal B=[x]\mathcal B$,
also in each free basis. Subtract the exact special values of
the coefficients of the moving prime equation and of $z,v$,
truncate the differences at sufficiently high precision, then
add the special values back. This operation preserves the
strict equations. Indeed the root displacement is bounded
below by the precision minus the derivative valuation by
Hensel's lemma. The two prime bases have bounded denominators
by the tensor discriminant. We may therefore keep the
prescribed character digits and make the changes of $z,v$
lie in the trace annihilator. The finitely many retained
difference digits all vanish at $o$. Thus for a sufficiently
small positive dyadic rational $\eta$,
$\rho=[d_0^\eta]$ divides all the differences and $\Delta$.
By the intersection identity the integral coefficients of
$f$ are also congruent to their special values modulo $\rho$.
The chosen solution $Y$ belongs to $(\rho)$, since
$f(Y)-f(0)$ is $Y$ times a unit on this branch.

In $\mathcal B[1/\pi]/(\rho\Delta)$ the ideal of $\rho$ is
nilpotent since a sufficiently large power is divisible by
$\rho\Delta$. By separability the identification of the moving
field with $E$ modulo $\rho$ lifts over this quotient. The
two norms now have the same diagonal factor. The other factors
are units by the shell calculation. Their ratio modulo $\rho$
is $(-1)^{m-1}=-1$ by $\tau z_0=-z_0$. Consequently
\[
             N_2 z_{0t}\equiv-\Delta c_0\pmod{\rho\Delta}
\]
in the moving basis. Cancel $\Delta$ after prime inversion,
and use the intersection identity again for the bounded
prime denominators. This proves the second assertion of
\eqref{eqr:endpoint}. The trace at $o$ is zero since
$z_0=(1-\tau)w$.
\end{proof}

\begin{theorem}\label{eqr:dyadicsign}
Under the hypotheses of Proposition~\ref{eqr:constancy} the
common error is one also in residue characteristic two for
$m\ge4$.
\end{theorem}
\begin{proof}
Use the pointed curve of Lemma~\ref{eqr:pointed}. On the
pair $ti$ the joint different is constant through $o$.
Hence the extended maximal order is the actual one by
the equality of discriminants. The same dual-basis argument
as in Lemma~\ref{eqr:bothnorms} gives a strict representative
specializing to $z_{0i}=-z_{i0}$. By \eqref{eqr:endpoint},
$B_0=1$ and $B_t,B_i$ specialize to one, while $T(z)$
specializes to zero. Here the reversal of a stationary
element leaves its endpoint norm unchanged since $m$ is even.

For $\delta=0$ make the grade $j$ of $B_t$ vanish by varying
the middle multiplier on $ti$. The grade norm has nonzero
linear coefficient by Lemma~\ref{eqr:relativehalf}, so there
is an \'etale branch through the zero correction. The
remaining $i$-digit belongs to the fixed finite set of
Proposition~\ref{eqr:dyadiccycle}. It is therefore constant
on the pointed component and is zero at $o$. For $\delta=1$
no correction is needed. Thus \eqref{eqr:signvalue} applies,
and all its factors apart from $\sigma$ are regular Witt
trace characters with value one at $o$.

For the permutation terms use Deligne's local formula
\cite[(1.4)--(1.5), \S\S2--3]{Del76} on the tensor of the
two real permutation representations with $m^2$ trivial
lines subtracted. This virtual representation has dimension
zero and determinant one. In characteristic two each
$\lambda_{C/K}(\psi_K)$ is one and each $l_r$ is a
multiplicative lift, so $\sigma=1$. In mixed characteristic
write $\mathfrak d_r$ for the discriminant of the prime
basis of $E_r$. The character $x_r$ corresponds to
$\mathfrak d_r$ modulo squares by the determinant of the
embedding matrix. The second Stiefel--Whitney class of
the tensor is $x_r\smile x_s$. Indeed with formal roots
$X_i,Y_j$ its roots are $X_i+Y_j$. The coefficients of
a square, a product of two different roots of the same
factor and a mixed product are respectively
$\binom m2,m^2,m^2-1$. Only the last is odd since $4\mid m$.
Thus $\lambda_{C/K}(\psi_K)=(\mathfrak d_r,\mathfrak d_s)_K$,
the quadratic Hilbert symbol.

The varying discriminant has constant valuation and regular
leading unit. The three ratios are
\[
 l_0=[i]/[t],\qquad
 l_t=-[t]/[i]\,(1-[t]/[i])^{-1},\qquad
 l_i=1-[t]/[i].
\]
All nonzero multiplicative lifts are squares. The remaining
symbols are regular binary trace characters. Indeed for
$X=[x]\pi^b$ with $b>0$ and $Y$ of positive valuation the
Steinberg relation gives
\[
 (1+X,1+Y)_K=
          (-\pi^b(1+Y),1+XY/(1+X))_K .
\]
Apply the relation at $-X(1+Y)$ and $-X$ and remove $[x]$
when $x\ne0$. The displayed identity also holds at $x=0$.
Factoring each unit into such terms to finite precision,
remove the fixed first factors and repeat. The sum of the
two positive depths strictly increases, so the square bound
above $2v_K(2)$ terminates the process. Evaluations with a
fixed first factor are character readings extended by norm.
At $o$ the product of the three permutation constants is
$(\mathfrak d_0,\mathfrak d_0)_K=x_0(-1)$ and the three
translation factors give $x_0(-1)$ as well. Hence $\sigma$
extends with value one.

After removing finitely many points different from $o$,
combine all factors of \eqref{eqr:signvalue} into one Witt
trace character with a faithful character of
$\mathbf Z/2^b\mathbf Z$ for sufficiently large $b$.
The finite data descend from the perfection after a finite
Frobenius change. If the Witt vector is $f$, its absolute
Witt trace at $o$ vanishes. The finite \'etale cover
$\operatorname{Frob}_2 w-w=f$ thus has a rational point
over $o$ by the trace criterion for finite unramified rings.
The component through it is geometrically integral by
smoothness and rationality, and dominates the base. The
odd-degree argument of Lemma~\ref{eqr:pointed} gives a
point above this open subset over an odd extension. At this
point the trace character is one.

By Proposition~\ref{eqr:constancy} the three factors on the
left of \eqref{eqr:stationarycycle} at this point equal the
error of the original pair restricted to the same field.
By Proposition~\ref{eqr:power} this is the original
sign raised to an odd power. Its cube is one, proving the
assertion.
\end{proof}

\section{Proof of Theorem~\ref{main:unequal}}\label{eqr:finish}

\begin{proof}[Proof of Theorem~\ref{main:unequal}]
By Proposition~\ref{eqr:matrix} it remains to compare the
epsilon factors. By \textup{PP2} we can dualize the second
argument. We use induction on the common degree $m$, over
all finite separable extensions of the original field at
once. For $m=1$ the assertion is reciprocity and the
rank-one formula. For $m=2$ use Corollary~\ref{eqr:base}.
In general Theorem~\ref{eqr:common} treats a common wild
orbit. For disjoint orbits Proposition~\ref{eqr:full}
reduces the calculation to full entries of degree $m$,
and Theorem~\ref{eqr:nonpure} leaves only the case of two
totally wild parameters $X,Y$.

Let $u$ be their separation. By Theorem~\ref{eqr:far}
we may assume $u<\min(a(X),a(Y))$. If either endomorphism
representation has a break at least $u$, apply
Proposition~\ref{eqr:intconclusion}, interchanging the
arguments if needed. Otherwise both representations are
scalar on $G^u$. Their characters agree on $G^{u+}$ and
are distinct on $G^u$. Proposition~\ref{eqr:constancy}
and Theorem~\ref{eqr:dyadicsign} finish the induction.
The comparison is for all additive characters and all
$s$ by \eqref{eqr:error}.

Now restrict the given maps to degrees at most $p^k$ over
the finite tame extensions of any one field. All the
hypotheses of Theorem~\ref{main} hold. For increasing $k$
the resulting correspondences agree on overlaps by
Proposition~\ref{fin:rigidity}. Every pair of degrees
occurs in a common range. This proves the assertion,
including uniqueness and the extension by the segment and
quotient rules.
\end{proof}

\clearpage
\appendix
\bookmarksetup{startatroot}
\section{The two opposite Jacquet integrals}\label{lc:section}

We calculate the coefficient of the unnormalized intertwining
integral directly from the local Rankin--Selberg functional equation.
It is important here to distinguish the relative parameter in
normalized induction from the argument of the local factor. We also
need the sign for an exchange matrix with all its nonzero entries
equal to \(1\). These choices determine the scalar in
\eqref{vp:lc} and the product of the two opposite operators in
Appendix~\ref{cond:sec}.

Let \(G_j=\GL_j(F)\), with \(F\) nonarchimedean of either
characteristic, and let \(\psi\) be any nontrivial additive character.
We use self-dual additive measure throughout, including in each entry of
a rectangular matrix and in each strict upper entry of \(N_j\), the
upper unitriangular group. Write
\[
 \nu(g)=|\det g|_F,\qquad d^\times g=\nu(g)^{-j}\prod_{a,b}dg_{ab},
 \qquad \psi_j(u)=\psi\left(\sum_{a<j}u_{a,a+1}\right).
\]
The measure \(d\dot g\) on \(N_j\backslash G_j\) is the quotient
measure. Write \(e_j\) for the last row of \(1_j\), \(c_j\) for
its first column, and \(w_j\) for the reversing permutation matrix.

Let \(\pi_1,\pi_2\) be unitary supercuspidals of \(G_m,G_n\),
respectively, with central characters \(\omega_1,\omega_2\). Assume
that they lie on distinct inertial lines, so in equal degrees neither
is an unramified twist of the other. Denote by \(P_+,P_-\) the upper
and lower parabolic with common ordered Levi \(M=G_m\times G_n\).
In both normalized inductions \(I_\pm(s)\) use the data
\(\pi_1\nu^{s/2}\boxtimes\pi_2\nu^{-s/2}\). Set
\[
 u(X)=\begin{pmatrix}1_m&X\\0&1_n\end{pmatrix},\quad
 u'(Y)=\begin{pmatrix}1_n&Y\\0&1_m\end{pmatrix},\quad
 w=\begin{pmatrix}0&1_m\\1_n&0\end{pmatrix},
\]
where \(X\in M_{m,n}(F)\), \(Y\in M_{n,m}(F)\). Choose
\(\psi_m,\psi_n\)-Whittaker forms \(\ell_1,\ell_2\), and put
\(\ell=\ell_1\otimes\ell_2\). For \(f\in I_-(s)\), \(H\in I_+(s)\)
our conventions are
\begin{align}
 J(s) f(g)&=\int f(u(X)g)\,dX,\qquad J(s)=J_{+|-}(s),\label{lc:J}\\
 \lambda_-(f)&=\int\ell f(u(Z))\,\psi(-Z_{m1})\,dZ,\label{lc:negative}\\
 \lambda_+(H)&=\int\ell H(wu'(Y))\,\psi(-Y_{n1})\,dY.\label{lc:positive}
\end{align}
The reverse operator \(J_{-|+}(s)\) integrates over the lower
rectangle with the same measure convention. On the unitary axis take
the norms obtained by integrating the squared inducing-space norm
on the two open cells in \eqref{lc:negative} and \eqref{lc:positive}.

\begin{theorem}\label{lc:raw}
The continued operators are regular on the unitary axis and adjoint
there. In these conventions one has
\begin{equation}\label{lc:formula}
 \lambda_+J(s)=
   \omega_2(-1)^m\gamma(1+s,\pi_1\times\pi_2^\vee,\psi)\lambda_- .
\end{equation}
In particular the argument of the factor at relative parameter zero
is \(1\). For the reverse operator the scalar is
\(\omega_1(-1)^n\gamma(1-s,\pi_2\times\pi_1^\vee,\psi)\).
\end{theorem}

\subsection{Continuation and adjoints}

We include the continuation argument for distinct inertial lines.
Throughout this appendix we use the local field convention of
\cite[(0.3)]{JPSS}. The local functional equation used below is
\cite[Th.~(2.7)(iii), pp.~390--391]{JPSS}. No transfer of local
coefficients between fields is required. Here and
below a flat section has fixed restriction to the standard maximal
compact group.

\begin{lemma*}[Whittaker support]
A Whittaker function of a supercuspidal representation of $G_j$
has compact support modulo $N_jZ(G_j)$. It is bounded in the
unitary case.
\end{lemma*}
\begin{proof}
We use compactness modulo the center of supercuspidal matrix
coefficients, genericity and Whittaker uniqueness. To see
the support assertion, average a matrix coefficient over \(N_j\) on
the left against \(\psi_j^{-1}\). The integral is compactly supported
in the integration variable for each group element. Its support as a
function of the group element lies in \(N_j Z(G_j)C\) for a compact
\(C\). A nonzero such average is obtained by taking the coefficient
of a vector with itself, with nonzero Whittaker value. Indeed on
increasing compact open subgroups exhausting \(N_j\) the integral at
the identity is the volume times the squared norm of the character
projection. The projection has unchanged Whittaker value and these
integrals stabilize. Uniqueness now gives the assertion for every
Whittaker vector.
In the unitary case the central and unipotent characters have
absolute value one, giving boundedness.
\end{proof}

\begin{lemma*}[Polynomial continuation]
On flat sections, both Whittaker integrals and the two raw
intertwining operators are Laurent polynomials in $q^{s/2}$.
At each specialization the respective Whittaker functional
spans the space of Whittaker functionals. The two operators are
adjoint on the unitary axis.
\end{lemma*}
\begin{proof}
The integrals \eqref{lc:J} and \eqref{lc:negative} converge for
\(\Re s\) sufficiently negative, and \eqref{lc:positive} for
\(\Re s\) sufficiently positive. For instance in the lower Iwasawa
decomposition of \(u(X)\), with diagonal blocks \(a,b\), one has
\(\nu(a)=\nu(b)^{-1}\). The maximum absolute value of the maximal
minors of \([1_m,X]\) is \(\nu(a)\), hence at least
\(\max(1,\|X\|)\). The scalar in the induction is
\(\nu(a)^{s-(m+n)/2}\). The positive integral uses instead the
bottom rows \([1_n,Y]\). Boundedness of the remaining factors follows
from unitarity for the operator and the preceding support assertion
for the functionals. These estimates are uniform under translation
by a compact set.

\paragraph{Whittaker integrals.}
We work over \(\C[q^{s/2},q^{-s/2}]\) with a formal
parameter. Twisted coinvariants for \(N_{m+n}\) are exact, by
averaging against the character on compact open subgroups and taking
the direct limit. We filter the sections by the finitely many
\(P_\pm,N_{m+n}\) double cosets, starting with functions supported on
the open orbit. On each successive locally closed orbit the sections
are compactly supported modulo the stabilizer. For every nonopen
shuffle some consecutive pair of indices goes into the unipotent
radical of the inducing parabolic in increasing root order for that
parabolic. Indeed the unique shuffle with no such pair lists the two
blocks in reverse parabolic order. Thus a simple root subgroup of the
stabilizer acts trivially on the fibre and by a nontrivial character
in the required quotient. The orbit contributes zero. In detail,
compact sections on a homogeneous orbit are images of compact
functions on the unipotent group with values in the fibre, by
averaging along the stabilizer. Twisted integration on the group
then passes to twisted coinvariants of the fibre for the stabilizer.
This also describes the open orbit, where only the two internal
unipotents remain. Its quotient is free of rank one by Whittaker
uniqueness on the two factors. In the given coordinates its map to
the coefficient ring is exactly \eqref{lc:negative} or
\eqref{lc:positive} on compact open-cell sections. In the respective
convergence regions the full integrals are equivariant by translation
and agree on those sections. This proves the continuation assertion
and uniqueness also at each specialization.

\paragraph{Intertwining operators.}
For the operator one can see the cancellation of all tails directly.
We restrict the output to the maximal compact group and test its values
by smooth dual vectors. There are only finitely many evaluations and
pairings to check for a section fixed on the right by a given compact
open subgroup, by admissibility of the inducing data. In the lower
decomposition just used, take the first \(m\) rows of \(u(X)\)
and the last \(n\) columns of \(u(X)^{-1}\). They give
\[
              \|a\|=\|b^{-1}\|=\max(1,\|X\|)=R
\]
for the entrywise maximum norm.
On the support of a tested coefficient both blocks range in compact
sets modulo scalars, with finitely many such sets from the compact
picture. Thus \(\nu(a)\asymp R^m\) and \(\nu(b)^{-1}\asymp R^n\).
For \(m\ne n\) this bounds \(R\).

When \(m=n\), for large \(R\) the matrix \(a^{-1}\) is small.
The top rows of the integral compact factor are
\([a^{-1},a^{-1}X]\), so \(a^{-1}X\) is invertible over
\(\mathcal O_F\) and \(X^{-1}\) is small. We can therefore factor
\[
 u(X)=
 \begin{pmatrix}X&0\\1_m&-X^{-1}\end{pmatrix}
 \begin{pmatrix}X^{-1}&1_m\\1_m&0\end{pmatrix}.
\]
The second factor is sufficiently close to the exchange matrix for
the section to be constant there. With \(d^\times X\) the remaining
integrand on a large determinant shell is a sum of products of
coefficients of \(\pi_1(X)\) and \(\pi_2(-X^{-1})\), multiplied by
\(\nu(X)^s\). One may use the full shell, since on the support of
these products compactness modulo scalars forces \(X^{-1}\) small
when \(\nu(X)\) is large. Equivalently truncate first by
\(\nu(a)\), which here equals \(\nu(X)\).

Each such shell integral vanishes. Put \(D=\ker(\nu:G_m\to
\mathbb R_{>0})\). After a translation the integral pairs a rank-one
operator averaged under \(T\mapsto\pi_1(d)T\pi_2(d)^{-1}\) over
\(d\in D\) with fixed vectors. The average on each smooth vector is
compactly supported in \(d\) by the coefficient property, and gives
a \(D\)-intertwiner. If a nonzero intertwiner existed, twist one
representation by an unramified character to make the central
characters agree. They already agree on the compact center by the
intertwining property. The action on the intertwiner space now factors
through the finite cyclic \(G_m/Z(G_m)D\), so a nonzero eigenvector
would give an unramified twist equivalence. This contradiction proves
Laurent polynomial continuation. The same argument applies to the
reverse operator after exchange.

\paragraph{Adjoints.}
Finally pair \(I_\pm(s)\) with \(I_\pm(-\bar s)\) by the indicated
open-cell integral, linear in the first variable. For
\(\Re s\ll0\) integrate the pairing of \(f\in I_-(s)\) with
\(H\in I_+(-\bar s)\) over \(M\backslash G_{m+n}\). The two modulus
characters and the two twists cancel. In either order of the two
opposite radicals the quotient measure on the open product is the
product of entry measures with the same constant. Indeed in the
coordinates \(a u\bar u\), \(a\in M\), right translation of tangent
vectors back to the identity gives, after removing \(\operatorname{Ad}
a\), the three blocks in the Levi, upper and
\(\operatorname{Ad}(u)\)-translated lower Lie algebras. The
projection of the last to the lower block is the identity and the
determinants of \(\operatorname{Ad}a\) on opposite blocks cancel.
The other order has the identical Jacobian. Absolute convergence
follows by first integrating the norm along the upper radical with
the other argument taken in the compact picture of \(P_+\backslash
G_{m+n}\), using the preceding uniform estimate. The two orders give
\[
       \langle J(s)f,H\rangle_+
        =\langle f,J_{-|+}(-\bar s)H\rangle_- .
\]
Here \(\bar u(Y)=wu'(Y)w^{-1}\), and right translation by \(w\)
does not change the induced pairing. Continuation proves adjointness.
\end{proof}
\subsection{An exact pairing in the mirabolic model}

We next fix a scalar which would be lost by using uniqueness of
Whittaker models alone. Let \(R_j\) denote the mirabolic subgroup
fixing \(e_j\). We identify the measure \(d\dot p\) on
\(N_j\backslash R_j\) with \(d\dot g\) on \(N_{j-1}\backslash G_{j-1}\), with
mass one in degree zero. If \(x=e_j g\ne0\), write \(g=p k_x\)
using a locally continuous choice of \(k_x\) with last row \(x\).

\begin{lemma*}[Disintegration by the last row]
With these measures,
\begin{equation}\label{lc:rows}
                  d\dot g=\nu(g)^{-1}d\dot p\,dx .
\end{equation}
\end{lemma*}
\begin{proof}
The change in the top \(j-1\) rows from \(p\) to \(p k_x\)
has determinant of absolute value \(\nu(k_x)^{j-1}\). In
\(p=\left(\begin{smallmatrix}a&y\\0&1\end{smallmatrix}\right)\)
the right Haar measure is \(d^\times a\,dy\). Dividing by the
unipotent measures gives \eqref{lc:rows}.
\end{proof}
Let \(V\) be a unitary supercuspidal representation \(\pi\) of \(G_j\).
Write \(W_v,W'_{v'}\) for fixed Whittaker realizations of \(V,V^\vee\)
with characters \(\psi_j,\psi_j^{-1}\). Define
\[
 \mathcal P(v,v')=
   \int_{N_j\backslash R_j} W_v(p)W'_{v'}(p)\,d\dot p .
\]
\begin{lemma}\label{lc:pair}
The form \(\mathcal P\) is a nonzero \(G_j\)-invariant pairing and
\begin{equation}\label{lc:unip}
 \int_{N_j}\mathcal P(\pi(u)v,v')\,\psi_j(u)^{-1}\,du
                       = W_v(1)W'_{v'}(1).
\end{equation}
\end{lemma}
\begin{proof}
The restrictions to \(R_j\) are compact modulo \(N_j\), since fixing
the last row bounds the central scalar in both directions. We give
the short supercuspidal argument for injectivity of restriction
(see also the Kirillov model theorem of Matringe and Moss \cite{MM}).
For \(2\le i\le j\)
write \(U_i\) for the vector group in the first \(i-1\) positions of
column \(i\), with character \(\chi_i(y)=\psi(e_{i-1}y)\).
Starting with \(V\), take successive twisted coinvariants for
\(U_j,U_{j-1},\ldots\) with characters \(\chi_j,\chi_{j-1},\ldots\).
Immediately before the step \(U_i\) one has an \(R_i\)-module,
since \(R_{i-1}\) stabilizes \(\chi_i\) in \(G_{i-1}\) at each
step. Its ordinary \(U_i\)-coinvariants are zero. Indeed that quotient
of \(V\) kills the action of the whole upper rectangle of type
\((i-1,j-i+1)\), as the characters already used are trivial on
the first \(i-1\) positions in every later column. The corresponding
proper Jacquet module vanishes by supercuspidality.

Any nonzero \(R_j\)-submodule of \(V\) stays nonzero throughout this
process. At each step its ordinary \(U_i\)-coinvariants also vanish,
by exactness. A nonzero smooth module for a vector group has nonzero
coinvariants at some character. For a nonzero vector fixed by a
lattice, the characters trivial on that lattice form a compact set.
If its image vanished at every such character, at each one a twisted
average over a larger compact subgroup would kill the vector. The
same would hold in an open neighborhood of that character. A finite
subcover and a common larger subgroup would kill all Fourier
projections of the vector on a finite quotient, which is impossible.
Thus some nontrivial character occurs, and transitivity of
\(G_{i-1}\) on those characters gives nonzero \(\chi_i\)-coinvariants.
At the end the submodule has nonzero image in the one-dimensional
\((N_j,\psi_j)\)-quotient of \(V\), again by exactness. The kernel
of restriction is an \(R_j\)-submodule annihilated by the Whittaker
functional, so must be zero. The inverse-character proof is identical.

We next check that the images are the full spaces
\(L_j^\pm=\mathrm{c}\text{-}\Ind_{N_j}^{R_j}\psi_j^{\pm1}\) and
that their invariant pairing is unique.

For \(j=1\) these spaces are the scalars. For \(j>1\) restricting to
\(\operatorname{diag}(a,1)\) identifies them with compact sections
over \(R_{j-1}\backslash G_{j-1}\), the space of nonzero rows
\(e_{j-1}a\), with fibres \(L_{j-1}^\pm\). In fact a section at \(a\)
is the function of \(p\in R_{j-1}\) obtained by evaluation at
\(\operatorname{diag}(pa,1)\). Right translations by the last column
\(y\) act by \(\psi(\pm e_{j-1}a y)\). Fourier averages therefore cut
a section by arbitrary compact open sets of rows. The image of a
nonzero submodule at a nonzero fibre is the entire fibre by induction
on the stabilizer, and this holds at every fibre by transitivity.
Local constancy in local trivializations and finitely many disjoint
row cuts then give all compact sections. This proves irreducibility,
and hence surjectivity of the two nonzero restrictions.

For clarity, simultaneous right translation on \(L_j^+\otimes L_j^-\)
admits at most one form up to scalars transforming by \(\nu^t\),
for any \(t\). Column averaging forces such a form to factor through
restriction to the diagonal in the two row spaces. Indeed a compact
section vanishing on the diagonal splits over rectangles of disjoint
row sets there, each killed by a column average. Diagonal restriction
is onto by local trivialization. Write \(\sigma\) for the diagonal
action of \(R_{j-1}\) on \(U=L_{j-1}^+\otimes L_{j-1}^-\). The
diagonal sections are images of compact smooth \(U\)-valued functions
on \(G_{j-1}\) under
\[
     F\longmapsto
     \left[a\longmapsto
       \int_{R_{j-1}}\sigma(p)^{-1} F(pa)\,d_r p\right],
\]
where \(d_r p\) is right Haar measure. Surjectivity follows locally
by multiplying the prescribed equivariant section by a compact
cutoff of integral one in the subgroup coordinate. By Haar uniqueness
the pulled-back functional is
\(\int\beta(F(a))\nu(a)^{-t}d^\times a\) for a linear form \(\beta\)
on \(U\). For \(l\in R_{j-1}\) we compare the two expressions
for the functional at \(\sigma(l)^{-1}F(la)\).
Since \(d_r(lp)=\nu(l)d_r p\), this gives
\(\beta(\sigma(l)v)=\nu(l)^{t+1}\beta(v)\). Induction proves the
upper bound. The form \(\mathcal P\) is nonzero by compact tests of
opposite characters and is invariant under \(R_j\). It follows that
it is proportional to the nonzero \(G_j\)-dual pairing.

In particular the integrand on the left of \eqref{lc:unip} is
compactly supported on \(N_j\). To evaluate it, write
\(u=\left(\begin{smallmatrix}u_0&y\\0&1\end{smallmatrix}\right)\).
In the integral defining \(\mathcal P\) take the representative
\(\operatorname{diag}(a,1)\). The factors involving \(y\) combine to
\[
                    \psi\big((e_{j-1}a-e_{j-1})y\big).
\]
The other factors are \(W_v(\operatorname{diag}(a u_0,1))\)
and \(W'_{v'}(\operatorname{diag}(a,1))\), with the remaining
character \(\psi_{j-1}(u_0)^{-1}\). For each fixed \(u_0\),
disintegrate \(a\) by \eqref{lc:rows}. The resulting row function
is smooth and compactly supported away from zero. Fourier inversion
in \(y\) restricts the row to \(e_{j-1}\), leaving the integral on
\(N_{j-1}\backslash R_{j-1}\) with the extra weight
\(\nu(a)^{-1}\). The same argument now removes the last
column of \(u_0\). At a step
with weight \(\nu^t\) the next weight is \(\nu^{t-1}\), so the final
weight at the identity is one. At each step the remaining function
of the unipotent variables has compact support, being a partial
integral of the original compactly supported coefficient. The row
functions used in inversion have compact support by restriction of
the original mirabolic supports to the successive closed embedded
quotients. Thus the computation uses ordinary iterated Fourier
inversion and yields exactly \eqref{lc:unip}.
\end{proof}

\subsection{A common integral for the two functionals}

Assume first \(m\ge n\), put \(h=m-n\), and abbreviate
\[
       D(g)=\operatorname{diag}(g,1_h),\qquad
       d(g)=\operatorname{diag}(g,1_m),\qquad g\in G_n .
\]
Write \(W_i(g)=\ell_i(\pi_i(g)v_i)\) and \(W'_2\) for a Whittaker
function of \(\pi_2^\vee\) attached to \(v'_2\) with character
\(\psi_n^{-1}\). Lemma~\ref{lc:pair} fixes the pairing of these
two models of the second factor. Let \(\varphi\) be a Schwartz
function on rows of length
\(n\), supported away from zero, and set
\(\widehat\varphi(y)=\int\varphi(x)\psi(xy)\,dx\) on columns.
With \(R\) denoting right translation, form
\begin{equation}\label{lc:common}
 \mathcal I_s(H)=
 \int_{N_n\backslash G_n}
   \lambda_+(R_{d(g)}H)\,W'_2(g)\varphi(e_n g)
   \nu(g)^{1+(s-m)/2}\,d\dot g .
\end{equation}

\begin{lemma*}[Opening the common integral]
For a flat section $H$, the common integral equals
the following Laurent polynomial in $q^{s/2}$.
\begin{equation}\label{lc:opened}
 \mathcal I_s(H)=
 \int_{M_{n,m}(F)}
   \bigl(\ell_1\otimes\mathcal P(-,v'_2)\bigr)
    H(wu'(Y))\,\widehat\varphi(-Yc_m)\,dY .
\end{equation}
\end{lemma*}
\begin{proof}
The outer support in \eqref{lc:common} is compact modulo $N_n$
by the row cutoff and the support of $W'_2$.
For \(\Re s\gg0\) open \(\lambda_+\) and use
\[
 wu'(Y)d(g)=\operatorname{diag}(1_m,g)\,wu'(g^{-1}Y).
\]
Changing \(Y\) to \(gY\) contributes \(\nu(g)^m\), and induction
contributes \(\nu(g)^{-(m+s)/2}\). Thus the power remaining in
\eqref{lc:common} is \(1\), cancelled by \eqref{lc:rows}. Write
\(g=p k_x\), \(x=e_ng\). Integration in \(p\) gives
\(\mathcal P(\pi_2(k_x)v,\pi_2^\vee(k_x)v'_2)=\mathcal P(v,v'_2)\)
on each second-factor vector \(v\). The character is
\(\psi(-xYc_m)\), giving the indicated Fourier transform. All these
integrations are absolutely convergent there by the compact outer
support and the uniform estimates above.

The right side of \eqref{lc:opened} has compact support in \(Y\)
for any flat section. In an upper decomposition of \(wu'(Y)\) with
diagonal blocks \(a,b\), inversion on the first column gives
\[
 \|a^{-1}c_m\|=\max(1,\|Yc_m\|).
\]
This is bounded on the Fourier support. On the support of the first
Whittaker factor it is comparable to \(\nu(a)^{-1/m}\), since
\(N_m\) fixes \(c_m\) and \(a\) is compact modulo \(N_m Z(G_m)\).
Thus \(\nu(b)=\nu(a)^{-1}\) is bounded. It bounds all maximal minors
of \([1_n,Y]\), in particular the entries of \(Y\). Both sides of
\eqref{lc:opened} therefore continue as Laurent polynomials, also
for Laurent polynomial families of sections. We shall use this
identity with \(H=J(s)f\) in the other half-plane.
\end{proof}
\subsection{The direct integral}

By the Whittaker calculation above there is a scalar $C(s)$
with $\lambda_+J(s)=C(s)\lambda_-$. We normalize $W_2(1)=1$.

\begin{lemma*}[Direct evaluation]
For $m\ge n$ there is a flat section $f$ on the open cell and
a choice of test data such that
\begin{equation}\label{lc:direct}
  \mathcal I_s(J(s)f)=C(s)\,Z(1+s),
\end{equation}
where $Z(z)$ is the direct Rankin--Selberg integral for
$\pi_1\times\pi_2^\vee$ with no auxiliary rows, and is a nonzero
constant in $z$.
\end{lemma*}
\begin{proof}
We take the section supported on the open cell modulo $P_-$ given by
\[
               f(u(Z))=\Phi(Z)\,v_1\otimes v_2 ,
           \qquad \Phi\in C_c^\infty(M_{m,n}(F)).
\]
Choose \(\Phi\) of integral one supported sufficiently near zero for
\(\psi(-Z_{m1})\) to be trivial on its support and, if \(h=0\), for
\(\psi(-xZc_n)\) also to be trivial there for \(x\) in the support
of \(\varphi\). Before making the latter simplification put
\[
         \varphi_0(x)=\varphi(x)\int\Phi(Z)\psi(-xZc_n)\,dZ
                    \qquad(h=0).
\]
For \(h>0\) put \(n(y)\in N_m\) equal to the identity with the
column \(y\in F^n\) added in the first \(n\) rows of column \(n+1\).
The last-row cutoff is realized by the Whittaker vector
\[
          W_1^\varphi(k)=\int W_1(k n(y))\widehat\varphi(-y)\,dy .
\]
Then \(W_1^\varphi(D(g))=W_1(D(g))\varphi(e_n g)\) by Fourier
inversion.

In \(\lambda_-(R_{d(g)}f)\) change \(Z\) to \(D(g)Z\). The Jacobian
is \(\nu(g)^n\), the induction factor is \(\nu(g)^{(s-n)/2}\), and
the character uses \(Z_{m1}\) for \(h>0\) and \(e_n g Z c_n\) for
\(h=0\). Substitution in \eqref{lc:common} gives
\eqref{lc:direct}, where in both cases $Z(z)$ is the integral
over $N_n\backslash G_n$
with measure \(d\dot g\) and integrand
\[
 \begin{cases}
 W_1(g)W'_2(g)\varphi_0(e_ng)\nu(g)^z,&h=0,\\
 W_1^\varphi(D(g))W'_2(g)\nu(g)^{z-h/2},&h>0 .
 \end{cases}
\]
This is the Jacquet--Piatetski-Shapiro--Shalika integral with no
auxiliary rows on the direct side. In particular the shift by \(1\)
came from cancellation of the row measure in \eqref{lc:opened}.

We can arrange that \(Z(z)\) is a nonzero constant. We normalize
\(W_1(1)=W'_2(1)=1\) and for \(i=1,\ldots,n-1\) make the successive
column cuts of Lemma~\ref{pair:test} in the first \(i+1\) coordinates
of the two groups, with opposite characters. In the first group the
same conjugation formula holds in the embedded \(G_i\subset G_m\).
At step \(n\) take \(\varphi\) the small last-row cutoff of that
lemma. In either case the product on the quotient is then a nonzero
characteristic function supported on the unit determinant shell.
\end{proof}
\subsection{The transformed integral and its sign}

\begin{lemma*}[Transformed evaluation]
For the flat section and test functions constructed in the
preceding proof,
\[
 \mathcal I_s(J(s)f)=\omega_2(-1)Z^*(1+s),
\]
where $Z^*$ is the transformed integral in the Rankin--Selberg
functional equation.
\end{lemma*}
\begin{proof}
We now insert \eqref{lc:J} into \eqref{lc:opened} for \(\Re s\ll0\).
To justify applying a Whittaker form to the vector integral,
fix \(g=wu'(Y)\) and truncate the \(X\)-integration to balls
centered at zero in the entrywise maximum norm. If \(K_f\) is a
compact open right stabilizer of the section, every truncated
integral at \(g\) is fixed by
\[
       M\cap\GL_{m+n}(\mathcal O_F)\cap g K_f g^{-1}.
\]
Indeed this group acts by conjugation preserving both the balls
and their measure, and all induction moduli on it are one.
The fixed space is finite dimensional by admissibility. The
convergent limit in the inducing Hilbert space therefore commutes
with the linear form in \eqref{lc:opened}. We check absolute
integrability of the resulting scalar expression below.

The matrix to factor is
\[
             u(X)wu'(Y)=\begin{pmatrix}X&1_m+XY\\1_n&Y\end{pmatrix}.
\]
Write
\[
 X=\binom{X_1}{B},\quad Y=(Y_1,Y_2),\quad
 X_1\in M_{h,n}(F),\quad Y_1\in M_{n,h}(F),\quad B\in M_n(F).
\]
Outside a null set \(B\) is invertible. Define
\[
 S=-X_1B^{-1},\qquad
 G(B,Y_1)=\begin{pmatrix}0&1_h\\ B&BY_1\end{pmatrix}.
\]
In the factorization into a lower parabolic element times \(u(Z)\)
the diagonal blocks and the coordinate \(Z\) are
\begin{equation}\label{lc:blocks}
 a=\begin{pmatrix}1_h&-S\\0&1_n\end{pmatrix}G(B,Y_1),
 \qquad b=-B^{-1},\qquad
 Z=\binom{B^{-1}-Y_1S+Y_2}{S}.
\end{equation}
Indeed the first \(m\) columns give \(a\) and the lower-left block
\([1_n,Y_1]\). Multiplication by \(Z\) gives the top-right block
and subtracting \([1_n,Y_1]Z\) from \(Y_2\) gives \(b\). The measures
and induction factor are
\[
 dX\,dY=\nu(B)^{h+n}d^\times B\,dZ\,dY_1,\qquad
 \delta_{P_-}^{1/2}(a,b)\nu(a)^{s/2}\nu(b)^{-s/2}
                         =\nu(B)^{s-(m+n)/2}.
\]
The two powers in the Jacobian arise from \(X_1=-SB\) and from
multiplicative measure on \(B\).

We justify absolute convergence after opening the operator. The
second-factor coefficient
\(\mathcal P(\pi_2(B^{-1})v_2,v'_2)\) restricts \(B\) to a compact
set modulo the center. If \(h>0\), the norm of \(G(B,Y_1)^{-1}c_m\)
equals \(\max(1,\|Y_1 c_h\|)\), bounded by the Fourier cutoff.
Since the first Whittaker function restricts \(G(B,Y_1)\) to a compact
set modulo \(N_m Z(G_m)\), this norm is comparable to
\(\nu(B)^{-1/m}\). Thus \(B\) ranges in a compact subset of \(G_n\).
Write \(G(B,Y_1)=u_0 k\) with \(u_0\in N_m\), \(k\) in a compact
subset of \(G_m\). Its last \(n\) rows are the last \(n\) rows of
\(k\) multiplied on the left by \(v\in N_n\). Their first \(n\)
columns give \(B=v k_0\) with \(k_0\) bounded and
\(\nu(k_0)=\nu(B)\) bounded below. This bounds \(v\) and then
\(BY_1\), hence \(Y_1\). The variable \(Z\) is compact by construction.
If \(h=0\), the bound on \((Z-B^{-1})c_n\) bounds \(B^{-1}c_n\),
hence \(B^{-1}\) by compactness modulo the center. On the remaining
large determinant shells all coefficient factors are bounded, the
multiplicative volumes of the allowed \(B\)'s are uniformly bounded,
and \(\nu(B)^{\Re s}\) is summable. This proves the claimed
convergence and permits the following changes of order.

For \(h>0\) the unipotent factor of \(a\) contributes
\(\psi(-S_{h1})=\psi(-Z_{m1})\), so integration in \(Z\) gives \(1\).
Write \(Y_1=[y,T]\). The \(y\)-integral against
\(\widehat\varphi(-y)\) replaces \(W_1(G(B,Y_1))\) by
\(W_1^\varphi(G(B,[0,T]))\). For \(h=0\) the corresponding
calculation is
\[
 \int\Phi(Z)\widehat\varphi\big((B^{-1}-Z)c_n\big)\,dZ
                         =\widehat\varphi_0(B^{-1}c_n).
\]
Put
\[
 F_1(B)=
 \begin{cases}
 W_1(B)\widehat\varphi_0(B^{-1}c_n),&h=0,\\[2pt]
 \displaystyle\int_{M_{n,h-1}(F)}
       W_1^\varphi(G(B,[0,T]))\,dT,&h>0 .
 \end{cases}
\]
The integral in the second line is compact for fixed \(B\), by the
same last-row-block argument. Equation~\eqref{lc:opened} has become
\begin{equation}\label{lc:second}
 \mathcal I_s(J(s)f)=
   \omega_2(-1)\int_{G_n} F_1(B)
     \mathcal P(\pi_2(B^{-1})v_2,v'_2)\nu(B)^{s+h/2}\,d^\times B .
\end{equation}
The sign here is precisely the scalar from the lower-right block
in \eqref{lc:blocks}.

For \(u_0\in N_n\), \(F_1(u_0 B)=\psi_n(u_0)F_1(B)\). In the left
\(N_n\)-integration of \eqref{lc:second} use invariance of
\(\mathcal P\) to transfer \(B^{-1}\) to \(v'_2\), then invert
\(u_0\). Equation~\eqref{lc:unip} gives
\[
 \int_{N_n}\psi_n(u_0)
  \mathcal P\bigl(\pi_2(u_0^{-1})v_2,\pi_2^\vee(B)v'_2\bigr)\,du_0
             = W_2(1)W'_2(B)=W'_2(B).
\]
Consequently after division by \(\omega_2(-1)\) the result is
\[
     \int_{N_n\backslash G_n}F_1(B)W'_2(B)\nu(B)^{s+h/2}\,d\dot B .
\]

To identify this integral use \(\widetilde W(g)=W(w_j g^{-t})\)
in degree \(j\), where \(g^{-t}={}^{t}g^{-1}\). Set \(B=w_n g^{-t}\).
The quotient measure is unchanged, since conjugated inverse transpose
is an involutive automorphism preserving \(N_n\), followed here by a
right translation. In equal degrees \((B^{-1}c_n)^t=e_n g\), so the
Fourier test is exactly the dual row test. In unequal degrees set
\(T=-A^t w_{h-1}\), \(A\in M_{h-1,n}(F)\), omitting the zero-size
blocks if \(h=1\). The identity
\[
 w_m
 \begin{pmatrix}
    g&0&0\\ A&1_{h-1}&0\\0&0&1
 \end{pmatrix}^{-t}
 \operatorname{diag}(1_n,w_h)
                   =G(B,[0,T])
\]
gives the translated dual Whittaker function and all \(h-1\)
auxiliary rows. The change from \(A\) preserves entry measures.
The exponent of \(\nu(g)\) is \(-s-h/2\), the exponent at the dual
argument \(1-(1+s)\). Thus the last integral is precisely the
transformed integral \(Z^*(1+s)\), where the argument labels the
direct side.
\end{proof}

\subsection{Change of order}

\begin{proof}[Proof of Theorem~\ref{lc:raw}]
The continuation and adjoint statements were proved above. For
$m\ge n$ we apply the two evaluations of the common integral.
By \cite[Th.~(2.7)(iii), formulas (1) and (2)]{JPSS} we have
\[
 Z^*(1+s)=\omega_{\pi_2^\vee}(-1)^{m-1}
      \gamma(1+s,\pi_1\times\pi_2^\vee,\psi) Z(1+s).
\]
Together with \eqref{lc:direct} and the transformed evaluation this proves
\eqref{lc:formula} for \(m\ge n\), since the chosen direct integral
is nonzero and \(\omega_2^\vee(-1)=\omega_2(-1)\).

When \(m<n\), we exchange the block sizes by the automorphism
\(g\mapsto w_{m+n}g^{-t}w_{m+n}\). It carries the two parabolics to
the corresponding parabolics with sizes \(n,m\), preserves their
respective signs, and carries the inducing data to
\(\pi_2^\vee,\pi_1^\vee\) with the same relative parameter \(s\).
The dual identifications follow from the Whittaker involution above.
The simple-root character is inverted. On each rectangle the change
is negative transpose with the orders reversed and has absolute
Jacobian one. The exchange permutation goes to the exchange
permutation in the new sizes. Thus this substitution uses the same
two Whittaker forms transported with the inducing data, with no
relative scalar. Symmetry and additive-character covariance of the
local Rankin--Selberg factors give
\begin{align*}
 &\omega_1(-1)^n
    \gamma(1+s,\pi_2^\vee\times\pi_1,\psi^{-1})\\
 &\hspace{22mm}=\omega_2(-1)^m
    \gamma(1+s,\pi_1\times\pi_2^\vee,\psi).
\end{align*}
Here the factor in smaller-first order is defined by exchange.
For a direct check of the additive sign take larger and smaller
degrees \(r>t\), \(b=r-t\), put
\(a_i=\operatorname{diag}((-1)^{i-1},\ldots,-1,1)\) with alternating
entries, and replace the larger and smaller Whittaker functions by
\[
 W^\sharp(g)=W(a_r g\operatorname{diag}(1_t,a_b)),\qquad
 V^\sharp(g)=V((-1)^b a_t g).
\]
These are the models for the inverted additive character. In the
direct integral the substitution \(g\mapsto(-1)^b a_t g\) leaves
the value unchanged. In the transformed integral written with the
matrix \(G(B,[0,T])\) of \eqref{lc:blocks}, the top-right block
after multiplication is \((-1)^t1_b\) and the lower-left block
is \(a_t B\). Extracting \((-1)^t\) from this matrix and setting
\(B'=(-1)^t a_t B\) leaves the same shape, with
\([0,T]\) replaced by \([0,T]a_b\). The smaller argument becomes
\((-1)^r B'\). Both substitutions preserve measure. This gives the
two central characters to powers \(t,r\), respectively, as claimed.

Finally sending a positive section \(H\) to \(g\mapsto H(wg)\)
and interchanging tensor factors realizes the negative induction
in the exchanged order with parameter \(-s\). It interchanges the
two Jacquet integrals and turns the reverse operator into the forward
one. This proves the reverse formula of Theorem~\ref{lc:raw} as well.
The computation uses the local functional equation and mirabolic
restriction over \(F\) itself, including when \(\operatorname{char}
F>0\).
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\section{The conductor formula by local covers}\label{cond:sec}

We prove the conductor identity \eqref{swan:law} used in
\S\ref{sec:swan} and the support calculations in
\S\S\ref{vp:sec} and \ref{dis:sec}. The formula is that of
\cite[Th.~6.5]{BHK}. We do not use the comparison in
\cite[\S5.1]{BHK}, its calibration, or the conductor theorem as an
input. We give the lattice calculation also, using the two-block
construction in \cite[\S7.2, proof of Th.~7.2]{SS6}.

Write $q=q_F$, take $\psi$ trivial on $\mathfrak p_F$ and nontrivial
on $\mathcal O_F$, and use self-dual entry measures. Let
$\pi_1,\pi_2$ have ranks $n_1,n_2$ and classes $\Theta_1,\Theta_2$.
Put $R=\pi_1\times\pi_2^\vee$, $b=a(R)-n_1n_2$.
This order gives \eqref{swan:law} by taking
$\pi_1=\pi'$ and $\pi_2=\pi$ and using the common degree function
above their meeting point. Write $y=\mathbb A_F(\Theta_1,\Theta_2)$.

The only later calculations needed in reading this appendix after
\S\ref{sec:types} are the local lattices in
\S\ref{align:sec}, Lemma~\ref{pair:poles}, the calculation for a single
class in \S\ref{com:sec} and Appendix~\ref{lc:section}. For the metric
and degree function use just the truncation definitions and local
approximation results recalled after \eqref{swan:law}. Equivalently,
define the structure function by its indicated slopes and final
value. We use no previously determined pair conductors, no
correspondence, and no support assertion deduced from the equality
of two norms in \S\ref{vp:sec}.

\subsection{From a decomposed compact type to the exponent}

\begin{lemma*}[The volume of a cover]
Suppose $y>0$.
Let $(C_0,\rho)$ be a cover of the product of maximal simple types
$(C_M,\rho_M)$ in the two inducing representations, decomposed for
the two parabolics with trivial action on the two radical factors.
Put $C_\pm=C_0\cap N_\pm$ with $N_\pm$ the opposite radicals.
Then $\rho$ occurs once in each induction, and
\begin{equation}\label{cond:vol}
       \operatorname{vol}(C_-)\operatorname{vol}(C_+)=q^{-b}.
\end{equation}
\end{lemma*}
\begin{proof}
Unramified twists change neither $b$ nor
the compact types, so we can take unitary data. By
Lemma~\ref{pair:poles} both Euler factors are one. Write
$\gamma(s,R,\psi)=Cq^{-b(s-1/2)}$. The composition of the two
opposite raw operators of Theorem~\ref{lc:raw} is scalar. Indeed the
geometric lemma \cite[\S2.12, proved in \S6.4]{BZ} and
cuspidality leave only the inducing data and possibly their
exchange in the Jacquet module. More explicitly, the two-block
Bruhat cells are indexed by the intersection dimensions of the
two flags, a two-by-two nonnegative integer matrix with the
prescribed margins. Any row with two positive entries calls for
a Jacquet module of an inducing factor along a proper parabolic,
which vanishes. Only the diagonal cell and, when $n_1=n_2$, the
exchange cell can remain. This argument uses only the local
filtration of induced sections and exactness of unipotent
coinvariants, valid in either characteristic. The exchanged
term, if present, is inequivalent, so adjunction
bounds the dimension of the endomorphism space by one. Evaluation
against the nonzero Whittaker functional gives the scalar
\begin{align*}
 &\omega_2(-1)^{n_1}\omega_1(-1)^{n_2}
     \gamma(1+s,R,\psi)\gamma(1-s,R^\vee,\psi)\\
 &\hspace{18mm}=\gamma(1+s,R,\psi)/\gamma(s,R,\psi)=q^{-b}.
\end{align*}
The first equality uses the functional equation with $\psi^{-1}$
in the second factor, and additive covariance at $-1$. All
identities may first be taken at regular parameters and continued.

We now compute the multiplicity of $\rho$ in each induction.
Indeed projection to the corresponding Jacquet module is injective
on the type. A type map killed by projection has image killed by
averaging over a sufficiently large compact open subgroup of the
radical. The cover supplies a strictly contracting central Levi
element $z$ with invertible type Hecke operator. For high powers, $z^{-j} C_\pm z^j$ contains that
subgroup. The projection of translation by $z^j$ on type maps
therefore kills the map, by averaging first over $C_\pm$. Up to
a nonzero index this projected operator is the invertible Hecke
operator supported on $C_0z^jC_0$. Its value at $z^j$ is scalar
by Levi irreducibility, and positive double cosets multiply by
addition of exponents by decomposition. This proves injectivity.
In the Jacquet module the exchanged term cannot contain $\rho_M$.
The original term contains it once. Indeed compact induction from
the extended maximal type and Mackey restriction leave just its
normalizing coset for the compact type, by the intertwining theorem
\cite[(5.5.11), proof of (6.2.2)]{BK}. In the null case this
follows from the Cartan decomposition, since a nonscalar elementary
divisor pattern would give invariants under a proper finite
parabolic radical.

Fix the inducing type map $i$ in the Levi representation. The
section supported on $P_\pm C_0$ with value $i$ at identity
is well defined by decomposition and gives a nonzero map.
Evaluation of each raw operator at identity on its section is
exactly $\operatorname{vol}(C_\mp)i$, since
$N_\mp\cap P_\pm C_0=C_\mp$. The multiplicity bound and the scalar
of the composition now give \eqref{cond:vol}, without a volume factor from the Levi subgroup.
\end{proof}

\subsection{The two radical lattices}

By repeating the two maximal chains we give them a common period
$D$. Let $\Lambda$ be their direct sum. Degrees in this subsection are
integers, a prime of $F$ having degree $D$. Write $A^i$ for the
degree filtration, $U^i=1+A^i$ for $i>0$. The first index $l$
at which the restrictions to level $l+1$ are endo-equivalent is
$Dy$, by the definition of the normalized truncation distance.
Here $l\ge1$, and we can repeat the sequences once more to have
$l\ge2$. Repetition multiplies both $l$ and $D$ by the same
integer. Equivalently take the first common approximation
$[\Lambda,n,l,\gamma]$ with its character as in
\cite[Def.~4.5 and Lemma~4.6]{SS6}. At the top cut take the
trivial approximation. The field $E=F[\gamma]$ acts blockwise.
Set $d=[E:F]=ef$ with ramification index $e$ and residue degree
$f$, and put $s_i=n_i/d$. Write $B$ for its centralizer and
$B^j=B\cap A^j$. For a nonscalar approximation write
$R_0=-k_0(\gamma,\Lambda)>l$ and $s_0=\lceil R_0/2\rceil$.

\begin{lemma*}[Radicals of the two-block cover]
There is a decomposed cover as above whose two radical factors are
$1+H_l$ and $1+O_l$ in opposite rectangles. For scalar $\gamma$
one has $H_l=A^l$ and $O_l=A^1$. Otherwise
$H_l=\mathfrak H(\gamma,\Lambda)\cap A^l$ and
\begin{equation}\label{cond:o}
 O_l=B^1+
 \{x\in A^{R_0-l+1}:[\gamma,x]\in A^{1-l}\}
       +(\mathfrak J(\gamma,\Lambda)\cap A^{s_0}).
\end{equation}
\end{lemma*}
\begin{proof}
The two blocks in the proof of \cite[Th.~7.2]{SS6} separate
at $l-1$, so their derived minimal polynomials differ by
\cite[Cor.~4.7]{SS6}. There are just two classes at that step,
one having nonzero symbol. The construction there adjoins
$H^l(\gamma,\Lambda)$ and on the other side
$(U^1\cap B^\times)\Omega_{R_0-l+1}$. This is the two-block cover
of \cite[Cor.~4.6]{SS4}. In the latter paper \S2.8 gives precisely
the last two summands of \eqref{cond:o}. Multiplication by
$1+B^1$ gives the indicated sum since those summands are stable
under $B^1$ on both sides. The inclusion of $H_l$ in $O_l$ also
follows from the calculation below. Repeated lattice sequences are
allowed here. As noted at the end of the proof of
\cite[Th.~7.2]{SS6}, the strictness assumption of \cite[\S4]{SS4}
is not used in this construction.

For a nonzero scalar approximation, $B$ is the whole algebra,
$H^l=U^l$ and $(U^1\cap B^\times)\Omega=U^1$. Here we use
the finite scalar convention $-k_0=n$ of \cite[\S1.6]{SS4}
only to index $\Omega$. The infinite critical depth convention
in \S\ref{align:sec} is for the commutator tests. We detail the
top cut $l=n$ to avoid assigning a critical index to a trivial
approximation. On $U_i^l=U^l\cap\GL_{n_i}(F)$ the two compact
types restrict to multiples of $\psi_{c_i}$, with $c_i$ the top
coefficients or zero for a shallower block. This is the last
linear restriction of the simple character. The two stratum
polynomials are coprime by the same separation criterion. A
nonzero top coefficient translates its chain by $-l$, and
we put such a block first. Choose an integer $r>2y$ and
$a_0\in F$ of valuation $-r$. For $\nu_F(x)>r/2$ the rule
$1+x\mapsto\psi(a_0 x)$ is multiplicative, since the cross term
has positive valuation after multiplication by $a_0$. It extends
to a smooth character $\chi$ of $F^\times$ by extension on a
finite unit quotient and the choice of a value on a prime. This gives the scalar simple stratum
$[\Lambda,Dr,l,a_0]$ in \cite[\S\S4.1--4.2]{SS4}, with the
restriction of $\chi\circ\det$ to $U^l$ as simple character
at index $l-1$. This is the scalar determinant rule. On the
strict half group the terms of order at least two in the
determinant have valuation $>r$, giving the required linear
restriction. We use the full determinant character on $U^l$.

We twist both original compact types by $\chi\circ\det$.
Their groups lie in the respective chain units and contain and
normalize $U_i^l$. The required restrictions in
\cite[Cor.~4.6]{SS4} are now exactly
$(\chi\circ\det)\psi_{c_i}$. The corestriction is the identity,
so the derived polynomials and the normalizing first coefficient
are unchanged. The scalar construction gives the asserted
$U^l,U^1$ radicals. Untwisting on the whole group leaves both
radicals unchanged, since the determinant is one there, and carries the positive
invertible Hecke operators to positive invertible operators.
This proves the top assertion without changing either compact
type in the result.
\end{proof}
\begin{lemma}\label{cond:polar}
On factoring out the two rectangles of $B$, the images of
$H_l$ and $O_l$ are exact polars under
$\psi(\operatorname{tr}([\gamma,x]z))$. Their intersections with
$B$ are $B^l$ and $B^1$, respectively.
\end{lemma}
\begin{proof}
The intersections follow from the definitions. The scalar case
is immediate. Otherwise let $M_i$ denote the image of $A^i$ modulo
$B$ in either rectangle, using a prime for the opposite one when
needed. The pairing on the quotients is perfect by the ordinary
trace pairing and the kernel of the commutator. Denote polars
for it by $\circ$. In a splitting basis, opposite shifted matrix
entries show that the ordinary trace polar of $A^i$ is $A^{1-i}$.
Consequently $M_i^\circ$ is represented by matrices $z$ with
$[\gamma,z]\in A^{1-i}$. By \eqref{align:crit} one may choose
them in $A^{R_0+1-i}$.

Put $J_1=\mathfrak J(\gamma,\Lambda)\cap A^1$. In these rectangles
one has
\[
 \overline H_1=\sum_{i\ge1}(M_i\cap (M'_i)^\circ),\qquad
 \overline J'_1=\sum_{i\ge1}(M'_i\cap M_{i+1}^\circ),
\]
where bars denote images. Indeed lift an intersection by choosing
a representative in $A^i$, which does not change the commutator.
For the two sums the commutator bound is $\epsilon-i$, with
$\epsilon=1,0$ respectively. The same description works for intersection with $A^k$,
$k\ge1$, by starting the sums at $i=k$. To prove both assertions
by induction, if $2i<R_0+\epsilon$, subtract a
centralizer term by \eqref{align:crit}. The remainder occurs at
index $R_0+\epsilon-i$, since its degree is at least this index
and $\epsilon-i\ge i-R_0$. Above or at the threshold one can
replace $\gamma$ by the preceding approximation in the test since
$i-R_0\ge\epsilon-i$. This is exactly the strict or weak defining
recursion with lower cutoff $\max(k,\lceil(R_0+\epsilon)/2\rceil)$
in the preceding term. Indeed a centralizer summand below that
cut needed for a sum in $A^k$ must already belong to $B^k$.
A centralizer term of degree $i$ at or above the cut passes the
preceding commutator test at $i$ itself. Thus intersections at
larger $k$ introduce no extra terms. The recursion ends with the
full lattice at a scalar and applies entrywise to shifted sequences.

The second sum equals $\bigcap_{i\ge1}(M'_i+M_i^\circ)$.
Inclusion follows by nesting. For the reverse, the intersection
lies in $M'_1$ since $M_1^\circ\subset M'_1$. Given a remainder
in $M'_j$, use the condition at $j+1$ to remove an element of
$M'_j\cap M_{j+1}^\circ$ leaving a remainder in $M'_{j+1}$.
For large $j$ the whole of $M'_j$ lies in $M_{j+1}^\circ$.
Thus $\overline H_1^{\,\circ}=\overline J'_1$. Finally
$\overline H_l=\overline H_1\cap M_l$: a lift in $H_1$ and a lift
in $A^l$ differ by an element of $B^1\subset H_1$. Taking polars gives
\[
 \overline H_l^{\,\circ}=\overline J'_1+M_l^\circ
                         =\overline O'_l.
\]
The last equality uses the representatives of $M_l^\circ$ above
and the weak recursion $J_1=B^1+(\mathfrak J\cap A^{s_0})$.
In particular $H_l\subset J_1\subset O_l$ in either slot.
\end{proof}

\subsection{Disintegration of the two volumes}

Return to $\nu_F(F^\times)=\mathbf Z$. Put
$b_\gamma=-\nu(\ell_\gamma)$ for the last coefficient functional
of the powers basis of $E$, as in \S\ref{align:sec}.

\begin{lemma*}[Volume at a positive cut]
For the preceding two-block cover,
\begin{equation}\label{cond:product}
 \log_q\bigl(\operatorname{vol}(C_-)\operatorname{vol}(C_+)\bigr)
     =s_1s_2d(b_\gamma-y)
     =-n_1n_2\,\frac{y-b_\gamma}{d}.
\end{equation}
\end{lemma*}
\begin{proof}
On each
$E$ entry use the measure in this basis induced from self-dual
$F$ measure. On the quotient by $B$ use the corresponding
quotient of matrix measure. These latter measures in opposite
rectangles are dual for the commutator pairing. To see this,
split each $F$-linear entry $E\to E$ by evaluation at $1$.
The complement of the multiplication maps consists of matrices
with first column zero, with product measure on the other columns.
The matrix of $\operatorname{tr}([\gamma,x]z)$ on opposite
complements has determinant of absolute value one. As in
Lemma~\ref{com:volume}, this determinant is a polynomial over
$\mathbf Z$ in the companion coefficients. It never vanishes over
any algebraically closed field, since a companion is cyclic and
its centralizer the algebra of polynomials in it, projecting
isomorphically onto the first column. It is therefore a constant
unit. Independent changes of the two bases have reciprocal
Jacobians in opposite rectangles. By Lemma~\ref{cond:polar} the
two quotient volumes cancel.

Put $\Psi_E=\psi\circ\ell_\gamma$. Since
$\nu(\ell_\gamma(x\,\cdot))=\nu(x)-b_\gamma$, the annihilator of
$\mathcal O_E$ for $\Psi_E(xz)$ consists of $x$ with
$\nu(x)>b_\gamma$. Indeed $\ell_\gamma(x\mathcal O_E)$ is an
$\mathcal O_F$-ideal, and the minimum defining the functional
degree can be attained on a vector of valuation in $[0,1)$ by
ground scaling. Thus for $\nu(a)=b_\gamma$ the character
$\Psi_E(a\,\cdot)$ has conductor one. The matrix of
$\ell_\gamma(xz)$ in powers coordinates has antidiagonal ones
and is zero before the antidiagonal. Hence our measure on $E$
is self-dual for $\Psi_E$ and
\[
          \operatorname{vol}(\mathcal O_E)^2
             =q^f |a|_E^{-1}=q^{f+d b_\gamma}.
\]
This calculation also works for inseparable $E/F$.

It remains to multiply the volumes of $B^l$ and the opposite
$B^1$. In normalized weights let an entry go from weight $\alpha$
to weight $\delta$ and write $x=\alpha-\delta$. The two ideals
have exponents $\lceil e(y+x)\rceil$ and $1-\lceil ex\rceil$,
since the second bound is strict at zero. Their product volume
therefore has base-$q$ logarithm
\[
           d b_\gamma-f(\lceil e(y+x)\rceil-\lceil ex\rceil).
\]
Write $e_i$ for the period of the original strict maximal chain
in block $i$. The weights there form a complete grid of mesh
$1/e_i$ modulo $1/e$ with equal repetitions. Indeed $e\mid e_i$
by the action of a prime of $E$, and the strict chain has equal
successive residue dimensions, hence also equal dimensions over
$k_E$. Moreover $e_i y$ is integral for at least one $i$. If
neither block changed restriction from $l-1$ to $l$, minimality
would fail. A change requires a nonzero diagonal grade at $l$
in that block, whose jumps are at multiples of $D/e_i$.
Consequently translation by $ey$ permutes the fractional parts of
$ex$ in the sum over both lists. The ceiling differences sum to
$s_1s_2 e y$, including when some bounds are integral. This gives
\eqref{cond:product}.
\end{proof}

\begin{proposition*}[Distinct classes]
If $y>0$, the conductor satisfies \eqref{swan:law}.
\end{proposition*}
\begin{proof}
For any approximation $\gamma$ simple at the cut, its structure
function there is $(y-b_\gamma)/d$. To see this, start with
the scalar function $t$ and proceed down the defining sequence on
a single field line. At a jump $z$ from degree $h$ to degree
$Nh$, \eqref{align:powers} gives
$b_{\rm new}=N(b_{\rm old}-z)+z$, precisely continuity of
$(t-b)/\deg$ at $z$. On each interval its derivative is the
required reciprocal degree. The same calculation applies to the
class obtained by extending the truncated character of the
common approximation and transferring it to a single line.
Its truncations above $y$ agree with those of both classes,
hence their structure functions agree at $y$ by integration
from large $t$. Equations \eqref{cond:vol} and \eqref{cond:product}
prove the assertion for $y>0$.
\end{proof}
\subsection{The common class and the Euler correction}

\begin{lemma*}[Depth-zero exponent]
For two depth-zero supercuspidals of $\GL_u(E)$ and $\GL_v(E)$,
the conductor of the pair minus $uv$ equals the negative of the
degree of its Euler polynomial in $q_E^{-s}$.
\end{lemma*}
\begin{proof}
Write $Q=q^f$ and use an additive character of conductor one.
In the integrals of \S\ref{com:sec} take the depth-zero data,
with lattice $\mathcal O_E$ and no Heisenberg factor. For unequal
ranks both integrals are constant in the variable.
On the direct side the trailing identity forces the shift to
be zero. In the dual matrix \eqref{com:Y} with $a=1$ the
distinguished column is fixed, so the dual shift also vanishes.
In each case the tester determinant lies in $\mathcal O_E^\times$
throughout the support. The direct
integral is nonzero by Lemma~\ref{com:finite}. For equal ranks
$u=v$, \eqref{com:fourier} gives only the unit shell for the
direct integral, again a nonzero constant. In the dual integral
the opposite column is integral. On the unit shell the Fourier
character is a residue character, while on the shells obtained
by multiplying by $\varpi_E^{-i}$, $i\ge1$, it is trivial.
The latter shells are each the same finite coefficient sum times
$Y^i$, where $X=Q^{-s}$, $Y=C^{-1}Q^{-u}X^{-u}$ and $C$ is the
product of the two central prime values. The finite sum vanishes
by orthogonality unless the finite representations are dual.
Thus away from dual finite data the gamma factor is a nonzero
constant and the Euler factors are trivial.

In the dual case multiplication of the gamma factor by $1-Y$
leaves a Laurent polynomial supported in $\{0,-u\}$. By
Lemma~\ref{pair:poles} and the functional equation this is a
nonzero monomial times $1-CX^u$. Its monomial exponent must be
$-u$. Thus the depth-zero exponent $a_E-uv$ is the negative of
the Euler degree $u$ in this case, and zero in the other cases.
This includes $u=v=1$.
\end{proof}

\begin{proposition*}[Equal classes]
If $y=0$, the conductor satisfies \eqref{swan:law}.
\end{proposition*}
\begin{proof}
The two classes coincide. We apply
Theorem~\ref{com:result} with class degree $d$, field $E$,
parameter $\gamma$ and multiplicities
$u,v$ (interchange the two blocks and dualize the pair if necessary).
By the preceding lemma the exponent over $E$ cancels the degree
of the Euler factor.
Theorem~\ref{com:result} identifies the Euler polynomials under
$X=q^{-fs}$, multiplying their degrees by $f$. Its sign and
central character factors are constant. Changing the additive
character from $\Psi_E(a\,\cdot)$ to $\Psi_E$ contributes
$|a|_E^{-uv(s-1/2)}$ to the variable part. Therefore
\[
       b+u(\pi_2,\pi_1)=-d b_\gamma uv,\qquad
       \frac{b+u(\pi_2,\pi_1)}{n_1n_2}
               =-\frac{b_\gamma}{d}=\Phi_{\Theta_1}(0).
\]
For a scalar remove its determinant character by opposite twists,
so $d=1$ and $b_\gamma=0$. This completes the local proof of
\eqref{swan:law}. In particular the operator argument for distinct
classes was never applied on a twist orbit.
\end{proof}
\section*{Acknowledgments}
This work builds on the author's local proofs of Langlands's
First and Second Main Lemmas for local epsilon factors
\cite{UedaFirst,UedaSecond}. The author used OpenAI's GPT
extensively in developing the arguments, checking calculations,
and organizing and revising the manuscript. Anthropic's Claude
assisted in reviewing the arguments, checking references, and
revising the exposition.

\clearpage

\bookmarksetup{startatroot}


\begin{thebibliography}{JPSS83}
\setlength{\itemsep}{.12em}

\bibitem[BZ77]{BZ}
I.~N. Bernstein and A.~V. Zelevinsky,
\emph{Induced representations of reductive $p$-adic groups.~I},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{10} (1977), no.~4, 441--472.

\bibitem[BSS12]{BSS}
P.~Broussous, V.~S\'echerre and S.~Stevens,
\emph{Smooth representations of $\GL_m(D)$, V: Endo-classes},
Doc. Math. \textbf{17} (2012), 23--77.

\bibitem[BH96]{TameI}
C.~J. Bushnell and G.~Henniart,
\emph{Local tame lifting for $\GL(N)$, I: Simple characters},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{83} (1996), 105--233.

\bibitem[BH01]{BHtwist}
C.~J. Bushnell and G.~Henniart,
\emph{Sur le comportement, par torsion, des facteurs epsilon de paires},
Canad. J. Math. \textbf{53} (2001), no.~6, 1141--1173.

\bibitem[BH14]{Effective}
C.~J. Bushnell and G.~Henniart,
\emph{To an effective local Langlands correspondence},
Mem. Amer. Math. Soc. \textbf{231} (2014), no.~1087.

\bibitem[BH17]{Ramification}
C.~J. Bushnell and G.~Henniart,
\emph{Higher ramification and the local Langlands correspondence},
Ann. of Math. (2) \textbf{185} (2017), no.~3, 919--955.

\bibitem[BHK98]{BHK}
C.~J. Bushnell, G.~Henniart and P.~C. Kutzko,
\emph{Local Rankin--Selberg convolutions for $\GL_n$: explicit conductor
formula}, J. Amer. Math. Soc. \textbf{11} (1998), no.~3, 703--730.

\bibitem[BK93]{BK}
C.~J. Bushnell and P.~C. Kutzko,
\emph{The admissible dual of $\GL(N)$ via compact open subgroups},
Ann. of Math. Stud. \textbf{129}, Princeton University Press,
Princeton, NJ, 1993.

\bibitem[Del73]{Deligne}
P.~Deligne, \emph{Les constantes des \'equations fonctionnelles des
fonctions $L$}, in \emph{Modular functions of one variable, II},
Lecture Notes in Math. \textbf{349}, Springer, Berlin, 1973, pp.~501--597.

\bibitem[Del76]{Del76}
P.~Deligne, \emph{Les constantes locales de l'\'equation fonctionnelle
de la fonction $L$ d'Artin d'une repr\'esentation orthogonale},
Invent. Math. \textbf{35} (1976), 299--316.

\bibitem[Del77]{Trace}
P.~Deligne, \emph{Rapport sur la formule des traces} and
\emph{Applications de la formule des traces aux sommes
trigonom\'etriques}, in
\emph{Cohomologie \'etale} (SGA~$4\frac12$), Lecture Notes in
Math. \textbf{569}, Springer, Berlin, 1977.

\bibitem[DH81]{DH}
P.~Deligne and G.~Henniart, \emph{Sur la variation, par torsion, des
constantes locales d'\'equations fonctionnelles de fonctions $L$},
Invent. Math. \textbf{64} (1981), no.~1, 89--118.

\bibitem[He22]{He}
J.~He, \emph{A characteristic map for the symmetric space of symplectic
forms over a finite field},
Int. Math. Res. Not. IMRN \textbf{2022}, no.~9, 6854--6902.

\bibitem[JL18]{LocalConverse}
H.~Jacquet and B.~Liu,
\emph{On the local converse theorem for $p$-adic $\GL_n$},
Amer. J. Math. \textbf{140} (2018), no.~5, 1399--1422.

\bibitem[JPSS83]{JPSS}
H.~Jacquet, I.~I. Piatetskii-Shapiro and J.~A. Shalika,
\emph{Rankin--Selberg convolutions},
Amer. J. Math. \textbf{105} (1983), no.~2, 367--464.

\bibitem[Lan]{LanglandsEps}
R.~P. Langlands,
\href{https://publications.ias.edu/sites/default/files/on-the-functional-equation-of-the-artin-l-functions_rpl_0.pdf}{\emph{On the functional equation of the Artin $L$-functions}},
unpublished manuscript (1970). See also the author's
\href{https://publications.ias.edu/rpl/paper/61}{note on the manuscript}.

\bibitem[LW54]{LW}
S.~Lang and A.~Weil, \emph{Number of points of varieties in finite
fields}, Amer. J. Math. \textbf{76} (1954), 819--827.

\bibitem[LN97]{LN}
R.~Lidl and H.~Niederreiter, \emph{Finite fields}, 2nd edition,
Encyclopedia Math. Appl. \textbf{20},
Cambridge University Press, Cambridge, 1997.

\bibitem[Mac95]{Mac}
I.~G. Macdonald, \emph{Symmetric functions and Hall polynomials},
2nd edition, Oxford Math. Monogr., Oxford University Press, New York, 1995.

\bibitem[Mil06]{Milne}
J.~S. Milne, \emph{Arithmetic duality theorems}, second ed.,
BookSurge, Charleston, SC, 2006.

\bibitem[MM22]{MM}
N.~Matringe and G.~Moss,
\emph{The Kirillov model in families},
Monatsh. Math. \textbf{198} (2022), 393--410.

\bibitem[Nie17]{Nien}
C.~Nien, \emph{$n\times1$ local gamma factors and Gauss sums},
Finite Fields Appl. \textbf{46} (2017), 255--270.

\bibitem[SS08]{SS4}
V.~S\'echerre and S.~Stevens,
\emph{Repr\'esentations lisses de $\GL_m(D)$, IV:
repr\'esentations supercuspidales},
J. Inst. Math. Jussieu \textbf{7} (2008), no.~3, 527--574.

\bibitem[SS12]{SS6}
V.~S\'echerre and S.~Stevens,
\emph{Smooth representations of $\GL_m(D)$, VI: semisimple types},
Int. Math. Res. Not. IMRN \textbf{2012}, no.~13, 2994--3039.

\bibitem[SZ23]{SZ}
D.~Soudry and E.~Zelingher, \emph{On gamma factors for representations
of finite general linear groups},
Essent. Number Theory \textbf{2} (2023), no.~1, 45--82.

\bibitem[Ued26a]{UedaFirst}
F.~Ueda,
\emph{A local proof of Langlands's First Main Lemma for local epsilon
factors over nonarchimedean local fields}, preprint, 2026.
\href{https://arxiv.org/abs/2610.10583}{arXiv:2610.10583}.

\bibitem[Ued26b]{UedaSecond}
F.~Ueda,
\emph{A local proof of Langlands's Second Main Lemma for local epsilon
factors over nonarchimedean local fields}, preprint, 2026.
\href{https://arxiv.org/abs/2609.13960}{arXiv:2609.13960}.

\bibitem[Zel80]{Zel}
A.~V. Zelevinsky, \emph{Induced representations of reductive
$p$-adic groups. II. On irreducible representations of $\GL(n)$},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{13} (1980), no.~2, 165--210.

\end{thebibliography}
\end{document}